\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\renewcommand{\arXiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\mbox{\nolinkurl{#1}}}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\cA}{\mathcal{A}}

\newcommand{\cS}{\mathcal{S}}
\newcommand{\fP}{\mathfrak{P}}
\newcommand{\haff}{h_{\mathrm{aff}}}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\GSp}{GSp}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}

\begin{document}

\title[Points of rigid type on curves in Shimura varieties]{Points of rigid type on curves in Shimura varieties of Hodge type}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{manvirjaswal@icloud.com}
\urladdr{https://manvirjaswal.github.io}
\date{December 9, 2026}
\subjclass[2020]{Primary 11G18; Secondary 14G35, 11G10, 11G50, 11J91}
\keywords{Zilber--Pink conjecture, unlikely intersections, Shimura varieties, endomorphism algebras, $G$-functions, heights}
\hypersetup{pdftitle={Points of rigid type on curves in Shimura varieties of Hodge type},pdfauthor={Manvir Jaswal},pdfkeywords={Zilber–Pink conjecture, unlikely intersections, Shimura varieties, endomorphism algebras, G-functions, heights}}

\begin{abstract}
Let $S$ be a special subvariety of $\mathcal{A}_g$, a Shimura variety of Hodge type, and $C\subset S$ an irreducible curve over $\overline{\mathbb{Q}}$ contained in no proper special subvariety. After a finite cover, $S=S_1\times S_2$, where $C$ moves in $S_1$ and is constant in $S_2$. Transport along $C$ carries the endomorphism algebra of each fiber, tensored with $\mathbb{C}$, to an algebra of endomorphisms of the homology of a fixed fiber, well defined up to conjugation by the monodromy group $G$. We call its conjugacy class rigid if the commutant of a member meets the commutant of a generic $G$-conjugate only in elements that commute with $G$. We prove that if $\dim S_1\ge2$, then for every rigid class only finitely many points of $C$ have that class. These points lie on special subvarieties of codimension at least two, so this is a case of the Zilber--Pink conjecture; when $\dim S_1=2$ it already follows from a theorem of Richard and Yafaev. The condition $\dim S_1\ge2$ cannot be dropped: on a modular curve all CM points have one rigid class. For $S=\mathcal{A}_g$ the theorem contains our earlier finiteness theorem for points with extra endomorphisms on curves in $\mathcal{A}_g$. The proof bounds heights by $G$-functions and is not effective.
\end{abstract}

\maketitle
\contents

\section{Introduction}\label{sec:intro}

Let $\cA_g$ be the moduli space of principally polarized abelian varieties of dimension $g$, and for $s\in\cA_g(\C)$ let $A_s$ be the abelian variety that $s$ represents. Special subvarieties of $\cA_g$ and of other Shimura varieties are as in Pink \cite[\S1]{Pin05}, and $\langle s\rangle$ is the smallest special subvariety containing $s$. Let $S\subset\cA_g$ be a special subvariety, possibly $\cA_g$ itself, and $C\subset S$ an irreducible curve over $\Qbar$ contained in no proper special subvariety of $S$. The Zilber--Pink conjecture predicts that only finitely many points $s\in C$ have $\dim\langle s\rangle\le\dim S-2$ \cite[Conj.~1.3]{Pin05}.

In our paper on Mumford--Tate discriminants \cite{JasMT} we reduced this prediction to a bound for heights. The discriminant of the trace form on the integral Lie algebra of the Mumford--Tate group of $A_s$ is at most $c\,([\Q(s):\Q]\max(1,h_F(A_s)))^\kappa$, where $h_F$ is the stable Faltings height and $c$ and $\kappa$ depend only on $g$ \cite[Thm.~1.1]{JasMT}; Baldi, Binyamini, Daw and Urbanik independently obtained a similar bound \cite[Thm.~1.5]{BBDU}. There are $O(T^\varepsilon)$ points of $C$ with $\dim\langle s\rangle\le\dim S-2$ at which this discriminant is at most $T$ \cite[Thm.~1.2]{JasMT}, and a Galois-stable set of such points is finite as soon as their heights are bounded polynomially in their degree \cite[Cor.~1.3]{JasMT}. In this paper we prove such a bound, and so finiteness, for the points whose endomorphism algebra lies in a given class satisfying a rigidity condition, when $C$ moves in a factor of $S$ of dimension at least two.

By Andr\'e's theorem \cite[\S5, Thm.~1]{And92}, the connected algebraic monodromy group $G$ of the abelian scheme over $C$ is normal in the derived group of the generic Mumford--Tate group $H$ on $S$. Accordingly, after a finite cover, $S=S_1\times S_2$ and $C\subset S_1\times\{x_2\}$, where $G$ acts on $S_1$ and $x_2$ is Hodge generic in $S_2$ (\cref{sec:product}).

\subsection{Rigid classes}\label{sec:intro-rigid}

Fix $t_0\in C$ and let $V=H_1(A_{t_0},\C)$. After replacing $C$ by a finite cover, the monodromy group of the abelian scheme over $C$ is Zariski dense in $G$, and transport along paths in $C$ carries $\End^0(A_t)\otimes\C$ to a subalgebra of $\End(V)$ that is well defined up to conjugation by $G(\C)$; here $\End^0=\End\otimes\Q$, with endomorphisms over $\C$. We call its $G(\C)$-conjugacy class the \emph{endomorphism class} of $t$. Let $\End_G(V)$ be the commutant of $G$ in $\End(V)$. We call a class $M$ \emph{rigid} if the commutant $D$ of a member of $M$ satisfies
\begin{equation}\label{eq:rigid}
D\cap hDh^{-1}=D\cap\End_G(V)
\end{equation}
for all $h$ in a nonempty Zariski-open subset of $G(\C)$, and we then say that the points of class $M$ are \emph{of rigid type}.

In $S=Y(1)^3$, with $C$ moving in all three coordinates, let $t$ be a point at which the three elliptic curves are pairwise isogenous and without complex multiplication. Then $V=W\oplus W\oplus W$ with $\dim W=2$, $G=\SL(W)^3$ and $\End_G(V)=\C^3$, and $\End^0(A_t)\otimes\C\cong M_3(\C)$ gives the member $M_3(\C)\otimes1$ of the class of $t$, acting on $V=\C^3\otimes W$; so $D$ consists of the $x\oplus x\oplus x$ with $x\in\End(W)$, and $D\cap\End_G(V)=\C$. For $h=(h_1,h_2,h_3)\in G(\C)$, $x\oplus x\oplus x$ lies in $hDh^{-1}$ exactly when $h_1^{-1}xh_1=h_2^{-1}xh_2=h_3^{-1}xh_3$, that is, when $x$ commutes with $h_2h_1^{-1}$ and $h_3h_1^{-1}$; for general $h$ only the scalars do, so the class is rigid. In $Y(1)^2$ the same calculation leaves the $x$ commuting with one general element of $\SL(W)$, a space of dimension $2$, and the class of two isogenous curves without complex multiplication is not rigid.

\begin{theorem}\label{thm:rigid}
Let $S\subset\cA_g$ be a special subvariety, $C\subset S$ an irreducible curve over $\Qbar$ contained in no proper special subvariety of $S$, and $S=S_1\times S_2$ as above, with $\dim S_1\ge2$. For every rigid endomorphism class $M$, only finitely many points of $C$ have endomorphism class $M$.
\end{theorem}

The proof is not effective. The bound $\dim S_1\ge2$ is needed, as on a modular curve $C=S$ all CM points have one endomorphism class, and it is rigid. When $\dim S_1=2$, $C$ has codimension one in the weakly special subvariety $S_1\times\{x_2\}$, and the Zilber--Pink conjecture for $C$ is a case of Richard and Yafaev's theorem \cite[Cor.~1.5]{RY26}; \cref{thm:rigid} follows, since points of rigid classes lie on special subvarieties of codimension at least $2$ (\cref{cor:codim}).

The finiteness comes from a bound for heights.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:rigid-heights}
Let $S$, $C$ and $S=S_1\times S_2$ be as in \cref{thm:rigid}, with $\dim S_1\ge2$, let $K$ be a number field over which $C$ is defined, and let $h$ be the height on $C(\Qbar)$ of a projective embedding of the closure of $C$ defined over $K$. For every rigid endomorphism class $M$ there are $c,\kappa>0$ with the following property. If $t\in C(\Qbar)$ has class $M$ and, for each $\Q$-simple factor $w$ of the adjoint group of $G$, the image of $t$ in the Shimura variety $S_w$ of $w$ (\cref{sec:use-mt}) is not special, then
\[
h(t)\le c\,[K(t):K]^{\kappa}.
\]
\end{theorem}

The new step is at the places where $t$ is compared with a Frobenius conjugate of the family. The height bound comes from local equations that relate the endomorphisms of $A_t$ to those of a fixed point $t_0$ of class $M$. At these places their nonvanishing on a branch needs a new argument when the monodromy of $C$ and that of its conjugate, taken together, is smaller than the product. If the equations vanish on a branch, Goursat's lemma and rigidity make the joint monodromy the graph of an isomorphism, which we descend to a rational comparison of the family with its conjugate. What is left is a twist of $\End^0(A_{t_0})$. The position of Frobenius in crystalline homology and a holonomy argument exclude it, except for finitely many twists, which we rule out on a cover marked at auxiliary primes.

Cases of \cref{thm:rigid-heights} were known before. For $S=Y(1)^3$, the class of the points whose three coordinates are $j$-invariants of isogenous elliptic curves without complex multiplication, and curves whose closure in $(\mathbb P^1)^3$ contains a point with exactly one coordinate $\infty$ and the other two joined by a modular polynomial, it is \cite[Thm.~1.7]{DOP}. For $S=\cA_g$, the class of $E^g$ with $E$ without complex multiplication, and curves whose closure in the Baily--Borel compactification meets a stratum $\cA_{g-r}$ at a point with potentially good reduction everywhere, where $3\le r\le g-1$ if $g$ is odd and $5\le r\le g-1$ if $g$ is even, it follows from Papas's bound for his strongly exceptional points \cite[Thm.~1.2]{PapIMRN} (for even $g$ the class also contains the $(g/2)$-th powers of abelian surfaces with quaternionic multiplication, which are strongly exceptional only for $r\ge5$ \cite[Def.~4.4]{PapIMRN}). The other earlier height bounds are described in \cite[\S\S1.3 and~1.4]{JasAg}.

In $\cA_g$, where $G=\Sp_{2g}$ and $\End_G(V)=\C$, \eqref{eq:rigid} is the condition of \cite[Thm.~1.3(iii)]{JasAg} imposed on the whole of $\End^0(A_t)\otimes\C$ rather than on the algebra generated by the Rosati-symmetric endomorphisms. As the whole algebra has a smaller commutant, every point of a type to which \cite[Thm.~1.2]{JasAg} applies has a rigid class, and these classes are finitely many, since $\End^0(A_t)\otimes\C$ is the commutant of the Mumford--Tate group (\cref{lem:types}); thus \cref{thm:rigid} for $S=\cA_g$ contains \cite[Thm.~1.2]{JasAg}. For example, let $t\in\cA_3$ be a point with $A_t$ isogenous to $E_1\times E_2\times E_3$, where $E_1$ and $E_2$ have complex multiplication by different fields and $E_3$ has none. Then $\End^0(A_t)\otimes\C\cong\C^5$, and its class is rigid; the Rosati-symmetric endomorphisms generate $\Q^3$, whose class is not, and \cite[Thm.~1.2]{JasAg} leaves this type out. Such points are not special, and our theorem on a special coordinate \cite[Thm.~1.4]{JasMT} does not apply to them, as the adjoint group of $\GSp_6$ is simple.

By \cref{cor:codim}, \cref{thm:rigid} is also contained, for $S=\cA_2$, in OpenAI's theorem on curves in $\cA_2$ \cite[Thm.~1.3]{OpenAIA2}, and for $S=Y(1)^3$ in our theorem on curves in $Y(1)^3$ \cite[Cor.~1.2]{JasY13}. Earlier, it followed in the same way for curves in $\cA_2$ whose closure in the Baily--Borel compactification meets the zero-dimensional stratum of the boundary, from the work of Daw and Orr on the points of special curves \cite{DO21,DO22,DO-LGO} together with the Andr\'e--Oort conjecture, proved by Tsimerman \cite{Tsi18}. For the earlier results in $Y(1)^3$ we refer to \cite[\S1]{JasY13}.

In $\cA_g$ with $g\ge3$, on curves whose closure meets the zero-dimensional stratum, Daw and Orr proved finiteness of the points whose endomorphism algebra is a totally real field other than $\Q$ or a quaternion division algebra of type~II \cite{DO-LGO}, and Papas proved it for his strongly exceptional simple points of types~I and~II on curves whose closure meets a stratum $\cA_{g-r}$ with $r\ge2$ \cite{PapIMRN}. When the class of such a point is rigid, it also contains non-simple points, which these theorems do not reach. For instance, the class of a simple point whose endomorphism algebra is a totally real field of degree $e\ge3$, other than a cubic field in genus~$3$, is rigid and contains the products of $e$ pairwise non-isogenous abelian varieties of dimension $g/e$ with endomorphism ring $\Z$.

On December~7, 2026, Alp\"oge announced, with formal statements in Lean and without proofs, results that include an effective form of the Zilber--Pink conjecture for pure and mixed Shimura varieties \cite{Alp26}; no proof was available when this paper was written, and our argument does not use these results.

\subsection{The proof}\label{sec:intro-proof}

Let $M$ be a rigid class, and $K$ a number field over which $C$ and its abelian scheme are defined. The proof follows the strategy of Pila and Zannier \cite{PZ08}, in four steps.
\begin{enumerate}[label=\textup{(\arabic*)},ref=\textup{(\arabic*)}]
\item Points of class $M$ lie on special subvarieties of $S$ of codimension at least $2$ (\cref{cor:codim}). By rigidity, and as $\dim S_1\ge2$, the flags in the compact dual of $S_1$ that are stable under $M$ form a subvariety of codimension at least $2$ (\cref{lem:codim}).
\item Those with special image in a factor where $C$ moves are finitely many by our theorem on a special coordinate \cite[Thm.~1.4]{JasMT}, whatever their CM fields.
\item For the others we bound the height $h(t)$ polynomially in $[K(t):K]$ (\cref{thm:rigid-heights}) by the $G$-function method \cite{Bom81}, \cite{And89}, centered, as Daw, Orr and Papas do in $Y(1)^3$ \cite[Thm.~1.8]{DOP}, at a point $t_0$ of class $M$, in a relative form of \cite[Thm.~1.8]{JasAg}.
\item These points are then finitely many by \cite[Cor.~1.3]{JasMT}.
\end{enumerate}

Step (3) takes most of the paper. At each place where $t$ is close to $t_0$, the endomorphisms of $A_t$, transported to $t_0$, and those of $A_{t_0}$ satisfy a system of equations of fixed form (\cref{prop:rigid-systems}), and the interpolation theorem bounds the height once no system vanishes identically on a branch through the point of an algebraic subvariety. The places fall into at most $c\,[K(t):K]$ groups, each with one system, those where $t$ is compared with a Frobenius conjugate being grouped by that conjugate. Unless the height is already bounded, one group carries at least the share $1/(c\,[K(t):K])$ of it, and the interpolation theorem is applied to that group alone, so the number of supersingular places never enters (\cref{sec:mass}).

So far the argument for step (3) is that of \cite{JasAg}. There are four systems, according to the place; we call them the single, toric, floor and paired systems, and what is new is the nonvanishing of the last. The single system is written at the archimedean places and at the places over a fixed finite set of primes at which $A_{t_0}$ has potentially good reduction, and the toric system at those at which it does not. The floor system is written at the places outside that set at which $t$ and $t_0$ have the same reduction and the endomorphisms of $A_{t_0}$ and of $A_t$ have a common commutant beyond $D\cap\End_G(V)$. These three are, for the whole algebras, the trace relation of Daw, Orr and Papas \cite{DOP}, the toric relation of Daw and Orr \cite{DO-LGO}, and an extension of the commutation relation of Daw, Orr and Papas at ordinary places (\cref{sec:rigid-local}). The paired system is written, as in \cite[\S1.3]{JasAg}, at the places of good reduction where the endomorphisms of $A_{t_0}$ and of $A_t$ have no common commutant beyond $D\cap\End_G(V)$. There the trace of a word in the two algebras is a rational number, so a Frobenius element at the place fixes it, and it equals the same trace on the conjugate family at the conjugate point. On products of an endomorphism of $A_{t_0}$ and one of $A_t$ its equations are the paired equations of OpenAI's preprints on curves in $\cA_2$ and on quaternionic points in the Siegel threefold \cite[Prop.~6.4]{OpenAIA2}, \cite[Prop.~4.6]{OpenAIQuat}, and we write them for all products of bounded length. The equations run over integral spanning sets of the whole algebras $\End^0(A_{t_0})$ and $\End^0(A_t)$ \cite[Prop.~6.3(iii)]{JasAg}; on the product $E_1\times E_2\times E_3$ of \cref{sec:intro-rigid}, the algebras generated by the Rosati-symmetric elements give equations that vanish identically.

\emph{Three of the systems.} An identity on a branch continues along the subvariety \cite[Lemma~7.1]{OpenAIA2}, and the monodromy, which is Zariski dense in $G$, then moves the transported endomorphisms of $A_t$. So if the single, toric or floor system vanished on a branch, it would hold with a basis of $hMh^{-1}$ in place of the transported endomorphisms of $A_t$, for every $h\in G(\C)$ (\cref{lem:rigid-limit}). In the nonvanishing, rigidity replaces the classification \cite[Thm.~1.3]{JasAg}. Through unitarity for the Hodge metric at $t_0$, two generic conjugates of $M$ generate the commutant of $D\cap\End_G(V)$ (\cref{lem:unitary}), and with this three of the four systems of \cref{prop:rigid-systems} do not vanish (\cref{sec:branches-single}).

\emph{The paired system.} Here continuation moves both sides at once, the endomorphisms of $A_t$ by the monodromy of $C$ and those of the conjugate point by the monodromy of the conjugate curve, and the identity holds on the identity component $\Gamma$ of the Zariski closure of the joint monodromy, which maps onto $G$ (\cref{lem:rigid-paired-limit}). The kernel of its other projection is normal in $G$ and leaves the traces against $M$ unchanged, so it is finite, by unitarity and rigidity as for the single system; by Goursat's lemma, $\Gamma$ is then the graph of an isomorphism between the simply connected covers of the two monodromy groups (\cref{lem:rigid-goursat}). In \cite[\S1.3]{JasAg} such a graph is realized by a family of polarized isogenies between the two families. Here it need not be, and this is where the new argument begins.

\emph{The descent.} The matching theorem (\cref{thm:matching}) gives an isomorphism between the commutant of $D\cap\End_G(V)$ and its counterpart on the conjugate side, equivariant for the joint monodromy and the Mumford--Tate groups. With it we descend the graph to a rational comparison, an isomorphism $\xi$ from $H_1(A_{t_0},\Q)$ to the homology of the conjugate of $A_{t_0}$ under which $\Gamma$ is the graph of an isomorphism defined over $\Q$ (\cref{sec:descent}). The map $\xi$ need not be a morphism of Hodge structures, so it need not come from an isogeny. What is left is a twist, the automorphism $\alpha$ of $\End^0(A_{t_0})$ that sends an endomorphism to the pullback by $\xi$ of its Frobenius conjugate; it fixes the endomorphisms of the generic fiber and preserves the traces of all words in $M$ and a $G(\C)$-conjugate of $M$.

\emph{The twist.} We split $V$ by the central idempotents of $\End^0(A_{t_0})$ that commute with $G$. On a summand on which $\alpha$ is conjugation by an invertible element of $E\otimes\C$, $E$ the endomorphism algebra of the generic fiber, an algebraic comparison of the family with its conjugate intertwines their transported endomorphisms $p$-adically, and so does the Frobenius of the common reduction on crystalline homology. As in the first step of \cite[Lemma~7.3]{OpenAIA2}, the composite of the one with the inverse of the other commutes with the endomorphisms of $A_{t_0}$ and of $A_t$, hence, at the places where these have no common commutant beyond $D\cap\End_G(V)$, with $G$. But modulo $p$ the image of Frobenius is the annihilator of the invariant differentials, which $G$ does not preserve when it acts nontrivially on the summand; so such places lie over finitely many primes (\cref{prop:untwisted}). When $\alpha$ is the identity on each corner $eMe$, $e$ a primitive idempotent of the center of $E\otimes\Qbar$, the holonomy argument of \cref{sec:holonomy-proof} brings this case back to the previous one, outside finitely many primes.

\emph{Residual twists.} The crystalline and holonomy arguments leave finitely many twists, fixed before any point is chosen. They are ruled out at one lift of each point, on a cover marked at auxiliary primes $q_1,\dots,q_k$, as OpenAI's preprints on quaternionic points and on curves in $\cA_2$ do for a sign at one such prime \cite[Props.~5.2 and~5.4]{OpenAIQuat}, \cite[Prop.~4.2 and Lemma~7.3]{OpenAIA2}. For each point and each $q_i$ this needs an element of $G_i(\mathbb F_{q_i})$, where $G_i$ is a $\Q$-simple factor of the simply connected cover of $G$, such that, once the marking of the lift is moved by it, no automorphism of the marked $q_i$-adic lattice realizes the twist on the endomorphisms of both $A_{t_0}$ and $A_t$ (\cref{thm:tw-good}, proved in \cref{sec:twist}); at a place where the twist occurred, the Frobenius element and the comparison would give such an automorphism (\cref{lem:q-comparison}). It suffices to choose the element in one simple factor $G_v$ of $G_\C$, on a tensor factor of an irreducible constituent of $V$ at which the twist is not the identity. In type $\mathrm A$ there is no such tensor factor, and in the other types it is the standard module of $\Sp_4$ or a spin module of an odd orthogonal group, with two possible twists in each case. In each of these four cases we choose the element of $G_v(\mathbb F_{q_i})$ so that it moves the reduction of the algebra of $A_t$ into a position against that of $A_{t_0}$ in which no invertible map intertwines the twist on both. On the standard module of $\Sp_4$, for instance, one twist exchanges the projections onto two isotropic lines, which lie in the algebra of $A_{t_0}$ and are defined over $\Q_{q_i}$, and the element puts one line into the image modulo $q_i$ of an integral multiple of an idempotent of rank $2$ of the algebra of $A_t$, and the other outside it. Nothing is known of the $q_i$-adic order that the endomorphisms of $A_t$ induce at $v$, so the choice must work for every such order, and this is where the work of \cref{sec:twist} lies.

The proof rests on our papers \cite{JasMT} and \cite{JasAg}, whose results we use are listed in \cref{sec:use}, and on the interpolation theorem of OpenAI's preprint on curves in $\cA_2$ \cite[Thm.~2.1]{OpenAIA2}, stated as \cref{thm:rigid-interpolation}. \Cref{sec:rigid} proves the consequences of rigidity and reduces \cref{thm:rigid-heights} to a principally polarized family in which the class reaches every constant summand, \cref{sec:local} states the height bound for that family and writes the local equations, \cref{sec:rigid-branches} proves that they do not vanish on branches, and \cref{sec:rigid-height-proof} proves the height bound and \cref{thm:rigid-heights,thm:rigid}. The matching theorem, \cref{prop:holonomy} and \cref{thm:tw-good} are stated in \cref{sec:rigid-branches}, where they are used, and proved in \cref{sec:matching,sec:holonomy-proof,sec:twist}, which a reader willing to take them as stated can skip; the computations in Clifford algebras that their proofs share are in \cref{sec:toolkit}.

\subsection*{Computations}
\Cref{lem:tg-c-swap}, a step in the treatment of the standard symplectic and orthogonal modules (\cref{sec:tg-classical}), rests on the eight lines of \cref{tab:tg-certificates}, each an isometry with rational entries of a space with an alternating or a symmetric form, and a word in projections whose trace changes when every projection is replaced by its adjoint. Two independent programs, one in Python~3 and one in PARI/GP, check them in exact rational arithmetic; they are deposited at Zenodo with the eight isometries and the output of each \cite{P45data}.

\section{The setting and the results we use}\label{sec:use}

This section fixes the product decomposition of $S$ and lists the results of our papers \cite{JasMT} and \cite{JasAg} that the proof uses, at their numbers there.

\subsection{The product decomposition}\label{sec:product}
Let $S\subset\cA_g$ be a special subvariety, $H$ the generic Mumford--Tate group on $S$, and $C\subset S$ an irreducible curve over $\Qbar$ contained in no proper special subvariety of $S$. The connected algebraic monodromy group $G$ of the abelian scheme over $C$ is normal in the derived group of $H$ \cite[\S5, Thm.~1]{And92}, so it is semisimple. As in \cite[\S2.6]{JasMT}, the adjoint group splits as $H^{\rm ad}=H_1\times H_2$, where $H_1$ is the image of $G$; after replacing the level of $S$ by a smaller neat one and $S$ and $C$ by components of their preimages, which changes no special closure, $S$ maps finitely to $S_1\times S_2$, with $S_i$ a Shimura variety of $H_i$, and $C$ maps into $S_1\times\{x_2\}$, with $x_2$ Hodge generic in $S_2$. We write $n_i=\dim S_i$, so $\dim S=n_1+n_2$, and we identify $S$ with its image when this is harmless. Let $X_H^+\subset\check X_H=\check X_1\times\check X_2$ be the domain of $S$ and its compact dual, and $\tilde C$ a connected component of the preimage of the smooth locus of $C$ in $X_H^+$. Its second coordinate is a single point $\tilde x_2$, and the Zariski closure of $\tilde C$ in $\check X_H$ is \cite[(2.2)]{JasMT}
\begin{equation}\label{eq:W}
W=\check X_1\times\{\tilde x_2\},\qquad\dim W=n_1.
\end{equation}

\subsection{Special closures}\label{sec:pairs}
A point $\tau$ of the Siegel space over $s\in\cA_g(\C)$ identifies $H_1(A_s,\Z)$ and its polarization with $\Z^{2g}$ and the standard symplectic form; we call this the frame of $\tau$, and regard the points of the compact dual of the Siegel space as Lagrangian subspaces of $\C^{2g}$, the Hodge filtration $F_\tau$ of $s$ in the frame of $\tau$ being one \cite[\S\S5.1--5.2]{JasMT}. The domain of $\langle s\rangle$ through $\tau$ is open in the orbit $O_\tau=\MT(A_s)(\C)F_\tau$, so $\dim\langle s\rangle=\dim O_\tau$ \cite[\S5.2]{JasMT}. If $\tau\in\tilde C$, then $\MT(A_s)\subset H$ maps onto $H_2$, as $x_2$ is Hodge generic in $S_2$, so $O_\tau\subset\check X_H$, and the projection $O_\tau\to\check X_2$ is equivariant and surjective, as $H_2(\C)$ acts transitively on $\check X_2$, with fibers of dimension $\dim\langle s\rangle-n_2$ \cite[proof of Prop.~5.2]{JasMT}.

\subsection{Mumford--Tate groups, a special coordinate and heights}\label{sec:use-mt}

\begin{lemma}[{\cite[Lemma~2.3]{JasMT}}]\label{lem:types}
Fix $g$. The pairs $(H_1(A_s,\C),\MT(A_s)\otimes\C)$, $s\in\cA_g(\C)$, fall into finitely many classes under $\Sp(H_1(A_s,\C),\psi_s)\cong\Sp_{2g}(\C)$, where $\psi_s$ is the polarization form.
\end{lemma}

Hence so do the pairs $(H_1(A_s,\C),\End^0(A_s)\otimes\C)$, as $\End^0(A_s)\otimes\C$ is the commutant of $\MT(A_s)$ in $\End(H_1(A_s,\C))$.

After a finite cover of $S$, which changes none of the statements below, each $\Q$-simple factor of $H^{\rm ad}$ gives a projection $S\to S_w$ to the corresponding Shimura variety.

\needspace{4\baselineskip}
\begin{theorem}[{\cite[Thm.~1.4]{JasMT}}]\label{thm:cmh}
Let $S\to S_w$ be the projection to the Shimura variety of a $\Q$-simple factor of $H^{\rm ad}$, and assume that the image of $C$ in $S_w$ is not a point. Then only finitely many points $s\in C$ have special image in $S_w$ and lie on a special subvariety of $S$ of codimension at least $2$.
\end{theorem}

Let $C$ be defined over a number field $K$, and let $h$ be the height on $C(\Qbar)$ of a projective embedding of the closure of $C$ defined over $K$.

\needspace{4\baselineskip}
\begin{corollary}[{\cite[Cor.~1.3]{JasMT}}]\label{cor:class}
For all $c,\kappa>0$, only finitely many $s\in C(\Qbar)$ have $\dim\langle s\rangle\le\dim S-2$ and $h(s)\le c\,[K(s):K]^\kappa$.
\end{corollary}

\subsection{What carries over from curves in \texorpdfstring{$\cA_g$}{A\_g}}\label{sec:use-ag}
Our height bound for curves in $\cA_g$ \cite[Thm.~1.8]{JasAg} is proved for the monodromy group $\Sp_{2g}$. Several of its steps use the moduli schemes $\cA_{g,N}$, their toroidal compactifications, the chart data and the principal polarization, and not the monodromy group, so they hold for curves in every $S$. We cite the comparison at places of good reduction and at toric places \cite[Prop.~4.1, Lemma~4.2]{JasAg} in \cref{sec:rigid-local}, and the heights of the coordinates and of the endomorphisms, the integral lattices and the frames \cite[Lemma~6.2, Props.~6.3 and~6.4, Lemma~6.6]{JasAg} in \cref{sec:rigid-height-proof}, where we also follow the proofs of \cite[Lemmas~6.5, 6.8 and~6.9]{JasAg} with the changes written out. These steps of \cite{JasAg}, other than those at toric places, follow OpenAI's preprint on curves in $\cA_2$ \cite[\S\S5--6]{OpenAIA2}. We also use the algebraic \cite[Lemma~3.4]{JasAg} on the words that span an algebra.

\section{Rigid classes}\label{sec:rigid}

This section proves the two properties of rigid classes that the rest of the paper uses: two generic conjugates of a rigid class generate the commutant of $D\cap\End_G(V)$, by unitarity for the Hodge metric at $t_0$ (\cref{lem:unitary}), and its points lie on special subvarieties of codimension at least $2$ (\cref{cor:codim}). \Cref{sec:constant} then replaces the family by a principally polarized one in which the class reaches every constant summand.

\subsection{Constituents and unitarity}\label{sec:unitary}
Let $S$, $H$, $C$ and $G$ be as in \cref{thm:rigid}, with $S=S_1\times S_2$, $C\subset S_1\times\{x_2\}$ and $n_i=\dim S_i$ as in \cref{sec:product}, so that $n_1\ge2$. We replace $C$ by a finite cover on which the monodromy group of the abelian scheme is Zariski dense in $G$. Write $H=Z\,G\,G'$, an almost direct product, with $Z$ the connected center of $H$ and $G'$ the product of the $\Q$-simple factors of the derived group of $H$ that are not in $G$. Fix $t_0\in C$, let $V_\Q=H_1(A_{t_0},\Q)$ with the polarization form $\psi$, and $V=V_\Q\otimes\C$. Write $G_\C=\prod_vG_v$ with $G_v$ simple; we call the $G_v$ the \emph{factors} of $G$. Decompose
\[
V=\bigoplus_aR_a\otimes U_a,
\]
with $R_a$ pairwise non-isomorphic irreducible representations of $G_\C$, which we call \emph{constituents}, and $U_a$ their multiplicity spaces. Each constituent is $R_a=\bigotimes_{v\in J_a}R_{a,v}$, where $J_a$ is the set of factors acting nontrivially on $R_a$ and $R_{a,v}$ is a nontrivial irreducible representation of $G_v$; the trivial constituent has $J_a=\emptyset$. As $H$ is connected and $G$ is normal in $H$, each $h\in H(\C)$ fixes the isomorphism class of every representation of $G_\C$, so $H$ preserves each $R_a\otimes U_a$, and $Z$ and $G'$, which commute with $G$, act on it through $U_a$. For the same reason $H$ preserves each factor $G_v$.

Let $M$ be an endomorphism class that occurs on $C$, and take $t_0$ of class $M$, so that $M=\End^0(A_{t_0})\otimes\C$. Let $D$ be its commutant and $D_0=D\cap\End_G(V)$, which we call the \emph{floor}. For $h\in G(\C)$, $hD_0h^{-1}=D_0$, so $D_0\subset D\cap hDh^{-1}$; a class is rigid when these intersections are as small as possible. Let $J_0=h_{t_0}(i)$, let $\langle v,w\rangle_0=\pm\psi(v,J_0w)$ be the Hodge metric at $t_0$, positive definite on $V_\R$, and $Q_0(x,y)=\langle x,\bar y\rangle_0$ its Hermitian extension to $V$. We write $X^*$ for the adjoint of $X\in\End(V)$ for $Q_0$ and $X^\psi$ for its adjoint for $\psi$. For real $X$, $X^*=J_0^{-1}X^\psi J_0$, and so $X^*=\overline{J_0^{-1}X^\psi J_0}$ for every $X$, the bar denoting complex conjugation of the coefficients. The next lemma is standard; we prove it in the form we use.

\begin{lemma}\label{lem:star}
Let $Q$ be a positive definite Hermitian form on a finite-dimensional complex vector space $V_1$, and write $X^*$ for the adjoint of $X\in\End(V_1)$ for $Q$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:star-ss} A subalgebra of $\End(V_1)$ that is stable under ${}^*$ is semisimple.
\item\label{it:star-simple} Let $\mathfrak g\subset\End(V_1)$ be a Lie subalgebra stable under ${}^*$, and $\mathfrak k$ its subspace of skew-Hermitian elements. Then $\mathfrak g=\mathfrak k\oplus i\mathfrak k$. If $\mathfrak g$ is semisimple, then $\mathfrak k$ is a compact real form of $\mathfrak g$, and every simple ideal of $\mathfrak g$ is stable under ${}^*$.
\item\label{it:star-group} Let $\mathcal G\subset\GL(V_1)$ be a connected algebraic subgroup whose Lie algebra $\mathfrak g$ is stable under ${}^*$, which holds if $\mathcal G(\C)$ is, and let $\mathfrak k$ be as in \labelcref{it:star-simple}. Then $\mathcal G(\C)$ is stable under ${}^*$, and $\mathcal G_u=\mathcal G(\C)\cap U(Q)$ is a compact group with Lie algebra $\mathfrak k$ that is Zariski dense in $\mathcal G$.
\item\label{it:star-polar} Let $\mathcal G$ be as in \labelcref{it:star-group}. For $x\in\mathcal G(\C)$, $|x|=(x^*x)^{1/2}$ lies in $\mathcal G(\C)$ and $x|x|^{-1}$ in $\mathcal G_u$, and $\mathcal G_u$ is connected. If $A_1,A_2\subset\End(V_1)$ are subspaces stable under ${}^*$ and $xA_1x^{-1}=A_2$, then $cA_1c^{-1}=A_2$ for $c=x|x|^{-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:star-ss} Let $A$ be such an algebra and $x$ an element of its radical. Then $x^*\in A$, so $x^*x$ lies in the radical and is nilpotent; it is Hermitian, hence $0$, and $Q(xv,xv)=Q(x^*xv,v)=0$ for $v\in V_1$, so $x=0$.

\labelcref{it:star-simple} Every $X\in\mathfrak g$ is $X_1+iX_2$ with $X_1=\frac12(X-X^*)$ and $X_2=-\frac i2(X+X^*)$ in $\mathfrak k$, and $\mathfrak k\cap i\mathfrak k=0$, as its elements are both Hermitian and skew-Hermitian; so $\mathfrak g=\mathfrak k\oplus i\mathfrak k$. Let $\mathfrak g$ be semisimple; then so is $\mathfrak k$. For $0\ne X\in\mathfrak k$, $\Tr(X^2)=-\Tr(XX^*)<0$, so the invariant form $\Tr(XY)$ is negative definite on $\mathfrak k$, each $\operatorname{ad}X$ is skew for it, and the Killing form of $\mathfrak k$ is negative definite, as the center of $\mathfrak k$ is trivial: $\mathfrak k$ is a compact real form of $\mathfrak g$. Its simple ideals $\mathfrak k_j$ are absolutely simple, since the realification of a complex simple Lie algebra has indefinite Killing form; so the simple ideals of $\mathfrak g$ are the $\mathfrak k_j\oplus i\mathfrak k_j$, and ${}^*$, which is $-1$ on $\mathfrak k$ and $1$ on $i\mathfrak k$, preserves each of them.

\labelcref{it:star-group} If $\mathcal G(\C)$ is stable under ${}^*$, so is $\mathfrak g$, as $\exp(tX)^*=\exp(tX^*)$ for $t\in\R$. Conversely, $\exp(X)^*=\exp(X^*)$ with $X^*\in\mathfrak g$ for $X\in\mathfrak g$, and $\mathcal G(\C)$ is generated by $\exp(\mathfrak g)$, as $\mathcal G$ is connected; so $\mathcal G(\C)$ is stable under ${}^*$. The group $\mathcal G_u$ is closed in the compact group $U(Q)$, hence compact, and its Lie algebra is the space of the skew-Hermitian elements of $\mathfrak g$, which is $\mathfrak k$. The Zariski closure of $\mathcal G_u$ is an algebraic subgroup of $\mathcal G$ whose Lie algebra, a complex subspace, contains $\mathfrak k$, hence $\mathfrak k+i\mathfrak k=\mathfrak g$ by \labelcref{it:star-simple}; as $\mathcal G$ is connected, the closure is $\mathcal G$.

\labelcref{it:star-polar} The element $p=x^*x$ of $\mathcal G(\C)$, which is stable under ${}^*$ by \labelcref{it:star-group}, is positive definite. In a unitary basis in which $p$ is diagonal, a polynomial vanishing on $\mathcal G$ takes at $p^t$, $t\in\R$, a value $\sum_\beta c_\beta e^{t\beta}$ with distinct real $\beta$; it vanishes at every integer $t$, so all $c_\beta$ vanish, and $p^t\in\mathcal G(\C)$ for all real $t$. The map $x\mapsto x|x|^{-1}$ is then a retraction of the connected $\mathcal G(\C)$ onto $\mathcal G_u$. If $A_1$ and $A_2$ are as stated, taking adjoints gives $(x^*)^{-1}A_1x^*=A_2$, so $p$ normalizes $A_1$. As $\operatorname{Ad}(p)$ is diagonalizable on $\End(V_1)$ with positive eigenvalues, $\operatorname{Ad}(|x|)=\operatorname{Ad}(p)^{1/2}$ is a polynomial in $\operatorname{Ad}(p)$, so $|x|$ normalizes $A_1$ and $cA_1c^{-1}=xA_1x^{-1}$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:trace-form}
Let $V_1$ and $V_2$ be finite-dimensional complex vector spaces with positive definite Hermitian forms $Q_1$ and $Q_2$, $X^*$ the adjoint of $X$ for either, and $\mathcal A\subset\End(V_1)$ a subalgebra stable under ${}^*$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:tf-maps} Let $a,a'\colon\mathcal A\to\End(V_2)$ be trace-preserving homomorphisms of algebras that commute with the adjoints, with $\Tr(a(X)a'(Y))=\Tr(XY)$ for $X,Y\in\mathcal A$. Then $a=a'$.
\item\label{it:tf-group} Let $\mathcal N\subset\GL(V_1)$ be a connected algebraic subgroup with $\mathcal N(\C)$ stable under ${}^*$, and $\Tr(XnYn^{-1})=\Tr(XY)$ for $X,Y\in\mathcal A$ and $n\in\mathcal N(\C)$. Then $\mathcal N(\C)$ commutes with $\mathcal A$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:tf-maps} Let $Y\in\mathcal A$, $x=a(Y)$ and $x'=a'(Y)$. Then $\Tr(xx^*)=\Tr(a(YY^*))=\Tr(YY^*)$, likewise $\Tr(x'x'^*)=\Tr(YY^*)$, and $\Tr(x^*x')=\Tr(a(Y^*)a'(Y))=\Tr(Y^*Y)$, which is real. So $\Tr((x'-x)(x'-x)^*)=0$, and $x'=x$, as $(u,w)\mapsto\Tr(uw^*)$ is positive definite on $\End(V_2)$.

\labelcref{it:tf-group} By \cref{lem:star}\labelcref{it:star-group}, $\mathcal N_u=\mathcal N(\C)\cap U(Q_1)$ is Zariski dense in $\mathcal N$. For $n\in\mathcal N_u$, $Y\mapsto nYn^{-1}$ is a trace-preserving homomorphism $\mathcal A\to\End(V_1)$ that commutes with the adjoints, as $n^*=n^{-1}$, and \labelcref{it:tf-maps}, with $V_2=V_1$ and $a$ the inclusion, gives $nYn^{-1}=Y$ for $Y\in\mathcal A$. This identity is Zariski closed in $n$, so it holds on $\mathcal N(\C)$.
\end{proof}

\begin{lemma}\label{lem:unitary}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:unitary-M} $M$, $D$ and $D_0$ are stable under ${}^*$, and $D_0$ is semisimple. For an abelian variety $\mathsf A$ over $\C$ with a polarization form $\psi_{\mathsf A}$ on $H_1(\mathsf A,\Q)$ and Hodge structure $h_{\mathsf A}$, the adjoint of $e\in\End^0(\mathsf A)$ for the Hodge metric $\pm\psi_{\mathsf A}(v,h_{\mathsf A}(i)w)$ is its Rosati image $e^\dagger$; in particular $X^*=X^\dagger$ for $X\in\End^0(A_{t_0})$.
\item\label{it:unitary-G} The groups $H(\C)$, $G(\C)$ and $\MT(A_{t_0})(\C)$, and the groups of complex points of the factors $G_v$ and of the simple factors of $H^{\rm der}_\C$, are stable under ${}^*$. For every product $G''$ of factors, $G''_u=G''(\C)\cap U(Q_0)$ is a compact real form of $G''$ and is Zariski dense in it.
\item\label{it:unitary-gen} If $M$ is rigid, then for all $h$ in a nonempty Zariski-open subset of $G(\C)$ the algebra generated by $M$ and $hMh^{-1}$ is $\End_{D_0}(V)$, which contains $G(\C)$.
\item\label{it:unitary-not} If $M$ is rigid, then $M\not\subset\End_G(V)$.
\item\label{it:unitary-schur} The spaces $R_a\otimes U_a$ are orthogonal for $Q_0$, and the restriction of $Q_0$ to $R_a\otimes U_a$ is the tensor product of positive definite Hermitian forms $Q_{a,v}$ on the $R_{a,v}$, $v\in J_a$, invariant under $G_{v,u}$, and a positive definite Hermitian form on $U_a$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:unitary-M} Let $\mathsf A$, $\psi_{\mathsf A}$ and $h_{\mathsf A}$ be as stated, $J_{\mathsf A}=h_{\mathsf A}(i)$ and $e\in\End^0(\mathsf A)$. The endomorphisms $e$ and $e^\dagger$ commute with $J_{\mathsf A}$, and the Rosati involution is the adjoint for $\psi_{\mathsf A}$; so $\psi_{\mathsf A}(ev,J_{\mathsf A}w)=\psi_{\mathsf A}(v,e^\dagger J_{\mathsf A}w)=\psi_{\mathsf A}(v,J_{\mathsf A}e^\dagger w)$, and $e^\dagger$ is the adjoint of $e$ for the Hodge metric, and for its Hermitian extension. For $\mathsf A=A_{t_0}$ this gives $X^*=X^\dagger$ for $X\in\End^0(A_{t_0})$, and the Rosati involution preserves $\End^0(A_{t_0})$. So $M$ is stable under ${}^*$, hence so is its commutant $D$; as $\End_G(V)$ is too, by \labelcref{it:unitary-G}, so is $D_0$, which is semisimple by \cref{lem:star}\labelcref{it:star-ss}.

\labelcref{it:unitary-G} As $H\subset\GSp(V_\Q,\psi)$, for $h\in H(\C)$, $h^\psi=c\,h^{-1}$ with $c\in\C^\times$; so $h^*=\overline{J_0^{-1}h^\psi J_0}$, and this is $\bar c\,J_0^{-1}\bar h^{-1}J_0$, which lies in $H(\C)$, as $H$ is defined over $\Q$ and contains $J_0=h_{t_0}(i)$ and the scalars, the image of the weight cocharacter. The same argument applies to $\MT(A_{t_0})\subset H$, which is defined over $\Q$ and contains $J_0$ and the scalars. For $g\in G(\C)$, $g^\psi=g^{-1}$, as $G\subset\Sp(V_\Q,\psi)$; so $g^*=J_0^{-1}\bar g^{-1}J_0$, which lies in $G(\C)$, as $G$ is defined over $\Q$ and $J_0\in H(\R)$ normalizes $G$. So the Lie algebras of $H_\C$ and $G_\C$ are stable under ${}^*$, and so is the derived algebra of the first. These derived algebras are semisimple, and their simple ideals, the Lie algebras of the simple factors of $H^{\rm der}_\C$ and of the $G_v$, are stable under ${}^*$ by \cref{lem:star}\labelcref{it:star-simple}; by \cref{lem:star}\labelcref{it:star-group}, so are the groups of complex points of these connected groups. For a product $G''$ of factors, $\Lie G''$ is the sum of the $\Lie G_v$ over its factors, which is stable under ${}^*$; by \cref{lem:star}\labelcref{it:star-group}, $G''_u$ is a compact group whose Lie algebra $\mathfrak k''$ satisfies $\Lie G''=\mathfrak k''\oplus i\mathfrak k''$, so a compact real form of $G''$, and it is Zariski dense in $G''$.

\labelcref{it:unitary-gen} The set of $h\in G(\C)$ with $\dim(D\cap hDh^{-1})=\dim D_0$ is Zariski open, as the dimension of the intersection is upper semicontinuous and never less than $\dim D_0$; it is nonempty by rigidity, so by \labelcref{it:unitary-G} it contains some $h_1\in G_u$. Then $h_1Mh_1^{-1}$ is stable under ${}^*$, and so is the algebra $A_1$ generated by $M$ and $h_1Mh_1^{-1}$, which is therefore semisimple (\cref{lem:star}\labelcref{it:star-ss}). Its commutant is $D\cap h_1Dh_1^{-1}=D_0$, so $A_1=\End_{D_0}(V)$ by the double commutant theorem. For every $h$ the algebra generated by $M$ and $hMh^{-1}$ lies in $\End_{D\cap hDh^{-1}}(V)\subset\End_{D_0}(V)$, and its dimension is lower semicontinuous in $h$, so equality holds on a nonempty Zariski-open set. Finally $D_0\subset\End_G(V)$, so $\End_{D_0}(V)$ contains $G(\C)$.

\labelcref{it:unitary-not} If $M\subset\End_G(V)$, then $D$ contains $G(\C)$, and so does $D\cap hDh^{-1}$ for every $h\in G(\C)$. Rigidity then puts $G(\C)$ in $D_0\subset\End_G(V)$, so $G$ is commutative. But $G$ is semisimple and nontrivial, as $n_1\ge1$.

\labelcref{it:unitary-schur} By \labelcref{it:unitary-G}, $G_u\subset U(Q_0)$ is Zariski dense in $G$, so the $R_a$ are irreducible and pairwise non-isomorphic representations of $G_u$, and $R_a\otimes U_a$ is the $R_a$-isotypic part of $V$. For $a\ne b$ the orthogonal projection of $R_b\otimes U_b$ to $R_a\otimes U_a$ is $G_u$-equivariant, as $G_u$ is unitary, hence $0$. Each $G_{v,u}$ is compact, so $R_{a,v}$ carries a $G_{v,u}$-invariant positive definite Hermitian form $Q_{a,v}$, and the tensor product $Q_{R_a}$ of the $Q_{a,v}$, $v\in J_a$, is invariant under the product of the $G_{v,u}$, which is Zariski dense in $\prod_{v\in J_a}G_v$ and so acts irreducibly on $R_a$. For $u,u'\in U_a$, $(r,r')\mapsto Q_0(r\otimes u,r'\otimes u')$ is an invariant sesquilinear form on $R_a$, hence it is $c(u,u')Q_{R_a}(r,r')$ by Schur's lemma, and $c$ is a positive definite Hermitian form on $U_a$, as $Q_0$ is.
\end{proof}

The Hodge cocharacters of the points of $C$ and their conjugates by automorphisms of $\C$ are cocharacters of $H_\C$ with weights $0$ and $1$ on $V$. For such a cocharacter $\mu$ write $d\mu(1)=m_Z+\sum_vm_v+m_{G'}$ along $\Lie H_\C=\Lie Z_\C\oplus\bigoplus_v\Lie G_v\oplus\Lie G'_\C$, and call a factor $v$ \emph{active} for $\mu$ if $m_v\ne0$.

\begin{lemma}\label{lem:active}
Let $\mu$ be a cocharacter of $H_\C$ with weights $0$ and $1$ on $V$, and $a$ a constituent.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item At most one factor of $J_a$ is active for $\mu$.
\item\label{it:active-two} If $v\in J_a$ is active, then $m_v$ has exactly two eigenvalues on $R_{a,v}$, which differ by $1$, and $d\mu(1)$ acts on $R_a\otimes U_a$ as $m_v$ on the tensor factor $R_{a,v}$ plus a scalar.
\item If no factor of $J_a$ is active, then $d\mu(1)$ acts on $R_a\otimes U_a$ as $1\otimes n_a$ for some $n_a\in\End(U_a)$.
\item\label{it:active-ad} For each simple factor $H'$ of $H^{\rm der}_\C$, $\operatorname{Ad}\mu(e^z)$, $z\in\C$, preserves $\Lie H'\subset\End(V)$ and acts on it as $\exp(z\operatorname{ad}m')$, where $m'$ is the component of $d\mu(1)$ in $\Lie H'$; the eigenvalues of $\operatorname{ad}m'$ on $\Lie H'$ lie in $\{-1,0,1\}$.
\item\label{it:active-irr} Let $\mathcal R\subset V$ be an irreducible representation of $H$, and write $\mathcal R=\bigotimes_{w\in I}\mathcal R_w$ as a representation of the simply connected cover of $H^{\rm der}_\C$, with $I$ the set of the simple factors $H_w$ of $H^{\rm der}_\C$ that act nontrivially and $\mathcal R_w$ an irreducible representation of the simply connected cover of $H_w$; let $m_w$ be the component of $d\mu(1)$ in $\Lie H_w$. Then $m_w\ne0$ for at most one $w\in I$; for such a $w$, $m_w$ is semisimple, with exactly two eigenvalues on $\mathcal R_w$, which differ by $1$, and $d\mu(1)$ acts on $\mathcal R$ as $m_w$ on the tensor factor $\mathcal R_w$ plus a scalar.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:active-irr} The element $m=d\mu(1)$ is semisimple, with eigenvalues in $\{0,1\}$, and its commuting components are semisimple. The identity component of the center of $H$ acts on $\mathcal R$ by scalars, by Schur's lemma, so $d\mu(1)$ acts on $\mathcal R$ as a scalar $e$ plus the sum of the $m_w$, $w\in I$, each acting on its tensor factor, and its eigenvalues there are the sums $e+\sum_{w\in I}e_w$ with $e_w$ an eigenvalue of $m_w$ on $\mathcal R_w$. If $m_w\ne0$, it has at least two eigenvalues on $\mathcal R_w$, as $\Lie H_w$ acts faithfully on $\mathcal R_w$ and $m_w$ is trace-free. Two $w\in I$ with $m_w\ne0$, or three eigenvalues of one $m_w$, give at least three distinct sums, but the eigenvalues of $d\mu(1)$ lie in $\{0,1\}$; so the two eigenvalues of $m_w$ differ by $1$.

(i)--(iii) As $H=Z\,G\,G'$ is reductive, $R_a\otimes U_a$ is a direct sum of irreducible representations $\mathcal R$ of $H$, each of the form $R_a\otimes U'$ with $U'\subset U_a$, as it is stable under $G$. The $G_v$ are among the simple factors of $H^{\rm der}_\C$, and each $v\in J_a$ lies in the set $I$ of \labelcref{it:active-irr} for $\mathcal R$, with $\mathcal R_v=R_{a,v}$ and $m_w=m_v$ for $w=v$. So \labelcref{it:active-irr} gives (i). If $v\in J_a$ is active, with eigenvalues $e_v$ and $e_v+1$ on $R_{a,v}$, it shows that $d\mu(1)$ acts on each $\mathcal R$ as $m_v$ on the tensor factor $R_{a,v}$ plus a scalar, which is $-e_v$, as the eigenvalues lie in $\{0,1\}$; this gives (ii). In case (iii) every $m_v$, $v\in J_a$, vanishes on $R_{a,v}$, the other $G_v$ act trivially on $R_a\otimes U_a$, and $m_Z+m_{G'}$ acts through $U_a$.

\labelcref{it:active-ad} The connected group $H$ permutes the finitely many simple factors of $H^{\rm der}_\C$ by conjugation, so it fixes each of them, and $\operatorname{Ad}\mu(e^z)=\exp(z\operatorname{ad}d\mu(1))$ preserves $\Lie H'$. There $\operatorname{ad}d\mu(1)$ is $\operatorname{ad}m'$, as the other components of $d\mu(1)$ commute with $\Lie H'$. The eigenvalues of $\operatorname{ad}d\mu(1)$ on $\End(V)$ are differences of those of $d\mu(1)$ on $V$, which lie in $\{0,1\}$.
\end{proof}

\subsection{Codimension two}\label{sec:codim}
We regard points of the compact dual of $\cA_g$ as Lagrangian subspaces $F\subset V$, the Hodge filtration $F_t$ of a point $t$ being one, as in \cref{sec:pairs}; the frame along $C$ is the one given by the component $\tilde C$ of \cref{sec:product} through a point over $t_0$. In this frame $F_{t_0}$ lies in $W=\check X_1\times\{\tilde x_2\}$ of \eqref{eq:W}, and $W=G(\C)F_{t_0}$, as $G(\C)$ acts transitively on $\check X_1$ and trivially on $\check X_2$. For a class $M$ put
\[
Z_M=\{F\in W:MF\subset F\},
\]
a closed subvariety of $W$.

\begin{lemma}\label{lem:codim}
If $M$ is rigid, then $\dim Z_M\le n_1-2$.
\end{lemma}

\begin{proof}
Let $\Pi$ be the set of factors active for the Hodge cocharacter $\mu_0$ of $t_0$, with weights $0$ and $1$ on $V$, and $m_v$ the components of $d\mu_0(1)$ as above. By \cref{lem:active}\labelcref{it:active-ad}, $\operatorname{Ad}\mu_0$ preserves $\Lie G_v\subset\End(V)$, where it acts through $\operatorname{ad}m_v$, whose eigenvalues lie in $\{-1,0,1\}$. Let $F_{t_0}$ be the eigenspace of $d\mu_0(1)$ for the eigenvalue $e$. An element of $\Lie G_\C$ preserves $F_{t_0}$ exactly when its component in the eigenspace of $\operatorname{ad}d\mu_0(1)$ for the eigenvalue $-1$ if $e=1$, or $1$ if $e=0$, vanishes; so the stabilizer of $F_{t_0}$ in $G_\C$ is a parabolic subgroup $\prod_vP_v$, with $P_v=G_v$ exactly when $v\notin\Pi$, and
\[
W=\prod_{v\in\Pi}W_v,\qquad W_v=G_v/P_v,\qquad d_v=\dim W_v\ge1.
\]
For $v\in\Pi$, conjugate $m_v$ into a Cartan subalgebra so that it is dominant. It pairs with every positive root to $0$ or $1$, and with the highest root, whose coefficients in the simple roots are all positive, to at most $1$; as $m_v\ne0$, it pairs with exactly one simple root to $1$. So $P_v$ is a maximal parabolic subgroup, $W_v$ has Picard group of rank one, the character group of the preimage of $P_v$ in the simply connected cover of $G_v$, and we let $L_v$ be its ample generator, pulled back to $W$. As the $W_v$ are rational homogeneous varieties, $\operatorname{Pic}W=\bigoplus_v\Z L_v$.

\emph{(1) $Z_M\cap hZ_M=\emptyset$ for $h$ in a nonempty Zariski-open subset of $G(\C)$.} By \cref{lem:unitary}\labelcref{it:unitary-gen} there is $h_1$ for which $M$ and $h_1Mh_1^{-1}$ generate an algebra containing $G(\C)$. As $h_1Z_M=\{F\in W:h_1Mh_1^{-1}F\subset F\}$, a point of $Z_M\cap h_1Z_M$ would be fixed by $G(\C)$, which is transitive on $W$, of dimension $n_1\ge2$. The set of $h$ with $Z_M\cap hZ_M\ne\emptyset$ is the projection to $G$ of a closed subset of $G\times W$, closed as $W$ is projective, and it misses $h_1$.

\emph{(2) A divisor in $Z_M$ is a fiber over a projective line.} By (1), $Z_M\ne W$. Suppose that $Z_M$ has an irreducible component $\Delta$ of dimension $n_1-1$; by (1), $\Delta\cap h\Delta=\emptyset$ for general $h$. For an irreducible curve $\Gamma\subset W$, a general translate $g\Gamma$ is not contained in $\Delta$, as the translates cover $W$; translation by the connected group $G(\C)$ preserves intersection numbers, so $\Delta\cdot\Gamma=\Delta\cdot g\Gamma\ge0$, and $\Delta$ is nef. So $\Delta\equiv\sum_va_vL_v$ with $a_v\ge0$. As $h\Delta\equiv\Delta$ is disjoint from $\Delta$, $\Delta^2\cdot\omega^{n_1-2}=0$ for the ample $\omega=\sum_vL_v$. Each term $a_va_wL_vL_w\omega^{n_1-2}$ of the expansion is nonnegative; for $v\ne w$, $L_vL_w\omega^{n_1-2}$ is positive, since it contains a positive multiple of $\prod_uL_u^{d_u}$, and $L_v^2\omega^{n_1-2}$ is positive exactly when $d_v\ge2$. As $\Delta\ne0$, exactly one $a_v$ is positive, and then $d_v=1$, $W_v\cong\mathbb P^1$ and $\Delta\equiv aL_v$. For $q\in W_v$ and an irreducible curve $\Gamma$ in $\{q\}\times W'$, $W'=\prod_{w\ne v}W_w$, we get $\Delta\cdot\Gamma=0$, so $\Gamma\subset\Delta$ or $\Gamma\cap\Delta=\emptyset$; any two points of $\{q\}\times W'$ lie on a connected union of such curves, so $\Delta$ contains $\{q\}\times W'$ or misses it. As $\Delta$ is irreducible of dimension $n_1-1=\dim W'$, $\Delta=\{p\}\times W'$ for one $p$, and $\dim W'\ge1$.

\emph{(3) $\{p\}\times W'\subset Z_M$ contradicts rigidity.} Let $G''=\prod_{w\ne v}G_w$; it fixes the $v$-coordinate and acts transitively on $W'$. Fix $F\in\{p\}\times W'$, so that $gF\in Z_M$ for every $g\in G''(\C)$. Each $R_a\otimes U_a$ is preserved by $\mu_0$, so $F_{t_0}=\bigoplus_aF_{t_0}\cap(R_a\otimes U_a)$, and the same holds for its $G(\C)$-translate $F$. The spaces $R_a\otimes U_a$ are orthogonal for $Q_0$ (\cref{lem:unitary}\labelcref{it:unitary-schur}), so the orthogonal projection $\pi_F$ onto $F$ is the sum of its restrictions $\pi_{F,a}$ to them. As $M$ preserves $F$ and is stable under ${}^*$, it preserves $F^\perp$, and $\pi_F\in D$. For $g\in G''_u$, $g\pi_Fg^{-1}=\pi_{gF}\in D$.

We use \cref{lem:active} for $\mu_0$. If the active factor of a constituent $a$ is $w$, then $F_{t_0}\cap(R_a\otimes U_a)$ is the tensor product of an eigenspace of $m_w$ in $R_{a,w}$ with the other tensor factors, so $F\cap(R_a\otimes U_a)=A_a\otimes R'_a\otimes U_a$, where $R_a=R_{a,w}\otimes R'_a$ and $A_a\subset R_{a,w}$ depends only on the $w$-coordinate of $F$. If $a$ has no active factor, then $F\cap(R_a\otimes U_a)=R_a\otimes U'_a$ for a subspace $U'_a\subset U_a$, the same for all $F\in W$. By \cref{lem:unitary}\labelcref{it:unitary-schur}, the restriction of $Q_0$ to $R_a\otimes U_a$ is a tensor product of forms on the $R_{a,x}$ and on $U_a$, so $\pi_{F,a}=\pi_{A_a}\otimes1$ or $1\otimes\pi_{U'_a}$.

For $g\in G''_u$ put $X_g=\pi_F-g\pi_Fg^{-1}\in D$, and let $X$ be the span of the $X_g$. Then $kX_gk^{-1}=X_{kg}-X_k$, so $X$ is stable under $G''_u$, hence under $G''(\C)$. Each $X_g$ vanishes on the constituents without an active factor and on those whose active factor is $v$, as $G''$ fixes the $v$-coordinate. On the other constituents $G_v$ acts trivially: their active factor is not $v$, and $v\in\Pi$ is active, so $v\notin J_a$ by \cref{lem:active}(i). So $X$ commutes with $G_v(\C)$ and is stable under $G''(\C)$, hence $hXh^{-1}=X\subset D$ for all $h\in G(\C)$. By rigidity, $X\subset D_0\subset\End_G(V)$.

As $\dim W'\ge1$ there is $w\in\Pi$ with $w\ne v$, and a constituent $a$ with $w\in J_a$, as $V$ is a faithful representation of $G$; $w$ is the active factor of $a$. For $g\in G_{w,u}$, $X_g$ acts on $R_a\otimes U_a$ as $(\pi_{A_a}-\pi_{gA_a})\otimes1$, and it commutes with $G_w$; by Schur's lemma $\pi_{A_a}-\pi_{gA_a}$ is a scalar, of trace $0$, so it vanishes: $gA_a=A_a$ for $g\in G_{w,u}$, hence for $g\in G_w(\C)$, and $A_a$ is $0$ or $R_{a,w}$. But $A_a$ is a translate of an eigenspace of $m_w$, a proper nonzero subspace by \cref{lem:active}\labelcref{it:active-two}. This contradiction shows that $Z_M$ has no component of dimension $n_1-1$.
\end{proof}

\begin{corollary}\label{cor:codim}
If $M$ is rigid, every point $t$ of class $M$ at which $C$ is smooth has $\dim\langle t\rangle\le\dim S-2$.
\end{corollary}

\begin{proof}
Let $\tau\in\tilde C$ lie over $t$. In the frame of $\tau$, $\End^0(A_t)\otimes\C$ is $gMg^{-1}$ for some $g\in G(\C)$, and it preserves $F_\tau$, so $F_\tau\in gZ_M=\{F\in W:gMg^{-1}F\subset F\}$. The Mumford--Tate group of $A_t$ commutes with $\End^0(A_t)$, so its orbit $O_\tau$ through $F_\tau$ consists of subspaces preserved by $gMg^{-1}$, and the domain of $\langle t\rangle$ through $\tau$ is open in $O_\tau$, of dimension $\dim\langle t\rangle$ (\cref{sec:pairs}). The Mumford--Tate group of $A_t$ lies in $H$ and maps onto $H_2$, as $x_2$ is Hodge generic in $S_2$, so the projection $O_\tau\to\check X_2$ is equivariant and surjective, with fibers of dimension $\dim\langle t\rangle-n_2$ (\cref{sec:pairs}). Its fiber over $\tilde x_2$ lies in $W$, hence in $gZ_M$. By \cref{lem:codim}, $\dim\langle t\rangle-n_2\le n_1-2$.
\end{proof}

\subsection{The constant part}\label{sec:constant}
The proof of \cref{prop:rigid-heights} uses the polarization to make adjoints of integral endomorphisms integral, and it uses that the class reaches every summand of $V$ on which the monodromy is trivial. We arrange both before choosing anything else. Let $V_{\rm fix}=V^G$, the trivial constituent, and $V_{\rm mov}$ the sum of the other $R_a\otimes U_a$; both are defined over $\Q$ and stable under $H$. They are orthogonal for $\psi$, which is $G$-invariant, as $V_{\rm mov}$ has no $G$-invariant quotient. As the monodromy of $C$ lies in $G$, $V_{\rm fix}$ is its fixed part, so by the theorem of the fixed part it is a constant sub-variation of Hodge structure. Let $E\subset\End(V_\Q)$ be the commutant of $H$, the endomorphism algebra of the generic fiber; it lies in $\End^0(A_t)$ for every $t\in C$, in the flat frame. We say that $M$ is \emph{linked} if $MV_{\rm mov}=V$.

\begin{lemma}\label{lem:linked}
Let $M$ be a class that occurs on $C$. Let $V_{\rm link}=MV_{\rm mov}\cap V_{\rm fix}$, $V_{\rm unl}$ its orthogonal for $\psi$ in $V_{\rm fix}$, and $V'=V_{\rm mov}\oplus V_{\rm link}$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:linked-rat} $V_{\rm link}$ and $V_{\rm unl}$ are defined over $\Q$ and stable under $H$, and do not depend on the point of class $M$ used to represent $M$. The projection $e'$ onto $V'$ along $V_{\rm unl}$ lies in $E$ and in the center of $M$.
\item\label{it:linked-rigid} Write $M=M'\times M''$ with $M'=e'M$. Then $M$ is rigid if and only if $M'$ is rigid for the action of $G$ on $V'$, and $M'V_{\rm mov}=V'$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:linked-rat} Let $t$ be a point of class $M$, and $\mathfrak M_t\subset\End(V_\Q)$ the transport of $\End^0(A_t)$ along a path in $C$, so that $\mathfrak M_t\otimes\C=gMg^{-1}$ with $g\in G(\C)$. Then $N_t=\mathfrak M_tV_{\rm mov}$ is defined over $\Q$. As $g$ preserves $V_{\rm mov}$ and fixes $V_{\rm fix}$ pointwise, $N_t\otimes\C=g(MV_{\rm mov})$ and $N_t\otimes\C\cap V_{\rm fix}=V_{\rm link}$, which is therefore defined over $\Q$ and independent of $t$ and of the path. It is stable under $h_t$, as $\mathfrak M_t$ commutes with $h_t$ and $V_{\rm mov}$, $V_{\rm fix}$ are $H$-stable; as the Hodge structure on $V_{\rm fix}$ is constant, $V_{\rm link}$ is a constant sub-Hodge structure, hence stable under the Mumford--Tate group $H$ of a Hodge-generic point, and so is its orthogonal $V_{\rm unl}$ in the polarized $V_{\rm fix}$. As $V_{\rm fix}=V_{\rm link}\oplus V_{\rm unl}$, $e'$ commutes with $H$ and lies in $E\subset M$. As $MV_{\rm mov}\supset V_{\rm mov}$, $MV_{\rm mov}=V'$, which is $M$-stable; $M$ is stable under the adjoint for $\psi$, the Rosati involution, so the orthogonal $V_{\rm unl}$ of $V'$ is $M$-stable too, and $e'$ commutes with $M$.

\labelcref{it:linked-rigid} As $e'$ is a central idempotent of $M$, $D=D'\times D''$ with $D'=e'De'$ the commutant of $M'$ in $\End(V')$ and $D''$ that of $M''$ in $\End(V_{\rm unl})$. As $G$ acts trivially on $V_{\rm unl}$, $D''\subset\End_G(V)$, so for $h\in G(\C)$
\[
D\cap hDh^{-1}=(D'\cap hD'h^{-1})\times D'',\qquad D_0=(D'\cap\End_G(V'))\times D''.
\]
So the two rigidity conditions agree. The last assertion was shown in \labelcref{it:linked-rat}.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:principal}
Let $M$ be a rigid class that occurs on $C$. After replacing $C$ by a finite cover, there are an abelian scheme $A''$ over $C$ with a principal polarization and a quasi-isogeny from $A''$ to an abelian subscheme of $A$ that identifies $H_1(A''_t,\Q)$ with $V'_\Q$ for every $t$, compatibly with the Hodge structures and the polarization forms. The classifying map of $A''$ sends $C$ to a curve $C''$ in a special subvariety $S''$ of some $\cA_{g''}$, contained in no proper special subvariety of $S''$, with connected monodromy group $G$ acting on $V'$, $\dim S''_1=n_1$, and the points of $C$ of class $M$ map to points of $C''$ of class $M'$, which is rigid and linked.
\end{lemma}

\begin{proof}
After a finite \'etale cover of the smooth locus of $C$, the endomorphisms of the generic fiber extend to $A$, and the image of a positive multiple of $e'$ is an abelian subscheme $A'$ with $H_1(A'_t,\Q)=V'_\Q$. The restriction $\lambda'$ of the polarization is a polarization of $A'$, and $\ker\lambda'$ is a finite \'etale group scheme over $C$, with the nondegenerate alternating pairing $e^{\lambda'}$. After a further finite \'etale cover it is constant, isomorphic to $\bigoplus_i(\Z/d_i)^2$ with the standard symplectic pairing, and has a Lagrangian subgroup $K$, of order $|\ker\lambda'|^{1/2}$. Then $\lambda'=\pi^\vee\lambda''\pi$ for the quotient $\pi\colon A'\to A''=A'/K$ and a polarization $\lambda''$ of $A''$ of degree $|\ker\lambda'|/|K|^2=1$ \cite[\S23]{Mum70}; these $\lambda''_t$ form a homomorphism over $C$, induced on $A''/A''[m^2]\cong A''$ by $\theta\lambda'\pi'=\lambda''[m^2]$, where $m$ is the exponent of $K$ and $\pi'\colon A''\to A'$ and $\theta\colon A'^\vee\to A''^\vee$ are the isogenies over $C$ with $\pi'\pi=[m]$ and $\theta\pi^\vee=[m]$, which exist as $K$ is finite \'etale. The isogeny $\pi$ identifies the rational homology of $A'$ and $A''$ with their Hodge structures, the endomorphism algebras $\End^0(A'_t)$ and $\End^0(A''_t)$, and their Rosati involutions, as $\lambda'=\pi^\vee\lambda''\pi$.

The generic Mumford--Tate group of $V'$ is the image $H'$ of $H$, so $C''$ is Hodge generic in the special subvariety $S''$ attached to $H'$. The group $G$ acts faithfully on $V_{\rm mov}\subset V'$, as it acts faithfully on $V$ and trivially on $V_{\rm fix}$, so it is the connected monodromy group of $V'$. The Hodge filtration $F$ of $V$ is $(F\cap V_{\rm mov})\oplus(F\cap V_{\rm fix})$, as $V_{\rm mov}$ and $V_{\rm fix}$ are stable under $H$, hence sub-Hodge structures, and that of $V'$ is $F\cap V'=(F\cap V_{\rm mov})\oplus(F\cap V_{\rm link})$. As $G$ is trivial on $V_{\rm fix}$ and preserves $V_{\rm mov}$, an element of $G(\C)$ fixes $F$, or $F\cap V'$, exactly when it fixes $F\cap V_{\rm mov}$; so the orbit of the Hodge filtration under $G(\C)$ has the same dimension $n_1$ for $V'$ as for $V$. A point of $C$ of class $M$ maps to a point of class $e'M=M'$, which is rigid and linked by \cref{lem:linked}.
\end{proof}

From now on, until \cref{sec:rigid-proof} returns to the original curve, we replace $S$, $C$ and $M$ by $S''$, $C''$ and $M'$, and so assume, besides the hypotheses of \cref{thm:rigid}, that $M$ is rigid and linked.

\section{The height bound and the local equations}\label{sec:local}

This section states the height bound (\cref{prop:rigid-heights}), fixes the data of its proof, and writes, at each place where a point of class $M$ is close to $t_0$, the system of equations that the point satisfies (\cref{prop:rigid-systems}).

\subsection{The height bound}\label{sec:rigid-heights}

\Cref{prop:rigid-heights} bounds heights for a rigid and linked class, centered at a point of the class whose image is special in no moving factor; \cref{sec:rigid-proof} deduces \cref{thm:rigid-heights} from it through \cref{lem:principal}. We call the $\Q$-simple factors of the adjoint group of $G$ the \emph{moving factors}; they are the $\Q$-simple factors $w$ of $H^{\rm ad}$, as in \cref{thm:cmh}, on whose Shimura variety $S_w$ the image of $C$ is not a point.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:rigid-heights}
Let $M$ be a rigid and linked class, let $K$ be a number field over which $C$ and its abelian scheme are defined, $h$ a height on the smooth projective model $\bar C$ of the normalization of $C$ attached to a divisor of positive degree, and $t_0\in C(K)$ a point of class $M$ whose image in $S_w$ is not special for any moving factor $w$. There are $c,\kappa>0$ such that every point $\bar t$ of $\bar C(\Qbar)$ over a point $t$ of class $M$ satisfies
\[
h(\bar t)\le c\,[K(t):K]^{\kappa}.
\]
\end{proposition}

We prove \cref{prop:rigid-heights} by the method of \cite[\S\S3--6]{JasAg}, centered at $t_0$. At each place where a point of class $M$ is close to $t_0$ we write a system of equations of fixed form in the coordinates of the point and the matrices of its endomorphisms, which holds at the point (\cref{sec:rigid-local}), and we show that no system vanishes identically on a branch through the point of an algebraic subvariety (\cref{sec:rigid-branches}). The interpolation theorem of \cite{OpenAIA2} then bounds the height (\cref{sec:rigid-height-proof}). \Cref{sec:rigid-setup} fixes the data.

\subsection{Set-up}\label{sec:rigid-setup}

Let $g$ be the relative dimension of $A$ over $C$, so that $n=\dim V=2g$, and let $t_0$ and $K$ be as in \cref{prop:rigid-heights}. If $K\subset K'$, then $[K'(t):K']\le[K(t):K]$, so we may enlarge $K$ finitely often.

\emph{Levels.} For $N\ge3$ let $\cA_{g,N}$ be the moduli scheme of principally polarized abelian schemes of relative dimension $g$ with a full symplectic level-$N$ structure, which is smooth and quasi-projective over $\Z[1/N]$ \cite[\S3.2]{JasAg}. Fix primes $\ell_1\ne\ell_2$, both at least $3$, and put $N=\ell_1\ell_2$. After enlarging $K$, let $S_0$ be the normalization of a geometrically irreducible component of the preimage of $C$ in $\cA_{g,N}\otimes K$ that contains a point over $t_0$, with its abelian scheme, and write $t_0$ also for a point of $S_0(K)$ over $t_0$. As $S_0$ maps to $\cA_{g,\ell_1}$ and to $\cA_{g,\ell_2}$, it has an integral model at every residue characteristic. We enlarge $K$ so that the endomorphisms of $A_{t_0}$ are defined over it. Let $S\to S_0$ be a connected finite \'etale cover, geometrically irreducible over $K$, and $s_0\in S(K)$ a point over $t_0$; what follows holds for every such cover, and \cref{sec:residual} chooses one, depending only on $C$, $M$ and $t_0$ (\cref{prop:rigid-paired}). From here to the end of \cref{sec:proof-heights}, $S$ denotes this cover, not the special subvariety, which returns in \cref{sec:rigid-proof}. A point $s$ of $S$ over $t\in S_0$ has $A_s=A_t$, and $[K(s):K]\le\deg(S/S_0)\,[K(t):K]$.

\emph{Comparison.} Let $\mathcal H=H_1^{\rm dR}(A/S)$, with its Gauss--Manin connection and polarization form, and $\mathcal H_{s_0}=H_1^{\rm dR}(A_{t_0}/K)$. Over $S(\C)$ the comparison with Betti homology is horizontal and compatible with endomorphisms and polarization forms; at $s_0$ it identifies $\mathcal H_{s_0}\otimes_K\C$ with $V$. We use it to view $\End(\mathcal H_{s_0})$ as a $K$-form of $\End(V)$, so that $G(\C)$, $M$, $D$, $D_0$ and $\End_G(V)$ lie in $\End(\mathcal H_{s_0})\otimes_K\C$, and horizontal transport of $\mathcal H$ along a path in $S(\C)$ is the transport of Betti homology.

\begin{lemma}\label{lem:rigid-monodromy}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:mono-S} The monodromy group of $H_1(A_s,\Q)$ on $S(\C)$ at $s_0$ has finite index in the monodromy group of the abelian scheme over $C$ at $t_0$, and it is a Zariski-dense subgroup of $G$. For $\tau\in\Hom(K,\Qbar)$, the monodromy group of the conjugate abelian scheme on $S^\tau(\C)$ at $s_0^\tau$ has finite index in that of the abelian scheme over the conjugate curve $C^\tau$ at $t_0^\tau$.
\item\label{it:mono-W} Let $W^\circ$ be a smooth connected complex variety, $\varpi\colon W^\circ\to S$ a nonconstant morphism, $w\in W^\circ$ and $\gamma$ a path in $S(\C)$ from $\varpi(w)$ to $s_0$. The image of $\pi_1(W^\circ,w)$ in $\pi_1(S(\C),\varpi(w))$ has finite index, and transport along $\gamma$ carries the monodromy group of $\varpi^*\mathcal H$ at $w$ to a subgroup of $G(\C)$ that is Zariski dense in $G$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:mono-S} The map from $S$ to the normalization $C^\nu$ of $C$ is finite and surjective, so the image of $\pi_1(S(\C),s_0)$ in $\pi_1(C^\nu(\C),t_0)$ has finite index, as one sees over the dense open subset of $C^\nu$ over which the map is \'etale. So the monodromy group of $S$ at $s_0$ has finite index in that of the abelian scheme over $C$, which is Zariski dense in the connected group $G$ (\cref{sec:unitary}); hence it is Zariski dense in $G$. The same argument applies to the finite surjective map from $S^\tau$ to the normalization of $C^\tau$.

\labelcref{it:mono-W} Let $\Gamma\subset W^\circ$ be an irreducible curve on which $\varpi$ is nonconstant, and $\tilde\Gamma^\circ$ a dense open subset of its normalization that is finite \'etale over a dense open subset $S'$ of $S$, and $w'\in\tilde\Gamma^\circ$. The image of $\pi_1(\tilde\Gamma^\circ,w')$ in $\pi_1(S'(\C),\varpi(w'))$ has finite index, and $\pi_1(S'(\C),\varpi(w'))$ maps onto $\pi_1(S(\C),\varpi(w'))$; as the map from $\tilde\Gamma^\circ$ to $S$ factors through $W^\circ$, the image of $\pi_1(W^\circ,w')$ in $\pi_1(S(\C),\varpi(w'))$ has finite index. Transport along a path in $W^\circ$ from $w$ to $w'$ and along its image gives the first assertion. So transport along $\gamma$ carries the monodromy group of $\varpi^*\mathcal H$ at $w$ to a subgroup of finite index of the monodromy group of $S$ at $s_0$, which is Zariski dense in $G$ by \labelcref{it:mono-S}; as $G$ is connected, so is the subgroup.
\end{proof}

\begin{lemma}\label{lem:transport-class}
Let $s$ be a point of $S$, or of $S_0$, over a point of $C$ of class $M$, $\gamma$ a path in $S(\C)$ from $s$ to $s_0$, or in $S_0(\C)$ from $s$ to $t_0$, and $T_\gamma\colon H_1(A_s,\Q)\to V_\Q$ the transport along $\gamma$. Then $T_\gamma(\End^0(A_s)\otimes\C)T_\gamma^{-1}=gMg^{-1}$ for some $g\in G(\C)$.
\end{lemma}

\begin{proof}
Transport along $\gamma$ is transport along its image in $C$, which carries $\End^0(A_s)\otimes\C$ to a member of the endomorphism class of the image of $s$ (\cref{sec:intro-rigid}). That class is $M$, whose members are the $gMg^{-1}$, $g\in G(\C)$.
\end{proof}

\emph{Coordinates and transport.} On $S$ fix a rational function $x$ with a simple zero at $s_0$, an affine open $S^\circ\ni s_0$ on which $x$ is regular, with coordinates $u=(u_j)_j$, and a frame of $\mathcal H$ that is symplectic, regular and invertible on $S^\circ$. Let $T(a)$ be the matrix in this frame of the horizontal transport of $\mathcal H$ to $s_0$ from the point of the branch at $s_0$ where $x=a$, a symplectic matrix, and $f_\nu(a)$ the expansion of $u_\nu$ on that branch. For a matrix $X$ put $Y(a)X=T(a)XT(a)^{-1}$, the transport of endomorphisms. We do the same for each conjugate $S^\tau$, $\tau\in\Hom(K,\Qbar)$, conjugating all choices; the germs we use are $T$, $T^{-1}$ and the $f_\nu$, and their conjugates. The frame at $s_0$ is a basis of $\mathcal H_{s_0}$, so that $\End(\mathcal H_{s_0})=M_n(K)$. We omit the finitely many points of $S$ outside $S^\circ$ and the zeros of $x$, which do not affect \cref{prop:rigid-heights}. For a point $s$ of $S$ over a point of class $M$ let $a=x(s)$, so that $a\ne0$, and let $L$ be the field generated over $K(s)$ by the endomorphisms of $A_s$.

\emph{Bases of endomorphisms.} Let $m=\dim M$ and $B_1,\dots,B_m$ a $\Z$-basis of $\End(A_{t_0})$. For a point $s$ over a point of class $M$, $\End^0(A_s)$ has dimension $m$, and $P_1,\dots,P_m\in\End(A_s)$ denotes a basis of $\End^0(A_s)$; the equations below hold for every such basis, and for the heights we take the $P_j$ of norm $q(P_j)=\Tr(P_jP_j^\dagger)$ at most polynomial in the degree and the height of $s$ \cite[Prop.~6.3(iii)]{JasAg}, where $\dagger$ is the Rosati involution and the trace is taken on $H_1$. We write $\mathbf P$ for the list of the $n^2m$ entries of the matrices of the $P_j$ in the frame at $s$, and for $\rho\in\Hom(L,\Qbar)$ we put $P_j'=\rho(P_j)$ and $B_i'=\rho(B_i)$. The $B_i$ and the $P_j$ span the whole algebras $\End^0(A_{t_0})$ and $\End^0(A_s)$, while the bases of \cite{JasAg} span their Rosati-symmetric elements, with which the toric and floor systems can vanish identically (\cref{sec:intro-proof}).

\begin{lemma}\label{lem:flat-sections}
Let $\mathcal E$ and $\mathcal E'$ be vector bundles with connections on $S$, defined over $K$, with regular singularities, and $\Sigma_{\mathcal E,\mathcal E'}$ the $K$-space of the values at $s_0$ of the horizontal sections of $\Hom(\mathcal E,\mathcal E')$ over $S$. Then $\Sigma_{\mathcal E,\mathcal E'}\otimes_K\C$ is the space of the $y\in\Hom(\mathcal E_{s_0},\mathcal E'_{s_0})\otimes_K\C$ with $\mu'y=y\mu$ for every loop at $s_0$ in $S(\C)$, where $\mu$ and $\mu'$ are its monodromies on the fibers of $\mathcal E$ and $\mathcal E'$ at $s_0$.
\end{lemma}

\begin{proof}
The kernel of the connection on the global sections of $\Hom(\mathcal E,\mathcal E')$ commutes with the extension of scalars from $K$ to $\C$, and a horizontal section is determined by its value at $s_0$. A horizontal analytic section of $\Hom(\mathcal E,\mathcal E')$ over $S(\C)$ is a morphism of analytic connections from $\mathcal E$ to $\mathcal E'$, and analytification is fully faithful on connections with regular singularities \cite[II, Thm.~5.9]{Del70}; so it is algebraic. The values at $s_0$ of the horizontal analytic sections are the $y$ that transport along every loop at $s_0$ fixes, that is, those with $\mu'y\mu^{-1}=y$.
\end{proof}

\emph{Horizontal sections.} Let $\Sigma$ be the $K$-space of horizontal sections of $\End(\mathcal H)$ over $S$, $\Sigma_0\subset\End(\mathcal H_{s_0})$ the space of their values at $s_0$, $D^{\rm dR}$ the commutant of $\End(A_{t_0})$ in $\End(\mathcal H_{s_0})$, and $D_0^{\rm dR}=D^{\rm dR}\cap\Sigma_0$. Let $\langle G\rangle\subset\End(V)$ be the span of $G(\C)$.

\begin{lemma}\label{lem:floor}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:floor-forms} In $\End(V)$, $\Sigma_0\otimes_K\C=\End_G(V)$, $D^{\rm dR}\otimes_K\C=D$ and $D_0^{\rm dR}\otimes_K\C=D_0$, and the commutant of $\Sigma_0$ is a $K$-form of $\langle G\rangle$.
\item\label{it:floor-commute} Let $s\in S(\Qbar)$ lie over a point of class $M$, $F$ a number field containing $L$, and $v$ a place of $F$, archimedean or finite, such that $s$ lies, in the $v$-adic topology, in a disk about $s_0$ in the coordinate $x$ on which the germs converge. Then $T(a)\delta(s)T(a)^{-1}=\delta(s_0)$ in $M_n(F_v)$ for every $\delta\in\Sigma$, and every element of $D_0^{\rm dR}$ commutes in $\End(\mathcal H_{s_0})\otimes_KF_v$ with $Y(a)e$ for every $e\in\End(A_s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:floor-forms} The Gauss--Manin connection has regular singularities \cite[II, Thm.~7.9]{Del70}, so by \cref{lem:flat-sections}, with $\mathcal E=\mathcal E'=\mathcal H$, $\Sigma_0\otimes_K\C$ is the set of elements of $\End(V)$ that commute with the monodromy group of $S$, which is Zariski dense in $G$ by \cref{lem:rigid-monodromy}; so $\Sigma_0\otimes_K\C=\End_G(V)$. Commutants and intersections of $K$-subspaces commute with the extension of scalars, so $D^{\rm dR}\otimes_K\C$ is the commutant $D$ of $M$, $D_0^{\rm dR}\otimes_K\C=D\cap\End_G(V)=D_0$, and the commutant of $\Sigma_0$ is a $K$-form of the commutant of $\End_G(V)$, which is $\langle G\rangle$ by the double commutant theorem, as $V$ is a semisimple representation of $G$.

\labelcref{it:floor-commute} Let $\delta\in\Sigma$, and let $\Delta(x)$ be the matrix of $\delta$ in the frame along the branch at $s_0$, a power series with coefficients in $K$, as the entries of $\delta$ are regular functions on $S^\circ$. As $\delta$ is horizontal, $T(x)\Delta(x)T(x)^{-1}$ has derivative $0$, so it equals $\delta(s_0)$ as a power series. At $v$ the series converge at $a$, and $T(a)\delta(s)T(a)^{-1}=\delta(s_0)$ in $M_n(F_v)$. Now let $d=\delta(s_0)$ lie in $D_0^{\rm dR}$. It remains to see that $\delta(s)$ commutes with every $e\in\End(A_s)$; this is an identity between matrices with entries in $F$, so we may check it in $\C$. Let $\gamma$ be a path in $S(\C)$ from $s$ to $s_0$. Transport along $\gamma$ carries $\delta(s)$ to $d$ and, by \cref{lem:transport-class}, $\End^0(A_s)\otimes\C$ to $gMg^{-1}$ for some $g\in G(\C)$. By \labelcref{it:floor-forms}, $d\in D_0$, so $d$ commutes with $G(\C)$ and with $M$, hence with $gMg^{-1}$. Transporting back, $\delta(s)$ commutes with $\End^0(A_s)\otimes\C$. So $Y(a)e=T(a)eT(a)^{-1}$ commutes with $T(a)\delta(s)T(a)^{-1}=d$.
\end{proof}

\emph{Conjugate groups.} For $a,b\ge0$ let $\mathcal H^{a,b}=\mathcal H^{\otimes a}\otimes(\mathcal H^\vee)^{\otimes b}$, with the induced connection, and let $G^{\rm dR}\subset\GL(\mathcal H_{s_0})$ be the algebraic subgroup over $K$ fixing the values at $s_0$ of the horizontal sections of all the $\mathcal H^{a,b}$ over $S$. For $\tau\in\Hom(K,\Qbar)$ we identify $\mathcal H^\tau_{s_0^\tau}\otimes\C$ with $\C^n$ by the conjugate frame, and let $G^\tau\subset\GL_n(\C)$ be the base change to $\C$ of the conjugate of $G^{\rm dR}$ by $\tau$, defined in this frame by the conjugates of the equations of $G^{\rm dR}$ in the frame at $s_0$.

\begin{lemma}\label{lem:rigid-dR-group}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:dR-G} $G^{\rm dR}\otimes_K\C=G$ in $\GL(V)$.
\item\label{it:dR-conj} For $\tau\in\Hom(K,\Qbar)$, $G^\tau$ is connected, of dimension $\dim G$, and contains the monodromy group of $\mathcal H^\tau$ on $S^\tau(\C)$ at $s_0^\tau$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:dR-G} The polarization form identifies $\mathcal H$ with $\mathcal H^\vee=H^1_{\rm dR}(A/S)$ compatibly with the connections, so $\mathcal H^{a,b}\cong(\mathcal H^\vee)^{\otimes(a+b)}$, and by the K\"unneth formula $(\mathcal H^\vee)^{\otimes k}$ is a direct summand, with its connection, of the de Rham cohomology in degree $k$ of the $k$-fold fiber power of $A$ over $S$. So each $\mathcal H^{a,b}$ has regular singularities \cite[II, Thm.~7.9]{Del70}, and by \cref{lem:flat-sections}, with $\mathcal E=\mathcal O_S$ and $\mathcal E'=\mathcal H^{a,b}$, the values at $s_0$ of its horizontal sections over $S$ span, over $\C$, the elements of $V^{\otimes a}\otimes(V^\vee)^{\otimes b}$ fixed by the monodromy group of $S$, which are those fixed by $G$ (\cref{lem:rigid-monodromy}\labelcref{it:mono-S}). As $G$ is semisimple (\cref{sec:product}), it is the subgroup of $\GL(V)$ fixing these tensors for all $a$ and $b$ \cite[Prop.~3.1(c)]{Del82}.

\labelcref{it:dR-conj} Base change along $\tau$ carries $\mathcal H$, with its connection, to $\mathcal H^\tau$, and the horizontal sections of the $\mathcal H^{a,b}$ over $S$ bijectively to those over $S^\tau$; in the conjugate frame their values at $s_0^\tau$ are the conjugates of the values at $s_0$. So $G^\tau$ is the subgroup fixing the values at $s_0^\tau$ of the horizontal sections over $S^\tau$, and the monodromy group of $\mathcal H^\tau$ fixes them. By \labelcref{it:dR-G}, $G^{\rm dR}$ is geometrically connected of dimension $\dim G$, and so is its conjugate.
\end{proof}

\subsection{Local equations}\label{sec:rigid-local}

At each place where a point $s$ of $S$ over a point of class $M$ is close to $s_0$ we give a system of equations of fixed form in $a$ and $\mathbf P$, and for the paired system also in $R$ and the coordinates of the $P_j'$ (\cref{prop:rigid-systems}). At a place where $A_{t_0}$ does not have potentially good reduction, the system comes from the toric part, which cuts out a subspace preserved by the endomorphisms of $A_{t_0}$ and by the transported ones of $A_s$ (\cref{lem:rigid-torus}). Throughout, $s$, $a$, $L$, the $P_j$ and $\mathbf P$ are as in \cref{sec:rigid-setup}, and $c=\dim\End_{D_0}(V)$.

\emph{The finite set and the disks.} The chart data of a conjugate $S^\tau$ are a smooth affine model of its $S^\circ$ over the ring of integers of $K$ with finitely many primes inverted, with $s_0$ extending to a section along which $x$ is \'etale, and the morphism from the model to $\cA_{g,N}$. They also include the frame and its inverse, as bases of the de Rham homology of the abelian scheme on the model, the $B_i$, a basis of $\Sigma_0$ and, for each $\tau\in\Hom(K,\Qbar)$ and each morphism $\vartheta\colon S\to S_0^\tau$ of the list of \cref{sec:residual}, the morphism from the model of $S^\circ$ to $\cA_{g,N}$ given by the pullback by $\vartheta$ of the conjugate by $\tau$ of the abelian scheme over $S_0$, with its level structure. We take the model, after inverting finitely many more primes, to be the complement of a divisor \'etale over the base in a smooth proper model of the smooth projective completion of $S^\tau$. Let $\cS$ be a finite set of primes containing $\ell_1$, $\ell_2$, the primes at which $A_{t_0}$ has bad reduction, the primes inverted in these models and the primes below which the chart data of some conjugate are not integral. At a place $v$ over $p\notin\cS$ the \emph{residue disk} of $s_0$ is the set of points of $S$ that extend to integral points of the model with the same reduction as $s_0$. At each place $v$ let $\varrho_v$ be the minimum of $1$ and the common radius of convergence, in the coordinate $x$, of the germs and their conjugates. A \emph{disk about $s_0$ in the coordinate $x$}, of radius $r<\varrho_v$, is the set of points with coordinates $u=f(x)$, $|x|_v\le r$, the image of $\{|x|_v\le r\}$ under the inverse of $x$ near $s_0$. At each archimedean place, and at each place over $\cS$ where $A_{t_0}$ has potentially good reduction, we fix, for $\cS$ as finally enlarged in \cref{sec:residual}, a closed disk $\Delta_v$ about $s_0$ in the coordinate $x$, of radius at most $\varrho_v/2$. At a place over $p\in\cS$ we take it, after a fixed finite extension over which $A_{t_0}$ has good reduction, inside the set of points whose image in $\cA_{g,\ell_i}$, $\ell_i\ne p$, has the same reduction as $s_0$.

The next proposition is part of \cite[Prop.~4.1]{JasAg} and its proof, and the lemma is \cite[Lemma~4.2]{JasAg} together with two facts established in its proof. These proofs apply here: they use the chart data, the smooth moduli schemes $\cA_{g,N}$ and $\cA_{g,\ell_i}$ and toroidal compactifications of the latter, and not the monodromy.

\begin{proposition}\label{prop:rigid-comparison}
Let $v$ be a place of $L$ over $p\notin\cS$ with $s$ in the residue disk of $s_0$ and $|a|_v<p^{-1/(p-1)}$, or over $p\in\cS$ with $A_{t_0}$ potentially good at $v$ and $s\in\Delta_v$. Then the germs converge at $a$, and there are a finite extension $L'$ of $L_v$, over which $A_{t_0}$ and $A_s$ have good reduction with the same polarized special fiber $\bar A$, and an injective homomorphism of $\Q$-algebras $\iota\colon\End(\bar A)\otimes\Q\to\End(\mathcal H_{s_0})\otimes_KL'$ with
\[
\iota(\bar e)=e\ \ (e\in\End(A_{t_0})),\qquad\iota(\bar e)=Y(a)e\ \ (e\in\End(A_s)),\qquad\Tr\iota(y)=\Tr(y\mid V_{\ell'}\bar A),
\]
where the bars denote reductions and $\ell'\ne p$ is any prime. Here, with $k'$ the residue field of $L'$ and $H_1^{\rm cris}(X)$ the $W(k')$-dual of $H^1_{\rm cris}(X/W(k'))$ for a proper smooth $k'$-scheme $X$, $\iota(c)=\beta^{-1}H_1^{\rm cris}(c)\beta$, where $\beta\colon\mathcal H_{s_0}\otimes_KL'\to H_1^{\rm cris}(\bar A)\otimes L'$ is the transpose of the inverse of the Berthelot--Ogus isomorphism \cite[(2.4.2)]{BO83} for the abelian scheme over $\mathcal O_{L'}$ with generic fiber $A_{t_0}$.
\end{proposition}

\begin{lemma}\label{lem:rigid-torus}
Let $\mathfrak q$ be a finite place of $K$ at which $A_{t_0}$ does not have potentially good reduction. There are a closed disk $\Delta_{\mathfrak q}$ about $s_0$ in $S(\C_{\mathfrak q})$, in the coordinate $x$, contained in $S^\circ$ and of radius at most $\varrho_{\mathfrak q}/2$, and an integer $r$ with $1\le r\le g$, with the following property. For every point $s\in\Delta_{\mathfrak q}$ algebraic over $K$ there is a surjection $\zeta_s\colon H^1_{\rm dR}(A_s)\otimes\C_{\mathfrak q}\to\C_{\mathfrak q}^r$ such that
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item\label{it:torus-int} for every $e\in\End(A_s)$ there is $\mathsf M_e\in M_r(\Z)$ with $\zeta_s\circ e^*=\mathsf M_e^{\mathsf T}\circ\zeta_s$,
\item\label{it:torus-fil} $\zeta_s$ maps the invariant differentials $H^0(A_s,\Omega^1)\otimes\C_{\mathfrak q}$ onto $\C_{\mathfrak q}^r$,
\item\label{it:torus-transport} the annihilator $\Lambda_s\subset\mathcal H_s\otimes\C_{\mathfrak q}$ of $\ker\zeta_s$, of dimension $r$, satisfies $T(x(s))\Lambda_s=\Lambda_{s_0}$.
\end{enumerate}
\end{lemma}

By \labelcref{it:torus-int}, every $e\in\End(A_s)$ preserves $\Lambda_s$ and acts on it, in the basis dual to $\zeta_s$, by $\mathsf M_e$, so $\Tr(e\mid\Lambda_s)\in\Z$. By \labelcref{it:torus-fil}, $H^1_{\rm dR}(A_s)\otimes\C_{\mathfrak q}$ is the sum of $\ker\zeta_s$ and the invariant differentials, so
\begin{equation}\label{eq:toric-fil}
\Lambda_s\cap\operatorname{Ann}(\mathrm{Fil}^1)=0,
\end{equation}
where $\operatorname{Ann}(\mathrm{Fil}^1)\subset\mathcal H_s$ is the annihilator of $\mathrm{Fil}^1=H^0(A_s,\Omega^1)$.

\emph{Idempotents and constituents.} By \cref{lem:floor}\labelcref{it:floor-forms} the commutant of $\Sigma_0$ is a $K$-form of $\langle G\rangle=\bigoplus_a\End(R_a)\otimes1$. Over $\Qbar$ it is a split semisimple algebra, and its simple factors give a decomposition $\mathcal H_{s_0}\otimes_K\Qbar=\bigoplus_aR_a\otimes U_a$ that becomes the decomposition of \cref{sec:unitary} over $\C$; we use the same names over $\Qbar$ and over every algebraically closed field that contains it. Let $\pi_a$ be the projection onto $R_a\otimes U_a$, and $Z_E$ the center of $E$, which lies in $\End^0(A_{t_0})$ (\cref{sec:constant}). For a ring homomorphism $\chi\colon Z_E\to\Qbar$ let $e_\chi\in Z_E\otimes\Qbar$ be the idempotent with $ze_\chi=\chi(z)e_\chi$ for $z\in Z_E$; the $e_\chi$ are the primitive idempotents of $Z_E\otimes\Qbar$, and $\sum_\chi e_\chi=1$. We call a constituent $a$ \emph{active} if some factor of $J_a$ is active for the Hodge cocharacter $\mu_0$ of $t_0$.

\begin{lemma}\label{lem:idempotents}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:id-label} For each $\chi$ there is exactly one constituent $a$ with $e_\chi\pi_a=e_\chi$, the \emph{constituent of $\chi$}, and $e_\chi(R_a\otimes U_a)=R_a\otimes W_\chi$ for a subspace $W_\chi\subset U_a$. The $\pi_a$ and the $W_\chi$ are defined over $\Qbar$.
\item\label{it:id-active} Let $H^\flat$ be a $\Q$-simple factor of $H^{\rm der}$, such as a $\Q$-simple factor of $G$. Then the component of $d\mu_0(1)$ in $\Lie H^\flat_\C$ is nonzero, and $\Gal(\Qbar/\Q)$ permutes the simple factors of $H^\flat_{\Qbar}$ transitively.
\item\label{it:id-conj} Every $\chi$ with nontrivial constituent has a conjugate $\tau\circ\chi$, $\tau\in\Gal(\Qbar/\Q)$, with active constituent.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:id-label} The projection $\pi_a$ commutes with $H$, which preserves $R_a\otimes U_a$, and it is central in $\End_G(V)=\bigoplus_a1\otimes\End(U_a)$, which contains $E\otimes\C$; so $\pi_a$ lies in the center $Z_E\otimes\C$ of $E\otimes\C=\End_H(V)$. Hence $e_\chi\pi_a=e_\chi$ for exactly one constituent $a$, and as $e_\chi$ commutes with $\langle G\rangle$, $e_\chi(R_a\otimes U_a)=R_a\otimes W_\chi$ for a subspace $W_\chi\subset U_a$. The $\pi_a$ are the central idempotents of the simple factors of the commutant of $\Sigma_0$ over $\Qbar$, so they are defined over $\Qbar$, and so are the $W_\chi$, as the $e_\chi$ are.

\labelcref{it:id-active} As $H$ is the Mumford--Tate group of a Hodge generic point, the Hodge cocharacter $\mu$ of such a point does not factor through the kernel of $H\to(H^\flat)^{\rm ad}$, a proper normal $\Q$-subgroup; so the component of $d\mu(1)$ in $\Lie H^\flat_\C$ is nonzero. The point $t_0$ lies on $C$, so $\mu_0$ is $H(\C)$-conjugate to $\mu$, and as $H(\C)$ preserves $\Lie H^\flat_\C$, the component of $d\mu_0(1)$ there is nonzero. The simple factors of $H^\flat_\C$ are those of $H^\flat_{\Qbar}$, which $\Gal(\Qbar/\Q)$ permutes transitively, as $H^\flat$ is $\Q$-simple.

\labelcref{it:id-conj} Let $\chi$ have the nontrivial constituent $a$, $v\in J_a$, and $G_1$ the $\Q$-simple factor of $G$ with $G_v\subset G_{1,\C}$. By \labelcref{it:id-active} the component of $d\mu_0(1)$ in $\Lie G_{1,\C}=\bigoplus_w\Lie G_w$, $w$ running over the factors of $G_1$, is nonzero, so some factor $v'$ of $G_1$ is active, and there is $\tau\in\Gal(\Qbar/\Q)$ with $\tau(v)=v'$. The group $\Gal(\Qbar/\Q)$ acts on $V_\Q\otimes\Qbar$ through the second tensor factor, and on $\End(V_\Q)\otimes\Qbar$ compatibly; $\tau$ maps $e_\chi$ to $e_{\tau\circ\chi}$, $G_v$ to $G_{\tau(v)}$ and $R_a\otimes U_a$ onto $R_b\otimes U_b$ with $J_b=\tau(J_a)$, so $\tau(\pi_a)=\pi_b$ and $\tau\circ\chi$ has constituent $b$. As $v'\in J_b$, $b$ is active.
\end{proof}

\begin{proposition}\label{prop:toric}
Let $\mathfrak q$ be a finite place of $K$ at which $A_{t_0}$ does not have potentially good reduction. Then $\End_{D_0^{\rm dR}}(\mathcal H_{s_0})\otimes_K\C_{\mathfrak q}$ does not preserve $\Lambda_{s_0}$.
\end{proposition}

\begin{proof}
We fix an embedding of $\Qbar$ in $\C_{\mathfrak q}$ over $K$, and use the decomposition, $e_\chi$, $\pi_a$ and constituents defined before the proposition, and the $W_\chi$ of \cref{lem:idempotents}\labelcref{it:id-label}, over $\Qbar$, over $\C$ and over $\C_{\mathfrak q}$; as they are defined over $\Qbar$, the statements of \cref{lem:idempotents}\labelcref{it:id-label} hold over $\C_{\mathfrak q}$.

Over $\C$, $\mathrm{Fil}^1\otimes\C$ is $H^{1,0}(A_{t_0})$, so $\operatorname{Ann}(\mathrm{Fil}^1)\otimes\C$ is one of the two eigenspaces of $d\mu_0(1)$ on $V$. As $H$ preserves each $R_a\otimes U_a$, so does $d\mu_0(1)$. If $v\in J_a$ is active, then by \cref{lem:active}\labelcref{it:active-two} $d\mu_0(1)$ acts on $R_a\otimes U_a$ with the two eigenvalues $0$ and $1$, and its eigenspaces there are $E_a\otimes R'_a\otimes U_a$, where $R_a=R_{a,v}\otimes R'_a$ and $E_a$ is a nonzero eigenspace of $m_v$ in $R_{a,v}$. So for every nonzero $w\in W_\chi\otimes\C$, $\chi$ with constituent $a$, the map $R_a\to\mathcal H_{s_0}/\operatorname{Ann}(\mathrm{Fil}^1)$, $y\mapsto y\otimes w$, is not injective. The set of $w\in W_\chi$ with this property is Zariski closed and defined over $\Qbar$, and it contains all complex points, so it is all of $W_\chi$:
\begin{equation}\label{eq:active-fil}
(R_a\otimes w)\cap\operatorname{Ann}(\mathrm{Fil}^1)\ne0\quad\text{for every nonzero $w\in W_\chi\otimes\C_{\mathfrak q}$, if $a$ is active.}
\end{equation}

Suppose now that $\End_{D_0^{\rm dR}}(\mathcal H_{s_0})\otimes_K\C_{\mathfrak q}$ preserves $\Lambda_0=\Lambda_{s_0}$. As $D_0^{\rm dR}\subset\Sigma_0$, the commutant of $D_0^{\rm dR}$ contains that of $\Sigma_0$, so $\Lambda_0$ is stable under $\langle G\rangle$. By \cref{lem:rigid-torus} it is stable under $\End(A_{t_0})$, hence under $Z_E$, and $\Lambda_0=\bigoplus_\chi e_\chi\Lambda_0$. Put $d_\chi=\dim e_\chi\Lambda_0$.

(1) \emph{If the constituent $a$ of $\chi$ is active, then $d_\chi=0$.} The space $e_\chi\Lambda_0\subset R_a\otimes W_\chi\otimes\C_{\mathfrak q}$ is stable under $\End(R_a)\otimes1$, so it is $R_a\otimes W'$ for a subspace $W'\subset W_\chi\otimes\C_{\mathfrak q}$. If $w\in W'$ is nonzero, then $R_a\otimes w\subset\Lambda_0$ meets $\operatorname{Ann}(\mathrm{Fil}^1)$ by \eqref{eq:active-fil}, against \eqref{eq:toric-fil}. So $W'=0$.\enlargethispage{\baselineskip}

(2) \emph{$d_{\tau\circ\chi}=d_\chi$ for $\tau\in\Gal(\Qbar/\Q)$.} For $z\in Z_E$, $\Tr(z\mid\Lambda_0)=\sum_\chi d_\chi\chi(z)$ is rational, since $Z_E\subset\End^0(A_{t_0})$ and $\Tr(e\mid\Lambda_0)\in\Z$ for $e\in\End(A_{t_0})$. Applying $\tau$, $\sum_\chi(d_{\tau^{-1}\circ\chi}-d_\chi)\chi(z)=0$ for all $z\in Z_E$, hence, by linearity, for all $z\in Z_E\otimes\Qbar$, and $z=e_\chi$ gives $d_{\tau^{-1}\circ\chi}=d_\chi$.

(3) \emph{$\Lambda_0\subset V_{\rm fix}\otimes\C_{\mathfrak q}$.} By (1), (2) and \cref{lem:idempotents}\labelcref{it:id-conj}, $d_\chi=0$ for every $\chi$ with nontrivial constituent, and the $e_\chi$ with trivial constituent sum to the projection onto $V_{\rm fix}$.

(4) \emph{Contradiction.} Let $\pi_{\rm mov}\in E$ be the projection onto $V_{\rm mov}$ along $V_{\rm fix}$, which are defined over $\Q$ and stable under $H$; so $\pi_{\rm mov}\in\End^0(A_{t_0})$. Let $\mathfrak A=\End^0(A_{t_0})\otimes_\Q\C_{\mathfrak q}$, a semisimple algebra acting on $\mathcal H_{s_0}\otimes_K\C_{\mathfrak q}$. As $M$ is linked, $\mathfrak A\,\pi_{\rm mov}\mathcal H_{s_0}=\mathcal H_{s_0}$ after extension of scalars, since this holds over $\C$. For a central idempotent $1_{\mathfrak s}$ of a simple factor $\mathfrak s$ of $\mathfrak A$ with $1_{\mathfrak s}\mathcal H_{s_0}\ne0$, $1_{\mathfrak s}\mathcal H_{s_0}=\mathfrak A\,\pi_{\rm mov}1_{\mathfrak s}\mathcal H_{s_0}$, so $\pi_{\rm mov}1_{\mathfrak s}$ is a nonzero element of the simple algebra $\mathfrak s$, and it acts nontrivially on every simple $\mathfrak s$-module. By (3), $\pi_{\rm mov}\Lambda_0=0$, and $\Lambda_0$ is an $\mathfrak A$-submodule, so it has no simple submodule, and $\Lambda_0=0$. This contradicts $r\ge1$.
\end{proof}

\emph{The systems.} Let $s$ be as above and $v$ a place of $L$, or an archimedean embedding, with $|a|_v<1$. Put $\beta_p=\log p/(p-1)$. Exactly one of the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $v$ is archimedean, or lies over $\cS$ with $A_{t_0}$ potentially good at $v$, and $s\in\Delta_v$.
\item $v$ lies over $\cS$, $A_{t_0}$ is not potentially good at $v$, and $s\in\Delta_{\mathfrak q}$ for $\mathfrak q=v|_K$.
\item $v$ lies over $p\notin\cS$, $s$ is in the residue disk of $s_0$, and $|a|_v<\exp(-2\beta_p)$.
\item None of these.
\end{enumerate}
We keep the places of kinds (a)--(c) and drop those of kind (d). At a place $v$ of kind (c) the germs converge at $a$ (\cref{prop:rigid-comparison}); let $C_v\subset\End(\mathcal H_{s_0})\otimes_KL_v$ be the commutant of $B_1,\dots,B_m$ and $Y(a)P_1,\dots,Y(a)P_m$. By \cref{lem:floor}\labelcref{it:floor-commute}, $D_0^{\rm dR}\otimes_KL_v\subset C_v$. The places of kind (c) are of two kinds:
\begin{enumerate}[label=\textup{(c\arabic*)},leftmargin=*]
\item $C_v\ne D_0^{\rm dR}\otimes_KL_v$,
\item $C_v=D_0^{\rm dR}\otimes_KL_v$.
\end{enumerate}
At a place $v$ of kind (c) we fix, for each place $\fP$ over $v$ of a Galois closure $\tilde L$ of $L$ over $\Q$, an element $\sigma_\fP$ of its decomposition group that induces $y\mapsto y^p$ on the residue field, and we take $\rho=\sigma_\fP|_L$ in $P_j'=\rho(P_j)$ and $B_i'=\rho(B_i)$; at a place of kind (c2) we split $v$ into these $\fP$, with their weights.

The systems use three matrices. Let $\mathcal W_k$ be the set of words of length at most $k$ in $2m$ letters, the empty word included, and let $\Omega(a)$ be the $n^2\times|\mathcal W_{n^2-1}|$ matrix whose columns are the entries of the values of the words in $\mathcal W_{n^2-1}$ at $(B_1,\dots,B_m,Y(a)P_1,\dots,Y(a)P_m)$. Let $d_1,\dots,d_{r_0}$ be a $K$-basis of a complement of $D_0^{\rm dR}$ in $D^{\rm dR}$ whose matrices in the frame have entries in the ring of integers of $K$, so that $r_0=\dim D-\dim D_0$, and let $\Xi(a)$ be the $r_0\times n^2m$ matrix whose $k$-th row lists the entries of $[d_k,Y(a)P_j]$ for $j=1,\dots,m$.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:rigid-systems}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item\label{it:sys-single} At a place of kind \textup{(a)} there is $\mathbf r=(r_{ij})\in M_m(\Z)$ with
\begin{equation}\label{eq:rigid-single}
\Tr(B_iY(a)P_j)=r_{ij}\quad(1\le i,j\le m),\qquad r_{ij}^2\le c_v\,q(B_i)\,q(P_j)
\end{equation}
for a constant $c_v$ depending only on the restriction of $v$ to $K$.
\item\label{it:sys-toric} At a place of kind \textup{(b)}, every $c\times c$ minor of $\Omega(a)$ vanishes.
\item\label{it:sys-floor} At a place of kind \textup{(c1)}, $r_0\ge1$ and every $r_0\times r_0$ minor of $\Xi(a)$ vanishes.
\item\label{it:sys-paired} At a place $\fP$ over a place of kind \textup{(c)}, with $\sigma=\sigma_\fP$ and $R=\sigma(a)/a$, we have $|R|_\fP=1$ and, for every word $\omega\in\mathcal W_{2n^2}$,
\begin{equation}\label{eq:rigid-paired}
\Tr\omega(B_1,\dots,B_m,Y(a)P_1,\dots,Y(a)P_m)=\Tr\omega(B_1',\dots,B_m',Y'(aR)P_1',\dots,Y'(aR)P_m'),
\end{equation}
where $Y'$ is the transport on $S^\sigma$ and the primes denote images under $\sigma$.
\end{enumerate}
\end{proposition}

We call the systems \labelcref{it:sys-single}--\labelcref{it:sys-paired} the \emph{single}, \emph{toric}, \emph{floor} and \emph{paired} systems. The first three are, for the whole algebras, the trace relation of Daw, Orr and Papas \cite[Lemma~3.5]{DOP}, the toric relation of Daw and Orr \cite[Lemma~5.2]{DO-LGO} at every positive toric rank, and an extension of the commutation relation of Daw, Orr and Papas at ordinary places \cite[Prop.~3.6, (12)]{DOP}. For the words $B_iY(a)P_j$, the equations \eqref{eq:rigid-paired} are the paired equations of \cite[Prop.~6.4]{OpenAIA2} and \cite[Prop.~4.6]{OpenAIQuat}.

\begin{proof}
\labelcref{it:sys-single} Over $\cS$, by \cref{prop:rigid-comparison}, $\Tr(B_iY(a)P_j)=\Tr\iota(\bar B_i\bar P_j)=\Tr(\bar B_i\bar P_j\mid V_{\ell'}\bar A)\in\Z$. The form $(y,y')\mapsto\Tr(yy'^\dagger)$ on $\End(\bar A)\otimes\Q$ is positive definite \cite[Thm.~14.3]{Mil08}, so $|\Tr(yy')|^2\le q(y)\,q(y'^\dagger)=q(y)\,q(y')$; reduction preserves $q(B_i)$ and $q(P_j)$, and $c_v=1$. At an archimedean place, on the simply connected disk $\Delta_v$ the de Rham transport is the transport of integral Betti homology, so $r_{ij}$ is the trace of a product of integral matrices. For $e\in\End(A_s)$ the adjoint of $e$ for the Hodge metric at $s$ is $e^\dagger$, by \cref{lem:unitary}\labelcref{it:unitary-M}, so the Hermitian norm of $e$ in that metric is $q(e)^{1/2}$. The Hodge metrics at the points of the compact disk $\Delta_v$, transported to $s_0$, are uniformly comparable, and the Cauchy--Schwarz inequality gives the bound.

\labelcref{it:sys-toric} By \cref{lem:rigid-torus} the $B_i$ preserve $\Lambda_{s_0}$, and $Y(a)P_j=T(a)P_jT(a)^{-1}$ preserves $T(a)\Lambda_s=\Lambda_{s_0}$. The $B_i$ commute with $D_0^{\rm dR}\subset D^{\rm dR}$, and the $Y(a)P_j$ commute with it by \cref{lem:floor}\labelcref{it:floor-commute}. So every column of $\Omega(a)$ lies in the stabilizer of $\Lambda_{s_0}$ in $\End_{D_0^{\rm dR}}(\mathcal H_{s_0})\otimes_K\C_{\mathfrak q}$, which by \cref{prop:toric} is a proper subspace of this space of dimension $c$.

\labelcref{it:sys-floor} As the $B_i$ span $\End^0(A_{t_0})$, $C_v$ lies in $D^{\rm dR}\otimes_KL_v$, and it contains $D_0^{\rm dR}\otimes_KL_v$ properly. So $r_0\ge1$, and some $X\in C_v$ is $X_0+\sum_k\lambda_kd_k$ with $X_0\in D_0^{\rm dR}\otimes_KL_v$ and $(\lambda_1,\dots,\lambda_{r_0})\ne0$. Both $X$ and $X_0$ commute with every $Y(a)P_j$, by \cref{lem:floor}\labelcref{it:floor-commute} for $X_0$, so $\sum_k\lambda_k[d_k,Y(a)P_j]=0$ for all $j$, and the rows of $\Xi(a)$ are linearly dependent.

\labelcref{it:sys-paired} As $\iota$ is a homomorphism of algebras, \cref{prop:rigid-comparison} shows that the left side, evaluated $\fP$-adically, is the rational number $\Tr(\omega(\bar B_1,\dots,\bar B_m,\bar P_1,\dots,\bar P_m)\mid V_{\ell'}\bar A)$. As $\sigma$ lies in the decomposition group of $\fP$, it preserves $|\cdot|_\fP$, so $|R|_\fP=1$, and $\sigma$ is continuous on $\tilde L_\fP$. So it maps the left side, a convergent series in $a$ whose coefficients are polynomials in the entries of the $B_i$, the $P_j$ and the coefficients of the germs, to the same series with all of these replaced by their images under $\sigma$, evaluated at $\sigma(a)=aR$, which is the right side; and it fixes the rational value.
\end{proof}

\section{Nonvanishing on branches}\label{sec:rigid-branches}

This section proves hypothesis (iv) of the interpolation theorem (\cref{thm:rigid-interpolation}) for the systems of \cref{prop:rigid-systems}, that none of them vanishes on a branch at $a=0$ of an algebraic subvariety through the point. The single, toric and floor systems are treated in \cref{sec:branches-single}, by rigidity and unitarity. The paired system takes the rest of the section and \crefrange{sec:toolkit}{sec:twist}; it is the only one for which the point $s$ of $S$ over $t$ must be chosen (\cref{prop:rigid-paired}).

Let $s$ be a point of $S$ over a point of class $M$. For the single, toric and floor systems the point is $z=(a,u,\mathbf P)$ in the affine space with coordinates $(a,u,\mathbf P)$, and the equations $\mathcal E$ are the members of the system, written with $Y(a)P_j=T(a)P_jT(a)^{-1}$, together with the base expressions $u_\nu-f_\nu(a)$. For the paired system for $\rho\in\Hom(L,\Qbar)$ the point is $z=(a,u,u',\mathbf P,\mathbf P',R)$, with $u'$ the coordinates of $\rho(s)$ on $S^\rho$, and $\mathcal E$ consists of the differences of the two sides of \eqref{eq:rigid-paired} and the base expressions $u_\nu-f_\nu(a)$ and $u'_\nu-f'_\nu(aR)$. Let $W$ be an irreducible closed subvariety of this affine space, defined over $\Qbar$ and containing $z$, on which $a$ is not constant, and $\Theta$ a prime divisor of its normalization $W^\nu$ lying over a component of $W\cap\{a=0\}$. Near a general point of $\Theta$ the members of $\mathcal E$ are holomorphic, and we say that $\mathcal E$ \emph{vanishes on the branch} if they all vanish identically there. For a point $w$ of $W$ we write $P_j(w)$ for the matrix with the coordinates of $w$, and $W^\circ$ for the smooth locus of $W$, a connected complex manifold dense in $W(\C)$.

\subsection{Continuation}\label{sec:continuation}

An identity that holds on the branch continues to all of $W^\circ$ (\cref{lem:branch-map,lem:rigid-continuation}), and then, through the monodromy, to every conjugate $hMh^{-1}$, $h\in G(\C)$, in place of the transported endomorphisms of $A_s$ (\cref{lem:rigid-limit}). \Cref{sec:branches-single} applies \cref{lem:rigid-limit} to the single, toric and floor systems; for the paired system both sides move, and \cref{sec:paired} starts from \cref{lem:branch-map}.

\begin{lemma}\label{lem:branch-map}
Let $U$ be a nonempty connected open subset of $W^\circ$ on which the germs converge at $a$ and $u=f(a)$, and, for the paired system for $\rho$, the conjugate germs converge at $aR$ and $u'=f'(aR)$. Fix $w_1\in U$, and put $a_1=a(w_1)$, and $R_1=R(w_1)$ for the paired system.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:bm-map} The coordinates $u$ define a nonconstant morphism $\varpi\colon W\to S^\circ$ with $x\circ\varpi=a$. For the paired system the coordinates $u'$ define a morphism $\varpi'\colon W\to(S^\rho)^\circ$ with $x^\rho\circ\varpi'=aR$, which is nonconstant if $aR$ is not constant on $W$.
\item\label{it:bm-cont} For $w\in W^\circ$ and a path $\delta$ in $W^\circ$ from $w_1$ to $w$, let $T_{w,\delta}$ be the matrix of the transport of $\mathcal H$ along $\varpi\circ\delta^{-1}$ followed by $T(a_1)$, and, for the paired system, $T'_{w,\delta}$ that of $\mathcal H^\rho$ along $\varpi'\circ\delta^{-1}$ followed by $T'(a_1R_1)$. Let $F(w,X,X')$ be a polynomial in the coordinates of $w\in W$ and in the entries of invertible $n\times n$ matrices $X$ and $X'$ and of their inverses. If $F(w,T(a(w)),T'(a(w)R(w)))=0$ for $w\in U$, then $F(w,T_{w,\delta},T'_{w,\delta})=0$ for every $w\in W^\circ$ and every path $\delta$ in $W^\circ$ from $w_1$ to $w$.
\end{enumerate}
For a system other than the paired one, $R$, $X'$ and the conjugate germs are omitted.
\end{lemma}

\begin{proof}
\labelcref{it:bm-map} Every polynomial in $u$ that vanishes on $S^\circ$ vanishes at $f(x)$ as a power series, as $f$ parametrizes the branch of $S^\circ$ at $s_0$; so it vanishes on $U$, where $u=f(a)$, hence on the connected manifold $W^\circ$ by the identity theorem, and on $W$, in which $W^\circ$ is dense: $u$ maps $W$ to $S^\circ$. Likewise $x(u)-a$ vanishes on $U$, as $x(f(a))=a$, hence on $W$; and $\varpi$ is nonconstant, as $a$ is not constant on $W$. The same argument applies to $u'$, $f'$ and $aR$ on $S^\rho$.

\labelcref{it:bm-cont} For $w\in U$, $\varpi(w)$ is the point of the branch at $s_0$ where $x=a(w)$, so $T(a(w))$ is the matrix of the transport of $\mathcal H$ from $\varpi(w)$ to $s_0$ along the branch, a disk; hence $T_{w,\delta}=T(a(w))$ for a path $\delta$ in $U$, and likewise $T'_{w,\delta}=T'(a(w)R(w))$. As transport along a path depends holomorphically on its end point, $w\mapsto(T_{w,\delta},T'_{w,\delta})$ is the analytic continuation of $(T(a(w)),T'(a(w)R(w)))$ along $\delta$, and $F(w,T_{w,\delta},T'_{w,\delta})$ is the continuation along $\delta$ of a function that vanishes on $U$; by the identity theorem it vanishes at $w$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:rigid-continuation}
Let $\Phi\colon M_n(\C)^m\to\C^q$ be a polynomial map, and suppose that the system made of the coordinates of $\Phi(Y(a)P_1,\dots,Y(a)P_m)$ and the base expressions vanishes on the branch. Then the coordinates $u$ define a nonconstant morphism $\varpi\colon W\to S^\circ$ with $x\circ\varpi=a$, and there is a nonempty connected open subset $U$ of $W^\circ$ with the following property. Fix $w_1\in U$, and for $w\in W^\circ$ and a path $\delta$ in $W^\circ$ from $w_1$ to $w$ let $T_{w,\delta}$ be the matrix of the transport of $\mathcal H$ along $\varpi\circ\delta^{-1}$ followed by $T(a(w_1))$. Then
\[
\Phi(T_{w,\delta}P_1(w)T_{w,\delta}^{-1},\dots,T_{w,\delta}P_m(w)T_{w,\delta}^{-1})=0.
\]
\end{lemma}

This is \cite[Lemma~7.1(i)--(ii)]{OpenAIA2} in our setting; we include the proof.

\begin{proof}
Let $\theta$ be a general point of $\Theta$, and $U$ a ball in $W^\circ$ contained in the image of a neighborhood of $\theta$ in $W^\nu(\C)$ on which the germs converge and the members vanish; it exists as $W^\nu\to W$ is an isomorphism over $W^\circ$, whose preimage is dense. On $U$, $u=f(a)$, so \cref{lem:branch-map}\labelcref{it:bm-map} gives the morphism $\varpi$. The coordinates of $\Phi(T(a(w))P_1(w)T(a(w))^{-1},\dots,T(a(w))P_m(w)T(a(w))^{-1})$ are members of the system, so they vanish on $U$, and \cref{lem:branch-map}\labelcref{it:bm-cont} gives the identity of the statement.
\end{proof}

\begin{lemma}\label{lem:rigid-limit}
In the situation of \cref{lem:rigid-continuation}, let $\gamma$ be a path in $S(\C)$ from $s$ to $s_0$ and $T_\gamma$ the matrix of the transport of $\mathcal H$ along $\gamma$. Then
\[
\Phi(hT_\gamma P_1T_\gamma^{-1}h^{-1},\dots,hT_\gamma P_mT_\gamma^{-1}h^{-1})=0\qquad\text{for every }h\in G(\C).
\]
Moreover $T_\gamma(\End^0(A_s)\otimes\C)T_\gamma^{-1}=gMg^{-1}$ for some $g\in G(\C)$, so that $X_j=g^{-1}T_\gamma P_jT_\gamma^{-1}g$, $j=1,\dots,m$, is a basis of $M$ with $\Phi(hX_1h^{-1},\dots,hX_mh^{-1})=0$ for every $h\in G(\C)$.
\end{lemma}

\begin{proof}
Let $w\in W^\circ$, $\delta$ a path in $W^\circ$ from $w_1$ to $w$, and $\lambda$ a loop in $W^\circ$ at $w$. Then $T_{w,\delta\lambda}=\eta\,T_{w,\delta}$, where $\eta=T_{w,\delta}\mu T_{w,\delta}^{-1}$ and $\mu$ is the monodromy of $\varpi^*\mathcal H$ along $\lambda^{-1}$. By \cref{lem:rigid-monodromy}\labelcref{it:mono-W} these $\eta$ form a subgroup of $G(\C)$ that is Zariski dense in $G$. By \cref{lem:rigid-continuation} the identity $\Phi(\eta T_{w,\delta}P_j(w)T_{w,\delta}^{-1}\eta^{-1})=0$, in which the tuple over $j$ is meant, holds for these $\eta$; it is Zariski closed in $\eta$, so it holds for all $\eta\in G(\C)$.

Let $\Delta\subset S^\circ(\C)$ be an open disk about $s$. As $\varpi(z)=s$ and $W^\circ$ is dense in $W(\C)$, there are $y_k\in W^\circ\cap\varpi^{-1}(\Delta)$ with $y_k\to z$. Choose paths $\delta_k$ in $W^\circ$ from $w_1$ to $y_k$, let $\varepsilon_k$ be the matrix of the transport of $\mathcal H$ inside $\Delta$ from $\varpi(y_k)$ to $s$, and $\gamma_k$ the path from $s$ to $s_0$ made of a path in $\Delta$ to $\varpi(y_k)$, then $\varpi\circ\delta_k^{-1}$, then the branch from $\varpi(w_1)$ to $s_0$. Then $T_{y_k,\delta_k}=T_{\gamma_k}\varepsilon_k$ and $T_{\gamma_k}=g_kT_\gamma$, with $g_k$ the monodromy of $\mathcal H$ at $s_0$ along $\gamma^{-1}\gamma_k$, which lies in $G(\C)$ by \cref{lem:rigid-monodromy}\labelcref{it:mono-S}. Replacing $\eta$ by $\eta g_k^{-1}$,
\[
\Phi(\eta T_\gamma\varepsilon_kP_j(y_k)\varepsilon_k^{-1}T_\gamma^{-1}\eta^{-1})=0\qquad\text{for all $\eta\in G(\C)$ and all $k$.}
\]
As $k\to\infty$, $\varepsilon_k\to1$ and $P_j(y_k)\to P_j(z)=P_j$, and $\Phi$ is continuous. This proves the first assertion. By \cref{lem:transport-class}, $T_\gamma(\End^0(A_s)\otimes\C)T_\gamma^{-1}=gMg^{-1}$ for some $g\in G(\C)$, and the last assertion follows by replacing $h$ by $hg$.
\end{proof}

\subsection{The single, toric and floor systems}\label{sec:branches-single}

If the single, toric or floor system vanished on the branch, then by \cref{lem:rigid-limit} it would hold with a basis of $hMh^{-1}$ in place of the endomorphisms of $A_s$, for every $h\in G(\C)$. Unitarity and rigidity exclude this: for the single system through $M\not\subset\End_G(V)$, for the toric system through the generation of $\End_{D_0}(V)$ by two general conjugates of $M$, and for the floor system through $D\cap hDh^{-1}=D_0$.

\begin{proposition}\label{prop:rigid-single}
The single system \eqref{eq:rigid-single} does not vanish on the branch, for every $W$ and $\Theta$ as above.
\end{proposition}

\begin{proof}
If it does, \cref{lem:rigid-limit} gives a basis $X_1,\dots,X_m$ of $M$ with $\Tr(B_ihX_jh^{-1})=r_{ij}$ for all $i,j$ and every $h\in G(\C)$. As the $B_i$ span $M$, $\Tr(XhYh^{-1})$ does not depend on $h\in G(\C)$, for all $X,Y\in M$, so it is $\Tr(XY)$. As $M$ and $G(\C)$ are stable under ${}^*$ (\cref{lem:unitary}\labelcref{it:unitary-M,it:unitary-G}), \cref{lem:trace-form}\labelcref{it:tf-group} shows that $G(\C)$ commutes with $M$, that is, $M\subset\End_G(V)$, against \cref{lem:unitary}\labelcref{it:unitary-not}.
\end{proof}

\begin{proposition}\label{prop:rigid-minors}
The toric and floor systems do not vanish on the branch, for every $W$ and $\Theta$ as above.
\end{proposition}

\begin{proof}
Suppose that one of them does, and let $X_1,\dots,X_m$ be as in \cref{lem:rigid-limit}. For every $h\in G(\C)$ the system holds with $hX_jh^{-1}$ in place of $Y(a)P_j$.

The toric system: the words of length at most $n^2-1$ in the $B_i$ and the $hX_jh^{-1}$ span a space of dimension less than $c$. By \cite[Lemma~3.4]{JasAg} they span the algebra generated by $M$ and $hMh^{-1}$, which is $\End_{D_0}(V)$, of dimension $c$, for $h$ in a nonempty Zariski-open subset of $G(\C)$, by \cref{lem:unitary}\labelcref{it:unitary-gen}.

The floor system: for every $h\in G(\C)$ some nonzero $(\lambda_k)\in\C^{r_0}$ makes $Z=\sum_k\lambda_kd_k$ commute with every $hX_jh^{-1}$, hence with $hMh^{-1}$, so that $Z\in hDh^{-1}$. By \cref{lem:floor}\labelcref{it:floor-forms}, $Z\in D^{\rm dR}\otimes_K\C=D$, and $Z\notin D_0=D_0^{\rm dR}\otimes_K\C$, as the $d_k$ are linearly independent modulo $D_0^{\rm dR}$. So $D\cap hDh^{-1}\ne D_0$ for every $h\in G(\C)$, against rigidity.
\end{proof}

\subsection{The paired system}\label{sec:paired}

At a suitable point over each point of class $M$, the paired system does not vanish on the branch (\cref{prop:rigid-paired}, proved in \cref{sec:residual}). The first step of the proof is that, on a branch where the system vanishes, the identity component of the joint monodromy of the family and its conjugate is the graph of an isomorphism between the simply connected covers of $G$ and $G^\rho$ (\cref{lem:rigid-goursat}). The rest of the proof compares the two families through this isomorphism.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:rigid-paired}
The cover $S\to S_0$ of \cref{sec:rigid-setup} can be chosen depending only on $C$, $M$ and $t_0$, and $\cS$ enlarged by finitely many primes that depend only on $C$, $M$, $t_0$ and choices made before the points $t$ below, so that the following holds. Every point $t$ of class $M$ has a point $s$ of $S$ over it such that, for every place $\fP$ over a place of kind \textup{(c2)}, the paired system \eqref{eq:rigid-paired} for $\rho=\sigma_\fP|_L$ does not vanish on the branch, for every $W$ and $\Theta$ as above.
\end{proposition}

A choice made before the points depends only on $C$, $M$, $t_0$ and earlier such choices, not on $t$; among them are the cover and the lists of \cref{sec:residual}, the frames and the comparisons fixed in \cref{sec:twist-free,sec:holonomy,sec:holonomy-proof}. We first describe the joint monodromy on a branch where the paired system vanishes.

Let $\rho\in\Hom(L,\Qbar)$. We write $S^\rho$, $s_0^\rho$, $x^\rho$, $T'$, $f'_\nu$ and $G^\rho$ for the conjugates by $\rho|_K$, and $P'_j(w)$ for the matrix with the coordinates $\mathbf P'$ of a point $w$ of $W$. Below, $B$, $P$, $B'$ and $P'$ stand for the tuples of the $B_i$, the $P_j$, the $B'_i$ and the $P'_j$, and a matrix acting on such a tuple by conjugation acts on each entry.

\emph{Data on the branch.} Suppose that the paired system for $\rho$ vanishes on the branch. Let $W^{\nu\circ}$ be the smooth locus of $W^\nu$, a smooth connected complex algebraic variety in which the preimage of $W^\circ$, which we identify with $W^\circ$, is open and dense. As $W^\nu$ is normal, a general point $\theta$ of $\Theta$ lies in $W^{\nu\circ}$; we fix one, and a ball $\Delta_\theta\subset W^{\nu\circ}$ about $\theta$ on which the germs converge at $a$, their conjugates converge at $aR$ and the members of the system vanish, which exists as $a$ and $aR$ vanish at $\theta$, $R$ being regular on $W$. Let $U$ be a ball in the nonempty open set $\Delta_\theta\cap W^\circ$, fix $w_1\in U$, and put $a_1=a(w_1)$ and $R_1=R(w_1)$. On $\Delta_\theta$, $u=f(a)$ and $u'=f'(aR)$, so \cref{lem:branch-map}\labelcref{it:bm-map} gives morphisms $\varpi\colon W\to S^\circ$ and $\varpi'\colon W\to(S^\rho)^\circ$ with $x\circ\varpi=a$ and $x^\rho\circ\varpi'=aR$; for $w\in W^\circ$ and a path $\delta$ in $W^\circ$ from $w_1$ to $w$ we let $T_{w,\delta}$ and $T'_{w,\delta}$ be as in \cref{lem:branch-map}\labelcref{it:bm-cont}. Let $\Gamma_0$ be the group of the pairs $(T(a_1)\mu T(a_1)^{-1},T'(a_1R_1)\mu'T'(a_1R_1)^{-1})$, where $\mu$ and $\mu'$ are the monodromies of $\varpi^*\mathcal H$ and of $\varpi'^*\mathcal H^\rho$ along one loop at $w_1$ in $W^\circ$, and $\Gamma$ the identity component of its Zariski closure.

By the curve selection lemma \cite[Lemma~3.1]{Mil68}, applied to $W(\C)$ as a real algebraic set and to the complement of its singular locus, in which $z$ lies in the closure, there is a real-analytic path $\tilde\alpha\colon[0,1]\to W(\C)$ with $\tilde\alpha(0)=z$ and $\tilde\alpha(t)\in W^\circ$ for $t>0$. Let $\Delta\subset S^\circ(\C)$ and $\Delta'\subset(S^\rho)^\circ(\C)$ be open disks about $s=\varpi(z)$ and $\rho(s)=\varpi'(z)$, and $t_1\in(0,1]$ such that $\varpi(\tilde\alpha(t))\in\Delta$ and $\varpi'(\tilde\alpha(t))\in\Delta'$ for $t\le t_1$. Fix a path $\delta_1$ in $W^\circ$ from $w_1$ to $\tilde\alpha(t_1)$, and for $0<t\le t_1$ let $\delta_t$ be $\delta_1$ followed by $\tilde\alpha$ from $t_1$ to $t$. Let $\gamma$ be a path in $\Delta$ from $s$ to $\varpi(\tilde\alpha(t_1))$, followed by $\varpi\circ\delta_1^{-1}$ and the branch from $\varpi(w_1)$ to $s_0$, and define $\gamma'$ in the same way with $\Delta'$ and $\varpi'$; let $T_\gamma$ and $T'_{\gamma'}$ be the matrices of the transports of $\mathcal H$ and $\mathcal H^\rho$ along them. Let $\varepsilon_t$ and $\varepsilon'_t$ be the matrices of the transports inside $\Delta$ from $\varpi(\tilde\alpha(t))$ to $s$ and inside $\Delta'$ from $\varpi'(\tilde\alpha(t))$ to $\rho(s)$. As $\Delta$ and $\Delta'$ are simply connected, $T_{\tilde\alpha(t),\delta_t}=T_\gamma\varepsilon_t$ and $T'_{\tilde\alpha(t),\delta_t}=T'_{\gamma'}\varepsilon'_t$ for $0<t\le t_1$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:rigid-paired-limit}
Suppose that the paired system for $\rho$ vanishes on the branch, and let the data be as above.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:pl-maps} The coordinates $u$ and $u'$ define nonconstant morphisms $\varpi$ and $\varpi'$ from $W$ to $S^\circ$ and to $(S^\rho)^\circ$, with $x\circ\varpi=a$ and $x^\rho\circ\varpi'=aR$. Composed with $W^\nu\to W$, they map $\Delta_\theta$ into the branches at $s_0$ and at $s_0^\rho$, and $\theta$ to $s_0$ and to $s_0^\rho$.
\item\label{it:pl-limit} $\Gamma$ is a connected algebraic subgroup of $G\times G^\rho$ whose first projection is $G$, and
\[
\Tr\omega(B,hT_\gamma PT_\gamma^{-1}h^{-1})=\Tr\omega(B',h'T'_{\gamma'}P'T'^{-1}_{\gamma'}h'^{-1})
\]
for all $\omega\in\mathcal W_{2n^2}$ and $(h,h')\in\Gamma(\C)$.
\end{enumerate}
\end{lemma}

Part \labelcref{it:pl-maps} is the paired case of \cite[Lemma~7.1(i)]{OpenAIA2}.

\begin{proof}
\labelcref{it:pl-maps} The morphisms are those given by \cref{lem:branch-map}\labelcref{it:bm-map}. As $a$ is not constant on $W$, neither is $\varpi$; and $aR$ vanishes over $\Theta$ while $(aR)(z)=\rho(a)\ne0$, so $\varpi'$ is not constant. On $\Delta_\theta$, $u=f(a)$ and $u'=f'(aR)$, and $a$ and $aR$ vanish at $\theta$, which gives the second assertion.

\labelcref{it:pl-limit} On $U$ the members of the system vanish, so by \cref{lem:branch-map}\labelcref{it:bm-cont}, for every $\omega$, $\Tr\omega(B,T_{w,\delta}P(w)T_{w,\delta}^{-1})=\Tr\omega(B',T'_{w,\delta}P'(w)T'^{-1}_{w,\delta})$ for every $w\in W^\circ$ and every path $\delta$ in $W^\circ$ from $w_1$ to $w$. For a loop $\lambda$ at $w$, $(T_{w,\delta\lambda},T'_{w,\delta\lambda})=(\eta T_{w,\delta},\eta'T'_{w,\delta})$, where $(\eta,\eta')\in\Gamma_0$ is the pair of the loop $\delta\lambda^{-1}\delta^{-1}$, and every element of $\Gamma_0$ arises so. So
\[
\Tr\omega(B,\eta T_{w,\delta}P(w)T_{w,\delta}^{-1}\eta^{-1})=\Tr\omega(B',\eta'T'_{w,\delta}P'(w)T'^{-1}_{w,\delta}\eta'^{-1})
\]
for $(\eta,\eta')\in\Gamma_0$. This condition is Zariski closed in $(\eta,\eta')$, so it holds on the Zariski closure of $\Gamma_0$, and on $\Gamma$. The first entries of the elements of $\Gamma_0$ form the transport to $s_0$, along the branch, of the monodromy group of $\varpi^*\mathcal H$ at $w_1$, which is a subgroup of $G(\C)$ that is Zariski dense in $G$ by \cref{lem:rigid-monodromy}\labelcref{it:mono-W}. So the first projection of the closure, which is closed, is $G$, and that of $\Gamma$, being of finite index in it, is $G$, as $G$ is connected. The second entries are monodromies of $\mathcal H^\rho$ at $s_0^\rho$, so they lie in $G^\rho(\C)$ by \cref{lem:rigid-dR-group}\labelcref{it:dR-conj}, and $\Gamma\subset G\times G^\rho$.

As $T_{\tilde\alpha(t),\delta_t}=T_\gamma\varepsilon_t$ and $T'_{\tilde\alpha(t),\delta_t}=T'_{\gamma'}\varepsilon'_t$, the identity above at $w=\tilde\alpha(t)$ and $\delta=\delta_t$ reads
\[
\Tr\omega(B,\eta T_\gamma\varepsilon_tP(\tilde\alpha(t))\varepsilon_t^{-1}T_\gamma^{-1}\eta^{-1})=\Tr\omega(B',\eta'T'_{\gamma'}\varepsilon'_tP'(\tilde\alpha(t))\varepsilon'^{-1}_tT'^{-1}_{\gamma'}\eta'^{-1})
\]
for all $(\eta,\eta')\in\Gamma(\C)$ and $0<t\le t_1$. As $t\to0$, $\varepsilon_t\to1$, $\varepsilon'_t\to1$, $P_j(\tilde\alpha(t))\to P_j(z)=P_j$ and $P'_j(\tilde\alpha(t))\to P'_j$, which gives \labelcref{it:pl-limit}.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:rigid-goursat}
In the situation of \cref{lem:rigid-paired-limit}, the second projection of $\Gamma$ is $G^\rho$, and both projections of $\Gamma$ have finite kernels. So, if $\pi\colon\tilde G\to G$ and $\pi^\rho\colon\tilde G^\rho\to G^\rho$ are the simply connected covers, there is an isomorphism $\tilde\varphi\colon\tilde G\to\tilde G^\rho$ with $\Gamma=\{(\pi(y),\pi^\rho(\tilde\varphi(y))):y\in\tilde G(\C)\}$.
\end{lemma}

\begin{proof}
Let $N_1=\{n\in G(\C):(n,1)\in\Gamma\}$, a closed subgroup of $G$, normal as the first projection of $\Gamma$ is $G$, and let $N$ be its identity component, a connected normal subgroup of $G_\C=\prod_vG_v$ and so the product of some of the factors. Suppose that $N\ne1$. By \cref{lem:transport-class}, $T_\gamma(\End^0(A_s)\otimes\C)T_\gamma^{-1}=gMg^{-1}$ for some $g\in G(\C)$, and $X_j=g^{-1}T_\gamma P_jT_\gamma^{-1}g$, $j=1,\dots,m$, is a basis of $M$. Choose $h'$ with $(g^{-1},h')\in\Gamma$. For $n\in N(\C)$ also $(ng^{-1},h')\in\Gamma$, and \cref{lem:rigid-paired-limit}\labelcref{it:pl-limit}, for the words of length $2$ made of the $i$-th and the $(m+j)$-th letters, gives the same right side for both pairs; so $\Tr(B_inX_jn^{-1})=\Tr(B_iX_j)$, and
\[
\Tr(XnYn^{-1})=\Tr(XY)\qquad\text{for all $X,Y\in M$ and $n\in N(\C)$.}
\]
As $N$ is a product of factors, $N(\C)$ is stable under ${}^*$ (\cref{lem:unitary}\labelcref{it:unitary-G}); so is $M$ (\cref{lem:unitary}\labelcref{it:unitary-M}), and \cref{lem:trace-form}\labelcref{it:tf-group} gives $N(\C)\subset D$. As $N$ is normal in $G$, $N(\C)=k^{-1}N(\C)k\subset k^{-1}Dk$ for every $k\in G(\C)$, so $N(\C)\subset D\cap k^{-1}Dk$, which is $D_0$ for general $k$, as $M$ is rigid. As $D_0\subset\End_G(V)$, $N$ commutes with $G$, so the connected semisimple group $N$ is commutative and $N=1$, a contradiction. So $N_1$ is finite.

The kernel of the second projection of $\Gamma$ is $N_1\times1$, so its image, a closed connected subgroup of $G^\rho$, has dimension $\dim\Gamma\ge\dim G$. By \cref{lem:rigid-dR-group}\labelcref{it:dR-conj}, $G^\rho$ is connected of dimension $\dim G$; so the image is $G^\rho$, $\dim\Gamma=\dim G$, and the kernel of the first projection is finite. A finite normal subgroup of a connected group is central, so both projections are central isogenies, and $\Gamma$ is semisimple, as $G$ is. If $\tilde\Gamma\to\Gamma$ is the simply connected cover, its composites with the two projections are the simply connected covers of $G$ and of $G^\rho$, which identifies $\tilde\Gamma$ with $\tilde G$ and with $\tilde G^\rho$. With $\tilde\varphi$ the resulting isomorphism $\tilde G\to\tilde G^\rho$, $\Gamma$, the image of $\tilde\Gamma$, is as stated.
\end{proof}

\subsection{The descent and the comparison}\label{sec:descent}

We compare the family with its conjugate by a rational isomorphism $\xi\colon V_\Q\to V'_\Q$ that intertwines the two projections of $\Gamma$ and whose conjugation is an isomorphism of Hodge structures between the commutants of the floors on the two sides (\cref{prop:comparison}), so that $\Gamma$ is the graph of an isomorphism $G\to G^\rho$ defined over $\Q$ (\cref{cor:descent}). In \cite[\S1.3]{JasAg} the graph is realized by a family of polarized isogenies between the two families; here $\xi$ takes its place, and it need not come from an isogeny. What is left of $\rho$ is the automorphism $\alpha=\operatorname{Ad}(\xi)^{-1}\circ\rho$ of $\End^0(A_{t_0})$, which fixes the endomorphisms of the generic fiber (\cref{lem:twist}); \cref{sec:twist-free,sec:holonomy,sec:residual,sec:holonomy-proof,sec:twist} work with $\xi$ and $\alpha$. On the way we extend the paired identity to words of every length (\cref{lem:paired-words}), show that the joint monodromy respects the Hodge structures, by Andr\'e's normality theorem (\cref{lem:paired-hodge}), and remove the endomorphisms of $A_t$ from the identity by unitarity (\cref{lem:paired-normal}). The comparison then rests on the matching of the representations of a joint group on the two commutants (\cref{thm:matching}), which \cref{sec:matching} proves. Throughout, $\rho\in\Hom(L,\Qbar)$ is fixed and the paired system for $\rho$ vanishes on the branch; the data on the branch are those defined before \cref{lem:rigid-paired-limit}, and $\pi$, $\pi^\rho$ and $\tilde\varphi$ are as in \cref{lem:rigid-goursat}.

\emph{The two sides.} Let $A^\rho$ be the conjugate abelian scheme over $S^\rho$, with fibers $A^\rho_{t_0}$ at $s_0^\rho$ and $A^\rho_s$ at $\rho(s)$, the conjugates of $A_{t_0}$ and $A_s$, and $C^\rho$ the conjugate of $C$ by $\rho|_K$. On the conjugate side we use primes: $V'_\Q=H_1(A^\rho_{t_0},\Q)$, with the polarization form $\psi'$, and $V'=V'_\Q\otimes\C$, which the comparison and the conjugate frame identify with $\mathcal H^\rho_{s_0^\rho}\otimes\C$ and with $\C^n$ (\cref{sec:rigid-setup}); $h'_0$ is the Hodge structure of $A^\rho_{t_0}$, $J'_0=h'_0(i)$, $Q'_0$ the Hermitian extension of its Hodge metric and $X^{*'}$ the adjoint for $Q'_0$; $M'=\End^0(A^\rho_{t_0})\otimes\C$, $D'$ is its commutant and $D'_0=D'\cap\End_{G^\rho}(V')$. Let $\mathfrak B=\End_{D_0}(V)$, $\mathfrak B'=\End_{D'_0}(V')$ and $E_\C=E\otimes\C$. Conjugation of endomorphisms gives isomorphisms of $\Q$-algebras $\End^0(A_{t_0})\to\End^0(A^\rho_{t_0})$ and $\End^0(A_s)\to\End^0(A^\rho_s)$, which in the de Rham frames apply $\rho$ to the entries of the matrices, so that $B'_i=\rho(B_i)$ and $P'_j=\rho(P_j)$; we write $\rho$ for both and extend them $\C$-linearly, to $\rho\colon M\to M'$ in particular. Let
\[
M_\gamma=T_\gamma(\End^0(A_s)\otimes\C)T_\gamma^{-1},\qquad M'_{\gamma'}=T'_{\gamma'}(\End^0(A^\rho_s)\otimes\C)T'^{-1}_{\gamma'},
\]
and let $\rho_\gamma\colon M_\gamma\to M'_{\gamma'}$ map $T_\gamma ZT_\gamma^{-1}$ to $T'_{\gamma'}\rho(Z)T'^{-1}_{\gamma'}$. By \cref{lem:transport-class}, $M_\gamma=gMg^{-1}$ for some $g\in G(\C)$. Let $h_\gamma$ and $h'_{\gamma'}$ be the Hodge structures of $A_s$ and $A^\rho_s$ transported along $\gamma$ and $\gamma'$ to $V_\R$ and $V'_\R$, and $\MT_0=\MT(A_{t_0}\times A^\rho_{t_0})\subset\GL(V_\Q)\times\GL(V'_\Q)$. For $r\ge1$, $r$-tuples $X$ and $Y$ of endomorphisms of $V$, or of $V'$, and an invertible $g$, we put
\[
\omega_g(X;Y)=X_1gY_1g^{-1}X_2gY_2g^{-1}\cdots X_rgY_rg^{-1},
\]
and maps such as $\rho$ act on tuples entrywise.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:paired-words}
The maps $\rho\colon M\to M'$ and $\rho_\gamma$ are isomorphisms of algebras that preserve traces, and
\begin{equation}\label{eq:paired-words}
\Tr\omega_g(X;Z)=\Tr\omega_{g'}(\rho X;\rho_\gamma Z)
\end{equation}
for all $r\ge1$, $X\in M^r$, $Z\in M_\gamma^r$ and $(g,g')\in\Gamma(\C)$.
\end{lemma}

\begin{proof}
The first assertion holds as conjugation is an isomorphism of $\Q$-algebras, and the trace on $H_1$ of an element of $\End^0$ is rational, so that it does not change when $\rho$ is applied to the entries of its matrix. Fix $(g,g')\in\Gamma(\C)$, and in $\End(V)\times\End(V')$ let $b_i=(B_i,B'_i)$ and $p_j=(gT_\gamma P_jT_\gamma^{-1}g^{-1},g'T'_{\gamma'}P'_jT'^{-1}_{\gamma'}g'^{-1})$. Let $\Sigma_k$ be the span of the values at these $2m$ elements of the words of length at most $k$. Then $\Sigma_{k+1}$ is spanned by $\Sigma_k$ and its products with the $b_i$ and the $p_j$, so $\Sigma_{k+1}=\Sigma_k$ implies $\Sigma_{k+2}=\Sigma_{k+1}$; as $\dim\Sigma_0=1$ and $\dim\Sigma_k\le2n^2$, $\Sigma_k=\Sigma_{2n^2}$ for all $k\ge2n^2$. The linear form $(x,x')\mapsto\Tr x-\Tr x'$ vanishes on $\Sigma_{2n^2}$ by \cref{lem:rigid-paired-limit}\labelcref{it:pl-limit}, hence on the values of all words. As the $B_i$ span $\End^0(A_{t_0})$ and the $P_j$ span $\End^0(A_s)$, and $\rho$ and $\rho_\gamma$ map $B_i$ and $T_\gamma P_jT_\gamma^{-1}$ to $B'_i$ and $T'_{\gamma'}P'_jT'^{-1}_{\gamma'}$, \eqref{eq:paired-words} follows by multilinearity.
\end{proof}

\begin{lemma}\label{lem:hodge-orbit}
Let $Y$ be a connected complex manifold with a holomorphic map to $C(\C)$, $y_0\in Y$ a point over $t_0$, and $\mathsf h$ the Hodge structure of the fiber of the abelian scheme at the image of a point of $Y$, transported to $V_\R$ along the image of a path in $Y$ to $y_0$. Then $\mathsf h$ is a point of $X_H^+$ with the same projection to $H_{2,\R}$ as $h_{t_0}$, it is determined by its projection to $H_{1,\R}$, and $\mathsf h=\operatorname{Ad}(k)\circ h_{t_0}$ for some $k\in G(\R)^+$.
\end{lemma}

\begin{proof}
By \cref{sec:product}, transport along such paths carries the Hodge structures of the fibers to points of the domain $X_H^+$, which we view as homomorphisms $\mathbb S\to H_\R$ from the Deligne torus. They lie on the continuation of the period map from $t_0$, which takes $t_0$ to $h_{t_0}$ and lies over $S_1\times\{x_2\}$. So $\mathsf h$ and $h_{t_0}$ lie in $X_H^+$, their projections to $H_{2,\R}$ are equal, and their projections to $H_{1,\R}$ lie in one connected component of their $H_1(\R)$-conjugacy class, on which $H_1(\R)^+$ acts transitively, as its orbits are open. As $G\to H_1$ is an isogeny, $G(\R)^+$ maps onto $H_1(\R)^+$, and there is $k\in G(\R)^+$ such that $\operatorname{Ad}(k)\circ h_{t_0}$ and $\mathsf h$ have the same projection to $H_{1,\R}$, and to $H_{2,\R}$, as $G$ maps trivially to $H_2$. A point of $X_H$ is determined by these two projections: if $h,\tilde h\in X_H$ have the same ones, then $c(z)=\tilde h(z)h(z)^{-1}$ is central in $H$, and it lies in $H^{\rm der}$, as all points of $X_H$ have the same image in the commutative group $H/H^{\rm der}$; so $c$ is a homomorphism from $\mathbb S$ to the finite group $Z(H)\cap H^{\rm der}$, hence trivial. So $\mathsf h=\operatorname{Ad}(k)\circ h_{t_0}$, and as all the points of the statement have the projection of $h_{t_0}$ to $H_{2,\R}$, each is determined by its projection to $H_{1,\R}$.
\end{proof}

\begin{lemma}\label{lem:paired-hodge}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:ph-rational} $\Gamma$ is defined over $\Q$, in $\GL(V_\Q)\times\GL(V'_\Q)$. The group $G^\rho$ is the Zariski closure of the monodromy group of $H_1(A^\rho,\Q)$ on $S^\rho(\C)$ at $s_0^\rho$; it is defined over $\Q$, lies in $\Sp(V'_\Q,\psi')$, and is the connected monodromy group of the abelian scheme over $C^\rho$. The Lie algebra of $\Gamma$ is the graph of an isomorphism $\varphi_*\colon\Lie G\to\Lie G^\rho$ of Lie algebras over $\Q$.
\item\label{it:ph-centre} $\MT_0$ normalizes $\Gamma$. So $\varphi_*$ is a morphism of Hodge structures for $\operatorname{Ad}\circ h_{t_0}$ and $\operatorname{Ad}\circ h'_0$, $G^\rho(\C)$ is stable under ${}^{*'}$, and $\varphi_*(X^*)=\varphi_*(X)^{*'}$ for $X\in\Lie G_\C$.
\item\label{it:ph-target} $\varphi_*$ is a morphism of Hodge structures for $\operatorname{Ad}\circ h_\gamma$ and $\operatorname{Ad}\circ h'_{\gamma'}$, that is, conjugation by $(h_\gamma(z),h'_{\gamma'}(z))$ preserves $\Lie\Gamma$ for $z\in\C^\times$. The same holds for $(h_w,h'_w)$, where, for $w\in W^\circ$ and a path $\delta$ in $W^\circ$ from $w_1$ to $w$, $h_w$ and $h'_w$ are the Hodge structures of the fibers at $\varpi(w)$ and $\varpi'(w)$ transported by $T_{w,\delta}$ and $T'_{w,\delta}$.
\item\label{it:ph-align} There is $(k,k')\in\Gamma(\R)^+$ with $h_\gamma=\operatorname{Ad}(k)\circ h_{t_0}$ and $h'_{\gamma'}=\operatorname{Ad}(k')\circ h'_0$. More generally, let $\mathsf h$ and $\mathsf h'$ be the Hodge structures of a fiber of $A$ over $S(\C)$ and of a fiber of $A^\rho$ over $S^\rho(\C)$, transported to $V_\R$ and $V'_\R$ along paths to $s_0$ and to $s_0^\rho$, such that conjugation by $(\mathsf h(z),\mathsf h'(z))$ preserves $\Lie\Gamma$ for $z\in\C^\times$. Then there is $(k,k')\in\Gamma(\R)^+$ with $\mathsf h=\operatorname{Ad}(k)\circ h_{t_0}$ and $\mathsf h'=\operatorname{Ad}(k')\circ h'_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:ph-rational} The group $\Gamma_0$ defined before \cref{lem:rigid-paired-limit} consists of pairs of monodromy operators of $H_1(A,\Q)$ on $S(\C)$ at $s_0$ and of $H_1(A^\rho,\Q)$ on $S^\rho(\C)$ at $s_0^\rho$, which preserve $V_\Q$ and $V'_\Q$; so its Zariski closure, and the identity component $\Gamma$ of the closure, are defined over $\Q$. The Zariski closure of the monodromy group of $S^\rho$ at $s_0^\rho$ lies in $G^\rho$ by \cref{lem:rigid-dR-group}\labelcref{it:dR-conj}, and it contains the second projection of $\Gamma$, which is $G^\rho$ by \cref{lem:rigid-goursat}. This proves the second assertion, its last part by \cref{lem:rigid-monodromy}\labelcref{it:mono-S} for $\tau=\rho|_K$, as $G^\rho$ is connected. By \cref{lem:rigid-goursat} the two projections of $\Gamma$ are isogenies, so their differentials are isomorphisms of Lie algebras over $\Q$, and $\Lie\Gamma$ is the graph of $\varphi_*=d\mathrm{pr}_2\circ(d\mathrm{pr}_1)^{-1}$.

\labelcref{it:ph-centre} Let $\mathbb V$ be the polarizable variation of Hodge structure on $W^{\nu\circ}$ given by $H_1$ of the pullbacks of $A$ and of $A^\rho$ by $\varpi$ and $\varpi'$, composed with $W^\nu\to W$. By \cref{lem:rigid-paired-limit}\labelcref{it:pl-maps}, $\varpi(\Delta_\theta)$ and $\varpi'(\Delta_\theta)$ lie in the branches at $s_0$ and at $s_0^\rho$, which are disks, $\varpi(\theta)=s_0$ and $\varpi'(\theta)=s_0^\rho$; so transport in $\mathbb V$ from $w_1$ to $\theta$ inside $\Delta_\theta$ has the matrices $T(a_1)$ and $T'(a_1R_1)$. The fiber of $\mathbb V$ at $\theta$ is $V_\Q\oplus V'_\Q$ with the Hodge structure of $A_{t_0}\times A^\rho_{t_0}$, whose Mumford--Tate group is $\MT_0$. As $\pi_1(W^\circ,w_1)$ maps onto $\pi_1(W^{\nu\circ},w_1)$, the monodromy group of $\mathbb V$ at $\theta$ is $\Gamma_0$, and its connected monodromy group is $\Gamma$. By Andr\'e's theorem \cite[\S5, Thm.~1]{And92}, $\Gamma$ is normal in the derived group of the generic Mumford--Tate group $H_{\mathbb V}$ of $\mathbb V$ at $\theta$, hence in $H_{\mathbb V}$, which contains the Mumford--Tate group of every fiber, transported to $\theta$ along any path, and $\MT_0$ in particular. So $\MT_0$ normalizes $\Gamma$ and $\Lie\Gamma$, and as $h_{t_0}\times h'_0$ factors through $\MT_0$,
\[
\varphi_*(h_{t_0}(z)Xh_{t_0}(z)^{-1})=h'_0(z)\varphi_*(X)h'_0(z)^{-1}\qquad(z\in\C^\times,\ X\in\Lie G_\C),
\]
which is the first assertion. For $X\in\Lie G_\C$, $X^\psi=-X$, as $G\subset\Sp(V_\Q,\psi)$, so $X^*=-J_0^{-1}\bar XJ_0$ (\cref{sec:unitary}); likewise $Y^{*'}=-J_0'^{-1}\bar YJ'_0$ for $Y\in\Lie G^\rho_\C$. As $\varphi_*$ is defined over $\Q$, it commutes with complex conjugation, and the display at $z=i$, with $J_0^{-1}=-J_0$, gives $\varphi_*(X^*)=\varphi_*(X)^{*'}$. By \cref{lem:unitary}\labelcref{it:unitary-G}, $\Lie G_\C$ is stable under ${}^*$, so $\Lie G^\rho_\C$ is stable under ${}^{*'}$, and so is $G^\rho(\C)$, which is generated by $\exp(\Lie G^\rho_\C)$, as $\exp(Y)^{*'}=\exp(Y^{*'})$.

\labelcref{it:ph-target} Let $w\in W^\circ$ and $\delta$ a path in $W^\circ$ from $w_1$ to $w$. By the definition of $T_{w,\delta}$ and $T'_{w,\delta}$ and by \cref{lem:rigid-paired-limit}\labelcref{it:pl-maps}, transport in $\mathbb V$ from $w$ to $\theta$, along $\delta^{-1}$ and then inside $\Delta_\theta$, has the matrices $T_{w,\delta}$ and $T'_{w,\delta}$, and it carries the Mumford--Tate group of the fiber at $w$ into $H_{\mathbb V}$, which normalizes $\Lie\Gamma$. So conjugation by $(h_w(z),h'_w(z))$ preserves $\Lie\Gamma$ for $z\in\C^\times$. For $w=\tilde\alpha(t)$ and $\delta=\delta_t$, $0<t\le t_1$, the two matrices are $T_\gamma\varepsilon_t$ and $T'_{\gamma'}\varepsilon'_t$. As $t\to0$, the Hodge structures at $\varpi(\tilde\alpha(t))$ and $\varpi'(\tilde\alpha(t))$, transported by $\varepsilon_t$ and $\varepsilon'_t$ inside the disks $\Delta$ and $\Delta'$ to $s$ and $\rho(s)$, tend to those of $A_s$ and $A^\rho_s$; so conjugation by $(h_\gamma(z),h'_{\gamma'}(z))$ preserves $\Lie\Gamma$.

\labelcref{it:ph-align} The first assertion is the case $(\mathsf h,\mathsf h')=(h_\gamma,h'_{\gamma'})$, by \labelcref{it:ph-target}. By \cref{lem:hodge-orbit}, with $Y=S(\C)$, $\mathsf h=\operatorname{Ad}(k_0)\circ h_{t_0}$ for some $k_0\in G(\R)^+$; as $\Gamma\to G$ is an isogeny, $\Gamma(\R)^+$ maps onto $G(\R)^+$, so there is $(k,k')\in\Gamma(\R)^+$ with $k=k_0$, and $\mathsf h=\operatorname{Ad}(k)\circ h_{t_0}$.

On the primed side, \cref{sec:product} applies to $C^\rho$ in its special closure, whose generic Mumford--Tate group we call $H'$; by \labelcref{it:ph-rational} the connected monodromy group is $G^\rho$, and $H'^{\rm ad}=H'_1\times H'_2$ with $H'_1$ the image of $G^\rho$. By \cref{lem:hodge-orbit} for $C^\rho$ in its special closure, with $Y=S^\rho(\C)$, $\mathsf h'$ and $h'_0$ lie in the connected domain of $H'$ that contains $h'_0$ and have the same projection to $H'_{2,\R}$, and $\mathsf h'$ is determined by its projection to $H'_{1,\R}$; so it suffices to show that $\mathsf h'$ and $\operatorname{Ad}(k')\circ h'_0$ have the same projection to $H'_{1,\R}$. The center of $G^\rho$ is central in $H'$, as $G^\rho$ is normal in $H'$, so $H'_1$ is the adjoint group of $G^\rho$, and the projection of a point $h$ to $H'_{1,\R}$ is given by $\operatorname{Ad}\circ h$ on $\Lie G^\rho$. As $(k,k')$ normalizes $\Lie\Gamma$, $\varphi_*\circ\operatorname{Ad}(k)=\operatorname{Ad}(k')\circ\varphi_*$, and by \labelcref{it:ph-centre} and the hypothesis on $(\mathsf h,\mathsf h')$, on $\Lie G^\rho$,
\begin{align*}
\operatorname{Ad}(\mathsf h'(z))&=\varphi_*\operatorname{Ad}(\mathsf h(z))\varphi_*^{-1}=\varphi_*\operatorname{Ad}(k)\operatorname{Ad}(h_{t_0}(z))\operatorname{Ad}(k)^{-1}\varphi_*^{-1}\\
&=\operatorname{Ad}(k')\operatorname{Ad}(h'_0(z))\operatorname{Ad}(k')^{-1}=\operatorname{Ad}(k'h'_0(z)k'^{-1})\qquad(z\in\C^\times).\qedhere
\end{align*}
\end{proof}

\begin{lemma}\label{lem:paired-normal}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:pn-adjoint} $\rho(X^*)=\rho(X)^{*'}$ for $X\in M$.
\item\label{it:pn-position} There is $(k_1,k'_1)\in\Gamma(\C)$ with $M_\gamma=k_1Mk_1^{-1}$ and $\rho_\gamma(k_1Yk_1^{-1})=k'_1\rho(Y)k'^{-1}_1$ for $Y\in M$; so $M'_{\gamma'}=k'_1M'k'^{-1}_1$.
\item\label{it:pn-words} For all $r\ge1$, $X,Y\in M^r$ and $(g,g')\in\Gamma(\C)$,
\begin{equation}\label{eq:paired-centre}
\Tr\omega_g(X;Y)=\Tr\omega_{g'}(\rho X;\rho Y).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:pn-adjoint} For $X\in\End^0(A_{t_0})$, $X^*$ is the Rosati image $X^\dagger$ (\cref{lem:unitary}\labelcref{it:unitary-M}), and the conjugate polarization defines the Rosati involution of $A^\rho_{t_0}$, so $\rho(X^*)=\rho(X^\dagger)=\rho(X)^\dagger=\rho(X)^{*'}$; both sides are conjugate-linear in $X$. In the same way $\rho_\gamma(Z^{*_\gamma})=\rho_\gamma(Z)^{*'_{\gamma'}}$ for $Z\in M_\gamma$, where ${}^{*_\gamma}$ and ${}^{*'_{\gamma'}}$ are the adjoints for the Hodge metrics of $A_s$ and $A^\rho_s$ transported along $\gamma$ and $\gamma'$; and $M_\gamma$ is stable under ${}^{*_\gamma}$, by \cref{lem:unitary}\labelcref{it:unitary-M} at $s$.

\labelcref{it:pn-position} Let $(k,k')$ be as in \cref{lem:paired-hodge}\labelcref{it:ph-align}. As $k\in G(\R)$ preserves $\psi$ and $h_\gamma(i)=kJ_0k^{-1}$, the transported Hodge metric of $A_s$ is $(v,w)\mapsto\langle k^{-1}v,k^{-1}w\rangle_0$, and $X^{*_\gamma}=k(k^{-1}Xk)^*k^{-1}$. So $N=k^{-1}M_\gamma k$ is stable under ${}^*$, and likewise $N'=k'^{-1}M'_{\gamma'}k'$ under ${}^{*'}$. Let $\rho_N\colon N\to N'$ map $Y$ to $k'^{-1}\rho_\gamma(kYk^{-1})k'$; by \labelcref{it:pn-adjoint}, $\rho_N(Y^*)=\rho_N(Y)^{*'}$. Applying \eqref{eq:paired-words} at $(gk^{-1},g'k'^{-1})$,
\[
\Tr\omega_g(X;Y)=\Tr\omega_{g'}(\rho X;\rho_NY)\qquad(X\in M^r,\ Y\in N^r,\ (g,g')\in\Gamma(\C)).
\]
As $M_\gamma$ is a $G(\C)$-conjugate of $M$, so is $N$. As $G(\C)$ is stable under ${}^*$ (\cref{lem:unitary}\labelcref{it:unitary-G}), \cref{lem:star}\labelcref{it:star-polar} gives $c\in G_u$ with $N=cMc^{-1}$, and $G_u$ is connected, so it is generated by $\exp(\mathfrak k)$, where $\mathfrak k$ is the space of skew-Hermitian elements of $\Lie G_\C$. So the connected Lie subgroup $\Gamma_u$ of $\Gamma(\C)$ with Lie algebra $\{(X,\varphi_*X):X\in\mathfrak k\}$ has first projection $G_u$, and its elements are unitary for $Q_0$ and $Q'_0$, by \cref{lem:paired-hodge}\labelcref{it:ph-centre}. Choose $c'$ with $(c,c')\in\Gamma_u$.

For $Y\in M$ let $a_0(Y)=\rho(Y)$ and $a_1(Y)=c'^{-1}\rho_N(cYc^{-1})c'$. Both are trace-preserving homomorphisms of algebras $M\to\End(V')$ that commute with the adjoints, as $c$ and $c'$ are unitary. The last display, with $r=1$, at $(c^{-1},c'^{-1})$ and with the letters $X\in M$ and $cYc^{-1}\in N$, gives, for $X,Y\in M$,
\[
\Tr(a_0(X)a_1(Y))=\Tr(\rho(X)c'^{-1}\rho_N(cYc^{-1})c')=\Tr(Xc^{-1}cYc^{-1}c)=\Tr(XY),
\]
so $a_1=a_0$ by \cref{lem:trace-form}\labelcref{it:tf-maps}. With $k_1=kc$ and $k'_1=k'c'$, this says $\rho_\gamma(k_1Yk_1^{-1})=k'_1\rho(Y)k'^{-1}_1$, and $M_\gamma=kNk^{-1}=k_1Mk_1^{-1}$.

\labelcref{it:pn-words} Put $Z=k_1Yk_1^{-1}$ in \eqref{eq:paired-words}. By \labelcref{it:pn-position},
\[
\omega_g(X;Z)=\omega_{gk_1}(X;Y)\quad\text{and}\quad\omega_{g'}(\rho X;\rho_\gamma Z)=\omega_{g'k'_1}(\rho X;\rho Y),
\]
and $(gk_1,g'k'_1)$ runs over $\Gamma(\C)$ with $(g,g')$.
\end{proof}

\begin{lemma}\label{lem:paired-conj}
Let $\tilde\rho$ be an automorphism of $\C$ that extends $\rho|_K$, acting on $\End(V)=M_n(\C)$ and on $\End(V')=M_n(\C)$ on the entries, in the frames at $s_0$ and at $s_0^\rho$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:pc-rigid} Every element of $E$ is the value at $t_0$ of a flat section of the endomorphisms of the local system $H_1(A_t,\Q)$ over $C$ that is a Hodge class at every point; $E_\C=M\cap\End_G(V)$, and $\tilde\rho$ maps $M$, $G(\C)$, $\End_G(V)$, $D$, $D_0$, $\mathfrak B$ and $E_\C$ onto $M'$, $G^\rho(\C)$, $\End_{G^\rho}(V')$, $D'$, $D'_0$, $\mathfrak B'$ and $\rho(E)\otimes\C$. So $M'$ is rigid for $G^\rho$: for all $h$ in a nonempty Zariski-open subset of $G^\rho(\C)$, $D'\cap hD'h^{-1}=D'_0$, and $M'$ and $hM'h^{-1}$ generate $\mathfrak B'$.
\item\label{it:pc-position} There are $(g,g')\in\Gamma(\C)$, with $g$ preserving $V_\Q$ and $g'$ preserving $V'_\Q$, and an invertible $\zeta\in\Hom(V_\Q,V'_\Q)$ such that $\zeta X\zeta^{-1}=\rho(X)$ and $\zeta gXg^{-1}\zeta^{-1}=g'\rho(X)g'^{-1}$ for $X\in M$. Moreover $\zeta\mathfrak B\zeta^{-1}=\mathfrak B'$ and $\zeta D_0\zeta^{-1}=D'_0$.
\item\label{it:pc-centre} The centers of $\mathfrak B$ and $\mathfrak B'$ lie in $E_\C$ and in $\rho(E)\otimes\C$, and $\rho$ maps the first onto the second.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:pc-rigid} An element of $\End^0(A_{t_0})$ that commutes with $G$ commutes with the monodromy of the abelian scheme over $C$, so it is the value at $t_0$ of a flat section of the endomorphisms of $H_1$ that is a Hodge class at $t_0$, hence at every point by the theorem of the fixed part; so it lies in $E$. Conversely $E\subset\End^0(A_{t_0})$ commutes with $H\supset G$, so its elements are such values. As $\End^0(A_{t_0})$ and $\End_G(V)$ are defined over $\Q$, $E_\C=M\cap\End_G(V)$. The map $\tilde\rho$ is a ring automorphism of $M_n(\C)$ that carries $\C$-subspaces to $\C$-subspaces of the same dimension, and commutants to commutants. The $B_i$ and the elements of $E$ have matrices over $K$, so $\tilde\rho$ maps $M$ onto $M'$ and $E_\C$ onto $\rho(E)\otimes\C$; by \cref{lem:rigid-dR-group}\labelcref{it:dR-G} it maps $G(\C)$, the zero set of equations over $K$, onto $G^\rho(\C)$, the zero set of their conjugates. So it maps $\End_G(V)$, $D$, $D_0$ and $\mathfrak B$ onto their primed counterparts, and nonempty Zariski-open subsets of $G(\C)$ onto nonempty Zariski-open subsets of $G^\rho(\C)$. The last assertion follows from the rigidity of $M$ and \cref{lem:unitary}\labelcref{it:unitary-gen}.

\labelcref{it:pc-position} By \cref{lem:unitary}\labelcref{it:unitary-gen} and \labelcref{it:pc-rigid}, the pairs $(g,g')\in\Gamma(\C)$ such that $M$ and $gMg^{-1}$ generate $\mathfrak B$, and $M'$ and $g'M'g'^{-1}$ generate $\mathfrak B'$, form a nonempty Zariski-open subset of the irreducible $\Gamma$, as both projections of $\Gamma$ are onto. The subgroup $\Gamma_0\cap\Gamma(\C)$ has finite index in $\Gamma_0$, so it is Zariski dense in $\Gamma$, and its elements preserve $V_\Q$ and $V'_\Q$; we take $(g,g')$ in it and in this open set. By \eqref{eq:paired-centre}, the representations of the free algebra on $2m$ letters on $V$, by the $B_i$ and the $gB_ig^{-1}$, and on $V'$, by the $B'_i$ and the $g'B'_ig'^{-1}$, have equal traces. Their images $\mathfrak B$ and $\mathfrak B'$ are semisimple, so they are semisimple modules, and they are isomorphic. (The image of the free algebra in $\End(V\oplus V')$ is semisimple, as $V\oplus V'$ is a faithful semisimple module, and the trace on $V$, or on $V'$, of a primitive central idempotent of this image is the dimension of the corresponding simple module times its multiplicity.) So the linear equations $xB_i=B'_ix$ and $xgB_ig^{-1}=g'B'_ig'^{-1}x$ in $x\in\Hom(V_\Q,V'_\Q)$, which have rational coefficients, have an invertible complex solution, hence an invertible rational one $\zeta$: for linear equations with coefficients in a field $k\subset\C$, the determinant is a polynomial over $k$ on the space of their solutions over $k$ that does not vanish identically on its complexification, so it is nonzero at some solution over $k$. Then $\operatorname{Ad}\zeta$ maps $\mathfrak B$, which $M$ and $gMg^{-1}$ generate, onto $\mathfrak B'$, and so it maps its commutant $D_0$ onto $D'_0$.

\labelcref{it:pc-centre} The group $\MT(A_{t_0})\subset H$ centralizes $M$ and normalizes $G$, so it normalizes $D$, $\End_G(V)$, $D_0$ and $\mathfrak B$. Being connected, it fixes each primitive idempotent of the center of $\mathfrak B$, which therefore lies in the commutant $M$ of $\MT(A_{t_0})$, and it lies in the commutant $D_0\subset\End_G(V)$ of $\mathfrak B$. So the center of $\mathfrak B$ lies in $E_\C$ by \labelcref{it:pc-rigid}, and, applying $\tilde\rho$, that of $\mathfrak B'$ lies in $\rho(E)\otimes\C$. As $\operatorname{Ad}\zeta$ maps $\mathfrak B$ onto $\mathfrak B'$ and is $\rho$ on $M$, $\rho$ maps the first center onto the second.
\end{proof}

\emph{The joint group.} By \cref{lem:paired-hodge}\labelcref{it:ph-centre}, $\MT_0$ normalizes $\Gamma$, so $\Gamma^\sharp=\Gamma\cdot\MT_0$ is a connected algebraic subgroup of $\GL(V_\Q)\times\GL(V'_\Q)$, defined over $\Q$. Its projections normalize $\mathfrak B$ and $\mathfrak B'$: $G(\C)\subset\mathfrak B$ and $G^\rho(\C)\subset\mathfrak B'$ by \cref{lem:unitary}\labelcref{it:unitary-gen} and \cref{lem:paired-conj}\labelcref{it:pc-rigid}, and the projections $\MT(A_{t_0})$ and $\MT(A^\rho_{t_0})$ of $\MT_0$ centralize $M$ and $M'$ and normalize $G$ and $G^\rho$, so they normalize $D_0$, $D'_0$, $\mathfrak B$ and $\mathfrak B'$. For $z\in\C^\times$, $\Gamma^\sharp(\R)$ contains $(h_{t_0}(z),h'_0(z))$, and also $(h_\gamma(z),h'_{\gamma'}(z))$, by \cref{lem:paired-hodge}\labelcref{it:ph-align}.

For $(Y_1,Y_2)\in\Lie\Gamma^\sharp_\C$, $\operatorname{ad}Y_1$ is a derivation of the semisimple algebra $\mathfrak B$, hence inner. Let $Y_1^\natural$ be the element of $\mathfrak B$ with $[Y_1^\natural,Y]=[Y_1,Y]$ for $Y\in\mathfrak B$ and $\Tr(zY_1^\natural)=0$ for $z$ in the center of $\mathfrak B$; it exists and is unique, as the elements of $\mathfrak B$ that induce $\operatorname{ad}Y_1$ form a coset of the center, which is spanned by idempotents of nonzero trace. These conditions are linear and defined over $\Q$, as $\mathfrak B$ and its center are, so $Y_1^\natural$ is rational when $Y_1$ is. For $Y_1\in\Lie G_\C$, $Y_1^\natural=Y_1$: $Y_1$ lies in $\mathfrak B$, and $\Tr(zY_1)=0$ for $z$ in the center, which lies in $\End_G(V)$ and so commutes with $\Lie G$, as $\Lie G$ is its own derived algebra. We define $Y_2^\natural\in\mathfrak B'$ in the same way. The conjugations by $\Gamma^\sharp$ make $\mathfrak B$ and $\mathfrak B'$ representations of $\Gamma^\sharp$, and the vanishing of the paired system makes them isomorphic, compatibly with $\rho$ on $E$:

\begin{theorem}\label{thm:matching}
Suppose that the paired system for $\rho$ vanishes on the branch, and let $\mathfrak B$, $\mathfrak B'$, $E$ and $\Gamma^\sharp$ be as above. There is an isomorphism of algebras $\Psi\colon\mathfrak B\to\mathfrak B'$ with $\Psi(e)=\rho(e)$ for $e\in E$ and $\Psi(j_1Yj_1^{-1})=j_2\Psi(Y)j_2^{-1}$ for $Y\in\mathfrak B$ and $(j_1,j_2)\in\Gamma^\sharp(\C)$.
\end{theorem}

We prove \cref{thm:matching} in \cref{sec:matching}.

\begin{proposition}\label{prop:comparison}
There is an invertible $\xi\in\Hom(V_\Q,V'_\Q)$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:cmp-group} $\xi g\xi^{-1}=g'$ for $(g,g')\in\Gamma(\C)$.
\item\label{it:cmp-generic} $\xi e\xi^{-1}=\rho(e)$ for $e\in E$.
\item\label{it:cmp-hodge} $\xi D_0\xi^{-1}=D'_0$, $\xi\mathfrak B\xi^{-1}=\mathfrak B'$, and $\xi j_1Yj_1^{-1}\xi^{-1}=j_2\xi Y\xi^{-1}j_2^{-1}$ for $Y\in\mathfrak B$ and $(j_1,j_2)\in\Gamma^\sharp(\C)$. In particular $\operatorname{Ad}(\xi)\colon\mathfrak B\to\mathfrak B'$ is an isomorphism of rational Hodge structures for $\operatorname{Ad}\circ h_{t_0}$ and $\operatorname{Ad}\circ h'_0$, and for $\operatorname{Ad}\circ h_\gamma$ and $\operatorname{Ad}\circ h'_{\gamma'}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $1_1,\dots,1_q$ be the primitive idempotents of the center of $\mathfrak B$. By \cref{lem:paired-conj}\labelcref{it:pc-centre} they lie in $E_\C$, and the $1'_i=\rho(1_i)$ are those of the center of $\mathfrak B'$; as $\operatorname{Ad}\zeta$ is $\rho$ on $M$, $\zeta1_i\zeta^{-1}=1'_i$. As $\mathfrak B$ and $D_0$ are each other's commutants, $1_iV=T_i\otimes L_i$ with $\mathfrak B1_i=\End(T_i)\otimes1$ and $D_01_i=1\otimes\End(L_i)$, and likewise $1'_iV'=T'_i\otimes L'_i$. By the Skolem--Noether theorem, $\Psi$, which maps $1_i$ to $\rho(1_i)=1'_i$, is $\operatorname{Ad}(y_i\otimes1)$ on $\mathfrak B1_i$ for a linear isomorphism $y_i\colon T_i\to T'_i$, and $\operatorname{Ad}\zeta$, which maps $D_01_i$ onto $D'_01'_i$, is $\operatorname{Ad}(1\otimes l_i)$ there for a linear isomorphism $l_i\colon L_i\to L'_i$. Let $\xi_\C=\sum_iy_i\otimes l_i\colon V\to V'$, so that $\operatorname{Ad}\xi_\C$ is $\Psi$ on $\mathfrak B$ and $\operatorname{Ad}\zeta$ on $D_0$; in particular $\Psi$ preserves traces. For $(Y_1,Y_2)\in\Lie\Gamma^\sharp_\C$, differentiating the equivariance of $\Psi$ gives $\Psi([Y_1^\natural,Y])=\Psi([Y_1,Y])=[Y_2^\natural,\Psi(Y)]$ for $Y\in\mathfrak B$, so $\Psi(Y_1^\natural)-Y_2^\natural$ lies in the center of $\mathfrak B'$; its trace against each $1'_i$ is $\Tr(1_iY_1^\natural)-\Tr(1'_iY_2^\natural)=0$, so $\Psi(Y_1^\natural)=Y_2^\natural$. Hence $\xi_\C$ is an invertible solution of the linear equations
\begin{equation}\label{eq:comparison}
xD=\zeta D\zeta^{-1}x,\qquad xY_1^\natural=Y_2^\natural x,\qquad xe=\rho(e)x
\end{equation}
in $x\in\Hom(V,V')$, for $D\in D_0$, $(Y_1,Y_2)\in\Lie\Gamma^\sharp$ and $e\in E$. With $D$ and $(Y_1,Y_2)$ in the rational forms of $D_0$ and $\Lie\Gamma^\sharp$, these equations have rational coefficients, so, as in the proof of \cref{lem:paired-conj}\labelcref{it:pc-position}, they have an invertible rational solution $\xi$.

The last equations in \eqref{eq:comparison} give \labelcref{it:cmp-generic}. By the first, $\xi D_0\xi^{-1}=\zeta D_0\zeta^{-1}=D'_0$, so $\xi\mathfrak B\xi^{-1}=\mathfrak B'$, the commutants. By the second, $\operatorname{Ad}\xi$ carries $\operatorname{ad}Y_1=\operatorname{ad}Y_1^\natural$ on $\mathfrak B$ to $\operatorname{ad}Y_2$ on $\mathfrak B'$ for $(Y_1,Y_2)\in\Lie\Gamma^\sharp$; as $\Gamma^\sharp$ is connected, $\operatorname{Ad}\xi$ carries conjugation by $j_1$ on $\mathfrak B$ to conjugation by $j_2$ on $\mathfrak B'$ for $(j_1,j_2)\in\Gamma^\sharp(\C)$. Applied to $(h_{t_0}(z),h'_0(z))$ and $(h_\gamma(z),h'_{\gamma'}(z))$, which lie in $\Gamma^\sharp(\R)$, this gives \labelcref{it:cmp-hodge}. For $(Y,\varphi_*Y)\in\Lie\Gamma$, $Y^\natural=Y$ and $(\varphi_*Y)^\natural=\varphi_*Y$, so $\xi Y\xi^{-1}=\varphi_*Y$; as $\Gamma$ is connected, this gives \labelcref{it:cmp-group}.
\end{proof}

The map $\xi$ itself need not be a morphism of Hodge structures, so it need not come from an isogeny between $A_{t_0}$ and $A^\rho_{t_0}$. Suppose, for instance, that the family has a constant factor $A_1$, up to isogeny, that is an elliptic curve with complex multiplication by an imaginary quadratic field $F$, so that $F$ acts on the tangent space of $A_1$ through a subfield $F_1$ of $K$, and that $\rho$ is not the identity on $F_1$. Let $e_1\in E$ be the projection onto $H_1(A_1,\Q)$, and $f\in F\smallsetminus\Q$, acting on $H_1(A_1,\Q)$ and by $0$ on the kernel of $e_1$, so that $f\in E$. It acts on the tangent spaces of $A_1$ and of $A_1^\rho$ by complex conjugate numbers $c$ and $\bar c$, and its eigenlines in $H_1(A_1,\C)$ are the two summands of the Hodge decomposition, the one for $c$ mapping onto the tangent space. By \labelcref{it:cmp-generic}, $\xi$ maps $e_1V=H_1(A_1,\C)$ onto $\rho(e_1)V'=H_1(A_1^\rho,\C)$, and the eigenline of $f$ for $c$ onto that of $\rho(f)$ for $c$, which is the summand of the Hodge decomposition of $H_1(A_1^\rho,\C)$ that maps to $0$ in the tangent space. So no map with property \labelcref{it:cmp-generic} is a morphism of Hodge structures.

\begin{corollary}\label{cor:descent}
The group $G^\rho$ is $\xi G\xi^{-1}$, and $\Gamma$ is the graph of the isomorphism $\varphi=\operatorname{Ad}(\xi)|_G\colon G\to G^\rho$, which is defined over $\Q$ and depends only on $\Gamma$. Moreover $\varphi\circ\pi=\pi^\rho\circ\tilde\varphi$, and $\ker\pi=\tilde\varphi^{-1}(\ker\pi^\rho)$.
\end{corollary}

\begin{proof}
As the first projection of $\Gamma$ is $G$, \cref{prop:comparison}\labelcref{it:cmp-group} gives
\[
\Gamma(\C)=\{(g,\xi g\xi^{-1}):g\in G(\C)\}.
\]
So the second projection $G^\rho$ is $\xi G\xi^{-1}$, and $\Gamma$ is the graph of $\varphi$, which is defined over $\Q$, as $\xi$ is, and is determined by $\Gamma$. By \cref{lem:rigid-goursat}, $(\pi(y),\pi^\rho(\tilde\varphi(y)))\in\Gamma(\C)$ for $y\in\tilde G(\C)$, so $\varphi(\pi(y))=\pi^\rho(\tilde\varphi(y))$; as $\varphi$ is injective, $\pi(y)=1$ if and only if $\pi^\rho(\tilde\varphi(y))=1$.
\end{proof}

\begin{lemma}\label{lem:auto-transfer}
Let $\tau\in\Hom(K,\Qbar)$, $h'_0$ the Hodge structure of $A^\tau_{t_0}$ on $V'_\Q=H_1(A^\tau_{t_0},\Q)$, $V'=V'_\Q\otimes\C$, and $\xi'\in\Hom(V_\Q,V'_\Q)$ invertible. Suppose that $\operatorname{Ad}\xi'$ maps $\mathfrak B$ onto a subalgebra $\mathfrak B'$ of $\End(V')$ that contains $\End^0(A^\tau_{t_0})$, carries $\operatorname{Ad}h_{t_0}(z)$ on $\mathfrak B$ to $\operatorname{Ad}h'_0(z)$ on $\mathfrak B'$ for $z\in\C^\times$, and maps $e$ to its conjugate $\tau(e)$ for $e\in E$. Then $\alpha'(e)=\xi'^{-1}\tau(e)\xi'$ defines an automorphism $\alpha'$ of the $\Q$-algebra $\End^0(A_{t_0})$ that fixes $E$ pointwise.
\end{lemma}

\begin{proof}
The algebras $\End^0(A_{t_0})\subset M\subset\mathfrak B$ and $\End^0(A^\tau_{t_0})\subset\mathfrak B'$ are the rational elements of $\mathfrak B$ and of $\mathfrak B'$ fixed by $\operatorname{Ad}h_{t_0}(z)$ and by $\operatorname{Ad}h'_0(z)$ for all $z\in\C^\times$, and $\operatorname{Ad}(\xi')^{-1}$, which is rational, maps the second onto the first. As $e\mapsto\tau(e)$ is an isomorphism of $\Q$-algebras from $\End^0(A_{t_0})$ onto $\End^0(A^\tau_{t_0})$, $\alpha'$ is an automorphism of $\End^0(A_{t_0})$; it fixes $E$, as $\xi'^{-1}\tau(e)\xi'=e$ for $e\in E$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:words-normalizer}
Let $\alpha'$ be an automorphism of the algebra $M$ with
\[
\Tr(X\,hYh^{-1})=\Tr(\alpha'(X)\,h\alpha'(Y)h^{-1})\qquad(X,Y\in M,\ h\in G(\C)).
\]
Then $\alpha'(nYn^{-1})=n\alpha'(Y)n^{-1}$ for $Y\in M$ and $n\in G(\C)$ with $nMn^{-1}=M$.
\end{lemma}

\begin{proof}
Let $n$ be as stated and $X,Y\in M$. The identity at $h=n$, and at $h=1$ with $nYn^{-1}\in M$ in place of $Y$, gives
\[
\Tr(\alpha'(X)\,n\alpha'(Y)n^{-1})=\Tr(XnYn^{-1})=\Tr(\alpha'(X)\,\alpha'(nYn^{-1})).
\]
As $\alpha'(M)=M$, $n\alpha'(Y)n^{-1}$ lies in $M$, and the trace form is nondegenerate on $M$, which is stable under ${}^*$ (\cref{lem:unitary}\labelcref{it:unitary-M}); so $n\alpha'(Y)n^{-1}=\alpha'(nYn^{-1})$.
\end{proof}

\begin{lemma}\label{lem:twist}
Let $\alpha(e)=\xi^{-1}\rho(e)\xi$ for $e\in\End^0(A_{t_0})$, and extend $\alpha$ $\C$-linearly to $M$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:tw-auto} $\alpha$ is an automorphism of the $\Q$-algebra $\End^0(A_{t_0})$ that fixes $E$ pointwise, and so maps $e\End^0(A_{t_0})e'$ onto itself for all idempotents $e,e'\in E$.
\item\label{it:tw-words} $\Tr\omega_h(X;Y)=\Tr\omega_h(\alpha X;\alpha Y)$ for all $r\ge1$, $X,Y\in M^r$ and $h\in G(\C)$; and $\alpha(nYn^{-1})=n\alpha(Y)n^{-1}$ for $Y\in M$ and $n\in G(\C)$ with $nMn^{-1}=M$.
\item\label{it:tw-target} Let $\xi_s=T'^{-1}_{\gamma'}\xi T_\gamma\colon H_1(A_s,\Q)\to H_1(A^\rho_s,\Q)$ and $\alpha_s(e)=\xi_s^{-1}\rho(e)\xi_s$ for $e\in\End^0(A_s)$. Then $\alpha_s$ is an automorphism of the $\Q$-algebra $\End^0(A_s)$ that fixes $T_\gamma^{-1}ET_\gamma$ pointwise, and
\[
T_\gamma\alpha_s(e)T_\gamma^{-1}=g\,\alpha(g^{-1}T_\gamma eT_\gamma^{-1}g)\,g^{-1}
\]
for every $g\in G(\C)$ with $M_\gamma=gMg^{-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:tw-auto} By \cref{prop:comparison}\labelcref{it:cmp-hodge}, at the pairs $(h_{t_0}(z),h'_0(z))\in\Gamma^\sharp(\R)$, and \labelcref{it:cmp-generic}, \cref{lem:auto-transfer} applies to $\xi$, with $\tau=\rho|_K$ and $\mathfrak B'\supset M'$; so $\alpha$ is an automorphism of $\End^0(A_{t_0})$ that fixes $E$ pointwise.

\labelcref{it:tw-words} By \cref{prop:comparison}\labelcref{it:cmp-group}, $g'=\xi g\xi^{-1}$ for $(g,g')\in\Gamma(\C)$, and $\rho(X)=\xi\alpha(X)\xi^{-1}$ for $X\in M$; so $\omega_{g'}(\rho X;\rho Y)=\xi\,\omega_g(\alpha X;\alpha Y)\,\xi^{-1}$, and \eqref{eq:paired-centre} gives the first assertion, as the first projection of $\Gamma$ is $G$. The second assertion follows from the first, with $r=1$, by \cref{lem:words-normalizer}, as $\alpha$ is an automorphism of $M$ by \labelcref{it:tw-auto}.

\labelcref{it:tw-target} For $e\in\End^0(A_s)$, $T'_{\gamma'}\rho(e)T'^{-1}_{\gamma'}=\rho_\gamma(T_\gamma eT_\gamma^{-1})$ lies in $M'_{\gamma'}=k'_1M'k'^{-1}_1\subset\mathfrak B'$ (\cref{lem:paired-normal}\labelcref{it:pn-position}), is rational, and is fixed by $\operatorname{Ad}h'_{\gamma'}(z)$ for $z\in\C^\times$. By \cref{prop:comparison}\labelcref{it:cmp-hodge}, $\xi^{-1}T'_{\gamma'}\rho(e)T'^{-1}_{\gamma'}\xi=T_\gamma\alpha_s(e)T_\gamma^{-1}$ is rational and fixed by $\operatorname{Ad}h_\gamma(z)$, so $\alpha_s(e)\in\End^0(A_s)$, and $\alpha_s$ is an automorphism of $\End^0(A_s)$. For $Y\in M$, by \cref{lem:paired-normal}\labelcref{it:pn-position} and \cref{prop:comparison}\labelcref{it:cmp-group},
\[
\xi^{-1}\rho_\gamma(k_1Yk_1^{-1})\xi=\xi^{-1}k'_1\rho(Y)k'^{-1}_1\xi=k_1\alpha(Y)k_1^{-1},
\]
which is the formula for $g=k_1$. Every other $g$ is $k_1n$ with $nMn^{-1}=M$, and \labelcref{it:tw-words} gives the formula for it. For $e\in E$, $g^{-1}eg=e=\alpha(e)$, so the formula shows that $\alpha_s$ fixes $T_\gamma^{-1}eT_\gamma$.
\end{proof}

\subsection{Untwisted summands}\label{sec:twist-free}

We split $V$ by the central idempotents of $\End^0(A_{t_0})$ that commute with $G$. On a summand on which $\alpha$ is conjugation by an element of $E_\C^\times$, an algebraic comparison $y$ intertwines the transported endomorphisms of $A_s$ with their conjugates $\fP$-adically at the places $\fP$ over places of kind (c) with $\sigma_\fP|_L=\rho$ (\cref{lem:twisted-comparison}). Then $y^{-1}$ composed with the Frobenius of the reduction commutes on the summand with the endomorphisms of $A_{t_0}$ and the transported ones of $A_s$, so at a place of kind (c2) it commutes with $G$; but the image of Frobenius modulo $p$, the annihilator of the invariant differentials, is not stable under $G$ if $G$ acts nontrivially on the summand. This puts $p$ in a finite set (\cref{prop:untwisted}). Throughout, the paired system for $\rho$ vanishes on the branch, with the notation of \cref{sec:descent}.

\emph{Summands.} Let $Z_0$ be the algebra of central elements of $\End^0(A_{t_0})$ that commute with $G$. By \cref{lem:paired-conj}\labelcref{it:pc-rigid} it lies in $E$, hence in the center $Z_E$ of $E$, and as a subalgebra of the center of the semisimple algebra $\End^0(A_{t_0})$ it is a product of number fields. Let $\varepsilon$ be a primitive idempotent of $Z_0$. Then $\varepsilon V$ is stable under $G$ and $\End^0(A_{t_0})$, and $\alpha(\varepsilon)=\varepsilon$, so $\alpha$ maps $\varepsilon\End^0(A_{t_0})$ onto itself (\cref{lem:twist}\labelcref{it:tw-auto}). We call $\varepsilon V$ \emph{untwisted} if there is $w\in E_\C^\times$ with
\[
\alpha(e)=wew^{-1}\qquad(e\in\varepsilon\End^0(A_{t_0})),
\]
for instance if $\alpha$ is the identity on $\varepsilon\End^0(A_{t_0})$. The element $\varepsilon$ of $E$ is the value at $s_0$ of a flat section that is a Hodge class at every point (\cref{lem:paired-conj}\labelcref{it:pc-rigid}), so $\varepsilon_s=T_\gamma^{-1}\varepsilon T_\gamma$ lies in $\End^0(A_s)$; it is central there, as $\varepsilon$ commutes with $G(\C)$ and with $M$, hence with $M_\gamma=gMg^{-1}$.

Let $\mathcal F_0\subset\mathcal H_{s_0}$ be the annihilator of $H^0(A_{t_0},\Omega^1)$, as in \eqref{eq:toric-fil}, and $\langle G\rangle^{\rm dR}\subset\End(\mathcal H_{s_0})$ the commutant of $\Sigma_0$, a $K$-form of $\langle G\rangle$ (\cref{lem:floor}\labelcref{it:floor-forms}).

\needspace{4\baselineskip}
\begin{lemma}\label{lem:witness}
If $G$ acts nontrivially on $\varepsilon V$, there are $\lambda\in\langle G\rangle^{\rm dR}$ and $f\in\varepsilon\mathcal F_0$ with $\lambda f\notin\mathcal F_0$.
\end{lemma}

\begin{proof}
We use the notation before \cref{prop:toric}, over $\C$. As $\varepsilon\in Z_E$, $\varepsilon=\sum_\chi\chi(\varepsilon)e_\chi$ with $\chi(\varepsilon)\in\{0,1\}$, and as $\varepsilon$ is rational, the set of the $\chi$ with $\chi(\varepsilon)=1$ is stable under $\Gal(\Qbar/\Q)$. The $e_\chi$ with trivial constituent sum to the projection onto $V_{\rm fix}$, on which $G$ acts trivially, so one of these $\chi$ has a nontrivial constituent, and by \cref{lem:idempotents}\labelcref{it:id-conj} one of them, $\chi$ say, has an active constituent $a$. Let $v\in J_a$ be active. By \cref{lem:active}\labelcref{it:active-two}, $d\mu_0(1)$ has both eigenvalues $0$ and $1$ on $R_a\otimes U_a$, and its eigenspace $\mathcal F_0\otimes\C$ meets $R_a\otimes U_a$ in $E_a\otimes R'_a\otimes U_a$, where $R_a=R_{a,v}\otimes R'_a$ and $E_a$ is a nonzero proper subspace of $R_{a,v}$. As $e_\chi\in\End^0(A_{t_0})\otimes\Qbar$ preserves $\mathcal F_0\otimes\C$, and $e_\chi V=R_a\otimes W_\chi\ne0$,
\[
e_\chi(\mathcal F_0\otimes\C)=(\mathcal F_0\otimes\C)\cap(R_a\otimes W_\chi)=E_a\otimes R'_a\otimes W_\chi.
\]
Let $f=b\otimes r\otimes u$ with nonzero $b\in E_a$, $r\in R'_a$ and $u\in W_\chi$, and $\lambda=(\lambda_0\otimes1)\otimes1$, an element of $\End(R_a)\otimes1\subset\langle G\rangle$, with $\lambda_0\in\End(R_{a,v})$ and $\lambda_0b\notin E_a$. Then $f\in\varepsilon(\mathcal F_0\otimes\C)$ and $\lambda f\notin\mathcal F_0\otimes\C$. So the bilinear map $(\lambda,f)\mapsto\lambda f$ from $\langle G\rangle^{\rm dR}\times\varepsilon\mathcal F_0$ to $\mathcal H_{s_0}/\mathcal F_0$ is nonzero after extension of scalars to $\C$, hence nonzero.
\end{proof}

\emph{The conjugate family as a pullback.} Let $S_0^\rho$ and $A_0^\rho$ be the conjugates by $\rho|_K$ of $S_0$ and of its abelian scheme $A_0$, and $t_0^\rho$ the image of $s_0^\rho$ in $S_0^\rho$. As $A$ is the pullback of $A_0$, $A^\rho$ is the pullback of $A_0^\rho$. The cover $S$ and, for each $\tau\in\Hom(K,\Qbar)$, a finite list of morphisms $\vartheta\colon S\to S_0^\tau$ with $\vartheta(s_0)=t_0^\tau$, each defined over $K$, are fixed in \cref{sec:residual}, before the chart data of \cref{sec:rigid-local}, which are built from them. If the paired system for some $\rho$ vanishes on a branch, then $\vartheta\circ\varpi$ is the image of $\varpi'$ in $S_0^\rho$ for some $\vartheta$ of the list for $\rho|_K$, and for each $\vartheta$ of the list the monodromy group of $H_1(A,\Q)\oplus H_1(\vartheta^*A_0^\tau,\Q)$ on $S(\C)$ at $s_0$ has connected Zariski closure (\cref{lem:list}). For $\vartheta$ in the list for $\rho|_K$ let $\mathcal H_\vartheta=H_1^{\rm dR}(\vartheta^*A_0^\rho/S)$, with its Gauss--Manin connection; its fiber at $s_0$ is $\mathcal H^\rho_{s_0^\rho}$. Let $\Sigma_\vartheta\subset\Hom(\mathcal H_{s_0},\mathcal H^\rho_{s_0^\rho})$ be the $K$-space of the values at $s_0$ of the horizontal sections of $\Hom(\mathcal H,\mathcal H_\vartheta)$ over $S$.

\begin{lemma}\label{lem:horizontal}
Let $\vartheta$ be a morphism of the list for $\rho|_K$ such that $\vartheta\circ\varpi$ is the image of $\varpi'$ in $S_0^\rho$. Then $\vartheta(s)$ is the image of $\rho(s)$, the transport of $\mathcal H_\vartheta$ along the path $\gamma$ defined before \cref{lem:rigid-paired-limit} has the matrix $T'_{\gamma'}$, and we use on the fiber $H_1^{\rm dR}(A^\rho_s)$ of $\mathcal H_\vartheta$ at $s$ the conjugate frame at $\rho(s)$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:hz-group} $\Gamma$ is the Zariski closure of the monodromy group of $H_1(A,\Q)\oplus H_1(\vartheta^*A_0^\rho,\Q)$ on $S(\C)$ at $s_0$.
\item\label{it:hz-section} $\Sigma_\vartheta\otimes_K\C$ is the space of the $y\in\Hom(V,V')$ with $yg=\varphi(g)y$ for $g\in G(\C)$. For $y\in\Sigma_\vartheta\otimes_K\Qbar$, the horizontal section $\mathbf y$ of $\Hom(\mathcal H,\mathcal H_\vartheta)$ over $S\otimes_K\Qbar$ with $\mathbf y(s_0)=y$ satisfies
\[
\mathbf y(s)=T'^{-1}_{\gamma'}\,y\,T_\gamma\ \text{ in }M_n(\C),\qquad\mathbf y(s)=T'(aR)^{-1}\,y\,T(a)\ \text{ $\fP$-adically}
\]
at every place $\fP$ over a place of kind \textup{(c)} with $\sigma_\fP|_L=\rho$. In particular, if $y$ is invertible, $Q\in\End^0(A_s)$, $Q'\in\End^0(A^\rho_s)$ and $yT_\gamma QT_\gamma^{-1}y^{-1}=T'_{\gamma'}Q'T'^{-1}_{\gamma'}$, then $y\,Y(a)Q\,y^{-1}=Y'(aR)Q'$ $\fP$-adically.
\end{enumerate}
\end{lemma}

\begin{proof}
As $A^\rho$ is the pullback of $A_0^\rho$, the hypothesis identifies $\varpi'^*\mathcal H^\rho$ with $\varpi^*\mathcal H_\vartheta$, with their connections; at $z$, where $\varpi(z)=s$ and $\varpi'(z)=\rho(s)$, it gives the first assertion.

\emph{Paths.} Let $\gamma$, $\gamma'$, $\Delta$, $\Delta'$, $t_1$, $\delta_1$, $w_1$, $\tilde\alpha$ and the ball $\Delta_\theta$, which contains $w_1$, be as defined before \cref{lem:rigid-paired-limit}, and $\delta_0$ a path in $\Delta_\theta$ from $w_1$ to $\theta$. The path $\gamma$ is a path in $\Delta$ from $s$ to $\varpi(\tilde\alpha(t_1))$, which is homotopic in $\Delta$ to $\varpi\circ\tilde\alpha|_{[0,t_1]}$, followed by $\varpi\circ\delta_1^{-1}$ and by the branch from $\varpi(w_1)$ to $s_0$, which is homotopic in the branch, a disk, to $\varpi\circ\delta_0$; and $\gamma'$ is the same with $\Delta'$ and $\varpi'$. As $\vartheta\circ\varpi$ is the image of $\varpi'$, the image of $\gamma'$ in $S_0^\rho(\C)$ and $\vartheta\circ\gamma$ are homotopic with fixed end points, and the images of $\varpi'\circ\delta_0$ and $\vartheta\circ\varpi\circ\delta_0$ coincide. The transport of $\mathcal H_\vartheta$ along a path $c$ in $S(\C)$ is that of $H_1^{\rm dR}(A_0^\rho/S_0^\rho)$ along $\vartheta\circ c$, and that of $\mathcal H^\rho$ along a path in $S^\rho(\C)$ is that of $H_1^{\rm dR}(A_0^\rho/S_0^\rho)$ along its image. So the transport of $\mathcal H_\vartheta$ along $\gamma$ has the matrix $T'_{\gamma'}$, and along the branch from $\varpi(w_1)$ to $s_0$ the matrix $T'(a_1R_1)$.

\labelcref{it:hz-group} By the last sentence, the group $\Gamma_0$ defined before \cref{lem:rigid-paired-limit} is the image, under the monodromy representation of $H_1(A,\Q)\oplus H_1(\vartheta^*A_0^\rho,\Q)$ at $s_0$, of the image of $\pi_1(W^\circ,w_1)$ in $\pi_1(S(\C),s_0)$ by $\varpi$ and the path $\varpi\circ\delta_0$. That image has finite index, by \cref{lem:rigid-monodromy}\labelcref{it:mono-W}. So the Zariski closures of $\Gamma_0$ and of the monodromy group have the same identity component, which is $\Gamma$; and the second closure is connected by the choice of the list.

\labelcref{it:hz-section} By \labelcref{it:hz-group} and \cref{cor:descent}, the monodromy group is a Zariski-dense subgroup of $\Gamma(\C)=\{(g,\varphi(g)):g\in G(\C)\}$. So the values at $s_0$ of the horizontal analytic sections of $\Hom(\mathcal H,\mathcal H_\vartheta)$ over $S(\C)$ are the $y$ with $\varphi(g)yg^{-1}=y$ for $g\in G(\C)$. As $\vartheta$ is defined over $K$, $\mathcal H$ and $\mathcal H_\vartheta$ are Gauss--Manin connections over $K$, with regular singularities \cite[II, Thm.~7.9]{Del70}, and \cref{lem:flat-sections} gives the description of $\Sigma_\vartheta\otimes_K\C$. Let $y\in\Sigma_\vartheta\otimes_K\Qbar$. Then $\mathbf y$ is defined over a number field, and its value at $s$ is the transport of $y$ along $\gamma^{-1}$, which is $T'^{-1}_{\gamma'}yT_\gamma$ by the paragraph on paths. Let $p$ be the residue characteristic of $\fP$. At $\fP$, $s$ is in the residue disk of $s_0$, and $\rho(s)=\sigma_\fP(s)$ in that of $s_0^\rho$. As $\vartheta$ belongs to the chart data, $\vartheta^*A_0^\rho$ with its level structure extends over the model of $S^\circ$, and $\mathcal H_\vartheta$ is the pullback of the de Rham homology of the universal abelian scheme over $\cA_{g,N}$ by the composite of $\vartheta$ with the moduli map. Multiplied by a nonzero integer, $\mathbf y$ is an integral horizontal section near the reduction of $s_0$, so the Taylor isomorphism from $s$ to $s_0$ \cite[Rem.~2.9]{BO83}, given by the Taylor series of the connection, which converge as $|a|_\fP<p^{-1/(p-1)}$, carries $\mathbf y(s)$ to $\mathbf y(s_0)=y$. On $\Hom(\mathcal H,\mathcal H_\vartheta)$ it is $f\mapsto\mathsf T_\vartheta f\mathsf T_{\mathcal H}^{-1}$, where $\mathsf T_{\mathcal H}$, the Taylor isomorphism of $\mathcal H$ from $s$ to $s_0$, has the matrix $T(a)$ \cite[proof of Prop.~4.1]{JasAg}, and $\mathsf T_\vartheta$, that of $\mathcal H_\vartheta$, is the Taylor isomorphism of the universal crystal between the images in $\cA_{g,N}$ of $\vartheta(s)$ and $\vartheta(s_0)$, that is, of $\rho(s)$ and $s_0^\rho$. So $\mathsf T_\vartheta$ is the Taylor isomorphism of $\mathcal H^\rho$ from $\rho(s)$ to $s_0^\rho$, whose matrix is $T'(aR)$ by the same proof on $S^\rho$, as $|aR|_\fP=|a|_\fP$. Hence $T'(aR)\mathbf y(s)T(a)^{-1}=y$. For the last assertion, $\mathbf y(s)Q\mathbf y(s)^{-1}=Q'$ is an identity between matrices with algebraic entries; it holds in $\C$ by the first formula, so it holds $\fP$-adically, where the second formula turns it into the stated identity.
\end{proof}

For $\vartheta$ in the list for $\rho|_K$ and an automorphism $\alpha'$ of the $\Q$-algebra $\varepsilon\End^0(A_{t_0})$, let $\Sigma^{\varepsilon,\alpha'}_\vartheta$ be the $K$-space of the $y\in\Sigma_\vartheta$ with $y\alpha'(e)=\rho(e)y$ for $e\in\varepsilon\End^0(A_{t_0})$, where $\rho(e)$ is the matrix with the conjugate entries, and $\Sigma^\varepsilon_\vartheta=\Sigma^{\varepsilon,1}_\vartheta$. Like $\Sigma_\vartheta$, it depends only on $\rho|_K$, $\vartheta$, $\varepsilon$ and $\alpha'$. As $\alpha$ fixes $\varepsilon$ and $\alpha_s$ fixes $\varepsilon_s=T_\gamma^{-1}\varepsilon T_\gamma$ (\cref{lem:twist}), they restrict to automorphisms of $\varepsilon\End^0(A_{t_0})$ and of $\varepsilon_s\End^0(A_s)$.

\begin{lemma}\label{lem:twisted-comparison}
Let $\vartheta$ be as in \cref{lem:horizontal}, and $(\alpha',\alpha'_s)$ be $(1,1)$ or $(\alpha,\alpha_s)$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:tc-exists} If $\alpha'=\alpha$, or $\alpha'=1$ and $\varepsilon V$ is untwisted, then $\Sigma^{\varepsilon,\alpha'}_\vartheta$ contains an invertible element.
\item\label{it:tc-letters} Let $y\in\Sigma^{\varepsilon,\alpha'}_\vartheta$ be invertible. Then $ygy^{-1}=\varphi(g)$ for $g\in G(\C)$, and, $\fP$-adically, $y\,Y(a)\alpha'_s(P)\,y^{-1}=Y'(aR)\rho(P)$ for $P\in\varepsilon_s\End^0(A_s)$, at every place $\fP$ over a place of kind \textup{(c)} with $\sigma_\fP|_L=\rho$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:tc-exists} There is $w\in E_\C^\times$ with $\alpha(e)=w\alpha'(e)w^{-1}$ for $e\in\varepsilon\End^0(A_{t_0})$: $w=1$ if $\alpha'=\alpha$, and $w$ as in the definition of an untwisted summand if $\alpha'=1$. As $w$ commutes with $G$, $\xi wg=\xi gw=\varphi(g)\xi w$ for $g\in G(\C)$ (\cref{cor:descent}), and $\xi w\alpha'(e)=\xi\alpha(e)w=\rho(e)\xi w$ for $e\in\varepsilon\End^0(A_{t_0})$. By \cref{lem:horizontal}\labelcref{it:hz-section}, $\xi w$ is an invertible element of $\Sigma^{\varepsilon,\alpha'}_\vartheta\otimes_K\C$, the space of the complex solutions of the conditions defining $\Sigma^{\varepsilon,\alpha'}_\vartheta$, which are linear with coefficients in $K$; so, as in the proof of \cref{lem:paired-conj}\labelcref{it:pc-position}, $\Sigma^{\varepsilon,\alpha'}_\vartheta$ contains an invertible element.

\labelcref{it:tc-letters} The first assertion is \cref{lem:horizontal}\labelcref{it:hz-section}. Let $w_y=\xi^{-1}y$. By the first assertion and \cref{cor:descent}, $w_yg=\xi^{-1}\varphi(g)y=gw_y$ for $g\in G(\C)$, and by the definition of $\Sigma^{\varepsilon,\alpha'}_\vartheta$, $w_y\alpha'(Y)w_y^{-1}=\xi^{-1}\rho(Y)\xi=\alpha(Y)$ for $Y\in\varepsilon M$. Let $P\in\varepsilon_s\End^0(A_s)$ and $(k_1,k'_1)$ be as in \cref{lem:paired-normal}\labelcref{it:pn-position}; then $T_\gamma PT_\gamma^{-1}=k_1Yk_1^{-1}$ with $Y\in M$, and $Y\in\varepsilon M$, as $T_\gamma PT_\gamma^{-1}\in\varepsilon M_\gamma$ and $k_1$ commutes with $\varepsilon$. Moreover $T_\gamma\alpha'_s(P)T_\gamma^{-1}=k_1\alpha'(Y)k_1^{-1}$, trivially if $\alpha'=1$, and by \cref{lem:twist}\labelcref{it:tw-target} with $g=k_1$ if $\alpha'=\alpha$. As $y=\xi w_y$, $w_y$ commutes with $k_1$, and $k'_1=\varphi(k_1)=\xi k_1\xi^{-1}$ (\cref{cor:descent}),
\begin{align*}
yT_\gamma\alpha'_s(P)T_\gamma^{-1}y^{-1}&=\xi k_1w_y\alpha'(Y)w_y^{-1}k_1^{-1}\xi^{-1}=\xi k_1\alpha(Y)k_1^{-1}\xi^{-1}\\
&=k'_1\rho(Y)k'^{-1}_1=\rho_\gamma(k_1Yk_1^{-1})=T'_{\gamma'}\rho(P)T'^{-1}_{\gamma'}.
\end{align*}
The last assertion of \cref{lem:horizontal}\labelcref{it:hz-section}, with $Q=\alpha'_s(P)$ and $Q'=\rho(P)$, gives the second assertion.
\end{proof}

\emph{Frobenius.} Let $\fP$ be a place over a place $v$ of kind (c), $\sigma=\sigma_\fP$, $\rho=\sigma|_L$ and $p$ the residue characteristic, and suppose that $p$ is unramified in $K$. As $\sigma$ lies in the decomposition group of $\fP$, $\rho(s)=\sigma(s)$ lies in the residue disk of $s_0^\rho$ at the place of $\rho(L)$ under $\fP$, and $|aR|_\fP=|a|_\fP$. So \cref{prop:rigid-comparison} applies to $s$ at $v$, and on $S^\rho$ to $\rho(s)$ at that place; we take one finite extension $L'$ of $\tilde L_\fP$ for both, with residue field $k'$, and write $\iota$ and $\iota'$ for the two homomorphisms. The special fiber on the conjugate side is $\bar A^{(p)}$, and $\overline{\rho(e)}\,\mathrm{Fr}=\mathrm{Fr}\,\bar e$ for $e\in\End(A_{t_0})$ and for $e\in\End(A_s)$, where $\mathrm{Fr}\colon\bar A\to\bar A^{(p)}$ is the relative Frobenius \cite[Prop.~4.3(iii)]{JasAg}. With $H_1^{\rm cris}$ as in \cref{prop:rigid-comparison}, $\iota(c)=\beta^{-1}H_1^{\rm cris}(c)\beta$ and $\iota'(c)=\beta'^{-1}H_1^{\rm cris}(c)\beta'$, where $\beta$ and $\beta'$ are the maps of that proposition for $A_{t_0}$ and for $A^\rho_{t_0}$. Let
\[
\mathsf F=\beta'^{-1}\circ H_1^{\rm cris}(\mathrm{Fr})\circ\beta\in\Hom(\mathcal H_{s_0},\mathcal H^\rho_{s_0^\rho})\otimes_KL',
\]
the Frobenius in the frames. Let $\mathcal L\subset\mathcal H_{s_0}$ and $\mathcal L'\subset\mathcal H^\rho_{s_0^\rho}$ be the $\mathcal O_K$-spans of the frame at $s_0$ and of the conjugate frame at $s_0^\rho$, and $\mathcal F'_0\subset\mathcal H^\rho_{s_0^\rho}$ the annihilator of $H^0(A^\rho_{t_0},\Omega^1)$; applying $\rho$ to the coordinates maps $\mathcal L$ onto $\mathcal L'$ and $\mathcal F_0$ onto $\mathcal F'_0$. As $p$ is unramified in $K$, the completion of $\mathcal O_K$ at $\mathfrak p=\fP\cap K$ is a subring of the ring $W(k')$ of Witt vectors, and we view $\mathcal L\otimes_{\mathcal O_K}W(k')$ and $\mathcal L'\otimes_{\mathcal O_K}W(k')$ as lattices in $\mathcal H_{s_0}\otimes_KL'$ and in $\mathcal H^\rho_{s_0^\rho}\otimes_KL'$.

\begin{lemma}\label{lem:frobenius}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:fr-letters} $\mathsf Fe=\rho(e)\mathsf F$ for $e\in\End^0(A_{t_0})$, and $\mathsf F\,Y(a)P=Y'(aR)\rho(P)\,\mathsf F$ for $P\in\End^0(A_s)$.
\item\label{it:fr-image} $\beta$ maps $\mathcal L\otimes W(k')$ onto $H_1^{\rm cris}(\bar A)$, $\beta'$ maps $\mathcal L'\otimes W(k')$ onto $H_1^{\rm cris}(\bar A^{(p)})$, $\mathsf F$ maps $\mathcal L\otimes W(k')$ into $\mathcal L'\otimes W(k')$, and modulo $p$ the image of $\mathcal L\otimes W(k')$ is that of $(\mathcal L'\cap\mathcal F'_0)\otimes W(k')$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:fr-letters} Both sides are $\Q$-linear in $e$ and in $P$. For $e\in\End(A_{t_0})$, by \cref{prop:rigid-comparison} on $S$ and on $S^\rho$,
\[
\mathsf Fe=\beta'^{-1}H_1^{\rm cris}(\mathrm{Fr})H_1^{\rm cris}(\bar e)\beta=\beta'^{-1}H_1^{\rm cris}(\overline{\rho(e)})H_1^{\rm cris}(\mathrm{Fr})\beta=\iota'(\overline{\rho(e)})\mathsf F=\rho(e)\mathsf F,
\]
and in the same way, for $P\in\End(A_s)$, $\mathsf F\,Y(a)P=\mathsf F\iota(\bar P)=\iota'(\overline{\rho(P)})\mathsf F=Y'(aR)\rho(P)\mathsf F$, as $\rho(P)\in\End(A^\rho_s)$ and $x^\rho(\rho(s))=aR$.

\labelcref{it:fr-image} As $v$ has kind (c), $p\notin\cS$, so $A_{t_0}$ and $A^\rho_{t_0}$ extend to abelian schemes over the localization $\mathcal O_{K,\mathfrak p}$, and by the choice of the chart data the frame at $s_0$ and the conjugate frame at $s_0^\rho$ are bases of their de Rham homology; after base change to $W(k')$ their special fibers are $\bar A$ and $\bar A^{(p)}$. By \cite[Rem.~2.6(ii)]{BO83}, $\beta$ and $\beta'$ come, by extension of scalars to $L'$, from the canonical isomorphisms given there between the de Rham cohomology of these abelian schemes over $W(k')$ and the crystalline cohomology of their special fibers. So $\beta$ maps $\mathcal L\otimes W(k')$ onto $H_1^{\rm cris}(\bar A)$, $\beta'$ maps $\mathcal L'\otimes W(k')$ onto $H_1^{\rm cris}(\bar A^{(p)})$, and $\mathsf F$ maps the first lattice into the second. Modulo $p$, crystalline cohomology becomes de Rham cohomology, functorially in the special fiber, and these isomorphisms become the identity \cite[(7.4), Rem.~(7.5), Thm.~(7.8) and (7.26.2)]{BO78}. The de Rham cohomology of an abelian scheme is locally free and its formation commutes with base change \cite[Prop.~2.5.2(i)]{BBM82}, and so is its dual, the de Rham homology; so modulo $p$, $\mathsf F$ is the matrix of $H_1^{\rm dR}(\mathrm{Fr})\colon H_1^{\rm dR}(\bar A/k')\to H_1^{\rm dR}(\bar A^{(p)}/k')$ in the reductions of the frames. By \cite[Props.~5.1 and~5.4]{Oda69} (see also p.~124 there), the $p$-linear endomorphism of $H^1_{\rm dR}(\bar A/k')$ induced by the absolute Frobenius of $\bar A$ has kernel $H^0(\bar A,\Omega^1)$. The absolute Frobenius is $\mathrm{Fr}$ followed by the projection $\bar A^{(p)}\to\bar A$, which induces an isomorphism from $H^1_{\rm dR}(\bar A/k')$, with scalars extended along the $p$-th power map of $k'$, onto $H^1_{\rm dR}(\bar A^{(p)}/k')$, carrying $H^0(\bar A,\Omega^1)$ onto $H^0(\bar A^{(p)},\Omega^1)$. As $k'$ is perfect, the kernel of $H^1_{\rm dR}(\mathrm{Fr})$ is therefore $H^0(\bar A^{(p)},\Omega^1)$, and the image of its transpose $H_1^{\rm dR}(\mathrm{Fr})$ is the annihilator of $H^0(\bar A^{(p)},\Omega^1)$. The invariant differentials of an abelian scheme form a direct summand of its de Rham cohomology whose formation commutes with base change \cite[Lemme~2.5.3]{BBM82}; as these modules are free of finite rank, dually this annihilator is the reduction of $(\mathcal L'\cap\mathcal F'_0)\otimes W(k')$.
\end{proof}

\emph{The finite set.} For each $\tau\in\Hom(K,\Qbar)$, each $\vartheta$ of the list for $\tau$ and each primitive idempotent $\varepsilon$ of $Z_0$ such that $\Sigma^\varepsilon_\vartheta$, formed with $\tau$ in place of $\rho|_K$, contains an invertible element, we fix one, $y_{\tau,\vartheta,\varepsilon}$. For each $\varepsilon$ such that $G$ acts nontrivially on $\varepsilon V$ we fix $\lambda_\varepsilon$ and $f_\varepsilon$ as in \cref{lem:witness}, multiplied by integers so that $\lambda_\varepsilon\mathcal L\subset\mathcal L$ and $f_\varepsilon\in\mathcal L$. Let $\cS_{\rm u}$ be the set of primes $p$ such that
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item $p$ is ramified in $K$, or
\item for some $\tau$ and some $\vartheta$ of the list for $\tau$, the morphism from the model of $S^\circ$ to $\cA_{g,N}$ given by $\vartheta^*A_0^\tau$ does not extend over $p$ (such primes lie in $\cS$, as the $\vartheta$ belong to the chart data), or
\item some $\varepsilon$, $y_{\tau,\vartheta,\varepsilon}$ or $y_{\tau,\vartheta,\varepsilon}^{-1}$ has, in the frames at $s_0$ and at $s_0^\tau$, an entry that is not integral at a prime over $p$, or
\item\label{it:su-witness} for some $\varepsilon$ such that $G$ acts nontrivially on $\varepsilon V$ and some prime $\mathfrak p$ of $K$ over $p$, $\lambda_\varepsilon f_\varepsilon\in(\mathcal L\cap\mathcal F_0)+\mathfrak p\mathcal L$.
\end{enumerate}
As $\lambda_\varepsilon f_\varepsilon\notin\mathcal F_0$, its image in the finitely generated torsion-free $\mathcal O_K$-module $\mathcal L/(\mathcal L\cap\mathcal F_0)$ is nonzero, so \labelcref{it:su-witness} holds for finitely many $p$, and $\cS_{\rm u}$ is finite. It is fixed before the points, and joins $\cS$ in \cref{prop:rigid-paired}.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:untwisted}
Let $\fP$ be a place over a place $v$ of kind \textup{(c2)}, with residue characteristic $p$, and suppose that the paired system for $\rho=\sigma_\fP|_L$ vanishes on the branch. If $\varepsilon V$ is untwisted and $G$ acts nontrivially on it, then $p\in\cS_{\rm u}$.
\end{proposition}

\begin{proof}
Suppose that $p\notin\cS_{\rm u}$. Let $\vartheta$ be a morphism of the list for $\tau=\rho|_K$ with $\vartheta\circ\varpi$ the image of $\varpi'$, and put $y=y_{\tau,\vartheta,\varepsilon}$, which is defined by \cref{lem:twisted-comparison}\labelcref{it:tc-exists} with $\alpha'=1$; and we put $\lambda=\lambda_\varepsilon$, $f=f_\varepsilon$ and $\mathfrak p=\fP\cap K$. As $p$ is unramified in $K$, $L'$, $k'$ and $\mathsf F$ are defined. As in the first step of \cite[Lemma~7.3]{OpenAIA2}, we compose $\mathsf F$ with the inverse of the comparison, $\mathsf U=y^{-1}\mathsf F\in\End(\mathcal H_{s_0})\otimes_KL'$, and we put $\mathsf U_\varepsilon=\mathsf U\varepsilon+1-\varepsilon$.

(1) \emph{$\mathsf U_\varepsilon\in D_0^{\rm dR}\otimes_KL'$.} By \cref{lem:frobenius}\labelcref{it:fr-letters}, the definition of $\Sigma^\varepsilon_\vartheta$ and \cref{lem:twisted-comparison}\labelcref{it:tc-letters}, $\mathsf Ue=y^{-1}\rho(e)\mathsf F=e\mathsf U$ for $e\in\varepsilon\End^0(A_{t_0})$, and $\mathsf U\,Y(a)P=Y(a)P\,\mathsf U$ for $P\in\varepsilon_s\End^0(A_s)$. The idempotent $\varepsilon$ lies in $\Sigma_0$, as it commutes with $G$ and has entries in $K$, and $\varepsilon_s$ is the value at $s$ of the horizontal section of $\End(\mathcal H)$ with value $\varepsilon$ at $s_0$; so $Y(a)\varepsilon_s=\varepsilon$ by \cref{lem:floor}\labelcref{it:floor-commute} at $\fP$, where the germs converge at $a$ (\cref{prop:rigid-comparison}). As $\varepsilon$ and $\varepsilon_s$ are central in $\End^0(A_{t_0})$ and in $\End^0(A_s)$, $\varepsilon$ commutes with the $B_i$ and the $Y(a)P_j$, and on $\varepsilon\mathcal H_{s_0}\otimes_KL'$, which $\mathsf U$ preserves, these act as $\varepsilon B_i$ and $Y(a)(\varepsilon_sP_j)$, which commute with $\mathsf U$. So $\mathsf U_\varepsilon$, which is $\mathsf U$ on $\varepsilon\mathcal H_{s_0}\otimes_KL'$ and the identity on $(1-\varepsilon)\mathcal H_{s_0}\otimes_KL'$, commutes with the $B_i$ and the $Y(a)P_j$. It lies in $C_v\otimes_{L_v}L'$, which is $D_0^{\rm dR}\otimes_KL'$, as $v$ has kind (c2).

(2) \emph{A relation.} By \cref{lem:paired-conj}\labelcref{it:pc-rigid}, $\rho(\lambda)$ lies in $\langle G^\rho\rangle$, the span of $G^\rho(\C)$, as $\lambda$ has entries in $K$. By \cref{lem:twisted-comparison}\labelcref{it:tc-letters} and \cref{cor:descent}, $y^{-1}\langle G^\rho\rangle y=\langle G\rangle$, so $\lambda_1=y^{-1}\rho(\lambda)y$ lies in $\langle G\rangle$ and has entries in $K$; it lies in $\langle G\rangle^{\rm dR}$. This commutes with $\Sigma_0$, which contains $D_0^{\rm dR}$ and $\varepsilon$; so $\mathsf U_\varepsilon\lambda_1=\lambda_1\mathsf U_\varepsilon$, and multiplying on the left by $\varepsilon$, $\mathsf U\varepsilon\lambda_1=\lambda_1\mathsf U\varepsilon$, that is,
\begin{equation}\label{eq:untwisted-stable}
\mathsf F\varepsilon\lambda_1=\rho(\lambda)\mathsf F\varepsilon.
\end{equation}

(3) \emph{Reduction.} As $p\notin\cS_{\rm u}$, $\varepsilon$, $y$ and $y^{-1}$ are integral at $\mathfrak p$, and so are $\rho(\varepsilon)$, $\rho(\lambda)$ and $\lambda_1$, as $\rho|_K$ fixes $\mathfrak p$. Put $\mathfrak h=\mathcal L\otimes W(k')$ and $\mathfrak h'=\mathcal L'\otimes W(k')$. By \eqref{eq:untwisted-stable}, $\rho(\lambda)\mathsf F(\varepsilon\mathfrak h)=\mathsf F(\varepsilon\lambda_1\mathfrak h)\subset\mathsf F(\varepsilon\mathfrak h)$. By \cref{lem:frobenius}, $\mathsf F(\varepsilon\mathfrak h)=\rho(\varepsilon)\mathsf F(\mathfrak h)$ lies in $\mathfrak h'$, and its image in $\mathfrak h'/p\mathfrak h'$ is the image under $\rho(\varepsilon)$ of that of $(\mathcal L'\cap\mathcal F'_0)\otimes W(k')$. This image is stable under $\rho(\lambda)$, and it contains the image of $\rho(f)=\rho(\varepsilon)\rho(f)\in\mathcal L'\cap\mathcal F'_0$; and $\rho(\varepsilon)$, an endomorphism of $A^\rho_{t_0}$, preserves $\mathcal F'_0$. So
\[
\rho(\lambda f)=\rho(\lambda)\rho(f)\in(\mathcal L'\cap\mathcal F'_0)\otimes W(k')+p\mathfrak h'.
\]
For the torsion-free $\mathcal O_K$-module $\mathcal M=\mathcal L'/(\mathcal L'\cap\mathcal F'_0)$, the reduction of $\mathcal M\otimes W(k')$ modulo $p$ is $(\mathcal M/\mathfrak p\mathcal M)\otimes_{\mathcal O_K/\mathfrak p}k'$, into which $\mathcal M/\mathfrak p\mathcal M$ injects. So $\rho(\lambda f)\in(\mathcal L'\cap\mathcal F'_0)+\mathfrak p\mathcal L'$, and applying $\rho^{-1}$ to the coordinates, $\lambda f\in(\mathcal L\cap\mathcal F_0)+\mathfrak p\mathcal L$, against \labelcref{it:su-witness}.
\end{proof}

\subsection{Holonomy}\label{sec:holonomy}

We treat the case in which $\alpha$ is the identity on the corner $e_\chi Me_\chi$ of every $e_\chi$ under $\varepsilon$, a primitive idempotent of $Z_0$ such that $G$ acts nontrivially on $\varepsilon V$; the other case is the subject of \cref{sec:residual}. In this case $\alpha$ is conjugation by an element that is a scalar on the product of each block of $\varepsilon M$ with each $e_\chi$, and $\varepsilon V$ is untwisted when these scalars are a coboundary on the graph joining the blocks to the $e_\chi$ they meet (\cref{lem:corner}). At a place of kind (c2), the comparison of \cref{sec:twist-free}, now chosen to intertwine $\alpha$, composed with Frobenius gives valuation projectors in $D_0^{\rm dR}$; unless $p$ lies in a finite set, their ranks force the Hodge numbers of the blocks in each component of the graph to be proportional (\cref{prop:proportion}). Under this condition the words of \cref{lem:twist}\labelcref{it:tw-words}, with motions by all of $H(\C)$, detect every cycle of the graph (\cref{prop:cycles}), so that $\varepsilon V$ is untwisted and \cref{prop:untwisted} applies (\cref{prop:holonomy}). Throughout, as in \cref{sec:twist-free}, the paired system for $\rho$ vanishes on the branch.

\emph{Blocks.} We use the idempotents $e_\chi$ defined before \cref{prop:toric}, and write $\chi\le\varepsilon$ if $e_\chi\varepsilon=e_\chi$. As $\End^0(A_{t_0})\otimes\Qbar$ is a product of matrix algebras over $\Qbar$, the primitive central idempotents of $\varepsilon M$, which we call \emph{blocks}, lie in $\varepsilon\End^0(A_{t_0})\otimes\Qbar$. A block $b$ \emph{meets} $\chi\le\varepsilon$ if $be_\chi\ne0$. The \emph{incidence graph} has the blocks and the $\chi\le\varepsilon$ as vertices, and an edge between $b$ and $\chi$ when $b$ meets $\chi$. As $b=\sum_\chi be_\chi$ and $e_\chi=\sum_bbe_\chi$, the sum $e_{\mathcal K}$ of the $e_\chi$ over the $\chi$ in a connected component $\mathcal K$ is also the sum of the blocks in $\mathcal K$. A closed path $\chi_0,b_1,\chi_1,\dots,b_k,\chi_k=\chi_0$ in the graph is a \emph{cycle}.

\begin{lemma}\label{lem:corner}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:co-comp} The $e_{\mathcal K}$ are the primitive idempotents $e$ of $Z_0\otimes\Qbar$ with $e\varepsilon=e$.
\item\label{it:co-scalars} Suppose that $\alpha$ is the identity on $e_\chi Me_\chi$ for every $\chi\le\varepsilon$. There are $\mathsf k_{b,\chi}\in\C^\times$, for $b$ meeting $\chi$, such that $\alpha(Y)=\mathsf kY\mathsf k^{-1}$ for $Y\in\varepsilon M$, where $\mathsf k=\sum_{b,\chi}\mathsf k_{b,\chi}be_\chi\in(\varepsilon M)^\times$.
\item\label{it:co-untwisted} If moreover the \emph{holonomy} $\prod_{i=1}^k\mathsf k_{b_i,\chi_i}/\mathsf k_{b_i,\chi_{i-1}}$ of every cycle is $1$, then $\varepsilon V$ is untwisted.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:co-comp} The center of $\End^0(A_{t_0})$ meets $Z_E$ in elements that commute with $G$, as $E$ does; with $Z_0\subset Z_E$ (\cref{sec:twist-free}), $Z_0$ is this intersection, and $Z_0\otimes\Qbar$ is the intersection of $Z_E\otimes\Qbar$ with the center of $\End^0(A_{t_0})\otimes\Qbar$. An idempotent $e$ of it with $e\varepsilon=e$ is a sum of $e_\chi$ with $\chi\le\varepsilon$ and a sum of blocks, so it is $e_{\mathcal K_1}+\dots+e_{\mathcal K_r}$ for some components; and each $e_{\mathcal K}$ lies in both algebras.

\labelcref{it:co-scalars} As $\alpha$ fixes $E$ and $be_\chi=e_\chi be_\chi$, $\alpha(b)=\sum_\chi\alpha(be_\chi)=b$, so $\alpha$ is an automorphism of the simple algebra $bM$, and by the Skolem--Noether theorem it is conjugation by some $\mathsf k_b\in(bM)^\times$. As $\alpha$ fixes the idempotents $be_\chi$, $\mathsf k_b$ commutes with them, and $\mathsf k_b=\sum_\chi be_\chi\mathsf k_bbe_\chi$. As $\alpha$ is the identity on $be_\chi Mbe_\chi=b(e_\chi Me_\chi)$, $be_\chi\mathsf k_bbe_\chi$ is central in this simple algebra, whose center is $\C be_\chi$; so it is $\mathsf k_{b,\chi}be_\chi$, with $\mathsf k_{b,\chi}\ne0$ as $\mathsf k_b$ is invertible. Then $\mathsf k=\sum_b\mathsf k_b$.

\labelcref{it:co-untwisted} Choose a spanning tree of each component and a vertex $\chi_{\mathcal K}$ in it, put $d_{\chi_{\mathcal K}}=1$, and define $c_b$ and $d_\chi$ along the tree by $\mathsf k_{b,\chi}=c_bd_\chi$ on its edges. As the holonomies are $1$, $\mathsf k_{b,\chi}=c_bd_\chi$ on every edge. Then $\mathsf k=(\sum_bc_bb)w_1$ with $w_1=\sum_{\chi\le\varepsilon}d_\chi e_\chi$, and $\sum_bc_bb$ is central in $\varepsilon M$; so $\alpha(e)=wew^{-1}$ for $e\in\varepsilon\End^0(A_{t_0})$, with $w=w_1+1-\varepsilon\in(Z_E\otimes\C)^\times\subset E_\C^\times$.
\end{proof}

\emph{Fixing the comparison.} The properties \labelcref{it:cmp-group}--\labelcref{it:cmp-hodge} of \cref{prop:comparison}, apart from the last sentence of \labelcref{it:cmp-hodge}, which follows from them on the branch as $(h_\gamma(z),h'_{\gamma'}(z))\in\Gamma^\sharp(\R)$, involve only $\Gamma$, $\MT_0$, $\rho|_K$ and objects attached to $t_0$ and $t_0^\rho$, and \cref{cor:descent,lem:twist} and \cref{sec:twist-free} use $\xi$ only through them. By \cref{lem:horizontal}\labelcref{it:hz-group}, $\Gamma$ is the Zariski closure $\Gamma_{\tau,\vartheta}$ of the monodromy group of $H_1(A,\Q)\oplus H_1(\vartheta^*A_0^\tau,\Q)$, $\tau=\rho|_K$, which is connected by the choice of the list. We fix, for each $\tau\in\Hom(K,\Qbar)$ and each $\vartheta$ of the list for $\tau$ for which there is an invertible $\xi\in\Hom(V_\Q,H_1(A^\tau_{t_0},\Q))$ with these properties for $\Gamma_{\tau,\vartheta}$, one such, $\xi_{\tau,\vartheta}$, in the order of \cref{sec:residual}; and on a branch we take $\xi=\xi_{\tau,\vartheta}$ for one $\vartheta$ as in \cref{lem:horizontal}. Then $\alpha=\alpha_{\tau,\vartheta}$ runs over a finite list. For such $\tau$ and $\vartheta$ the space $\Sigma^{\varepsilon,\alpha}_\vartheta$ of \cref{sec:twist-free}, formed with $\tau$ in place of $\rho|_K$ and $\alpha'=\alpha=\alpha_{\tau,\vartheta}$, is fixed as well.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:holonomy}
There is a finite set $\cS_{\rm h}$ of primes, fixed before the points, with the following property. Let $\fP$ be a place over a place $v$ of kind \textup{(c2)}, with residue characteristic $p$, such that the paired system for $\rho=\sigma_\fP|_L$ vanishes on the branch, and suppose that $\alpha$ is the identity on $e_\chi Me_\chi$ for every $\chi\le\varepsilon$. If $p\notin\cS_{\rm h}$, then $\varepsilon V$ is untwisted. So $p\in\cS_{\rm u}\cup\cS_{\rm h}$.
\end{proposition}

We prove \cref{prop:holonomy} in \cref{sec:holonomy-proof}, where $\cS_{\rm h}$ is the set defined by \labelcref{it:sh-ram}--\labelcref{it:sh-idem}; a first reading can take it on trust.

\subsection{Residual twists}\label{sec:residual}

On a branch where the paired system vanishes, \cref{sec:twist-free,sec:holonomy} exclude, outside a finite set of primes, every place at which the twist $\alpha$ is the identity on each corner $e_\chi Me_\chi$, $\chi\le\varepsilon$. The other twists form a finite list (\cref{lem:residual}). For each of them we choose an auxiliary prime $q_i$, and \cref{thm:tw-good} gives, for every point $t$, a class in $G_i(\F_{q_i})$ that no $q_i$-adic comparison realizes. Moving the marking of a point over $t$ by these classes excludes all of them at once, at every place (\cref{prop:selection}), which proves \cref{prop:rigid-paired}. The marked cover and the choice of one lift of each point follow \cite[Prop.~5.2]{OpenAIQuat} and \cite[Prop.~4.2]{OpenAIA2}, where one auxiliary prime plays this role, and the exclusion at the chosen lift follows \cite[Prop.~5.4]{OpenAIQuat} and \cite[Lemma~7.3]{OpenAIA2}. The cover $S$ and the lists of morphisms $\vartheta$ used in \cref{sec:rigid-local,sec:twist-free,sec:holonomy,sec:holonomy-proof} are fixed below.

\emph{Period maps.} Let $\hat S_0$ be a universal cover of $S_0(\C)$ and $\hat t_0$ a point over $t_0$. For $\hat x\in\hat S_0$, transport along the image of a path in $\hat S_0$ from $\hat x$ to $\hat t_0$ carries the Hodge structure of the fiber of $A_0$ over the image of $\hat x$ to a point of $X_H^+$ with the same projection to $H_{2,\R}$ as $h_{t_0}$, and we write $\wp(\hat x)$ for its projection to $H_{1,\R}$, which determines it (\cref{lem:hodge-orbit}, with $Y=\hat S_0$); $\wp$ is holomorphic, with values in the $H_1(\R)^+$-conjugacy class $X_1^+$ of the projection $h_1$ of $h_{t_0}$, and it is equivariant for the monodromy group $\Pi_0\subset G(\Q)$ of $S_0$ at $t_0$ (\cref{lem:rigid-monodromy}\labelcref{it:mono-S} for $S=S_0$), which acts on $X_1^+$ through $G\to H_1$. The transported Hodge structures form the period map of $S_0$, with values in the Siegel space $\mathfrak H_g$ of $H_1(A_{t_0},\R)$ with its polarization form. As $S_0\to\cA_{g,N}$ is finite, the period map factors through a connected component of the fiber product of $S_0(\C)$ and $\mathfrak H_g$ over $\cA_{g,N}(\C)$, which is proper over $\mathfrak H_g$; so by Remmert's proper mapping theorem its image is an irreducible closed analytic curve, and so is $\hat C=\wp(\hat S_0)$ in $X_1^+$, as the second projection is constant. As $\hat C$ is stable under $\Pi_0$, whose Zariski closure is $G$, its Zariski closure in $\check X_1$ is stable under $G(\C)$, which acts transitively on $\check X_1$; so it is $\check X_1$, of dimension $n_1\ge2$ (\cref{sec:unitary}).

Let $\tau\in\Hom(K,\Qbar)$. \Cref{sec:product} applies to the conjugate curve $C^\tau$ in its special closure, in which it lies in no proper special subvariety, and we use primes for its objects, at $t_0^\tau$: $V'_\Q=H_1(A^\tau_{t_0},\Q)$, $h'_0$ the Hodge structure of $A^\tau_{t_0}$, $H'$ the generic Mumford--Tate group and $H'^{\rm ad}=H'_1\times H'_2$, where $H'_1$ is the image, and the adjoint group, of the connected monodromy group of the abelian scheme over $C^\tau$, and $h'_1$ the projection of $h'_0$ to $H'_{1,\R}$. The construction above, for $S_0^\tau$ and $t_0^\tau$, gives $\hat S'_0$, $\hat t'_0$, $\wp'$, $X'^+_1$ and $\hat C'$. For an isomorphism $\varphi$ over $\Q$ from $G$ onto the connected monodromy group of the abelian scheme over $C^\tau$, with $\varphi^{\rm ad}\colon H_1\to H'_1$ the induced isomorphism and $\varphi^{\rm ad}\circ h_1=h'_1$, the map $\varphi_X(h)=\varphi^{\rm ad}\circ h$ is an equivariant biholomorphism of $X_1^+$ onto $X'^+_1$.

\begin{lemma}\label{lem:pointed}
Let $\tau\in\Hom(K,\Qbar)$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:pt-branch} Suppose that the paired system for some $\rho$ with $\rho|_K=\tau$ vanishes on the branch. Then $G^\rho$ is the connected monodromy group of the abelian scheme over $C^\tau$, and the isomorphism $\varphi$ of \cref{cor:descent} satisfies $\varphi^{\rm ad}\circ h_1=h'_1$ and $\varphi_X(\hat C)=\hat C'$. Moreover $\varphi_X\circ\wp\circ\hat\varpi=\wp'\circ\hat\varpi'$ for suitable lifts $\hat\varpi$ and $\hat\varpi'$, from a universal cover of $W^\circ$ to $\hat S_0$ and to $\hat S'_0$, of the composites of $\varpi$ and $\varpi'$ with $S\to S_0$ and $S^\rho\to S_0^\tau$.
\item\label{it:pt-finite} The isomorphisms $\varphi$ over $\Q$ from $G$ onto the connected monodromy group of the abelian scheme over $C^\tau$ with $\varphi^{\rm ad}\circ h_1=h'_1$ and $\varphi_X(\hat C)=\hat C'$ are finitely many. We write $\mathcal J_\tau$ for the set of them.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:pt-branch} By \cref{lem:paired-hodge}\labelcref{it:ph-rational}, $G^\rho$ is the connected monodromy group of the abelian scheme over $C^\rho=C^\tau$. By \cref{lem:paired-hodge}\labelcref{it:ph-centre}, $\varphi_*$ is a morphism of Hodge structures for $\operatorname{Ad}\circ h_{t_0}$ and $\operatorname{Ad}\circ h'_0$; as $\Lie G=\Lie H_1$ and $\Lie G^\rho=\Lie H'_1$, and the adjoint representation of an adjoint group is faithful, this says that $\varphi^{\rm ad}\circ h_1=h'_1$. Let $w\in W^\circ$, $\delta$ a path in $W^\circ$ from $w_1$ to $w$, and $h_w$ and $h'_w$ as in \cref{lem:paired-hodge}\labelcref{it:ph-target}. By \cref{lem:paired-hodge}\labelcref{it:ph-target}, conjugation by $(h_w(z),h'_w(z))$ preserves $\Lie\Gamma$ for $z\in\C^\times$, and \cref{lem:paired-hodge}\labelcref{it:ph-align} then gives $(k,k')\in\Gamma(\R)^+$ with $h_w=\operatorname{Ad}(k)\circ h_{t_0}$ and $h'_w=\operatorname{Ad}(k')\circ h'_0$. As $k'=\varphi(k)$ by \cref{cor:descent}, the projections of $h_w$ and $h'_w$ to $H_{1,\R}$ and $H'_{1,\R}$ are $\operatorname{Ad}(k)\circ h_1$ and $\operatorname{Ad}(\varphi(k))\circ h'_1=\varphi_X(\operatorname{Ad}(k)\circ h_1)$. Let $\hat\varpi$ and $\hat\varpi'$ take a point $\hat w_1$ over $w_1$ to the end points of the lifts, from $\hat t_0$ and $\hat t'_0$, of the images in $S_0$ and $S_0^\tau$ of the branches from $s_0$ to $\varpi(w_1)$ and from $s_0^\rho$ to $\varpi'(w_1)$. At the end point $\hat w$ of the lift of $\delta$ from $\hat w_1$, $\wp(\hat\varpi(\hat w))$ and $\wp'(\hat\varpi'(\hat w))$ are these two projections, so $\varphi_X\circ\wp\circ\hat\varpi=\wp'\circ\hat\varpi'$. As $\varpi$ and $\wp$ are not constant, the image of $\wp\circ\hat\varpi$ contains a nonempty open subset of $\hat C$; so the irreducible closed analytic curves $\varphi_X(\hat C)$ and $\hat C'$ have a nonempty open subset in common, and they are equal.

\labelcref{it:pt-finite} Let $\varphi_1,\varphi_2$ be two such isomorphisms, and $\mathsf a=(\varphi_1^{\rm ad})^{-1}\circ\varphi_2^{\rm ad}$, an automorphism of $H_1$ over $\Q$ with $\mathsf a\circ h_1=h_1$. Its action $h\mapsto\mathsf a\circ h$ on $X_1^+$ is $\varphi_{1,X}^{-1}\circ\varphi_{2,X}$, so it preserves $\hat C$.

(1) \emph{If $\mathsf a$ acts trivially on $X_1^+$, then $\varphi_1=\varphi_2$.} Then $\mathsf a$ fixes the elements $h(z)$, $h\in X_1^+$, $z\in\C^\times$, and the Zariski closure of the group that they generate, which is normal in $H_{1,\R}$, as it is normalized by $H_1(\R)^+$, which is Zariski dense in the connected group $H_{1,\R}$. Its projection to each $\Q$-simple factor $H_w$ of $H_1$ is nontrivial, as the image of $C$ in $S_w$ is not a point (\cref{sec:rigid-heights}), so it contains an $\R$-simple factor of $H_{w,\R}$. So the subgroup of $H_1$ fixed by $\mathsf a$, which is defined over $\Q$, contains, after extension of scalars to $\C$, a simple factor of $H_{w,\C}$. These factors come from the $\Qbar$-simple factors of $H_w$, which $\Gal(\Qbar/\Q)$ permutes transitively, as $H_w$ is $\Q$-simple; so the fixed subgroup contains each $H_w$, and $\mathsf a=1$. Then $g\mapsto\varphi_1^{-1}(\varphi_2(g))g^{-1}$ maps the connected group $G$ to its finite center, and it is trivial.

(2) \emph{The $\varphi_2$ are finitely many.} Let $\mathfrak S$ be the group of the automorphisms of $H_{1,\R}$ that map $X_1^+$ onto itself and preserve $\hat C$, a closed subgroup of the real Lie group of automorphisms of $H_{1,\R}$. It contains the image of $\Pi_0$, as $\wp$ is equivariant and $X_1^+$ is the $H_1(\R)^+$-orbit of each of its points. So its Lie algebra, a subalgebra of $\Lie H_{1,\R}$, is stable under $\operatorname{Ad}(\Pi_0)$, hence under $H_1$, the Zariski closure of the image of $\Pi_0$, and it is an ideal, a sum of simple ideals. If one of these acted nontrivially on $X_1^+$, then $\hat C$ would contain the orbit through each of its points of the identity component of the group of real points of the corresponding $\R$-simple factor of $H_{1,\R}$. These orbits are closed complex submanifolds of $X_1^+$ of positive dimension, products of a factor of $X_1^+$ with a point, and their Zariski closures in $\check X_1$ have the same dimension; so $\hat C$, irreducible of dimension $1$, would be one of them, and its Zariski closure would have dimension $1<n_1$. Hence the identity component $\mathfrak S^\circ$ acts trivially on $X_1^+$. The automorphisms of $H_{1,\R}$ that fix $h_1$ preserve the positive definite form $-B(X,\operatorname{Ad}h_1(i)Y)$ on $\Lie H_{1,\R}$, where $B$ is the Killing form, as $\operatorname{Ad}h_1(i)$ is a Cartan involution \cite[(2.1.1.2)]{Del79}; so they form a compact group, and the stabilizer $\mathfrak S_1$ of $h_1$ in $\mathfrak S$ is compact. As $\mathfrak S^\circ$ is open in $\mathfrak S$, $\mathfrak S_1\cap\mathfrak S^\circ$ has finite index in $\mathfrak S_1$, and $\mathfrak S_1$ acts on $X_1^+$ through a finite quotient. Now $\mathsf a\in\mathfrak S_1$, and two isomorphisms $\varphi_2$ and $\varphi_3$ for which $\mathsf a$ has the same action are equal, by (1) applied to them.
\end{proof}

For $\tau\in\Hom(K,\Qbar)$ and $\varphi\in\mathcal J_\tau$, the $g\in\Pi_0$ such that $\varphi(g)$ preserves $H_1(A^\tau_{t_0},\Z)$ and is trivial on it modulo $N$ form a subgroup of finite index of $\Pi_0$: as $\varphi$ is defined over $\Q$ and $\Pi_0$ preserves $H_1(A_{t_0},\Z)$, the matrices of the elements of $\varphi(\Pi_0)$ have bounded denominators, so $\varphi(\Pi_0)$ preserves a lattice commensurable with $H_1(A^\tau_{t_0},\Z)$. Let $\pi\colon\tilde G\to G$ be the simply connected cover, as in \cref{lem:rigid-goursat}.

\begin{lemma}\label{lem:list}
After $K$ is enlarged so that it is Galois over $\Q$, there are a connected finite \'etale cover $S^\flat\to S_0$, geometrically irreducible over $K$, a point $s_0^\flat\in S^\flat(K)$ over $t_0$, and, for each $\tau\in\Hom(K,\Qbar)$, a finite list of morphisms $\vartheta\colon S^\flat\to S_0^\tau$, defined over $K$, with $\vartheta(s_0^\flat)=t_0^\tau$, such that the following holds for every connected finite \'etale cover $S\to S^\flat$, geometrically irreducible over $K$, with a point $s_0\in S(K)$ over $s_0^\flat$, when each $\vartheta$ is replaced by its composite with $S\to S^\flat$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:li-branch} If the paired system for some $\rho$ vanishes on the branch, then $\vartheta\circ\varpi$ is the image of $\varpi'$ in $S_0^\rho$ for some $\vartheta$ of the list for $\rho|_K$.
\item\label{it:li-connected} For each $\vartheta$ of the list for $\tau$, the monodromy group of $H_1(A,\Q)\oplus H_1(\vartheta^*A_0^\tau,\Q)$ on $S(\C)$ at $s_0$ has connected Zariski closure, the same as on $S^\flat$.
\item\label{it:li-lift} There is a homomorphism $\mathbf m\colon\pi_1(S^\flat(\C),s_0^\flat)\to\tilde G(\Q)$ whose composite with $\pi$ is the monodromy representation on $V_\Q$, and $\pi$ is injective on its image $\mathbf D$, a finitely generated subgroup that is Zariski dense in $\tilde G$.
\end{enumerate}
\end{lemma}

When $K$ is enlarged later, the list for $\tau\in\Hom(K,\Qbar)$ is that of its restriction to the present field, as $S_0^\tau$ and $A_0^\tau$ depend only on this restriction.

\begin{proof}
By \cite[Prop.~5.2 and its proof]{Nik}, which apply to the central isogeny $\pi$, $\pi(\tilde G(\Q))$ is a normal subgroup of $G(\Q)$ with abelian quotient of exponent dividing $|\ker\pi|$. The image of the finitely generated group $\Pi_0$ in this quotient is a finitely generated abelian group of finite exponent, hence finite, so $\Pi_0\cap\pi(\tilde G(\Q))$ has finite index in $\Pi_0$. Its preimage in $\tilde G(\Q)$ is a finitely generated linear group, hence residually finite, so it has a subgroup $\tilde\Pi$ of finite index meeting the finite group $\ker\pi$ only in $1$, which $\pi$ maps isomorphically onto a subgroup of finite index of $\Pi_0$ \cite[proof of Thm.~1.1, pp.~23--24]{Nik}. Let $\Pi_1\subset\pi(\tilde\Pi)$ be a normal subgroup of finite index of $\Pi_0$ such that, for each of the finitely many $\tau$ and each $\varphi\in\mathcal J_\tau$, $\varphi(g)$ preserves $H_1(A^\tau_{t_0},\Z)$ and is trivial on it modulo $N$ for $g\in\Pi_1$. Let $S^\flat\to S_0$ be the connected finite \'etale cover attached to the preimage of $\Pi_1$ in $\pi_1(S_0(\C),t_0)$ \cite[XII, Thm.~5.1]{SGA1}, and $s_0^\flat$ a point over $t_0$; they are defined over a finite extension of $K$, as the fundamental group of a smooth curve over $\Qbar$ does not change under extension of scalars to $\C$ \cite[XIII, proof of Cor.~2.12]{SGA1}. We view $\hat S_0$ as a universal cover of $S^\flat(\C)$, with $\hat t_0$ over $s_0^\flat$.

Let $\tau\in\Hom(K,\Qbar)$ and $\varphi\in\mathcal J_\tau$. For $\hat x\in\hat S_0$, $\varphi_X(\wp(\hat x))=\operatorname{Ad}(k')\circ h'_1$ with $k'$ in the identity component of the group of real points of the connected monodromy group of the abelian scheme over $C^\tau$, and $\operatorname{Ad}(k')\circ h'_0$ is the point of $X_{H'}$ with projections $\varphi_X(\wp(\hat x))$ and that of $h'_0$. We map the image of $\hat x$ in $S^\flat(\C)$ to the class in $\cA_{g,N}(\C)$ of this point of the Siegel space of $H_1(A^\tau_{t_0},\R)$, with the integral structure and the level structure of $A^\tau_{t_0}$. This is well defined, as $\varphi(\Pi_1)$ preserves them and $\wp$ is equivariant, and holomorphic. As $\varphi_X(\hat C)=\hat C'=\wp'(\hat S'_0)$, and the class of the point of $X_{H'}$ with projections $\wp'(\hat x')$ and that of $h'_0$, for $\hat x'\in\hat S'_0$, is the image in $\cA_{g,N}(\C)$ of the image of $\hat x'$ in $S_0^\tau(\C)$, the map takes values in the image of $S_0^\tau$. This image is a curve, and $S_0^\tau$ is its normalization; as $S^\flat(\C)$ is smooth and the map is not constant, it lifts to a unique holomorphic map $\vartheta_\varphi\colon S^\flat(\C)\to S_0^\tau(\C)$. The list for $\tau$ consists of the $\vartheta_\varphi$, $\varphi\in\mathcal J_\tau$, that are morphisms defined over $\Qbar$ with $\vartheta_\varphi(s_0^\flat)=t_0^\tau$; it is finite by \cref{lem:pointed}\labelcref{it:pt-finite}.

For each $\vartheta$ of these lists, the loops at $s_0^\flat$ whose monodromy on $H_1(A,\Q)\oplus H_1(\vartheta^*A_0^\tau,\Q)$ lies in the identity component of the Zariski closure of the monodromy group form a normal subgroup of finite index of $\pi_1(S^\flat(\C),s_0^\flat)$. We replace $S^\flat$ by the connected finite \'etale cover attached to the intersection of these subgroups, and $s_0^\flat$ by a point over it, and enlarge $K$ so that it is Galois over $\Q$ and the new $S^\flat$, its point $s_0^\flat$ and the members of the lists are defined over it. The maps $\vartheta_\varphi$ for the new $S^\flat$ are the composites of the old ones with the covering map, and such a composite is a morphism defined over $\Qbar$ if and only if the old map is, as the covering map is finite; so the new lists consist of the composites of the members of the old ones. On the new $S^\flat$ the Zariski closures in \labelcref{it:li-connected} are connected. On a cover $S$ as in the statement the monodromy groups have finite index in those on $S^\flat$, so their Zariski closures, of finite index in connected groups, are the same; this is \labelcref{it:li-connected}.

\labelcref{it:li-lift} The monodromy group of $S^\flat$ lies in $\Pi_1$. Let $\mathbf m$ be the monodromy representation followed by the inverse of the isomorphism $\pi\colon\tilde\Pi\to\pi(\tilde\Pi)$. Its image $\mathbf D$ has finite index in $\tilde\Pi$, as the monodromy group of $S^\flat$ has finite index in $\Pi_0$, so it is finitely generated. Its Zariski closure maps onto $G$, by \cref{lem:rigid-monodromy}\labelcref{it:mono-S}, so it has finite index in the connected group $\tilde G$, and it is $\tilde G$.

\labelcref{it:li-branch} Let $\tau=\rho|_K$ and $\varphi$ as in \cref{cor:descent}, so that $\varphi\in\mathcal J_\tau$ by \cref{lem:pointed}\labelcref{it:pt-branch}, and let $\varpi^\flat\colon W\to S^\flat$ and $\varpi'_0\colon W\to S_0^\tau$ be the composites of $\varpi$ and $\varpi'$ with $S\to S^\flat$ and $S^\rho\to S_0^\tau$. By the last assertion of \cref{lem:pointed}\labelcref{it:pt-branch}, the map that defines $\vartheta_\varphi$, composed with $\varpi^\flat$, and the composite of $\varpi'_0$ with $S_0^\tau\to\cA_{g,N}$ agree on $W^\circ$. So $\vartheta_\varphi\circ\varpi^\flat$ and $\varpi'_0$ are two lifts of one map through the normalization; they agree outside the preimage of the finitely many singular points of the image of $S_0^\tau$, hence on $W$, and the image of $W$ under $(\varpi^\flat,\varpi'_0)$ lies in the graph of $\vartheta_\varphi$, an irreducible closed analytic curve in $S^\flat(\C)\times S_0^\tau(\C)$. This image is a constructible set defined over $\Qbar$, as $W$ is, irreducible, and of dimension $1$, as it lies in the graph and $\varpi$ is not constant. So the graph contains the closure of a dense open subset of the Zariski closure of the image, which is this Zariski closure, an irreducible algebraic curve defined over $\Qbar$, and the two are equal. As $S^\flat$ is a normal curve, $\vartheta_\varphi$ is a morphism defined over $\Qbar$. As $\varpi$ and $\varpi'$ map the image in $W$ of the general point $\theta$ of $\Theta$ to $s_0$ and to $s_0^\rho$ (\cref{lem:rigid-paired-limit}\labelcref{it:pl-maps}), $\vartheta_\varphi(s_0^\flat)=t_0^\tau$. So $\vartheta_\varphi$ is in the list for $\tau$, and its composite $\vartheta$ with $S\to S^\flat$ satisfies $\vartheta\circ\varpi=\varpi'_0$.
\end{proof}

\emph{Residual twists.} We fix a primitive idempotent $\varepsilon$ of $Z_0$ such that $G$ acts nontrivially on $\varepsilon V$; it exists, as $G$ acts nontrivially on $V$ and the primitive idempotents of $Z_0$ sum to $1$. By \cref{lem:list}\labelcref{it:li-connected}, the groups $\Gamma_{\tau,\vartheta}$ of \cref{sec:holonomy} are the same on $S^\flat$ and on every cover as in \cref{lem:list}, and we fix the comparisons $\xi_{\tau,\vartheta}$ on $S^\flat$, for the composites as well. We call $(\tau,\vartheta)$, with $\vartheta$ in the list for $\tau$, a \emph{residual pair} if $\xi_{\tau,\vartheta}$ is defined, $\alpha_{\tau,\vartheta}$ is not the identity on $e_\chi Me_\chi$ for some $\chi\le\varepsilon$, and $\Tr\omega_h(X;Y)=\Tr\omega_h(\alpha_{\tau,\vartheta}X;\alpha_{\tau,\vartheta}Y)$ for all $r\ge1$, $X,Y\in M^r$ and $h\in G(\C)$, the first identity of \cref{lem:twist}\labelcref{it:tw-words}. By \cref{lem:auto-transfer}, applied to $\xi_{\tau,\vartheta}$, which has the properties \labelcref{it:cmp-generic} and \labelcref{it:cmp-hodge} of \cref{prop:comparison} at the pairs $(h_{t_0}(z),h'_0(z))\in\MT_0(\R)$, $\alpha_{\tau,\vartheta}$ is an automorphism of $\End^0(A_{t_0})$; so the second identity there follows from the first by \cref{lem:words-normalizer}, and both hold for $\alpha_{\tau,\vartheta}$. The residual pairs are finitely many. We number $\alpha_1,\dots,\alpha_k$ the distinct automorphisms $\alpha_{\tau,\vartheta}$ of the residual pairs, and fix for each $i$ some $\chi_i\le\varepsilon$ such that $\alpha_i$ is not the identity on $e_{\chi_i}Me_{\chi_i}$.

For $1\le i\le k$, a point $t$ of class $M$, a path $\delta$ in $S_0(\C)$ from $t$ to $t_0$, with transport $T_\delta\colon H_1(A_t,\Q)\to V_\Q$, and $g\in G(\C)$ with $T_\delta(\End^0(A_t)\otimes\C)T_\delta^{-1}=gMg^{-1}$, which exists by \cref{lem:transport-class}, put
\begin{gather*}
\alpha_\delta(Y)=g\,\alpha_i(g^{-1}Yg)\,g^{-1}\qquad(Y\in gMg^{-1}),\\
\alpha_{i,t}(e)=T_\delta^{-1}\alpha_\delta(T_\delta eT_\delta^{-1})T_\delta\qquad(e\in\End^0(A_t)\otimes\C).
\end{gather*}
For each $t$ we fix one such pair $(\delta,g)$, and form $\alpha_\delta$ and $\alpha_{i,t}$ with it unless another is named.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:residual}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:re-def} If $\delta$ is replaced by $\delta$ followed by a loop at $t_0$ with monodromy $\mu\in\Pi_0$, then $T_\delta$ is replaced by $\mu T_\delta$, the element $\mu g$ satisfies the condition on $g$, and the formula with $\mu T_\delta$ and $\mu g$ gives the same $\alpha_{i,t}$.
\item\label{it:re-occur} Let $s$ be a point of $S$ over $t$ and $\fP$ a place over a place of kind \textup{(c)} such that the paired system for $\rho=\sigma_\fP|_L$ vanishes on the branch, and let $\vartheta$ be as in \cref{lem:horizontal} and $\alpha=\alpha_{\rho|_K,\vartheta}$. If $\alpha$ is not the identity on $e_\chi Me_\chi$ for some $\chi\le\varepsilon$, then $\alpha=\alpha_i$ for some $i$, and $\alpha_s=\alpha_{i,t}$, with $\alpha_s$ as in \cref{lem:twist}\labelcref{it:tw-target}. In particular $\alpha_{i,t}$ maps $\End^0(A_t)$ onto itself.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:re-def} The transport along $\delta$ followed by the loop is $\mu T_\delta$, which conjugates $\End^0(A_t)\otimes\C$ to $(\mu g)M(\mu g)^{-1}$, with $\mu g\in G(\C)$ as $\Pi_0\subset G(\Q)$. The formula for $\alpha_{i,t}$ depends on $T_\delta$ and $g$ only through $g^{-1}T_\delta$, and $(\mu g)^{-1}\mu T_\delta=g^{-1}T_\delta$.

\labelcref{it:re-occur} On the branch, $\xi=\xi_{\rho|_K,\vartheta}$ (\cref{sec:holonomy}), and the first identity of \cref{lem:twist}\labelcref{it:tw-words} holds for $\alpha$, so $(\rho|_K,\vartheta)$ is a residual pair, $\alpha=\alpha_i$ for some $i$, and \cref{lem:twist} applies to $\alpha$. Let $\delta_\gamma$ be the image in $S_0$ of the path $\gamma$ of \cref{lem:rigid-paired-limit}, so that $T_{\delta_\gamma}=T_\gamma$ and, as $A_s=A_t$, $M_\gamma=T_{\delta_\gamma}(\End^0(A_t)\otimes\C)T_{\delta_\gamma}^{-1}$. By \cref{lem:twist}\labelcref{it:tw-target}, the formula for $\alpha_{i,t}$ with $\delta_\gamma$ in place of $\delta$ and any $g_\gamma\in G(\C)$ with $M_\gamma=g_\gamma Mg_\gamma^{-1}$ in place of $g$ gives $\alpha_s$, an automorphism of the $\Q$-algebra $\End^0(A_s)=\End^0(A_t)$. Up to homotopy, $\delta$ is $\delta_\gamma$ followed by a loop at $t_0$; if $\mu$ is its monodromy, then $\mu^{-1}g$ is such a $g_\gamma$, so by \labelcref{it:re-def}, applied to $\delta_\gamma$ and $\mu^{-1}g$, and by the previous sentence, $\alpha_{i,t}=\alpha_s$.
\end{proof}

\emph{Integral points and local data.} We fix a faithful representation over $\Q$ of each $\Q$-simple factor of $\tilde G$. For such a factor $G_\star$ and a prime $q$, let $G_\star(\Z_q)$ be the group of the elements of $G_\star(\Q_q)$ whose matrices in this representation have entries in $\Z_q$, and $G_\star(\F_q)$ its image under reduction of the entries modulo $q$, and let $\tilde G(\Z_q)$ and $\tilde G(\F_q)$ be the products of the $G_\star(\Z_q)$ and of the $G_\star(\F_q)$. Let $\cS_{\rm g}$ be the set of primes $q$ such that $\mathbf D\not\subset\tilde G(\Z_q)$ or $\pi(\tilde G(\Z_q))$ does not preserve $T_q(A_{t_0})=H_1(A_{t_0},\Z)\otimes\Z_q$. It is finite, as $\mathbf D$ is finitely generated and, for some integer $m_0\ge1$, $\pi$ extends to a morphism over $\Z[1/m_0]$ from the closure of $\tilde G$ in the product of the general linear groups of these representations to $\GL(H_1(A_{t_0},\Z)\otimes\Z[1/m_0])$. As $G$ commutes with $E$, so does $\pi(\mathsf g)$ for $\mathsf g\in\tilde G(\Z_q)$.

Let $\mathcal O_E=E\cap\End(H_1(A_{t_0},\Z))$, and fix a finite Galois extension $K_2\subset\Qbar$ of $\Q$ such that $\End^0(A_{t_0})\otimes K_2$ and $E\otimes K_2$ are products of matrix algebras over $K_2$. It need not contain $K$. We call a prime $q\notin\cS_{\rm g}$ \emph{admissible} if it splits completely in $K_2$ and $\mathcal O_E\otimes\Z_q$ is a maximal order of $E\otimes\Q_q$; then $E\otimes\Q_q$ is a product of matrix algebras over $\Q_q$. For an admissible $q$ and $1\le i\le k$, the \emph{local data} for $i$ at $q$ are the following. We fix an embedding of $K_2$ into $\Q_q$, through which $e_{\chi_i}\in Z_E\otimes K_2$ becomes a nonzero central idempotent of $E\otimes\Q_q$, and a primitive idempotent $\mathsf e$ of $E\otimes\Q_q$ in $\mathcal O_E\otimes\Z_q$ with $\mathsf ee_{\chi_i}=\mathsf e$. With $V_{\Q_q}=V_\Q\otimes\Q_q$ we put
\[
\Lambda=\mathsf eT_q(A_{t_0})\subset\mathsf eV_{\Q_q},\qquad\mathsf N_0=\mathsf e(\End^0(A_{t_0})\otimes\Q_q)\mathsf e\subset\End(\mathsf eV_{\Q_q}),
\]
and, for $t$ and $\delta$ as above such that $\alpha_{i,t}$ maps $\End^0(A_t)$ onto itself,
\[
\mathsf N_\delta=\mathsf eT_\delta(\End^0(A_t)\otimes\Q_q)T_\delta^{-1}\mathsf e;
\]
then $\alpha_\delta$ maps $T_\delta\End^0(A_t)T_\delta^{-1}$ onto itself. Here $\alpha_i=\alpha_{\tau,\vartheta}$ for a residual pair $(\tau,\vartheta)$, so it is an automorphism of $\End^0(A_{t_0})$, as shown above. As $\alpha_i$ and $\alpha_\delta$ fix $E$ (\cref{prop:comparison}\labelcref{it:cmp-generic} for $\xi_{\tau,\vartheta}$, and $g$ commutes with $E$), their $\Q_q$-linear extensions preserve $\mathsf N_0$ and $\mathsf N_\delta$; and $\pi(\tilde G(\Z_q))$ preserves $\Lambda$. The $\Q$-simple factors $G_i$ of $\tilde G$, the finite Galois extensions $F_i\supset K_2$ of $\Q$ and the finite sets $\cS_i$ of primes, $1\le i\le k$, are given by the following theorem, which \cref{sec:twist} proves. For each residual twist $\alpha_i$, and each prime $q$ and point $t$ of class $M$ as in the theorem, it gives an element $\bar{\mathsf g}\in G_i(\F_q)$ such that, once the endomorphisms of $A_t$ are moved by any lift of $\bar{\mathsf g}$ to $\GL(\Lambda)$, no automorphism of $\Lambda$ realizes $\alpha_i$ on those of $A_{t_0}$ and $\alpha_{i,t}$ on those of $A_t$.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:tw-good}
For $1\le i\le k$ there are a $\Q$-simple factor $G_i$ of $\tilde G$, a finite Galois extension $F_i$ of $\Q$ containing $K_2$ and a finite set $\cS_i$ of primes, depending only on $C$, $M$, $t_0$ and the choices of this subsection made before the auxiliary primes, with the following property. Let $q\notin\cS_i$ be an admissible prime that splits completely in $F_i$, with any choice of the local data $\mathsf e$, $\Lambda$, $\mathsf N_0$ for $i$ at $q$. Let $t$ be a point of class $M$, $\delta$ a path in $S_0(\C)$ from $t$ to $t_0$ and $g\in G(\C)$ with $T_\delta(\End^0(A_t)\otimes\C)T_\delta^{-1}=gMg^{-1}$, such that $\alpha_{i,t}$, formed with $\delta$ and $g$, maps $\End^0(A_t)$ onto itself. Then there is $\bar{\mathsf g}\in G_i(\F_q)$ with the following property. Let $\mathsf g\in\tilde G(\Z_q)$ have its component in $G_i(\Z_q)$ reducing to $\bar{\mathsf g}$ and its other components reducing to $1$, and let $\mathsf u\in\GL(\Lambda)$ induce on $\Lambda/q\Lambda$ the same map as $\pi(\mathsf g)$. Then there is no $y\in\GL(\Lambda)$ with
\begin{gather*}
yey^{-1}=\alpha_i(e)\qquad(e\in\mathsf N_0\cap\End(\Lambda)),\\
y\,\mathsf ue'\mathsf u^{-1}y^{-1}=\mathsf u\,\alpha_\delta(e')\,\mathsf u^{-1}\qquad(e'\in\mathsf N_\delta\cap\End(\Lambda)).
\end{gather*}
\end{theorem}

\begin{lemma}\label{lem:torsor}
There are a finite set $\mathcal Z_1$ of primes and, for $2\le i\le k$ and primes $q_1,\dots,q_{i-1}$, a finite set $\mathcal Z_i(q_1,\dots,q_{i-1})$ of primes, such that for all primes $q_1,\dots,q_k$ with $q_i\notin\mathcal Z_i(q_1,\dots,q_{i-1})$ for $1\le i\le k$, $\mathbf D\subset\tilde G(\Z_{q_i})$ for each $i$ and the map $\mathbf D\to\prod_{i=1}^k\tilde G(\F_{q_i})$, $h\mapsto(\bar h)_i$, with $\bar h$ the reduction of $h$ modulo $q_i$ in the $i$-th factor, is surjective.
\end{lemma}

\begin{proof}
Let $\mathbf D'\subset\mathbf D$ be a subgroup of finite index. The Zariski closure of $\mathbf D$ is a finite union of translates of that of $\mathbf D'$, so the latter has finite index in the connected group $\tilde G$ and is $\tilde G$; and $\mathbf D'$ is finitely generated. We view $\tilde G$ as a closed subgroup of the product of the general linear groups of the representations of its $\Q$-simple factors fixed above. By the strong approximation theorem of Matthews, Vaserstein and Weisfeiler, and of Nori and Weisfeiler, in the form of \cite[Thm.~1.1]{Bre15}, there is a finite set $\mathcal Z(\mathbf D')$ of primes, which we take to contain those at which an element of $\mathbf D$ is not integral, finitely many as $\mathbf D$ is finitely generated, such that for every prime $p\notin\mathcal Z(\mathbf D')$ the Zariski closure of $\tilde G$ over $\Z_{(p)}$ is smooth and the reduction of $\mathbf D'$ modulo $p$ is the group of $\F_p$-points of its special fiber. This group contains the reduction of $\tilde G(\Z_p)$, which contains that of $\mathbf D'$; so the reduction of $\mathbf D'$ modulo $p$ is $\tilde G(\F_p)$. Put $\mathcal Z_1=\mathcal Z(\mathbf D)$. For $i\ge2$ and primes $q_1,\dots,q_{i-1}$ with $q_{i'}\notin\mathcal Z_{i'}(q_1,\dots,q_{i'-1})$ for $i'<i$, put $\tilde G_{<i}=\prod_{i'<i}\tilde G(\F_{q_{i'}})$, let $\mathbf D^{(i-1)}$ be the kernel of $\mathbf D\to\tilde G_{<i}$, a normal subgroup of finite index, and put $\mathcal Z_i(q_1,\dots,q_{i-1})=\mathcal Z(\mathbf D^{(i-1)})\cup\{q_1,\dots,q_{i-1}\}$; for other $q_1,\dots,q_{i-1}$ let $\mathcal Z_i(q_1,\dots,q_{i-1})$ be empty. We show by induction on $i$ that $\mathbf D$ maps onto $\tilde G_{\le i}=\prod_{i'\le i}\tilde G(\F_{q_{i'}})$. For $i=1$ this is the choice of $\mathcal Z_1$. Let $i\ge2$ and $(b,b')\in\tilde G_{<i}\times\tilde G(\F_{q_i})$. By induction there is $h\in\mathbf D$ with image $b$ in $\tilde G_{<i}$; let $b''$ be its image in $\tilde G(\F_{q_i})$. As $q_i\notin\mathcal Z(\mathbf D^{(i-1)})$, there is $h'\in\mathbf D^{(i-1)}$ with image $b''^{-1}b'$ in $\tilde G(\F_{q_i})$, and its image in $\tilde G_{<i}$ is $1$. So $hh'$ has image $(b,b')$.
\end{proof}

\emph{The marked cover.} We choose primes $q_1<\dots<q_k$ one after the other such that each $q_i$ is admissible, splits completely in $F_i$, is distinct from $\ell_1$ and $\ell_2$, lies outside $\cS_i$ and $\mathcal Z_i(q_1,\dots,q_{i-1})$, and is prime to the denominators of the entries of $\xi_{\tau,\vartheta}$ and $\xi_{\tau,\vartheta}^{-1}$, in bases of $H_1(A_{t_0},\Z)$ and $H_1(A^\tau_{t_0},\Z)$, for the residual pairs with $\alpha_{\tau,\vartheta}=\alpha_i$. This is possible, as the primes that split completely in $F_i$ have positive density and each other condition excludes finitely many primes. The $q_i$ must be prime to $N=\ell_1\ell_2$: as $S_0$ carries a full level-$N$ structure, $\Pi_0$ acts trivially on $H_1(A_{t_0},\Z/N)$, so at a prime dividing $N$ no element of $\Pi_0$ moves a level structure.

We enlarge $K$ so that it is Galois over $\Q$ and the points of order $q_1\cdots q_k$ of $A_{t_0}$ are defined over it, and fix a $K$-point $s_0$ over $s_0^\flat$ of the fiber product $S^\flat\times_{\cA_{g,N}}\cA_{g,Nq_1\cdots q_k}$ over $K$, that is, a symplectic level-$q_i$ structure on $A_{t_0}$, defined over $K$, for each $i$. As $N$ and $q_1\cdots q_k$ are coprime, this fiber product is the scheme of symplectic level-$q_1\cdots q_k$ structures on the abelian scheme over $S^\flat$, which is finite \'etale over $S^\flat$. Let $S$ be its connected component that contains $s_0$, a connected finite \'etale cover of $S^\flat$; a point of $S$ over a point $t$ of $S_0$ is a point of $S^\flat$ over $t$ together with a symplectic level-$q_i$ structure on $A_t$ for each $i$; these level structures form its \emph{marking}.

The marking is locally constant on $S(\C)$, so the monodromy group of $S$ at $s_0$ acts trivially on $H_1(A_{t_0},\Z/q_i)$ for each $i$. As $S$ is normal and connected, it is irreducible, so $\Gal(\Qbar/K)$ permutes the irreducible components of $S\otimes_K\Qbar$ transitively; these are disjoint, as $S\otimes_K\Qbar$ is normal, and the one through the $K$-point $s_0$ is fixed. So $S$ is geometrically irreducible over $K$, as \cref{sec:rigid-setup} requires. Over $\C$, $S\to S^\flat$ is Galois, with group the image of the monodromy group $\pi(\mathbf D)$ of $S^\flat$ (\cref{lem:list}\labelcref{it:li-lift}) in $\prod_i\Sp(H_1(A_{t_0},\F_{q_i}))$. By \cref{lem:torsor}, for every $(\bar{\mathsf g}_i)_i\in\prod_iG_i(\F_{q_i})$ there is $h\in\mathbf D$ with $\bar h=\bar{\mathsf g}_i$ in $\tilde G(\F_{q_i})$ for each $i$, where $\bar{\mathsf g}_i$ is read in $\tilde G(\F_{q_i})=\prod_\star G_\star(\F_{q_i})$ with $1$ as all its other components.

For $\tau\in\Hom(K,\Qbar)$, with restriction $\tau^\flat$ to $K$ as it was before the enlargement above, the list for $\tau$ consists of the composites with $S\to S^\flat$ of the members $\vartheta$ of the list for $\tau^\flat$, and for the comparison of $\tau$ and such a composite we take $\xi_{\tau^\flat,\vartheta}$, which is allowed, as the properties of the comparisons involve $\tau$ only through $\tau^\flat$ (\cref{sec:holonomy}); the twist is $\alpha_{\tau^\flat,\vartheta}$. This is the cover $S$ of \cref{sec:rigid-setup}, and we take $\cS$ to contain the $q_i$. Only then are the chart data, the set $\cS$ and the comparisons $y$ of \cref{sec:twist-free,sec:holonomy-proof} chosen, for this $S$; the points $t$ come after all these choices, each with the point of $S$ over it chosen in \cref{prop:selection}, and the places last.

\emph{Specialization.} Let $\fP$ be a place of $\Qbar$ over a prime $p\nmid N$, $\mathcal O_\fP$ its valuation ring, with residue field $\bar\F_p$, $\mathcal U$ the universal abelian scheme over $\cA_{g,N}$, and $q\ne p$ a prime. A point of $\cA_{g,N}(\Qbar)$ extends to at most one point of $\cA_{g,N}(\mathcal O_\fP)$; if it does, reduction of torsion points maps the $q$-adic Tate module of the fiber of $\mathcal U$ isomorphically onto that of the fiber at the reduction. For two such points with the same reduction, the composite of the first of these isomorphisms with the inverse of the second is the \emph{specialization isomorphism} from the first point to the second. Let $\sigma\in\Gal(\Qbar/\Q)$ map $\fP$ to itself and induce $c\mapsto c^p$ on $\bar\F_p$. If a point extends to a point with reduction $\bar z$, its image under $\sigma$ extends to a point with reduction $\bar z^{(p)}$, and the reduction of the image under $\sigma$ of a torsion point of its fiber is the image of the reduction of that point under the relative Frobenius $\mathcal U_{\bar z}\to\mathcal U_{\bar z}^{(p)}$, an isogeny of degree prime to $q$. So the specialization isomorphisms commute with the maps that $\sigma$ induces on the Tate modules. At a place of kind (c) we fix a place of $\Qbar$ over $\fP$, which we also write $\fP$, and an extension $\sigma$ of $\sigma_\fP$ to $\Qbar$ as above. For $s$ in the residue disk of $s_0$ at $\fP$, the images in $\cA_{g,N}$ of $s$ and $s_0$, given by $A$ and by each $\vartheta^*A_0^\tau$, extend to points of $\cA_{g,N}(\mathcal O_\fP)$ with the same reduction, by the chart data (\cref{sec:rigid-local}); we write $\mathrm{sp}_s\colon T_q(A_s)\to T_q(A_{t_0})$ and $\mathrm{sp}^\vartheta_s\colon T_q((\vartheta^*A_0^\tau)_s)\to T_q(A^\tau_{t_0})$ for the specialization isomorphisms. For a path $\beta$ in $S(\C)$ from $s$ to $s_0$ we write $T_\beta$ and $T^\vartheta_\beta$ for the transports of $H_1(A,\Z_q)$ and $H_1(\vartheta^*A_0^\tau,\Z_q)$ along it, and for $\lambda$ in the profinite completion of $\pi_1(S(\C),s_0)$ we write $T_\lambda$ and $T^\vartheta_\lambda$ for the continuous extensions of the monodromy, on $T_q(A_{t_0})$ and $T_q(A^\tau_{t_0})$.

\begin{lemma}\label{lem:specialization}
Let $\fP$ be a place of $\Qbar$ over a prime $p\notin\cS$, $s\in S(\Qbar)$ a point in the residue disk of $s_0$ at $\fP$, $\beta$ a path in $S(\C)$ from $s$ to $s_0$, and $q\ne p$ a prime. There is $\lambda$ in the profinite completion of $\pi_1(S(\C),s_0)$ such that $\mathrm{sp}_s=T_\lambda T_\beta$ and, for each $\tau$ and each $\vartheta$ of the list for $\tau$, $\mathrm{sp}^\vartheta_s=T^\vartheta_\lambda T^\vartheta_\beta$.
\end{lemma}

\begin{proof}
Let $R$ be the valuation ring of the restriction of $\fP$ to the fixed field of its inertia group in $\Gal(\Qbar/K)$, a strictly henselian discrete valuation ring, $F'$ a finite extension of the fraction field of $R$ over which $s$ is defined, and $R'$ the valuation ring of $\fP$ in $F'$, also strictly henselian. As $p\notin\cS$, the model $\mathfrak X$ of $S^\circ$ in the chart data is smooth over $R'$ with geometrically irreducible generic fiber, so $\mathfrak X$ is normal and, being flat over $R'$ with irreducible generic fiber, connected; and $A$ and the $\vartheta^*A_0^\tau$ extend to abelian schemes over $\mathfrak X$, pulled back from $\mathcal U$. The points $s$ and $s_0$ extend to sections of $\mathfrak X$ over $R'$ with the same closed point $\bar x$. For the lisse sheaves of $q$-adic Tate modules of these abelian schemes, the specialization maps along the two sections identify the fibers at $s$ and at $s_0$ with that at $\bar x$, by reduction of torsion points; so the specialization isomorphisms are the transports along one \'etale path of $\mathfrak X$ from $s$ to $s_0$, the same for all these sheaves. By \cite[V, Prop.~8.2]{SGA1}, applied to $\mathfrak X$ and its generic point, every \'etale path of $\mathfrak X$ is the image of one of its generic fiber $\mathfrak X_{F'}$, and those from $s$ to $s_0$ are composites of paths of $S^\circ_{\Qbar}$ with the images under $s_0$ of elements of $\Gal(\Qbar/F')$. These elements lie in the inertia group of $\fP$, and they act trivially on the fibers at $s_0$, the $q$-adic Tate modules of $A_{t_0}$ and of $A^\tau_{t_0}$, as these abelian varieties have good reduction at $\fP$ \cite[Thm.~1]{SerreTate}. So the specialization isomorphisms are the transports along one \'etale path of $S^\circ_{\Qbar}$, and so of $S^\circ_\C$ \cite[XIII, proof of Cor.~2.12]{SGA1}. By the comparison of the \'etale and the topological fundamental groups \cite[XII, Cor.~5.2]{SGA1}, such a path is the composite of a path in $S^\circ(\C)$ from $s$ to $s_0$ with an element of the profinite completion of $\pi_1(S^\circ(\C),s_0)$; as that path is the composite of $\beta$ with a loop at $s_0$ in $S(\C)$, the assertion follows.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:q-comparison}
Let $s$ be a point of $S$ over a point of class $M$ and $\fP$ a place over a place of kind \textup{(c)}, with residue characteristic $p$, such that the paired system for $\rho=\sigma_\fP|_L$ vanishes on the branch. Let $\vartheta$ be as in \cref{lem:horizontal}, $\tau=\rho|_K$, $\xi=\xi_{\tau,\vartheta}$ and $\alpha=\alpha_{\tau,\vartheta}$, and $q\ne p$ a prime at which $\xi$ and $\xi^{-1}$ are integral, so that $\xi$ maps $T_q(A_{t_0})$ onto $T_q(A^\tau_{t_0})$. Let $\sigma_*\colon T_q(A_{t_0})\to T_q(A^\tau_{t_0})$ be the map induced by $\sigma$ on torsion points and $\mathsf Y=\xi^{-1}\sigma_*\in\GL(T_q(A_{t_0}))$. Then
\[
\mathsf Ye\mathsf Y^{-1}=\alpha(e)\quad(e\in\End^0(A_{t_0})),\qquad\mathsf Y\,\mathrm{sp}_sP\,\mathrm{sp}_s^{-1}\mathsf Y^{-1}=\mathrm{sp}_s\,\alpha_s(P)\,\mathrm{sp}_s^{-1}\quad(P\in\End^0(A_s)),
\]
with $\alpha_s$ as in \cref{lem:twist}\labelcref{it:tw-target}. In particular $\mathsf Y$ commutes with $E$.
\end{lemma}

\begin{proof}
The endomorphisms of $A_{t_0}$ are defined over $K$ and those of $A_s$ over $L$, so $\sigma_*e=\rho(e)\sigma_*$ for $e\in\End(A_{t_0})$ and for $e\in\End(A_s)$, with $\sigma_*$ also the map $T_q(A_s)\to T_q(A^\rho_s)$. So $\mathsf Ye\mathsf Y^{-1}=\xi^{-1}\rho(e)\xi=\alpha(e)$ for $e\in\End^0(A_{t_0})$, which is $e$ for $e\in E$. As $\vartheta(s)$ is the image of $\rho(s)$ (\cref{lem:horizontal}), $A^\rho_s$ is the fiber of $\vartheta^*A_0^\tau$ at $s$, and the images in $\cA_{g,N}$ of $\vartheta(s)$ and of $\vartheta(s_0)=t_0^\tau$ are those of $s$ and of $s_0$ under $\sigma$. So $\sigma_*\mathrm{sp}_s=\mathrm{sp}^\vartheta_s\sigma_*$, by the commutation of the specialization isomorphisms with $\sigma$. Let $\beta$ be a path in $S(\C)$ from $s$ to $s_0$ and $\lambda$ as in \cref{lem:specialization}. By \cref{lem:horizontal}\labelcref{it:hz-group} and \cref{cor:descent}, the monodromy of $H_1(A,\Q)\oplus H_1(\vartheta^*A_0^\tau,\Q)$ on $S(\C)$ at $s_0$ lies in $\{(g,\xi g\xi^{-1}):g\in G(\C)\}$, so $\xi$ is the value at $s_0$ of a horizontal section of the local system of homomorphisms from $H_1(A,\Q)$ to $H_1(\vartheta^*A_0^\tau,\Q)$. Its value at $s$ is $(T^\vartheta_\beta)^{-1}\xi T_\beta$, and also $T'^{-1}_{\gamma'}\xi T_\gamma=\xi_s$, as the transport of $H_1(\vartheta^*A_0^\tau,\Q)$ along $\gamma$ is $T'_{\gamma'}$ (\cref{lem:horizontal}). By continuity $\xi T_\lambda=T^\vartheta_\lambda\xi$, and so $\xi\,\mathrm{sp}_s=T^\vartheta_\lambda\xi T_\beta=T^\vartheta_\lambda T^\vartheta_\beta\xi_s=\mathrm{sp}^\vartheta_s\xi_s$. For $P\in\End^0(A_s)$,
\[
\mathsf Y\,\mathrm{sp}_sP\,\mathrm{sp}_s^{-1}\mathsf Y^{-1}=\xi^{-1}\mathrm{sp}^\vartheta_s\,\rho(P)\,(\mathrm{sp}^\vartheta_s)^{-1}\xi=\mathrm{sp}_s\,\xi_s^{-1}\rho(P)\xi_s\,\mathrm{sp}_s^{-1}=\mathrm{sp}_s\,\alpha_s(P)\,\mathrm{sp}_s^{-1}.\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:selection}
Every point $t$ of class $M$ has a point $s$ of $S$ over it with the following property. Let $\fP$ be a place over a place of kind \textup{(c)} such that the paired system for $\rho=\sigma_\fP|_L$ vanishes on the branch, and $\vartheta$ as in \cref{lem:horizontal}. Then $\alpha_{\rho|_K,\vartheta}$ is the identity on $e_\chi Me_\chi$ for every $\chi\le\varepsilon$.
\end{proposition}

\begin{proof}
Let $\delta$ and $g$ be the path and the element fixed for $t$. For each $i$ such that $\alpha_{i,t}$ maps $\End^0(A_t)$ onto itself, let $\bar{\mathsf g}_i\in G_i(\F_{q_i})$ be given by \cref{thm:tw-good} for $q_i$ with its local data, $t$, $\delta$ and $g$. For the other $i$ let $\bar{\mathsf g}_i=1$; by \cref{lem:residual}\labelcref{it:re-occur}, $\alpha_i$ then occurs at no place as in the statement, for any point of $S$ over $t$. Let $h\in\mathbf D$ be as in the paragraph on the marked cover, with $\bar h=\bar{\mathsf g}_i$ in $\tilde G(\F_{q_i})$ for each $i$, and $\lambda^\flat$ a loop at $s_0^\flat$ with $\mathbf m(\lambda^\flat)=h$. Its image in $S_0(\C)$ is a loop at $t_0$ with monodromy $\pi(h)$ (\cref{lem:list}\labelcref{it:li-lift}). The lift to $S$ of $\delta$ followed by this loop that ends at $s_0$ is a path $\beta$ from a point $s$ of $S$ over $t$, and $T_\beta=\pi(h)T_\delta$.

Let $\fP$, $\rho$ and $\vartheta$ be as in the statement, $p$ the residue characteristic, and suppose that $\alpha=\alpha_{\rho|_K,\vartheta}$ is not the identity on some $e_\chi Me_\chi$, $\chi\le\varepsilon$. By \cref{lem:residual}\labelcref{it:re-occur}, $\alpha=\alpha_i$ for some $i$, and $\alpha_s=\alpha_{i,t}$ maps $\End^0(A_t)$ onto itself, so that $\bar{\mathsf g}_i$ was given by \cref{thm:tw-good}. Let $q=q_i$; as $q\in\cS$ and $p\notin\cS$, $q\ne p$. By \cref{lem:specialization}, $\mathrm{sp}_s=T_\lambda T_\beta$ for some $\lambda$ in the profinite completion of $\pi_1(S(\C),s_0)$, so $\mathsf u=\mathrm{sp}_sT_\delta^{-1}$ is $T_\lambda\pi(h)$. The monodromy group of $S$ at $s_0$ lies in $G(\Q)$, which commutes with $E$, and acts trivially on $H_1(A_{t_0},\Z/q)$ (the paragraph on the marked cover); by continuity, so does $T_\lambda$. As $h\in\mathbf D\subset\tilde G(\Z_q)$ and $q\notin\cS_{\rm g}$, $\pi(h)$ preserves $T_q(A_{t_0})$ and commutes with $E$. So $\mathsf u$ is an automorphism of $T_q(A_{t_0})$ that commutes with $E$ and is congruent to $\pi(h)$ modulo $q$. It maps $\Lambda$ onto itself, and we write $\mathsf u$ also for its restriction to $\Lambda$, which induces on $\Lambda/q\Lambda$ the same map as $\pi(h)$; and the component of $h$ in $G_i(\Z_q)$ reduces to $\bar{\mathsf g}_i$ and its other components reduce to $1$.

By the choice of $q_i$, \cref{lem:q-comparison} applies. As $\mathsf Y$ commutes with $E$, it maps $\Lambda$ onto itself; let $y\in\GL(\Lambda)$ be its restriction. For $e\in\mathsf N_0\cap\End(\Lambda)$, $e=\mathsf eX\mathsf e$ with $X\in\End^0(A_{t_0})\otimes\Q_q$, and $yey^{-1}=\mathsf e\mathsf YX\mathsf Y^{-1}\mathsf e=\mathsf e\alpha_i(X)\mathsf e=\alpha_i(e)$. For $e'\in\mathsf N_\delta\cap\End(\Lambda)$, $e'=\mathsf eT_\delta PT_\delta^{-1}\mathsf e$ with $P\in\End^0(A_t)\otimes\Q_q$. As $\mathsf u$ commutes with $\mathsf e$, $\mathrm{sp}_s=\mathsf uT_\delta$ and $T_\delta\alpha_s(P)T_\delta^{-1}=\alpha_\delta(T_\delta PT_\delta^{-1})$,
\[
y\,\mathsf ue'\mathsf u^{-1}y^{-1}=\mathsf e\,\mathsf Y\mathrm{sp}_sP\,\mathrm{sp}_s^{-1}\mathsf Y^{-1}\mathsf e=\mathsf e\,\mathrm{sp}_s\,\alpha_s(P)\,\mathrm{sp}_s^{-1}\mathsf e=\mathsf u\,\alpha_\delta(e')\,\mathsf u^{-1}.
\]
With $\mathsf g=h$, this contradicts the choice of $\bar{\mathsf g}_i$.
\end{proof}

\begin{proof}[Proof of \cref{prop:rigid-paired}]
The cover $S$ is the one fixed above, before the points, and we enlarge $\cS$ by $\cS_{\rm u}$ and $\cS_{\rm h}$; the $q_i$ lie in $\cS$ already. Let $t$ be as in \cref{prop:rigid-paired} and $s$ the point given by \cref{prop:selection}, and suppose that, at a place $\fP$ over a place $v$ of kind \textup{(c2)}, with residue characteristic $p$, the paired system for $\rho=\sigma_\fP|_L$ vanishes on the branch, for some $W$ and $\Theta$. By \cref{lem:rigid-paired-limit,lem:rigid-goursat}, $\Gamma$ is the graph of an isomorphism between the simply connected covers of $G$ and $G^\rho$; by \cref{cor:descent} it is the graph of an isomorphism $\varphi\colon G\to G^\rho$ over $\Q$; and by \cref{lem:list}\labelcref{it:li-branch} there is $\vartheta$ as in \cref{lem:horizontal}, so that $\xi=\xi_{\rho|_K,\vartheta}$ and $\alpha=\alpha_{\rho|_K,\vartheta}$ (\cref{sec:holonomy}). By \cref{prop:selection}, $\alpha$ is the identity on $e_\chi Me_\chi$ for every $\chi\le\varepsilon$, and $G$ acts nontrivially on $\varepsilon V$; so $p\in\cS_{\rm u}\cup\cS_{\rm h}$ by \cref{prop:holonomy}, which rests on \cref{prop:untwisted}. As $v$ has kind (c), $p\notin\cS$, a contradiction.
\end{proof}

\section{Heights}\label{sec:rigid-height-proof}

This section completes the proof of \cref{prop:rigid-heights} and deduces \cref{thm:rigid-heights,thm:rigid} from it. We state the interpolation theorem, bound the sizes of its inputs, select a group of retained places that carries a share $1/O(d)$ of the height, and apply the theorem to that group. Below, $c$ and $\kappa$ denote positive constants that depend only on $C$, $K$, $t_0$, $h$ and the choices made with them in \cref{sec:rigid-setup,sec:rigid-local}; they change from line to line.

\subsection{The interpolation theorem}\label{sec:interpolation}

For a tuple $y=(y_1,\dots,y_N)$ over a number field $K'$ let $\haff(y)=\sum_vw_v\log\max(1,|y_1|_v,\dots,|y_N|_v)$, with $w_v=[K'_v:\Q_v]/[K':\Q]$, and for a polynomial let $\haff$ be that of its coefficients. A weighted collection of places of $K'$ may split a place into places of a larger field, with weights that add up to the weight of the place they split. We use the following theorem of OpenAI's preprint, in our notation.

\begin{theorem}[{\cite[Thm.~2.1]{OpenAIA2}}]\label{thm:rigid-interpolation}
Fix integers $N,s_1,b\ge1$, a real number $C_0\ge2$, and a finite list of regular algebraic germs and of horizontal matrix germs, in rational frames, of connections regular at their centers, on fixed algebraic curves over number fields, with their duals and inverses. There is $c_1$, depending only on these data, with the following property. Let $d,h\ge2$, let $z=(a,U)\in\mathbb A^N(\Qbar)$ with $a\ne0$, let $\Omega$ be a weighted collection of places of a number field $K'$ containing the coordinates of $z$, with no bound on $[K':\Q]$, and let
\[
E_\alpha(a,U)=\sum_{j\ge0}a^je_{\alpha,j}(U)\qquad(1\le\alpha\le s_2\le s_1)
\]
be such that each equation $E_\alpha(a,U)=0$ holds in $\C_v$ for every $v\in\Omega$, and:
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item $\haff(z)\le C_0d^{C_0}h$, $|a|_v<1$ for $v\in\Omega$, $\sum_{v\in\Omega}w_v\log|a|_v^{-1}\ge h/(C_0d^{C_0})$ and $\sum_{v\in\Omega}w_v\log^+\|U\|_v\le C_0d^{C_0}(1+\log h)^{C_0}$, where $\log^+\|U\|_v$ is the logarithm of the maximum of $1$ and the absolute values of the coordinates of $U$,
\item the $e_{\alpha,j}$ are polynomials over $K'$ with $\deg e_{\alpha,j}\le C_0(1+j)$ and
\[
\haff(e_{\alpha,j})\le C_0(1+j+d)^{C_0}(1+\log h)^{C_0},
\]
and there are $b_v\ge0$ with $\sum_{v\in\Omega}w_vb_v\le C_0d^{C_0}(1+\log h)^{C_0}$ and
\[
\Bigl|\sum_{j\ge l}a^je_{\alpha,j}(U)\Bigr|_v\le|a|_v^l\exp((l+1)b_v)\qquad(l\ge0,\ v\in\Omega),
\]
\item as analytic functions of $(a,U)$, the $E_\alpha$ are polynomial combinations of degree at most $b$ of the coordinates and the fixed germs evaluated at $a$, and possibly at $aR$ for a coordinate $R$ of $U$, with constant coefficients that may depend on $z$, the algebraic germs being regular functions on fixed local charts of their curves,
\item for every irreducible closed $W\subset\mathbb A^N_{\Qbar}$ containing $z$ on which $a$ is nonconstant, and every prime divisor $\Theta$ of the normalization of $W$ above a component of $W\cap\{a=0\}$, some $E_\alpha$ is not identically zero on the branch of $W$ at a general point of $\Theta$.
\end{enumerate}
Then $h\le c_1d^{c_1}$.
\end{theorem}

\subsection{Heights and sizes}\label{sec:sizes}

\emph{Heights and endomorphisms.} Let $\bar S$ be the smooth projective completion of $S$. For $s\in S(\Qbar)$ put $d=\max(2,[K(s):K])$ and $h_0=h_{[s_0]}(s)+c_0$, with $h_{[s_0]}$ a Weil height for the divisor $[s_0]$ on $\bar S$ and $c_0$ chosen so that $h_0\ge2$ everywhere. The proofs of \cite[Lemma~6.2 and Prop.~6.3]{JasAg} use only that $S$ is a smooth curve over $K$ with a principally polarized abelian scheme, and they give the following. For each of the finitely many nonconstant rational functions on $\bar S$ that we use, namely $x$, the $u_\nu$ and their conjugates, the height of its value at $s$ is at most $c\,h_0$; so $h(a)\le c\,h_0$ and $\haff(u)\le c\,h_0$. The field $L$ has $[L:\Q]\le cd$. And $\End^0(A_s)$ is spanned by elements $e\in\End(A_s)$ with $q(e)\le c(dh_0)^\kappa$; we take $P_1,\dots,P_m$ among them.

\emph{Lattices and coordinates.} For every finite place $v$ of $L$ there is a lattice $\mathcal H_v\subset\mathcal H_s\otimes L_v$ over the ring of integers of $L_v$ preserved by $\End(A_s)$, and at a place over $p\notin\cS$ with $s$ in the residue disk of $s_0$ it is the lattice spanned by the frame \cite[Prop.~6.4]{JasAg}. The proof there uses the toroidal compactifications $\mathfrak X_i$ of $\cA_{g,\ell_i}$ and the biextension on their semiabelian schemes, not the monodromy, and applies here. At the places of kind (b) the coordinates are bounded by the next lemma, which holds for every class and is independent of the size of the endomorphism, of the point, of its degree and of the ramification.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:rigid-toric-frames}
Let $\mathfrak q$ be a finite place of $K$ at which $A_{t_0}$ does not have potentially good reduction, and $\Delta_{\mathfrak q}$ the disk of \cref{lem:rigid-torus}, a small disk about $s_0$ in the generic fiber. There is $c_{\mathfrak q}$ with the following property. Let $s$ be a point of $S$ algebraic over $K$, $e\in\End(A_s)$, and $v$ a place over $\mathfrak q$ of a finite extension of $K(s)$ over which $e$ is defined, and suppose that the realization $s_v$ of $s$ at $v$ lies in $\Delta_{\mathfrak q}$. Then every entry of the matrix of $e$ in the frame at $s$ has absolute value at most $c_{\mathfrak q}$ at $v$. The same holds on the conjugates $S^\tau$.
\end{lemma}

\begin{proof}
We follow the proof of \cite[Lemma~6.5]{JasAg}. Let $p$ be the residue characteristic of $\mathfrak q$, $\ell_i\ne p$, and let $F$, the affine open $\Spec\mathcal A\subset\mathfrak X_i\otimes\mathcal O_F$, its basis $\varepsilon_1,\dots,\varepsilon_n$ of the bundle $\mathcal H$ of \cite[Prop.~6.4]{JasAg}, which is $H_1^{\rm dR}$ on the abelian locus, and the matrix $Q$ of the frame of \cref{sec:rigid-setup} in this basis be as in the proof of \cite[Lemma~4.2]{JasAg}; the entries of $Q$ and $Q^{-1}$ are rational functions on $S$ regular at $s_0$. On $\Delta_{\mathfrak q}$ they are power series in $x$ over $F$ that converge on a disk of twice its radius, so at every point of $\Delta_{\mathfrak q}$, over every finite extension of $F$, they have absolute value at most a constant $c'$. Let $s$, $e$ and $v$ be as in the statement; enlarging the extension, we may assume that it contains $F$, which changes no absolute value. By the choice of $\Delta_{\mathfrak q}$ in the proof of \cite[Lemma~4.2]{JasAg}, $s_v$ gives an integral point of $\Spec\mathcal A$; this is where the disk must be small, as the bound fails on the whole residue tube. So by the proof of \cite[Prop.~6.4]{JasAg} the lattice spanned by the $\varepsilon_k(s_v)$ over the ring of integers at $v$ is preserved by $e$: the endomorphisms $e$ and $e^\dagger$ extend over the ring of integers, $e^\dagger$ being an endomorphism and not only a quasi-endomorphism because the abelian scheme on $S$ is principally polarized (\cref{lem:principal}); so the matrix $E$ of $e$ in this basis is integral at $v$, and the matrix of $e$ in the frame at $s$ is $Q(s_v)^{-1}EQ(s_v)$, whose entries have absolute value at most $c'^2$ at $v$ by the ultrametric inequality. The constant depends only on the choices made with $t_0$ and $\mathfrak q$. On $S^\tau$ we conjugate all choices.
\end{proof}

For $e\in\End(A_s)$ let $\|e\|_v$ be the largest absolute value of an entry of the matrix of $e$ in the frame at $s$. The proof of \cite[Lemma~6.6]{JasAg} applies here, with \cref{lem:rigid-toric-frames} at the places of kind (b), and gives: $\sum_{v\nmid\infty}w_v\log^+\|e\|_v\le ch_0$, with the term at $v$ equal to $0$ at places of kind (c) and at most $c$ at places of kinds (a) and (b); and at an archimedean $v$, $\|e\|_v\le c_v(s)\,q(e)^{1/2}$ with $\sum_{v\mid\infty}w_v\log^+c_v(s)\le ch_0$ and $c_v(s)\le c$ if $s\in\Delta_v$. The same holds on the conjugates $S^\tau$. We also omit the finitely many zeros of the two sections $\varsigma_1,\varsigma_2$ chosen in that proof.

\begin{corollary}\label{cor:rigid-coordinates}
For $s$ over a point of class $M$, $\haff(\mathbf P)\le c(h_0+\log d)$; at places of kind \textup{(c)} the coordinates of $\mathbf P$ are integral; at places of kinds \textup{(a)} and \textup{(b)}, $\log^+\|\mathbf P\|_v\le c(1+\log(dh_0))$. For $\mathbf P'=\rho(\mathbf P)$ in the conjugate frame the heights agree, and at a place $\fP$ over a place of kind \textup{(c)} with $\rho=\sigma_\fP|_L$ the coordinates of $\mathbf P'$ are integral.
\end{corollary}

\begin{proof}
Combine the choice of the $P_j$, the lattices, \cref{lem:rigid-toric-frames} and the bounds above. Coordinates in the conjugate frame are conjugates of coordinates, so the heights agree; at a place $\fP$ over a place of kind (c) with $\rho=\sigma_\fP|_L$, $\rho(s)=\sigma_\fP(s)$ is in the residue disk of $\rho(s_0)$, and $\cS$ was chosen for all conjugates.
\end{proof}

\subsection{Groups and mass}\label{sec:mass}

We group the retained places, those of kinds (a)--(c). A place of kind (a) gets the tag (archimedean or not, $\mathbf r$), with $\mathbf r$ from \cref{prop:rigid-systems}\labelcref{it:sys-single}. The places of kind (b) form one group, and so do those of kind (c1). A place $\fP$ over a place of kind (c2) gets the tag $\rho=\sigma_\fP|_L\in\Hom(L,\Qbar)$. Places with the same tag form a group, and all places of a group carry the same system, since its constants, among the $B_i$, the $d_k$, $\mathbf r$ and the $B_i'=\rho(B_i)$, and the conjugate curve and its germs depend only on the tag. There are at most $(1+\#\cS)[L:\Q]$ groups of kind (a), as each place of $L$ over $\infty$ or $\cS$ gives one tag, and at most $[L:\Q]$ of kind (c2). So there are at most $(2+\#\cS)[L:\Q]+2\le cd$ groups.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:rigid-mass}
Let $\mathcal T(a)$ be the set of primes $p\notin\cS$ with $|a|_v<1$ for some place $v\mid p$ of $L$. Then $\sum_{p\in\mathcal T(a)}\beta_p\le c(1+\log(dh_0))^2$. Either $h_0\le cd^\kappa$, or some group $\Omega$ has $\sum_{v\in\Omega}w_v\log|a|_v^{-1}\ge h_0/(cd)$.
\end{lemma}

\begin{proof}
We follow the proof of \cite[Lemma~6.8]{JasAg}. Take local Weil functions $\lambda_v$ for $[s_0]$ with $\sum_vw_v\lambda_v(s)=h_{[s_0]}(s)+O(1)$, normalized so that at a place over $p\notin\cS$, $\lambda_v(s)=\log|a|_v^{-1}$ on the residue disk of $s_0$ and $\lambda_v(s)=0$ off it. At each of the finitely many embeddings of $K$ over $\infty$ or over $\cS$, $\lambda_v=\log|x|_v^{-1}+O(1)$ on $\Delta_v$, respectively $\Delta_{\mathfrak q}$, as $x$ is a local parameter at $s_0$. Off the open disk about $s_0$ with the same radius, $\lambda_v$ is bounded above, since the complement of that disk is compact in $\bar S(\C)$, or in the Berkovich analytification of $\bar S$, and does not contain $s_0$. This holds over every finite extension. In particular a place at which $|a|_v<1$ but $s$ is not in the disk about $s_0$, for instance because $s$ is close to another zero of $x$, contributes at most a constant, and it is not retained. So the dropped places of kind (d) contribute at most $c$ in all, except those over $p\notin\cS$ with $s$ in the residue disk and $|a|_v\ge\exp(-2\beta_p)$. These lie over primes $p\in\mathcal T(a)$, and they contribute at most $2\beta_p$ per unit of weight above $p$. A place of $\Q(a)$ over $p$ at which $|a|<1$ contributes at least $\log2/[\Q(a):\Q]$ to $h(1/a)=h(a)$, so $\#\mathcal T(a)\le[\Q(a):\Q]h(a)/\log2\le cdh_0$. The $i$-th prime is at least $i+1$ and $\log u/(u-1)$ decreases, so
\[
\sum_{p\in\mathcal T(a)}\beta_p\le\sum_{i\le cdh_0}\frac{\log(i+1)}{i}\le c(1+\log(dh_0))^2.
\]
In all, the retained places carry at least $h_0-c(1+\log(dh_0))^2$, which is at least $h_0/2$ unless $h_0\le cd^\kappa$; then one of the at most $cd$ groups carries at least $h_0/(cd)$. Splitting a place of $L$ into the places of $\tilde L$ above it preserves the sum.
\end{proof}

\subsection{Coefficients and tails}\label{sec:coefficients}

Write
\[
T(a)=\sum_jT_ja^j,\qquad T(a)^{-1}=\sum_jT^-_ja^j,\qquad f_\nu(a)=\sum_jf_{\nu,j}a^j.
\]
Each member of a system, other than a base expression, is a polynomial with coefficients in $K$, or in $K\rho(K)$ in the case of the paired system for $\rho$, in the entries of $T(a)$, $T(a)^{-1}$ and $\mathbf P$, and, for the paired system, of $T'(aR)$, $T'(aR)^{-1}$ and $\mathbf P'$, minus $r_{ij}$ for the single system. Its degree is bounded in terms of $n$ and $m$. Expanding in $a$ writes it as $\sum_je_ja^j$, with $e_j$ a polynomial in the coordinates $U$ of $z$ other than $a$. The base expressions have coefficients $u_\nu-f_{\nu,0}$, $-f_{\nu,j}$, and $u'_\nu-f'_{\nu,0}$, $-f'_{\nu,j}R^j$.

\begin{lemma}\label{lem:rigid-coefficients}
For each group, with its point $z=(a,U)$:
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item\label{it:coef-point} $\haff(z)\le c(h_0+\log d)$, and $\sum_{v\in\Omega}w_v\log^+\|U\|_v\le c(1+\log(dh_0))$, with zero terms at places over places of kind \textup{(c)},
\item\label{it:coef-coef} $\deg e_j\le c(1+j)$ and $\haff(e_j)\le c(1+j)^2+c(1+\log(dh_0))$,
\item\label{it:coef-tail} the tails satisfy the inequality of \cref{thm:rigid-interpolation}\textup{(ii)} with $b_v=\beta_p$ at places over places of kind \textup{(c)} and $\sum_{v\in\Omega}w_vb_v\le c(1+\log(dh_0))^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
We follow the proof of \cite[Lemma~6.9]{JasAg}.

\labelcref{it:coef-point} The coordinates are $a$, $u$, $\mathbf P$, and for the paired system $u'$, $\mathbf P'$ and $R$, with $h(R)\le2h(a)$ and $|R|_\fP=1$. Use the bounds on $h(a)$ and $\haff(u)$, \cref{cor:rigid-coordinates}, the boundedness of $u$ on the disks $\Delta_v$ and $\Delta_{\mathfrak q}$ and its integrality on the residue disks.

\labelcref{it:coef-coef} The degree of $e_j$ in $U$ is bounded in terms of $n$ and $m$, except for the factor $R^j$ in the paired system and the base expressions $-f'_{\nu,j}R^j$. At $p\notin\cS$, $j!\,T_j$ and $j!\,T^-_j$ are integral, by the recurrence for the solution of an integral connection at an ordinary point with value $1$ there, and $f_{\nu,j}$ is integral. The coefficient of $a^j$ in a product of power series whose $j$-th coefficients times $j!$ are integral has the same property, by the multinomial theorem, so the coefficients of $j!\,e_j$ are integral at $p\notin\cS$. At the finitely many other places $\|T_j\|_v,\|T^-_j\|_v\le c_v^{j+1}$, and $e_j$ has at most $c(1+j)^c$ terms. So for $j\ge1$ the coefficients of $e_j$ have height at most $c(1+j\log(j+1))$. Those of $e_0$ also involve the $r_{ij}$, which are integers with $|r_{ij}|\le c(dh_0)^\kappa$ by \cref{prop:rigid-systems}\labelcref{it:sys-single} and the choice of the $P_j$; they are the only constants that depend on $s$.

\labelcref{it:coef-tail} At a place over a place of kind (c), all coordinates and constants are integral, so $|e_j(U)|_v\le|j!|_v^{-1}\le e^{j\beta_p}$, and as $|a|_ve^{\beta_p}<e^{-\beta_p}<1$, $|\sum_{j\ge l}a^je_j(U)|_v\le|a|_v^le^{l\beta_p}$. These places lie over primes in $\mathcal T(a)$, so \cref{lem:rigid-mass} bounds $\sum_vw_vb_v$ there. At a place of kind (a) or (b), each germ converges on $|x|_v=3\varrho_v/4$, so $|e_j(U)|_v\le M_v(3\varrho_v/4)^{-j}$ with $M_v=c_v\max(1,\|U\|_v)^c\max(1,\|\mathbf r\|_v)$ and $c_v$ depending only on the restriction of $v$ to $K$, by Cauchy's estimate. As $|a|_v\le\varrho_v/2$, the tail from $l$ on is at most $3M_v(4|a|_v/3\varrho_v)^l$, so $b_v=\log(3M_v)+\log(4/3\varrho_v)$ works. These places have total weight at most $1+\#\cS$, and $\log^+\|\mathbf r\|_v$ is $0$ at finite places and at most $c(1+\log(dh_0))$ at infinite ones.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{prop:rigid-heights}}{Proposition 4.1}}\label{sec:proof-heights}

\begin{proof}
The bound over an enlarged field $K$ gives it over the original one. Let $\Sigma_C$ be the finite set of singular points of $C$; the points of $\bar C$ over $\Sigma_C$ are finitely many, and we take $c$ larger than their heights. For $t\notin\Sigma_C$ and $\bar t$ over $t$, $K(\bar t)=K(t)$, and the finite map $S_0\to C^\nu$, of degree $b_0$, is flat over the regular curve $C^\nu$; so every point of $S_0$ over $t$ has degree at most $b_0[K(t):K]$ over $K$, and every point $s$ of $S$ over $t$ has $[K(s):K]\le\deg(S/S_0)\,b_0[K(t):K]$. We take for $s$ the point given by \cref{prop:rigid-paired}. If $\Delta_h$ is the divisor of $h$ on $\bar C$ and $\Delta_S$ its pullback to $\bar S$, then for an integer $k_0>\deg\Delta_S$ the divisor $k_0[s_0]-\Delta_S$ has positive degree, so $h(\bar t)\le k_0\,h_{[s_0]}(s)+c$. It therefore suffices to prove $h_0\le cd^\kappa$ for these points $s$, other than the finitely many omitted in \cref{sec:rigid-setup} and above.

By \cref{lem:rigid-mass}, either $h_0\le cd^\kappa$ or there is a group $\Omega$ with $\sum_{v\in\Omega}w_v\log|a|_v^{-1}\ge h_0/(cd)$. Its equations hold at every place of $\Omega$ by \cref{prop:rigid-systems}. We apply \cref{thm:rigid-interpolation} to $\Omega$, with $h=h_0$ and the fixed data: $N=1+k+n^2m$, or $2+2k+2n^2m$ for the paired system, where $k$ is the number of the coordinates $u_j$; a number $s_1$ and a number $b$ that depend only on $n$, $m$ and $k$; a suitable $C_0$; and the germs $T^\tau$, $(T^\tau)^{-1}$, $f_\nu^\tau$ of the conjugates $S^\tau$. Hypothesis (i) is \cref{lem:rigid-coefficients}\labelcref{it:coef-point} with the mass of $\Omega$, and (ii) is \cref{lem:rigid-coefficients}\labelcref{it:coef-coef,it:coef-tail}. For (iii), each $E_\alpha$ is a polynomial, of degree bounded in terms of $n$ and $m$, in the entries of $T(a)$, $T(a)^{-1}$ (and of $T'(aR)$, $T'(aR)^{-1}$) and the coordinates of $\mathbf P$ (and of $\mathbf P'$), or is linear in $u$ and $f_\nu(a)$ (or in $u'$ and $f'_\nu(aR)$), and its only constants depending on $s$ are the $r_{ij}$. Hypothesis (iv) is \cref{prop:rigid-single} for groups of kind (a), \cref{prop:rigid-minors} for those of kinds (b) and (c1), and \cref{prop:rigid-paired} for those of kind (c2). The fixed data depend only on the kind of the group, so \cref{thm:rigid-interpolation} gives $h_0\le cd^\kappa$.
\end{proof}

\subsection{Proofs of \texorpdfstring{\cref{thm:rigid-heights,thm:rigid}}{Theorems 1.2 and 1.1}}\label{sec:rigid-proof}

\begin{proof}[Proof of \cref{thm:rigid-heights}]
As the bound over a larger field gives it over $K$, we may assume that $K$ is large enough for what follows. We may also assume that some smooth point $t_0$ of $C$ of class $M$ has no special image in any $S_w$, as otherwise the points to be bounded lie among the finitely many singular points. Let $C^\sharp\to C$, of degree $b$, and $C^\sharp\to C''$ be the finite cover and the classifying map of \cref{lem:principal}, defined over $K$, and $\bar C^\sharp\to\bar C''$ the induced map of the smooth projective models of the normalizations of $C^\sharp$ and $C''$; it is nonconstant, so finite. Let $t\in C(\Qbar)$ be a smooth point of $C$ of class $M$ without special image in any $S_w$ (the singular points are finitely many, and we take $c$ larger than their heights), $\tilde t\in C^\sharp$ a point over $t$, $t''\in C''$ its image and $\bar t''\in\bar C''$ the image of $\tilde t$. Then $t''$ has class $M'$. Moreover $[K(t''):K]\le[K(\tilde t):K]\le b\,[K(t):K]$. Let $h''$ be a height on $\bar C''$ attached to a divisor of positive degree. The pullbacks of $h$ and $h''$ to $\bar C^\sharp$ are attached to divisors of positive degree, so $h(t)\le k\,h''(\bar t'')+c$ for an integer $k$ and all such $t$. Let $\tilde t_0\in C^\sharp(K)$ be a point over $t_0$ and $t_0''$ its image in $C''$. Then $t_0''$ has class $M'$, and its image in each $S''_w$ is not special, as $H_1(A''_{\tilde t_0},\Q)$ is the sub-Hodge structure $V'_\Q$ of $H_1(A_{t_0},\Q)$, on which $G$ acts faithfully, so the two Hodge cocharacters have the same projection to each $\Q$-simple factor of the adjoint group of $G$. \Cref{prop:rigid-heights}, for $M'$ on $C''$ centered at $t_0''$, bounds $h''(\bar t'')$ by $c\,[K(t''):K]^\kappa$, and the theorem follows.
\end{proof}

\begin{proof}[Proof of \cref{thm:rigid}]
We take $K$ and $h$ as in \cref{sec:use-mt} and discard the finitely many singular points of $C$. By \cref{cor:codim} the points of class $M$ lie on special subvarieties of codimension at least $2$, so by \cref{thm:cmh} only finitely many of them have special image in $S_w$ for some moving factor $w$. The others satisfy $h(t)\le c\,[K(t):K]^\kappa$ by \cref{thm:rigid-heights}, and $\dim\langle t\rangle\le\dim S-2$ by \cref{cor:codim}, with $S$ again the special subvariety of the theorem; by \cref{cor:class} they are finitely many.
\end{proof}

\section{Weight one, spin modules and cells}\label{sec:toolkit}

This section collects three tools: the irreducible modules on which a weight-one element has exactly two eigenvalues (\cref{lem:match-types}), the Clifford algebra with its spin and half-spin modules (\cref{lem:clifford}), and the cells into which a quadratic space is cut by a Lie algebra of orthogonal maps that acts semisimply and is generated by maps of rank two with the eigenvalues $1$ and $-1$ (\cref{lem:spin-cells}). They are used in \cref{sec:matching,sec:holonomy-proof,sec:twist}; a reader may go on to \cref{sec:matching} and come back to each lemma when it is cited.

\emph{Weight one.} Let $\mathfrak h$ be a simple Lie algebra over $\C$ and $x\in\mathfrak h$ a nonzero semisimple element such that $\operatorname{ad}x$ has eigenvalues in $\{-1,0,1\}$. Fix a Cartan subalgebra $\mathfrak t\ni x$ and a basis $\{\alpha_t\}$ of its roots for which $x$ is dominant, and let $\varpi_t$ be the fundamental weights, $P$ and $Q$ the weight and root lattices, and $V(\nu)$ the irreducible module of highest weight $\nu$. Let $\mathcal A(x)$ be the set of nontrivial irreducible $\mathfrak h$-modules, up to isomorphism, on which $x$ has exactly two eigenvalues, which differ by $1$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:match-types}
There is a node $s$ with $\alpha_s(x)=1$ and $\alpha_t(x)=0$ for $t\ne s$, and $\alpha_s$ has coefficient $1$ in the highest root. The modules in $\mathcal A(x)$ are the following, with $W$ the standard module in types $\mathrm A$ and $\mathrm C$ and nodes numbered as in \cite[1.3.9]{Del79}: in type $\mathrm A_{n-1}$, all $\Lambda^kW$, $1\le k\le n-1$, if $s$ is an end node, and $W$ and $W^*$ otherwise; in type $\mathrm B_l$, the spin module; in type $\mathrm C_l$, $W$; in type $\mathrm D_l$, the two half-spin modules if $s=1$, the vector module if $l\ge5$ and $s\in\{l-1,l\}$, and the two of $V(\varpi_1),V(\varpi_3),V(\varpi_4)$ other than $V(\varpi_s)$ if $l=4$; in types $\mathrm E_6$ and $\mathrm E_7$, none; and no other type has such an $x$. The highest weights of the modules in $\mathcal A(x)$, and $0$, have distinct classes in $P/Q$.\enlargethispage{\baselineskip}
\end{lemma}

\begin{proof}
The first assertion is shown for $m_v$ in the proof of \cref{lem:codim}, which uses only that $m_v$ is, like $x$, a nonzero semisimple element of a simple Lie algebra whose adjoint has eigenvalues in $\{-1,0,1\}$; and $\alpha_s$ has coefficient $1$ in the highest root, as $x$ pairs with the highest root to at most $1$. The weights of $V(\nu)$ lie in $\nu+Q$, and its lowest weight is $w_0\nu$, with $w_0$ the longest element of the Weyl group; so the eigenvalues of $x$ on $V(\nu)$ lie in $\nu(x)-\mathbf Z$, between $w_0\nu(x)$ and $\nu(x)$, which occur, and $V(\nu)\in\mathcal A(x)$ if and only if $(\nu-w_0\nu)(x)=1$. This is the condition (1.3.6.1) of \cite{Del79}, whose solutions are determined in \cite[1.3.7--1.3.9, Remark~1.3.10(i)]{Del79}: they are the fundamental weights at the starred nodes of Table~1.3.9 for the special node $s$, and in type $\mathrm A_{n-1}$ with $s=1$ every $\varpi_k$, as $\varpi_k-w_0\varpi_k=\varpi_k+\varpi_{n-k}$ has $\alpha_1$-coefficient $(n-k)/n+k/n=1$; this gives the list, and the types $\mathrm E_8$, $\mathrm F_4$ and $\mathrm G_2$ have no special node. Two weights have the same class in $P/Q$ only if every simple root has an integral coefficient in their difference. Table~1.3.9 gives, for each special node $s$, the coefficients of $\alpha_s$ in the fundamental weights: in type $\mathrm A_{n-1}$ that of $\alpha_1$ in $\varpi_k$ is $(n-k)/n$; in types $\mathrm B_l$ and $\mathrm C_l$ the one weight in the list has a coefficient $1/2$; in type $\mathrm D_l$ those of $\alpha_1$ in $\varpi_1,\varpi_{l-1},\varpi_l$ are $1,1/2,1/2$, and those of $\alpha_l$ are $1/2$ in $\varpi_1$ and $(l-2)/4$, $l/4$ in the two half-spin weights. The last assertion follows.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:weight-A}
In the notation above let $\mathfrak h=\mathfrak{sl}(W)$, with $\dim W=n\ge2$. Then $x=p-k/n$ with $p$ an idempotent of rank $k$, $1\le k\le n-1$, and $s=k$; so $s$ is an end node exactly when $k\in\{1,n-1\}$, and then $x=\pm(p_1-1/n)$ with $p_1$ an idempotent of rank one. Moreover $P/Q\cong\Z/n\Z$, with the class of $\varpi_k$ mapping to $k$.
\end{lemma}

\begin{proof}
In a basis of eigenvectors of $x$, the eigenvalues of $\operatorname{ad}x$ on the matrix units are the differences of the eigenvalues of $x$; so any two eigenvalues of $x$ differ by $0$ or $\pm1$, and as $x\ne0$ has trace $0$, it has exactly two, $e$ and $e+1$, of multiplicities $n-k$ and $k$ with $1\le k\le n-1$. The trace gives $e=-k/n$, so $x=p-k/n$ with $p$ the projection onto the eigenspace for $e+1$ along the other. If the first $k$ vectors of the basis span the image of $p$, $x$ is dominant for the basis $\alpha_t=\varepsilon_t-\varepsilon_{t+1}$, with $\varepsilon_t$ the $t$th diagonal entry, and $\alpha_t(x)$ is $1$ for $t=k$ and $0$ otherwise; so $s=k$. If $k=n-1$, then $x=-(p_1-1/n)$ with $p_1=1-p$ of rank one. Finally $P/Q$ has order $n$, the determinant of the Cartan matrix, and $\varpi_k=\varepsilon_1+\dots+\varepsilon_k$, so $\varpi_k-k\varpi_1=\sum_{t\le k}(\varepsilon_t-\varepsilon_1)\in Q$; so the class of $\varpi_1$ generates $P/Q$, and the last assertion follows.
\end{proof}

\begin{lemma}\label{lem:gl-gen}
Let $W$ be a finite-dimensional complex vector space.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:gl-gen-gl} A Lie subalgebra $\mathfrak g\subset\mathfrak{gl}(W)$ that acts irreducibly on $W$ and contains a semisimple $H$ with the eigenvalue $1$ on a line $W_1$ and $0$ on a hyperplane $W_0$ is $\mathfrak{gl}(W)$.
\item\label{it:gl-gen-sl} A Lie subalgebra $\mathfrak q\subset\mathfrak{sl}(W)$ that acts irreducibly on $W$ and contains a semisimple element with exactly two eigenvalues, one of them of multiplicity one, is $\mathfrak{sl}(W)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:gl-gen-gl} If $\dim W=1$, $H=1$ spans $\mathfrak{gl}(W)$. Otherwise, as $\operatorname{ad}H$ is semisimple, $\mathfrak g$ is the sum of its intersections $\mathfrak g_e$ with the eigenspaces of $\operatorname{ad}H$ for $e=-1,0,1$, which are $\Hom(W_1,W_0)$, $\End(W_1)\oplus\End(W_0)$ and $\Hom(W_0,W_1)$. The space $W_1+\mathfrak g_{-1}W_1$ is $\mathfrak g$-stable, as $\mathfrak g_0$ preserves $W_1$ and $W_0$, $\mathfrak g_1$ maps $W_0$ into $W_1$ and kills $W_1$, and $\mathfrak g_{-1}$ kills $W_0$; so it is $W$, $\mathfrak g_{-1}W_1=W_0$, and $\mathfrak g_{-1}=\Hom(W_1,W_0)$. The common kernel of $\mathfrak g_1$ in $W_0$ is $\mathfrak g$-stable, as $[\mathfrak g_0,\mathfrak g_1]\subset\mathfrak g_1$; so it is $0$, and $\mathfrak g_1=\Hom(W_0,W_1)$. The Lie algebra generated by these two spaces is stable under $\operatorname{ad}\mathfrak{gl}(W)$, so it is an ideal of $\mathfrak{gl}(W)$ contained in $\mathfrak{sl}(W)$, and it is $\mathfrak{sl}(W)$. As $\Tr H=1$, $\mathfrak g=\mathfrak{gl}(W)$.

\labelcref{it:gl-gen-sl} If $y\in\mathfrak q$ has the eigenvalue $c$ on a line and $c'\ne c$ on a hyperplane, then $H=(y-c')/(c-c')$ lies in $\mathfrak q+\C$, which acts irreducibly; so $\mathfrak q+\C=\mathfrak{gl}(W)$ by \labelcref{it:gl-gen-gl}, and $\mathfrak q\supset[\mathfrak q+\C,\mathfrak q+\C]=\mathfrak{sl}(W)$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:ext-adjoint}
Let $W$ be a complex vector space of dimension $n\ge2$, and for $1\le k\le n-1$ let $\partial_k$ be the representation of $\mathfrak{gl}(W)$ on $\Lambda^kW$ by derivations. The adjoint representation of $\mathfrak{sl}(W)$ occurs exactly once in $\End(\Lambda^kW)$, as $\partial_k(\mathfrak{sl}(W))$, and $\Tr(\partial_k(X)\partial_k(Y))=\binom{n-2}{k-1}\Tr(XY)$ for $X,Y\in\mathfrak{sl}(W)$.
\end{lemma}

\begin{proof}
As $\mathfrak{sl}(W)$ is simple and $\partial_k\ne0$ on it, $\partial_k(\mathfrak{sl}(W))$ is a copy of the adjoint representation. Let $(w_i)$ be a basis of $W$, $w_J$ the wedge product of the $w_i$, $i\in J$, in increasing order, and $\chi_i$ the $i$th diagonal entry. A copy of the adjoint representation in $\End(\Lambda^kW)$ contains a nonzero $Y$ of weight $\chi_1-\chi_n$ that commutes with the $\partial_k(E_{i,i+1})$. As $Yw_J$ has the weight of $w_J$ plus $\chi_1-\chi_n$, $Y$ kills $w_J$ unless $J=K\cup\{n\}$ with $K\subset\{2,\dots,n-1\}$, and $Yw_{K\cup\{n\}}=c_K\partial_k(E_{1n})w_{K\cup\{n\}}$ with $c_K\in\C$. For $2\le i\le n-2$, $E_{i,i+1}$ commutes with $E_{1n}$; applying $Y\partial_k(E_{i,i+1})=\partial_k(E_{i,i+1})Y$ to $w_{K\cup\{n\}}$ with $i+1\in K$ and $i\notin K$ gives $c_K=c_{K'}$ for $K'=K\smallsetminus\{i+1\}\cup\{i\}$. These moves connect all the $K$, so $Y\in\C\partial_k(E_{1n})$, and the adjoint representation occurs once. The form $\Tr(\partial_k(X)\partial_k(Y))$ is invariant, hence a multiple of $\Tr(XY)$, as $\mathfrak{sl}(W)$ is simple; at $X=Y=E_{11}-E_{22}$, $\partial_k(X)^2$ is $1$ on the $w_J$ with $|J\cap\{1,2\}|=1$ and $0$ on the others, so its trace is $2\binom{n-2}{k-1}$, while $\Tr(X^2)=2$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:sl-pair}
Let $W=U\oplus V$ be a complex vector space with $U,V\ne0$ and $n=\dim W\ge4$, and $\mathfrak s=\mathfrak{sl}(U)\oplus\mathfrak{sl}(V)\subset\mathfrak{sl}(W)$. Then $\mathfrak s\cap\operatorname{Ad}(h)\mathfrak s\ne0$ for every $h\in\SL(W)$.
\end{lemma}

\begin{proof}
Let $a=\dim U\le b=\dim V$, exchanging $U$ and $V$ if necessary. If $a=1$, $\mathfrak s$ has dimension $(n-1)^2-1$, which is more than half of $\dim\mathfrak{sl}(W)=n^2-1$ as $n\ge4$, so it meets each of its conjugates. Let $a\ge2$. The set of $h$ with $\dim(\mathfrak s+\operatorname{Ad}(h)\mathfrak s)<2\dim\mathfrak s$ is Zariski closed in $\SL(W)$. Let $Q_1$ be a positive definite Hermitian form on $W$ with $U\perp V$. The Zariski closure of $\operatorname{SU}(Q_1)$ is an algebraic subgroup of $\SL(W)$ whose Lie algebra contains $\mathfrak{su}(Q_1)$, which spans $\mathfrak{sl}(W)$, so it is $\SL(W)$; and as $\operatorname{SU}(Q_1)$ is a connected real-analytic manifold, a regular function on $\SL(W)$ that vanishes on a nonempty open subset of $\operatorname{SU}(Q_1)$ vanishes on $\operatorname{SU}(Q_1)$, hence on $\SL(W)$. So it suffices to find a nonempty open subset of $\operatorname{SU}(Q_1)$ on which $\mathfrak s\cap\operatorname{Ad}(h)\mathfrak s\ne0$. Let $h\in\operatorname{SU}(Q_1)$ with $U\cap hU=0=U\cap hV$, put $U'=hU$ and $V'=hV=U'^\perp$, let $\pi,\pi'$ be the orthogonal projections onto $U,U'$, and $E_c$ the eigenspaces of the self-adjoint $\pi\pi'|_U$, so that $0<c<1$. The spaces $\Pi_c=E_c+\pi'E_c$ are stable under $\pi$ and $\pi'$, mutually orthogonal (as $\langle\pi'u,u_1\rangle=c_1\langle u,u_1\rangle$ for $u\in E_c$, $u_1\in E_{c_1}$), of dimension $2\dim E_c$, and $\Pi_c\cap U=E_c$; their orthogonal complement $R$ lies in $V$, is stable under $\pi'$ and meets $U'$ in $0$ by dimension, so it lies in $V\cap V'$. Hence each of $U,V,U',V'$ is the sum of its intersections with the $\Pi_c$ and $R$, and meets $\Pi_c$ in dimension $\dim E_c$; so $X=\sum_cz_c1_{\Pi_c}$ with $\sum_cz_c\dim E_c=0$ lies in $\mathfrak s\cap\operatorname{Ad}(h)\mathfrak s$, and it can be taken nonzero if $\pi\pi'|_U$ is not a scalar. These conditions on $h$ are open, and they hold for the product of the rotations by distinct angles in $(0,\pi/2)$ in the planes $\C e_i+\C e_{a+i}$, $i\le a$, for an orthonormal basis $(e_i)$ with $U=\C e_1+\dots+\C e_a$.
\end{proof}

\emph{Clifford algebras and spin modules.} Let $\mathcal Q$ be a vector space of dimension $n\ge2$ over an algebraically closed field $k$ of characteristic $\ne2$, with a nondegenerate symmetric bilinear form $(\ ,\ )$, and write $n=2l$ or $n=2l+1$. For $u,w\in\mathcal Q$ let $u\wedge w\in\mathfrak{so}(\mathcal Q)$ be $x\mapsto(w,x)u-(u,x)w$; this identifies $\Lambda^2\mathcal Q$ with $\mathfrak{so}(\mathcal Q)$, and
\[
[v_1\wedge v_2,v_3\wedge v_4]=(v_2,v_3)v_1\wedge v_4-(v_2,v_4)v_1\wedge v_3-(v_1,v_3)v_2\wedge v_4+(v_1,v_4)v_2\wedge v_3.
\]
For a nondegenerate subspace $U$, $\mathfrak{so}(U)\subset\mathfrak{so}(\mathcal Q)$ is the subalgebra that kills $U^\perp$, and $\operatorname{SO}(U)$ the corresponding subgroup. Let $\mathrm{Cl}=\mathrm{Cl}^0\oplus\mathrm{Cl}^1$ be the Clifford algebra of $\mathcal Q$, with $xy+yx=2(x,y)$ for $x,y\in\mathcal Q$, graded by parity, and for a subspace $U$ let $\mathrm{Cl}(U)$ be the subalgebra generated by $U$, with even and odd parts $\mathrm{Cl}^0(U)$ and $\mathrm{Cl}^1(U)$. For an orthonormal basis $(e_i)$ of $\mathcal Q$ and $A\subset\{1,\dots,n\}$ let $e_A$ be the product of the $e_i$, $i\in A$, in increasing order, and $\Lambda^k\subset\mathrm{Cl}$ the span of the $e_A$ with $|A|=k$. For a nondegenerate subspace $U$ let $\operatorname{vol}(U)$ be the product of an orthonormal basis of $U$, and $\upsilon=\operatorname{vol}(\mathcal Q)$; for even $n$ let $\Omega=i^le_1\cdots e_{2l}$. A \emph{Witt basis} consists of vectors $f_{\pm1},\dots,f_{\pm l}$ with $(f_i,f_{-j})=\delta_{ij}$ and $(f_i,f_j)=(f_{-i},f_{-j})=0$ for $i,j>0$, and, for odd $n$, a vector $f_0$ orthogonal to them with $(f_0,f_0)=1$; let $L$ and $L'$ be the spans of the $f_i$ and of the $f_{-i}$, $i>0$. On $S=\Lambda^\bullet L$ let $u\in L$ act by $u\wedge$, $u'\in L'$ by twice the contraction with $(u',\cdot)$, and $f_0$ by $(-1)^{\deg}$; for even $n$ let $S_+=\Lambda^{\rm even}L$ and $S_-=\Lambda^{\rm odd}L$. For $A\subset\{1,\dots,l\}$ let $f_A\in S$ be the product of the $f_i$, $i\in A$, in increasing order, and $H_i=f_i\wedge f_{-i}$; we write weights as the vectors of eigenvalues of $H_1,\dots,H_l$. Finally let $j\colon\mathfrak{so}(\mathcal Q)\to\mathrm{Cl}^0$ be the linear map with $j(u\wedge w)=\frac14(uw-wu)$, and for $x\in\Lambda^\bullet\mathcal Q$ and $g\in\operatorname O(\mathcal Q)$ let $\Lambda^\bullet(g)$ act on $\Lambda^\bullet\mathcal Q$ by the exterior powers of $g$, and $\mathfrak{so}(\mathcal Q)$ act by the derivations that extend its action on $\mathcal Q$. Parts \labelcref{it:cl-alg}--\labelcref{it:cl-irr} of the next lemma are standard; we state them, with short proofs or references, in the notation used below.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:clifford}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:cl-alg} $S$ is a $\mathrm{Cl}$-module, and the $e_A$ form a basis of $\mathrm{Cl}$. For even $n$, $\mathrm{Cl}\to\End(S)$ is an isomorphism; $\mathrm{Cl}^0$ preserves $S_+$ and $S_-$ and $\mathrm{Cl}^1$ exchanges them, and the elements of $\mathrm{Cl}$ that preserve $S_+$ and $S_-$ form $\mathrm{Cl}^0$, which is isomorphic to $\End(S_+)\times\End(S_-)$; $\Omega^2=1$, $\Omega$ is central in $\mathrm{Cl}^0$, anticommutes with $\mathrm{Cl}^1$ and acts on $S_+$ and $S_-$ by opposite signs. We choose the sign of $\Omega$, which changes at most with the orientation of the basis, so that $\Omega=\eta$ on $S_\eta$, $\eta=\pm1$, and put $p_\eta=\frac12(1+\eta\Omega)$, the projection onto $S_\eta$. For odd $n$, $\upsilon$ is central in $\mathrm{Cl}$, $\upsilon^2=\pm1$, $\mathrm{Cl}^0\to\End(S)$ is an isomorphism, and $\mathrm{Cl}=\mathrm{Cl}^0\oplus\mathrm{Cl}^0\upsilon$. For a nondegenerate subspace $U$, $\operatorname{vol}(U)^2=\pm1$, and $\operatorname{vol}(U)$ commutes or anticommutes with $x\in U$ according as $\dim U$ is odd or even, and with $x\perp U$ according as $\dim U$ is even or odd.
\item\label{it:cl-spin} Let $k=\C$ and $n\ge3$. Then $j$ is an injective homomorphism of Lie algebras with $[j(Y),x]=Yx$ for $Y\in\mathfrak{so}(\mathcal Q)$ and $x\in\mathcal Q$. Through $j$, $S$, and $S_\pm$ for even $n$, are representations of $\mathfrak{so}(\mathcal Q)$ and of the simply connected group $\operatorname{Spin}(\mathcal Q)$, each $h$ acting by an element of $\mathrm{Cl}^0$, also written $h$, with $hxh^{-1}=\bar hx$ for $x\in\mathcal Q$, where $\bar h$ is the image of $h$ in $\operatorname{SO}(\mathcal Q)$, and $\exp Y$ acting by the exponential of $j(Y)$ in $\mathrm{Cl}^0$. On the stabilizer $\mathfrak{gl}(L)$ of $L$ and $L'$, $j(Y)$ acts on $S$ as $Y$ by derivations minus $\frac12\Tr(Y|_L)$. So $H_i$ acts on $f_A$ by $\frac12$ or $-\frac12$ according as $i$ is or is not in $A$, the $f_A$ have the weights $\frac12(\pm1,\dots,\pm1)$, once each, and for even $n$, $S_+$ and $S_-$ have those whose number of minus signs has the parity of $l$, respectively the other parity. The representation $S$ for odd $n$, the spin representation, and $S_+$ and $S_-$ for even $n$, the half-spin representations, are irreducible, and $S_+\not\cong S_-$.
\item\label{it:cl-wedge} Over any field of characteristic $\ne2$ and for any symmetric bilinear form on $\mathcal Q$, the following holds, where the statements on $\Lambda^k$ and $\operatorname{vol}(U)$ are in the set-up above. Let $x\in\mathcal Q$ act on $\Lambda^\bullet\mathcal Q$ by $x\wedge{}+\iota_x$, with $\iota_x$ the contraction by $(x,\cdot)$. This makes $\Lambda^\bullet\mathcal Q$ a $\mathrm{Cl}$-module, and $\mathrm{Cl}\to\Lambda^\bullet\mathcal Q$, $c\mapsto c\cdot1$, is an isomorphism of vector spaces, compatible with the actions of $\operatorname O(\mathcal Q)$; let $\mathsf q\colon\Lambda^\bullet\mathcal Q\to\mathrm{Cl}$ be its inverse, the \emph{quantization map}. Then $\mathsf q(b_1\wedge\dots\wedge b_d)=b_1\cdots b_d$ for $b_1,\dots,b_d\in\mathcal Q$ with $(b_i,b_{i'})=0$ for $i\ne i'$. So $\mathsf q$ maps $\Lambda^k\mathcal Q$ onto $\Lambda^k$, which does not depend on the basis; the automorphism of $\mathrm{Cl}$ induced by $g\in\operatorname O(\mathcal Q)$ is $\mathsf q\circ\Lambda^\bullet(g)\circ\mathsf q^{-1}$, which we also write $\Lambda^\bullet(g)$; and for orthogonal nondegenerate subspaces $U,U'$, products of elements of $\mathrm{Cl}(U)$ and of $\mathrm{Cl}(U')$ correspond under $\mathsf q$ to wedge products. In characteristic $0$, $\mathsf q$ maps $x_1\wedge\dots\wedge x_d$ to $\frac1{d!}\sum_\pi\operatorname{sgn}(\pi)x_{\pi(1)}\cdots x_{\pi(d)}$. For a subspace $B$ let $[B]=\mathsf q(b_1\wedge\dots\wedge b_d)$ for a basis $(b_i)$ of $B$; it is $b_1\cdots b_d$ for a basis with $(b_i,b_{i'})=0$ for $i\ne i'$, which exists (a basis of the radical of $B$ and an orthogonal basis of a complement), it is nonzero and determined by $B$ up to a nonzero scalar, and $[U]$ is a multiple of $\operatorname{vol}(U)$ for nondegenerate $U$, which is therefore defined up to sign. Conjugation by $\operatorname{vol}(U)$ is $\Lambda^\bullet\bigl((-1)^{\dim U}r_U\bigr)$, where $r_U\in\operatorname O(\mathcal Q)$ is $-1$ on $U$ and $1$ on $U^\perp$. Over $\C$, $\operatorname{Ad}(h)$ acts on $\mathrm{Cl}$ as $\Lambda^\bullet(\bar h)$ for $h\in\operatorname{Spin}(\mathcal Q)$, and $\operatorname{ad}j(Y)$ as the derivation that extends $Y\in\mathfrak{so}(\mathcal Q)$.
\item\label{it:cl-trace} For $x\in\mathrm{Cl}$ let $x_0$ be its component in $\Lambda^0=k$. For $A\ne\emptyset$, and $A\ne\{1,\dots,n\}$ if $n$ is odd, $\Tr_M(e_A)=0$ for every finite-dimensional $\mathrm{Cl}$-module $M$; so $\Tr_S(x)=2^lx_0$ for $x\in\mathrm{Cl}$ if $n$ is even and for $x\in\mathrm{Cl}^0$ if $n$ is odd, and for even $n$, $\Tr_{S_\eta}(x)=2^{l-1}\bigl(x_0+\eta(x\Omega)_0\bigr)$ for $x\in\mathrm{Cl}^0$, which vanishes for $x=e_A$ with $|A|$ even and $0<|A|<n$. The bilinear form $(x,y)\mapsto(xy)_0$ is nondegenerate on each $\Lambda^m$, and $\Lambda^m$ and $\Lambda^{m'}$ are orthogonal for $m\ne m'$.
\item\label{it:cl-irr} Let $k=\C$ and $n\ge3$. Under conjugation by $\operatorname{Spin}(\mathcal Q)$, the $\Lambda^m$, $0\le m<n/2$, are irreducible and pairwise inequivalent, and $\Lambda^m\cong\Lambda^{n-m}$, by $x\mapsto x\upsilon$ for odd $n$ and $x\mapsto x\Omega$ for even $n$. For $n=2l$, $\Lambda^l$ is the sum of the inequivalent irreducible subspaces $\Lambda^l_\pm=\{x\in\Lambda^l:x\Omega=\pm x\}$, which are isomorphic to no $\Lambda^m$, $m<l$.
\item\label{it:cl-sector} Let $k=\C$, $n=2l\ge4$ and $\eta,\eta'\in\{\pm1\}$. For $m<l$, $x\mapsto xp_\eta$ is injective on $\Lambda^m$. Every $y\in\Hom(S_\eta,S_{\eta'})=p_{\eta'}\mathrm{Cl}\,p_\eta$ is uniquely
\begin{equation}\label{eq:match-dk-sector}
y=\textstyle\sum_{m<l}x_mp_\eta+x_l,\qquad x_m\in\Lambda^m,\ x_l\in\Lambda^l_\eta,
\end{equation}
with $x_m=0$ unless $(-1)^m=\eta\eta'$, for $m\le l$; the spaces $\Lambda^mp_\eta$, $m<l$, and $\Lambda^l_\eta$ that occur are pairwise inequivalent irreducible representations of $\operatorname{Spin}(\mathcal Q)$. We call $x_mp_\eta$ and $x_l$ the \emph{components} of $y$, and $x_l$ its \emph{middle component}. For $x\in\Lambda^m$ with $m>l$, $xp_\eta=\eta(x\Omega)p_\eta$ with $x\Omega\in\Lambda^{2l-m}$.
\item\label{it:cl-commutant} Let $k=\C$ and $U$ a nondegenerate subspace with $\dim U\ge2$. The commutant of $j(\mathfrak{so}(U))$ in $\mathrm{Cl}$ is $\mathrm{Cl}(U^\perp)+\mathrm{Cl}(U^\perp)\operatorname{vol}(U)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:cl-wedge} As $\iota_x$ is an antiderivation of square $0$, $(x\wedge{}+\iota_x)^2=x\wedge\iota_x+\iota_x(x\wedge{})=(x,x)$, so $\Lambda^\bullet\mathcal Q$ is a $\mathrm{Cl}$-module; and $g(x\wedge{}+\iota_x)g^{-1}=gx\wedge{}+\iota_{gx}$ for $g\in\operatorname O(\mathcal Q)$ acting by $\Lambda^\bullet(g)$, so $c\mapsto c\cdot1$ is compatible with the actions. For $b_1,\dots,b_d$ as in the statement, $\iota_{b_i}$ kills $b_{i+1}\wedge\dots\wedge b_d$, so $b_1\cdots b_d\cdot1=b_1\wedge\dots\wedge b_d$ by induction on $d$. For an orthogonal basis of $\mathcal Q$, the products of the basis vectors in increasing order span $\mathrm{Cl}$, as these vectors anticommute and their squares are scalars, and they map to a basis of $\Lambda^\bullet\mathcal Q$; so $c\mapsto c\cdot1$ is an isomorphism. The assertions on $\Lambda^k$, on the induced automorphisms and on orthogonal subspaces follow, the latter as orthogonal bases of $U$ and $U'$ form one of $U\oplus U'$. In characteristic $0$ the antisymmetrization is well defined and agrees with $\mathsf q$ on the wedge products of the vectors of an orthogonal basis, which anticommute. Two bases of $B$ give multiples of one another, by the determinant, and two orthonormal bases of $U$ differ by an element of $\operatorname O(U)$, of determinant $\pm1$. For $x\in U$, moving $x$ across the $\dim U-1$ factors of $\operatorname{vol}(U)$ orthogonal to it gives $\operatorname{vol}(U)x\operatorname{vol}(U)^{-1}=(-1)^{\dim U-1}x$, and for $x\perp U$ it gives $(-1)^{\dim U}x$; so conjugation by $\operatorname{vol}(U)$ is the automorphism induced by $(-1)^{\dim U}r_U$. Over $\C$, $\operatorname{Ad}(h)$ is the automorphism induced by $\bar h$, by \labelcref{it:cl-spin}, and differentiating $\operatorname{Ad}(\exp tj(Y))=\Lambda^\bullet(\exp tY)$ at $t=0$ gives the last assertion.

\labelcref{it:cl-alg} The operators of the statement satisfy the defining relations: those of $L$ anticommute, as do those of $L'$; $u\wedge{}$ and twice the contraction with $(u',\cdot)$ anticommute up to $2(u',u)$; $(-1)^{\deg}$ has square $1$ and anticommutes with the others. So $S$ is a $\mathrm{Cl}$-module. Contractions take a nonzero vector of $S$ to a nonzero element of $\Lambda^0L$, which generates $S$ under wedges; so $S$ is irreducible under $\mathrm{Cl}(L+L')$, which therefore maps onto $\End(S)$ by Burnside's theorem, and isomorphically, as it is spanned by $2^{2l}=\dim\End(S)$ products of basis vectors. If $n$ is even, $\mathrm{Cl}=\mathrm{Cl}(L+L')$, which is spanned by the $2^n$ elements $e_A$, so they form a basis. The parity statements are clear, and $\mathrm{Cl}^0\to\End(S_+)\times\End(S_-)$, injective by the above, is onto by dimension. Moving $e_i$ across the other $2l-1$ factors of $\Omega$ shows that $\Omega$ anticommutes with $\mathcal Q$, so it commutes with $\mathrm{Cl}^0$ and anticommutes with $\mathrm{Cl}^1$; reversing the order of the factors gives $\Omega^2=i^{2l}(-1)^{l(2l-1)}=1$. So $\Omega$ acts on $S_+$ and $S_-$ by scalars $\pm1$, which are opposite as $e_1$ exchanges $S_+$ and $S_-$. An element of $\mathrm{Cl}$ preserving $S_+$ and $S_-$ has an odd part that preserves them and exchanges them, so it is $0$. If $n$ is odd, $e_i$ anticommutes with the other $n-1$ factors of $\upsilon$, so $\upsilon$ is central, and $\upsilon^2=\pm1$. For $A\subset\{1,\dots,n\}$ with $|A|$ odd, $e_A\upsilon$ is even, so $\mathrm{Cl}=\mathrm{Cl}^0+\mathrm{Cl}^0\upsilon$, and $\mathrm{Cl}^1=\mathrm{Cl}^0\upsilon$. As $S$ is irreducible under $\mathrm{Cl}$ and $\upsilon$ is central, $\upsilon$ acts on $S$ by a scalar, so the image of $\mathrm{Cl}^0$ contains that of $\mathrm{Cl}$, which is $\End(S)$; as $\mathrm{Cl}^0$ is spanned by the $2^{n-1}=\dim\End(S)$ elements $e_A$ with $|A|$ even, $\mathrm{Cl}^0\cong\End(S)$ and these $e_A$ form a basis of $\mathrm{Cl}^0$, and the others form one of $\mathrm{Cl}^1=\mathrm{Cl}^0\upsilon$. The assertions on $\operatorname{vol}(U)$ are seen by moving factors, as above.

\labelcref{it:cl-spin} Apart from the action of $\mathfrak{gl}(L)$, this is in \cite[\S\S6.1--6.3]{GW09}, whose spin modules are ours: their $W^*$, $W$ and $\beta$ are our $L$, $L'$ and $2(\ ,\ )$, and their $\varphi$ is $j$. On $S$, $f_if_{-j}$ acts by $2f_i\wedge\iota_{f_{-j}}$ and $f_{-j}f_i$ by $2\delta_{ij}-2f_i\wedge\iota_{f_{-j}}$, so $j(f_i\wedge f_{-j})$ acts by $f_i\wedge\iota_{f_{-j}}-\frac12\delta_{ij}$, the derivation that extends $E_{ij}=f_i\wedge f_{-j}|_L$ minus $\frac12\Tr E_{ij}$; this gives the action of $\mathfrak{gl}(L)$ and the weights, the number of minus signs of the weight of $f_A$ being $l-|A|$.

\labelcref{it:cl-trace} If $|A|$ is even, $A\ne\emptyset$, take $i\in A$; if $|A|$ is odd and $A\ne\{1,\dots,n\}$, take $i\notin A$. In both cases $e_ie_Ae_i^{-1}=-e_A$, so $\Tr_M(e_A)=-\Tr_M(e_A)=0$. For odd $n$, $e_{\{1,\dots,n\}}$ is odd. This gives $\Tr_S(x)=x_0\dim S$, and for even $n$ and $x\in\mathrm{Cl}^0$, $\Tr_{S_\eta}(x)=\Tr_S(xp_\eta)=\frac12\Tr_S(x)+\frac12\eta\Tr_S(x\Omega)$; for $x=e_A$ as in the statement, $x$ and $x\Omega$ have no component in $\Lambda^0$. Finally $e_Ae_B=\pm e_{A\triangle B}$, so $(e_Ae_B)_0=0$ for $A\ne B$, and $(e_Ae_A)_0=\pm1$.

\labelcref{it:cl-irr} By \labelcref{it:cl-wedge}, $\Lambda^m\cong\Lambda^m\mathcal Q$ under $\operatorname{Spin}(\mathcal Q)$, which acts through $\operatorname{SO}(\mathcal Q)$, and right multiplication by $\upsilon$, respectively $\Omega$, commutes with $\operatorname{Ad}(h)$, as $h\in\mathrm{Cl}^0$; it maps $\Lambda^m$ onto $\Lambda^{n-m}$, as $e_A\upsilon$ and $e_A\Omega$ are multiples of $e_{A'}$ for the complement $A'$ of $A$. A subspace of $\Lambda^m\mathcal Q$ invariant under $\operatorname{Spin}(\mathcal Q)$ is invariant under $\mathfrak{so}(\mathcal Q)$; so $\Lambda^m$ is irreducible for $0<m<n/2$, by \cite[Thm.~19.2(i)]{FH91} for even $n$ and \cite[Thm.~19.14]{FH91} for odd $n$, and $\Lambda^0=\C$. The $\Lambda^m$, $m<n/2$, have the distinct dimensions $\binom nm$. Let $n=2l$. As $\Omega^2=1$, $x\mapsto x\Omega$ is an involution of $\Lambda^l$ commuting with $\operatorname{Ad}(h)$, so $\Lambda^l=\Lambda^l_+\oplus\Lambda^l_-$ as representations. The element $f_1\cdots f_l=\mathsf q(f_1\wedge\dots\wedge f_l)$ is a weight vector for the $H_i$, of weight $(1,\dots,1)$, which has multiplicity one in $\Lambda^l\mathcal Q$; so it lies in one of $\Lambda^l_\pm$, say $\Lambda^l_\varepsilon$, and $\Lambda^l_+\not\cong\Lambda^l_-$. The reflection in $f_l-f_{-l}$ exchanges $f_l$ and $f_{-l}$, fixes the other $f_{\pm i}$ and has determinant $-1$; the automorphism of $\mathrm{Cl}$ it induces maps $\Omega\in\Lambda^{2l}$ to $-\Omega$, hence $\Lambda^l_\varepsilon$ to $\Lambda^l_{-\varepsilon}$, and $f_1\cdots f_l$ to $f_1\cdots f_{l-1}f_{-l}$, of weight $(1,\dots,1,-1)$. So $\Lambda^l_+$ and $\Lambda^l_-$ are nonzero, hence irreducible, as $\Lambda^l\mathcal Q$ has exactly two irreducible factors \cite[Thm.~19.2(ii)]{FH91}; and both have a weight with $l$ nonzero coordinates, while the weights of $\Lambda^m\mathcal Q$ have at most~$m$.

\labelcref{it:cl-sector} If $xp_\eta=0$ for $x\in\Lambda^m$, then $x=-\eta x\Omega\in\Lambda^{2l-m}$, so $x=0$ if $m<l$. For homogeneous $x$ of degree $m$, $\Omega x=(-1)^mx\Omega$, so $p_{\eta'}x=xp_\eta$ if $(-1)^m=\eta\eta'$; so $x\mapsto xp_\eta$ maps $\Lambda^m$ into $p_{\eta'}\mathrm{Cl}\,p_\eta$, and if $(-1)^l=\eta\eta'$, so does the inclusion of $\Lambda^l_\eta$, as $xp_\eta=x$ for $x\in\Lambda^l_\eta$. As $h\in\operatorname{Spin}(\mathcal Q)$ commutes with $\Omega$, these maps are equivariant, so by \labelcref{it:cl-irr} their images are pairwise inequivalent irreducible representations, and their sum is direct. Their dimensions add up to $2^{2l-2}=\dim\Hom(S_\eta,S_{\eta'})$, as $\sum_m\binom{2l}m$ over the $m$ of one parity is $2^{2l-1}$ and $\binom{2l}m=\binom{2l}{2l-m}$. The last assertion holds as $\Omega p_\eta=\eta p_\eta$.

\labelcref{it:cl-commutant} An element of $\mathrm{Cl}$ commutes with $j(\mathfrak{so}(U))$ if and only if it is fixed by $\operatorname{Ad}(\exp j(Y))$ for $Y\in\mathfrak{so}(U)$, that is, by \labelcref{it:cl-wedge}, if it corresponds to an element of $(\Lambda^\bullet\mathcal Q)^{\operatorname{SO}(U)}$, the group $\operatorname{SO}(U)$ being connected. Under $\mathsf q$, $\Lambda^\bullet\mathcal Q=\Lambda^\bullet U^\perp\otimes\Lambda^\bullet U$, products being taken in this order, and $\operatorname{SO}(U)$ acts on the second factor, so the invariants are $\Lambda^\bullet U^\perp\otimes(\Lambda^\bullet U)^{\operatorname{SO}(U)}$. As $\dim U\ge2$, the even sign changes of an orthonormal basis of $U$ lie in $\operatorname{SO}(U)$, and they act on the product of the vectors in a subset $A$ of this basis by the character $\prod_{i\in A}\varepsilon_i$, with $\varepsilon_i=\pm1$ the sign at the $i$-th vector, trivial only for the empty set and the whole basis; so $(\Lambda^\bullet U)^{\operatorname{SO}(U)}=\Lambda^0U\oplus\Lambda^{\dim U}U$, which corresponds to $\C+\C\operatorname{vol}(U)$.
\end{proof}

\begin{lemma}\label{lem:spin-coweight}
Let $k=\C$, $n=2l+1\ge7$ or $n=2l\ge8$, and $X\in\mathfrak{so}(\mathcal Q)$ semisimple, with exactly two eigenvalues, differing by $1$, on $S$ if $n$ is odd, and on $S_+$ or $S_-$ if $n\ge10$ is even, on both if $n=8$. Then $X=u\wedge w$ with $u,w\in\mathcal Q$ isotropic and $(u,w)=1$; so $X$ acts on $\mathcal Q$ by $1$ on $u$, by $-1$ on $w$ and by $0$ on $\{u,w\}^\perp$.
\end{lemma}

\begin{proof}
Let $\mathcal R$ be a module of the statement on which $X$ has two eigenvalues. It is a nontrivial irreducible representation of the simple Lie algebra $\mathfrak{so}(\mathcal Q)$, of type $\mathrm B_l$ or $\mathrm D_l$ (\cref{lem:clifford}\labelcref{it:cl-spin}), hence faithful; so $\operatorname{ad}X$ has eigenvalues in $\{-1,0,1\}$, and $\mathcal R\in\mathcal A(X)$ in the notation of \cref{lem:match-types}. By that lemma $s=1$: in type $\mathrm B_l$, $\alpha_1$ is the only simple root with coefficient $1$ in the highest root; in type $\mathrm D_l$, $l\ge5$, a half-spin module lies in $\mathcal A(X)$ only for $s=1$, and in type $\mathrm D_4$ both do only for $s=1$. As the pairs of a Cartan subalgebra and a basis of its roots are conjugate under $\operatorname{SO}(\mathcal Q)$, $X$ is conjugate to the element of the span of the $H_i$ at which, for the simple roots $\varepsilon_1-\varepsilon_2,\dots,\varepsilon_{l-1}-\varepsilon_l$ and $\varepsilon_l$ for odd $n$, $\varepsilon_{l-1}+\varepsilon_l$ for even $n$, where $\varepsilon_i(H_j)=\delta_{ij}$, the first is $1$ and the others vanish. This element is $H_1=f_1\wedge f_{-1}$; so $X=u\wedge w$ with $u$, $w$ the images of $f_1$, $f_{-1}$, which are isotropic with $(u,w)=1$.
\end{proof}

\begin{lemma}\label{lem:spin-cells}
Let $\mathcal Q$ be any finite-dimensional complex vector space with a nondegenerate symmetric bilinear form, and $\mathfrak l\subset\mathfrak{so}(\mathcal Q)$ a Lie subalgebra.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:sc-one} If $\mathfrak l$ acts irreducibly on $\mathcal Q$ and contains some $u\wedge w$ with $u,w$ isotropic and $(u,w)=1$, then $\dim\mathcal Q\ge3$ and $\mathfrak l=\mathfrak{so}(\mathcal Q)$.
\item\label{it:sc-cells} Let $\mathcal X\subset\mathfrak l$ be a set of such elements $u\wedge w$. Suppose that $\mathcal Q$ is a semisimple $\mathfrak l$-module, that every linear map $\mathcal Q\to\mathcal Q$ that commutes with the elements of $\mathcal X$ commutes with $\mathfrak l$, and that every subspace of $\mathcal Q$ stable under the elements of $\mathcal X$ is stable under $\mathfrak l$; the last two conditions hold if $\mathcal X$ generates $\mathfrak l$. Then $\mathcal Q$ is the orthogonal sum of $\mathcal Q^{\mathfrak l}$ and of $\mathfrak l$-stable nondegenerate subspaces $\mathcal V_t$ of two kinds: \emph{real cells}, irreducible under $\mathfrak l$, of dimension at least $3$; and \emph{unitary cells} $\mathcal V_t=X_t\oplus X'_t$, with $X_t$ and $X'_t$ isotropic, irreducible and inequivalent under $\mathfrak l$. Moreover $\mathfrak l=\bigoplus_t\mathfrak l_t$, where $\mathfrak l_t$ kills $\mathcal V_t^\perp$ and is $\mathfrak{so}(\mathcal V_t)$ for a real cell and $\mathfrak{gl}(X_t)$, acting on $X'_t$ by minus the transpose, for a unitary cell. We split $\mathcal Q^{\mathfrak l}$ into orthogonal lines, the \emph{fixed lines}, and call the real cells, the unitary cells and the fixed lines the \emph{cells} of $\mathfrak l$. So a cell of dimension $1$ is a fixed line, and a cell of dimension $2$ is a unitary cell with $\dim X_t=1$, which we call a \emph{unitary plane}.
\item\label{it:sc-many} If $\mathfrak l$ is semisimple and generated by such elements, then $\mathcal Q$ is the orthogonal sum of $\mathcal Q^{\mathfrak l}$ and of nondegenerate subspaces $\mathcal Q_1,\dots,\mathcal Q_r$ of dimension at least $3$, which are irreducible and pairwise non-isomorphic $\mathfrak l$-modules, and $\mathfrak l=\bigoplus_i\mathfrak{so}(\mathcal Q_i)$, where $\mathfrak{so}(\mathcal Q_i)$ acts by $0$ on $\mathcal Q_i^\perp$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:sc-one} Let $X=u\wedge w$ and $\mathcal Q'=\{u,w\}^\perp$, so that $\mathcal Q=\C u\oplus\mathcal Q'\oplus\C w$, and $X$ acts by $1$, $0$ and $-1$ on the three summands. Under $\operatorname{ad}X$, $\mathfrak{so}(\mathcal Q)$ is the sum of $u\wedge\mathcal Q'$, $\Lambda^2\mathcal Q'\oplus\C X$ and $w\wedge\mathcal Q'$, with eigenvalues $1$, $0$ and $-1$, so $\mathfrak l=\mathfrak l_1\oplus\mathfrak l_0\oplus\mathfrak l_{-1}$ with $\mathfrak l_1=u\wedge A$ and $\mathfrak l_{-1}=w\wedge A'$ for subspaces $A,A'\subset\mathcal Q'$. As $\mathfrak l_0$ commutes with $X$, it preserves $\C u$, $\mathcal Q'$ and $\C w$, and as $[Y,u\wedge a]=Yu\wedge a+u\wedge Ya$, it preserves $A$, and likewise $A'$. For $a\in A$, $u\wedge a$ maps $w$ to $-a$, $u$ to $0$ and $\mathcal Q'$ to $\C u$; for $b\in A'$, $w\wedge b$ maps $u$ to $-b$, $w$ to $0$ and $\mathcal Q'$ to $\C w$. So $\C u+\C w+A+A'$ is stable under $\mathfrak l$, hence equal to $\mathcal Q$, and $\mathcal Q'=A+A'$. If $A$ were totally isotropic, $\C w\oplus A$ would be a nonzero stable subspace not containing $u$; so $A$ is not totally isotropic, and likewise $A'$, with $\C u\oplus A'$. For $a\in A$ and $b\in A'$,
\[
[u\wedge a,w\wedge b]=-a\wedge b-(a,b)\,u\wedge w
\]
lies in $\mathfrak l_0$, so it preserves $A$ and $A'$. It maps $a'\in A$ to $(a,a')b-(b,a')a$, which, for $a,a'$ with $(a,a')\ne0$, gives $b\in A$; and it maps $b'\in A'$ to $(a,b')b-(b,b')a$, which, for $b,b'$ with $(b,b')\ne0$, gives $a\in A'$. So $A=A'=\mathcal Q'$. Then $\mathfrak l$ contains $u\wedge\mathcal Q'$, $w\wedge\mathcal Q'$, $u\wedge w$ and, by the identity, $\Lambda^2\mathcal Q'$, so $\mathfrak l=\mathfrak{so}(\mathcal Q)$; and $\mathcal Q'\ne0$, as otherwise $\C u$ would be stable.

\labelcref{it:sc-cells} The linear maps that commute with a given map form a Lie subalgebra of $\mathfrak{gl}(\mathcal Q)$, and so do those that preserve a given subspace; so the last two conditions hold if $\mathcal X$ generates $\mathfrak l$. Let $\mathcal Q=\bigoplus_\theta\mathcal Q_\theta$ be the isotypic decomposition under $\mathfrak l$. As the form is invariant, $\mathcal Q_\theta\perp\mathcal Q_{\theta'}$ unless $\theta'\cong\theta^*$; so $\mathcal Q^{\mathfrak l}$, and $\mathcal Q_\theta$ for $\theta\cong\theta^*$, are nondegenerate, and for $\theta\not\cong\theta^*$, $\mathcal Q_\theta$ and $\mathcal Q_{\theta^*}$ are isotropic and the form pairs them. Each $u\wedge w\in\mathcal X$ acts on $\mathcal Q_\theta\cong\theta\otimes\C^{m_\theta}$ as $x_\theta\otimes1$ for some $x_\theta\in\End(\theta)$. As its eigenvalues on $\mathcal Q$ are $1$ and $-1$ once each, on $u$ and $w$, and $0$ otherwise, either it kills $\mathcal Q_\theta$ or $m_\theta=1$. If it does not kill $\mathcal Q_\theta$ and $\theta\cong\theta^*$, both $u$ and $w$ lie in $\mathcal Q_\theta$, as the eigenvalues of an element of $\mathfrak{so}(\mathcal Q_\theta)$ come in opposite pairs; if $\theta\not\cong\theta^*$, it acts on $\mathcal Q_{\theta^*}$ as minus the transpose, and one of $u,w$ lies in $\mathcal Q_\theta$, the other in $\mathcal Q_{\theta^*}$. In both cases it kills the other isotypic parts. Now let $\theta$ be nontrivial, and suppose that every element of $\mathcal X$ kills $\mathcal Q_\theta$, hence $\mathcal Q_{\theta^*}$. A linear map $\mathcal Q\to\mathcal Q$ that vanishes on the other isotypic parts and maps $\mathcal Q_\theta$ into $\mathcal Q_\theta$, or into $\mathcal Q_{\theta^*}$, commutes with the elements of $\mathcal X$, hence with $\mathfrak l$. So $\mathfrak l$ acts on $\mathcal Q_\theta$ through a character $c$, and also commutes with the maps $\mathcal Q_\theta\to\mathcal Q_{\theta^*}$, on which it acts through $-c$; so $c=0$ and $\theta$ is trivial, a contradiction. Hence $m_\theta=1$ for $\theta$ nontrivial, and some element of $\mathcal X$ acts nontrivially on $\mathcal Q_\theta$. Let $\mathfrak l_\theta\subset\mathfrak l$ be the Lie algebra generated by the elements of $\mathcal X$ that act nontrivially on $\mathcal Q_\theta$; they kill the isotypic parts other than $\mathcal Q_\theta$ and $\mathcal Q_{\theta^*}$. A subspace of $\mathcal Q_\theta$ stable under $\mathfrak l_\theta$ is stable under every element of $\mathcal X$, hence under $\mathfrak l$; so $\mathfrak l_\theta$ acts irreducibly on $\mathcal Q_\theta$.

Let $\theta\cong\theta^*$ be nontrivial. The restriction of $\mathfrak l_\theta$ to $\mathcal Q_\theta$ is a subalgebra of $\mathfrak{so}(\mathcal Q_\theta)$ that acts irreducibly and contains the restriction $u\wedge w$ of a generator, with $u,w\in\mathcal Q_\theta$; by \labelcref{it:sc-one}, $\dim\mathcal Q_\theta\ge3$ and this restriction is $\mathfrak{so}(\mathcal Q_\theta)$.

Let $\theta\not\cong\theta^*$. Then $\mathfrak l_\theta$ acts faithfully on $\mathcal Q_\theta$, as it acts on $\mathcal Q_{\theta^*}$ by minus the transpose and kills the other isotypic parts, and each of its generators acts on $\mathcal Q_\theta$ with the eigenvalue $1$ or $-1$ on a line and $0$ on a hyperplane. By \cref{lem:gl-gen}\labelcref{it:gl-gen-gl}, applied to the image of $\mathfrak l_\theta$ in $\mathfrak{gl}(\mathcal Q_\theta)$ and a generator or its negative, this image is $\mathfrak{gl}(\mathcal Q_\theta)$.

So $\mathfrak l$ contains the sum of the $\mathfrak l_\theta$, which is the algebra $\bigoplus_t\mathfrak l_t$ of the statement for the $\mathcal V_t=\mathcal Q_\theta$, $\theta\cong\theta^*$ nontrivial, and the $\mathcal V_t=\mathcal Q_\theta\oplus\mathcal Q_{\theta^*}$, $X_t=\mathcal Q_\theta$, $X'_t=\mathcal Q_{\theta^*}$, one for each pair $\{\theta,\theta^*\}$ with $\theta\not\cong\theta^*$. Conversely, every element of $\mathfrak l$ preserves the $\mathcal Q_\theta$ and kills $\mathcal Q^{\mathfrak l}$, so it lies in that sum.

\labelcref{it:sc-many} Let $\mathcal X$ be a set of generators of $\mathfrak l$ of the form $u\wedge w$. By Weyl's theorem $\mathcal Q$ is a semisimple $\mathfrak l$-module, so \labelcref{it:sc-cells} applies. For a unitary cell, $J_t\in\mathfrak l_t=\mathfrak{gl}(X_t)$, acting by $1$ on $X_t$, by $-1$ on $X'_t$ and by $0$ on $\mathcal V_t^\perp$, is a nonzero central element of $\mathfrak l=\bigoplus_{t'}\mathfrak l_{t'}$, which is excluded as $\mathfrak l$ is semisimple. So the $\mathcal V_t$ are real cells, of dimension at least $3$, and $\mathfrak l=\bigoplus_t\mathfrak{so}(\mathcal V_t)$; they are pairwise non-isomorphic $\mathfrak l$-modules, as $\mathfrak{so}(\mathcal V_t)$ acts nontrivially on $\mathcal V_t$ and kills the others.
\end{proof}

\begin{lemma}\label{lem:cell-commutant}
Let $k=\C$ and $\mathfrak l$, $\mathcal X$ be as in \cref{lem:spin-cells}\labelcref{it:sc-cells}, with the cells numbered $\mathcal V_1,\mathcal V_2,\dots$. For a unitary cell $\mathcal V_t=X_t\oplus X'_t$ let $m_t=\dim X_t$ and $J_t\in\mathfrak l_t$ the element that acts by $1$ on $X_t$, by $-1$ on $X'_t$ and by $0$ on $\mathcal V_t^\perp$. Let $\mathcal C\subset\mathrm{Cl}$ be the commutant of $j(\mathfrak l)$, and $\mathcal C^0=\mathcal C\cap\mathrm{Cl}^0$. Then $\mathcal C$ is spanned by the products $x_1x_2\cdots$, in the order of the cells, with $x_t\in\mathcal C_t$, where $\mathcal C_t$ is spanned by $1$ and $\operatorname{vol}(\mathcal V_t)$ for a real cell or a fixed line, and $\mathcal C_t=\C[j(J_t)]$ for a unitary cell; this algebra has dimension $m_t+1$ and is spanned by elements $\upsilon_{t,a}\in\Lambda^{2a}\cap\mathrm{Cl}(\mathcal V_t)$, $0\le a\le m_t$, with $\upsilon_{t,m_t}=\operatorname{vol}(\mathcal V_t)$. In particular $\operatorname{vol}(U)\in\mathcal C$ for every sum $U$ of cells.
\end{lemma}

\begin{proof}
The connected subgroup $\mathcal G$ of $\operatorname{SO}(\mathcal Q)$ with Lie algebra $\mathfrak l$ is $\prod_t\mathcal G_t$, with $\mathcal G_t=\operatorname{SO}(\mathcal V_t)$ for a real cell, $\GL(X_t)$, acting on $X'_t$ by the inverse transpose, for a unitary cell, and $1$ for a fixed line, acting on its cell. As $\mathcal G$ is connected, an element of $\mathrm{Cl}$ commutes with $j(\mathfrak l)$ if and only if it is fixed by $\operatorname{Ad}(\exp j(Y))$ for $Y\in\mathfrak l$, that is, by \cref{lem:clifford}\labelcref{it:cl-wedge}, if it corresponds under $\mathsf q$ to an element of $(\Lambda^\bullet\mathcal Q)^{\mathcal G}$. Under the isomorphism $\bigotimes_t\Lambda^\bullet\mathcal V_t\to\mathrm{Cl}$ given by products in the order of the cells (\cref{lem:clifford}\labelcref{it:cl-wedge}), $\mathcal G_t$ acts on the $t$th factor, so the invariants are spanned by the products of elements of the $(\Lambda^\bullet\mathcal V_t)^{\mathcal G_t}$. For a real cell these correspond to $\C+\C\operatorname{vol}(\mathcal V_t)$, by \cref{lem:clifford}\labelcref{it:cl-commutant} for $U=\mathcal V_t$, and for a fixed line to all of $\Lambda^\bullet\mathcal V_t$, that is, again to $\C+\C\operatorname{vol}(\mathcal V_t)$. For a unitary cell, $\Lambda^\bullet\mathcal V_t=\bigoplus_{a,b}\Lambda^aX_t\otimes\Lambda^bX'_t$, the scalar $c\in\GL(X_t)$ acts by $c^{a-b}$, and $(\Lambda^aX_t\otimes\Lambda^aX'_t)^{\GL(X_t)}\cong\End_{\GL(X_t)}(\Lambda^aX_t)$ is a line, as $X'_t\cong X_t^*$ and $\Lambda^aX_t$ is irreducible; this gives elements $\upsilon_{t,a}\in\Lambda^{2a}$ spanning $\mathcal C_t=\mathcal C\cap\mathrm{Cl}(\mathcal V_t)$, with $\upsilon_{t,m_t}$ spanning $\mathsf q(\Lambda^{2m_t}\mathcal V_t)=\C\operatorname{vol}(\mathcal V_t)$. As $J_t$ is central in $\mathfrak l_t$ and kills the other cells, $j(J_t)$ commutes with $j(\mathfrak l)$ and lies in $\mathcal C_t$. Choose a Witt basis with $f_1,\dots,f_{m_t}\in X_t$ and $f_{-1},\dots,f_{-m_t}\in X'_t$; then $J_t=\sum_{i\le m_t}H_i$ acts on $f_A$ by $|A\cap\{1,\dots,m_t\}|-\frac{m_t}2$ (\cref{lem:clifford}\labelcref{it:cl-spin}), so it has $m_t+1$ distinct eigenvalues on $S$, on which $\mathrm{Cl}^0$ acts faithfully; so $\C[j(J_t)]$ has dimension $m_t+1$, and it is $\mathcal C_t$. Finally $\operatorname{vol}(U)$ is, up to sign, the product of the $\operatorname{vol}(\mathcal V_t)$ with $\mathcal V_t\subset U$.
\end{proof}

\begin{lemma}\label{lem:tg-s-volumes}
Let $k=\C$, and let $\mathcal Q$ be the orthogonal sum of at least three nondegenerate subspaces $\mathcal V_1,\dots,\mathcal V_r$ with $\dim\mathcal V_1\ge\dim\mathcal V_t$ for all $t$. For a sum $U$ of some of the $\mathcal V_t$ let $r_U\in\operatorname O(\mathcal Q)$ be $-1$ on $U$ and $1$ on $U^\perp$; for $t\ne t'$ let $\phi_{tt'}$ be the character of the group of the $r_U$ with $\phi_{tt'}(r_U)=-1$ if $U$ contains exactly one of $\mathcal V_t$ and $\mathcal V_{t'}$, and $\phi_{tt'}(r_U)=1$ otherwise. Let $\mathcal Y$ be a subgroup of the group of the $r_U$ on which no $\phi_{tt'}$ is trivial, and on which two of the $\phi_{tt'}$ with distinct index pairs agree only if the pairs are disjoint, and let $d=\max(0,2\dim\mathcal V_1-n)$. For $\bar h$ in a nonempty Zariski-open subset of $\operatorname{SO}(\mathcal Q)$, the space $\mathcal Q_{\bar h}=\mathcal V_1\cap\bar h\mathcal V_1$ is nondegenerate of dimension $d$, and every $b\in\mathrm{Cl}$ with $\Lambda^\bullet(r)b=\Lambda^\bullet(\bar hr\bar h^{-1})b\in\C b$ for all $r\in\mathcal Y$ lies in $\mathrm{Cl}(\mathcal Q_{\bar h})+\mathrm{Cl}(\mathcal Q_{\bar h})\operatorname{vol}(\mathcal Q_{\bar h}^\perp)$.
\end{lemma}

For $d=0$, that is, if every $\mathcal V_t$ has dimension at most $n/2$, the conclusion is $b\in\Lambda^0+\Lambda^n$.

\begin{proof}
\emph{Step 1: reduction.} For a family $\beta=(\beta_t)$ of elements of $\Z/2$ let $\mathcal D_\beta\subset\mathrm{Cl}$ be the image under $\mathsf q$ of the sum of the subspaces $\bigotimes_t\Lambda^{k_t}\mathcal V_t$ with $k_t\equiv\beta_t\pmod2$ for all $t$; $r_U$ acts on it by $(-1)^{\sum\beta_t}$, the sum over the $t$ with $\mathcal V_t\subset U$. For a character $\phi$ of $\mathcal Y$ let $\mathcal D_\phi$ be its eigenspace, the sum of the $\mathcal D_\beta$ on which $\mathcal Y$ acts through $\phi$. Then $\Lambda^\bullet(\bar h)\mathcal D_\phi$ is the eigenspace of $\bar h\mathcal Y\bar h^{-1}$ for the character $\bar hr\bar h^{-1}\mapsto\phi(r)$, so the $b$ of the statement lie in $\mathcal D_\phi\cap\Lambda^\bullet(\bar h)\mathcal D_\phi$ for some $\phi$.

Let $\mathcal O$ be the set of $\bar h$ such that $\mathcal Q'=\mathcal Q_{\bar h}$ is nondegenerate of dimension $d$, and for $\bar h\in\mathcal O$ let $\mathrm{Cl}_{\bar h}=\mathrm{Cl}(\mathcal Q')+\mathrm{Cl}(\mathcal Q')\operatorname{vol}(\mathcal Q'^\perp)$, which corresponds under $\mathsf q$ to $\Lambda^\bullet\mathcal Q'\oplus\Lambda^\bullet\mathcal Q'\wedge\Lambda^{n-d}\mathcal Q'^\perp$. Each $r\in\mathcal Y$ is a scalar $s_r=\pm1$ on $\mathcal V_1$, and $\bar hr\bar h^{-1}$ is the same scalar on $\bar h\mathcal V_1$; so both are $s_r$ on $\mathcal Q'$, both preserve $\mathcal Q'^\perp$, and they have the same determinant on it. Hence $\Lambda^\bullet(r)$ and $\Lambda^\bullet(\bar hr\bar h^{-1})$ agree on $\mathrm{Cl}_{\bar h}$, which they preserve, and $\mathcal D_\phi\cap\mathrm{Cl}_{\bar h}\subset\mathcal D_\phi\cap\Lambda^\bullet(\bar h)\mathcal D_\phi$. As $\mathcal Y$ acts on $\mathsf q(\Lambda^i\mathcal Q')$ through $r\mapsto s_r^i$ and on $\mathsf q(\Lambda^i\mathcal Q')\operatorname{vol}(\mathcal Q'^\perp)$ through $r\mapsto s_r^{i+d}\det r$, the dimension $c_\phi$ of $\mathcal D_\phi\cap\mathrm{Cl}_{\bar h}$ depends only on $\phi$ and $d$; and the same count holds for $\mathcal D_\phi\cap\bigl(\mathrm{Cl}(\mathcal Q'')+\mathrm{Cl}(\mathcal Q'')\operatorname{vol}(\mathcal Q''^\perp)\bigr)$ for every nondegenerate subspace $\mathcal Q''\subset\mathcal V_1$ of dimension $d$. The set $\mathcal O$ is Zariski open, as $\dim(\mathcal V_1\cap\bar h\mathcal V_1)\ge d$ for all $\bar h$. It is not empty: for an orthonormal basis of $\mathcal Q$ adapted to the $\mathcal V_t$, as $\dim\mathcal V_1-d\le n-\dim\mathcal V_1$, some $\bar h\in\operatorname{SO}(\mathcal Q)$ permutes the basis up to sign and maps all but $d$ of the basis vectors in $\mathcal V_1$ into $\mathcal V_1^\perp$ and the others into $\mathcal V_1$, and then $\mathcal Q_{\bar h}$ is spanned by $d$ basis vectors. The dimension of $\mathcal D_\phi\cap\Lambda^\bullet(\bar h)\mathcal D_\phi$ is upper semicontinuous in $\bar h$, and $\operatorname{SO}(\mathcal Q)$ is irreducible. So it suffices to find, for each of the finitely many $\phi$, one $\bar h_0$ with $\dim(\mathcal D_\phi\cap\Lambda^\bullet(\bar h_0)\mathcal D_\phi)\le c_\phi$: then on a nonempty open subset of $\mathcal O$ this dimension is at most $c_\phi$ for every $\phi$, so $\mathcal D_\phi\cap\Lambda^\bullet(\bar h)\mathcal D_\phi=\mathcal D_\phi\cap\mathrm{Cl}_{\bar h}$, and every $b$ of the statement lies in $\mathrm{Cl}_{\bar h}$.

\emph{Step 2: a derivative.} Fix $\phi$ and $X\in\mathfrak{so}(\mathcal Q)$, acting on $\mathrm{Cl}$ by $\operatorname{ad}j(X)$, that is, on $\Lambda^\bullet\mathcal Q$ by the derivation that extends $X$, and let $\pi$ be the projection onto the sum of the other eigenspaces of $\mathcal Y$, with kernel $\mathcal D_\phi$. For $c\in\C$, $\mathcal D_\phi\cap\Lambda^\bullet(\exp cX)\mathcal D_\phi$ is the kernel on $\mathcal D_\phi$ of $v\mapsto\pi\Lambda^\bullet(\exp(-cX))v=-c\,\pi(Xv)+O(c^2)$; dividing by $c$ and letting $c\to0$, we see that its dimension for small $c\ne0$ is at most that of $\{v\in\mathcal D_\phi:\pi(Xv)=0\}$. So it suffices to find $X$ for which this space has dimension at most $c_\phi$.

\emph{Step 3: parities.} Take $X=\sum_{t<t'}X_{tt'}$ with $X_{tt'}\in\mathcal V_t\wedge\mathcal V_{t'}$. As $X_{tt'}$ maps a vector of $\mathcal V_t$ into $\mathcal V_{t'}$, a vector of $\mathcal V_{t'}$ into $\mathcal V_t$ and kills the others, it maps $\mathcal D_\beta$ into $\mathcal D_{\beta'}$, where $\beta'$ differs from $\beta$ exactly at $t$ and $t'$, and so it maps $\mathcal D_\phi$ into the eigenspace of $\phi\phi_{tt'}\ne\phi$. By the hypotheses on $\mathcal Y$, $\pi(Xv)=0$ for $v\in\mathcal D_\phi$ if and only if, for every class of pairs $\{t,t'\}$ on which the $\phi_{tt'}$ agree on $\mathcal Y$, the sum of the $X_{tt'}v$ over the class is $0$; and the pairs of a class are disjoint.

\emph{Step 4: rotations.} Let $\mathcal Q_\R$ be the real span of an orthonormal basis of $\mathcal Q$ adapted to the $\mathcal V_t$, on which $(\ ,\ )$ is positive definite, and $\mathcal V_{t,\R}=\mathcal V_t\cap\mathcal Q_\R$. For each pair $t<t'$ choose orthonormal vectors $u_j\in\mathcal V_{t,\R}$ and $w_j\in\mathcal V_{t',\R}$, as many as $\min(\dim\mathcal V_t,\dim\mathcal V_{t'})$, and put $X_{tt'}=\sum_j\nu_ju_j\wedge w_j$, the real numbers $\nu_j$, for all the pairs, being linearly independent over $\Q$. For a class as in Step~3, the planes $\langle u_j,w_j\rangle$ of its pairs are mutually orthogonal, so the $u_j\wedge w_j$ commute; each acts on $\mathcal Q$ with the eigenvalues $\pm i$ on its plane and $0$ on the orthogonal, so on $\mathrm{Cl}$ they are simultaneously diagonalizable with eigenvalues in $i\Z$. If the sum of the $X_{tt'}v$ over the class is $0$, each joint eigencomponent of $v$, with eigenvalues $ik_j$, has $\sum_j\nu_jk_j=0$, so all $k_j=0$, and every $u_j\wedge w_j$ of the class kills $v$. So every $v\in\mathcal D_\phi$ with $\pi(Xv)=0$ is killed by the Lie algebra $\mathfrak a$ generated by all the $u_j\wedge w_j$, acting by $\operatorname{ad}j$.

\emph{Step 5: generation.} Let $\mathcal Q_X$ be the span of all the chosen vectors. We show that, for a choice in general position, $\mathfrak a=\mathfrak{so}(\mathcal Q_X)$ and $\mathcal Q_X^\perp$ is a nondegenerate subspace of $\mathcal V_1$ of dimension $d$. Then, by \cref{lem:clifford}\labelcref{it:cl-commutant}, as $\dim\mathcal Q_X=n-d\ge2$, the $v$ of Step~4 lie in $\mathrm{Cl}(\mathcal Q_X^\perp)+\mathrm{Cl}(\mathcal Q_X^\perp)\operatorname{vol}(\mathcal Q_X)$, which meets $\mathcal D_\phi$ in dimension $c_\phi$ by the count of Step~1, and the lemma follows.

Let $N_t$ be the number of vectors chosen in $\mathcal V_{t,\R}$, for all the pairs containing $t$, and $s_t=\min(\dim\mathcal V_t,n-\dim\mathcal V_t)$. Then $N_t\ge s_t$: if some $\mathcal V_{t'}$, $t'\ne t$, has dimension at least $\dim\mathcal V_t$, then $N_t\ge\dim\mathcal V_t$, and otherwise $N_t=n-\dim\mathcal V_t$. Moreover $s_t=\dim\mathcal V_t$ for $t\ne1$, as $\dim\mathcal V_t\le\dim\mathcal V_1\le n-\dim\mathcal V_t$, and $s_1=\dim\mathcal V_1-d$. The vectors chosen for the pair $t<t'$ are moved by $\operatorname{SO}(\mathcal V_{t,\R})\times\operatorname{SO}(\mathcal V_{t',\R})$, a connected, hence irreducible, real algebraic group, and each of the following conditions defines a nonempty Zariski-open subset of the product of these groups over the pairs: (G1) if $\dim\mathcal V_t\ge2$, any two vectors of $\mathcal V_{t,\R}$ chosen for different pairs are linearly independent and not orthogonal; (G2) the vectors chosen in $\mathcal V_{t,\R}$ span a subspace of dimension $s_t$, which is $\min(N_t,\dim\mathcal V_t)$. We choose the vectors so that (G1) and (G2) hold for every $t$. By (G2), $\mathcal Q_X$ contains $\mathcal V_t$ for $t\ne1$ and meets $\mathcal V_1$ in the complexification of a real subspace of dimension $\dim\mathcal V_1-d$; so $\mathcal Q_X^\perp\subset\mathcal V_1$ is the complexification of a real subspace of dimension $d$, on which $(\ ,\ )$ is positive definite, and it is nondegenerate.

We use two identities. (i) Let $x,x'\in\mathcal V_{t,\R}$ be independent unit vectors with $(x,x')\ne0$, and $w\in\mathcal V_{t',\R}$, $w'\in\mathcal V_{t'',\R}$ unit vectors, with $t,t',t''$ distinct, such that $x\wedge w,x'\wedge w'\in\mathfrak a$. Then $[x\wedge w,x'\wedge w']=-(x,x')w\wedge w'$, $[x\wedge w,w\wedge w']=x\wedge w'$, $[x'\wedge w',w'\wedge w]=x'\wedge w$ and $[x\wedge w,x'\wedge w]=-x\wedge x'$, so $\Lambda^2\langle x,x',w,w'\rangle\subset\mathfrak a$. (ii) If $\Lambda^2U_1,\Lambda^2U_2\subset\mathfrak a$ for subspaces $U_1,U_2\subset\mathcal Q_\R$ containing a common unit vector $v_0$, then $[v_1\wedge v_0,v_0\wedge v_2]=v_1\wedge v_2$ for $v_1\in U_1\cap v_0^\perp$ and $v_2\in U_2\cap v_0^\perp$, so $\Lambda^2(U_1+U_2)\subset\mathfrak a$.

Join two of the planes $\langle u_j,w_j\rangle$ when their pairs share exactly one index. As there are at least three $\mathcal V_t$, the resulting graph is connected, as two planes whose pairs are disjoint are both joined to a plane of a pair formed by an index of each, and two planes of the same pair are both joined to a plane of a pair formed by one of its indices and a third one. For an edge, let $t$ be the shared index and $x,x'\in\mathcal V_{t,\R}$ the vectors of the two planes there. If $\dim\mathcal V_t\ge2$, (G1) and (i) give $\Lambda^2$ of the sum of the two planes in $\mathfrak a$; if $\dim\mathcal V_t=1$, then $x'=\pm x$ is a common unit vector, and (ii) gives the same. Along a spanning tree, (ii) then gives $\Lambda^2$ of the real span of all the chosen vectors in $\mathfrak a$; as $\mathfrak a\subset\mathfrak{so}(\mathcal Q_X)$, $\mathfrak a=\mathfrak{so}(\mathcal Q_X)$.
\end{proof}

We end with two facts on algebras of operators, used in \cref{sec:matching,sec:twist}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:trace-iso}
Let $\Pi$ be a $\C$-algebra and $r_1\colon\Pi\to\End(W_1)$, $r_2\colon\Pi\to\End(W_2)$ representations on finite-dimensional complex vector spaces, with semisimple images and $\Tr r_1=\Tr r_2$. Then there is an isomorphism $\iota\colon W_1\to W_2$ with $\iota r_1(x)\iota^{-1}=r_2(x)$ for $x\in\Pi$.
\end{lemma}

\begin{proof}
The image $\mathcal J$ of $(r_1,r_2)$ in $r_1(\Pi)\times r_2(\Pi)$ has semisimple projections; its radical projects into their radicals, so it is $0$, and $\mathcal J$ is semisimple. As the traces of its central idempotents give the multiplicities, the $\mathcal J$-modules $W_1$ and $W_2$ given by the projections are isomorphic, and an isomorphism $\iota$ is as stated.
\end{proof}

\begin{lemma}\label{lem:tg-t-involutions}
Let $H$ be a complex linear algebraic group acting on a complex vector space $A$ of finite dimension greater than $2$, let $K\subset H(\C)$ be a Zariski-dense subgroup whose elements act unitarily for a positive definite Hermitian form on $A$, and let $p\in\End(A)$ be an idempotent that is self-adjoint for this form. Then for every $h\in H(\C)$ some nonscalar element of $\End(A)$ commutes with $p$ and $hph^{-1}$.
\end{lemma}

\begin{proof}
Let first $h\in K$, so that $p'=hph^{-1}$ is a self-adjoint idempotent too, and the algebra $\mathcal B$ generated by $p$ and $p'$ is stable under the adjoint, hence semisimple. Let $s=2p-1$, $s'=2p'-1$ and $o=ss'$; then $s^2=s'^2=1$, $s'=so$ and $sos^{-1}=o^{-1}$. In an irreducible $\mathcal B$-module, an eigenvector $r$ of $o$ for the eigenvalue $\lambda$ gives $o(sr)=\lambda^{-1}sr$, so $r$ and $sr$ span a submodule; so every irreducible $\mathcal B$-module has dimension at most $2$. If the commutant of $\mathcal B$ were $\C$, then $\mathcal B=\End(A)$ by the double commutant theorem, which has the irreducible module $A$ of dimension greater than $2$. So the commutant of $p$ and $hph^{-1}$ has dimension at least $2$. The set of $h\in H(\C)$ with this property is Zariski closed and contains the Zariski-dense $K$, so it is $H(\C)$.
\end{proof}

\section{The matching theorem}\label{sec:matching}

This section proves \cref{thm:matching}, on which the comparison of \cref{sec:descent} rests: \cref{prop:comparison} builds $\xi$ from the isomorphism $\Psi$ of the theorem, and \cref{cor:descent} and \cref{lem:twist} follow from it. The proof compares the representations of the Lie algebra of $\Gamma^\sharp$ on the simple modules of $\mathfrak B$ and of $\mathfrak B'$ through the weight-one elements given by the conjugates of the Hodge cocharacter, and comes down to computations at one simple ideal, of type $\mathrm A$ or $\mathrm D$, with the tools of \cref{sec:toolkit}.

We keep the notation of \cref{sec:descent}, and work one simple factor of $\mathfrak B$ and one simple ideal at a time. Weight one leaves each ideal a short list of representations, on which the central character determines the representation (\cref{lem:match-types}); the identity \eqref{eq:paired-centre} at central positions makes the central characters on the two sides differ by a constant (\cref{lem:match-disc}); and rigidity, with local computations at the ideal, shows that the constant is trivial (\cref{lem:match-support,lem:match-local,lem:match-A,lem:match-dk}).

\emph{Notation.} Let $\mathfrak g^\sharp=\Lie\Gamma^\sharp_\C$ and $\mathfrak p=\Lie\MT_{0,\C}\subset\mathfrak g^\sharp$; we write elements of $\mathfrak g^\sharp$ as pairs $Y=(Y_1,Y_2)$. As $\Gamma$ is normal in $\Gamma^\sharp$, $\mathfrak g^\sharp=\Lie\Gamma_\C+\mathfrak p$. The group $\Gamma^\sharp$ is reductive, as its unipotent radical maps trivially to $\Gamma^\sharp/\Gamma$, a quotient of the reductive $\MT_0$, so it lies in the semisimple $\Gamma$, hence is trivial. So $\mathfrak g^\sharp=\mathfrak z^\sharp\oplus\mathfrak g^{\sharp,\rm der}$, with $\mathfrak z^\sharp$ the center and $\mathfrak g^{\sharp,\rm der}$ semisimple. The ideal $\Lie\Gamma_\C$ of $\mathfrak g^{\sharp,\rm der}$ is the sum of the simple ideals $\mathfrak h_v=\{(X,\varphi_*X):X\in\Lie G_v\}$, $v$ running over the simple factors $G_v$ of $G_\C$; let $\mathfrak c$ be the sum of the other simple ideals of $\mathfrak g^{\sharp,\rm der}$, so that $\mathfrak g^{\sharp,\rm der}=\Lie\Gamma_\C\oplus\mathfrak c$ and $[\Lie\Gamma,\mathfrak c]=0$. For a simple ideal $\mathfrak h$ of $\mathfrak g^{\sharp,\rm der}$ let $\pi_{\mathfrak h}\colon\mathfrak g^\sharp\to\mathfrak h$ be the projection along $\mathfrak z^\sharp$ and the other simple ideals, a homomorphism of Lie algebras. Let $\mu^\sharp=(\mu_0,\mu'_0)$ be the Hodge cocharacter of $A_{t_0}\times A^\rho_{t_0}$, with $\mu_0$ that of $A_{t_0}$ as in \cref{sec:codim}, and for an automorphism $\sigma$ of $\C$, acting on $V\oplus V'=(V_\Q\oplus V'_\Q)\otimes\C$ through the second factor, let $\sigma(\mu^\sharp)=\sigma\circ\mu^\sharp\circ\sigma^{-1}$. These conjugates are cocharacters of $\MT_0$ with weights $0$ and $1$ on $V\oplus V'$, and we put $m_\sigma=d\sigma(\mu^\sharp)(1)\in\mathfrak p$. As $\MT_0$ is the smallest algebraic subgroup defined over $\Q$ whose complexification contains the image of $\mu^\sharp$, and the subgroup generated by the images of the $\sigma(\mu^\sharp)$ is stable under the automorphisms of $\C$, hence defined over $\Q$, the $\sigma(\mu^\sharp)$ generate $\MT_0$; so an element of $\End(V)$ commutes with $\MT(A_{t_0})$ if and only if it commutes with the first components of all the $m_\sigma$.

\begin{lemma}\label{lem:match-joint}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:match-pos} \eqref{eq:paired-centre} holds for all $r\ge1$, $X,Y\in M^r$ and $(g,g')\in\Gamma^\sharp(\C)$.
\item\label{it:match-star} Every simple ideal of $\mathfrak g^{\sharp,\rm der}$ is stable under the adjoint $(Y_1,Y_2)\mapsto(Y_1^*,Y_2^{*'})$.
\item\label{it:match-onto} For a simple ideal $\mathfrak h\subset\mathfrak c$, $\pi_{\mathfrak h}(\mathfrak p)=\mathfrak h$.
\item\label{it:match-active} For every simple ideal $\mathfrak h$ of $\mathfrak g^{\sharp,\rm der}$ there is an automorphism $\sigma$ of $\C$ with $\pi_{\mathfrak h}(m_\sigma)\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:match-pos} As $\Gamma$ is normal in $\Gamma^\sharp$, $(g,g')=(g_0p_1,g'_0p_2)$ with $(g_0,g'_0)\in\Gamma(\C)$ and $(p_1,p_2)\in\MT_0(\C)$. As $p_1$ centralizes $M$ and $p_2$ centralizes $M'$, $\omega_g(X;Y)=\omega_{g_0}(X;Y)$ and $\omega_{g'}(\rho X;\rho Y)=\omega_{g'_0}(\rho X;\rho Y)$, and \eqref{eq:paired-centre} at $(g_0,g'_0)$ applies.

\labelcref{it:match-star} The groups $\Gamma$ and $\MT_0$ lie in $\GSp(V\oplus V',\psi\oplus\psi')$, so
\[
\mathfrak g^{\sharp,\rm der}\subset\Lie\Sp(V,\psi)\times\Lie\Sp(V',\psi'),
\]
and on it $Y^*=-J^{-1}\bar YJ$, with $J=(J_0,J'_0)$ and the adjoint and the bar taken on both sides (\cref{sec:unitary}). As $\mathfrak g^{\sharp,\rm der}$ is defined over $\Q$, the bar permutes its simple ideals, and $\operatorname{Ad}(J)$ preserves each of them, as $J=(h_{t_0}(i),h'_0(i))$ lies in the image of the connected group $\C^\times$ under $h_{t_0}\times h'_0$, a homomorphism into $\Gamma^\sharp(\R)$. So $\mathfrak h^*=\bar{\mathfrak h}$ for a simple ideal $\mathfrak h$. If $\bar{\mathfrak h}\ne\mathfrak h$, then $[\mathfrak h,\bar{\mathfrak h}]=0$, so for $A,Y\in\mathfrak h$ and $B\in\bar{\mathfrak h}$, $\Tr([Y,A]B)=\Tr(YAB)-\Tr(AYB)=0$, as $YB=BY$; as $\mathfrak h=[\mathfrak h,\mathfrak h]$, the trace on $V\oplus V'$ vanishes on $\mathfrak h\cdot\bar{\mathfrak h}$, and $\Tr(XX^*)=0$ for $X\in\mathfrak h$, so $\mathfrak h=0$. Hence $\mathfrak h^*=\bar{\mathfrak h}=\mathfrak h$.

\labelcref{it:match-onto} As $\Lie\Gamma$ is an ideal, $\mathfrak g^{\sharp,\rm der}=[\mathfrak g^\sharp,\mathfrak g^\sharp]\subset\Lie\Gamma_\C+\mathfrak p$, and $\pi_{\mathfrak h}$ kills $\Lie\Gamma_\C$, so $\mathfrak h=\pi_{\mathfrak h}(\mathfrak g^{\sharp,\rm der})\subset\pi_{\mathfrak h}(\mathfrak p)$.

\labelcref{it:match-active} For $\mathfrak h=\mathfrak h_v$: as $\mathfrak h_v\to\Lie G_v$, $Y\mapsto Y_1$, is injective, and the first projection maps $\mathfrak z^\sharp$ and $\mathfrak c$ into the centralizer $\Lie Z_\C\oplus\Lie G'_\C$ of $\Lie G$ in $\Lie H_\C$ and $\mathfrak h_w$ into $\Lie G_w$, $\pi_{\mathfrak h_v}(m_\sigma)\ne0$ exactly when $v$ is active for $\sigma(\mu_0)$, the first component of $\sigma(\mu^\sharp)$. Now $v$ is active for some $\sigma(\mu_0)$. By \cref{lem:idempotents}\labelcref{it:id-active}, applied to the $\Q$-simple factor $G_1$ of $G$ with $G_v\subset G_{1,\C}$, some simple factor $G_w$ of $G_{1,\C}$ is active for $\mu_0$, and $\Gal(\Qbar/\Q)$ permutes the simple factors of $G_{1,\C}$ transitively. An automorphism $\sigma$ of $\C$ acts on them through its restriction to $\Qbar$, and $v$ is active for $\sigma(\mu_0)$ when $\sigma(w)=v$. For $\mathfrak h\subset\mathfrak c$: $\mathfrak g^{\sharp,\rm der}$ is defined over $\Q$, its simple ideals are defined over $\Qbar$, and $\pi_{\tau(\mathfrak h)}(\tau(Y))=\tau(\pi_{\mathfrak h}(Y))$ for an automorphism $\tau$ of $\C$, which permutes the simple ideals through its restriction to $\Qbar$. As $m_{\tau\sigma}=\tau(m_\sigma)$, if $\pi_{\mathfrak h}(m_\sigma)=0$ for all $\sigma$, then every $m_\sigma$ centralizes the sum $\hat{\mathfrak h}$ of the conjugates of $\mathfrak h$, which is defined over $\Q$. Then the elements of $\Gamma^\sharp$ that act trivially on $\hat{\mathfrak h}$ form a subgroup defined over $\Q$ that contains the images of the $\sigma(\mu^\sharp)$, hence $\MT_0$; so $[\mathfrak p,\mathfrak h]=0$ and $\pi_{\mathfrak h}(\mathfrak p)$ lies in the center of $\mathfrak h$, which is $0$, against \labelcref{it:match-onto}.
\end{proof}

\emph{The components.} Let $1_1,\dots,1_q$ be the primitive idempotents of the center of $\mathfrak B$; by \cref{lem:paired-conj}\labelcref{it:pc-centre} they lie in $E_\C$, and the $1'_i=\rho(1_i)$ are those of $\mathfrak B'$. They are self-adjoint: $\mathfrak B$, the commutant of the ${}^*$-stable $D_0$ (\cref{lem:unitary}\labelcref{it:unitary-M}), is ${}^*$-stable, so $1_i^*$ is a primitive central idempotent, and $1_i^*1_i\ne0$, as $\Tr(1_i^*1_i)>0$, so $1_i^*=1_i^*1_i=1_i$. As $\Gamma^\sharp$ is connected and normalizes $\mathfrak B$ and $\mathfrak B'$, it fixes each $1_i$ and $1'_i$. Fix $i$. As $\mathfrak B$ and $D_0$ are each other's commutants, by the double commutant theorem, $1_iV=T_i\otimes L_i$ with $\mathfrak B1_i=\End(T_i)\otimes1$ and $D_01_i=1\otimes\End(L_i)$, and likewise $1'_iV'=T'_i\otimes L'_i$; as $\operatorname{Ad}\zeta$ maps $\mathfrak B1_i$ onto $\mathfrak B'1'_i$ and $D_01_i$ onto $D'_01'_i$, $\dim T_i=\dim T'_i$ and $\dim L_i=\dim L'_i$. The unitary elements of the ${}^*$-stable algebras $\mathfrak B1_i$ and $D_01_i$ span them, so by Schur's lemma the restriction of $Q_0$ to $1_iV$ is the tensor product of positive definite Hermitian forms on $T_i$ and $L_i$, and the adjoint on $\mathfrak B1_i$ is $x\otimes1\mapsto x^*\otimes1$, with $x^*$ the adjoint on $\End(T_i)$; likewise on the conjugate side. Then $\Tr(x\otimes1)=\dim L_i\Tr x$ and $\langle x,y\rangle=\Tr(xy^*)$ is positive definite on $\End(T_i)$.

For $Y\in\mathfrak g^\sharp$ let $\lambda_i(Y)\in\End(T_i)$ be given by $Y_1^\natural1_i=\lambda_i(Y)\otimes1$, and define $\lambda'_i$ by $Y_2^\natural1'_i=\lambda'_i(Y)\otimes1$. By the uniqueness of $Y_1^\natural$, $[Y,Z]_1^\natural=[Y_1^\natural,Z_1^\natural]$, as $\Tr(z[a,b])=0$ for $z$ central, and $(\operatorname{Ad}(j_1)Y_1)^\natural=j_1Y_1^\natural j_1^{-1}$ for $(j_1,j_2)\in\Gamma^\sharp(\C)$; so $\lambda_i$ and $\lambda'_i$ are representations of $\mathfrak g^\sharp$ on $T_i$ and $T'_i$, by trace-free endomorphisms, as $\Tr(1_iY_1^\natural)=0$. For $j=(j_1,j_2)\in\Gamma^\sharp(\C)$, $\operatorname{Ad}(j_1)$ is an automorphism of $\mathfrak B1_i$, so by the Skolem--Noether theorem it is $\operatorname{Ad}(j_{[i]})\otimes1$ for some $j_{[i]}\in\GL(T_i)$, unique up to a scalar; likewise $j'_{[i]}\in\GL(T'_i)$ for $j_2$. Then $j_{[i]}\lambda_i(Y)j_{[i]}^{-1}=\lambda_i(\operatorname{Ad}(j)Y)$, and for $j=\exp(Y)$ we may take $j_{[i]}=\exp\lambda_i(Y)$ and $j'_{[i]}=\exp\lambda'_i(Y)$, as $\operatorname{Ad}(\exp Y_1)=\exp(\operatorname{ad}Y_1^\natural)$ on $\mathfrak B$. For a simple ideal $\mathfrak h$ of $\mathfrak g^{\sharp,\rm der}$ let $H_{\mathfrak h}\subset\Gamma^\sharp_\C$ be the connected normal subgroup with Lie algebra $\mathfrak h$. By \cref{lem:match-joint}\labelcref{it:match-star}, $H_{\mathfrak h}(\C)$, which is generated by $\exp(\mathfrak h)$, is stable under the adjoint, so, by \cref{lem:star}\labelcref{it:star-simple,it:star-group} for the form $Q_0\oplus Q'_0$ on $V\oplus V'$, $K_{\mathfrak h}=H_{\mathfrak h}(\C)\cap(U(Q_0)\times U(Q'_0))$ is a compact real form of $H_{\mathfrak h}$; its Lie algebra $\mathfrak k_{\mathfrak h}$ spans $\mathfrak h$, and for $k\in K_{\mathfrak h}$, $\operatorname{Ad}(k_{[i]})$ and $\operatorname{Ad}(k'_{[i]})$ preserve the forms $\langle\,,\rangle$.

\begin{lemma}\label{lem:match-comp}
Let $M_i,E_i\subset\End(T_i)$ be given by $M1_i=M_i\otimes1$ and $E_\C1_i=E_i\otimes1$, let $M'_i,E'_i\subset\End(T'_i)$ be their conjugate counterparts, and let $\rho\colon M_i\to M'_i$ be given by $\rho(x\otimes1)=\rho(x)\otimes1$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:match-alg} $\rho$ is an isomorphism of algebras with $\Tr\rho(x)=\Tr x$ and $\rho(x^*)=\rho(x)^*$. $M_i$ is the commutant of $\lambda_i(\mathfrak p)$, and also of the $\lambda_i(m_\sigma)$; $E_i$ is the commutant of $\lambda_i(\mathfrak g^\sharp)$, and $\rho(E_i)=E'_i$.
\item\label{it:match-id} $\Tr\omega_{j_{[i]}}(x;y)=\Tr\omega_{j'_{[i]}}(\rho x;\rho y)$ for $r\ge1$, $x,y\in M_i^r$ and $j\in\Gamma^\sharp(\C)$.
\item\label{it:match-rigid} For $j$ in a nonempty Zariski-open subset of $\Gamma^\sharp$, $M_i$ and $j_{[i]}M_ij_{[i]}^{-1}$ generate $\End(T_i)$, and $M'_i$ and $j'_{[i]}M'_ij'^{-1}_{[i]}$ generate $\End(T'_i)$. So if a subspace $\mathcal S\subset\End(T_i)$ commutes with $M_i$ and $j_{[i]}\mathcal Sj_{[i]}^{-1}=\mathcal S$ for $j$ in a Zariski-dense subset of $\Gamma^\sharp(\C)$ or of $\Gamma(\C)$, then $\mathcal S\subset\C$; likewise on the conjugate side.
\item\label{it:match-weight} Each $\lambda_i(m_\sigma)$ is semisimple with at most two eigenvalues, which differ by $1$ if there are two; likewise $\lambda'_i(m_\sigma)$.
\item\label{it:match-norm} Let $\mathfrak h$ be a simple ideal of $\mathfrak g^{\sharp,\rm der}$, $\theta$ an irreducible representation of $\mathfrak h$ and $x\in M_i$, and let $x_\theta$ and $\rho(x)_\theta$ be the components of $x$ and $\rho(x)$ in the $\theta$-isotypic parts of $\End(T_i)$ and $\End(T'_i)$ under $\operatorname{ad}\lambda_i$ and $\operatorname{ad}\lambda'_i$. Then $\langle x_\theta,x_\theta\rangle=\langle\rho(x)_\theta,\rho(x)_\theta\rangle$. In particular $x$ commutes with $\lambda_i(\mathfrak h)$ if and only if $\rho(x)$ commutes with $\lambda'_i(\mathfrak h)$, and $x$ has no component that commutes with $\lambda_i(\mathfrak h)$ if and only if $\rho(x)$ has none.
\item\label{it:match-oneside} If $\lambda'_i(\mathfrak h)=0$, then $\lambda_i(\mathfrak h)=0$, and conversely.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:match-alg} As $\rho(1_i)=1'_i$, $\rho$ maps $M1_i$ onto $M'1'_i$; it preserves traces by \cref{lem:paired-words}, as $\dim L_i=\dim L'_i$, and adjoints by \cref{lem:paired-normal}\labelcref{it:pn-adjoint}. For $Y\in\mathfrak g^\sharp$, $Y_1-Y_1^\natural$ lies in the commutant $D_0$ of $\mathfrak B$. So $x\otimes1$ commutes with $Y_1$ exactly when $x$ commutes with $\lambda_i(Y)$. As $M$ is the commutant of $\MT(A_{t_0})$ in $\End(V)$, and lies in $\mathfrak B$, $M_i$ is the commutant of $\lambda_i(\mathfrak p)$, and, by the choice of the $m_\sigma$, of the $\lambda_i(m_\sigma)$. As $E_\C=M\cap\End_G(V)$ (\cref{lem:paired-conj}\labelcref{it:pc-rigid}) and $\mathfrak g^\sharp=\Lie\Gamma_\C+\mathfrak p$, $E_i$ is the commutant of $\lambda_i(\mathfrak g^\sharp)$; and, as $\rho(E)\otimes\C=M'\cap\End_{G^\rho}(V')$ by \cref{lem:paired-conj}\labelcref{it:pc-rigid}, $\rho(E_i)=E'_i$.

\labelcref{it:match-id} Let $X_k=x_k\otimes1$ and $Y_k=y_k\otimes1$ in $M1_i$. Then $\omega_{j_1}(X;Y)=\omega_{j_{[i]}}(x;y)\otimes1$, likewise on the conjugate side, and, as $\dim L_i=\dim L'_i$, \cref{lem:match-joint}\labelcref{it:match-pos} applied to the $X_k$ and $Y_k$ gives the identity.

\labelcref{it:match-rigid} By \cref{lem:unitary}\labelcref{it:unitary-gen} and \cref{lem:paired-conj}\labelcref{it:pc-rigid}, the $j\in\Gamma^\sharp$ such that $M$ and $j_1Mj_1^{-1}$ generate $\mathfrak B$, and $M'$ and $j_2M'j_2^{-1}$ generate $\mathfrak B'$, form a Zariski-open subset of the irreducible $\Gamma^\sharp$, and it meets $\Gamma$ in a nonempty open subset, by \cref{lem:unitary}\labelcref{it:unitary-gen} and \cref{lem:paired-conj}\labelcref{it:pc-rigid}, as both projections of $\Gamma$ are onto. For such $j$, multiplying by $1_i$, $M_i$ and $j_{[i]}M_ij_{[i]}^{-1}$ generate $\End(T_i)$, and likewise on the conjugate side. If $j$ is also in the given dense subset, $\mathcal S=j_{[i]}\mathcal Sj_{[i]}^{-1}$ commutes with both, hence with $\End(T_i)$.

\labelcref{it:match-weight} The first component $m$ of $m_\sigma$ is semisimple on $V$ with eigenvalues in $\{0,1\}$, and $m-m^\natural\in D_0$, so on $1_iV$, $m=\lambda_i(m_\sigma)\otimes1+1\otimes l$ for some $l\in\End(L_i)$. The nilpotent part of $m$ is the sum of those of $\lambda_i(m_\sigma)\otimes1$ and $1\otimes l$, so both vanish. The eigenvalues of $m$ on $1_iV$ are the sums $e+f$ of eigenvalues $e$ of $\lambda_i(m_\sigma)$ and $f$ of $l$, and lie in $\{0,1\}$.

\labelcref{it:match-norm} For $k\in K_{\mathfrak h}$, \labelcref{it:match-id} with $r=1$ and the letters $x^*$ and $x$, and \labelcref{it:match-alg}, give
\[
\langle\operatorname{Ad}(k_{[i]})x,x\rangle=\langle\operatorname{Ad}(k'_{[i]})\rho(x),\rho(x)\rangle.
\]
Both sides are sums over $\theta$ of the matrix coefficients $\langle\operatorname{Ad}(k_{[i]})x_\theta,x_\theta\rangle$, as the isotypic parts for the compact connected $K_{\mathfrak h}$, which are those for $\mathfrak k_{\mathfrak h}$ and $\mathfrak h$, are orthogonal. Integrating against the conjugate of the character of $\theta$ over $K_{\mathfrak h}$ gives $\langle x_\theta,x_\theta\rangle/\dim\theta$ on the left and $\langle\rho(x)_\theta,\rho(x)_\theta\rangle/\dim\theta$ on the right, by the Schur orthogonality relations. The rest follows, as $\langle\rho(x),\rho(x)\rangle=\Tr\rho(xx^*)=\langle x,x\rangle$.

\labelcref{it:match-oneside} By \labelcref{it:match-norm}, $M_i$ commutes with $\lambda_i(\mathfrak h)$, which is stable under every $\operatorname{Ad}(j_{[i]})$, as $\Gamma^\sharp$ is connected and so preserves $\mathfrak h$. By \labelcref{it:match-rigid} $\lambda_i(\mathfrak h)$ consists of scalars, and so it is $0$, as $\mathfrak h=[\mathfrak h,\mathfrak h]$.
\end{proof}

\emph{Isotypic components.} Fix $i$. The representation $\lambda_i$ is semisimple, as $\mathfrak g^{\sharp,\rm der}$ is semisimple and $\lambda_i(\mathfrak z^\sharp)$ consists of commuting semisimple elements, the center of $\Gamma^\sharp$ being a torus that acts on $\mathfrak B$ through $\operatorname{Ad}$. Let $P_c$, $c\in\mathcal P$, be the isotypic components of $T_i$ under $\lambda_i(\mathfrak g^\sharp)$, and $q_c$ the projection onto $P_c$ along the others. The $q_c$ are the primitive idempotents of the center of $E_i$, by \cref{lem:match-comp}\labelcref{it:match-alg}, and they are self-adjoint, as $E_i$ is ${}^*$-stable; so the $q'_c=\rho(q_c)$ are those of the center of $E'_i$, and we put $P'_c=q'_cT'_i$, so that $\dim P'_c=\Tr q'_c=\dim P_c$. Write $P_c\cong W_c^{\oplus m_c}$ and $P'_c\cong W_c'^{\oplus m'_c}$ with $W_c$ and $W'_c$ irreducible, and $W_c=\chi_c\otimes\bigotimes_{\mathfrak h}W_{c,\mathfrak h}$, with $\chi_c$ a character of $\mathfrak z^\sharp$ and $W_{c,\mathfrak h}$ an irreducible representation of the simple ideal $\mathfrak h$; likewise $W'_c$. We say that $\mathfrak h$ is \emph{present} on $P_c$, or on $P'_c$, if $W_{c,\mathfrak h}$, or $W'_{c,\mathfrak h}$, is nontrivial. We call isotypic components $c\ne d$ \emph{adjacent} if $q_cM_iq_d\ne0$; as $q_dM_iq_c=(q_cM_iq_d)^*$ and $\rho(q_cM_iq_d)=q'_cM'_iq'_d$, the relation is symmetric and the same on both sides.

For every $\sigma$, $\operatorname{ad}m_\sigma$ is semisimple on $\End(V)\times\End(V')$ with eigenvalues in $\{-1,0,1\}$, so for a simple ideal $\mathfrak h$, $x=\pi_{\mathfrak h}(m_\sigma)$ is semisimple and $\operatorname{ad}x$ has eigenvalues in $\{-1,0,1\}$ on $\mathfrak h$. A nonzero $x$ acts on a nontrivial irreducible representation of $\mathfrak h$ faithfully with trace $0$, so with at least two eigenvalues. As $m_\sigma$ acts on $W_c$ as the sum of the $\pi_{\mathfrak h}(m_\sigma)$ on the tensor factors and a scalar, \cref{lem:match-comp}\labelcref{it:match-weight} gives: \emph{for each $\sigma$ at most one simple ideal $\mathfrak h$ with $\pi_{\mathfrak h}(m_\sigma)\ne0$ is present on an isotypic component, and if it is, $W_{c,\mathfrak h}\in\mathcal A(\pi_{\mathfrak h}(m_\sigma))$}; likewise on the conjugate side. Moreover the eigenvalues of $\lambda_i(m_\sigma)$ on $T_i$ lie in $\{a_\sigma,a_\sigma+1\}$ for some $a_\sigma$.\enlargethispage{\baselineskip}

\begin{lemma}\label{lem:match-disc}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:match-conn} The graph on $\mathcal P$ whose edges join adjacent isotypic components is connected.
\item\label{it:match-delta} Let $\mathfrak h$ be a simple ideal of $\mathfrak g^{\sharp,\rm der}$, $\sigma$ with $x=\pi_{\mathfrak h}(m_\sigma)\ne0$ (\cref{lem:match-joint}\labelcref{it:match-active}), and $\nu_c$, $\nu'_c$ the highest weights of $W_{c,\mathfrak h}$, $W'_{c,\mathfrak h}$ for $\mathfrak t$ and the basis above. The class $\delta_{\mathfrak h}$ of $\nu'_c-\nu_c$ in $P/Q$ does not depend on $c$; if $\delta_{\mathfrak h}=0$, then $W'_{c,\mathfrak h}\cong W_{c,\mathfrak h}$ for all $c$.
\item\label{it:match-centre} $\chi'_c=\chi_c$ for all $c$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:match-conn} The sum $q$ of the $q_c$ over a connected component lies in the center of $E_i\subset M_i$, and $yq=\sum q_cyq_d=qy$ for $y\in M_i$, the sum over $c$ and $d$ in the component. It commutes with $\lambda_i(\mathfrak g^\sharp)$, hence with every $j_{[i]}$, as $\Gamma^\sharp(\C)$ is generated by $\exp(\mathfrak g^\sharp)$. By \cref{lem:match-comp}\labelcref{it:match-rigid} $q$ is a scalar, so $q=1$.

\labelcref{it:match-delta} Let $Y\in\mathfrak t$ with $\alpha(Y)\in2\pi i\mathbf Z$ for every root $\alpha$. Then $\exp(Y)$ acts on $V(\nu)$ as the scalar $e^{\nu(Y)}$, so for $j=\exp(Y)\in\Gamma^\sharp(\C)$ and $y\in q_cM_iq_d$, $j_{[i]}yj_{[i]}^{-1}=e^{(\nu_c-\nu_d)(Y)}y$ and $j'_{[i]}\rho(y)j'^{-1}_{[i]}=e^{(\nu'_c-\nu'_d)(Y)}\rho(y)$. If $y\ne0$, \cref{lem:match-comp}\labelcref{it:match-id} with $r=1$ and the letters $y^*$ and $y$ gives $e^{(\nu_c-\nu_d)(Y)}\langle y,y\rangle=e^{(\nu'_c-\nu'_d)(Y)}\langle\rho y,\rho y\rangle$, and $\langle\rho y,\rho y\rangle=\langle y,y\rangle>0$. So $(\nu'_c-\nu_c)-(\nu'_d-\nu_d)$, which lies in $P$, is integral on all $Y/2\pi i$, the coweights, and lies in $Q$. By \labelcref{it:match-conn} $\delta_{\mathfrak h}$ is constant. If it is $0$, then $\nu_c=\nu'_c$ by \cref{lem:match-types}, as both modules lie in $\mathcal A(x)$ or are trivial.

\labelcref{it:match-centre} For $Y\in\mathfrak z^\sharp$ and $t\in\C$, the same computation with $j=\exp(tY)$ shows that $\varepsilon=\chi'_c-\chi_c$ does not depend on $c$. As $\lambda_i(Y)$ and $\lambda'_i(Y)$ are trace-free and $\dim P'_c=\dim P_c$, $0=\sum_c\dim P'_c\,\chi'_c(Y)-\sum_c\dim P_c\,\chi_c(Y)=\varepsilon(Y)\dim T_i$.
\end{proof}

The image $\pi_{\mathfrak h}(\mathfrak p)$ acts semisimply on every representation of $\mathfrak h$, being the sum of the semisimple $\pi_{\mathfrak h}(\mathfrak p^{\rm der})$ and the image of the center of $\mathfrak p$, which consists of commuting semisimple elements, as $\MT_0$ is reductive. For a simple ideal $\mathfrak l$ of $\mathfrak p^{\rm der}$ let $S_{\mathfrak l}$ be the set of simple ideals $\mathfrak h$ of $\mathfrak g^{\sharp,\rm der}$ with $\pi_{\mathfrak h}(\mathfrak l)\ne0$; then $\pi_{\mathfrak h}$ is injective on $\mathfrak l$ for $\mathfrak h\in S_{\mathfrak l}$.

\begin{lemma}\label{lem:match-support}
Fix $i$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:match-sim} For a simple ideal $\mathfrak l$ of $\mathfrak p^{\rm der}$, at most one member of $S_{\mathfrak l}$ is present on each $P_c$, and on each $P'_c$.
\item\label{it:match-corner} If a simple ideal $\mathfrak h$ is present on $P_c$ and not on $P'_c$, then $\pi_{\mathfrak h}(\mathfrak p)$ acts irreducibly on $W_{c,\mathfrak h}$; likewise with the two sides exchanged.
\item\label{it:match-excl} Let $c,d$ be adjacent and $\mathfrak f$ a simple ideal present on neither $P_c$ nor $P_d$. Then $\mathfrak f$ is present on both or on neither of $P'_c$ and $P'_d$; likewise with the two sides exchanged.
\item\label{it:match-both} If $\delta_{\mathfrak h}\ne0$, then $\mathfrak h$ is present on every $P_c$ and every $P'_c$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:match-sim} Let $\pi_{\mathfrak l}$ be the projection of $\mathfrak p$ onto $\mathfrak l$, and suppose that $\pi_{\mathfrak l}(m_\sigma)=0$ for all $\sigma$. As $\mathfrak p^{\rm der}$ is defined over $\Q$, an automorphism $\tau$ of $\C$ permutes its simple ideals, with $\pi_{\tau(\mathfrak l)}(\tau(Y))=\tau(\pi_{\mathfrak l}(Y))$, and $m_{\tau\sigma}=\tau(m_\sigma)$; so every $m_\sigma$ centralizes the sum $\hat{\mathfrak l}$ of the conjugates of $\mathfrak l$, which is defined over $\Q$. The elements of $\MT_0$ that act trivially on $\hat{\mathfrak l}$ then form a subgroup defined over $\Q$ that contains the images of the $\sigma(\mu^\sharp)$, hence all of $\MT_0$ (\emph{Notation}); so $[\mathfrak p,\mathfrak l]=0$, which is absurd, as $[\mathfrak l,\mathfrak l]=\mathfrak l\ne0$. So there are $\sigma$ with $\pi_{\mathfrak l}(m_\sigma)\ne0$ and $y\in\mathfrak l$ with $[m_\sigma,y]=[\pi_{\mathfrak l}(m_\sigma),y]\ne0$. For $\mathfrak h\in S_{\mathfrak l}$, $[\pi_{\mathfrak h}(m_\sigma),\pi_{\mathfrak h}(y)]=\pi_{\mathfrak h}([m_\sigma,y])\ne0$, so $\pi_{\mathfrak h}(m_\sigma)\ne0$, and the assertion follows from the weight-one statement above.

\labelcref{it:match-corner} Write $P_c=W_{c,\mathfrak h}\otimes R$, where $\mathfrak h$ acts on the first factor and its centralizer in $\mathfrak g^\sharp$ on the second. Let $z\in\End(W_{c,\mathfrak h})$ commute with $\pi_{\mathfrak h}(\mathfrak p)$, and let $Z$ be $z\otimes1$ on $P_c$ and $0$ on the other isotypic components. For $Y\in\mathfrak p$, $\lambda_i(Y)$ acts on $P_c$ as $\pi_{\mathfrak h}(Y)\otimes1$ plus an endomorphism of $R$, so $Z\in q_cM_iq_c$. Then $\rho(Z)\in q'_cM'_iq'_c$ commutes with $\lambda'_i(\mathfrak h)$, which is $0$ on $P'_c$; by \cref{lem:match-comp}\labelcref{it:match-norm} $Z$ commutes with $\lambda_i(\mathfrak h)$, so $z$ is a scalar. As $\pi_{\mathfrak h}(\mathfrak p)$ acts semisimply, it acts irreducibly.

\labelcref{it:match-excl} A nonzero $y\in q_cM_iq_d$ commutes with $\lambda_i(\mathfrak f)$, which is $0$ on $P_c$ and $P_d$. If $\mathfrak f$ were present on exactly one of $P'_c$ and $P'_d$, no nonzero element of $\Hom(P'_d,P'_c)$ would commute with $\lambda'_i(\mathfrak f)$; then $\rho(y)$, which commutes with it by \cref{lem:match-comp}\labelcref{it:match-norm}, would be $0$.

\labelcref{it:match-both} Let $\sigma$, $x=\pi_{\mathfrak h}(m_\sigma)$, $\nu_c$ and $\nu'_c$ be as in \cref{lem:match-disc}\labelcref{it:match-delta}. As $\delta_{\mathfrak h}\ne0$, $\mathfrak h$ is present on $P_c$ or on $P'_c$ for each $c$; we call $c$ \emph{one-sided} if it is present on only one of them.

\emph{Step 1: unless $\mathfrak h$ is of type $\mathrm A_{n-1}$ with $n\ge3$ and $s$ is an end node, either every isotypic component is one-sided or none is.} If $c$ is one-sided, $\delta_{\mathfrak h}=\pm[\nu]$ with $V(\nu)\in\mathcal A(x)$; otherwise $\delta_{\mathfrak h}=[\nu'_c]-[\nu_c]$ with $\nu_c\ne\nu'_c$ in $\mathcal A(x)$. If $\mathcal A(x)$ has one element, the second case does not occur. Otherwise, by \cref{lem:match-types}, $\mathcal A(x)$ has two elements $V(\nu)$ and $V(\nu')$, and the two cases occur together only if $2\nu-\nu'$ or $2\nu'-\nu$ lies in $Q$, as $\nu,\nu'\notin Q$. This is excluded by the coefficients of Table~1.3.9 of \cite{Del79}: for $\nu=\varpi_1$ and $\nu'=\varpi_{n-1}$ in type $\mathrm A_{n-1}$ with $n\ge4$, $\alpha_1$ has the coefficient $(2n-3)/n$ or $(3-n)/n$; for the half-spin weights in type $\mathrm D_l$, $\alpha_1$ has the coefficient $1/2$; for $\varpi_a,\varpi_b$ in type $\mathrm D_4$, $\alpha_a$ or $\alpha_b$ has the coefficient $3/2$.

\emph{Step 2: if $\mathfrak h$ is of type $\mathrm A_{n-1}$, $n\ge3$, and $s$ is an end node, the same holds.} Suppose some $c_0$ is one-sided. By \labelcref{it:match-corner} the semisimple Lie algebra $\mathfrak q=\pi_{\mathfrak h}(\mathfrak p)$ acts irreducibly on $\Lambda^kW$ for some $1\le k\le n-1$. Then it acts irreducibly on $W$: if $W=W_1\oplus W_2$ with $\mathfrak q$-stable $W_i\ne0$, then $\Lambda^kW=\bigoplus_a\Lambda^aW_1\otimes\Lambda^{k-a}W_2$ has at least two nonzero $\mathfrak q$-stable summands. By \cref{lem:weight-A}, $x\in\mathfrak q$ acts on $W$ with two eigenvalues, one of multiplicity $1$, so $\mathfrak q=\mathfrak{sl}(W)=\mathfrak h$ by \cref{lem:gl-gen}\labelcref{it:gl-gen-sl}. As $\pi_{\mathfrak h}(\mathfrak p^{\rm der})=[\mathfrak q,\mathfrak q]=\mathfrak h$, exactly one simple ideal $\mathfrak l$ of $\mathfrak p^{\rm der}$ satisfies $\pi_{\mathfrak h}(\mathfrak l)=\mathfrak h$. By \labelcref{it:match-sim}, on an isotypic component on which $\mathfrak h$ is present, $\mathfrak l$ acts through $\pi_{\mathfrak h}$ alone; so if $\mathfrak h$ is present on $P_c$ and $P_d$, the elements of $q_cM_iq_d$, which commute with $\lambda_i(\mathfrak l)$, commute with $\lambda_i(\mathfrak h)$, and likewise on the conjugate side. Let $c$ be one-sided, $d$ not, and $0\ne y\in q_cM_iq_d$. If $\mathfrak h$ is present on $P'_c$, then $\rho(y)$ commutes with $\lambda'_i(\mathfrak h)$, while no nonzero element of $\Hom(P_d,P_c)$ commutes with $\lambda_i(\mathfrak h)$, against \cref{lem:match-comp}\labelcref{it:match-norm}; if $\mathfrak h$ is present on $P_c$, the same holds with the sides exchanged. So no one-sided isotypic component is adjacent to an isotypic component that is not, and as $c_0$ is one-sided, every isotypic component is one-sided by \cref{lem:match-disc}\labelcref{it:match-conn}.

\emph{Step 3: not every isotypic component is one-sided.} If $\mathfrak h$ is present on no $P'_c$, then $\lambda'_i(\mathfrak h)=0$, so $\lambda_i(\mathfrak h)=0$ by \cref{lem:match-comp}\labelcref{it:match-oneside}, and $\mathfrak h$ is present on no $P_c$ either; so if every isotypic component is one-sided, both sets $\mathcal P_B$, of the $c$ with $\mathfrak h$ present on $P_c$, and $\mathcal P_R$, of those with $\mathfrak h$ present on $P'_c$, are nonempty. Say that a simple ideal has \emph{pattern} $B$ if it is present exactly on the $P_c$ with $c\in\mathcal P_B$ and the $P'_c$ with $c\in\mathcal P_R$, and pattern $R$ if the same holds with $\mathcal P_B$ and $\mathcal P_R$ exchanged; $\mathfrak h$ has pattern $B$. A simple ideal $\mathfrak f$ with a pattern makes every isotypic component one-sided, so $\delta_{\mathfrak f}\ne0$, and by \cref{lem:match-disc}\labelcref{it:match-delta} and \cref{lem:match-types} the $W_{c,\mathfrak f}$ on which $\mathfrak f$ is present are all isomorphic to one module $A_{\mathfrak f}$, on which $\pi_{\mathfrak f}(\mathfrak p)$ acts irreducibly by \labelcref{it:match-corner}.

(i) \emph{If $\mathfrak f$ has pattern $B$ and $\pi_{\mathfrak f}(\mathfrak l)\ne0$, then $S_{\mathfrak l}$ has a member with pattern $R$}; likewise with $B$ and $R$ exchanged. Let $s(c)$ and $s'(c)$ be the members of $S_{\mathfrak l}$ present on $P_c$ and on $P'_c$, or $\emptyset$, which is possible by \labelcref{it:match-sim}, and let $w(c)=s(c)$ for $c\in\mathcal P_R$ and $w(c)=s'(c)$ for $c\in\mathcal P_B$. Then $s(c)=\mathfrak f$ for $c\in\mathcal P_B$ and $s'(c)=\mathfrak f$ for $c\in\mathcal P_R$, and $w$ is constant on edges: if $c,d\in\mathcal P_R$ are adjacent, a member of $S_{\mathfrak l}$ other than $\mathfrak f$ is present on neither $P'_c$ nor $P'_d$, so by \labelcref{it:match-excl} $s(c)=s(d)$; likewise $s'(c)=s'(d)$ on $\mathcal P_B$; and if $c\in\mathcal P_R$ and $d\in\mathcal P_B$ are adjacent and $s(c)\ne\emptyset$, then $s(c)$ is present on $P_c$ and not on $P_d$, so by \labelcref{it:match-excl} it is present on $P'_c$ or $P'_d$, hence on $P'_d$, and $s'(d)=s(c)$; in the same way $s'(d)\ne\emptyset$ implies $s(c)=s'(d)$. By \cref{lem:match-disc}\labelcref{it:match-conn} $w$ is constant. If $w=\emptyset$, $\mathfrak l$ acts trivially on the $P_c$ with $c\in\mathcal P_R$ and through $\pi_{\mathfrak f}$ on the $P_d$ with $d\in\mathcal P_B$; as $\pi_{\mathfrak f}(\mathfrak l)$ is a nonzero ideal of $\pi_{\mathfrak f}(\mathfrak p)$, which acts irreducibly on $A_{\mathfrak f}$, it has no nonzero invariant vector there, so $\Hom_{\lambda_i(\mathfrak l)}(P_d,P_c)=0$ and no $c\in\mathcal P_R$ is adjacent to a $d\in\mathcal P_B$, against \cref{lem:match-disc}\labelcref{it:match-conn}. So $w$ is a simple ideal, and it has pattern $R$.

(ii) Let $\mathcal R$ and $\mathcal B$ be the sets of simple ideals with patterns $R$ and $B$, and $I$ the set of simple ideals $\mathfrak l$ of $\mathfrak p^{\rm der}$ with $S_{\mathfrak l}\cap(\mathcal R\cup\mathcal B)\ne\emptyset$. By (i) and \labelcref{it:match-sim}, each $\mathfrak l\in I$ has exactly one member $r(\mathfrak l)$ of $\mathcal R$ and one $b(\mathfrak l)$ of $\mathcal B$ in $S_{\mathfrak l}$, and $\mathcal R\ne\emptyset$, as some $\mathfrak l$ has $\pi_{\mathfrak h}(\mathfrak l)\ne0$: $\pi_{\mathfrak h}(\mathfrak p)$ acts irreducibly on $A_{\mathfrak h}$, of dimension at least $2$, so $\pi_{\mathfrak h}(\mathfrak p^{\rm der})\ne0$.

Let $\mathfrak i=\bigoplus_{\mathfrak l\in I}\mathfrak l$ and $\mathfrak r=\bigoplus_{\mathfrak f\in\mathcal R}\mathfrak f$. For $c\in\mathcal P_R$, write $P_c=\tau_R\otimes U_c$ with $\tau_R=\bigotimes_{\mathfrak f\in\mathcal R}A_{\mathfrak f}$, $\mathfrak r$ acting on the first factor and its centralizer in $\mathfrak g^\sharp$ on the second. By \labelcref{it:match-sim}, $\mathfrak l\in I$ acts on $P_c$ through $\pi_{r(\mathfrak l)}$ on $\tau_R$ alone. For $\mathfrak f\in\mathcal R$ the $\mathfrak l\in I$ with $r(\mathfrak l)=\mathfrak f$ are the simple ideals of $\mathfrak p^{\rm der}$ with $\pi_{\mathfrak f}(\mathfrak l)\ne0$, so their images span $\pi_{\mathfrak f}(\mathfrak p^{\rm der})$, which acts irreducibly on $A_{\mathfrak f}$, as $\pi_{\mathfrak f}(\mathfrak p)$ does; so $\tau_R$ is an irreducible $\mathfrak i$-module. Likewise, for $d\in\mathcal P_B$, $P_d=\tau_B\otimes U_d$ with $\tau_B=\bigotimes_{\mathfrak f\in\mathcal B}A_{\mathfrak f}$ irreducible under $\mathfrak i$. As $M_i$ commutes with $\lambda_i(\mathfrak i)$ and some $c\in\mathcal P_R$ is adjacent to some $d\in\mathcal P_B$, $\tau_R\cong\tau_B$ as $\mathfrak i$-modules; we identify both with one $\tau$, so that $T_i=\tau\otimes U$ with $U=\bigoplus_cU_c$, $\lambda_i(\mathfrak i)$ acts on $\tau$, and $M_i\subset1\otimes\End(U)$.

For $j\in\Gamma^\sharp(\C)$, $j_{[i]}$, a product of elements $\exp\lambda_i(Y)$ up to a scalar, preserves each isotypic component and acts on $P_c$ as $a_j\otimes a_{j,c}$ if $c\in\mathcal P_R$ and as $b_j\otimes b_{j,c}$ if $c\in\mathcal P_B$, with $a_j,b_j\in\GL(\tau)$ independent of $c$: $\exp\lambda_i(Y)$ acts on $P_c$, $c\in\mathcal P_R$, as the product of $\exp$ of the $\mathfrak r$-component of $Y$ on $\tau_R$ and an automorphism of $U_c$, and likewise for $\mathcal P_B$. If $L\in\End(\tau)$ commutes with $a_jb_j^{-1}$, then $L\otimes1$ commutes with $M_i$, and $j_{[i]}^{-1}(L\otimes1)j_{[i]}=a_j^{-1}La_j\otimes1$ commutes with $M_i$; so $L\otimes1$ commutes with $M_i$ and $j_{[i]}M_ij_{[i]}^{-1}$. For $j$ as in \cref{lem:match-comp}\labelcref{it:match-rigid}, $L$ is then a scalar; but the commutant of $a_jb_j^{-1}$ in $\End(\tau)$ has dimension at least $2$, as $\dim\tau\ge\dim A_{\mathfrak h}\ge2$. This contradiction proves Step 3, and with Steps 1 and 2, \labelcref{it:match-both}.
\end{proof}

\emph{The local situation.} For the rest of the proof fix $i$ and a simple ideal $\mathfrak h$ of $\mathfrak g^{\sharp,\rm der}$ with $\delta_{\mathfrak h}\ne0$, so that $\mathfrak h$ is present on every $P_c$ and every $P'_c$ by \cref{lem:match-support}. Call $\sigma$ \emph{active} if $x_\sigma=\pi_{\mathfrak h}(m_\sigma)\ne0$. Let $\tilde H$ be the simply connected group with Lie algebra $\mathfrak h$, acting on $T_i$ and $T'_i$ through $\lambda_i$ and $\lambda'_i$; for $h\in\tilde H$ the image $h^\sharp$ of $h$ in $\Gamma^\sharp(\C)$ has $h^\sharp_{[i]}=h$ and $(h^\sharp)'_{[i]}=h$ up to scalars. Write
\[
T_i=\bigoplus_{\alpha\in\mathcal T}A_\alpha\otimes U_\alpha,\qquad T'_i=\bigoplus_{\alpha\in\mathcal T'}A_\alpha\otimes U'_\alpha,
\]
where $\mathcal T$ and $\mathcal T'$ are sets of nontrivial irreducible $\mathfrak h$-modules, $A_\alpha$ is a model of $\alpha$, $\mathfrak h$ acts on $A_\alpha$, and its centralizer in $\mathfrak g^\sharp$ on $U_\alpha$ and $U'_\alpha$; let $p_\alpha\in E_i$ and $p'_\alpha\in E'_i$ be the projections onto these summands, and $A=\bigoplus_{\alpha\in\mathcal T}A_\alpha$, $A'=\bigoplus_{\alpha\in\mathcal T'}A_\alpha$. By \cref{lem:match-disc}\labelcref{it:match-delta} and \cref{lem:match-types}, for $\alpha\in\mathcal T$ there is exactly one $\alpha^\delta\in\mathcal T'$ whose highest weight has the class of that of $\alpha$ plus $\delta_{\mathfrak h}$, $\alpha\mapsto\alpha^\delta$ is a bijection $\mathcal T\to\mathcal T'$, and $\rho(p_\alpha)=p'_{\alpha^\delta}$, as $p_\alpha$ is the sum of the $q_c$ with $W_{c,\mathfrak h}\cong\alpha$. By Schur's lemma for $K_{\mathfrak h}$, the summands are orthogonal and the Hermitian forms on them are tensor products, which defines adjoints on $\End(A)$ and $\End(A')$.

\begin{lemma}\label{lem:match-local}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:match-graph} $\mathfrak h=\mathfrak h_v$ for a simple factor $G_v$ of $G_\C$.
\item\label{it:match-factor} For active $\sigma$ there are $a_\sigma,a'_\sigma\in\C$ such that $\lambda_i(m_\sigma)=\bigoplus_\alpha(x_\sigma+s_\alpha(\sigma))\otimes1$ and $\lambda'_i(m_\sigma)=\bigoplus_\alpha(x_\sigma+s'_\alpha(\sigma))\otimes1$, where $s_\alpha(\sigma)=a_\sigma-b_\alpha(\sigma)$, $s'_\alpha(\sigma)=a'_\sigma-b_\alpha(\sigma)$ and $b_\alpha(\sigma)$ is the smaller eigenvalue of $x_\sigma$ on $A_\alpha$. For inactive $\sigma$, $\lambda_i(m_\sigma)=\bigoplus_\alpha1\otimes\nu_\alpha(\sigma)$ and $\lambda'_i(m_\sigma)=\bigoplus_\alpha1\otimes\nu'_\alpha(\sigma)$ with $\nu_\alpha(\sigma)\in\End(U_\alpha)$ and $\nu'_\alpha(\sigma)\in\End(U'_\alpha)$. So $p_\beta M_ip_\alpha=\mathfrak n_{\beta\alpha}\otimes\mathfrak u_{\beta\alpha}$, where $\mathfrak u_{\beta\alpha}$ is the space of $u\in\Hom(U_\alpha,U_\beta)$ with $u\nu_\alpha(\sigma)=\nu_\beta(\sigma)u$ for all inactive $\sigma$, and $\mathfrak n_{\beta\alpha}\subset\Hom(A_\alpha,A_\beta)$ is the space of $n$ with $n(x_\sigma+s_\alpha(\sigma))=(x_\sigma+s_\beta(\sigma))n$ for all active $\sigma$. The sum $\mathfrak n=\bigoplus_{\alpha,\beta}\mathfrak n_{\beta\alpha}$ is a subalgebra of $\End(A)$, the commutant of the $\bigoplus_\alpha(x_\sigma+s_\alpha(\sigma))$, with $\mathfrak n_{\alpha\alpha}^*=\mathfrak n_{\alpha\alpha}$, and $\mathfrak n_{\beta\alpha}^*=\mathfrak n_{\alpha\beta}$ when $p_\beta M_ip_\alpha\ne0$; likewise $\mathfrak n'\subset\End(A')$.
\item\label{it:match-lrigid} For $h$ in a nonempty Zariski-open subset of $\tilde H$, every $C=\bigoplus_\alpha C_\alpha$ with $C_\alpha\in\End(A_\alpha)$ that commutes with $\mathfrak n$ and $h\mathfrak nh^{-1}$ is a scalar; likewise for $\mathfrak n'$. The graph on $\mathcal T$ in which $\alpha\ne\beta$ are joined when $p_\beta M_ip_\alpha\ne0$ is connected.
\item\label{it:match-compress} Let $\alpha,\beta\in\mathcal T$, with $p_\beta M_ip_\alpha\ne0$ if $\alpha\ne\beta$, and $p\in\End(A)$ and $p'\in\End(A')$ the projections onto $A_\alpha+A_\beta$ and $A_{\alpha^\delta}+A_{\beta^\delta}$. There are an isomorphism of algebras $a\colon p\mathfrak np\to p'\mathfrak n'p'$ with $a(p_\alpha)=p'_{\alpha^\delta}$, $a(p_\beta)=p'_{\beta^\delta}$ and $a(n^*)=a(n)^*$, and a $\kappa>0$, such that
\begin{equation}\label{eq:match-local}
\Tr\omega_h(n;n')=\kappa\Tr\omega_h(an;an')\qquad(r\ge1,\ n,n'\in(p\mathfrak np)^r,\ h\in\tilde H).
\end{equation}
In particular $\kappa=\dim A_\alpha/\dim A_{\alpha^\delta}$, and $\langle n_\theta,n_\theta\rangle=\kappa\langle a(n)_\theta,a(n)_\theta\rangle$ for $n\in p\mathfrak np$ and every irreducible $\mathfrak h$-module $\theta$, in the notation of \cref{lem:match-comp}\labelcref{it:match-norm}.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:match-graph} Suppose $\mathfrak h\subset\mathfrak c$, and let $\sigma$ be active. By the weight-one statement before \cref{lem:match-disc}, on each $W_c$ the other components of $m_\sigma$ act through scalars, so $\lambda_i(m_\sigma)=\lambda_i(x_\sigma)+z$ with $z$ in the center of $E_i$. As $[\mathfrak h,\Lie\Gamma]=0$, $\lambda_i(m_\sigma)$ commutes with $\lambda_i(\Lie\Gamma_\C)$, hence with $j_{[i]}$ for $j\in\Gamma(\C)$, and it commutes with $M_i$. By \cref{lem:match-comp}\labelcref{it:match-rigid} it is a scalar; but it has two eigenvalues on each $P_c$.

\labelcref{it:match-factor} For active $\sigma$, as in \labelcref{it:match-graph}, $\lambda_i(m_\sigma)$ acts on $A_\alpha\otimes U_\alpha$ as $x_\sigma\otimes1$ plus the scalars $\chi_c(m_\sigma)$ on the isotypic components, and its eigenvalues on each isotypic component are $a_\sigma$ and $a_\sigma+1$, so the scalar is $s_\alpha(\sigma)$. For inactive $\sigma$, $\lambda_i(m_\sigma)$ commutes with $\lambda_i(\mathfrak h)$. As $M_i$ is the commutant of the $\lambda_i(m_\sigma)$ (\cref{lem:match-comp}\labelcref{it:match-alg}), and the conditions from active $\sigma$ involve only the factors $A_\alpha$ and those from inactive $\sigma$ only the factors $U_\alpha$, the common solutions in $\Hom(A_\alpha,A_\beta)\otimes\Hom(U_\alpha,U_\beta)$ are $\mathfrak n_{\beta\alpha}\otimes\mathfrak u_{\beta\alpha}$. As $M_i$ is ${}^*$-stable, $(n\otimes u)^*=n^*\otimes u^*$, $1\in\mathfrak n_{\alpha\alpha}\cap\mathfrak u_{\alpha\alpha}$, and $\mathfrak n_{\beta\alpha},\mathfrak u_{\beta\alpha}\ne0$ when $p_\beta M_ip_\alpha\ne0$, taking adjoints in $p_\beta M_ip_\alpha=\mathfrak n_{\beta\alpha}\otimes\mathfrak u_{\beta\alpha}$ gives the assertions on adjoints.

\labelcref{it:match-lrigid} Let $K$ be the connected normal subgroup of $\Gamma^\sharp$ with Lie algebra the centralizer of $\mathfrak h$; for $k\in K(\C)$, $k_{[i]}$ commutes with $\lambda_i(\mathfrak h)$, so it acts on each $A_\alpha\otimes U_\alpha$ through $U_\alpha$. Let $\tilde C=\bigoplus_\alpha C_\alpha\otimes1$; it commutes with $M_i$, and with $j_{[i]}M_ij_{[i]}^{-1}\subset\bigoplus_{\alpha,\beta}h\mathfrak n_{\beta\alpha}h^{-1}\otimes\Hom(U_\alpha,U_\beta)$ for $j=h^\sharp k$. The map $\tilde H\times K\to\Gamma^\sharp$, $(h,k)\mapsto h^\sharp k$, is onto, so the preimage of the open set of \cref{lem:match-comp}\labelcref{it:match-rigid} is open and nonempty, and its projection to $\tilde H$ contains a nonempty open subset; for $h$ in it, $\tilde C$ and hence $C$ is a scalar. If $\mathcal T_1$ is a connected component of the graph, $\sum_{\alpha\in\mathcal T_1}p_\alpha\in E_i$ commutes with $M_i$ and with every $j_{[i]}$, so it is $1$ by \cref{lem:match-comp}\labelcref{it:match-rigid}.

\labelcref{it:match-compress} Let $\bar p\in E_i$ be the projection onto $A_\alpha\otimes U_\alpha+A_\beta\otimes U_\beta$ and $\mathfrak M=\bar pM_i\bar p$, which is ${}^*$-stable. As $(n\otimes u)^*=n^*\otimes u^*$ and $\mathfrak n_{\gamma\gamma'}\ne0$ for $\gamma,\gamma'\in\{\alpha,\beta\}$, the sum $\mathfrak U$ of the $\mathfrak u_{\gamma\gamma'}$ is a ${}^*$-stable, hence semisimple, subalgebra of $\End(U_\alpha\oplus U_\beta)$, containing the projections $e_\alpha$, $e_\beta$ onto $U_\alpha$ and $U_\beta$, and $e_\beta\mathfrak Ue_\alpha\ne0$. So some simple factor $\End(N)$ of $\mathfrak U$, acting on $U_\alpha\oplus U_\beta$ as on $N\otimes\C^\mu$, has nonzero components of $e_\alpha$ and $e_\beta$; let $\varepsilon_\alpha\le e_\alpha$ and $\varepsilon_\beta\le e_\beta$ be self-adjoint idempotents of rank one in $\End(N)$, equal if $\alpha=\beta$, and $t\in\varepsilon_\beta\mathfrak U\varepsilon_\alpha$ with $t^*t=\varepsilon_\alpha$ and $tt^*=\varepsilon_\beta$. If $\alpha\ne\beta$, then $e=1\otimes\varepsilon_\alpha+1\otimes\varepsilon_\beta\in\mathfrak M$, $eT_i\cong(A_\alpha\oplus A_\beta)\otimes\C^\mu$, and $n\mapsto n_{\alpha\alpha}\otimes\varepsilon_\alpha+n_{\beta\beta}\otimes\varepsilon_\beta+n_{\beta\alpha}\otimes t+n_{\alpha\beta}\otimes t^*$ is an isomorphism of algebras $p\mathfrak np\to e\mathfrak Me$ that commutes with the adjoints and multiplies traces by $\mu$; if $\alpha=\beta$, the same holds for $e=1\otimes\varepsilon_\alpha$ and $n\mapsto n\otimes\varepsilon_\alpha$.

The idempotents $1\otimes\varepsilon_\alpha$ and $1\otimes\varepsilon_\beta$ are minimal in $\mathfrak M\cap\End_{\lambda_i(\mathfrak h)}(T_i)=1\otimes(\mathfrak u_{\alpha\alpha}\oplus\mathfrak u_{\beta\beta})$, which $\rho$ maps onto its conjugate counterpart, by \cref{lem:match-comp}\labelcref{it:match-norm}; so $\rho(1\otimes\varepsilon_\gamma)=1\otimes\varepsilon'_\gamma$ with $\varepsilon'_\gamma$ minimal in $\mathfrak u'_{\gamma^\delta\gamma^\delta}$, for $\gamma=\alpha,\beta$. If $\alpha\ne\beta$, then $\varepsilon'_\beta\mathfrak u'_{\beta^\delta\alpha^\delta}\varepsilon'_\alpha\ne0$, as $\rho$ maps $(1\otimes\varepsilon_\beta)\mathfrak M(1\otimes\varepsilon_\alpha)=\mathfrak n_{\beta\alpha}\otimes\C t\ne0$ into the space $\mathfrak n'_{\beta^\delta\alpha^\delta}\otimes\varepsilon'_\beta\mathfrak u'_{\beta^\delta\alpha^\delta}\varepsilon'_\alpha$; so the same construction on the conjugate side, with these $\varepsilon'_\gamma$ and some $\mu'$, identifies $\rho(e\mathfrak Me)$ with $p'\mathfrak n'p'$. Let $a$ be the composite.

For $h\in\tilde H$, $h^\sharp_{[i]}$ and $(h^\sharp)'_{[i]}$ commute with $e$ and $\rho(e)$, so \cref{lem:match-comp}\labelcref{it:match-id} at $h^\sharp$ gives \eqref{eq:match-local} with $\kappa=\mu'/\mu$. The case $r=1$, $h=1$, $n=n'=p_\alpha$ gives $\kappa$. For the last assertion, the identifications of $p\mathfrak np$ with $e\mathfrak Me$ and of $p'\mathfrak n'p'$ with $\rho(e\mathfrak Me)$ extend, by the same formulas, to linear maps on $p\End(A)p$ and on $p'\End(A')p'$ that multiply $\langle\,,\rangle$ by $\mu$ and by $\mu'$ and are equivariant for $\mathfrak h$, which acts through the factors $A_\gamma$; so \cref{lem:match-comp}\labelcref{it:match-norm}, applied to the image of $n$ in $e\mathfrak Me\subset M_i$, gives $\mu\langle n_\theta,n_\theta\rangle=\mu'\langle a(n)_\theta,a(n)_\theta\rangle$.
\end{proof}

In the local situation every isotypic component carries $\mathfrak h$ on both sides. For every active $\sigma$ and every isotypic component $c$, $W_{c,\mathfrak h}$ and $W'_{c,\mathfrak h}$ lie in $\mathcal A(x_\sigma)$, by the weight-one statement before \cref{lem:match-disc}, and the classes of their highest weights in $P/Q$ differ by $\delta_{\mathfrak h}\ne0$ (\cref{lem:match-disc}\labelcref{it:match-delta}); so $\mathcal A(x_\sigma)$ has at least two elements, and $\mathcal T,\mathcal T'\subset\mathcal A(x_\sigma)$. By \cref{lem:match-types}, $\mathfrak h$ is then of type $\mathrm A_{n-1}$ with $n\ge3$, or of type $\mathrm D_l$ with $l\ge4$; in type $\mathrm D_l$ with $l\ge5$ every $x_\sigma$ lies at the vector node; and in type $\mathrm D_4$ all the $x_\sigma$ lie at one outer node, as each $\mathcal A(x_\sigma)$ contains the two distinct modules $\alpha$ and $\alpha^\delta$ for $\alpha\in\mathcal T$, while $\mathcal A(x)\cap\mathcal A(x')$ has one element when $x$ and $x'$ lie at different outer nodes. The two types are excluded by \cref{lem:match-A,lem:match-dk} below, after some tools. Let $\mathfrak q=\pi_{\mathfrak h}(\mathfrak p)$, let $Z$ be the center of $\tilde H$, and let $\tilde K\subset\tilde H$ be the preimage of $K_{\mathfrak h}$.

\begin{lemma}\label{lem:match-tools}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:match-q} Let $E_1,E_2$ be representations of $\mathfrak h$. A linear map $E_1\to E_2$ that commutes with every $x_\sigma$ commutes with $\mathfrak q$; if $E_1$ is irreducible, a subspace of $E_1$ stable under every $x_\sigma$ is stable under $\mathfrak q$. So $\mathfrak n_{\alpha\alpha}=\End_{\mathfrak q}(A_\alpha)$ for $\alpha\in\mathcal T$, likewise for $\mathfrak n'$, and $\mathfrak n=\End_{\mathfrak q}(A)$ if each $s_\alpha(\sigma)$ does not depend on $\alpha$.
\item\label{it:match-K} $\tilde K$ is Zariski dense in $\tilde H$, and its elements act unitarily on every $A_\alpha$ and $A'_\alpha$.
\item\label{it:match-small} Neither of the following occurs: $\mathcal T=\{\alpha\}$ with $\dim A_\alpha\ge3$ and $\mathfrak n\cong\C$ or $\mathfrak n\cong\C\times\C$; $\mathcal T=\{\alpha,\beta\}$ with $\alpha\ne\beta$, $\dim A_\alpha=\dim A_\beta$ and $\mathfrak n_{\alpha\alpha}=\C$.
\item\label{it:match-transpose} Let $\alpha\in\mathcal T$, let $\iota\colon A_{\alpha^\delta}\to A_\alpha^*$ be an isomorphism of representations of $\tilde H$, let $a$ be as in \cref{lem:match-local}\labelcref{it:match-compress} with $\beta=\alpha$, and for $y\in\mathfrak n_{\alpha\alpha}$ let $T(y)\in\End(A_\alpha)$ be the transpose of $\iota a(y)\iota^{-1}$. Then $\kappa=1$, $T$ is linear with $T(1)=1$, $T(yz)=T(z)T(y)$ and $\Tr T(y)=\Tr y$, and for $x,y,x_k,y_k\in\mathfrak n_{\alpha\alpha}$ and $h\in\tilde H$
\begin{gather*}
\Tr(xhyh^{-1})=\Tr(T(x)hT(y)h^{-1}),\\
\Tr(x_1hy_1h^{-1}x_2hy_2h^{-1})=\Tr(T(x_1)hT(y_2)h^{-1}T(x_2)hT(y_1)h^{-1}).
\end{gather*}
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:match-q} Taking components along decompositions into irreducible representations, we may assume $E_1$ and $E_2$ irreducible, so that $Z$ acts on them through characters $c_1$ and $c_2$. For active $\sigma$, $\operatorname{ad}m_\sigma$ and $\operatorname{ad}x_\sigma$ agree on $\mathfrak h$, so $\sigma(\mu^\sharp)(e^s)$ acts on $\mathfrak h$ as $\operatorname{Ad}(\exp sx_\sigma)$, and for inactive $\sigma$ it acts trivially. Let $Q'\subset\tilde H$ be the subgroup generated by the $\exp(sx_\sigma)$. The images of the $\sigma(\mu^\sharp)$ generate $\MT_0(\C)$ as a group. They generate a closed connected subgroup \cite[Prop.~I.2.2]{Bor91}, which contains these images, hence $\MT_0$ (\emph{Notation}). So for $Y\in\mathfrak p$ and $t\in\C$, $\exp(tY)$ is a product of elements of the images of the $\sigma(\mu^\sharp)$, and it acts on $\mathfrak h$ as $\operatorname{Ad}(\exp t\pi_{\mathfrak h}(Y))$; as $Z$ is the kernel of $\operatorname{Ad}$ on $\tilde H$, $\exp(t\pi_{\mathfrak h}(Y))=q_t\zeta_t$ with $q_t\in Q'$ and $\zeta_t\in Z$. A map $u$ that commutes with the $x_\sigma$ commutes with $Q'$, so $\exp(-t\pi_{\mathfrak h}(Y))\,u\exp(t\pi_{\mathfrak h}(Y))=c_1(\zeta_t)c_2(\zeta_t)^{-1}u$; the left side is continuous in $t$, the right side takes finitely many values, and they agree at $t=0$, so $u$ commutes with $\exp(t\pi_{\mathfrak h}(Y))$ for all $t$, hence with $\pi_{\mathfrak h}(Y)$. Likewise a subspace stable under the $x_\sigma$ is stable under $Q'Z$, which contains every $\exp(t\pi_{\mathfrak h}(Y))$. In the definition of $\mathfrak n_{\alpha\alpha}$ the shifts cancel, and if $s_\alpha(\sigma)$ does not depend on $\alpha$, $\mathfrak n$ is the commutant of the $x_\sigma$ on $A$.

\labelcref{it:match-K} The Zariski closure of $\tilde K$ is an algebraic subgroup of $\tilde H$ whose Lie algebra contains $\mathfrak k_{\mathfrak h}$, hence $\mathfrak h$, so it is $\tilde H$. For $h\in\tilde K$, $\operatorname{Ad}(h)$ preserves $\langle\,,\rangle$ on $\End(T_i)$, so $h^*h$ commutes with $\End(T_i)$ and is a positive scalar, which is $1$ as $\det h=1$; as the summands $A_\alpha\otimes U_\alpha$ are orthogonal with product forms and $h$ acts on them as $h\otimes1$, $h$ is unitary on $A_\alpha$. Likewise on the conjugate side.

\labelcref{it:match-small} In the first case $\mathfrak n=\End_{\mathfrak q}(A_\alpha)$ is ${}^*$-stable. If $\mathfrak n=\C$, every $C\in\End(A_\alpha)$ commutes with $\mathfrak n$ and $h\mathfrak nh^{-1}$, against \cref{lem:match-local}\labelcref{it:match-lrigid}. If $\mathfrak n\cong\C\times\C$, its idempotent $e\ne0,1$ is self-adjoint, as $\mathfrak n$ is ${}^*$-stable and commutative. By \cref{lem:tg-t-involutions}, for $H=\tilde H$ and $K=\tilde K$ (\labelcref{it:match-K}), as $\dim A_\alpha\ge3$, for every $h\in\tilde H$ a nonscalar $C$ commutes with $e$ and $heh^{-1}$, hence with $\mathfrak n$ and $h\mathfrak nh^{-1}$, against \cref{lem:match-local}\labelcref{it:match-lrigid}. In the second case, by \cref{lem:match-local}\labelcref{it:match-lrigid} there is $0\ne n\in\mathfrak n_{\beta\alpha}$; then $n^*n\in\mathfrak n_{\alpha\alpha}=\C$ is not $0$, as $\Tr(n^*n)>0$, so $n$ is bijective. For $n'\in\mathfrak n_{\beta\alpha}$, $m\in\mathfrak n_{\alpha\beta}$ and $y\in\mathfrak n_{\beta\beta}$, the elements $n^{-1}n'=(n^*n)^{-1}n^*n'$, $mn$ and $n^{-1}yn$ lie in $\mathfrak n_{\alpha\alpha}=\C$; so $\mathfrak n=\C p_\alpha+\C p_\beta+\C n+\C n^{-1}$. Given $h$, let $c\in\End(A_\alpha)$ be a nonscalar element commuting with $n^{-1}hnh^{-1}$, where $h$ acts on $A_\beta$ on the left and on $A_\alpha$ on the right. Then $C=c\oplus ncn^{-1}$ commutes with $\mathfrak n$ and with $h\mathfrak nh^{-1}$, against \cref{lem:match-local}\labelcref{it:match-lrigid}.

\labelcref{it:match-transpose} As $\dim A_{\alpha^\delta}=\dim A_\alpha$, $\kappa=1$. The properties of $T$ follow from those of $a$, and $\Tr a(y)=\Tr y$ is \eqref{eq:match-local} with $r=1$, $h=1$, $n=y$ and $n'=1$. Let $g=\iota h\iota^{-1}$, which is the inverse of the transpose of $h$. Conjugating by $\iota$ and transposing, $\Tr\omega_h(a x;a y)$ on $A_{\alpha^\delta}$ becomes the trace of the transpose of $\omega_g(\iota a(x)\iota^{-1};\iota a(y)\iota^{-1})$, which is
\[
hT(y_r)h^{-1}T(x_r)\cdots hT(y_1)h^{-1}T(x_1);
\]
so \eqref{eq:match-local} with $r=1,2$ gives the two identities.
\end{proof}

\begin{lemma}\label{lem:match-A}
In the local situation, $\mathfrak h$ is not of type $\mathrm A_{n-1}$.
\end{lemma}

\begin{proof}
Suppose that $\mathfrak h$ is of type $\mathrm A_{n-1}$, so that $\tilde H=\SL(W)$ for the standard module $W$, of dimension $n$, and let $\partial_k$ be as in \cref{lem:ext-adjoint}. By \cref{lem:weight-A}, for active $\sigma$, $x_\sigma=P-k/n$ with $P$ an idempotent of rank $k$, and $x_\sigma$ lies at an end node exactly when $k\in\{1,n-1\}$; and the class of $\varpi_k$ in $P/Q\cong\Z/n\Z$ is $k$. So if some $x_\sigma$ lies at an internal node, then $n\ge4$, $\mathcal T\cup\mathcal T'\subset\mathcal A(x_\sigma)=\{W,W^*\}$, $W^\delta=W^*$ and $W^{*\delta}=W$, and if $W,W^*\in\mathcal T$ then $2\equiv-2\pmod n$, so $n=4$; otherwise every $\mathcal A(x_\sigma)$ is the set of the $\Lambda^kW$, and $(\Lambda^kW)^\delta=\Lambda^{k+d}W$ with $d\not\equiv0\pmod n$ fixed, the exponent taken modulo $n$.

\emph{Case 1: some $x_\sigma$ lies at an internal node.} Let $\alpha\in\mathcal T$, $E=A_\alpha$, which is $W$ or $W^*$, and $N=\mathfrak n_{\alpha\alpha}=\End_{\mathfrak q}(E)$ (\cref{lem:match-tools}\labelcref{it:match-q}), a ${}^*$-stable, hence semisimple, algebra. As $A_{\alpha^\delta}\cong E^*$, \cref{lem:match-tools}\labelcref{it:match-transpose} applies; let $T$ be as there, and write $y^\circ=y-\Tr(y)/n$.

(i) \emph{If $N\ne\C$, there is $t=\pm1$ with $T(y)=ty+(1-t)\Tr(y)/n$ for $y\in N$.} As $T$ preserves traces, the first identity of \cref{lem:match-tools}\labelcref{it:match-transpose} gives $\Tr(x^\circ hy^\circ h^{-1})=\Tr(T(x)^\circ hT(y)^\circ h^{-1})$ for $h\in\SL(E)$. The trace form is nondegenerate on $\mathfrak{sl}(E)$, and by Burnside's theorem the operators $\operatorname{Ad}(h)$ span $\End(\mathfrak{sl}(E))$, $\mathfrak{sl}(E)$ being irreducible; so $x^\circ\otimes y^\circ=T(x)^\circ\otimes T(y)^\circ$ in $\mathfrak{sl}(E)\otimes\mathfrak{sl}(E)$. Taking $x=y$ with $x^\circ\ne0$ gives $T(x)^\circ=tx^\circ$ with $t^2=1$, and then $T(y)^\circ=ty^\circ$ for all $y$.

(ii) \emph{If $t=1$, $N$ is $\C$ or $\C\times\C$.} Then $T$ is the identity, so $N$ is commutative. Suppose it has three orthogonal nonzero idempotents $e_1,e_2,e_3$, and let $E=E_1\oplus E_2\oplus E_3\oplus E_4$ be the corresponding decomposition. Choose $0\ne w_i\in E_i$ for $i\le3$ and a complement $E''$ of $E'=\C w_1+\C w_2+\C w_3$ that is the sum of its intersections with the $E_i$, and let $h=c(H\oplus1_{E''})$, where $H$ has the matrix $\left(\begin{smallmatrix}1&1&0\\0&1&1\\1&0&1\end{smallmatrix}\right)$ in the basis $(w_i)$ and $c^n=1/2=1/\det H$. As $H^{-1}=\frac12\left(\begin{smallmatrix}1&-1&1\\1&1&-1\\-1&1&1\end{smallmatrix}\right)$, $\Tr(e_1he_1h^{-1}e_2he_3h^{-1})=H_{11}(H^{-1})_{12}H_{23}(H^{-1})_{31}=\frac14$, while $\Tr(e_1he_3h^{-1}e_2he_1h^{-1})=H_{13}(H^{-1})_{32}H_{21}(H^{-1})_{11}=0$, the part on $E''$ vanishing in both; this contradicts the second identity of \cref{lem:match-tools}\labelcref{it:match-transpose}.

(iii) \emph{If $t=-1$, $N$ is $\C\times\C$.} For an idempotent $e\ne0,1$ of rank $r$, $T(e)=2r/n-e$ is an idempotent, so $(4r^2/n^2-2r/n)+(2-4r/n)e=0$ and $r=n/2$. If $N$ had three orthogonal nonzero idempotents $e_1,e_2,e_3$, then $e_1$ and $e_1+e_2$ would have different ranks; so $N$ is $\C\times\C$ or $\mathrm M_2(\C)$. Suppose $N\cong\mathrm M_2(\C)$, so that $E=\C^2\otimes R$ with $N=\End(\C^2)\otimes1$, $\dim R=n/2\ge2$. Then $T(y_2\otimes1)=(\tr y_2-y_2)\otimes1$, so for a nonzero alternating form $\varepsilon$ on $\C^2$ and a nondegenerate symmetric form $\beta_0$ on $R$, $\Omega=\varepsilon\otimes\beta_0$ satisfies $\Omega(T(y)u,v)=\Omega(u,yv)$ for $y\in N$, and the bilinear forms $G$ on $E$ with $G(T(y)u,v)=G(u,yv)$ for all $y\in N$ are the $\Omega(\cdot,Dv)$ with $D\in\End_N(E)=1\otimes\End(R)$, that is, the $\varepsilon\otimes\beta$ with $\beta$ a bilinear form on $R$. Let $h\in\tilde K$, which acts unitarily by \cref{lem:match-tools}\labelcref{it:match-K}. By \eqref{eq:match-local} for all $r$, the representations $x\mapsto x$, $y\mapsto hyh^{-1}$ on $E$ and $x\mapsto a(x)$, $y\mapsto ha(y)h^{-1}$ on $A_{\alpha^\delta}$ of the free product of two copies of $N$ have the same trace, and their images are ${}^*$-stable, as $h$ is unitary, hence semisimple; so the two representations are isomorphic (\cref{lem:trace-iso}). Composing an isomorphism with $\iota$ gives a nondegenerate bilinear form $F$ on $E$ with $F(T(y)u,v)=F(u,yv)$ and $F(hT(y)h^{-1}u,v)=F(u,hyh^{-1}v)$; so $F$ and $F(h\cdot,h\cdot)$ are of the form $\varepsilon\otimes\beta$, with $\beta$ nondegenerate for $F$. Now let $u_1,u_2$ be a basis of $\C^2$ with $\varepsilon(u_1,u_2)=1$, let $U,V\in\End(R)$, and let $h_0(u_1\otimes r)=u_1\otimes r+u_2\otimes Ur$ and $h_0(u_2\otimes r)=u_1\otimes Vr+u_2\otimes r$. If $(\varepsilon\otimes\beta)(h_0\cdot,h_0\cdot)$ is of the form $\varepsilon\otimes\beta'$, the components on $u_1\otimes R$ and $u_2\otimes R$ and the two mixed components give $\beta(r,Us)=\beta(Ur,s)$, $\beta(Vr,s)=\beta(r,Vs)$ and $\beta(Ur,Vs)=\beta(Vr,Us)$. Take $U$ diagonal with distinct entries $u_i$ in a basis $(r_i)$, and $V$ with all entries $V_{ij}\ne0$ and $1-UV$ invertible. The first relation makes $\beta$ diagonal, the second gives $V_{ji}\beta_{jj}=\beta_{ii}V_{ij}$, and then the third gives $(u_i-u_j)\beta_{ii}V_{ij}=0$, so $\beta=0$. So for $h$ in the nonempty Zariski-open subset of $\SL(E)$ where no nonzero $\beta$ has this property, which contains a multiple of $h_0$, no $F$ exists; but this subset meets the Zariski-dense $\tilde K$. So $N\not\cong\mathrm M_2(\C)$.

(iv) \emph{Conclusion of Case 1.} By (i)--(iii), $N$ is $\C$ or $\C\times\C$. If $\mathcal T=\{\alpha\}$, this is excluded by \cref{lem:match-tools}\labelcref{it:match-small}, as $n\ge4$. Otherwise $n=4$ and $\mathcal T=\{W,W^*\}$; by \cref{lem:match-tools}\labelcref{it:match-small}, $N=\mathfrak n_{WW}$ is not $\C$, so $N=\C e_1+\C e_2$ with $W=U_1\oplus U_2$, $U_k=e_kW$ irreducible and inequivalent under $\mathfrak q$, and $\mathfrak n_{W^*W^*}=\End_{\mathfrak q}(W^*)$ is spanned by the transposes $e_1^\vee,e_2^\vee$. Regard $n\in\mathfrak n_{W^*W}$ as the bilinear form $b(w,w')=(nw)(w')$. By \cref{lem:match-local}\labelcref{it:match-compress} with $\alpha=W$, $\beta=W^*$, $a(n)$ lies in $\Hom(W^*,W)\cong S^2W\oplus\Lambda^2W$, while $n\in\Hom(W,W^*)\cong S^2W^*\oplus\Lambda^2W^*$, and $S^2W^*$ is isomorphic to neither $S^2W$ nor $\Lambda^2W$; so by the norm identity $b$ is alternating. The blocks $e_j^\vee ne_k\in\mathfrak n_{W^*W}$ are forms supported on $U_k\times U_j$, so those with $j\ne k$ vanish, and $e_k^\vee ne_k$ is an alternating form on $U_k$, nondegenerate if nonzero, as $n^*n\in e_kNe_k=\C e_k$. By the connectivity in \cref{lem:match-local}\labelcref{it:match-lrigid}, some $U_k$ carries such a form, so $\dim U_1=\dim U_2=2$, $\mathfrak n_{W^*W}$ consists of the forms $c_1\beta_1+c_2\beta_2$ with $\beta_k$ fixed nondegenerate alternating forms on $U_k$ (absent if $e_k^\vee\mathfrak n e_k=0$), and $\mathfrak n_{WW^*}$ is spanned by the inverses of the $\beta_k$ on $U_k^*\to U_k$. Let $\mathfrak s=\mathfrak{sl}(U_1)\oplus\mathfrak{sl}(U_2)=\mathfrak{sp}(\beta_1)\oplus\mathfrak{sp}(\beta_2)$. For $X\in\mathfrak s$, $C=X\oplus(-X^\vee)$ commutes with $\mathfrak n$. Under the isomorphism of $\mathfrak{sl}(W)$ with $\mathfrak{so}(\Lambda^2W)$, for the form $(\,,)\colon\Lambda^2W\times\Lambda^2W\to\Lambda^4W\cong\C$, $\mathfrak s$ kills the nondegenerate plane $\Pi=\Lambda^2U_1\oplus\Lambda^2U_2$, and as $\dim\mathfrak s=6=\dim\mathfrak{so}(\Pi^\perp)$, $\mathfrak s$ is the set of $X$ with $X\Pi=0$. Given $h\in\SL(W)$, $(\Pi+h\Pi)^\perp$ has dimension at least $2$, and for independent $u,v$ in it, $X=u\wedge v$, $w\mapsto(v,w)u-(u,w)v$, is a nonzero element of $\mathfrak s\cap\operatorname{Ad}(h)\mathfrak s$. Then $C=X\oplus(-X^\vee)$, not a scalar, commutes with $\mathfrak n$ and $h\mathfrak nh^{-1}$, against \cref{lem:match-local}\labelcref{it:match-lrigid}.

\emph{Case 2: every $x_\sigma$ lies at an end node.} By \cref{lem:weight-A}, $x_\sigma=\epsilon_\sigma(P_\sigma-1/n)$ for active $\sigma$, with $\epsilon_\sigma=\pm1$ and $P_\sigma$ an idempotent of rank one, and on $\Lambda^kW$, $x_\sigma+s_\alpha(\sigma)=\epsilon_\sigma\partial_k(P_\sigma)+c_\sigma$ with $c_\sigma$ independent of $k$. Let $\mathcal K$ be the set of $k$ with $\Lambda^kW\in\mathcal T$, $\partial_A=\bigoplus_{k\in\mathcal K}\partial_k$, and $\mathfrak q_1\subset\mathfrak{gl}(W)$ the Lie algebra generated by the $P_\sigma$, which lies in $\mathfrak q+\C$. Then $\mathfrak n=\End_{\mathfrak q_1}(A)$, with $\mathfrak q_1$ acting through $\partial_A$; by \cref{lem:match-tools}\labelcref{it:match-q}, $\mathfrak n_{kk}=\End_{\mathfrak q}(\Lambda^kW)$, and the subspaces of $W$ stable under $\mathfrak q_1$ are those stable under $\mathfrak q$, and $W$ is a semisimple $\mathfrak q_1$-module, as $\mathfrak q$, the image of the reductive $\mathfrak p$, is reductive, and its center, the image of that of $\mathfrak p$, consists of semisimple elements of $\mathfrak h$.

(i) \emph{$W$ is reducible under $\mathfrak q$.} Otherwise $\mathfrak q_1$ acts irreducibly on $W$ and contains $P_\sigma$, so $\mathfrak q_1=\mathfrak{gl}(W)$ by \cref{lem:gl-gen}\labelcref{it:gl-gen-gl}; then $\mathfrak n=\bigoplus_k\C p_k$, as the $\Lambda^kW$ are irreducible and pairwise inequivalent, and every $C=\bigoplus_kC_k$ commutes with $\mathfrak n=h\mathfrak nh^{-1}$, against \cref{lem:match-local}\labelcref{it:match-lrigid}.

(ii) \emph{For $k\in\mathcal K$, $(\Lambda^kW)^\delta=\Lambda^{n-k}W$, $k\ne n/2$, and there is $t=\pm1$ with $a(\partial_k(X))=t\partial_{n-k}(X)$ for trace-free $X\in\End_{\mathfrak q}(W)$, $a$ as in \cref{lem:match-local}\labelcref{it:match-compress} with $\alpha=\beta=\Lambda^kW$.} Let $\mathcal N\ne0$ be the space of trace-free elements of $\End_{\mathfrak q}(W)$, and $l=k+d$. For $X\in\mathcal N$, $\partial_k(X)\in\mathfrak n_{kk}$ lies in the adjoint isotypic part of $\End(\Lambda^kW)$. By \cref{lem:ext-adjoint}, the adjoint representation occurs once in $\End(\Lambda^lW)$, as $\partial_l(\mathfrak{sl}(W))$; so by the norm identity and $\Tr a(\partial_kX)=0$, $a(\partial_k(X))=\partial_l(LX)$ with $L\colon\mathcal N\to\mathfrak{sl}(W)$ linear. By \cref{lem:ext-adjoint}, $\Tr(\partial_k(X)\partial_k(Y))=\binom{n-2}{k-1}\Tr(XY)$; so \eqref{eq:match-local} with $r=1$ and Burnside's theorem, as in Case~1, give $L=t$ with $t^2=\binom{n-2}{k-1}/\kappa\binom{n-2}{l-1}$. For an idempotent $P\in\End_{\mathfrak q}(W)$ of rank $r$, $0<r<n$, the eigenvalues of $\partial_k(P-r/n)$ are the numbers $j-kr/n$ for $j$ in an interval of length at least $1$, and those of $\partial_l(P-r/n)$ are of the same form; as $a$ preserves eigenvalues, $t=\pm1$. Then $\binom{n-2}{k-1}\binom nl=\binom{n-2}{l-1}\binom nk$, that is, $k(n-k)=l(n-l)$, and as $l\ne k$, $l=n-k\ne k$ and $\kappa=1$.

(iii) \emph{$W$ is not the sum of three nonzero $\mathfrak q$-stable subspaces.} Suppose $W=W_1\oplus W_2\oplus W_3\oplus W_4$ with $\mathfrak q$-stable $W_i\ne0$ for $i\le3$, with projections $P_i$. Fix $k\in\mathcal K$. The pairing $\Lambda^kW\times\Lambda^{n-k}W\to\Lambda^nW$ gives an isomorphism $\iota\colon\Lambda^{n-k}W\to(\Lambda^kW)^*$ under which $\partial_{n-k}(X)$ becomes $-\partial_k(X)^\vee$ for $X\in\mathfrak{sl}(W)$; so with $T$ as in \cref{lem:match-tools}\labelcref{it:match-transpose}, $T(\partial_k(X))=-t\partial_k(X)$ for $X\in\mathcal N$. For letters $x_1,y_1,x_2,y_2$ in the space $\C+\sum_i\C\partial_k(P_i)$ of commuting operators let $\Delta$ be $\Tr(x_1hy_1h^{-1}x_2hy_2h^{-1})-\Tr(x_1hy_2h^{-1}x_2hy_1h^{-1})$. It vanishes if one letter is $1$, by cyclicity and commutativity, and if all letters lie in $\partial_k(\mathcal N)$, by \cref{lem:match-tools}\labelcref{it:match-transpose}, as $(-t)^4=1$; so it vanishes for all such letters. Choose $w_i\in W_i$, $E'$, $E''$ and $h=c(H\oplus1_{E''})$ as in Case~1~(ii), with $W$ and the $W_i$ in place of $E$ and the $E_i$. In $\Lambda^kW=\bigoplus_j\Lambda^jE'\otimes\Lambda^{k-j}E''$, each $\partial_k(P_i)$ is a sum of a term on each factor, and by the same remark only the terms on $\Lambda^jE'$ contribute to $\Delta$ for $x_1=y_1=\partial_k(P_1)$, $x_2=\partial_k(P_2)$, $y_2=\partial_k(P_3)$. For $j=0$ and $j=3$ these letters are scalars; for $j=1$ the contribution is $\frac14\dim\Lambda^{k-1}E''$, by Case~1~(ii); and for $j=2$, under $\Lambda^2E'\cong E'^*\otimes\Lambda^3E'$ the letters become $1-E_{ii}^\vee$ and $h$ becomes a multiple of $H^{-\vee}$, and after transposing the contribution is $-\frac14\dim\Lambda^{k-2}E''$. So $\Delta=\frac14\bigl(\binom{n-3}{k-1}-\binom{n-3}{k-2}\bigr)$, which is not $0$ as $k\ne n/2$, a contradiction.

(iv) \emph{Conclusion.} By (i)--(iii), $W=U\oplus V$ with $U,V$ irreducible under $\mathfrak q$. They are inequivalent: otherwise every element of $\mathfrak q_1\subset\mathfrak q+\C$ would be $y\otimes1$ on $W\cong U\otimes\C^2$, of even rank. Each $P_\sigma$ preserves $U$ and $V$ and, having rank one, is $(p_\sigma,0)$ or $(0,p_\sigma)$; so $\mathfrak q_1=\mathfrak q_U\oplus\mathfrak q_V$ with $\mathfrak q_U\subset\mathfrak{gl}(U)$ generated by the $p_\sigma$ of the first kind, acting irreducibly on $U$, and likewise $\mathfrak q_V$. Let $a=\dim U\le b=\dim V$. By \cref{lem:gl-gen}\labelcref{it:gl-gen-gl}, $\mathfrak q_V=\mathfrak{gl}(V)$ and, if $a\ge2$, $\mathfrak q_U=\mathfrak{gl}(U)$; so $\mathfrak s=\mathfrak{sl}(U)\oplus\mathfrak{sl}(V)\subset\mathfrak q_1$. If $n\ge4$, \cref{lem:sl-pair} gives, for every $h\in\SL(W)$, a nonzero $X\in\mathfrak s\cap\operatorname{Ad}(h)\mathfrak s$, which is trace-free and lies in $\mathfrak q_1\cap\operatorname{Ad}(h)\mathfrak q_1$; then $C=\partial_A(X)$, not a scalar, commutes with $\mathfrak n$ and $h\mathfrak nh^{-1}$, against \cref{lem:match-local}\labelcref{it:match-lrigid}. Finally, if $n=3$, then $a=1$ and $\mathcal T$ has one element, as $k+d\equiv-k$ for $k\in\mathcal K$, and $\mathfrak n\cong\C\times\C$, as $W=U\oplus V$ and $\Lambda^2W=\Lambda^2V\oplus U\otimes V$, against \cref{lem:match-tools}\labelcref{it:match-small}.
\end{proof}

\emph{Type $\mathrm D_l$, $l\ge4$.} Until the end of the proof of \cref{lem:match-dk} we suppose that $\mathfrak h$ is of type $\mathrm D_l$ with $l\ge4$; as shown before \cref{lem:match-tools}, the active $x_\sigma$ lie at one outer node $s$, the vector node if $l\ge5$. We identify $\mathfrak h$ with $\mathfrak{so}(V_0)$ for $V_0=V(\varpi_s)$, with an invariant nondegenerate symmetric form $q$, so that $V_0$ is the vector module and $s$ the vector node; for $l=4$ this is possible: by \cite[\S2.4]{Bae02}, automorphisms of the simply connected group of type $\mathrm D_4$ permute its vector module and its two half-spin modules in any way. Then $\mathcal T,\mathcal T'\subset\mathcal A(x_\sigma)$ are sets of half-spin modules (\cref{lem:match-types}), and for $\alpha\in\mathcal T$ the module $\alpha^\delta$, which is not $\alpha$, is the other one. We use the set-up before \cref{lem:clifford} for $\mathcal Q=V_0$, with the form $q$, $k=\C$ and $n=2l$. By \cref{lem:clifford}\labelcref{it:cl-alg,it:cl-spin}, $\mathrm{Cl}\to\End(S)$ is an isomorphism, $\mathrm{Cl}^0$ preserves $S_+$ and $S_-$ and $\mathrm{Cl}^1$ exchanges them, $j$ makes $S_\pm$ the two half-spin modules, with the weights $\frac12(\pm1,\dots,\pm1)$ for the $H_i$, and $\tilde H$ acts on $S$ through $\mathrm{Cl}^0$, with $hwh^{-1}=\bar hw$ for $w\in V_0$, $\bar h$ the image of $h$ in $\operatorname{SO}(V_0)$. Each active $x_\sigma$ lies at the vector node, so it is conjugate to $H_1$, as in the proof of \cref{lem:spin-coweight}, and has the eigenvalues $\pm\frac12$ on $S_\pm$ and $b_\alpha(\sigma)=-\frac12$ for both half-spin modules; by \cref{lem:match-tools}\labelcref{it:match-q}, $\mathfrak n=\End_{\mathfrak q}(A)$ and $\mathfrak n'=\End_{\mathfrak q}(A')$, and $\kappa=1$ in \cref{lem:match-local}\labelcref{it:match-compress}. We write $S_\eta$, $\eta=\pm1$, for $S_+$ and $S_-$, so that $\alpha^\delta=S_{-\eta}$ for $\alpha=S_\eta$, with $\Omega$ and $p_\eta$ as in \cref{lem:clifford}\labelcref{it:cl-alg}, and we take $S$ as the model of both $A$ and $A'$, so that $h\in\tilde H$ acts on both sides by the same element of $\mathrm{Cl}^0$.

\emph{Cells.} \Cref{lem:spin-cells}\labelcref{it:sc-cells} applies to $\mathcal Q=V_0$, $\mathfrak l=\mathfrak q$ and the set $\mathcal X$ of the active $x_\sigma$, which are of the form $u\wedge w$ with $u,w$ isotropic and $q(u,w)=1$, being conjugate to $H_1$: the module $V_0$ is semisimple under $\mathfrak q$, as noted before \cref{lem:match-support}, and the other two hypotheses are \cref{lem:match-tools}\labelcref{it:match-q}, as $V_0$ is irreducible under $\mathfrak h$. We use the cells $\mathcal V_1,\mathcal V_2,\dots$ of $\mathfrak q$ it gives, which are real cells, unitary cells $X_t\oplus X_t^*$, with $X'_t$ identified with $X_t^*$ by $q$, or fixed lines, and the decomposition $\mathfrak q=\bigoplus_t\mathfrak q_t$, the $\mathfrak q_t$ being the $\mathfrak l_t$ there; and the commutant $\mathcal C$ of $j(\mathfrak q)$ in $\mathrm{Cl}$, with $\mathcal C^0=\mathcal C\cap\mathrm{Cl}^0$, $m_t$, $J_t$ and the $\upsilon_{t,a}$ as in \cref{lem:cell-commutant}. Then $\mathfrak n=\End_{\mathfrak q}(A)$ is $\mathcal C$ if $\mathcal T=\{S_+,S_-\}$, and $\mathcal C^0p_\eta$ if $\mathcal T=\{S_\eta\}$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:match-dk-grade}
Let $\alpha=S_\eta$ and $\beta=S_{\eta'}$ lie in $\mathcal T$, with $p_\beta M_ip_\alpha\ne0$ if $\alpha\ne\beta$, and let $p$, $p'$ and $a$ be as in \cref{lem:match-local}\labelcref{it:match-compress}, so that $a(p_\zeta)=p_{-\zeta}$ for $\zeta\in\{\eta,\eta'\}$. Let $\zeta,\zeta'\in\{\eta,\eta'\}$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:match-dk-middle} No element of $p_{\zeta'}\mathfrak np_\zeta$ or of $a(p_{\zeta'}\mathfrak np_\zeta)$ has a nonzero middle component.
\item\label{it:match-dk-scalar} For each $k\ne l$ there is $z\in\C^\times$ with $a(xp_\zeta)=z\,xp_{-\zeta}$ for all $x\in\Lambda^k$ with $xp_\zeta\in p_{\zeta'}\mathfrak np_\zeta$.
\item\label{it:match-dk-implement} For $h\in\tilde K$ there is an invertible linear map $y\colon pS\to p'S$ with $yn=a(n)y$ and $y\,hnh^{-1}=h\,a(n)h^{-1}y$ for $n\in p\mathfrak np$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:match-dk-middle,it:match-dk-scalar} Let $n\in p_{\zeta'}\mathfrak np_\zeta$ and $m\in p_\zeta\mathfrak np_{\zeta'}$, with components $x_kp_\zeta$, $x_l$ and $y_kp_{\zeta'}$, $y_l$ as in \eqref{eq:match-dk-sector}, and let $x'_kp_{-\zeta}$, $x'_l$ and $y'_kp_{-\zeta'}$, $y'_l$ be those of $a(n)\in\Hom(S_{-\zeta},S_{-\zeta'})$ and $a(m)$. For $h\in\tilde H$, $x\in\Lambda^k$ and $y\in\Lambda^{k'}$ with $k,k'<l$, we have $xp_\zeta\,h\,yp_{\zeta'}h^{-1}=x\,hyh^{-1}p_{\zeta'}$, as $h$ commutes with $\Omega$ and $p_\zeta y=yp_{\zeta'}$; its trace is $2^{l-1}(x\,hyh^{-1})_0$ by \cref{lem:clifford}\labelcref{it:cl-trace}, as $x\,hyh^{-1}$ has no component in degree $2l$, and this is $0$ if $k\ne k'$, by the orthogonality there. Likewise a product of a component and a middle component has trace $0$, as $(xw)_0=(xw\Omega)_0=0$ for $x\in\Lambda^k$, $k<l$, and $w\in\Lambda^l$. So \eqref{eq:match-local} with $r=1$ and $\kappa=1$ reads, for $h\in\tilde H$,
\[
2^{l-1}\textstyle\sum_{k<l}(x_k\,hy_kh^{-1})_0+\Tr(x_l\,hy_lh^{-1})=2^{l-1}\sum_{k<l}(x'_k\,hy'_kh^{-1})_0+\Tr(x'_l\,hy'_lh^{-1}),
\]
where the middle terms are matrix coefficients of $\Lambda^l_{\zeta'}$ on the left and of $\Lambda^l_{-\zeta'}$ on the right. By Burnside's theorem the operators $\operatorname{Ad}(h)$ span the product of the endomorphism algebras of the pairwise inequivalent irreducible modules $\Lambda^k$, $k<l$, and $\Lambda^l_\pm$ (\cref{lem:clifford}\labelcref{it:cl-irr}). As $(x,y)\mapsto(xy)_0$ is nondegenerate on each $\Lambda^k$ (\cref{lem:clifford}\labelcref{it:cl-trace}), this gives $x_k\otimes y_k=x'_k\otimes y'_k$ in $\Lambda^k\otimes\Lambda^k$ for $k<l$, and $\Tr(x_l\,hy_lh^{-1})=\Tr(x'_l\,hy'_lh^{-1})=0$ for all $h$. As $\tilde K$ is Zariski dense and acts unitarily (\cref{lem:match-tools}\labelcref{it:match-K}), the components of $n$ are its isotypic components under $\operatorname{Ad}(\tilde K)$, and the adjoint, which is antilinear and commutes with $\operatorname{Ad}(h)$ for $h\in\tilde K$, maps them to isotypic components of $n^*\in p_\zeta\mathfrak np_{\zeta'}$, of the complex conjugate, that is the dual, types; as the $\Lambda^k$ are self-dual, it maps $x_kp_\zeta$ to the component of $n^*$ in degree $k$, and $x_l$ to its middle component. Likewise on the conjugate side, where $a(n^*)=a(n)^*$. With $m=n^*$ and $h=1$ we get $\Tr(x_lx_l^*)=\Tr(x'_lx'^*_l)=0$, so $x_l=x'_l=0$, which is \labelcref{it:match-dk-middle}. Now fix $k<l$. If $x_k=0$ for every $n$, then $m=n^*$ gives $x'_k\otimes y'_k=0$ with $y'_kp_{-\zeta'}=(x'_kp_{-\zeta})^*$, so $x'_k=0$ for every $n$. Otherwise fix $n_0$ with $x_{0,k}\ne0$; with $m=n_0^*$, $x_{0,k}\otimes y_{0,k}=x'_{0,k}\otimes y'_{0,k}\ne0$ gives $x'_{0,k}=zx_{0,k}$ and $y'_{0,k}=z^{-1}y_{0,k}$ for some $z\in\C^\times$, and then, for every $n$, $x_k\otimes y_{0,k}=x'_k\otimes z^{-1}y_{0,k}$ gives $x'_k=zx_k$. So with these $z=z_k$, and $z_k=1$ in the first case, $a(n)=\sum_{k<l}z_kx_kp_{-\zeta}$ for every $n$, which is \labelcref{it:match-dk-scalar} for $k<l$. For $k>l$ and $x\in\Lambda^k$, $xp_\zeta=\zeta(x\Omega)p_\zeta$ with $x\Omega\in\Lambda^{2l-k}$, and $(x\Omega)p_{-\zeta}=-\zeta xp_{-\zeta}$, so $a(xp_\zeta)=-z_{2l-k}xp_{-\zeta}$.

\labelcref{it:match-dk-implement} By \eqref{eq:match-local} for all $r$, with $\kappa=1$, the representations $x\mapsto x$, $y\mapsto hyh^{-1}$ on $pS$ and $x\mapsto a(x)$, $y\mapsto h\,a(y)h^{-1}$ on $p'S$ of the free product of two copies of $p\mathfrak np$ have the same trace, as consecutive letters from one copy multiply and the unit $p$ may be inserted. As $h$ acts unitarily (\cref{lem:match-tools}\labelcref{it:match-K}) and $a$ commutes with the adjoints, their images are ${}^*$-stable, hence semisimple, and \cref{lem:trace-iso} gives $y$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:match-dk}
In the local situation, $\mathfrak h$ is not of type $\mathrm D_l$ with $l\ge4$.
\end{lemma}

\begin{proof}
We use the set-up and the notation of \emph{Type $\mathrm D_l$} above. Let $\mathcal V_1,\mathcal V_2,\dots$ be the cells of $\mathfrak q$, $d_t=\dim\mathcal V_t$, and $\Omega_t=\operatorname{vol}(\mathcal V_t)\in\mathcal C$, of degree $d_t$; we call a cell odd or even with $d_t$. For a sum $U$ of cells, $\operatorname{vol}(U)$ is up to sign the product of the $\Omega_t$ with $\mathcal V_t\subset U$, so it lies in $\mathcal C$, and in $\mathcal C^0$ if $\dim U$ is even. In \emph{case~I}, $\mathcal T=\{S_+,S_-\}$ and $\mathfrak n=\mathcal C$; by \cref{lem:match-local}\labelcref{it:match-lrigid}, $p_{S_-}M_ip_{S_+}\ne0$, so \cref{lem:match-dk-grade} applies with $\alpha=S_+$, $\beta=S_-$ and $p=p'=1$; and $p_-\mathcal Cp_+=\mathfrak n_{S_-S_+}\ne0$ by \cref{lem:match-local}\labelcref{it:match-factor}, so $\mathcal C$ contains a homogeneous element of odd degree, and some cell is odd, as the $\mathcal C_t$ of the unitary cells lie in $\mathrm{Cl}^0$. In \emph{case~II}, $\mathcal T=\{S_\eta\}$ and $\mathfrak n=\mathcal C^0p_\eta$, and \cref{lem:match-dk-grade} applies with $\alpha=\beta=S_\eta$, $p=p_\eta$ and $p'=p_{-\eta}$.

\emph{Step 1: elements of degree $l$.} Let $x$ be a product $x_1x_2\cdots$, in the order of the cells, of homogeneous $x_t\in\mathcal C_t$, of total degree $l$, with $x_t\in\{1,\Omega_t\}$ for some $t$. In case~I, and in case~II if $l$ is even, no such $x$ exists. Indeed, in an orthonormal basis adapted to the cells, $\Omega$ is a multiple of $\Omega_1\Omega_2\cdots$, so $x\Omega$ is a multiple of the product of the $x_t\Omega_t$, and $x_t\Omega_t\in\Lambda^{d_t-k}\mathcal V_t$ if $x_t\in\Lambda^k\mathcal V_t$. For a $t$ with $x_t\in\{1,\Omega_t\}$, $d_t-k\ne k$; so $x$ and $x\Omega$ lie in different summands of $\bigotimes_t\Lambda^\bullet\mathcal V_t$, and $xp_\zeta=\frac12(x+\zeta x\Omega)\ne0$ for both $\zeta$. In case~I, $xp_\zeta\in p_{\zeta'}\mathfrak np_\zeta$ with $\zeta'=(-1)^l\zeta$; in case~II with $l$ even, $x\in\mathcal C^0$ and $xp_\eta\in p_\eta\mathfrak np_\eta$. As $xp_\zeta\in\Lambda^l_\zeta$, it is its own middle component, against \cref{lem:match-dk-grade}\labelcref{it:match-dk-middle}. So, in case~I and in case~II with $l$ even, no sum $U$ of cells has dimension $l$ (take $x=\operatorname{vol}(U)$), and no unitary cell $\mathcal V_t\ne V_0$ has dimension $2m_t\ge l$ if $l$ is even (take $x=\upsilon_{t,l/2}$). In case~I with $l$ odd, no unitary cell $\mathcal V_t\ne V_0$ has dimension $2m_t>l$: an odd cell $\mathcal V_{t'}$ lies in $\mathcal V_t^\perp$, so $d_{t'}<l$, and $x=\upsilon_{t,a}\Omega_{t'}$ with $2a=l-d_{t'}<2m_t$ would have degree $l$.

\emph{Step 2: large cells.} Let $U\subset V_0$ be a nondegenerate subspace with $\dim U>l$, and $\mathfrak{so}(U)\subset\mathfrak h$ the subalgebra that kills $U^\perp$. Then $j(\mathfrak{so}(U))$ does not commute with $\mathfrak n$. Otherwise, for $h\in\tilde H$, $\dim(U\cap\bar hU)\ge2\dim U-2l\ge2$, and for independent $u,v\in U\cap\bar hU$, $Y=u\wedge v$ is a nonzero element of $\mathfrak{so}(U)\cap\operatorname{Ad}(h)\mathfrak{so}(U)$; so $C=j(Y)$ on $A$ commutes with $\mathfrak n$ and with $h\mathfrak nh^{-1}$. It preserves $S_+$ and $S_-$, and it is not a scalar, as it is nonzero and trace-free on each $S_\zeta$; this contradicts \cref{lem:match-local}\labelcref{it:match-lrigid}. For a real cell, $\mathfrak{so}(\mathcal V_t)=\mathfrak q_t\subset\mathfrak q$, and $j(\mathfrak q)$ commutes with $\mathcal C$ and with $p_\eta$; so no real cell has dimension greater than $l$. No unitary cell is $V_0$, as otherwise $\mathfrak q=\mathfrak{gl}(X_t)$ has dimension $l^2>\frac12\dim\mathfrak h$, so for $h\in\tilde H$ there is a nonzero $Y\in\mathfrak q\cap\operatorname{Ad}(h)\mathfrak q$, and $C=j(Y)$ on $A$ gives the same contradiction.

So in case~I every cell has dimension less than $l$, by Steps~1 and~2, and as the dimensions add up to $2l$, there are at least three cells. In case~II with $l$ even the same holds. In case~II with $l$ odd, every cell has dimension at most $l$, unless it is a unitary cell $\mathcal V_t\ne V_0$ with $2m_t>l$.

\emph{Case~II with $l$ odd and a unitary cell of dimension greater than $l$.} We show that this does not occur. Suppose that $\mathcal T=\{S_\eta\}$, $l$ is odd and $\mathcal V_t\ne V_0$ is a unitary cell with $2m_t>l$. Write $X=X_t$, $m=m_t$ and $W=\mathcal V_t^\perp$, of dimension $2l-2m$, so that $2\le2l-2m<l$ and $2m\ge l+1$, and let $J\in\mathfrak q_t$ act by $1$ on $X$, by $-1$ on $X^*$ and by $0$ on $W$. The choice of the Witt basis in \emph{Type $\mathrm D_l$} plays no role in what follows, as the model $S$ is unique up to isomorphism of $\mathrm{Cl}$-modules and the argument holds for either $\eta$ (another choice may exchange the names $S_+$ and $S_-$). So we may take $L\cap\mathcal V_t=X$ and $L'\cap\mathcal V_t=X^*$, and the bases with $f_1,\dots,f_m\in X$ and $f_{m+1},\dots,f_l\in W$; then $f_{-1},\dots,f_{-m}\in X^*$ and $f_{-m-1},\dots,f_{-l}\in W$, and $J=\sum_{i\le m}H_i$. So $\hat J=j(J)$ acts on a monomial of $S=\Lambda^\bullet L$ with $k$ factors among $f_1,\dots,f_m$ by $k-\frac m2$, and as $m<l$, each value $k-\frac m2$, $0\le k\le m$, occurs on $S_+$ and on $S_-$.

\emph{The sign.} By \cref{lem:cell-commutant}, $\mathcal C_t=\C[\hat J]$, and $\hat Jp_\eta\in\mathcal C^0p_\eta=\mathfrak n$. The isometry of $V_0$ that exchanges $f_i$ and $f_{-i}$ for $i\le m$ and fixes $W$ conjugates $J$ to $-J$. It induces an automorphism of $\mathrm{Cl}$, which is $\Lambda^\bullet$ of the isometry (\cref{lem:clifford}\labelcref{it:cl-wedge}) and maps $j(Y)$ to $j$ of the conjugate of $Y$; so it maps $\hat J$ to $-\hat J$, and $\upsilon_{t,b}$, a multiple of the image of $J^{\wedge b}$, which spans the invariants of $\GL(X)$ in $\Lambda^bX\otimes\Lambda^bX^*$, to $(-1)^b\upsilon_{t,b}$. By \cref{lem:match-dk-grade}\labelcref{it:match-dk-scalar} with $k=2$, $a(\hat Jp_\eta)=z\hat Jp_{-\eta}$ for some $z\in\C^\times$. As $a$ is an isomorphism of algebras with $a(p_\eta)=p_{-\eta}$, it maps each polynomial in $\hat Jp_\eta$ to the same polynomial in $z\hat Jp_{-\eta}$. So these two elements have the same minimal polynomial, $z\{k-\frac m2:0\le k\le m\}=\{k-\frac m2:0\le k\le m\}$ and $z=\pm1$; and as $\upsilon_{t,b}\in\C[\hat J]$ and the automorphism above maps it to $(-1)^b\upsilon_{t,b}$, $a(\upsilon_{t,b}p_\eta)=z^b\upsilon_{t,b}p_{-\eta}$ for $0\le b\le m$. Let $z_{2l-2m}$ be the scalar of \cref{lem:match-dk-grade}\labelcref{it:match-dk-scalar} for $k=2l-2m$. With $x=\upsilon_{t,l-m}$ it gives $z^{l-m}=z_{2l-2m}$. With $x=\Omega_t\Omega$, a multiple of $\operatorname{vol}(W)$ in $\Lambda^{2l-2m}$, for which $xp_\eta=\eta\Omega_tp_\eta\in\mathfrak n$, it gives $a(\Omega_tp_\eta)=\eta z_{2l-2m}\Omega_t\Omega p_{-\eta}=-z_{2l-2m}\Omega_tp_{-\eta}$; as $\Omega_t=\upsilon_{t,m}$, $z^m=-z_{2l-2m}=-z^{l-m}$ (the elements compared are nonzero by \cref{lem:clifford}\labelcref{it:cl-sector}). As $m-(l-m)=2m-l$ is odd, $z=-1$. Hence $a(e^{c\hat J}p_\eta)=e^{-c\hat J}p_{-\eta}$ for $c\in\C$.

\emph{A test of \eqref{eq:match-local}.} For $h\in\tilde H$ and $s=(s_1,s_2,s_3,s_4)\in\C^4$ let
\[
x(s)=e^{s_1\hat J}h\,e^{s_2\hat J}h^{-1}e^{s_3\hat J}h\,e^{s_4\hat J}h^{-1}\in\mathrm{Cl}^0.
\]
As $h$ commutes with $p_{\pm\eta}$, \eqref{eq:match-local} with $r=2$, $n=(e^{s_1\hat J}p_\eta,e^{s_3\hat J}p_\eta)$, $n'=(e^{s_2\hat J}p_\eta,e^{s_4\hat J}p_\eta)$ and $\kappa=1$ gives
\begin{equation}\label{eq:match-dk-test}
\Tr_{S_\eta}x(s)=\Tr_{S_{-\eta}}x(-s)\qquad(s\in\C^4,\ h\in\tilde H).
\end{equation}
We construct an $h$ for which this fails. Write $\langle f_{\pm i}\rangle$ for $\langle f_i,f_{-i}\rangle$, and $\hat Y=j(Y)$ for $Y\in\mathfrak h$. The subspaces
\begin{gather*}
U_1=\langle f_{\pm1},f_{\pm2},f_{\pm(m+1)}\rangle,\qquad U_j=\langle f_{\pm(j+1)},f_{\pm(m+j)}\rangle\quad(2\le j\le l-m),\\
U_\infty=\langle f_{\pm i}:l-m+2\le i\le m\rangle
\end{gather*}
are nondegenerate, $J$-stable and mutually orthogonal, and their sum is $V_0$, as $l-m+1\le m$; $U_\infty$ has dimension $2m_\infty$ with $m_\infty=2m-l-1$, which is even. Let $J_j$ be $J$ on $U_j$ and $0$ on $U_j^\perp$, and $\hat J_j\in\mathrm{Cl}^0(U_j)$, so that $\hat J=\sum_j\hat J_j$; elements of $\mathrm{Cl}^0(U_j)$ commute with $\mathrm{Cl}(U_k)$ for $k\ne j$. Let $\tilde H_j\subset\tilde H$ be the connected subgroup with Lie algebra $\mathfrak{so}(U_j)$; it acts on $S$ through $\mathrm{Cl}^0(U_j)$, by the products of the $\exp\hat Y$, $Y\in\mathfrak{so}(U_j)$, and maps onto $\operatorname{SO}(U_j)$, acting trivially on $U_j^\perp$. For $2\le j\le l-m$, $\hat J_j=\hat H_{j+1}$; let $h_j\in\tilde H_j$ lie over the isometry of $U_j$ that exchanges $f_{j+1}$ with $f_{m+j}$ and $f_{-j-1}$ with $f_{-m-j}$, which has determinant $1$; then $h_j\hat J_jh_j^{-1}=\hat H_{m+j}$, which commutes with $\hat J_j$. We choose $h_1\in\tilde H_1$ below, and put $h=h_1h_2\cdots h_{l-m}$ and $h_\infty=1$. Then $h\hat J_jh^{-1}=h_j\hat J_jh_j^{-1}$ for every $j$, so $x(s)$ is the product of the commuting elements
\[
x_j(s)=e^{s_1\hat J_j}h_j\,e^{s_2\hat J_j}h_j^{-1}e^{s_3\hat J_j}h_j\,e^{s_4\hat J_j}h_j^{-1}\in\mathrm{Cl}^0(U_j).
\]

For an orthonormal basis of $V_0$ adapted to the $U_j$, in their order, $\Omega=\pm\prod_j\Omega_{U_j}$ with $\Omega_{U_j}=i^{\dim U_j/2}\operatorname{vol}(U_j)$, which has square $1$ and is central in $\mathrm{Cl}^0(U_j)$; and the component in $\Lambda^0$ of a product of elements of the various $\mathrm{Cl}(U_j)$ is the product of their components. So, by \cref{lem:clifford}\labelcref{it:cl-trace},\enlargethispage{\baselineskip}
\[
\Tr_{S_\zeta}x(s)=2^{l-1}\Bigl(\prod_jx_j(s)_0\pm\zeta\prod_j\bigl(x_j(s)\Omega_{U_j}\bigr)_0\Bigr)\qquad(\zeta=\pm1),
\]
with a sign that depends neither on $\zeta$ nor on $s$. By \cref{lem:clifford}\labelcref{it:cl-trace}, applied to $U_j$, the trace of $x_j(s)$ on $S(U_j)=\Lambda^\bullet(L\cap U_j)$ is $2^{\dim U_j/2}x_j(s)_0$, and the difference of its traces on the eigenspaces $S_+(U_j)$ and $S_-(U_j)$ of $\Omega_{U_j}$ for $1$ and $-1$ is $2^{\dim U_j/2}\bigl(x_j(s)\Omega_{U_j}\bigr)_0$.

For $2\le j\le l-m$, $x_j(s)=e^{(s_1+s_3)\hat H_{j+1}+(s_2+s_4)\hat H_{m+j}}$, and $\hat H_{j+1}$ and $\hat H_{m+j}$ act on the monomials $1$, $f_{j+1}$, $f_{m+j}$, $f_{j+1}\wedge f_{m+j}$ of $S(U_j)$ by $-\frac12,\frac12,-\frac12,\frac12$ and by $-\frac12,-\frac12,\frac12,\frac12$; so
\[
x_j(s)_0=\cosh\frac{s_1+s_3}2\cosh\frac{s_2+s_4}2,\qquad\bigl(x_j(s)\Omega_{U_j}\bigr)_0=\pm\sinh\frac{s_1+s_3}2\sinh\frac{s_2+s_4}2.
\]
Also $x_\infty(s)=e^{(s_1+s_2+s_3+s_4)\hat J_\infty}$, and $\hat J_\infty$ acts on the monomials of degree $k$ of $S(U_\infty)$ by $k-\frac{m_\infty}2$; so $x_\infty(s)_0=\cosh^{m_\infty}\frac{s_1+s_2+s_3+s_4}2$ and $(x_\infty(s)\Omega_{U_\infty})_0=\pm\sinh^{m_\infty}\frac{s_1+s_2+s_3+s_4}2$. These are even functions of $s$, as $m_\infty$ is even, and the product of the $(x_j(s)\Omega_{U_j})_0$ with $j\ne1$ is
\[
\pm\Bigl(\sinh\frac{s_1+s_3}2\sinh\frac{s_2+s_4}2\Bigr)^{l-m-1}\sinh^{m_\infty}\frac{s_1+s_2+s_3+s_4}2.
\]

On $S(U_1)=\Lambda^\bullet\langle f_1,f_2,f_{m+1}\rangle$, $\hat J_1$ acts on a monomial with $k$ factors among $f_1,f_2$ by $k-1$; so on each of $S_\pm(U_1)$, which are the even and the odd part of $S(U_1)$ in some order, it has the eigenvalues $1,0,0,-1$. Let $\mathsf P$ and $\mathsf Q$ be the restrictions of $\hat J_1$ and $h_1\hat J_1h_1^{-1}$ to $S_+(U_1)$, so that $\mathsf P^3=\mathsf P$ and $\mathsf Q^3=\mathsf Q$. The anti-automorphism of $\mathrm{Cl}(U_1)$ that is the identity on $U_1$ fixes the components in $\Lambda^0$, multiplies those in $\Lambda^6$ by $-1$, and maps $\hat Y$ to $-\hat Y$ for $Y\in\mathfrak{so}(U_1)$, such as $J_1$ and $\bar h_1J_1\bar h_1^{-1}$. So it exchanges the traces on $S_+(U_1)$ and on $S_-(U_1)$, and it maps $x_1(s)$ to $h_1e^{-s_4\hat J_1}h_1^{-1}e^{-s_3\hat J_1}h_1e^{-s_2\hat J_1}h_1^{-1}e^{-s_1\hat J_1}$; by cyclicity of the trace, the trace of $x_1(s)$ on $S_-(U_1)$ is that of $x_1(-s_1,-s_4,-s_3,-s_2)$ on $S_+(U_1)$. Let $\mathsf E(s)$ be the trace of $x_1(s)-x_1(s_1,s_4,s_3,s_2)$ on $S_+(U_1)$. Expand $e^{c\mathsf P}=1+\sinh(c)\mathsf P+(\cosh c-1)\mathsf P^2$, and likewise for $\mathsf Q$. Then $\mathsf E$ is a combination of the differences $\Tr(\mathsf P^i\mathsf Q^j\mathsf P^k\mathsf Q^{j'})-\Tr(\mathsf P^i\mathsf Q^{j'}\mathsf P^k\mathsf Q^j)$ with $0\le i,j,k,j'\le2$. By cyclicity of the trace such a difference vanishes if an exponent is $0$, if $i=k$ or if $j=j'$, and it is $\pm\Delta$ in the remaining cases $\{i,k\}=\{j,j'\}=\{1,2\}$, where $\Delta=\Tr(\mathsf P\mathsf Q\mathsf P^2\mathsf Q^2)-\Tr(\mathsf P\mathsf Q^2\mathsf P^2\mathsf Q)$. Collecting terms, $\mathsf E(s)$ is $\Delta$ times the product of
\[
\sinh s_1\,(\cosh s_3-1)-(\cosh s_1-1)\sinh s_3=-4\sinh\frac{s_1}2\sinh\frac{s_3}2\sinh\frac{s_1-s_3}2
\]
and of the same expression in $s_2$ and $s_4$. So $\mathsf E$ is an even function of $s$.

As the factors with $j\ne1$ are even functions of $s$, the two sides of \eqref{eq:match-dk-test} differ by
\[
2^{l-1}\prod_{j\ne1}x_j(s)_0\,\bigl(x_1(s)_0-x_1(-s)_0\bigr)\pm2^{l-1}\eta\prod_{j\ne1}\bigl(x_j(s)\Omega_{U_j}\bigr)_0\,\Bigl(\bigl(x_1(s)\Omega_{U_1}\bigr)_0+\bigl(x_1(-s)\Omega_{U_1}\bigr)_0\Bigr).
\]
Here $8x_1(s)_0$ and $8(x_1(s)\Omega_{U_1})_0$ are the sum and the difference of the traces of $x_1(s)$ on $S_+(U_1)$ and on $S_-(U_1)$, so
\begin{gather*}
8\bigl(x_1(s)_0-x_1(-s)_0\bigr)=\mathsf E(s)-\mathsf E(-s)=0,\\
8\bigl((x_1(s)\Omega_{U_1})_0+(x_1(-s)\Omega_{U_1})_0\bigr)=\mathsf E(s)+\mathsf E(-s)=2\mathsf E(s).
\end{gather*}
So \eqref{eq:match-dk-test} says that $\mathsf E(s)$ times the product of the $(x_j(s)\Omega_{U_j})_0$ with $j\ne1$ vanishes. At $s=(1,1,2,2)$ this product is not $0$, and $\mathsf E(s)=\Delta\bigl(4\sinh^2\frac12\sinh1\bigr)^2$; hence $\Delta=0$.

Finally we choose $h_1$. As $\mathfrak{so}(U_1)$ is simple of dimension $15=\dim\mathfrak{sl}(S_+(U_1))$ and acts nontrivially on $S_+(U_1)$, $j$ maps it isomorphically onto $\mathfrak{sl}(S_+(U_1))$, so $\tilde H_1$ acts on $S_+(U_1)$ through all of $\SL(S_+(U_1))$. In a basis of $S_+(U_1)$ in which $\mathsf P=\diag(1,0,0,-1)$, the matrix with the rows $(1,0,-1,1)$, $(1,0,-1,1)$, $(-1,1,0,-1)$ and $(-1,1,0,-1)$ has the eigenvectors $(1,1,0,0)$, $(1,1,1,0)$, $(0,1,1,1)$ and $(0,0,1,1)$, which form a basis, with the eigenvalues $1,0,0,-1$. So it is conjugate to $\mathsf P$ under $\SL(S_+(U_1))$, and we choose $h_1$ so that $\mathsf Q$ is this matrix. As $\mathsf P$ and $\mathsf P^2$ vanish on the second and third basis vectors, only the rows and columns $1$ and $4$ of $\mathsf Q$ and $\mathsf Q^2$ enter $\Delta$; there $\mathsf Q$ is $\left(\begin{smallmatrix}1&1\\-1&-1\end{smallmatrix}\right)$ and $\mathsf Q^2$ is $\left(\begin{smallmatrix}1&1\\1&1\end{smallmatrix}\right)$, so $\Tr(\mathsf P\mathsf Q\mathsf P^2\mathsf Q^2)=4$, $\Tr(\mathsf P\mathsf Q^2\mathsf P^2\mathsf Q)=0$ and $\Delta=4$, a contradiction. So in case~II with $l$ odd no unitary cell $\mathcal V_t\ne V_0$ has dimension greater than $l$.

From now on every cell has dimension at most $l$.

\emph{Step 3: case~I.} By Step~1, $d_t\ne l$, so by \cref{lem:match-dk-grade}\labelcref{it:match-dk-scalar} there are $z_{t,\pm}\in\C^\times$ with $a(\Omega_tp_\zeta)=z_{t,\zeta}\Omega_tp_{-\zeta}$ for $\zeta=\pm$. Number the cells so that $\mathcal V_1$ is odd. Let $h\in\tilde K$, and $y\colon S\to S$ as in \cref{lem:match-dk-grade}\labelcref{it:match-dk-implement}; as $yp_\zeta=a(p_\zeta)y=p_{-\zeta}y$, $y\in\mathrm{Cl}^1$. For $\mu\in\C^\times$ the element $p_++\mu p_-$ lies in $\mathcal C$ and commutes with $\mathrm{Cl}^0$, hence with $h$; so $y_\mu=y(p_++\mu p_-)$ satisfies $y_\mu n=a_\mu(n)y_\mu$ and $y_\mu\,hnh^{-1}=h\,a_\mu(n)h^{-1}y_\mu$ for $n\in\mathfrak n$, where $a_\mu(n)=a\bigl((p_++\mu p_-)n(p_++\mu p_-)^{-1}\bigr)$. For odd $x\in\mathcal C$, $(p_++\mu p_-)xp_\pm(p_++\mu p_-)^{-1}=\mu^{\pm1}xp_\pm$; we choose $\mu$ with $\mu^2z_{1,+}=z_{1,-}$, so that $a_\mu(\Omega_1)=\mu z_{1,+}\Omega_1$. For every $t$, $a_\mu(\Omega_t)=\Omega_t(z'_+p_-+z'_-p_+)$ with $z'_\pm\in\C^\times$. As $\Omega_t\Omega_1=\pm\Omega_1\Omega_t$ and $p_\mp\Omega_1=\Omega_1p_\pm$, applying $a_\mu$ and dividing by $\mu z_{1,+}$ gives
\[
\Omega_t\Omega_1(z'_+p_++z'_-p_-)=\pm\Omega_1\Omega_t(z'_+p_-+z'_-p_+)=\Omega_t\Omega_1(z'_+p_-+z'_-p_+),
\]
so $z'_+=z'_-$, and $a_\mu(\Omega_t)=z'_t\Omega_t$ with $z'_t\in\C^\times$. Hence $\Omega_t^{-1}y_\mu\Omega_t=z'_ty_\mu$, and likewise with $h\Omega_th^{-1}$ in place of $\Omega_t$. By \cref{lem:clifford}\labelcref{it:cl-wedge}, conjugation by $\Omega_t$ is $\Lambda^\bullet(\pm r_{\mathcal V_t})$, with $r_U$ as in \cref{lem:tg-s-volumes} and the sign $(-1)^{d_t}$, and conjugation by $h\Omega_th^{-1}$ is $\Lambda^\bullet(\pm\bar hr_{\mathcal V_t}\bar h^{-1})$. As $\Lambda^\bullet(-1)$ is $-1$ on $\mathrm{Cl}^1$, $y_\mu$ is an eigenvector of $\Lambda^\bullet(r_{\mathcal V_t})$ and of $\Lambda^\bullet(\bar hr_{\mathcal V_t}\bar h^{-1})$, with the same eigenvalue, for every $t$, hence of $\Lambda^\bullet(r)$ and $\Lambda^\bullet(\bar hr\bar h^{-1})$ for every $r$ in the group $\mathcal Y$ of all the $r_U$, $U$ a sum of cells. On $\mathcal Y$ no $\phi_{tt'}$ is trivial and the $\phi_{tt'}$ are distinct, as $\phi_{tt'}(r_{\mathcal V_t})=-1$, while $\phi_{t''t'''}(r_{\mathcal V_t})=1$ if $t\notin\{t'',t'''\}$; so \cref{lem:tg-s-volumes} applies to the cells, taken in an order in which the first has the largest dimension, and $\mathcal Y$, with $d=0$, as every cell has dimension at most $l$. As $\tilde K$ is Zariski dense in $\tilde H$ (\cref{lem:match-tools}\labelcref{it:match-K}), we may take $h$ with $\bar h$ in the open set given there. Then $y_\mu\in\Lambda^0+\Lambda^{2l}\subset\mathrm{Cl}^0$; but $y_\mu$ is a nonzero element of $\mathrm{Cl}^1$, a contradiction.

\emph{Step 4: case~II.} Let $U$ be a sum of cells with $\dim U$ even. Then $\operatorname{vol}(U)\in\mathcal C^0$ and $\dim U\ne l$, by Step~1 if $l$ is even; so by \cref{lem:match-dk-grade}\labelcref{it:match-dk-scalar}, $a(\operatorname{vol}(U)p_\eta)=z_U\operatorname{vol}(U)p_{-\eta}$ with $z_U\in\C^\times$. Let $h\in\tilde K$, and $y\colon S_\eta\to S_{-\eta}$ as in \cref{lem:match-dk-grade}\labelcref{it:match-dk-implement}, which we regard as the nonzero element $p_{-\eta}yp_\eta$ of $\mathrm{Cl}^1$. As $\operatorname{vol}(U)$ and $h\operatorname{vol}(U)h^{-1}$ commute with $p_\eta$, $\operatorname{vol}(U)^{-1}y\operatorname{vol}(U)=z_Uy$, and likewise with $h\operatorname{vol}(U)h^{-1}$; as conjugation by $\operatorname{vol}(U)$ is $\Lambda^\bullet(r_U)$ (\cref{lem:clifford}\labelcref{it:cl-wedge}), $y$ is an eigenvector of $\Lambda^\bullet(r)$ and $\Lambda^\bullet(\bar hr\bar h^{-1})$, with the same eigenvalue, for every $r$ in the group $\mathcal Y$ of the $r_U$ with $\dim U$ even. This group is the kernel of the character $r_U\mapsto(-1)^{\dim U}$, so a character of the group of all the $r_U$ is trivial on $\mathcal Y$ only if it is trivial or this one. For a set of cells, the character that maps $r_U$ to $-1$ to the power the number of cells of the set contained in $U$ is this one exactly when the set is that of the odd cells, whose number is even. The product of $\phi_{tt'}$ and $\phi_{t''t'''}$ is the character of the symmetric difference of the pairs, which has two elements if the pairs share one index and four if they are disjoint.

If there are no odd cells, or at least four, the hypotheses of \cref{lem:tg-s-volumes} on $\mathcal Y$ hold, as no pair, and no symmetric difference of two pairs that share an index, is then the set of the odd cells. There are at least three cells, as a single cell would have dimension $2l$, and two cells of dimension $l$ would be odd if $l$ is odd, and are excluded by Step~1 if $l$ is even. Taking $h$ with $\bar h$ in the open set given there, for the cells taken in an order in which the first has the largest dimension and $d=0$, $y\in\Lambda^0+\Lambda^{2l}\subset\mathrm{Cl}^0$, a contradiction. Suppose there are exactly two odd cells, $\mathcal V_1$ and $\mathcal V_2$, and let $U_0=\mathcal V_1\oplus\mathcal V_2$. If $\dim U_0=l$, then $l$ is even, and Step~1 applies. If $\dim U_0>l$, $j(\mathfrak{so}(U_0))$ commutes with $\mathcal C^0$, hence with $\mathfrak n$, against Step~2: in the products $x_1x_2\cdots$ of even degree that span $\mathcal C^0$, $x_1x_2$ is a multiple of $1$ or of $\Omega_1\Omega_2$, which commutes with $j(\mathfrak{so}(U_0))$ as $\dim U_0$ is even, and the other $x_t$ are even elements of $\Lambda^\bullet U_0^\perp$. If $\dim U_0<l$, the subspaces $U_0$ and $\mathcal V_t$, $t\ge3$, have dimension at most $l$, and there are at least three of them, as their dimensions add up to $2l$; the $r_U$ for the sums $U$ of these subspaces form the group $\mathcal Y$, as a sum of cells has even dimension exactly when it contains both or neither of $\mathcal V_1$ and $\mathcal V_2$, and for these subspaces, taken in an order in which the first has the largest dimension, the hypotheses of \cref{lem:tg-s-volumes} hold, with $d=0$, as for all the $r_U$ in Step~3. So $y\in\Lambda^0+\Lambda^{2l}$ again, a contradiction.
\end{proof}

\begin{proof}[Proof of \cref{thm:matching}]
Fix $i$. If $\delta_{\mathfrak h}\ne0$ for a simple ideal $\mathfrak h$ of $\mathfrak g^{\sharp,\rm der}$, we are in the local situation, which \cref{lem:match-A,lem:match-dk} exclude. So $\delta_{\mathfrak h}=0$ for every $\mathfrak h$, and by \cref{lem:match-disc}\labelcref{it:match-delta,it:match-centre}, $W'_c\cong W_c$ as representations of $\mathfrak g^\sharp$ for every isotypic component $c$; as $\dim P'_c=\dim P_c$, $m'_c=m_c$. Write $P_c=W_c\otimes\C^{m_c}$ and $P'_c=W'_c\otimes\C^{m_c}$, so that $q_cE_i=1\otimes\End(\C^{m_c})$ and $q'_cE'_i=1\otimes\End(\C^{m_c})$. As $\rho$ maps $q_cE_i$ onto $q'_cE'_i$, by the Skolem--Noether theorem there is $n_c\in\GL_{m_c}(\C)$ with $\rho(1\otimes b)=1\otimes n_cbn_c^{-1}$. Let $u_c\colon W_c\to W'_c$ be an isomorphism of representations of $\mathfrak g^\sharp$, and $y_i=\bigoplus_cu_c\otimes n_c\colon T_i\to T'_i$. Then $y_i\lambda_i(Y)y_i^{-1}=\lambda'_i(Y)$ for $Y\in\mathfrak g^\sharp$, and $y_iey_i^{-1}=\rho(e)$ for $e\in E_i$.

Let $\Psi\colon\mathfrak B\to\mathfrak B'$ be $x\otimes1\mapsto y_ixy_i^{-1}\otimes1$ on each $\mathfrak B1_i=\End(T_i)\otimes1$, an isomorphism of algebras onto $\bigoplus_i\End(T'_i)\otimes1=\mathfrak B'$. For $e\in E$, $e1_i\in E_i\otimes1$ and $\rho(e)1'_i=\rho(e1_i)$, so $\Psi(e)=\rho(e)$. For $Y\in\mathfrak g^\sharp$ and $X\in\mathfrak B$, $[Y_1,X]=[Y_1^\natural,X]$ and $[Y_2,\Psi(X)]=[Y_2^\natural,\Psi(X)]$, and on each $\mathfrak B1_i$ these are given by $\lambda_i(Y)$ and $\lambda'_i(Y)$; so $\Psi\circ\operatorname{ad}Y_1=\operatorname{ad}Y_2\circ\Psi$ and $\Psi\circ\operatorname{Ad}(\exp Y_1)=\operatorname{Ad}(\exp Y_2)\circ\Psi$ on $\mathfrak B$. As $\Gamma^\sharp(\C)$ is generated by $\exp(\mathfrak g^\sharp)$, $\Psi(j_1Yj_1^{-1})=j_2\Psi(Y)j_2^{-1}$ for $Y\in\mathfrak B$ and $(j_1,j_2)\in\Gamma^\sharp(\C)$.
\end{proof}

\section{The holonomy argument}\label{sec:holonomy-proof}

\Cref{prop:holonomy} is what the proof of \cref{prop:rigid-paired} needs once \cref{prop:selection} has left only twists that are the identity on every corner $e_\chi Me_\chi$, $\chi\le\varepsilon$. We prove it here, in the notation of \cref{sec:twist-free,sec:holonomy}. Throughout, $\varepsilon$ is a primitive idempotent of $Z_0$ such that $G$ acts nontrivially on $\varepsilon V$, and the paired system for $\rho$ vanishes on the branch.

\emph{The trace projection.} Let $\mathsf t\colon\End(V)\to M$ be the projection orthogonal for the trace form $(x,x')\mapsto\Tr(xx')$, which is nondegenerate on $M$, as $M$ is stable under ${}^*$ (\cref{lem:unitary}\labelcref{it:unitary-M}) and $\Tr(xx^*)>0$ for $x\ne0$. As $M$ has the $K$-form $\End^0(A_{t_0})\otimes K$ in $\End(\mathcal H_{s_0})$, $\mathsf t$ maps $\End(\mathcal H_{s_0})$ onto it.

\begin{lemma}\label{lem:trace-projection}
$\mathsf t(D_0^{\rm dR})\subset Z_0\otimes K$.
\end{lemma}

\begin{proof}
For $m\in M^\times$, $\mathsf t(mxm^{-1})=m\,\mathsf t(x)m^{-1}$, as $\operatorname{Ad}(m)$ preserves $M$ and the trace form. For $x\in D$, $mxm^{-1}=x$, so $\mathsf t(x)$ commutes with $M^\times$, which spans $M$, and $\mathsf t(D)$ lies in the center of $M$. The group $\MT(A_{t_0})$ is reductive, $M$ is the space of its invariants in $\End(V)$, and the trace form is invariant; so the orthogonal complement of $M$ is the sum of the nontrivial isotypic components, and $\mathsf t$ is the projection onto the invariants along it. Hence $\mathsf t$ maps the $\MT(A_{t_0})$-stable subspace $\End_G(V)$ into itself, $\MT(A_{t_0})\subset H$ normalizing $G$, and $\mathsf t(D_0)$ lies in the center of $M$ and in $\End_G(V)$, that is, in $Z_0\otimes\C$. As $\mathsf t$ is defined over $K$, $\mathsf t(D_0^{\rm dR})\subset(Z_0\otimes\C)\cap(\End^0(A_{t_0})\otimes K)=Z_0\otimes K$.
\end{proof}

\emph{Hodge fractions.} Let $F_0=\mathcal F_0\otimes\C\subset V$; as $H^0(A_{t_0},\Omega^1)\otimes\C=H^{1,0}(A_{t_0})$, it is one of the two eigenspaces of $d\mu_0(1)$ on $V$. An automorphism $\sigma$ of $\C$ acts on $V=V_\Q\otimes\C$ and on $\End(V)$ through the second factor, and $\sigma(F_0)$ is the eigenspace, for the same eigenvalue, of $d(\sigma\mu_0)(1)$, where $\sigma\mu_0=\sigma\circ\mu_0\circ\sigma^{-1}$ is a cocharacter of $\MT(A_{t_0})_\C$. For a nonzero idempotent $f\in M$, which preserves $\sigma(F_0)$, put $\mathsf r_\sigma(f)=\dim f\sigma(F_0)/\rank f$; then $\mathsf r_\sigma(f)=\mathsf r_1(\sigma^{-1}(f))$ for $f\in\End^0(A_{t_0})\otimes\Qbar$. The primitive idempotents of $bM$ are conjugate under $(bM)^\times$, which commutes with $\MT(A_{t_0})$, so $\mathsf r_\sigma(f)$ is the same for all of them; we call it $\mathsf r_\sigma(b)$. We call a component $\mathcal K$ \emph{balanced} if, for every automorphism $\sigma$ of $\C$, $\mathsf r_\sigma(b)$ is the same for all blocks $b$ in $\mathcal K$.

\emph{The second finite set.} Let $K_1\subset\Qbar$ be a finite Galois extension of $\Q$ containing $K$ such that $\End^0(A_{t_0})\otimes K_1$ is a product of matrix algebras over $K_1$ and $Z_E\otimes K_1$ a product of copies of $K_1$; the blocks, the $e_\chi$ and the $e_{\mathcal K}$ lie in $\End^0(A_{t_0})\otimes K_1$. For each $\varepsilon$ as above and each block $b$ of $\varepsilon M$ fix a primitive idempotent $f_b$ of $bM$ in $e_\chi\End^0(A_{t_0})e_\chi\otimes K_1$ for some $\chi\le\varepsilon$, and write $f_b=\sum_ic_{b,i}B_i$ with $c_{b,i}\in K_1$. For each $\tau$, each $\vartheta$ of the list for $\tau$ for which $\xi_{\tau,\vartheta}$ is defined and each $\varepsilon$ as above such that $\alpha_{\tau,\vartheta}$ is the identity on $e_\chi Me_\chi$ for every $\chi\le\varepsilon$ and $\Sigma^{\varepsilon,\alpha_{\tau,\vartheta}}_\vartheta$ contains an invertible element, we fix one, $y^\alpha_{\tau,\vartheta,\varepsilon}$. Let $\cS_{\rm h}$ be the set of primes $p$ such that
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item\label{it:sh-ram} $p$ is ramified in $K_1$, or
\item\label{it:sh-y} for some such $\tau$, $\vartheta$ and $\varepsilon$, $y^\alpha_{\tau,\vartheta,\varepsilon}$ or its inverse has, in the frames at $s_0$ and at $s_0^\tau$, an entry that is not integral at a prime over $p$, or
\item\label{it:sh-char} for some such $\tau$, $\vartheta$ and $\varepsilon$, the characteristic polynomial of $\alpha_{\tau,\vartheta}$ or of $\alpha_{\tau,\vartheta}^{-1}$ on $\varepsilon\End^0(A_{t_0})$ has a coefficient outside $\Z_{(p)}$, or
\item\label{it:sh-idem} some $c_{b,i}$ is not integral at a prime of $K_1$ over $p$.
\end{enumerate}
It is finite and fixed before the points, and joins $\cS$ in \cref{prop:rigid-paired}.

\begin{proposition}\label{prop:proportion}
Let $\fP$ be a place over a place $v$ of kind \textup{(c2)}, with residue characteristic $p\notin\cS_{\rm h}$, such that the paired system for $\rho=\sigma_\fP|_L$ vanishes on the branch, and suppose that $\alpha$ is the identity on $e_\chi Me_\chi$ for every $\chi\le\varepsilon$. Then every component of the incidence graph is balanced.
\end{proposition}

\begin{proof}
Let $\vartheta$ be a morphism of the list for $\tau=\rho|_K$ with $\vartheta\circ\varpi$ the image of $\varpi'$, so that $\xi=\xi_{\tau,\vartheta}$ and $\alpha=\alpha_{\tau,\vartheta}$, and let $y=y^\alpha_{\tau,\vartheta,\varepsilon}$, which is defined by \cref{lem:twisted-comparison}\labelcref{it:tc-exists} with $\alpha'=\alpha$. As $p$ is unramified in $K_1$, hence in $K$, $L'$, $k'$ and $\mathsf F$ of \cref{sec:twist-free} are defined. Enlarging $L'$ by an unramified extension, we may assume that $k'$ contains the residue fields of $K_1$ at the primes over $p$, and we fix an embedding of $K_1$ in $W(k')[1/p]$ that extends that of $K$. Put $\mathfrak h=\mathcal L\otimes W(k')$, $\mathfrak h'=\mathcal L'\otimes W(k')$ and $\mathsf U=y^{-1}\mathsf F\in\End(\mathcal H_{s_0})\otimes_KL'$.

(1) \emph{Relations.} By \cref{lem:frobenius}\labelcref{it:fr-letters}, the definition of $\Sigma^{\varepsilon,\alpha}_\vartheta$ and \cref{lem:twisted-comparison}\labelcref{it:tc-letters},
\[
\mathsf Ue=y^{-1}\rho(e)\mathsf F=\alpha(e)\mathsf U,\qquad\mathsf U\,Y(a)P=y^{-1}Y'(aR)\rho(P)\mathsf F=Y(a)\alpha_s(P)\,\mathsf U
\]
for $e\in\varepsilon\End^0(A_{t_0})$ and $P\in\varepsilon_s\End^0(A_s)$; in particular $\mathsf U$ commutes with $\varepsilon$. By \cref{lem:twist}\labelcref{it:tw-target} with $g=k_1$, $P\mapsto k_1^{-1}T_\gamma PT_\gamma^{-1}k_1$ is a linear isomorphism from $\varepsilon_s\End^0(A_s)\otimes\C$ onto $\varepsilon M$ that carries $\alpha_s$ to $\alpha$; it maps onto $\varepsilon M$, as $M_\gamma=k_1Mk_1^{-1}$ by \cref{lem:paired-normal}\labelcref{it:pn-position}, $T_\gamma\varepsilon_sT_\gamma^{-1}=\varepsilon$, and $k_1\in G(\C)$ commutes with $\varepsilon$. So $\alpha_s$ on $\varepsilon_s\End^0(A_s)$ and $\alpha$ on $\varepsilon\End^0(A_{t_0})$ have the same characteristic polynomial, and by \labelcref{it:sh-char} the eigenvalues of both are $p$-adic units.

(2) \emph{Valuation projectors.} Let $L''$ be a finite extension of $L'$ containing the eigenvalues of $\mathsf U$ on $\varepsilon\mathcal H_{s_0}\otimes_KL'$, $\operatorname{ord}_p$ its valuation with $\operatorname{ord}_p(p)=1$, and $\mathcal H_\lambda$ the generalized eigenspace of $\mathsf U$ in $\varepsilon\mathcal H_{s_0}\otimes_KL''$ for $\lambda$. On $\End(\varepsilon\mathcal H_{s_0}\otimes_KL'')$, $\operatorname{Ad}(\mathsf U)$ is the product of the commuting multiplications by $\mathsf U$ on the left and by $\mathsf U^{-1}$ on the right, so its generalized eigenspace for $u$ is $\bigoplus_{\lambda'=u\lambda}\Hom(\mathcal H_\lambda,\mathcal H_{\lambda'})$. By (1), $\operatorname{Ad}(\mathsf U)$ preserves $\varepsilon\End^0(A_{t_0})\otimes L''$, where it acts as $\alpha$, and $Y(a)(\varepsilon_s\End^0(A_s))\otimes L''$, where it acts as $Y(a)\alpha_sY(a)^{-1}$; so these spaces are spanned by elements mapping each $\mathcal H_\lambda$ into $\mathcal H_{u\lambda}$ with $u$ a unit. For $q\in\Q$ let $\mathsf d_q$ be the projection of $\varepsilon\mathcal H_{s_0}\otimes L''$ onto the sum of the $\mathcal H_\lambda$ with $\operatorname{ord}_p\lambda=q$ along the others, extended by $0$ on $(1-\varepsilon)\mathcal H_{s_0}\otimes L''$. Then $\mathsf d_q$ commutes with the $\varepsilon B_i$ and the $Y(a)(\varepsilon_sP_j)$, and as $\varepsilon$ commutes with the $B_i$ and the $Y(a)P_j$, which act on $\varepsilon\mathcal H_{s_0}$ as these (as $\varepsilon\in\Sigma_0$ and $\varepsilon_s$ is the value at $s$ of the horizontal section with value $\varepsilon$ at $s_0$, $Y(a)\varepsilon_s=\varepsilon$ by \cref{lem:floor}\labelcref{it:floor-commute}, and $\varepsilon$ and $\varepsilon_s$ are central in $\End^0(A_{t_0})$ and in $\End^0(A_s)$), $\mathsf d_q$ commutes with the $B_i$ and the $Y(a)P_j$. So $\mathsf d_q\in C_v\otimes_{L_v}L''=D_0^{\rm dR}\otimes_KL''$, as $v$ has kind (c2).

(3) \emph{Ranks.} By \cref{lem:trace-projection}, $\mathsf t(\mathsf d_q)\in Z_0\otimes L''$, the span of the primitive idempotents of $Z_0\otimes K_1$; let $s_{\mathcal K,q}$ be its coefficient at $e_{\mathcal K}$ (\cref{lem:corner}\labelcref{it:co-comp}). For an idempotent $f\in\End^0(A_{t_0})\otimes K_1$ with $f=fe_{\mathcal K}$, $\mathsf d_qf$ is an idempotent, and
\[
\rank(\mathsf d_qf)=\Tr(\mathsf d_qf)=\Tr(\mathsf t(\mathsf d_q)f)=s_{\mathcal K,q}\rank f.
\]

(4) \emph{Determinants.} Let $\mathcal I$ be the set of the $(1\otimes\sigma)(f_b)$, for $\sigma\in\Gal(K_1/\Q)$ and $b$ a block. As $(1\otimes\sigma)(e_\chi)=e_{\sigma\circ\chi}$ and $\sigma\circ\chi\le\varepsilon$, every $f\in\mathcal I$ is a primitive idempotent of $M$ in some $e_\chi Me_\chi$, so $\alpha(f)=f$ and $\mathsf Uf=f\mathsf U$ by (1); let $\mathcal K(f)$ be the component with $f=fe_{\mathcal K(f)}$. By \labelcref{it:sh-idem}, $f=\sum_ic_iB_i$ with the $c_i$ integral at the primes over $p$, so $f\mathfrak h$ is a direct summand of $\mathfrak h$, free of rank $r=\rank f$. By \labelcref{it:sh-y}, $y\mathfrak h\subset\mathfrak h'$ and $y^{-1}\mathfrak h'\subset\mathfrak h$, so $\mathsf U\mathfrak h\subset\mathfrak h$ by \cref{lem:frobenius}\labelcref{it:fr-image}. The Verschiebung $\mathrm{Ver}\colon\bar A^{(p)}\to\bar A$ satisfies $\mathrm{Fr}\circ\mathrm{Ver}=p$ \cite[Exp.~VII$_{\rm A}$, 4.3.2]{SGA3}, so $H_1^{\rm cris}(\mathrm{Fr})H_1^{\rm cris}(\mathrm{Ver})=p$, by \cite[1.3.5 and Thm.~2.5.6(ii)]{BBM82} and duality, and as $\beta$ and $\beta'$ identify $\mathfrak h$ and $\mathfrak h'$ with the crystalline lattices (\cref{lem:frobenius}\labelcref{it:fr-image}), $p\mathfrak h'\subset\mathsf F\mathfrak h$ and $p\mathfrak h\subset y^{-1}(p\mathfrak h')\subset\mathsf U\mathfrak h$. So $pf\mathfrak h\subset\mathsf Uf\mathfrak h\subset f\mathfrak h$, the elementary divisors of $\mathsf U$ on $f\mathfrak h$ are $1$ and $p$, and by (2) and (3), with bars for reductions modulo $p$,
\[
r\sum_qq\,s_{\mathcal K(f),q}=\sum_qq\rank(\mathsf d_qf)=\operatorname{ord}_p\det(\mathsf U|_{f\mathcal H_{s_0}})=r-\dim_{k'}\bar{\mathsf U}(f\bar{\mathfrak h}).
\]
As $\bar y^{-1}$ is bijective, $\dim\bar{\mathsf U}(f\bar{\mathfrak h})=\dim\bar{\mathsf F}(f\bar{\mathfrak h})$. By \cref{lem:frobenius}\labelcref{it:fr-letters}, $\mathsf Ff=f^\rho\mathsf F$ with $f^\rho=\sum_ic_i\rho(B_i)$, and by \cref{lem:frobenius}\labelcref{it:fr-image} $\bar{\mathsf F}(\bar{\mathfrak h})$ is the reduction of $\mathcal N=(\mathcal L'\cap\mathcal F'_0)\otimes W(k')$, a direct summand of $\mathfrak h'$, as $\mathcal L'/(\mathcal L'\cap\mathcal F'_0)$ is torsion-free. The integral idempotent $f^\rho$ preserves $\mathcal N$, as the $\rho(B_i)$ preserve $\mathcal F'_0$; so $\dim\bar{\mathsf F}(f\bar{\mathfrak h})$ is the rank of $f^\rho\mathcal N$, which is $\dim f^\rho(\mathcal F'_0\otimes_KL'')$. In the conjugate frame $f^\rho$ has the matrix $\sum_ic_i\tau(B_i)$ and $\mathcal F'_0$ is $\tau(\mathcal F_0)$; with $\tilde\sigma\in\Gal(K_1/\Q)$ extending $\tau$, applying $\tilde\sigma^{-1}$ to the coordinates carries them to $f'=(1\otimes\tilde\sigma^{-1})(f)=\sum_i\tilde\sigma^{-1}(c_i)B_i$ and $\mathcal F_0\otimes_KK_1$. As $f'\in\mathcal I$ has rank $r$, we get
\begin{equation}\label{eq:proportion}
1-\mathsf r_1(f')=\sum_qq\,s_{\mathcal K(f),q}\qquad(f\in\mathcal I).
\end{equation}

(5) \emph{Conclusion.} The map $f\mapsto f'$ is a bijection of $\mathcal I$, and $\mathcal K(f')=\tilde\sigma^{-1}(\mathcal K(f))$, as $1\otimes\tilde\sigma^{-1}$ permutes the blocks, the $e_\chi$ and the components. By \eqref{eq:proportion}, $\mathsf r_1(g)$ depends only on $\mathcal K(g)$ for $g\in\mathcal I$; as $\mathcal I$ contains $f_b$ for every block $b$, $\mathsf r_1(b)$ is the same for all $b$ in a component. For an automorphism $\sigma$ of $\C$, $\mathsf r_\sigma(b)=\mathsf r_1(\sigma^{-1}(b))$, and $\sigma^{-1}$ maps components to components.
\end{proof}

\begin{lemma}\label{lem:mt-min}
Let $\mu_0$ be the Hodge cocharacter of $t_0$, with weights $0$ and $1$ on $V$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:mt-min} $\MT(A_{t_0})$ is the smallest algebraic subgroup of $\GL(V_\Q)$ over $\Q$ whose base change to $\C$ contains $\mu_0(\mathbb G_m)$.
\item\label{it:mt-gen} $\MT(A_{t_0})_\C$ is generated by the $\sigma\mu_0(\mathbb G_m)$, $\sigma$ running over the automorphisms of $\C$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:mt-min} This is \cite[Prop.~3.4]{Del82}, projected from $\GL(V_\Q)\times\mathbb G_m$, which contains Deligne's Mumford--Tate group and his Hodge cocharacter, to $\GL(V_\Q)$, where they become $\MT(A_{t_0})$ and $\mu_0$.

\labelcref{it:mt-gen} Each $\sigma\mu_0$ is a cocharacter of $\MT(A_{t_0})_\C$, as $\MT(A_{t_0})$ is defined over $\Q$. The $\sigma\mu_0(\mathbb G_m)$ generate a closed connected subgroup \cite[Prop.~I.2.2]{Bor91}, which is stable under the automorphisms of $\C$, hence defined over $\Q$, and which contains $\mu_0(\mathbb G_m)$; by \labelcref{it:mt-min} it is $\MT(A_{t_0})_\C$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:central}
Let $\mathcal K$ be a balanced component. Then the identity component of the center of $\MT(A_{t_0})$ acts on $e_{\mathcal K}V$ through a single character.
\end{lemma}

\begin{proof}
For a block $b$ let $X_b$ be the irreducible representation of $\MT(A_{t_0})$ on $fV$, $f$ a primitive idempotent of $bM$, and $\det_b$ its determinant, a character of $\MT(A_{t_0})_{\Qbar}$. As $f$ commutes with $\MT(A_{t_0})$, $f\sigma(F_0)$ is the eigenspace of $d(\sigma\mu_0)(1)$ in $fV$ for the eigenvalue of $F_0$, and the eigenvalues are $0$ and $1$; so $\langle\det_b,\sigma\mu_0\rangle=\Tr(d(\sigma\mu_0)(1)|_{fV})$ is $\mathsf r_\sigma(b)\dim X_b$ or $(1-\mathsf r_\sigma(b))\dim X_b$, according to that eigenvalue. For blocks $b,b'$ in $\mathcal K$ the character $\lambda=\dim X_{b'}\det_b-\dim X_b\det_{b'}$ therefore satisfies $\langle\lambda,\sigma\mu_0\rangle=0$ for all automorphisms $\sigma$ of $\C$, so $\mu_0(\mathbb G_m)$ lies in the intersection of the kernels of the conjugates of $\lambda$, an algebraic subgroup defined over $\Q$. By \cref{lem:mt-min}\labelcref{it:mt-min} this subgroup contains $\MT(A_{t_0})$, so $\lambda$ is trivial on $\MT(A_{t_0})$. The identity component $Z'$ of its center acts on $X_b$ and on $X_{b'}$ through characters (Schur's lemma), and $\lambda|_{Z'}$ is $\dim X_b\dim X_{b'}$ times their difference, in additive notation; as the character group of a torus is torsion-free, they are equal.
\end{proof}

\emph{Motions.} Let the $H_v$ be the simple factors of $H^{\rm der}_\C$, which we call the \emph{factors} of $H$, so that those of $G$ are among them, and define $m_v$ and active factors of $H$ for a cocharacter $\mu$ of $H_\C$ as before \cref{lem:active}. Let $\tilde H=\prod_v\tilde H_v$ be the simply connected cover of $H^{\rm der}_\C$; it acts on $V$ through $H(\C)$. By \cref{lem:unitary}\labelcref{it:unitary-G}, $H(\C)$, each $H_v(\C)$ and $\MT(A_{t_0})(\C)$ are stable under ${}^*$.

\begin{lemma}\label{lem:motions}
$\MT(A_{t_0})$ maps onto $H/G$. So $H(\C)=G(\C)\MT(A_{t_0})(\C)$, and the first identity of \cref{lem:twist}\labelcref{it:tw-words} holds for $h\in H(\C)$.
\end{lemma}

\begin{proof}
Let $q\colon H\to H/G$ be the quotient map. By \cref{lem:hodge-orbit}, with $Y$ the normalization of $C$, for a point $t$ of $C$ the Hodge structure of $A_t$, transported to $V_\Q$ along the image of a path in $Y$, is $\operatorname{Ad}(k)\circ h_{t_0}$ for some $k\in G(\R)$, so its composite with $q$ is $q\circ h_{t_0}$. As the generic Mumford--Tate group on $C$ is $H$, we may take $t$ Hodge generic, so that, as the Mumford--Tate group of this Hodge structure is $H$, the smallest algebraic subgroup of $H/G$ over $\Q$ whose real points contain the image of the composite is $H/G$; for $h_{t_0}$ it is $q(\MT(A_{t_0}))$. For $h=gk$ with $g\in G(\C)$ and $k\in\MT(A_{t_0})(\C)$, $hYh^{-1}=gYg^{-1}$ for $Y\in M$, so $\omega_h(X;Y)=\omega_g(X;Y)$ and $\omega_h(\alpha X;\alpha Y)=\omega_g(\alpha X;\alpha Y)$.
\end{proof}

\emph{Letters and words.} From now on $\alpha$ is the identity on $e_\chi Me_\chi$ for every $\chi\le\varepsilon$, and $\mathcal K$ is a component. As $E_\C=\End_H(V)$ is stable under ${}^*$, we may fix for each $\chi\in\mathcal K$ a Hermitian primitive idempotent $e^1_\chi$ of $E_\C$ with $e^1_\chi e_\chi=e^1_\chi$. Then $\mathcal R_\chi=e^1_\chi V$ is an irreducible representation of $H$, on which the identity component of the center of $H$ acts by scalars; as a representation of $\tilde H$ it is $\bigotimes_{v\in I_\chi}\mathcal R_{\chi,v}$, with $I_\chi$ the set of factors acting nontrivially and $\mathcal R_{\chi,v}$ an irreducible representation of $\tilde H_v$, and by Schur's lemma the restriction of $Q_0$ to $\mathcal R_\chi$ is the tensor product of invariant Hermitian forms on the tensor factors, which we use on them. Put $e^1_{\mathcal K}=\sum_{\chi\in\mathcal K}e^1_\chi$, $\mathcal R=e^1_{\mathcal K}V=\bigoplus_{\chi\in\mathcal K}\mathcal R_\chi$ and $M_{\mathcal K}=e^1_{\mathcal K}Me^1_{\mathcal K}=\End_{\MT(A_{t_0})}(\mathcal R)$, which is stable under ${}^*$. As $\alpha$ fixes $E_\C$, it preserves $M_{\mathcal K}$, where it is conjugation by $\mathsf k$. A \emph{letter of $b$ from $\chi'$ to $\chi$} is an element of $be^1_\chi Me^1_{\chi'}$; $\alpha$ multiplies it by $\mathsf k_{b,\chi}/\mathsf k_{b,\chi'}$, its \emph{eigenvalue}, and the letters of the blocks in $\mathcal K$ span $M_{\mathcal K}$. For $h\in\tilde H(\C)$, a \emph{word at $h$} is a product of letters and of their conjugates by $h$; it is some $\omega_h(X;Y)$, the identity being allowed among the letters, and its \emph{eigenvalue} is the product of those of its letters. It is \emph{neutral} if its eigenvalue is $1$. If $h$ is unitary, the adjoint of a word at $h$ with eigenvalue $\lambda$ is a word at $h$ with eigenvalue $\lambda^{-1}$, as the blocks, minimal central idempotents of the algebra $\varepsilon M$, which is stable under ${}^*$, are Hermitian, and $(hYh^{-1})^*=hY^*h^{-1}$. By \cref{lem:motions},
\begin{equation}\label{eq:holonomy-words}
\text{if a linear combination of words at $h$, all with eigenvalue $\lambda$, has nonzero trace, then $\lambda=1$.}
\end{equation}
Let $\mathfrak m=\Lie\MT(A_{t_0})_\C$, and for a factor $v$ let $\mathfrak l_v\subset\Lie H_v$ be the projection of $[\mathfrak m,\mathfrak m]$.

\begin{lemma}\label{lem:local}
Suppose that $\mathcal K$ is balanced, and let $\mathcal K'$ be a set of $\chi\in\mathcal K$ and $I'=\bigcap_{\chi\in\mathcal K'}I_\chi$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:lo-split} The image of $[\mathfrak m,\mathfrak m]$ in $\bigoplus_v\Lie H_v$, $v$ running over $\bigcup_{\chi\in\mathcal K'}I_\chi$, is $\bigoplus_{v\in I'}\mathfrak l_v\oplus\mathfrak e$ with $\mathfrak e$ in the sum over $v\notin I'$, and $\mathfrak m$ acts on $\Hom(\mathcal R_{\chi'},\mathcal R_\chi)$, $\chi,\chi'\in\mathcal K$, through $[\mathfrak m,\mathfrak m]$. For $v\in I_\chi$, $\mathfrak l_v$ is semisimple, it is the projection of $\mathfrak m$, and it is generated, as a Lie algebra, by the components $m_{\sigma,v}$ at $v$ of the $d(\sigma\mu_0)(1)$, $\sigma$ running over the automorphisms of $\C$.
\item\label{it:lo-nontriv} For $v\in I_\chi$, $\mathcal R_{\chi,v}$ has no trivial $\mathfrak l_v$-submodule, so its irreducible $\mathfrak l_v$-submodules have dimension at least $2$.
\item\label{it:lo-list} $H_v$ is not exceptional. The $\mathcal R_{\chi,v}$, for the $\chi\in\mathcal K$ with $v\in I_\chi$, are isomorphic, or form two classes: the standard representation $\mathcal Q$ of $\tilde H_v=\SL(\mathcal Q)$ and its dual, $\dim\mathcal Q\ge3$, or the two half-spin representations of a group of type $D$. If $H_v$ is of type $D_4$, then after an automorphism of $\tilde H_v$ they are the vector representation in the first case and the half-spin representations in the second. If one of them is $\wedge^i\mathcal Q$ with $1<i<\dim\mathcal Q-1$, all are, and $\mathfrak l_v=\Lie H_v$.
\end{enumerate}
\end{lemma}

By \cref{lem:local}\labelcref{it:lo-list}, each factor $v$ in some $I_\chi$, $\chi\in\mathcal K$, is of one of three kinds: \emph{defining}, if $\tilde H_v$ is $\SL(\mathcal Q)$, $\Sp(\mathcal Q)$ or $\operatorname{Spin}(\mathcal Q)$ and the $\mathcal R_{\chi,v}$ are $\mathcal Q$ or $\mathcal Q^*$, through $\operatorname{SO}(\mathcal Q)$ in the last case; \emph{exterior}, if they are $\wedge^i\mathcal Q$ as in \labelcref{it:lo-list}; \emph{spin} otherwise, when they are the spin representation of a group of type $B$ or half-spin representations of a group of type $D_l$, both of them if $l=4$.

\begin{proof}
We use three facts. (i) By \cref{lem:active}\labelcref{it:active-irr}, applied to the $\mathcal R_\chi$: for a cocharacter $\mu$ of $H_\C$ with weights $0$ and $1$ on $V$, at most one factor of $I_\chi$ is active; if $v\in I_\chi$ is active, $m_v$ is semisimple, with exactly two eigenvalues on $\mathcal R_{\chi,v}$, which differ by $1$, and $d\mu(1)$ acts on $\mathcal R_\chi$ as $m_v$ on the tensor factor $\mathcal R_{\chi,v}$ plus a scalar. (ii) For every factor $v$ there is an automorphism $\sigma$ of $\C$ such that $v$ is active for $\sigma\mu_0$. This follows from \cref{lem:idempotents}\labelcref{it:id-active}, as $\sigma$ acts on the factors through its restriction to $\Qbar$. (iii) $\MT(A_{t_0})_\C$ is generated by the $\sigma\mu_0(\mathbb G_m)$, $\sigma$ running over the automorphisms of $\C$ (\cref{lem:mt-min}\labelcref{it:mt-gen}).

\labelcref{it:lo-split} If $\sigma\mu_0$ is active at $v\in I'$, it is active at no other factor of $\bigcup_{\chi\in\mathcal K'}I_\chi$, by (i). So the image of each $\sigma\mu_0$ in $\prod_vH_v^{\rm ad}$, $v\in\bigcup_{\chi\in\mathcal K'}I_\chi$, lies in one $H_v^{\rm ad}$ with $v\in I'$ or in the product over $v\notin I'$, and by (iii) the image of $\MT(A_{t_0})$ is the product of the subgroups generated by these images in the $H_v^{\rm ad}$, $v\in I'$, and in the product over $v\notin I'$. Taking Lie algebras and then derived algebras gives the decomposition, once we know that the projection of $\mathfrak m$ to $\Lie H_v$, $v\in I_\chi$, is semisimple. By \cref{lem:central}, the center $\mathfrak z$ of $\mathfrak m$ acts on $e_{\mathcal K}V\supset\mathcal R$ by scalars. For $z\in\mathfrak z$ and $v\in I_\chi$, the component $z_v$ therefore acts on $\mathcal R_\chi=\mathcal R_{\chi,v}\otimes\mathcal R'$ as $z_v\otimes1=c-1\otimes z'$ with $c$ a scalar, so $z_v$ is a scalar on $\mathcal R_{\chi,v}$, of trace $0$, and $z_v=0$. So the projections of $\mathfrak m$ and of the semisimple algebra $[\mathfrak m,\mathfrak m]$ to $\Lie H_v$ agree, and $\mathfrak z$ acts trivially on $\Hom(\mathcal R_{\chi'},\mathcal R_\chi)$.

Let $v\in I_\chi$. As $d(\sigma\mu_0)(1)\in\mathfrak m$, each $m_{\sigma,v}$ lies in the projection $\mathfrak l_v$ of $\mathfrak m$; let $\mathfrak g'\subset\mathfrak l_v$ be the Lie algebra they generate. The differential of the projection of $\MT(A_{t_0})_\C$ to $H_v^{\rm ad}$ is the projection of $\mathfrak m$ to $\Lie H_v$, so the Lie algebra of its image is $\mathfrak l_v$. For $z=e^t\in\C^\times$, the image of $\sigma\mu_0(z)$ in $H_v^{\rm ad}$ acts on $\Lie H_v$ by $\exp(t\operatorname{ad}m_{\sigma,v})$, which preserves $\mathfrak g'$. So the stabilizer of $\mathfrak g'$ in $H_v^{\rm ad}$, a closed subgroup, contains the images of the $\sigma\mu_0$, hence, by (iii), the image of $\MT(A_{t_0})_\C$. The Lie algebra of the stabilizer of a subspace preserves that subspace, so $[\mathfrak l_v,\mathfrak g']\subset\mathfrak g'$ and $\mathfrak g'$ is an ideal; as $\mathfrak l_v$ is semisimple, $\mathfrak l_v=\mathfrak g'\oplus\mathfrak g''$ with $\mathfrak g''$ an ideal. Then $[m_{\sigma,v},\mathfrak g'']\subset[\mathfrak g',\mathfrak g'']=0$, so $\exp(t\operatorname{ad}m_{\sigma,v})$ fixes $\mathfrak g''$ pointwise; in the same way the centralizer of $\mathfrak g''$ in $H_v^{\rm ad}$ contains the image of $\MT(A_{t_0})_\C$, and $[\mathfrak l_v,\mathfrak g'']=0$. The ideal $\mathfrak g''$ is therefore central in $\mathfrak l_v$, hence $0$, and $\mathfrak l_v=\mathfrak g'$.

\labelcref{it:lo-nontriv} Take $\sigma$ as in (ii). By (i) and \labelcref{it:lo-split}, $m_v\in\mathfrak l_v$ has two eigenvalues $e$ and $e+1$ on $\mathcal R_{\chi,v}$, with trace $0$; so $-1<e<0$, and $m_v$ is injective, while it kills a trivial submodule. A one-dimensional module of the semisimple algebra $\mathfrak l_v$ is trivial.

\labelcref{it:lo-list} Take $\sigma$ as in (ii) and $m=m_v$. By \cref{lem:active}\labelcref{it:active-ad}, $\operatorname{ad}m$ has eigenvalues in $\{-1,0,1\}$ on $\Lie H_v$, and by (i) $m$ is semisimple, with exactly two eigenvalues, differing by $1$, on each $\mathcal R_{\chi,v}$. Hence \cref{lem:match-types} applies to $\Lie H_v$ and $x=m$: $H_v$ is not exceptional, and the $\mathcal R_{\chi,v}$ are among the modules listed there for the node $s$ of $m$. By (i), $d(\sigma\mu_0)(1)$ acts on $\mathcal R_\chi$ as $m$ on $\mathcal R_{\chi,v}$ plus a scalar, with eigenvalues $0$ and $1$. As $\mathcal R_\chi$ is a sum of irreducible representations of $\MT(A_{t_0})$ of blocks meeting $\chi$, on each of which the proportion of the eigenvalue $1$ is $\mathsf r_\sigma(b)$ or $1-\mathsf r_\sigma(b)$ according to the eigenvalue of $F_0$ (if $f$ is a primitive idempotent of $bM$, which commutes with $\MT(A_{t_0})$, then $f\sigma(F_0)$ is the eigenspace of $d(\sigma\mu_0)(1)$ in $fV$ for that eigenvalue), the proportion of the larger eigenvalue of $m$ on $\mathcal R_{\chi,v}$ is the same for all $\chi\in\mathcal K$ with $v\in I_\chi$. If $\tilde H_v=\SL(\mathcal Q)$, $n=\dim\mathcal Q$, this proportion is $i/n$ on $\wedge^i\mathcal Q$ if $s=1$ and $(n-i)/n$ if $s=n-1$; so for $s\in\{1,n-1\}$ all the $\mathcal R_{\chi,v}$ are one $\wedge^i\mathcal Q$, and otherwise they are $\mathcal Q$ or $\mathcal Q^*$. In types $B$ and $C$ the list has one module, and in type $D_l$, $l\ge5$, it has the two half-spin representations or the vector one. In type $D_4$ it has two of the three representations of dimension $8$, the vector and the half-spin ones, which automorphisms of $\tilde H_v$ permute in any way \cite[\S2.4]{Bae02}; so one carries the $\mathcal R_{\chi,v}$ to the vector representation if they are isomorphic, and to the two half-spin ones otherwise.

Suppose now that $\mathcal R_{\chi,v}=\wedge^i\mathcal Q$ with $1<i<n-1$. Then $s\in\{1,n-1\}$, and by \cref{lem:weight-A} $m$ acts on $\mathcal Q$ with an eigenvalue $\pm(n-1)/n$ on a line $\ell$ and $\mp1/n$ on a hyperplane $\ell'$. As $\mathfrak l_v$ is semisimple, $m$ has trace $0$ on every $\mathfrak l_v$-submodule $U$ of $\mathcal Q$; such a $U$ is the sum of its intersections with $\ell$ and $\ell'$, so $U=0$ or $U=\mathcal Q$, and $\mathfrak l_v=\mathfrak{sl}(\mathcal Q)$ by \cref{lem:gl-gen}\labelcref{it:gl-gen-sl}.
\end{proof}

\emph{Factors of spin kind.} Let $v$ be a factor of spin kind. Then $\tilde H_v=\operatorname{Spin}(\mathcal Q)$ and $\Lie H_v=\mathfrak{so}(\mathcal Q)$, where $\mathcal Q$ has a nondegenerate invariant symmetric bilinear form $(\ ,\ )$ and dimension $n=2l+1\ge7$ or $n=2l\ge8$, as in smaller dimensions the spin and half-spin representations are the standard representations of $\SL_2$, $\Sp_4$ and $\SL_4$ and their duals. We use the set-up before \cref{lem:clifford} for $\mathcal Q$, with $k=\C$, and \cref{lem:clifford}: $\tilde H_v$ acts on $S$ through $\mathrm{Cl}^0$, each $h\in\tilde H_v(\C)$ by an element also written $h$, with $hxh^{-1}=\bar hx$ for $x\in\mathcal Q$, where $\bar h$ is the image of $h$ in $\operatorname{SO}(\mathcal Q)$ (\cref{lem:clifford}\labelcref{it:cl-spin}); and each $\mathcal R_{\chi,v}$ is the spin representation $S$, for odd $n$, or one of the half-spin representations $S_+$ and $S_-$, for even $n$.

\begin{lemma}\label{lem:spin-place}
Let $v$ be a factor of spin kind. Then $\mathcal Q$ is the orthogonal sum of $\mathcal Q_0=\mathcal Q^{\mathfrak l_v}$ and of nondegenerate subspaces $\mathcal Q_1,\dots,\mathcal Q_r$ of dimension at least $3$, the \emph{real cells} at $v$, which are irreducible and pairwise non-isomorphic $\mathfrak l_v$-modules, and $\mathfrak l_v=\bigoplus_i\mathfrak{so}(\mathcal Q_i)$. Together with fixed lines that split $\mathcal Q_0$, they are the cells of $\mathfrak l_v$ in the sense of \cref{lem:spin-cells}\labelcref{it:sc-cells}, which we call the \emph{cells} at $v$.
\end{lemma}

\begin{proof}
For an automorphism $\sigma$ of $\C$ let $m_{\sigma,v}$ be the component at $v$ of $d(\sigma\mu_0)(1)$, as in \cref{lem:local}\labelcref{it:lo-split}. As $d(\sigma\mu_0)(1)\in\mathfrak m$, $m_{\sigma,v}\in\mathfrak l_v$ by \cref{lem:local}\labelcref{it:lo-split}; and if $m_{\sigma,v}\ne0$, it is semisimple, with exactly two eigenvalues, differing by $1$, on each $\mathcal R_{\chi,v}$, by \cref{lem:active}\labelcref{it:active-irr}, applied to the $\mathcal R_\chi$, so that it is some $u\wedge w$ with $u,w$ isotropic and $(u,w)=1$, by \cref{lem:spin-coweight}, applied to the $\mathcal R_{\chi,v}$.

As $\mathfrak l_v$ is semisimple and generated by the $m_{\sigma,v}$, by \cref{lem:local}\labelcref{it:lo-split}, \cref{lem:spin-cells}\labelcref{it:sc-many} gives the assertion.
\end{proof}

\emph{Adapted bases.} Let $v$ be a factor of spin kind. We call a cell \emph{even} or \emph{odd} according to its dimension, so that the fixed lines are odd cells; let $a$ be the number of odd cells, so that $a\equiv n\bmod 2$. In each cell choose a Witt basis $f_{\pm j}$ of a subspace of codimension at most $1$, the indices $j>0$ being the \emph{coordinates} of the cell, and for an odd cell a unit vector orthogonal to it. These unit vectors are $a$ orthonormal vectors; group them into pairs $(x,x')$, each giving vectors $f_{\pm j}$ with $f_j=\frac12(x+ix')$ and $f_{-j}=x-ix'$, and take the remaining one as $f_0$ if $a$ is odd. This gives a Witt basis of $\mathcal Q$, which we call \emph{adapted}. The weights of $\mathfrak l_v$, for the Cartan subalgebra spanned by the $f_j\wedge f_{-j}$ at the coordinates of the cells, are the restrictions to these coordinates of the weights in \cref{lem:clifford}\labelcref{it:cl-spin}.

\begin{lemma}\label{lem:spin-branch}
Let $v$ be a factor of spin kind with an adapted Witt basis, and $\mathcal R$ one of $S$, $S_+$, $S_-$. For a function $\zeta$ from the set of even cells to $\{\pm1\}$, let $\mathcal R_\zeta$ be the span of the $f_A\in\mathcal R$ whose weight has, at the coordinates of each even cell $\mathcal Q_i$, an even number of minus signs if $\zeta(i)=1$ and an odd number if $\zeta(i)=-1$. Then $\mathcal R=\bigoplus_\zeta\mathcal R_\zeta$, and each nonzero $\mathcal R_\zeta$ is the isotypic component of an irreducible $\mathfrak l_v$-module $\mathcal Y_\zeta$ whose weights have multiplicity one; the $\mathcal Y_\zeta$ are pairwise non-isomorphic. If $a\ge1$, every $\mathcal R_\zeta$ is nonzero, and $\mathcal Y_\zeta$ has multiplicity $2^{\lfloor(a-1)/2\rfloor}$ in it. If $a=0$, that is, if all cells are even, the multiplicity is $1$, the product of the values of $\zeta$ is the same for all $\zeta$ with $\mathcal R_\zeta\ne0$, and it is not the same for $S_+$ as for $S_-$; so $S_+$ and $S_-$ have no irreducible $\mathfrak l_v$-submodule in common.
\end{lemma}

\begin{proof}
A vector of an even cell $\mathcal Q_i$ maps each $f_A$ to a combination of the $f_B$ such that $B$ and $A$ differ at exactly one index, a coordinate of $\mathcal Q_i$. A vector of an odd cell is a combination of the $f_{\pm j}$ at its coordinates and of its unit vector, which is a combination of $f_0$ and of the $f_{\pm j}$ at indices that are not coordinates of cells; so it maps $f_A$ to a combination of the $f_B$ such that $B$ and $A$ agree at the coordinates of the even cells. So $\mathfrak{so}(\mathcal Q_i)$, spanned by the $xy-yx$ with $x,y\in\mathcal Q_i$, preserves each $\mathcal R_\zeta$. The Weyl group of $\mathfrak l_v$ permutes the coordinates of each cell and changes their signs, an even number of them in an even cell; so the weights of $\mathcal R_\zeta$ form one orbit, and as the weights of an irreducible submodule form a union of orbits, every irreducible submodule of $\mathcal R_\zeta$ has as highest weight the dominant element of this orbit. So $\mathcal R_\zeta$ is isotypic, of a type $\mathcal Y_\zeta$, and different $\zeta$ give different types. All weights of $\mathcal R_\zeta$ have the same multiplicity, the number of $f_A\in\mathcal R$ with given signs at the coordinates of the cells; as the highest weight of $\mathcal Y_\zeta$ has multiplicity one in $\mathcal Y_\zeta$, this is the multiplicity of $\mathcal Y_\zeta$ in $\mathcal R_\zeta$, and the weights of $\mathcal Y_\zeta$ have multiplicity one. These $f_A$ correspond to the subsets of the $\lfloor a/2\rfloor$ indices that are not coordinates of cells, all of them for odd $n$ and those of one parity for even $n$; so their number is $2^{\lfloor(a-1)/2\rfloor}$ if $a\ge1$. If $a=0$, every index is a coordinate of an even cell, so it is $1$, and $(-1)^{l-|A|}$, which is $(-1)^l$ on $S_+$ and $(-1)^{l+1}$ on $S_-$, is the product of the values of $\zeta$ on $\mathcal R_\zeta$.
\end{proof}

\begin{lemma}\label{lem:spin-volume}
Let $v$ be a factor of spin kind with $n=2l$, and for $j\ge0$ let $\mathrm{Cl}_j\subset\mathrm{Cl}$ be the span of the products of $j$ pairwise orthogonal vectors.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:sv-hom} With $\tilde H_v$ acting by conjugation, $\Hom(S_+,S_-)$ and $\Hom(S_-,S_+)$ are the direct sums of the spaces $\mathrm{Cl}_j|_{S_+}$, respectively $\mathrm{Cl}_j|_{S_-}$, of restrictions to $S_\pm$ of elements of $\mathrm{Cl}_j$, for odd $j\le l$, which are irreducible and pairwise non-isomorphic. The trace form $(x,y)\mapsto\Tr(yx)$ pairs $\mathrm{Cl}_j|_{S_+}$ with $\mathrm{Cl}_{j'}|_{S_-}$ trivially for $j\ne j'$, and perfectly for $j=j'$, so that $\mathrm{Cl}_j|_{S_-}$ is dual to $\mathrm{Cl}_j|_{S_+}$.
\item\label{it:sv-nu} Let $\nu\in\mathrm{Cl}$ be the product of an orthogonal basis of an odd cell, of dimension $d$, and $j_0=\min(d,n-d)$. Then $\nu^2$ is a nonzero scalar, $\nu$ commutes with $\mathfrak l_v$ and exchanges $S_+$ and $S_-$, and for every nonzero $\mathfrak l_v$-submodule $U$ of $S_\pm$ and every $\mathfrak l_v$-equivariant projection $p$ of $S_\pm$ onto $U$, the component of $\nu p$ in $\mathrm{Cl}_{j_0}|_{S_\pm}$ is nonzero.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:sv-hom} By \cref{lem:clifford}\labelcref{it:cl-wedge}, $\mathrm{Cl}_j=\Lambda^j$, and with the projections $p_\pm$ of \cref{lem:clifford}\labelcref{it:cl-alg}, $\mathrm{Cl}_j|_{S_\pm}$ is $\Lambda^jp_\pm$, restricted to $S_\pm$. By \cref{lem:clifford}\labelcref{it:cl-sector}, $\Hom(S_\pm,S_\mp)$ is the direct sum of the $\Lambda^jp_\pm$, $j<l$ odd, and, if $l$ is odd, of $\Lambda^l_\pm$, which are irreducible and pairwise non-isomorphic; and $\Lambda^lp_\pm=\Lambda^l_\pm$, as $xp_\pm=x$ for $x\in\Lambda^l_\pm$ and $xp_\pm=0$ for $x\in\Lambda^l_\mp$. The trace form is nondegenerate and invariant. For $x\in\Lambda^j$ and $y\in\Lambda^{j'}$ with $j,j'\le l$ odd, $p_-x=xp_+$, so by \cref{lem:clifford}\labelcref{it:cl-trace}
\[
\Tr(yp_-\,xp_+)=\Tr_{S_+}(yx)=2^{l-1}\bigl((yx)_0+(y\,x\Omega)_0\bigr),
\]
with $x\Omega\in\Lambda^{2l-j}$; as $j'\ne2l-j$ unless $j=j'=l$, this vanishes for $j\ne j'$, by the orthogonality in \cref{lem:clifford}\labelcref{it:cl-trace}. So $\mathrm{Cl}_j|_{S_+}$ pairs trivially with $\mathrm{Cl}_{j'}|_{S_-}$ for $j\ne j'$, hence perfectly for $j=j'$, the form being nondegenerate.

\labelcref{it:sv-nu} Let $\nu=e_1\cdots e_d$ for an orthogonal basis $(e_j)$ of the odd cell. Then $\nu^2=\pm\prod_j(e_j,e_j)\ne0$. A vector of the cell commutes with $\nu$, as it anticommutes with an even number $d-1$ of the factors, and a vector orthogonal to it anticommutes with $\nu$; as each other cell is orthogonal to it, $\nu$ commutes with the products of two vectors of a cell, hence with $\mathfrak l_v$ (\cref{lem:spin-place}). As $\nu$ is odd and invertible, it exchanges $S_+$ and $S_-$. As $\nu\in\mathrm{Cl}_d$, its restriction to $S_\mp$ lies in $\mathrm{Cl}_d|_{S_\mp}=\mathrm{Cl}_{j_0}|_{S_\mp}$. Now $\Tr(\nu\cdot\nu p)=\nu^2\Tr p=\nu^2\dim U\ne0$, and by \labelcref{it:sv-hom} only the component of $\nu p$ in $\mathrm{Cl}_{j_0}|_{S_\pm}$ contributes to it.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:common}
Suppose that $\mathcal K$ is balanced, and let $v\in I_{\mathcal K}=\bigcap_{\chi\in\mathcal K}I_\chi$. By \cref{lem:local}\labelcref{it:lo-split} for $\mathcal K'=\mathcal K$, the irreducible representations of $\MT(A_{t_0})$ in $\mathcal R_\chi$ are, up to isomorphism, the $U_v\otimes U^v$ with $U_v$ an irreducible $\mathfrak l_v$-submodule of $\mathcal R_{\chi,v}$ and $U^v$ an irreducible submodule of $\mathcal R_\chi^v=\bigotimes_{u\in I_\chi\smallsetminus\{v\}}\mathcal R_{\chi,u}$ for $\mathfrak e^v=\bigoplus_{u\in I_{\mathcal K}\smallsetminus\{v\}}\mathfrak l_u\oplus\mathfrak e$; so a block $b$ meeting $\chi$ determines the class of $U_v$, its \emph{type at $v$}, and that of $U^v$, its \emph{type off $v$}.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:cm-type} Some type at $v$ occurs in $\mathcal R_{\chi,v}$ for every $\chi\in\mathcal K$.
\item\label{it:cm-scalar} Let $\chi,\chi'\in\mathcal K$, and $b,b'$ blocks meeting both, with the same type off $v$. Then $\mathsf k_{b,\chi}/\mathsf k_{b,\chi'}=\mathsf k_{b',\chi}/\mathsf k_{b',\chi'}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:cm-type} If the $\mathcal R_{\chi,v}$ are isomorphic, any type of one of them will do. Otherwise there are two classes (\cref{lem:local}\labelcref{it:lo-list}), and as $\mathcal K$ is connected some block meets $\chi_1$ and $\chi_2$ in different classes; its type at $v$ occurs in both.

\labelcref{it:cm-scalar} We say that an $\mathfrak l_v$-map is supported on a type if it vanishes on the isotypic components of the other types. Fix copies of the common type off $v$ in $\mathcal R^v_{\chi'}$ and in $\mathcal R^v_\chi$, and a unitary isomorphism $z$ between them, extended by $0$. For $x_v\in\Hom_{\mathfrak l_v}(\mathcal R_{\chi',v},\mathcal R_{\chi,v})$ supported on the type of $b$, $x=x_v\otimes z$ is a letter of $b$ from $\chi'$ to $\chi$, as $\mathfrak m$ acts on $\Hom(\mathcal R_{\chi'},\mathcal R_\chi)$ through $\mathfrak l_v\oplus\mathfrak e^v$ (\cref{lem:local}\labelcref{it:lo-split}); for $y_v\in\Hom_{\mathfrak l_v}(\mathcal R_{\chi,v},\mathcal R_{\chi',v})$ supported on the type of $b'$, $y=y_v\otimes z^*$ is a letter of $b'$ from $\chi$ to $\chi'$. For $h\in\tilde H_v(\C)$, $\Tr(xhyh^{-1})=\Tr(x_vhy_vh^{-1})\Tr(zz^*)$ with $\Tr(zz^*)>0$, and the eigenvalue of $xhyh^{-1}$ is $(\mathsf k_{b,\chi}/\mathsf k_{b,\chi'})(\mathsf k_{b',\chi'}/\mathsf k_{b',\chi})$; so by \eqref{eq:holonomy-words} it suffices that $f(h)=\Tr(x_vhy_vh^{-1})$ does not vanish on $\tilde H_v(\C)$. The trace form pairs the isotypic component of $\Hom(\mathcal R_{\chi',v},\mathcal R_{\chi,v})$ of an irreducible representation $R$ of $\tilde H_v$ with that of $\Hom(\mathcal R_{\chi,v},\mathcal R_{\chi',v})$ of $R^*$, and $f$ is the sum over $R$ of matrix coefficients of the components $x_R$ and $y_{R^*}$. Matrix coefficients of non-isomorphic irreducible representations are linearly independent, so $f\ne0$ if, for some $R$ of multiplicity one, $x_R\ne0$ and $y_{R^*}\ne0$.

If $\mathcal R_{\chi,v}\cong\mathcal R_{\chi',v}$, of dimension $d$, let $\iota\colon\mathcal R_{\chi',v}\to\mathcal R_{\chi,v}$ be an $\tilde H_v$-isomorphism, $x_v=\iota p_1$ and $y_v=\iota^{-1}p_2$, with $p_1$ and $p_2$ projections onto irreducible $\mathfrak l_v$-submodules of $\mathcal R_{\chi',v}$ and $\mathcal R_{\chi,v}$ of the types of $b$ and $b'$. The trivial representation has multiplicity one, and the components there are $(\Tr p_1/d)\iota$ and $(\Tr p_2/d)\iota^{-1}$, both nonzero.

If they are the two half-spin representations of a group of type $D$, exchanging $\chi$ and $\chi'$ we may take $\mathcal R_{\chi',v}=S_+$ and $\mathcal R_{\chi,v}=S_-$. As the type of $b$ at $v$ occurs in both, $a\ge1$ at $v$ by \cref{lem:spin-branch}, so there is an odd cell; let $\nu$ and $j_0$ be as in \cref{lem:spin-volume}\labelcref{it:sv-nu}. Let $p_1$ and $p_2$ be $\mathfrak l_v$-equivariant projections of $S_+$ and $S_-$ onto irreducible submodules of the types of $b$ and $b'$, and put $x_v=\nu p_1$ and $y_v=\nu p_2$, which are $\mathfrak l_v$-maps supported on these types, as $\nu$ commutes with $\mathfrak l_v$. By \cref{lem:spin-volume}, $R=\mathrm{Cl}_{j_0}|_{S_+}$ has multiplicity one in $\Hom(S_+,S_-)$, the isotypic component of $R^*$ in $\Hom(S_-,S_+)$ is $\mathrm{Cl}_{j_0}|_{S_-}$, and $x_R$ and $y_{R^*}$ are nonzero; so $f\ne0$.

Otherwise, by \cref{lem:local}\labelcref{it:lo-list}, $\tilde H_v=\SL(\mathcal Q)$, $n=\dim\mathcal Q\ge3$, and exchanging $\chi$ and $\chi'$ we may take $\mathcal R_{\chi,v}=\mathcal Q$ and $\mathcal R_{\chi',v}=\mathcal Q^*$. Then $\Hom(\mathcal Q^*,\mathcal Q)=\mathcal Q\otimes\mathcal Q$ is the sum of the non-isomorphic irreducible representations $\operatorname{Sym}^2\mathcal Q$ and $\wedge^2\mathcal Q$, paired with $\operatorname{Sym}^2\mathcal Q^*$ and $\wedge^2\mathcal Q^*$, and the component of $x_v$ in $\operatorname{Sym}^2\mathcal Q$ vanishes if and only if $x_v^{\mathsf T}=-x_v$, where $x_v^{\mathsf T}\colon\mathcal Q^*\to\mathcal Q$ is the transpose. Let $\mathcal X$ be the type of $b$ at $v$; then $\mathcal X$ and $\mathcal X^*$ occur in $\mathcal Q$, and $x_v^{\mathsf T}$ is supported on $\mathcal X^*$. If $\mathcal X\not\cong\mathcal X^*$, $x_v\ne\pm x_v^{\mathsf T}$ for $x_v\ne0$. If $\mathcal X\cong\mathcal X^*$ with multiplicity $m\ge2$ in $\mathcal Q$, the $\mathfrak l_v$-maps $x_v$ supported on $\mathcal X$ form a space $M_m(\C)$ on which transposition is $T\mapsto\pm T^{\mathsf T}$, and we take $T$ neither symmetric nor alternating. In both cases both components of $x_v$ are nonzero, and $f\ne0$ for any nonzero $y_v$. The same holds with $b$ and $b'$ exchanged.

There remains the case in which the types $\mathcal X$ of $b$ and $\mathcal X'$ of $b'$ at $v$ are self-dual and of multiplicity one in $\mathcal Q$. Then $x_v$ maps $\mathcal X^*\subset\mathcal Q^*$ isomorphically onto $\mathcal X$ and kills the other submodules, $y_v$ maps $\mathcal X'$ onto $\mathcal X'^*$, $x_v^{\mathsf T}=\pm x_v$ and $y_v^{\mathsf T}=\pm y_v$.

If the signs agree, the components of $x_v$ and $y_v$ lie in paired summands, and $f\ne0$. Otherwise $\mathcal X\not\cong\mathcal X'$, as the invariant bilinear forms on a self-dual irreducible representation are all symmetric or all alternating, so $\mathcal X\perp\mathcal X'$, as non-isomorphic $\mathfrak l_v$-submodules are orthogonal, $\mathfrak l_v$ being stable under the adjoint; and exchanging $b$ with $b'$, $\chi$ with $\chi'$ and $\mathcal Q$ with $\mathcal Q^*$ if necessary, $x_v^{\mathsf T}=x_v$. As $\dim\mathcal X\ge2$ and $\dim\mathcal X'\ge2$ (\cref{lem:local}\labelcref{it:lo-nontriv}), and a nonzero bilinear form on a Hermitian space of dimension at least $2$ is nonzero on some orthonormal pair, applied to the bilinear forms defined by $x_v$ on $\mathcal X^*$, with the dual Hermitian form, and by $y_v$ on $\mathcal X'$, there are orthonormal $u_1,u_2\in\mathcal X$ and $u'_1,u'_2\in\mathcal X'$, with dual vectors $u_j^*,u'^*_j$ for an orthonormal basis of $\mathcal Q$ adapted to $\mathcal X\oplus\mathcal X'\oplus(\mathcal X\oplus\mathcal X')^\perp$, such that $u_1^*(x_vu_2^*)\ne0$ and $(y_vu'_1)(u'_2)\ne0$.

Let $h\in\SL(\mathcal Q)$ be unitary, with $hu_j=c_ju_j+s_ju'_j$ and $hu'_j=-s_ju_j+c_ju'_j$ for $j=1,2$, real $c_j,s_j\ne0$ with $c_j^2+s_j^2=1$ and $c_1^2\ne c_2^2$, fixing the other basis vectors. Let $p$ and $p'$ be the orthogonal projections of $\mathcal R_\chi$ onto $\mathcal X\otimes\mathcal R_\chi^v$ and $\mathcal X'\otimes\mathcal R_\chi^v$, sums of neutral letters, and $p^h=hph^{-1}$. On $\mathcal X$, $pp^hp$ is diagonal, with eigenvalue $c_j^2$ at $u_j$ and $1$ at the other basis vectors; for a polynomial $g_j$ with $g_j(c_j^2)=1$ and $g_j=0$ at $0$, $1$ and $c_{3-j}^2$, $T_1=p'p^hg_1(pp^hp)$ is $c_1s_1$ times the map that sends $u_1$ to $u'_1$ and the other basis vectors to $0$, tensored with the identity of $\mathcal R^v_\chi$. On $\mathcal R_{\chi'}$, let $q$ and $q'$ be the orthogonal projections onto $\mathcal X^*\otimes\mathcal R^v_{\chi'}$ and $\mathcal X'^*\otimes\mathcal R^v_{\chi'}$ and $q^h=hqh^{-1}$; as the matrix of $h$ in the orthonormal basis is real and orthogonal, $h$ acts on $\mathcal Q^*$ with the same matrix in the dual basis, and $T_2=g_2(qq^hq)q^hq'$ is $c_2s_2$ times the map that sends $u'^*_2$ to $u_2^*$ and the other basis vectors to $0$, tensored with the identity of $\mathcal R^v_{\chi'}$. So $xT_2yT_1$ is a linear combination of words at $h$ with the eigenvalue of $xhyh^{-1}$, and its trace is $c_1s_1c_2s_2\,(y_vu'_1)(u'_2)\,u_1^*(x_vu_2^*)\Tr(zz^*)\ne0$, and \eqref{eq:holonomy-words} gives the assertion.
\end{proof}

\emph{Bases.} The space $\mathfrak k$ of skew-Hermitian elements of $[\mathfrak m,\mathfrak m]$ is a compact real form of it, by \cref{lem:star}\labelcref{it:star-simple}, as $[\mathfrak m,\mathfrak m]$ is semisimple and, by \cref{lem:unitary}\labelcref{it:unitary-G}, stable under ${}^*$. For each simple ideal $\mathfrak s$ of $[\mathfrak m,\mathfrak m]$ fix a maximal abelian subalgebra $\mathfrak t_{\mathfrak s}$ of $\mathfrak s\cap\mathfrak k$, positive roots for $\mathfrak t_{\mathfrak s}\otimes\C$ and, in each irreducible $\mathfrak s$-module that occurs, an orthonormal basis of weight vectors; let $T_{\mathfrak s}$ be the compact torus with Lie algebra $\mathfrak t_{\mathfrak s}$ in the simply connected group $\tilde S_{\mathfrak s}$ with Lie algebra $\mathfrak s$, whose characters include the weights. By \cref{lem:local}\labelcref{it:lo-split} for $\mathcal K'=\{\chi\}$, $\mathfrak s$ acts on $\mathcal R_\chi$ through at most one factor, its \emph{location} in $\chi$, and by the same lemma for $\{\chi,\chi'\}$ its locations in $\chi$ and in $\chi'$ agree if one of them is in $I_\chi\cap I_{\chi'}$. We use only the irreducible $\MT(A_{t_0})$-submodules of $\mathcal R_\chi$ of the form $U=\bigotimes_{v\in I_\chi}U_v$, with $U_v$ an irreducible $\mathfrak l_v$-submodule of $\mathcal R_{\chi,v}$, the tensor product of irreducible modules of the $\mathfrak s$ located at $v$; every block meeting $\chi$ has such a submodule. We give $U_v$ and $U$ the product bases, transported from the fixed ones by unitary isomorphisms, and call the products of the highest and of the lowest weight vectors the \emph{highest} and the \emph{lowest vector}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:spin-rotation}
Let $v$ be a factor of spin kind. There is a unitary $g_v\in\tilde H_v(\C)$ with the following property. Let $\mathcal R$ be one of the $\mathcal R_{\chi,v}$; the irreducible $\mathfrak l_v$-submodules of $\mathcal R$ of a given type form a complex projective space, of dimension one less than the multiplicity of the type. There is a closed subset with empty interior of the product of these spaces over the types, empty if every multiplicity is $1$, as when $a\le2$, such that the following holds for every family of submodules outside it, one of each type. Let $U$ and $U'$ be two of them, with orthogonal projections $p_U$ and $p_{U'}$. If $U=U'$, then $p_Ug_v^{\pm1}p_{U'}$ is a nonzero multiple of $p_U$; otherwise it maps the basis vectors of $U'$ bijectively to nonzero multiples of those of $U$, the highest vector to a multiple of the highest and the lowest to a multiple of the lowest.
\end{lemma}

\begin{proof}
\emph{Frame.} Let $\langle\ ,\ \rangle$ be a Hermitian inner product on $\mathcal Q$ invariant under the compact form of $\tilde H_v$, and $J$ the antilinear map with $(x,y)=\langle x,Jy\rangle$. It commutes with the compact form, and $J^2$ is linear, commutes with the compact form and satisfies $\langle x,J^2x\rangle=(x,Jx)=\langle Jx,Jx\rangle$; so by Schur's lemma $J^2$ is a positive scalar, and we scale $(\ ,\ )$ so that $J^2=1$. Then $\mathcal Q_\R=\{x:Jx=x\}$ is a real form of $\mathcal Q$, on which $(\ ,\ )$ and $\langle\ ,\ \rangle$ agree and are real and positive definite. The compact form preserves $\mathcal Q_\R$, so its Lie algebra is $\mathfrak{so}(\mathcal Q_\R)$, which has the same dimension. The projection of $\mathfrak k$ to $\Lie H_v$ consists of skew-Hermitian elements, so it lies in $\mathfrak{so}(\mathcal Q_\R)$, and it spans $\mathfrak l_v$; so $\mathfrak l_v$ is stable under the adjoints for $\langle\ ,\ \rangle$ and for the Hermitian form of $\mathcal R$, and non-isomorphic $\mathfrak l_v$-submodules of $\mathcal Q$ or of $\mathcal R$ are orthogonal. In particular the isotypic components $\mathcal Q_0,\dots,\mathcal Q_r$ of $\mathcal Q$ (\cref{lem:spin-place}) are orthogonal for $\langle\ ,\ \rangle$, and as $\langle x,Jy\rangle=(x,y)=0$ for $x\in\mathcal Q_k$ and $y\in\mathcal Q_i$, $k\ne i$, $J\mathcal Q_i=\mathcal Q_i$. So $\mathcal Q_{i,\R}=\mathcal Q_i\cap\mathcal Q_\R$ is a real form of $\mathcal Q_i$, and the projection of $\mathfrak k$, a real form of $\mathfrak l_v$ contained in $\bigoplus_{i=1}^r\mathfrak{so}(\mathcal Q_{i,\R})$, is equal to it.

The projection maps the sum of the $\mathfrak s$ located at $v$ isomorphically onto $\mathfrak l_v$, its kernel on $[\mathfrak m,\mathfrak m]$ being the sum of the other simple ideals; so the projections of their $\mathfrak t_{\mathfrak s}$ form a maximal abelian subalgebra $\mathfrak t_v$ of $\bigoplus_{i=1}^r\mathfrak{so}(\mathcal Q_{i,\R})$, and their positive roots give positive roots for $\mathfrak t_v\otimes\C$, for which the basis vectors of the submodules of $\mathcal R$ are weight vectors, the highest and the lowest vectors having the highest and the lowest weights.

By the normal form of commuting skew-symmetric matrices, $\mathfrak t_v$ consists of the elements of $\bigoplus_{i=1}^r\mathfrak{so}(\mathcal Q_{i,\R})$ that preserve the planes of an orthogonal decomposition of each $\mathcal Q_{i,\R}$ into planes and, if $\dim\mathcal Q_i$ is odd, a line, which they kill. For an orthonormal basis $x,x'$ of such a plane, $\frac12(x+ix')$ and $x-ix'$ span the weight lines of $\mathfrak t_v\otimes\C$ in its complexification. Taking them as $f_j$ and $f_{-j}$, unit vectors of the lines of the odd real cells and an orthonormal basis of $\mathcal Q_0$ in $\mathcal Q_\R$, whose lines we take as the fixed lines, and pairs $(x,x')$ of these vectors as in the adapted bases, we obtain an adapted Witt basis whose Cartan subalgebra is $\mathfrak t_v\otimes\C$. Reordering the planes of a cell and exchanging $x$ and $x'$, which exchanges the lines of $f_j$ and $f_{-j}$, realize every signed permutation of the coordinates of the cell; as the Weyl group acts transitively on the sets of positive roots, by signed permutations, we may take as positive roots of $\mathfrak{so}(\mathcal Q_i)$ those whose first nonzero coordinate, in the order of the coordinates of $\mathcal Q_i$, is positive.

\emph{Motion.} For an even cell $\mathcal Q_i$ let $e_i=f_j+\frac12f_{-j}$ for its last coordinate $j$. It is the vector $x$ of the plane, a unit vector of $\mathcal Q_\R$, and the reflection in $e_i$ exchanges the lines of $f_j$ and $f_{-j}$ and fixes the other vectors of the Witt basis. If $a\ge1$, let $e_0\in\mathcal Q_\R$ be the unit vector of an odd cell; the reflection in $e_0$ preserves every cell and fixes the $f_{\pm j}$ at the coordinates of cells. For orthonormal $x,y\in\mathcal Q_\R$, $(xy)^2=-1$ and $xy$ is the image of $2\,x\wedge y\in\mathfrak{so}(\mathcal Q_\R)$, so $\frac1{\sqrt2}(1+xy)=\exp(\frac\pi2x\wedge y)$ lies in the compact form. Let $g_v$ be the product, in a fixed order, of the $\frac1{\sqrt2}(1+e_ie_0)$ over the even cells $\mathcal Q_i$ if $a\ge1$, and, if $a=0$, of the $\frac1{\sqrt2}(1+e_ie_{i'})$ over the edges $\{i,i'\}$ of a tree whose vertices are the cells; it is unitary. As $(1+xy)(1-xy)=2$, $g_v^{-1}$ is the product of the $\frac1{\sqrt2}(1-e_ie_0)$, respectively $\frac1{\sqrt2}(1-e_ie_{i'})$, in the reverse order. For a set $\Delta$ of even cells, of even cardinality if $a=0$, let $e_\Delta$ be the product of the $e_i$, $i\in\Delta$, in a fixed order, and $z_\Delta=e_\Delta e_0^{|\Delta|}$ if $a\ge1$, $z_\Delta=e_\Delta$ if $a=0$. As the $e_i$ and $e_0$ anticommute and square to $1$, expanding the products shows that $g_v$ and $g_v^{-1}$ are linear combinations of the $z_\Delta$ in which each $z_\Delta$ occurs once, with a nonzero coefficient. If $a\ge1$, the factors $e_ie_0$, $i\in\Delta$, give $\pm z_\Delta$. If $a=0$, a set of edges gives $\pm z_\Delta$ with $\Delta$ the set of its vertices of odd degree, and this map from the sets of edges to the sets of cells of even cardinality is linear over $\mathbf F_2$ and injective, as a nonempty set of edges of a tree has a vertex of degree $1$, hence bijective, the tree having one edge fewer than vertices.

As $xyx^{-1}$ is minus the reflection of $y$ in $x$ for a unit vector $x$ and $y\in\mathcal Q$, and $z_\Delta$ is the product of an even number of the $e_i$ and $e_0$, conjugation by $z_\Delta$ acts on $\mathcal Q$ and on $\mathfrak{so}(\mathcal Q)$ through the product of the reflections in these vectors. This product preserves each cell, so it preserves $\mathfrak l_v$ and $\mathfrak t_v\otimes\C$, and it acts on weights by negating the last coordinates of the cells in $\Delta$; we write $\lambda^\Delta$ for the image of a weight $\lambda$. It preserves the set of positive roots, as every root of an even cell has two nonzero coordinates, so that negating the last one does not change the sign of the first. So $z_\Delta$ maps a weight vector of weight $\lambda$ to one of weight $\lambda^\Delta$, and highest and lowest weight vectors to highest and lowest weight vectors; and as it is even, with inverse $\pm z_\Delta$, \cref{lem:spin-branch} shows that it maps $\mathcal R_\zeta$ onto $\mathcal R_{\zeta^\Delta}$, where $\zeta^\Delta$ is $\zeta$ with the signs at $\Delta$ changed.

\emph{Compressions.} Let $U\subset\mathcal R_\zeta$ and $U'\subset\mathcal R_{\zeta'}$ be irreducible submodules, $u$ and $u'$ their highest vectors, and $\Delta$ the set of even cells at which $\zeta$ and $\zeta'$ differ; if $a=0$, $|\Delta|$ is even by \cref{lem:spin-branch}. As the $\mathcal R_\zeta$ are orthogonal, $p_Uz_{\Delta'}p_{U'}=0$ for $\Delta'\ne\Delta$, so $p_Ug_v^{\pm1}p_{U'}$ is a nonzero multiple of $p_Uz_\Delta p_{U'}$. If $U=U'$, this is $p_U$. If $\zeta\ne\zeta'$, $z_\Delta U'\subset\mathcal R_\zeta$ is an irreducible $\mathfrak l_v$-submodule, as conjugation by $z_\Delta$ preserves $\mathfrak l_v$, with highest weight vector $z_\Delta u'$; and $p_U$ maps it to $U$ by $0$ or by an isomorphism, by an isomorphism if $\langle z_\Delta u',u\rangle\ne0$. Then $p_Uz_\Delta p_{U'}$ maps $U'$ isomorphically onto $U$, a weight vector of weight $\lambda$ to one of weight $\lambda^\Delta$, and the highest and the lowest vectors to multiples of the highest and the lowest vectors; as the weights of $U$ and $U'$ have multiplicity one (\cref{lem:spin-branch}), it maps the basis vectors of $U'$ bijectively to nonzero multiples of those of $U$.

\emph{Genericity.} Let $\mathcal M_\zeta$ be the weight space of $\mathcal R_\zeta$ for the highest weight of $\mathcal Y_\zeta$. As $\mathcal R_\zeta$ is a sum of copies of $\mathcal Y_\zeta$, every irreducible submodule of $\mathcal R_\zeta$ meets $\mathcal M_\zeta$ in a line, its highest line, and every nonzero vector of $\mathcal M_\zeta$ generates an irreducible submodule; so the submodules of type $\mathcal Y_\zeta$ form the projective space of $\mathcal M_\zeta$, and $z_\Delta$ maps $\mathcal M_{\zeta'}$ onto $\mathcal M_\zeta$. So the real polynomial function
\[
(u_\zeta)_\zeta\longmapsto\prod_\zeta\|u_\zeta\|^2\prod_{\zeta\ne\zeta'}|\langle z_\Delta u_{\zeta'},u_\zeta\rangle|^2
\]
on $\prod_\zeta\mathcal M_\zeta$, where $\zeta$ and $\zeta'$ run over the functions with $\mathcal R_\zeta\ne0\ne\mathcal R_{\zeta'}$ and $\Delta$ depends on the pair, is a product of nonzero factors, hence nonzero, and it is homogeneous in each $u_\zeta$; the families of submodules whose highest lines are spanned by vectors at which it vanishes therefore form a closed subset with empty interior, outside which the compressions are as asserted. If every multiplicity is $1$, each $\mathcal M_\zeta$ is a line, $z_\Delta\mathcal M_{\zeta'}=\mathcal M_\zeta$, and the function vanishes only where some $u_\zeta$ does; by \cref{lem:spin-branch} the multiplicities are $1$ if $a\le2$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:positions}
Suppose that $\mathcal K$ is balanced, and let $v\notin I_{\mathcal K}$ be a factor in some $I_\chi$, $\chi\in\mathcal K$. There are a unitary $g_v\in\tilde H_v(\C)$ and, for each class of the $\mathcal R_{\chi,v}$, a set of irreducible $\mathfrak l_v$-submodules containing one of each type, the sets for $\mathcal Q$ and $\mathcal Q^*$ dual to each other, with the following property. Let $U$ and $U'$ be two submodules of one set, with orthogonal projections $p_U$ and $p_{U'}$. If $U=U'$, then $p_Ug_v^{\pm1}p_{U'}$ is diagonal with nonzero entries in the basis of $U$. Otherwise it maps the highest vector of $U'$ to a nonzero multiple of that of $U$, the lowest to a nonzero multiple of the lowest, and each other basis vector to $0$ or to a nonzero multiple of a basis vector of $U$ other than the highest, injectively on those not mapped to $0$.
\end{lemma}

\begin{proof}
At an exterior factor there is one submodule, by \cref{lem:local}\labelcref{it:lo-list}, and $g_v=1$. At a defining factor we give, for each class, an orthogonal decomposition into irreducible $\mathfrak l_v$-submodules, the dual one for $\mathcal Q^*$, and $g_v$, such that the assertion holds for any two submodules of one decomposition, with the other basis vectors mapped to $0$ if $U\ne U'$, and take one submodule of each type. At a defining factor with $\tilde H_v=\SL(\mathcal Q)$, take any orthogonal decomposition of $\mathcal Q$, and let $\mathcal P_+$ and $\mathcal P_-$ be the spans of the highest and of the lowest vectors of its submodules; $\mathcal P_+\perp\mathcal P_-$, as each submodule has dimension at least $2$ (\cref{lem:local}\labelcref{it:lo-nontriv}). Let $g_v$ be the scalar multiple of determinant $1$, of modulus $1$, of the map that is a unitary $c_\pm$ with all entries nonzero on $\mathcal P_\pm$, in these bases, and the identity on $(\mathcal P_+\oplus\mathcal P_-)^\perp$. The other basis vectors of a submodule are multiplied by the same scalar, and $g_v^{-1}$ has the same form, with $c_\pm^*$ in place of $c_\pm$, which gives the assertion on $\mathcal Q$; on $\mathcal Q^*$, with the dual decomposition, the highest vectors span the dual of $\mathcal P_-$, on which $g_v$ acts by a multiple of $\bar c_-$, and the lowest ones the dual of $\mathcal P_+$.

At a defining factor with $\tilde H_v=\Sp(\mathcal Q)$, or $\operatorname{Spin}(\mathcal Q)$ acting through $\operatorname{SO}(\mathcal Q)$, scale the invariant bilinear form $(\ ,\ )$ on $\mathcal Q$ so that $(x,y)=\langle x,Jy\rangle$, with $\langle\ ,\ \rangle$ the invariant Hermitian form and $J$ an antilinear isometry commuting with the compact form of $\tilde H_v$; then $J^2=\pm1$, and $J$ maps $\mathfrak l_v$-submodules to $\mathfrak l_v$-submodules and weight vectors of weight $\lambda$ to weight vectors of weight $-\lambda$. Choose the decomposition stable under $J$: for a type $\mathcal X\not\cong\mathcal X^*$, $J$ carries a decomposition of the $\mathcal X$-isotypic component to one of the $\mathcal X^*$-isotypic component; on the isotypic component of a self-dual type $\mathcal X$, $J=J_{\mathcal X}\otimes J'$ with antilinear isometries $J_{\mathcal X}$ of $\mathcal X$ and $J'$ of the multiplicity space, $J'^2=\pm1$, and we take the submodules $\mathcal X\otimes u$ for an orthonormal basis of vectors $u$ with $J'u=u$, or of pairs $u,J'u$. Then $J$ maps the highest vector of a submodule $U$ to a multiple of modulus $1$ of the lowest vector of $JU$, and the span of the other basis vectors to itself. So $(\ ,\ )$ vanishes on $\mathcal P_+\times\mathcal P_+$ and $\mathcal P_-\times\mathcal P_-$, pairs $\mathcal P_+\oplus\mathcal P_-$ trivially with the other basis vectors, and pairs $\mathcal P_+$ with $\mathcal P_-$ by a monomial matrix $B$ with entries of modulus $1$. With $c_+$ unitary with all entries nonzero on $\mathcal P_+$, the map that is $c_+$ on $\mathcal P_+$, $B^{-1}\bar c_+B$ on $\mathcal P_-$ and the identity on the other basis vectors is unitary, preserves $(\ ,\ )$, has determinant $1$ and has an inverse of the same form; let $g_v$ be it, or a lift of it to the compact form of $\operatorname{Spin}(\mathcal Q)$.

At a factor of spin kind, let $g_v$ be as in \cref{lem:spin-rotation}, and take in each class one submodule of each type, outside the closed subset there; the assertion is \cref{lem:spin-rotation}.
\end{proof}

\begin{proposition}\label{prop:cycles}
If $\mathcal K$ is balanced, the holonomy of every cycle in $\mathcal K$ is $1$.
\end{proposition}

\begin{proof}
(1) \emph{Reduction.} For $v\in I_{\mathcal K}$ fix a type $\mathcal X_v$ as in \cref{lem:common}\labelcref{it:cm-type}. If a block $b$ meets $\chi$ and $\chi'$, the block with type $\mathcal X_v$ at $v$ and the same type off $v$ meets them too, as $\mathcal X_v$ occurs in every $\mathcal R_{\chi,v}$, and by \cref{lem:common}\labelcref{it:cm-scalar} the ratio of its scalars at $\chi$ and $\chi'$ is that of $b$. Replacing the blocks at one $v\in I_{\mathcal K}$ at a time, cycles become cycles with the same holonomy, and paths become paths; so we may take every block below of type $\mathcal X_v$ at every $v\in I_{\mathcal K}$. For each $\chi$ and $v\in I_{\mathcal K}$ fix a copy $\mathcal X_v^\chi\subset\mathcal R_{\chi,v}$ of $\mathcal X_v$, and unitary $\mathfrak l_v$-isomorphisms between these copies, compatible with composition. The submodules $U$ below have $U_v=\mathcal X_v^\chi$ for $v\in I_{\mathcal K}$ and $U_v$ in the sets of \cref{lem:positions} at the other factors, transported to each $\mathcal R_{\chi,v}$ of a class by a unitary $\tilde H_v$-isomorphism, and the isometries between them below, extended by $0$, which are letters, are the fixed isomorphisms at the factors in $I_{\mathcal K}$ and map product bases to product bases, up to scalars of modulus $1$, at the other factors.

(2) \emph{The position.} For each simple ideal $\mathfrak s$ and each factor $v$ to which it projects nontrivially, let $\theta_{\mathfrak s,v}\in T_{\mathfrak s}$; we choose $\theta=(\theta_{\mathfrak s,v})$ at the end, in the compact torus $\mathbb T=\prod_{(\mathfrak s,v)}T_{\mathfrak s}$, which is Zariski dense in its complexification. Let $\theta_v\in\tilde H_v(\C)$ be the image of $(\theta_{\mathfrak s,v})_{\mathfrak s}$ under the homomorphism $\prod_{\mathfrak s}\tilde S_{\mathfrak s}\to\tilde H_v$ whose differential is the projection, and $h=(h_v)\in\tilde H(\C)$ with $h_v=g_v\theta_v$ for $v\notin I_{\mathcal K}$ in some $I_\chi$, $\chi\in\mathcal K$, $g_v$ as in \cref{lem:positions}, and $h_v=1$ otherwise. Then $h$ is unitary, and $\theta_v$ preserves each $U_v$ and is diagonal on its basis.

(3) \emph{Bridges.} For submodules $U$ and $U'$ of one $\mathcal R_\chi$ as in (1), the word $\mathsf j_{U,U'}=p_Uhp_{U'}h^{-1}p_{U'}$ at $h$ is neutral, and on $U'$ it is $\bigotimes_v(p_{U_v}g_vp_{U'_v})(p_{U'_v}g_v^{-1}p_{U'_v})$, the $\theta_v$ canceling, with the tensor factor $p_{U_v}p_{U'_v}=1$ at $v\in I_{\mathcal K}$. By \cref{lem:positions}, it maps the highest vector of $U'$ to a nonzero multiple of that of $U$, each basis vector to a multiple of a basis vector or to $0$, injectively on those not killed, and a basis vector whose component at a factor $v$ is not highest to $0$ or to such a vector.

(4) \emph{Edge projectors.} Let $x\colon U'\to U$ be an isometry as in (1), a letter of a block from $\chi'$ to $\chi$. The neutral word $N_x=p_{U'}x^*hxh^{-1}p_{U'}$ is $x^*(p_Uhp_U)x(p_{U'}h^{-1}p_{U'})$ on $U'$. The compressions $p_Uhp_U$ and $p_{U'}h^{-1}p_{U'}$ are diagonal on the product bases, and $x$ maps the basis of $U'$ to that of $U$ up to scalars of modulus $1$, preserving the weights of the components; so $N_x$ is diagonal on the basis of $U'$, with entry at $u$ a nonzero constant $c(u)$, independent of $\theta$, times the product, over the simple ideals $\mathfrak s$ located at $w$ in $\chi$ and at $v\ne w$ in $\chi'$, which we say \emph{move}, of $\lambda(\theta_{\mathfrak s,w})/\lambda(\theta_{\mathfrak s,v})$, where $\lambda$ is the weight of the $\mathfrak s$-component of $u$; for the other $\mathfrak s$ these terms cancel. These are characters of $\mathbb T$, distinct for distinct weights at some moving $\mathfrak s$; so for $\theta$ off a proper Zariski-closed subset, the entries at basis vectors with different weights at some moving $\mathfrak s$ differ. Let $P_x$ be the polynomial in $N_x$ without constant term that is $1$ at the entries of the basis vectors whose components at the moving $\mathfrak s$ are all highest, and $0$ at the other entries; it is the orthogonal projection onto the span of these vectors, and a linear combination of neutral words.

(5) \emph{Highest lines.} Let $U\subset\mathcal R_\chi$ be as in (1) and $v\in I_\chi\smallsetminus I_{\mathcal K}$. There is $\chi''\in\mathcal K$ with $v\notin I_{\chi''}$, and a path $\chi=\psi_0,c_1,\psi_1,\dots,c_m,\psi_m=\chi''$ in $\mathcal K$ with blocks as in (1). Choose submodules $U_j^-\subset\mathcal R_{\psi_{j-1}}$ and $U_j^+\subset\mathcal R_{\psi_j}$ of the block $c_j$ and isometries $x_j\colon U_j^-\to U_j^+$ as in (1), put $U_0^+=U$ and
\[
\mathsf w_v=x_mP_{x_m}\mathsf j_{U_m^-,U_{m-1}^+}\cdots x_1P_{x_1}\mathsf j_{U_1^-,U_0^+}.
\]
Follow a basis vector $u$ of $U$ whose component at $v$ is not highest. By (3), the bridges kill it or keep a component at $v$ that is not highest. At an edge from $\psi_{j-1}$ to $\psi_j$ with $v\in I_{\psi_j}$, the simple ideals located at $v$ stay there, and $x_j$ keeps such a component; if $v\notin I_{\psi_j}$, every simple ideal located at $v$ moves, and $P_{x_j}$ kills the vector. As $v\notin I_{\psi_m}$, $\mathsf w_vu=0$. The highest vector of $U$ goes to a nonzero multiple of a highest vector, and $\mathsf w_v$ maps the other basis vectors to multiples of basis vectors, injectively on those not killed. So $\mathsf w_v^*\mathsf w_v$, a linear combination of neutral words, is diagonal on the basis of $U$, nonzero at the highest vector and $0$ at the basis vectors whose component at $v$ is not highest; at the factors in $I_{\mathcal K}$ every term of the product $\mathsf w_v$ is one of the fixed isomorphisms. The product $\mathsf h_U$ of these operators over $v\in I_\chi\smallsetminus I_{\mathcal K}$ is therefore a nonzero multiple of the orthogonal projection onto the highest line of $\bigotimes_{v\in I_\chi\smallsetminus I_{\mathcal K}}U_v$, tensored with the identity of $\bigotimes_{v\in I_{\mathcal K}}\mathcal X_v^\chi$.

(6) \emph{Cycles.} Let $\chi_0,b_1,\chi_1,\dots,b_k,\chi_k=\chi_0$ be a cycle, with blocks as in (1), submodules $U_i^-\subset\mathcal R_{\chi_{i-1}}$ and $U_i^+\subset\mathcal R_{\chi_i}$ of $b_i$, isometries $x_i\colon U_i^-\to U_i^+$ as in (1), and
\[
\Upsilon=\mathsf j_{U_1^-,U_k^+}x_k\mathsf j_{U_k^-,U_{k-1}^+}\cdots\mathsf j_{U_2^-,U_1^+}x_1\mathsf h_{U_1^-}.
\]
It is a linear combination of words at $h$ whose eigenvalue is the holonomy of the cycle, as $x_i$ has eigenvalue $\mathsf k_{b_i,\chi_i}/\mathsf k_{b_i,\chi_{i-1}}$ and the other terms are neutral. On the image of $\mathsf h_{U_1^-}$, the highest line tensored with $\bigotimes_{v\in I_{\mathcal K}}\mathcal X_v^{\chi_0}$, $\Upsilon$ is a nonzero multiple of the composite of the fixed isomorphisms around the cycle, which is the identity. So $\Tr\Upsilon\ne0$, and \eqref{eq:holonomy-words} gives the assertion. Only finitely many conditions were imposed on $\theta$.
\end{proof}

\begin{proof}[Proof of \cref{prop:holonomy}]
If $p\notin\cS_{\rm h}$, every component is balanced by \cref{prop:proportion}, every holonomy is $1$ by \cref{prop:cycles}, and $\varepsilon V$ is untwisted by \cref{lem:corner}\labelcref{it:co-untwisted}. As $G$ acts nontrivially on $\varepsilon V$, $p\in\cS_{\rm u}$ by \cref{prop:untwisted}.
\end{proof}

\section{Twists at an auxiliary prime}\label{sec:twist}

\Cref{thm:tw-good} is what \cref{prop:selection} needs to choose, for each point of class $M$, a lift at which no residual twist survives. We prove it here, in the notation of \cref{sec:residual}; a first reading can take it on trust. We fix $i$ for the rest of the section and write $\alpha=\alpha_i$.

\Cref{sec:tg-reduction} reduces the theorem to one tensor factor. An element $y$ as in the theorem reduces modulo $q$ to an invertible solution of the same equations over $\F_q$, and these equations split along the tensor factors $R_{a,v}$ of the constituent $a$ of $\chi_i$; on the corner $e_{\chi_i}Me_{\chi_i}$, $\alpha$ is a tensor product of automorphisms $\alpha_{\chi_i,v}$ of the commutants $M_{a,v}$ of the images of $\MT(A_{t_0})$ in the groups $\operatorname{PGL}(R_{a,v})$. So it suffices to choose $\bar{\mathsf g}$ in the group of a single factor $v$ at which $\alpha_{\chi_i,v}$ is not the identity. \Cref{sec:tg-tools,sec:tg-classical,sec:tg-spin} determine, over $\C$, the factors at which this can happen: none of type $\mathrm A$ (\cref{sec:tg-tools}); among the standard symplectic and orthogonal modules only that of $\Sp_4$, with two possible pairs $(M_{a,v},\alpha_{\chi_i,v})$, one exclusion resting on eight exact trace computations (\cref{sec:tg-classical}, \cref{tab:tg-certificates}); and among the spin and half-spin modules only the spin modules of odd orthogonal groups, again with two possible pairs (\cref{sec:tg-spin}). For each of these four pairs and each point $t$, \cref{sec:tg-sp4,sec:tg-unitary,sec:tg-real} choose a residue class at $v$ that leaves no solution, whatever the $\Q_q$-form and the order that the endomorphisms of $A_t$ induce at $v$, and \cref{sec:tg-proof} assembles the proof.

\subsection{Reduction to one tensor factor}\label{sec:tg-reduction}

Each corner $e_\chi Me_\chi$ splits into tensor factors, one for each factor $v\in J_a$, $a$ the constituent of $\chi$, on which $\alpha$ acts factor by factor (\cref{lem:tg-slots}), and the tensor factors have an integral structure at the auxiliary prime (\cref{lem:tg-integral}).

We write $P=\MT(A_{t_0})$, so that $M$ is the commutant of $P$ in $\End(V)$, and extend $\alpha$ $\C$-linearly to $M$. By \cref{sec:residual}, $\alpha$ is an automorphism of the $\Q$-algebra $\End^0(A_{t_0})$ that fixes $E$ pointwise and satisfies both identities of \cref{lem:twist}\labelcref{it:tw-words}. The factors, the constituents, the decomposition $V=\bigoplus_aR_a\otimes U_a$, the $e_\chi$ and the $W_\chi$ are defined over $\Qbar$ (\cref{lem:idempotents}\labelcref{it:id-label}), and so are $P$ and the groups, algebras and maps that we build below from them and from $\alpha$, which is defined over $\Q$; and the statements that we prove about them are algebraic. So these statements hold over $\Qbar$, and over an algebraic closure $\overline{\Q}_q$ of $\Q_q$ through any embedding of $\Qbar$ in it, and we keep the names there.

\emph{Tensor factors.} For an automorphism $\sigma$ of $\C$, acting on $V=V_\Q\otimes\C$ through the second factor, $\sigma\mu_0=\sigma\circ\mu_0\circ\sigma^{-1}$ is a cocharacter of $P_\C$ with weights $0$ and $1$ on $V$, so that $\sigma\mu_0(\zeta)=1+(\zeta-1)\,d(\sigma\mu_0)(1)$ for $\zeta\in\C^\times$; and $P_\C$ is generated by the $\sigma\mu_0(\mathbb G_m)$ (\cref{lem:mt-min}\labelcref{it:mt-gen}). For a factor $v$ let $m_{\sigma,v}$ be the component of $d(\sigma\mu_0)(1)$ in $\Lie G_v$, as before \cref{lem:active}. The center of $G$ is finite and normalized by the connected group $H$, hence central in $H$, so the group $H_1$ of \cref{sec:product} is the adjoint group of $G$, and $H_{1,\C}=\prod_vG_v^{\rm ad}$. Let $a$ be a constituent and $v\in J_a$. The map $G_v^{\rm ad}\to\operatorname{PGL}(R_{a,v})$ given by $R_{a,v}$ is injective, as its kernel is a proper normal subgroup of the simple adjoint group $G_v^{\rm ad}$. Let $P_{a,v}\subset\operatorname{PGL}(R_{a,v})$ be the image of $P_\C$ under $H_\C\to H_{1,\C}\to G_v^{\rm ad}$ followed by this map. The image of $\sigma\mu_0(e^s)$, $s\in\C$, acts on $\End(R_{a,v})$ by conjugation by $\exp(s\,m_{\sigma,v})$. So $P_{a,v}$ is generated by the images of the $\sigma\mu_0$ with $m_{\sigma,v}\ne0$, and the commutant $M_{a,v}\subset\End(R_{a,v})$ of $P_{a,v}$, that is, the algebra of the elements that $P_{a,v}$ fixes by conjugation, is the commutant of the $m_{\sigma,v}$, $\sigma$ running over the automorphisms of $\C$.

\emph{Arrows.} Throughout, $\chi$ and $\chi'$ denote homomorphisms $Z_E\to\Qbar$ with $e_\chi\ne0$ and $e_{\chi'}\ne0$, and $a$ and $a'$ their constituents. We call the elements of $e_{\chi'}Me_\chi\subset\Hom(e_\chi V,e_{\chi'}V)$ \emph{arrows} from $\chi$ to $\chi'$; as $\alpha$ fixes $e_\chi$ and $e_{\chi'}$, it maps $e_{\chi'}Me_\chi$ onto itself. For a factor $w$, $\chi$ \emph{contains} $w$ if $w\in J_a$, and \emph{misses} $w$ otherwise. We write $e_\chi V=R_{a,w}\otimes R^w_\chi$, where $R^w_\chi$ is the tensor product of $W_\chi$ and the $R_{a,x}$ with $x\in J_a\smallsetminus\{w\}$ if $\chi$ contains $w$, while $R_{a,w}=\C$ and $R^w_\chi=e_\chi V$ if $\chi$ misses $w$. So $G_w(\C)$ and $\Lie G_w$ act on $e_\chi V$ through the first factor, and
\[
\Hom(e_\chi V,e_{\chi'}V)=\Hom(R_{a,w},R_{a',w})\otimes\Hom(R^w_\chi,R^w_{\chi'}),
\]
on which $G_w(\C)$ acts by conjugation through the first factor. By \cref{lem:unitary}\labelcref{it:unitary-schur}, the restriction of $Q_0$ to $e_\chi V$ is $Q_{a,w}\otimes Q^w_\chi$, with $Q_{a,w}$ a positive definite $G_{w,u}$-invariant form on $R_{a,w}$; we write $B^\dagger$ for the adjoint of a linear map $B$ between spaces carrying these forms, so that $(B\otimes u)^*=B^\dagger\otimes u^\dagger$. The $e_\chi$ are self-adjoint: $E_\C=\End_H(V)$ is stable under ${}^*$, as $H(\C)$ is (the paragraph before \cref{lem:motions}), hence so is its center $Z_E\otimes\C$; so $e_\chi^*$ is a primitive idempotent of $Z_E\otimes\C$, and as $\Tr(e_\chi e_\chi^*)>0$ it is not orthogonal to $e_\chi$, so it is $e_\chi$. With \cref{lem:unitary}\labelcref{it:unitary-M} this gives $(e_{\chi'}Me_\chi)^*=e_\chi Me_{\chi'}$.

\begin{lemma}\label{lem:tg-arrows}
Let $w$ be a factor, and $\mathcal X_{\chi'\chi}$ the span of the $hfh^{-1}$ with $f\in e_{\chi'}Me_\chi$ and $h\in G_w(\C)$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:tg-t-arrows-ext} There is a unique $G_w(\C)$-equivariant linear map $\hat\alpha\colon\mathcal X_{\chi'\chi}\to\mathcal X_{\chi'\chi}$ that extends $\alpha$ on $e_{\chi'}Me_\chi$. It is bijective, and $\Tr(\hat\alpha(f')\hat\alpha(f))=\Tr(f'f)$ for $f\in\mathcal X_{\chi'\chi}$ and $f'\in\mathcal X_{\chi\chi'}$, where $\hat\alpha$ on $\mathcal X_{\chi\chi'}$ is the map for the arrows from $\chi'$ to $\chi$.
\item\label{it:tg-t-arrows-iso} Let $\mathcal I$ be an irreducible representation of $G_w$, and $\Hom(R_{a,w},R_{a',w})_{\mathcal I}\cong\mathcal I\otimes\C^l$ the $\mathcal I$-isotypic part of $\Hom(R_{a,w},R_{a',w})$. Then $\hat\alpha$ maps
\[
\mathcal X_{\chi'\chi}\cap\bigl(\Hom(R_{a,w},R_{a',w})_{\mathcal I}\otimes\Hom(R^w_\chi,R^w_{\chi'})\bigr)
\]
onto itself, and acts on it as $1_{\mathcal I}\otimes\alpha'_{\mathcal I}$ for a linear map $\alpha'_{\mathcal I}$ on a subspace of $\C^l\otimes\Hom(R^w_\chi,R^w_{\chi'})$. In particular, if $l=1$ and $B\otimes u$ is an arrow with $B\ne0$ in $\Hom(R_{a,w},R_{a',w})_{\mathcal I}$, then $\alpha(B\otimes u)=B\otimes\alpha'_{\mathcal I}(u)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:tg-t-arrows-ext} For $f\in e_{\chi'}Me_\chi$, $f'\in e_\chi Me_{\chi'}$ and $h_1,h_2\in G_w(\C)$, \cref{lem:twist}\labelcref{it:tw-words} with $r=1$, at $h_1^{-1}h_2\in G(\C)$, gives
\begin{equation}\label{eq:tg-t-pair}
\Tr(h_1f'h_1^{-1}\,h_2fh_2^{-1})=\Tr(h_1\alpha(f')h_1^{-1}\,h_2\alpha(f)h_2^{-1}).
\end{equation}
For $h\in G_{w,u}$, $(hfh^{-1})^*=hf^*h^{-1}$. The span of the $hfh^{-1}$ with $h\in G_{w,u}$ is stable under $G_{w,u}$, hence under its Zariski closure $G_w(\C)$ (\cref{lem:unitary}\labelcref{it:unitary-G}), so it is $\mathcal X_{\chi'\chi}$. Hence $\mathcal X_{\chi'\chi}^*=\mathcal X_{\chi\chi'}$, and as $\Tr(ff^*)>0$ for $f\ne0$, the pairing $(f',f)\mapsto\Tr(f'f)$ between $\mathcal X_{\chi\chi'}$ and $\mathcal X_{\chi'\chi}$ is nondegenerate. As $\alpha$ maps $e_\chi Me_{\chi'}$ onto itself, the $h_1\alpha(f')h_1^{-1}$ span $\mathcal X_{\chi\chi'}$; so by \eqref{eq:tg-t-pair}, if $\sum_lc_lh_lf_lh_l^{-1}=0$, then $\sum_lc_lh_l\alpha(f_l)h_l^{-1}$ pairs to $0$ with $\mathcal X_{\chi\chi'}$, and is $0$. So $\hat\alpha(\sum_lc_lh_lf_lh_l^{-1})=\sum_lc_lh_l\alpha(f_l)h_l^{-1}$ is well defined. It is equivariant, unique as the $hfh^{-1}$ span $\mathcal X_{\chi'\chi}$, and preserves the pairing by \eqref{eq:tg-t-pair}; so it is injective, hence bijective.

\labelcref{it:tg-t-arrows-iso} As $\hat\alpha$ is equivariant, it maps the $\mathcal I$-isotypic part of $\mathcal X_{\chi'\chi}$, which is the intersection in the statement, onto itself. This intersection is a $G_w$-submodule of $\mathcal I\otimes(\C^l\otimes\Hom(R^w_\chi,R^w_{\chi'}))$, on which $G_w$ acts through $\mathcal I$ alone; by Schur's lemma such a submodule is $\mathcal I\otimes\mathcal Y$ for a subspace $\mathcal Y$, and its equivariant endomorphisms are the $1_{\mathcal I}\otimes\alpha'$ with $\alpha'\in\End(\mathcal Y)$. If $l=1$ and $B\otimes u$ is an arrow with $B\ne0$ in the $\mathcal I$-isotypic part, then $u\in\mathcal Y$ and $\alpha(B\otimes u)=\hat\alpha(B\otimes u)=B\otimes\alpha'_{\mathcal I}(u)$.
\end{proof}

We view $e_\chi Me_\chi$ as an algebra of endomorphisms of $e_\chi V$.

\begin{lemma}\label{lem:tg-slots}
Let $\chi$ have constituent $a$, and let $E_\chi\subset\End(W_\chi)$ be given by $E_\C e_\chi=1\otimes E_\chi$ on $e_\chi V=R_a\otimes W_\chi$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:tg-slots-tensor} $e_\chi Me_\chi=\bigl(\bigotimes_{v\in J_a}M_{a,v}\bigr)\otimes E_\chi$ in $\End(R_a)\otimes\End(W_\chi)$, and $E_\chi$ is simple.
\item\label{it:tg-slots-alpha} For $v\in J_a$, $\alpha$ maps $M_{a,v}\otimes1\subset\End(R_{a,v})\otimes\End(R^v_\chi)$ onto itself; let $\alpha_{\chi,v}$ be the automorphism of $M_{a,v}$ with $\alpha(x\otimes1)=\alpha_{\chi,v}(x)\otimes1$. On $e_\chi Me_\chi$, $\alpha=\bigl(\bigotimes_{v\in J_a}\alpha_{\chi,v}\bigr)\otimes\mathrm{id}$.
\item\label{it:tg-slots-words} For $v\in J_a$, $r\ge1$, $x,x'\in M_{a,v}^r$ and $h\in G_v(\C)$, $\Tr\omega_h(x;x')=\Tr\omega_h(\alpha_{\chi,v}x;\alpha_{\chi,v}x')$, the traces being taken on $R_{a,v}$.
\item\label{it:tg-slots-torus} For $v\in J_a$, $P_{a,v}$ is not a torus. In particular $m_{\sigma,v}\ne0$ for some $\sigma$.
\item\label{it:tg-slots-detect} If $\alpha$ is not the identity on $e_\chi Me_\chi$, then $\alpha_{\chi,v}\ne\mathrm{id}$ for some $v\in J_a$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:tg-slots-tensor} As $e_\chi\in Z_E\otimes\C$ commutes with $P$, $e_\chi Me_\chi=\End_P(e_\chi V)$, and as $P_\C$ is generated by the $\sigma\mu_0(\mathbb G_m)$, it is the commutant in $\End(e_\chi V)$ of the $d(\sigma\mu_0)(1)$. By \cref{lem:active}, if a factor $v\in J_a$ is active for $\sigma\mu_0$, then $d(\sigma\mu_0)(1)$ acts on $e_\chi V=R_a\otimes W_\chi$ as $m_{\sigma,v}$ on the tensor factor $R_{a,v}$ of $R_a$ plus a scalar; otherwise it acts as $1\otimes n_{\sigma,\chi}$ for some $n_{\sigma,\chi}\in\End(W_\chi)$, as it commutes with $e_\chi$. For subsets $\mathcal X\subset\End(V_1)$ and $\mathcal Y\subset\End(V_2)$, the commutant in $\End(V_1\otimes V_2)$ of the $x\otimes1$ and the $1\otimes y$, $x\in\mathcal X$, $y\in\mathcal Y$, is $\mathcal X'\otimes\mathcal Y'$, with $\mathcal X'$ and $\mathcal Y'$ the commutants of $\mathcal X$ and $\mathcal Y$, as one sees by expanding an element in a basis of $\End(V_1)$ and then in a basis of $\mathcal Y'$. Applied to $R_a=\bigotimes_{v\in J_a}R_{a,v}$ and $W_\chi$, this gives $e_\chi Me_\chi=\bigl(\bigotimes_vM_{a,v}\bigr)\otimes N_\chi$, with $N_\chi$ the commutant of the $n_{\sigma,\chi}$. As $G(\C)$ acts on $e_\chi V$ through the irreducible tensor factor $R_a$, the elements of $e_\chi Me_\chi$ that commute with $G(\C)$ are those of $1\otimes N_\chi$. They are also the elements of $M\cap\End_G(V)$ that vanish on $(1-e_\chi)V$, and $M\cap\End_G(V)=E_\C$ by \cref{lem:paired-conj}\labelcref{it:pc-rigid}, whose first assertion rests only on the theorem of the fixed part; so they form $E_\C e_\chi=1\otimes E_\chi$, and $N_\chi=E_\chi$. As $e_\chi$ is a primitive idempotent of the center $Z_E\otimes\C$ of the semisimple algebra $E_\C$, $E_\C e_\chi$ is simple, and so is $E_\chi$.

\labelcref{it:tg-slots-alpha} As $\alpha$ fixes $1\otimes E_\chi$ pointwise, it maps the commutant of $1\otimes E_\chi$ in $e_\chi Me_\chi$ onto itself; by \labelcref{it:tg-slots-tensor}, as $E_\chi$ is simple, this commutant is $\mathcal M=\bigl(\bigotimes_vM_{a,v}\bigr)\otimes1$. Let $w\in J_a$, and let $f\in e_\chi Me_\chi$ commute with $G_w(\C)$. With $\hat\alpha$ as in \cref{lem:tg-arrows}\labelcref{it:tg-t-arrows-ext} for $\chi'=\chi$, $\alpha(f)=\hat\alpha(hfh^{-1})=h\alpha(f)h^{-1}$ for $h\in G_w(\C)$. So $\alpha$ maps the algebra of the elements of $e_\chi Me_\chi$ that commute with $G_w(\C)$ into itself, hence onto itself. As $G_w(\C)$ acts on $e_\chi V$ through the irreducible factor $R_{a,w}$, the intersection of this algebra with $\mathcal M$ is the tensor product of $\C1$ at $w$, of the $M_{a,x}$ at the $x\in J_a\smallsetminus\{w\}$ and of $\C1$ on $W_\chi$. For $v\in J_a$ the intersection of these over $w\in J_a\smallsetminus\{v\}$ is $M_{a,v}\otimes1$, which $\alpha$ therefore maps onto itself. The algebras $M_{a,v}\otimes1$, $v\in J_a$, commute with each other and generate $\mathcal M$, and $\mathcal M$ and $1\otimes E_\chi$ generate $e_\chi Me_\chi$; as $\alpha$ is an automorphism that fixes $1\otimes E_\chi$, it is $\bigl(\bigotimes_v\alpha_{\chi,v}\bigr)\otimes\mathrm{id}$.

\labelcref{it:tg-slots-words} For $x\in M_{a,v}^r$ let $X\in M^r$ have the entries that act as $x_j\otimes1$ on $e_\chi V=R_{a,v}\otimes R^v_\chi$ and as $0$ on $(1-e_\chi)V$, and form $X'$ from $x'$ in the same way. An element $h\in G_v(\C)$ commutes with $e_\chi$ and acts on $e_\chi V$ as $h\otimes1$, so $\omega_h(X;X')$ acts on $e_\chi V$ as $\omega_h(x;x')\otimes1$ and on $(1-e_\chi)V$ as $0$, and its trace is $\dim R^v_\chi\cdot\Tr\omega_h(x;x')$. By \labelcref{it:tg-slots-alpha}, $\alpha X$ and $\alpha X'$ are formed in the same way from $\alpha_{\chi,v}x$ and $\alpha_{\chi,v}x'$. So the first identity of \cref{lem:twist}\labelcref{it:tw-words} gives the assertion.

\labelcref{it:tg-slots-torus} Let $G_1$ be the $\Q$-simple factor of $G$ with $G_v\subset G_{1,\C}$, so that $G_1^{\rm ad}$ is a moving factor $w_1$, and let $P_1\subset G_1^{\rm ad}$ be the image of $P$ under $H\to H_1$ and the projection. It is defined over $\Q$, and it is the Mumford--Tate group of the image of $t_0$ in $S_{w_1}$, as $P$ is that of $t_0$. For a factor $v'$ of $G_1$ let $P_{v'}$ be the image of $P_\C$ in $G_{v'}^{\rm ad}$, so that $P_v\cong P_{a,v}$ and $P_{1,\C}\subset\prod_{v'}P_{v'}$, the product over the factors of $G_1$. Suppose that $P_{a,v}$ is a torus. As $\Gal(\Qbar/\Q)$ permutes the factors of $G_1$ transitively (\cref{lem:idempotents}\labelcref{it:id-active}), and an element that maps $v$ to $v'$ maps $P_v$ onto $P_{v'}$, $P_1$ being defined over $\Q$, every $P_{v'}$ is a torus. Then $P_1$ is commutative, and, as the image of the connected reductive group $P$, it is a torus. So the image of $t_0$ in $S_{w_1}$ is special, against the choice of $t_0$ (\cref{prop:rigid-heights}). The last assertion follows, as $P_{a,v}$ is generated by the images of the $\sigma\mu_0$ with $m_{\sigma,v}\ne0$.

\labelcref{it:tg-slots-detect} This follows from \labelcref{it:tg-slots-alpha}.
\end{proof}

\emph{The factors at $q$.} For a factor $v$ let $\tilde G_v$ be the simple factor of $\tilde G_\C$ over $G_v$, so that $\tilde G_\C=\prod_v\tilde G_v$; it is defined over $\Qbar$, and for $v\in J_a$ it acts on $R_{a,v}$ through $G_v$, by a representation that we call $\rho_v$. For a $\Q$-simple factor $G_\star$ of $\tilde G$, $G_{\star,\Qbar}$ is the product of the $\tilde G_v$ with $\tilde G_v\subset G_{\star,\C}$, and we call these $v$ the factors of $G_\star$. Let $\rho_\star$ be the faithful representation of $G_\star$ fixed in \cref{sec:residual}. Reductions modulo $q$ are written with a bar.

\begin{lemma}\label{lem:tg-integral}
Let $a$ be the constituent of $\chi_i$, $v\in J_a$, and $G_i$ the $\Q$-simple factor of $\tilde G$ of which $v$ is a factor. There are a finite Galois extension $F_i\subset\Qbar$ of $\Q$ containing $K_2$ and an integer $c_i\ge1$, divisible by $2$, by $m_0$ and by the primes at most $\dim R_{a,v}$, with the following properties. Let $q\nmid c_i$ be an admissible prime that splits completely in $F_i$, with local data $\mathsf e$, $\Lambda$, $\mathsf N_0$ for $i$ at $q$, and let $\iota\colon\Qbar\to\overline{\Q}_q$ be an embedding that induces on $K_2$ the embedding of the local data. Through $\iota$, $\tilde G_v$ is defined over $\Q_q$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:tg-int-split} There are $\Q_q$-spaces $R_v$ and $R'$ with $\mathsf eV_{\Q_q}=R_v\otimes R'$, $\tilde G_v(\Q_q)$ acting on $R_v$ and trivially on $R'$, such that $R_v\otimes\overline{\Q}_q=R_{a,v}$ as a representation of $\tilde G_v$; and $\Z_q$-lattices $\Lambda_v\subset R_v$ and $\Lambda'\subset R'$ with $\Lambda=\Lambda_v\otimes\Lambda'$.
\item\label{it:tg-int-group} The group $\tilde G_v(\Z_q)=\tilde G_v(\Q_q)\cap G_i(\Z_q)$ preserves $\Lambda_v$; let $G_v(\F_q)\subset\GL(\bar\Lambda_v)$ be its image. For every $\bar{\mathsf g}_v\in G_v(\F_q)$ there is $\bar{\mathsf g}\in G_i(\F_q)$ such that, for every $\mathsf g\in\tilde G(\Z_q)$ whose component in $G_i(\Z_q)$ reduces to $\bar{\mathsf g}$ and whose other components reduce to $1$, $\pi(\mathsf g)$ acts on $\bar\Lambda=\bar\Lambda_v\otimes\bar\Lambda'$ as $\bar{\mathsf g}_v\otimes1$.
\item\label{it:tg-int-types} If $G_v$ is of type $\mathrm C_2$ and $R_{a,v}$ is its standard module, there is a $\tilde G_v$-invariant alternating form $\psi_v$ on $R_v$ that is unimodular on $\Lambda_v$, and $G_v(\F_q)=\Sp(\bar\Lambda_v,\bar\psi_v)$. If $G_v$ is of type $\mathrm B_m$, $m\ge3$, and $R_{a,v}$ is its spin module, there are a quadratic space $\mathcal Q_{\Q_q}$ of dimension $2m+1$ over $\Q_q$, with a unimodular $\Z_q$-lattice $\mathcal Q_{\Z_q}$, and an isomorphism $\End(R_v)=\mathrm{Cl}^0(\mathcal Q_{\Q_q})$ that maps $\End(\Lambda_v)$ onto $\mathrm{Cl}^0(\mathcal Q_{\Z_q})$ and the image of $\tilde G_v(\Q_q)$ onto $\operatorname{Spin}(\mathcal Q_{\Q_q})=\{x\in\mathrm{Cl}^0(\mathcal Q_{\Q_q})^\times:x\mathcal Q_{\Q_q}x^{-1}=\mathcal Q_{\Q_q},\ xx^\intercal=1\}$, compatibly with the actions of these groups; here $x\mapsto x^\intercal$ is the anti-automorphism of the Clifford algebra that is the identity on the quadratic space. With $\bar{\mathcal Q}=\mathcal Q_{\Z_q}/q\mathcal Q_{\Z_q}$,
\[
G_v(\F_q)=\operatorname{Spin}(\bar{\mathcal Q})(\F_q)=\{x\in\mathrm{Cl}^0(\bar{\mathcal Q})^\times:x\bar{\mathcal Q}x^{-1}=\bar{\mathcal Q},\ xx^\intercal=1\}.
\]
\item\label{it:tg-int-centre} Let $\mathsf N_{0,v}$ be the algebra of the $x\in\End(R_v)$ with $x\otimes1\in\mathsf N_0$, and $\mathsf R_{0,v}=\mathsf N_{0,v}\cap\End(\Lambda_v)$. Then $\mathsf N_{0,v}\otimes\overline{\Q}_q=M_{a,v}$, $\mathsf N_{0,v}$ is a product of matrix algebras over $\Q_q$, and $\mathsf R_{0,v}$ is a maximal order of it. For $x\in\mathsf N_{0,v}$, $\alpha(x\otimes1)=\alpha_{\chi_i,v}(x)\otimes1$; so $\alpha_{\chi_i,v}$ maps $\mathsf N_{0,v}$ onto itself.
\item\label{it:tg-int-target} Let $t$, $\delta$ and $g$ be as in \cref{thm:tw-good}. Replacing $g$ by an element of $G(\Qbar)$ does not change $\alpha_\delta$, and we take $g\in G(\Qbar)$, $g=\pi(\tilde g)$ with $\tilde g\in\tilde G(\Qbar)$, and $g_v=\rho_v(\tilde g_v)$ for the component $\tilde g_v$ of $\tilde g$ in $\tilde G_v$. Let $\mathsf N_{\delta,v}$ be the algebra of the $x\in\End(R_v)$ with $x\otimes1\in\mathsf N_\delta$, and $\mathsf R_{\delta,v}=\mathsf N_{\delta,v}\cap\End(\Lambda_v)$. Then $\mathsf N_{\delta,v}\otimes\overline{\Q}_q=g_vM_{a,v}g_v^{-1}$, and $\alpha_\delta(x\otimes1)=\alpha_{\delta,v}(x)\otimes1$ for $x\in\mathsf N_{\delta,v}$, where $\alpha_{\delta,v}=\operatorname{Ad}(g_v)\circ\alpha_{\chi_i,v}\circ\operatorname{Ad}(g_v)^{-1}$; so $\alpha_{\delta,v}$ maps $\mathsf N_{\delta,v}$ onto itself.
\item\label{it:tg-int-base} $R_v$, $\Lambda_v$, $\mathsf N_{0,v}$ and $\mathsf R_{0,v}$ with $\alpha_{\chi_i,v}$, and $\psi_v$, or $\mathcal Q_{\Q_q}$ and $\mathcal Q_{\Z_q}$ with the isomorphism of \labelcref{it:tg-int-types}, are obtained by extension of scalars along $\iota$ from spaces, lattices, algebras and maps over $F_i$ and over $\mathcal O_{F_i}[1/c_i]$ that do not depend on $q$, $\iota$ or the local data.
\end{enumerate}
\end{lemma}

\begin{proof}
We write $\chi=\chi_i$, $d=\dim R_{a,v}$, $F=F_i$ and $c=c_i$.

(1) \emph{Data over a number field.} Let $F\subset\Qbar$ be a finite Galois extension of $\Q$ containing $K_2$ over which the following are defined: $\tilde G_v$, as a split closed subgroup of $G_i$, with a split maximal torus and isomorphisms $x_\beta\colon\mathbb G_a\to U_\beta$ onto the root subgroups, $\beta$ running over the roots; $R_{a,v}$, with $\rho_v$ and the decomposition $e_\chi V=R_{a,v}\otimes R^v_\chi$, where $e_\chi\in Z_E\otimes K_2$; in the first case of \labelcref{it:tg-int-types}, a nonzero $\tilde G_v$-invariant alternating form on $R_{a,v}$; in the second, a quadratic space $\mathcal Q$ of dimension $2m+1$, an isomorphism of $\tilde G_v$ onto $\operatorname{Spin}(\mathcal Q)$ and a compatible isomorphism $\End(R_{a,v})=\mathrm{Cl}^0(\mathcal Q)$, which exist over $\Qbar$ as $\tilde G_v$ is simply connected of type $\mathrm B_m$ and $R_{a,v}$ is its spin module. Each of these is defined over a finite extension of $\Q$. We write $R^\circ$, $\psi^\circ$ and $\mathcal Q^\circ$ for the $F$-forms. By \cref{lem:tg-slots}\labelcref{it:tg-slots-tensor}, the algebra $\mathsf N^\circ$ of the $x\in\End(R^\circ)$ with $x\otimes1\in e_\chi(\End^0(A_{t_0})\otimes F)e_\chi$ is an $F$-form of $M_{a,v}$, and by \cref{lem:tg-slots}\labelcref{it:tg-slots-alpha} $\alpha_{\chi,v}$ maps it onto itself, as $\alpha$ is defined over $\Q$ and fixes $e_\chi$. Enlarging $F$, which replaces $\mathsf N^\circ$ by its extension of scalars, we take $\mathsf N^\circ$ to be a product of matrix algebras over $F$.

(2) \emph{Lattices.} Let $\mathcal O=\mathcal O_F[1/c]$, with $c$ chosen below, $\Lambda^\circ\subset R^\circ$ the $\mathcal O$-span of an $F$-basis $(b_j)$ of $R^\circ$, $\mathsf R^\circ\subset\mathsf N^\circ$ the product of the matrix rings over $\mathcal O$ in a decomposition of $\mathsf N^\circ$ as a product of matrix algebras over $F$, and, in the second case of \labelcref{it:tg-int-types}, $\mathcal Q^\circ_{\mathcal O}$ the $\mathcal O$-span of an $F$-basis of $\mathcal Q^\circ$. We take $c$ divisible by $2$, by $m_0$ and by the primes at most $d$, and such that, with matrices of $\rho_v$ in the basis $(b_j)$ and of $\rho_\star$ in the basis of \cref{sec:residual}:
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item\label{it:tg-int-c-root} $\rho_\star(x_\beta(1))$ has entries in $\mathcal O$ for every root $\beta$,
\item\label{it:tg-int-c-gen} the $\rho_v(X_\beta)$, with $X_\beta=dx_\beta(1)$, lie in $\End(\Lambda^\circ)$ and generate it as an $\mathcal O$-algebra,
\item\label{it:tg-int-c-order} $\mathsf R^\circ\subset\End(\Lambda^\circ)$,
\item\label{it:tg-int-c-types} in the cases of \labelcref{it:tg-int-types}, the entries of $\rho_\star$ on $\tilde G_v$ are polynomials with coefficients in $\mathcal O$ in those of $\rho_v$; and $\psi^\circ$ is unimodular on $\Lambda^\circ$, or $\mathcal Q^\circ_{\mathcal O}$ is unimodular and $\mathrm{Cl}^0(\mathcal Q^\circ_{\mathcal O})=\End(\Lambda^\circ)$.
\end{enumerate}
This is possible. Conditions \labelcref{it:tg-int-c-root,it:tg-int-c-order} and the first half of \labelcref{it:tg-int-c-gen} concern finitely many elements of $F$. The $\mathcal O$-algebra generated by the $\rho_v(X_\beta)$ spans $\End(R^\circ)$ over $F$, by Burnside's theorem, as the $X_\beta$ generate $\Lie\tilde G_v$ (the Lie algebra of the torus is spanned by the $[X_\beta,X_{-\beta}]$) and $R_{a,v}$ is irreducible; and two $\mathcal O$-lattices that span one $F$-space become equal when $c$ is multiplied by a suitable integer. This gives \labelcref{it:tg-int-c-gen} and the last equality of \labelcref{it:tg-int-c-types}. In the cases of \labelcref{it:tg-int-types}, $\rho_v$ is an isomorphism of $\tilde G_v$ onto $\Sp(R^\circ,\psi^\circ)$, or onto $\operatorname{Spin}(\mathcal Q^\circ)\subset\mathrm{Cl}^0(\mathcal Q^\circ)^\times=\GL(R^\circ)$; as $\det\rho_v=1$, the coordinate ring of $\tilde G_v$ is generated by the entries of $\rho_v$, and the entries of $\rho_\star$ are polynomials in them with coefficients in $F$. The discriminants of $\psi^\circ$ on $\Lambda^\circ$ and of $\mathcal Q^\circ_{\mathcal O}$ are nonzero.

(3) \emph{Extension of scalars.} Let $q$, the local data and $\iota$ be as in the statement. As $q$ splits completely in $F$, $\iota(F)\subset\Q_q$, and $\iota(\mathcal O)\subset\Z_q$ as $q\nmid c$. Let $R_v=R^\circ\otimes_F\Q_q$ and $\Lambda_v=\Lambda^\circ\otimes_{\mathcal O}\Z_q$, and in the cases of \labelcref{it:tg-int-types} let $\psi_v$, $\mathcal Q_{\Q_q}$ and $\mathcal Q_{\Z_q}$ come from $\psi^\circ$, $\mathcal Q^\circ$ and $\mathcal Q^\circ_{\mathcal O}$. As $\pi(\tilde G)$ commutes with $E$, $\mathsf e$ commutes with $\tilde G_v$, so it acts on $e_\chi V_{\Q_q}=R_v\otimes(R^v_\chi)_{\Q_q}$ as $1\otimes\mathsf e'$, and $\mathsf eV_{\Q_q}=R_v\otimes R'$ with $R'=\mathsf e'(R^v_\chi)_{\Q_q}$.

\labelcref{it:tg-int-split} Let $\beta$ be a root. By \labelcref{it:tg-int-c-root}, $x_\beta(1)\in\tilde G_v(\Z_q)$, so the element of $\tilde G(\Z_q)$ with component $x_\beta(1)$ in $G_i$ and $1$ in the other factors has an image under $\pi$ that preserves $T_q(A_{t_0})$, as $q\notin\cS_{\rm g}$, and commutes with $\mathsf e$; so it preserves $\Lambda$. It acts on $\mathsf eV_{\Q_q}$ as $u_\beta\otimes1$, with $u_\beta=\rho_v(x_\beta(1))=\exp\rho_v(X_\beta)$. As $\rho_v(X_\beta)^d=0$ and $q>d$, $\rho_v(X_\beta)=\sum_{k=1}^{d-1}(-1)^{k-1}(u_\beta-1)^k/k$ is a polynomial in $u_\beta$ with coefficients in $\Z_q$, so $\rho_v(X_\beta)\otimes1$ preserves $\Lambda$, and by \labelcref{it:tg-int-c-gen} so does $x\otimes1$ for every $x\in\End(\Lambda_v)$. Let $e_{jk}$ be the matrix units of the basis $(b_j)$ of $\Lambda_v$, and $\Lambda'\subset R'$ the lattice with $(e_{11}\otimes1)\Lambda=b_1\otimes\Lambda'$. Then $(e_{jj}\otimes1)\Lambda=(e_{j1}e_{11}e_{1j}\otimes1)\Lambda$ lies in $(e_{j1}e_{11}\otimes1)\Lambda=b_j\otimes\Lambda'$, which lies in $(e_{jj}\otimes1)\Lambda$; so $\Lambda=\sum_j(e_{jj}\otimes1)\Lambda=\Lambda_v\otimes\Lambda'$.

\labelcref{it:tg-int-group} Let $\mathsf g_v\in\tilde G_v(\Z_q)$, and $\mathsf g'\in\tilde G(\Z_q)$ have component $\mathsf g_v$ in $G_i$ and $1$ in the other factors. As above, $\pi(\mathsf g')$ preserves $\Lambda=\Lambda_v\otimes\Lambda'$, on which it acts as $\rho_v(\mathsf g_v)\otimes1$; so $\rho_v(\mathsf g_v)$ preserves $\Lambda_v$. Let $\bar{\mathsf g}_v$ be its image in $G_v(\F_q)$, and $\bar{\mathsf g}$ the reduction of $\mathsf g_v$ in $G_i(\F_q)$. Every $\mathsf g$ as in the statement has the same reduction as $\mathsf g'$. As $\pi$ extends to a morphism over $\Z[1/m_0]$ (\cref{sec:residual}) and $q\nmid m_0$, the entries of $\pi(\mathsf h)$ are polynomials with coefficients in $\Z_q$ in those of $\mathsf h$, for $\mathsf h\in\tilde G(\Z_q)$; so $\pi(\mathsf g)\equiv\pi(\mathsf g')$ modulo $q$ on $T_q(A_{t_0})$, hence on its direct summand $\Lambda$, and $\pi(\mathsf g)$ acts on $\bar\Lambda$ as $\bar{\mathsf g}_v\otimes1$.

\labelcref{it:tg-int-types} First let $G_v$ be of type $\mathrm C_2$. By \labelcref{it:tg-int-c-types}, $\psi_v$ is unimodular on $\Lambda_v$, so $\Lambda_v$ has a basis $(b'_j)$ that is symplectic for $\psi_v$, and by \labelcref{it:tg-int-group} $G_v(\F_q)\subset\Sp(\bar\Lambda_v,\bar\psi_v)$. Conversely let $\bar s\in\Sp(\bar\Lambda_v,\bar\psi_v)$. In the basis $(b'_j)$, the isometries of $\psi_v$ form the smooth group scheme $\Sp_4$ over $\Z_q$, and $\Z_q$ is henselian; so $\bar s$ is the reduction of a point of $\Sp_4(\Z_q)$ \cite[Thm.~18.5.17]{EGAIV4}, that is, of an element $s\in\Sp(R_v,\psi_v)$ that preserves $\Lambda_v$. As $\rho_v$ is an isomorphism onto $\Sp(R_v,\psi_v)$, $s=\rho_v(\mathsf g_v)$ with $\mathsf g_v\in\tilde G_v(\Q_q)$, and $\mathsf g_v\in G_i(\Z_q)$ by \labelcref{it:tg-int-c-types}, as $s$ has entries in $\Z_q$ in the basis $(b_j)$. So $\bar s\in G_v(\F_q)$.

Now let $G_v$ be of type $\mathrm B_m$. The isomorphisms of (1) give $\End(R_v)=\mathrm{Cl}^0(\mathcal Q_{\Q_q})$, which maps $\End(\Lambda_v)$ onto $\mathrm{Cl}^0(\mathcal Q_{\Z_q})$ by \labelcref{it:tg-int-c-types}, and $\rho_v(\tilde G_v(\Q_q))=\operatorname{Spin}(\mathcal Q_{\Q_q})$. As $q$ is odd and $\mathcal Q_{\Z_q}$ is unimodular, $\mathcal Q_{\Z_q}$ has an orthogonal basis, and the products of its vectors in increasing order form a basis of $\mathrm{Cl}(\mathcal Q_{\Z_q})$; so $\mathcal Q_{\Q_q}\cap\mathrm{Cl}(\mathcal Q_{\Z_q})=\mathcal Q_{\Z_q}$. Let $x=\rho_v(\mathsf g_v)$ with $\mathsf g_v\in\tilde G_v(\Z_q)$. By \labelcref{it:tg-int-group}, $x$ and $x^{-1}$ lie in $\End(\Lambda_v)=\mathrm{Cl}^0(\mathcal Q_{\Z_q})$, so $xux^{-1}\in\mathcal Q_{\Q_q}\cap\mathrm{Cl}(\mathcal Q_{\Z_q})=\mathcal Q_{\Z_q}$ for $u\in\mathcal Q_{\Z_q}$, and $\bar x\bar{\mathcal Q}\bar x^{-1}=\bar{\mathcal Q}$ and $\bar x\bar x^\intercal=1$. Conversely let $\bar x\in\mathrm{Cl}^0(\bar{\mathcal Q})^\times$ satisfy these two conditions. As $q$ is odd and $\mathcal Q_{\Z_q}$ is unimodular, $\mathcal Q_{\Z_q}$ with the quadratic form $u\mapsto(u,u)$ is a nondegenerate quadratic space of odd rank over $\Z_q$ in the sense of \cite[\S C.1]{Con14}. Its spin group is a semisimple group scheme over $\Z_q$, in particular smooth, whose points with values in a $\Z_q$-algebra $A$ are the $x\in\mathrm{Cl}^0(\mathcal Q_A)^\times$ with $x\mathcal Q_Ax^{-1}=\mathcal Q_A$ and $xx^\intercal=1$, where $\mathcal Q_A=\mathcal Q_{\Z_q}\otimes A$ \cite[Def.~3.1.1 and \S C.4]{Con14}. So $\bar x$ is the reduction of a point $x$ of it with values in $\Z_q$ \cite[Thm.~18.5.17]{EGAIV4}, which lies in $\mathrm{Cl}^0(\mathcal Q_{\Z_q})$ and in $\operatorname{Spin}(\mathcal Q_{\Q_q})$. So $x=\rho_v(\mathsf g_v)$ with $\mathsf g_v\in\tilde G_v(\Q_q)$, and $\mathsf g_v\in G_i(\Z_q)$ by \labelcref{it:tg-int-c-types}. So $\bar x\in G_v(\F_q)$.

\labelcref{it:tg-int-centre} For $x\in\mathsf N^\circ$, $x\otimes1\in e_\chi(\End^0(A_{t_0})\otimes F)e_\chi$, so $\mathsf e(x\otimes1)\mathsf e$, which acts on $\mathsf eV_{\Q_q}=R_v\otimes R'$ as $x\otimes1$, lies in $\mathsf N_0$; so $\mathsf N^\circ\otimes_F\Q_q\subset\mathsf N_{0,v}$. Over $\overline{\Q}_q$, $\mathsf e$ acts on $e_\chi V=R_a\otimes W_\chi$ as $1\otimes\mathsf e_W$ with $\mathsf e_W$ an idempotent of $E_\chi$, which is primitive, as $E\otimes\Q_q$ is a product of matrix algebras over $\Q_q$ and $\mathsf e$ is a primitive idempotent of it. As $E_\chi$ is simple, $\mathsf e_WE_\chi\mathsf e_W=\overline{\Q}_q\mathsf e_W$, so by \cref{lem:tg-slots}\labelcref{it:tg-slots-tensor}
\[
\mathsf N_0\otimes\overline{\Q}_q=\mathsf e(e_\chi Me_\chi)\mathsf e=\Bigl(\bigotimes_{x\in J_a}M_{a,x}\Bigr)\otimes\mathsf e_W
\]
on $\mathsf eV=R_a\otimes\mathsf e_WW_\chi$. Hence $\mathsf N_{0,v}\otimes\overline{\Q}_q=M_{a,v}$, which has the dimension of $\mathsf N^\circ$, and $\mathsf N_{0,v}=\mathsf N^\circ\otimes_F\Q_q$ is a product of matrix algebras over $\Q_q$. By \labelcref{it:tg-int-c-order}, $\mathsf R^\circ\otimes_{\mathcal O}\Z_q$, a product of matrix rings over $\Z_q$ and so a maximal order of $\mathsf N_{0,v}$, lies in $\mathsf R_{0,v}$, which is an order of $\mathsf N_{0,v}$, being a subring of $\End(\Lambda_v)$ that spans it; so the two are equal. As $\alpha$ fixes $\mathsf e$, \cref{lem:tg-slots}\labelcref{it:tg-slots-alpha} gives $\alpha(x\otimes1)=\mathsf e\,\alpha(x\otimes1_{R^v_\chi})\,\mathsf e=\alpha_{\chi,v}(x)\otimes1$ on $R_v\otimes R'$ for $x\in M_{a,v}$. For $x\in\mathsf N_{0,v}$ the left side lies in $\mathsf N_0$, which $\alpha$ preserves (\cref{sec:residual}); so $\alpha_{\chi,v}(x)\in\mathsf N_{0,v}$.

\labelcref{it:tg-int-target} By the second identity of \cref{lem:twist}\labelcref{it:tw-words}, $\alpha_\delta$ does not change if $g$ is replaced by $gn$ with $n\in G(\C)$ and $nMn^{-1}=M$, that is, by any $g'\in G(\C)$ with $T_\delta(\End^0(A_t)\otimes\C)T_\delta^{-1}=g'Mg'^{-1}$. These $g'$ are the complex points of a nonempty Zariski-closed subset of $G$ defined over $\Q$, which has a point in $G(\Qbar)$. For $g\in G(\Qbar)$, $T_\delta(\End^0(A_t)\otimes\Qbar)T_\delta^{-1}=g(\End^0(A_{t_0})\otimes\Qbar)g^{-1}$, as the two sides are defined over $\Qbar$ and have the same complex points; and $g=\pi(\tilde g)$ with $\tilde g\in\tilde G(\Qbar)$, as $\pi$ is an isogeny. The element $g$ commutes with $\mathsf e$ and acts on $e_\chi V=R_{a,v}\otimes R^v_\chi$ as $g_v\otimes g''$ for some $g''$. So $\mathsf N_\delta\otimes\overline{\Q}_q=\mathsf e\,gMg^{-1}\mathsf e=g(\mathsf eM\mathsf e)g^{-1}$, and by the display above $\mathsf N_{\delta,v}\otimes\overline{\Q}_q=g_vM_{a,v}g_v^{-1}$. As $\alpha_\delta=\operatorname{Ad}(g)\circ\alpha\circ\operatorname{Ad}(g)^{-1}$ on $gMg^{-1}$, the last assertion of \labelcref{it:tg-int-centre} over $\overline{\Q}_q$ gives $\alpha_\delta(x\otimes1)=\alpha_{\delta,v}(x)\otimes1$ for $x\in g_vM_{a,v}g_v^{-1}$; for $x\in\mathsf N_{\delta,v}$ the left side lies in $\mathsf N_\delta$, which $\alpha_\delta$ preserves (\cref{sec:residual}), so $\alpha_{\delta,v}(x)\in\mathsf N_{\delta,v}$.

\labelcref{it:tg-int-base} holds by construction, with $\mathsf N_{0,v}=\mathsf N^\circ\otimes_F\Q_q$ and $\mathsf R_{0,v}=\mathsf R^\circ\otimes_{\mathcal O}\Z_q$.
\end{proof}

\emph{The finite statement at one factor.} In \cref{sec:tg-sp4,sec:tg-unitary,sec:tg-real}, $\chi=\chi_i$, with constituent $a$, $v\in J_a$, $G_i$ is the $\Q$-simple factor of $\tilde G$ of which $v$ is a factor, $q$ and the local data are as in \cref{lem:tg-integral}, and a \emph{target datum} is the triple $(\mathsf N_{\delta,v},\mathsf R_{\delta,v},\alpha_{\delta,v})$ that \cref{lem:tg-integral}\labelcref{it:tg-int-target} attaches to $t$, $\delta$ and $g$ as in \cref{thm:tw-good}. The side of $t_0$, with $\mathsf N_{0,v}$ and $\mathsf R_{0,v}$, is the \emph{source}, and that of $t$, with a target datum, the \emph{target}. For each pair $(M_{a,v},\alpha_{\chi,v})$ that \cref{sec:tg-tools,sec:tg-classical,sec:tg-spin} leave, they show: for every target datum with $\alpha_{\chi,v}(\mathsf R_{0,v})\subset\mathsf R_{0,v}$ and $\alpha_{\delta,v}(\mathsf R_{\delta,v})\subset\mathsf R_{\delta,v}$ there is $\bar{\mathsf g}_v\in G_v(\F_q)$ such that no invertible $z\in\End(\bar\Lambda_v)$ satisfies
\begin{equation}\label{eq:tg-slot}
z\bar a=\overline{\alpha_{\chi,v}(a)}\,z\quad(a\in\mathsf R_{0,v}),\qquad z\,\bar{\mathsf g}_v\bar b\,\bar{\mathsf g}_v^{-1}=\bar{\mathsf g}_v\,\overline{\alpha_{\delta,v}(b)}\,\bar{\mathsf g}_v^{-1}z\quad(b\in\mathsf R_{\delta,v}).
\end{equation}
\Cref{sec:tg-proof} deduces \cref{thm:tw-good} from this.

\begin{lemma}\label{lem:tg-rank-idem}
In the setting of \cref{lem:tg-integral}\labelcref{it:tg-int-target}, suppose that $M_{a,v}$ is commutative, let $d\ge1$ be the rank of some primitive idempotent of $g_vM_{a,v}g_v^{-1}$, and let $p^\delta$ be the sum of its primitive idempotents of rank $d$. Then $p^\delta\in\mathsf N_{\delta,v}$. Let $b_0$ be the multiple of $p^\delta$ by a power of $q$ that lies in $\End(\Lambda_v)$ but not in $q\End(\Lambda_v)$. Then $b_0\in\mathsf R_{\delta,v}$, $\bar b_0\ne0$, the rank of $\bar b_0$ is at most that of $p^\delta$, and $\alpha_{\delta,v}(b_0)=b_0$ if $\alpha_{\delta,v}(p^\delta)=p^\delta$.
\end{lemma}

\begin{proof}
By \cref{lem:tg-integral}\labelcref{it:tg-int-target}, $\mathsf N_{\delta,v}\otimes\overline{\Q}_q=g_vM_{a,v}g_v^{-1}$. The group $\Gal(\overline{\Q}_q/\Q_q)$ acts on $\mathsf N_{\delta,v}\otimes\overline{\Q}_q$ through the second factor, by ring automorphisms; so it permutes the primitive idempotents of $g_vM_{a,v}g_v^{-1}$, and it preserves their ranks, which are their traces on $R_v\otimes\overline{\Q}_q$. So it fixes $p^\delta$, which therefore lies in $\mathsf N_{\delta,v}$. The rest holds as $\mathsf R_{\delta,v}=\mathsf N_{\delta,v}\cap\End(\Lambda_v)$, as $b_0\notin q\End(\Lambda_v)$, and as $\alpha_{\delta,v}$ is $\Q_q$-linear.
\end{proof}

\subsection{Word identities, rigidity, and factors of type A}\label{sec:tg-tools}

We work over $\C$, and derive from the word identities and from rigidity the consequences on which the case analysis of \cref{sec:tg-classical,sec:tg-spin} rests; no factor of type $\mathrm A$ carries a twist (\cref{prop:tg-t-typeA}). The tools of \cref{sec:toolkit} serve unchanged, but the situation differs from the local situation of \cref{sec:matching}. There the representations of a simple ideal on the two sides have highest weights that differ by a nonzero class in $P/Q$, which leaves only the types $\mathrm A$ and $\mathrm D$. Here each tensor factor $R_{a,v}$ is the same module on both sides, and the unknown is the automorphism $\alpha_{\chi,v}$ of its commutant $M_{a,v}$, constrained by the identities of \cref{lem:twist}; so all the classical types occur.

The argument of \cref{lem:tg-arrows} applies within one factor. For $\chi$ containing a factor $v$, write $e_\chi Me_\chi=M_{a,v}\otimes\mathcal Y_\chi$ as in \cref{lem:tg-slots}\labelcref{it:tg-slots-tensor}, with $\mathcal Y_\chi\ni1$ the tensor product of the $M_{a,x}$, $x\in J_a\smallsetminus\{v\}$, and $E_\C e_\chi$, acting on $R^v_\chi$.

\begin{lemma}\label{lem:tg-t-slot}
Let $\chi$ contain the factor $v$, and let $\mathcal X_{a,v}\subset\End(R_{a,v})$ be the span of the $hxh^{-1}$ with $x\in M_{a,v}$ and $h\in G_v(\C)$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:tg-t-slot-ext} $M_{a,v}$ and $\mathcal Y_\chi$ are stable under ${}^\dagger$, hence semisimple, and $\alpha_{\chi,v}$ extends uniquely to a $G_v(\C)$-equivariant linear map $\hat\alpha_{\chi,v}\colon\mathcal X_{a,v}\to\mathcal X_{a,v}$, which satisfies $\Tr(\hat\alpha_{\chi,v}(x)\hat\alpha_{\chi,v}(x'))=\Tr(xx')$.
\item\label{it:tg-t-slot-sign} Let $\mathcal I\subset\End(R_{a,v})$ be an irreducible $G_v$-submodule that occurs in $\End(R_{a,v})$ exactly once, on which the trace form is nondegenerate, and with $\mathcal I\cap\mathcal X_{a,v}\ne0$. Then $\hat\alpha_{\chi,v}$ is $1$ or $-1$ on $\mathcal I$.
\item\label{it:tg-t-slot-impl} Let $h\in G_v(\C)$ be such that the algebra $\mathcal C_h$ generated by $M_{a,v}$ and $hM_{a,v}h^{-1}$ is semisimple, for instance $h\in G_{v,u}$. Then there is $\iota_h\in\GL(R_{a,v})$ with $\iota_hx\iota_h^{-1}=\alpha_{\chi,v}(x)$ and $\iota_hhxh^{-1}\iota_h^{-1}=h\alpha_{\chi,v}(x)h^{-1}$ for all $x\in M_{a,v}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:tg-t-slot-ext} The algebra $e_\chi Me_\chi$ is stable under ${}^*$, and for $x\in M_{a,v}$, $(x\otimes1)^*=x^\dagger\otimes1$ lies in $e_\chi Me_\chi\cap(\End(R_{a,v})\otimes1)=M_{a,v}\otimes1$; likewise for $\mathcal Y_\chi$. An algebra of operators stable under the adjoint of a positive definite form is semisimple (\cref{lem:star}\labelcref{it:star-ss}). For $x,x'\in M_{a,v}$ and $h_1,h_2\in G_v(\C)$, \cref{lem:tg-slots}\labelcref{it:tg-slots-words} with $r=1$, at $h_1^{-1}h_2$, gives $\Tr(h_1x'h_1^{-1}\,h_2xh_2^{-1})=\Tr(h_1\alpha_{\chi,v}(x')h_1^{-1}\,h_2\alpha_{\chi,v}(x)h_2^{-1})$. For $h\in G_{v,u}$, which acts unitarily for $Q_{a,v}$, $(hxh^{-1})^\dagger=hx^\dagger h^{-1}$. The span of the $hxh^{-1}$ with $h\in G_{v,u}$ is stable under $G_{v,u}$, hence under its Zariski closure $G_v(\C)$ (\cref{lem:unitary}\labelcref{it:unitary-G}), so it is $\mathcal X_{a,v}$. Hence $\mathcal X_{a,v}$ is stable under ${}^\dagger$, and as $\Tr(xx^\dagger)>0$ for $x\ne0$, the trace form on $\mathcal X_{a,v}$ is nondegenerate. As $\alpha_{\chi,v}$ maps $M_{a,v}$ onto itself, the $h\alpha_{\chi,v}(x)h^{-1}$ span $\mathcal X_{a,v}$; so if $\sum_lc_lh_lx_lh_l^{-1}=0$, then $\sum_lc_lh_l\alpha_{\chi,v}(x_l)h_l^{-1}$ pairs to $0$ with $\mathcal X_{a,v}$, and is $0$. So $\hat\alpha_{\chi,v}(\sum_lc_lh_lx_lh_l^{-1})=\sum_lc_lh_l\alpha_{\chi,v}(x_l)h_l^{-1}$ is well defined; it is equivariant, unique as the $hxh^{-1}$ span $\mathcal X_{a,v}$, and it preserves the trace form by the identity above.

\labelcref{it:tg-t-slot-sign} As $\mathcal I$ is irreducible and meets the $G_v$-stable $\mathcal X_{a,v}$, it lies in $\mathcal X_{a,v}$, and it is the $\mathcal I$-isotypic part of $\mathcal X_{a,v}$. So $\hat\alpha_{\chi,v}$ maps $\mathcal I$ onto itself and is a scalar $s$ on it, by Schur's lemma; by \labelcref{it:tg-t-slot-ext}, $s^2\Tr(xx')=\Tr(xx')$ for $x,x'\in\mathcal I$, so $s^2=1$.

\labelcref{it:tg-t-slot-impl} Let $\Pi$ be the free product of two copies of $M_{a,v}$, and $r_1,r_2\colon\Pi\to\End(R_{a,v})$ the homomorphisms given on the two copies by $x\mapsto x$, $x\mapsto hxh^{-1}$, and by $x\mapsto\alpha_{\chi,v}(x)$, $x\mapsto h\alpha_{\chi,v}(x)h^{-1}$. Both have image $\mathcal C_h$, as $\alpha_{\chi,v}(M_{a,v})=M_{a,v}$, and $\Tr r_1=\Tr r_2$ by \cref{lem:tg-slots}\labelcref{it:tg-slots-words}, as $\Pi$ is spanned by alternating products. As $\mathcal C_h$ is semisimple, \cref{lem:trace-iso} gives $\iota_h$. If $h\in G_{v,u}$, then $\mathcal C_h$ is stable under ${}^\dagger$, hence semisimple.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:tg-central}
Let $w$ be a factor. Then $h_0^{-1}\alpha(h_0)$ is central in $M$ for $h_0\in G_w(\C)\cap M$, and $X-\alpha(X)$ is central in $M$ for $X\in\Lie G_w\cap M$. If $X\in\Lie G_w\cap M$, $\alpha(X)e_\chi=s_\chi Xe_\chi$ and $\alpha(X)e_{\chi'}=s_{\chi'}Xe_{\chi'}$ with $s_\chi,s_{\chi'}\in\C$, then $(1-s_{\chi'})Xf=(1-s_\chi)fX$ for every arrow $f$ from $\chi$ to $\chi'$. In particular, if $s_\chi=-1$, and $s_{\chi'}=1$ or $\chi'$ misses $w$, then the arrows from $\chi$ to $\chi'$ vanish on $Xe_\chi V$, and the arrows from $\chi'$ to $\chi$ take values in the kernel of $X$ on $e_\chi V$.
\end{lemma}

\begin{proof}
Let $h_0\in G_w(\C)\cap M$. Its inverse is a polynomial in $h_0$, so $h_0\in M^\times$ normalizes $M$, and by \cref{lem:twist}\labelcref{it:tw-words}, $\alpha(h_0)\,\alpha(Y)\,\alpha(h_0)^{-1}=\alpha(h_0Yh_0^{-1})=h_0\,\alpha(Y)h_0^{-1}$ for $Y\in M$. As $\alpha(M)=M$, $h_0^{-1}\alpha(h_0)$ is central in $M$. For $X\in\Lie G_w\cap M$ and $\zeta\in\C$, $\exp(\zeta X)$ lies in $G_w(\C)\cap M$ and $\alpha(\exp\zeta X)=\exp(\zeta\alpha(X))$, so $\exp(-\zeta X)\exp(\zeta\alpha(X))$ is central in $M$ for all $\zeta$, and so is its derivative $\alpha(X)-X$ at $\zeta=0$. For an arrow $f$ from $\chi$ to $\chi'$, $f=e_{\chi'}fe_\chi$, and $e_\chi\in M$ commutes with $X-\alpha(X)$; so $(X-\alpha(X))f=(1-s_{\chi'})Xf$ and $f(X-\alpha(X))=(1-s_\chi)fX$. If $\chi'$ misses $w$, then $Xe_{\chi'}=0$, and the value of $s_{\chi'}$ does not matter. The last assertion follows, applied to the arrows in both directions.
\end{proof}

\begin{lemma}\label{lem:tg-propagate}
Let $w$ be a factor and $h_0\in G_w(\C)\cap M$, and suppose that $\alpha(h_0)e_\chi=s_\chi h_0e_\chi$ with $s_\chi\in\C$ for every $\chi$. Then $s_\chi=1$ if $\chi$ misses $w$, and $s_\chi=s_{\chi'}$ whenever there is a nonzero arrow from $\chi$ to $\chi'$.
\end{lemma}

\begin{proof}
By \cref{lem:tg-central}, $h_0^{-1}\alpha(h_0)$ is central in $M$. It acts on $e_\chi V$ as $s_\chi$, so $s_\chi f=s_{\chi'}f$ for every arrow $f$ from $\chi$ to $\chi'$. If $\chi$ misses $w$, then $h_0e_\chi=e_\chi$, so $\alpha(h_0)e_\chi=\alpha(h_0e_\chi)=e_\chi$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:tg-isolate}
Let $w$ be a factor and $\mathcal K$ a nonempty set of $\chi$ containing $w$, such that there is no nonzero arrow from an element of $\mathcal K$ to a $\chi'\notin\mathcal K$, or from such a $\chi'$ to an element of $\mathcal K$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:tg-t-isolate-alg} Suppose that the $R_{a,w}$, for the constituents $a$ of the $\chi\in\mathcal K$, are one representation $R$ of $G_w$, and that every arrow from $\chi\in\mathcal K$ to $\chi'\in\mathcal K$ lies in $\mathcal A\otimes\Hom(R^w_\chi,R^w_{\chi'})$, for a subspace $\mathcal A\subset\End(R)$. If for all $h$ in a Zariski-dense subset of $G_w(\C)$ some nonscalar $Y\in\End(R)$ commutes with $\mathcal A$ and $h\mathcal Ah^{-1}$, then $M$ is not rigid.
\item\label{it:tg-t-isolate-lie} Let $\mathfrak s\subset\Lie G_w$ be a subspace whose elements commute with every arrow between elements of $\mathcal K$. If $\mathfrak s\cap\operatorname{Ad}(h)\mathfrak s\ne0$ for all $h$ in a Zariski-dense subset of $G_w(\C)$, then $M$ is not rigid.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $e_{\mathcal K}=\sum_{\chi\in\mathcal K}e_\chi$, $G''=\prod_{x\ne w}G_x$, $h$ in the given subset of $G_w(\C)$ and $h''\in G''(\C)$. In case \labelcref{it:tg-t-isolate-alg} let $\hat Y$ act on $e_\chi V$ as $Y\otimes1$ for $\chi\in\mathcal K$, and as $0$ on the other $e_\chi V$; in case \labelcref{it:tg-t-isolate-lie} let $\hat Y=Xe_{\mathcal K}$ with $0\ne X\in\mathfrak s\cap\operatorname{Ad}(h)\mathfrak s$. As $V=\bigoplus_\chi e_\chi V$ and the arrows between $\mathcal K$ and its complement vanish, $\hat Y$ commutes with $M$, that is, $\hat Y\in D$. The element $h^{-1}\hat Yh$ is formed in the same way from $h^{-1}Yh$, which commutes with $\mathcal A$, or from $\operatorname{Ad}(h^{-1})X\in\mathfrak s$, so it lies in $D$ too. As $h''$ commutes with $\hat Y$ and $h^{-1}\hat Yh$, $\hat Y\in D\cap(hh'')D(hh'')^{-1}$. But $\hat Y$ does not commute with $G_w(\C)$, as $Y$, or the action of $X\ne0$ on a nontrivial irreducible $R_{a,w}$, is not a scalar; so $\hat Y\notin D_0$. The set of $h_1\in G(\C)$ with $\dim(D\cap h_1Dh_1^{-1})>\dim D_0$ is Zariski closed, as this dimension is upper semicontinuous in $h_1$, and it contains the products $hh''$, which are Zariski dense in $G(\C)=G_w(\C)G''(\C)$. So it is $G(\C)$, and $M$ is not rigid.
\end{proof}

\Cref{lem:tg-t-involutions} applies to $A=R_{a,w}$, for $\chi$ containing the factor $w$, with $H=G_w$, $K=G_{w,u}$ and the form $Q_{a,w}$, whose adjoint is ${}^\dagger$ (\cref{lem:unitary}\labelcref{it:unitary-G,it:unitary-schur}).

\emph{Factors.} As $P_\C$ is generated by the $\sigma\mu_0$, $\sigma\in\operatorname{Aut}(\C)$ (\cref{sec:tg-reduction}), its commutant $M$ is the set of endomorphisms of $V$ that commute with every $d(\sigma\mu_0)(1)$, an idempotent. For a factor $v$, $m_{\sigma,v}$ is semisimple, and $\operatorname{ad}m_{\sigma,v}$ has eigenvalues in $\{-1,0,1\}$. Let $v\in J_a$. If $m_{\sigma,v}\ne0$, then by \cref{lem:active}\labelcref{it:active-two} $d(\sigma\mu_0)(1)$ acts on $R_a\otimes U_a$ as $m_{\sigma,v}$ on the tensor factor $R_{a,v}$ plus a scalar $c_{\sigma,a}$, and $R_{a,v}$ lies in the set $\mathcal A(m_{\sigma,v})$ of \cref{lem:match-types}; if $m_{\sigma,v}=0$, it acts on each $e_\chi V$, $\chi$ with constituent $a$, as $1$ on $R_{a,v}$ tensored with an endomorphism of $R^v_\chi$. Let $\mathfrak g_v\subset\Lie G_v$ be the Lie algebra generated by the $m_{\sigma,v}$, $\sigma\in\operatorname{Aut}(\C)$.

\begin{lemma}\label{lem:tg-t-place}
Let $v$ be a factor.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:tg-t-place-ss} Every irreducible representation of $\Lie G_v$ is a semisimple $\mathfrak g_v$-module, and $M_{a,v}$ is $\End_{\mathfrak g_v}(R_{a,v})$ for every constituent $a$ with $v\in J_a$.
\item\label{it:tg-t-place-arrows} Let $\chi$ and $\chi'$ contain $v$, and let $\mathcal B$ be the space of $B\in\Hom(R_{a,v},R_{a',v})$ with $m_{\sigma,v}B-Bm_{\sigma,v}=(c_{\sigma,a}-c_{\sigma,a'})B$ for every $\sigma$ with $m_{\sigma,v}\ne0$. Then $e_{\chi'}Me_\chi=\mathcal B\otimes\mathcal Y$ for a subspace $\mathcal Y\subset\Hom(R^v_\chi,R^v_{\chi'})$. For $X\in\mathfrak g_v$ the map $B\mapsto XB-BX$ is a scalar $\nu(X)$ on $\mathcal B$, where $\nu$ is a linear form vanishing on $[\mathfrak g_v,\mathfrak g_v]$. If $R_{a,v}\cong R_{a',v}$, then, identifying them, $\nu=0$ and $\mathcal B=M_{a,v}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:tg-t-place-ss} Let $R$ be an irreducible representation of $\Lie G_v$. The eigenvalues of $m_{\sigma,v}$ on $R$ lie in $\lambda+\Z$ for some $\lambda$, as those of $\operatorname{ad}m_{\sigma,v}$ are integers; so the image of $\sigma\mu_0(\zeta)$ in the adjoint group $G_v^{\rm ad}$, which acts on the subspaces of $R$, acts on them as $\sum_l\zeta^l\pi_l$, with $\pi_l$ the projection onto the eigenspace of $m_{\sigma,v}$ for $\lambda+l$. The image $P_v$ of $P_\C$ in $G_v^{\rm ad}$ is generated by the images of the $\sigma\mu_0$, so a subspace of $R$ stable under $\mathfrak g_v$ is stable under $P_v$, hence under its Lie algebra $\mathfrak m_v$, the image of $\Lie P_\C$ in $\Lie G_v$. As $\mathfrak m_v$, the image of the reductive $\Lie P_\C$, is reductive, and its center, the image of that of $\Lie P_\C$, consists of semisimple elements, $R$ is a semisimple $\mathfrak m_v$-module, hence a semisimple $\mathfrak g_v$-module. For $R=R_{a,v}$, $P_{a,v}$ is the image of $P_v$ in $\operatorname{PGL}(R_{a,v})$, generated by the images of the $\sigma\mu_0(\zeta)$; by the description above, its commutant $M_{a,v}$ is the commutant of the $m_{\sigma,v}$, which is $\End_{\mathfrak g_v}(R_{a,v})$.

\labelcref{it:tg-t-place-arrows} Let $f\in\Hom(e_\chi V,e_{\chi'}V)$, and write $f=\sum_lB_l\otimes u_l$ with the $B_l$ linearly independent and the $u_l$ linearly independent. For $\sigma$ with $m_{\sigma,v}\ne0$,
\[
d(\sigma\mu_0)(1)\,f-f\,d(\sigma\mu_0)(1)=\sum_l\bigl(m_{\sigma,v}B_l-B_lm_{\sigma,v}-(c_{\sigma,a}-c_{\sigma,a'})B_l\bigr)\otimes u_l,
\]
and for $\sigma$ with $m_{\sigma,v}=0$ it is $\sum_lB_l\otimes(n'_\sigma u_l-u_ln_\sigma)$, with $n_\sigma$ and $n'_\sigma$ the actions of $d(\sigma\mu_0)(1)$ on $R^v_\chi$ and $R^v_{\chi'}$. So $f\in M$ if and only if every $B_l$ lies in $\mathcal B$ and every $u_l$ in the space $\mathcal Y$ of the $u$ with $n'_\sigma u=un_\sigma$ for all $\sigma$ with $m_{\sigma,v}=0$; that is, $e_{\chi'}Me_\chi=\mathcal B\otimes\mathcal Y$. The $X\in\Lie G_v$ for which $B\mapsto XB-BX$ maps $\mathcal B$ to itself as a scalar $\nu(X)$ form a Lie algebra, on which $\nu$ is linear and vanishes on brackets, as two such maps commute on $\mathcal B$; it contains the $m_{\sigma,v}$, hence $\mathfrak g_v$. If $R_{a,v}\cong R_{a',v}$, then $m_{\sigma,v}$ has the same eigenvalues on both, and as $d(\sigma\mu_0)(1)$ has the eigenvalues $0$ and $1$, $c_{\sigma,a}=c_{\sigma,a'}$; so $\mathcal B=\End_{\mathfrak g_v}(R_{a,v})=M_{a,v}$ by \labelcref{it:tg-t-place-ss}.
\end{proof}

\emph{Factors of type $\mathrm A$.} Let $v$ be a factor of type $\mathrm A_{n-1}$. We identify the simply connected cover of $G_v$ with $\SL(\mathcal W)$, $\dim\mathcal W=n$, so that $\Lie G_v=\mathfrak{sl}(\mathcal W)$ and $\SL(\mathcal W)$ acts on $V$ through $G_v(\C)$. For $1\le j\le n-1$ let $\partial_j$ be the representation of $\mathfrak{gl}(\mathcal W)$ on $\Lambda^j\mathcal W$ by derivations; it is injective. Some $m_{\sigma,v}$ is nonzero, as otherwise $M_{a,v}=\End(R_{a,v})$ by \cref{lem:tg-t-place}\labelcref{it:tg-t-place-ss}, and $P_{a,v}$, which is not a torus (\cref{lem:tg-slots}\labelcref{it:tg-slots-torus}), would be trivial; so by \cref{lem:match-types} each $R_{a,v}$, $v\in J_a$, is isomorphic to some $\Lambda^j\mathcal W$, on which $h\in\SL(\mathcal W)$ acts as $\Lambda^j(h)$. Let $\mathcal N=\End_{\mathfrak g_v}(\mathcal W)$. As $[\partial_jY,\partial_jX]=\partial_j[Y,X]$ and $\partial_j$ is injective, $\partial_jY$ lies in $M_{a,v}=\End_{\mathfrak g_v}(\Lambda^j\mathcal W)$ if and only if $Y\in\mathcal N$, for $Y\in\mathfrak{gl}(\mathcal W)$.

\begin{lemma}\label{lem:tg-t-sign}
Let $v$ be of type $\mathrm A_{n-1}$, $n\ge3$, and let $\chi$ contain $v$, with $R_{a,v}\cong\Lambda^j\mathcal W$. There is $s_\chi\in\{1,-1\}$ with
\[
\alpha_{\chi,v}(\partial_jY)=s_\chi\,\partial_jY+(1-s_\chi)\,j\Tr(Y)/n\qquad(Y\in\mathcal N),
\]
unique if $\mathcal N\ne\C$. If $\partial_j(\mathcal N)$ generates $M_{a,v}$ and $s_\chi=1$, then $\alpha_{\chi,v}=\mathrm{id}$.
\end{lemma}

\begin{proof}
Write $Y^\circ=Y-\Tr(Y)/n$, so that $\partial_jY=\partial_jY^\circ+j\Tr(Y)/n$. If $\mathcal N=\C$, any $s_\chi$ will do, as $\alpha_{\chi,v}(1)=1$. Otherwise some $\partial_jY^\circ\ne0$ lies in $M_{a,v}\cap\partial_j(\mathfrak{sl}(\mathcal W))$. By \cref{lem:ext-adjoint}, the adjoint representation $\partial_j(\mathfrak{sl}(\mathcal W))$ occurs in $\End(\Lambda^j\mathcal W)$ exactly once, and $\Tr(\partial_jX\,\partial_jX')=\binom{n-2}{j-1}\Tr(XX')$ for $X,X'\in\mathfrak{sl}(\mathcal W)$; so \cref{lem:tg-t-slot}\labelcref{it:tg-t-slot-sign} gives $s_\chi=\pm1$ with $\alpha_{\chi,v}(\partial_jY^\circ)=s_\chi\partial_jY^\circ$ for $Y\in\mathcal N$, and the formula follows.
\end{proof}

\begin{lemma}\label{lem:tg-t-std}
Let $v$ be of type $\mathrm A_{n-1}$, $n\ge3$, and suppose that every $R_{a,v}$ with $v\in J_a$ is isomorphic to $\mathcal W$ or to $\mathcal W^*$. If $\alpha_{\chi,v}\ne\mathrm{id}$ for some $\chi$, then $M$ is not rigid.
\end{lemma}

\begin{proof}
Exchanging $\mathcal W$ and $\mathcal W^*$ if necessary, we may assume that $\alpha_{\chi_0,v}\ne\mathrm{id}$ with $R_{a_0,v}\cong\mathcal W$, $a_0$ the constituent of $\chi_0$. By \cref{lem:tg-t-place}\labelcref{it:tg-t-place-ss}, $M_{a,v}$ is $\mathcal N$ if $R_{a,v}\cong\mathcal W$, and $\mathcal N^\vee=\{Y^\vee:Y\in\mathcal N\}\subset\End(\mathcal W^*)$ if $R_{a,v}\cong\mathcal W^*$, $Y^\vee$ denoting the transpose.

(1) \emph{$\mathcal W=\mathcal W_+\oplus\mathcal W_-$ with $\mathcal W_\pm$ irreducible and inequivalent $\mathfrak g_v$-modules of dimension $n/2$, $\mathcal N=\C1_+\oplus\C1_-$ with $1_\pm$ the projections, $1_\pm^\dagger=1_\pm$ for $Q_{a_0,v}$, and $\alpha_{\chi_0,v}(1_+)=1_-$.} By \cref{lem:tg-t-sign} with $j=1$, $s_{\chi_0}=-1$, so $\alpha_{\chi_0,v}(Y)=2\Tr(Y)/n-Y$ on $\mathcal N$. For trace-free $Y,Y'\in\mathcal N$, multiplicativity gives
\[
YY'=\alpha_{\chi_0,v}(Y)\alpha_{\chi_0,v}(Y')=\alpha_{\chi_0,v}(YY')=2\Tr(YY')/n-YY',
\]
so $YY'$ is a scalar. The space $\mathcal N^\circ$ of trace-free elements of $\mathcal N$ is stable under ${}^\dagger$ (\cref{lem:tg-t-slot}\labelcref{it:tg-t-slot-ext}), so for $0\ne Y\in\mathcal N^\circ$, $Y^\dagger Y=\Tr(Y^\dagger Y)/n\ne0$, and $Y$ is invertible; then $Y^{-1}Y'=nY^\dagger Y'/\Tr(Y^\dagger Y)$ is a scalar for $Y'\in\mathcal N^\circ$. So $\mathcal N^\circ=\C Y_0$, as $\mathcal N\ne\C$; $Y_0^2$ is a nonzero scalar and $\Tr Y_0=0$, so $Y_0$ has two eigenvalues $\pm\lambda$, each of multiplicity $n/2$, and $\mathcal N=\C1_+\oplus\C1_-$, with $1_\pm$ the projections onto the eigenspaces $\mathcal W_\pm$, which $\alpha_{\chi_0,v}(Y_0)=-Y_0$ exchanges. As $\mathcal W$ is a semisimple $\mathfrak g_v$-module (\cref{lem:tg-t-place}\labelcref{it:tg-t-place-ss}) with commutant $\C\times\C$, the $\mathcal W_\pm$ are irreducible and inequivalent. As $\mathcal N$ is commutative and stable under ${}^\dagger$, $1_+^\dagger$ is $1_+$ or $1_-$, and it is $1_+$, as $\Tr(1_+1_+^\dagger)>0$. In particular $n\ge4$.

(2) \emph{Let $x_+=1_+-1_-\in\mathfrak{sl}(\mathcal W)$, and $\mathcal K^-$ the set of $\chi$ containing $v$ with $s_\chi=-1$. There is no nonzero arrow between an element of $\mathcal K^-$ and a $\chi\notin\mathcal K^-$, and the arrows between elements of $\mathcal K^-$ commute with $x_+$.} The element $x_+$ of $\Lie G_v$ acts on $e_\chi V$ as $x_+\otimes1$ or $-x_+^\vee\otimes1$ if $\chi$ contains $v$, which lies in $M_{a,v}\otimes1$, and as $0$ if $\chi$ misses $v$; so $x_+\in M$. For $\chi$ containing $v$, $M_{a,v}\ne\C$, and \cref{lem:tg-t-sign} gives $s_\chi=\pm1$ with $\alpha(x_+)e_\chi=s_\chi x_+e_\chi$. As $x_+$ is invertible on $e_\chi V$ for every such $\chi$, (2) follows from \cref{lem:tg-central}.

(3) \emph{There is no nonzero arrow between $\chi\in\mathcal K^-$ with $R_{a,v}\cong\mathcal W$ and $\chi'\in\mathcal K^-$ with $R_{a',v}\cong\mathcal W^*$.} As $(e_{\chi'}Me_\chi)^*=e_\chi Me_{\chi'}$, it suffices to treat arrows from $\chi$ to $\chi'$. Suppose there is one, and let $\mathcal B\subset\Hom(\mathcal W,\mathcal W^*)$, $\mathcal Y$ and $\nu$ be as in \cref{lem:tg-t-place}\labelcref{it:tg-t-place-arrows}, so that $\mathcal B\ne0\ne\mathcal Y$. We regard the elements of $\Hom(\mathcal W,\mathcal W^*)$ as bilinear forms on $\mathcal W$, and write $B^\vee$ for the transposed form; then $\mathcal B$ is stable under $B\mapsto B^\vee$, as its defining equations $-m_{\sigma,v}^\vee B-Bm_{\sigma,v}=(c_{\sigma,a}-c_{\sigma,a'})B$ are, and under $B\mapsto B1_\pm$, as $1_\pm\in\mathcal N$. Writing an arrow $\sum_lB_l\otimes u_l$ with linearly independent $u_l$, (2) gives $B_lx_+=-x_+^\vee B_l$, that is, $B_l$ vanishes on $\mathcal W_+\times\mathcal W_+$ and on $\mathcal W_-\times\mathcal W_-$. Replacing $B_l\ne0$ by $B_l1_+$, or by $(B_l1_-)^\vee=(B_l1_-)^\vee1_+$, we find $0\ne B_+\in\mathcal B$ vanishing on $\mathcal W_-$ and mapping $\mathcal W_+$ to the dual $\mathcal W_-^*$ of $\mathcal W_-$, with $B_+X+\nu(X)B_+=-X^\vee B_+$ for $X\in\mathfrak g_v$. As $\mathcal W_+$ and $\mathcal W_-^*$ are irreducible $\mathfrak g_v$-modules, $B_+$ is an isomorphism $\mathcal W_+\to\mathcal W_-^*$ by Schur's lemma. So $B_0=B_++B_+^\vee\in\mathcal B$ is a nondegenerate symmetric form on $\mathcal W$, and $B_0x_+=-x_+^\vee B_0$, so that $x_+$ is skew for $B_0$. Its inverse $B_0^{-1}\colon\mathcal W^*\to\mathcal W$ satisfies the defining equations of the space $\mathcal B'$ of \cref{lem:tg-t-place}\labelcref{it:tg-t-place-arrows} for the arrows from $\chi'$ to $\chi$, which are those of $\mathcal B$ multiplied by $B_0^{-1}$ on both sides.

Let $0\ne u\in\mathcal Y$ and $f=B_0\otimes u$. As $f^*=B_0^\dagger\otimes u^\dagger$ is an arrow from $\chi'$ to $\chi$, $u^\dagger$ lies in the corresponding space $\mathcal Y'$, so $B_0^{-1}\otimes u^\dagger$ is an arrow from $\chi'$ to $\chi$, and so is $(B_0^{-1}\otimes u^\dagger)\bigl((B_0\otimes u)(B_0^{-1}\otimes u^\dagger)\bigr)^l=B_0^{-1}\otimes(u^\dagger u)^lu^\dagger$ for $l\ge0$. As $u^\dagger u\ne0$ is self-adjoint, there is a polynomial $q$ such that $e_1=q(u^\dagger u)u^\dagger u$ is a nonzero idempotent; then $f'=B_0^{-1}\otimes q(u^\dagger u)u^\dagger$ is an arrow from $\chi'$ to $\chi$ with $f'f=1\otimes e_1$. An element $h\in\SL(\mathcal W)$ acts on $e_\chi V$ as $h\otimes1$ and on $e_{\chi'}V$ as $h^{-\vee}\otimes1$, so $f'hfh^{-1}=\Delta_h\otimes e_1$ with $\Delta_h=B_0^{-1}h^{-\vee}B_0h^{-1}$. As $n\ge3$, $\Hom(\mathcal W,\mathcal W^*)=S^2\mathcal W^*\oplus\Lambda^2\mathcal W^*$ and $\Hom(\mathcal W^*,\mathcal W)=S^2\mathcal W\oplus\Lambda^2\mathcal W$ are sums of two inequivalent irreducible representations, and $B_0$ and $B_0^{-1}$ are symmetric; so by \cref{lem:tg-arrows}\labelcref{it:tg-t-arrows-iso}, $\alpha(f)=B_0\otimes u_1$ and $\alpha(f')=B_0^{-1}\otimes u_2$, and $\alpha(f')h\alpha(f)h^{-1}=\Delta_h\otimes e_2$ with $e_2=u_2u_1$. As $\alpha$ preserves traces, $n\Tr(e_2^l)=\Tr(\alpha(f'f)^l)=\Tr((f'f)^l)=n\Tr(e_1)$ for $l\ge1$. For $l_1,l_2,l_3\ge1$, \cref{lem:twist}\labelcref{it:tw-words} for the word
\[
\Tr\bigl((f'hfh^{-1})^{l_1}\,x_+e_\chi\,(f'hfh^{-1})^{l_2}\,x_+e_\chi\,(f'hfh^{-1})^{l_3}\,x_+e_\chi\bigr),
\]
with $\alpha(x_+e_\chi)=-x_+e_\chi$, gives $T(h)\Tr(e_1)=-T(h)\Tr(e_1)$ for the trace $T(h)$ of $\Delta_h^{l_1}x_+\Delta_h^{l_2}x_+\Delta_h^{l_3}x_+$; so $T(h)=0$ for all $h\in\SL(\mathcal W)$. Let $b_1,\dots,b_n$ be a basis of $\mathcal W$ orthonormal for $B_0$, and $x_{ll'}=B_0(b_l,x_+b_{l'})$ the entries of the skew-symmetric matrix of $x_+$. In this basis $\Delta_h=(hh^\vee)^{-1}$, and every symmetric matrix of determinant $1$ is $hh^\vee$ with $h\in\SL(\mathcal W)$, as nondegenerate symmetric matrices are congruent and $h$ may be replaced by $h\operatorname{diag}(-1,1,\dots,1)$. So for distinct nonzero $\lambda_1,\dots,\lambda_n$ with product $1$,
\[
0=\sum_{l,l',l''}\lambda_l^{l_1}\lambda_{l'}^{l_2}\lambda_{l''}^{l_3}\,x_{ll'}x_{l'l''}x_{l''l}\qquad(1\le l_1,l_2,l_3\le n),
\]
and as the functions $(l_1,l_2,l_3)\mapsto\lambda_l^{l_1}\lambda_{l'}^{l_2}\lambda_{l''}^{l_3}$ for distinct triples $(l,l',l'')$ are linearly independent, $x_{12}x_{23}x_{31}=0$. But the basis may be changed by any element of the irreducible group $\operatorname{SO}(B_0)$, and the regular function $h'\mapsto B_0(h'b_1,x_+h'b_2)B_0(h'b_2,x_+h'b_3)B_0(h'b_3,x_+h'b_1)$ on it is not $0$, as none of its factors is: $\operatorname{SO}(B_0)$ acts transitively on the orthonormal pairs, as $n\ge3$, and $B_0(r,x_+r')\ne0$ for some orthonormal pair $(r,r')$, as $x_+\ne0$ is skew. This contradiction proves (3).

(4) \emph{Conclusion.} Let $\mathcal K$ be the set of $\chi\in\mathcal K^-$ with $R_{a,v}\cong\mathcal W$, which contains $\chi_0$. By (2) and (3), there is no nonzero arrow between an element of $\mathcal K$ and a $\chi\notin\mathcal K$, and by \cref{lem:tg-t-place}\labelcref{it:tg-t-place-arrows}, every arrow from $\chi\in\mathcal K$ to $\chi'\in\mathcal K$ lies in $\mathcal N\otimes\Hom(R^v_\chi,R^v_{\chi'})$. By \cref{lem:tg-t-involutions}, with $p=1_+$, for every $h\in G_v(\C)$ a nonscalar element of $\End(\mathcal W)$ commutes with $\mathcal N=\C+\C1_+$ and with $h\mathcal Nh^{-1}$. So $M$ is not rigid, by \cref{lem:tg-isolate}\labelcref{it:tg-t-isolate-alg}.
\end{proof}

\begin{lemma}\label{lem:tg-kernel}
Let $v$ be a factor and $x\in\Lie G_v$ such that, for every $\chi'$ containing $v$, $x$ acts on $e_{\chi'}V$ as $y_{a'}\otimes1$ with $y_{a'}\in M_{a',v}$, $a'$ being the constituent of $\chi'$, and $x$ acts as $0$ on $e_{\chi'}V$ for every $\chi'$ missing $v$; so $x\in M$. Let $\chi$ contain $v$, with constituent $a$ and $\alpha(xe_\chi)=-xe_\chi$, and let $p\in M_{a,v}$ be an idempotent with $pM_{a,v}p=\C p$ and $\alpha_{\chi,v}(p)=p$. For $h\in G_v(\C)$, acting on $R_{a,v}$, put $x_h=hy_ah^{-1}$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:tg-kernel-in} Let $\chi'$ contain $v$, with $\alpha(xe_{\chi'})=xe_{\chi'}$ and $R_{a',v}=R_{a,v}$, identified so that $y_{a'}=y_a$, and suppose that every arrow from $\chi$ to $\chi'$ and every arrow from $\chi'$ to $\chi$ is $p\otimes u$ for some $u$. If $\Tr((px_hp)^2)\ne0$ for some $h\in G_v(\C)$, then every arrow from $\chi$ to $\chi'$ is $0$.
\item\label{it:tg-kernel-out} Let $\chi'$ miss $v$, and suppose that $f=f(p\otimes1)$ for every arrow $f$ from $\chi$ to $\chi'$. Let $h_1\in G_v(\C)$ and $T\subset G_v(\C)$ a set of elements that commute with $y_a$, and suppose that $pR_{a,v}$ has a basis in which $px_{h_1}p$ and the $p(h_1h_2)^{-1}p$, $h_2\in T$, are diagonal, that $px_{h_1}p\ne0$, and that the diagonal entries of $p(h_1h_2)^{-1}p$ are pairwise distinct for some $h_2\in T$. Then every arrow from $\chi$ to $\chi'$ is $0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:tg-kernel-in} Let $f=p\otimes u_0$ be an arrow from $\chi$ to $\chi'$. Then $f^*$ is an arrow from $\chi'$ to $\chi$, and $\alpha(f)$ and $\alpha(f^*)$ are arrows from $\chi$ to $\chi'$ and from $\chi'$ to $\chi$; write $f^*=p\otimes u'_0$, $\alpha(f)=p\otimes u_1$ and $\alpha(f^*)=p\otimes u_2$. As $\alpha$ preserves traces, $\Tr\alpha(ff^*)=\Tr(ff^*)$, that is, $\Tr(p)\Tr(u_1u_2)=\Tr(p)\Tr(u_0u'_0)$. For $h\in G_v(\C)$, $hxe_\chi h^{-1}$ and $hxe_{\chi'}h^{-1}$ act as $x_h\otimes1$ on $e_\chi V$ and on $e_{\chi'}V$. As $\alpha(xe_\chi)=-xe_\chi$ and $\alpha(xe_{\chi'})=xe_{\chi'}$, \cref{lem:twist}\labelcref{it:tw-words} for the word $\Tr(f\,hxe_\chi h^{-1}\,f^*\,hxe_{\chi'}h^{-1})$ gives
\[
\Tr\bigl((px_hp)^2\bigr)\Tr(u_0u'_0)=-\Tr\bigl((px_hp)^2\bigr)\Tr(u_1u_2),
\]
so $\Tr((px_hp)^2)\Tr(ff^*)=0$ for all $h$. For an $h$ with $\Tr((px_hp)^2)\ne0$ this gives $\Tr(ff^*)=0$, and $f=0$.

\labelcref{it:tg-kernel-out} Let $f\ne0$ be an arrow from $\chi$ to $\chi'$. As $\mathcal Y_\chi$ is semisimple (\cref{lem:tg-t-slot}\labelcref{it:tg-t-slot-ext}), $1$ is a sum of primitive idempotents of $\mathcal Y_\chi$, and for one of them, $e'$, $f_1=f(p\otimes e')\ne0$. Let $p_1=p\otimes e'$. As $pM_{a,v}p=\C p$ and $e'\mathcal Y_\chi e'=\C e'$, $p_1Mp_1=\C p_1$ (\cref{lem:tg-slots}\labelcref{it:tg-slots-tensor}), so $p_1f_1^*f_1p_1=c_0p_1$ with $c_0\Tr(p_1)=\Tr(f_1f_1^*)>0$, and $f_2=c_0^{-1}p_1f_1^*$ is an arrow from $\chi'$ to $\chi$ with $f_2f_1=p_1$. By \cref{lem:tg-slots}\labelcref{it:tg-slots-alpha}, as $\alpha_{\chi,v}(p)=p$ and $\alpha$ preserves traces, $\alpha(p_1)=p\otimes e''$ with $e''\in\mathcal Y_\chi$ an idempotent and $\Tr(e'')=\Tr(e')$. Let $h\in G_v(\C)$. As $h$ acts trivially on $e_{\chi'}V$, $hf_1h^{-1}=f_1(h^{-1}\otimes1)$ and $h\alpha(f_1)h^{-1}=\alpha(f_1)(h^{-1}\otimes1)$, so
\[
f_2hf_1h^{-1}=ph^{-1}\otimes e',\qquad\alpha(f_2)\,h\alpha(f_1)h^{-1}=\alpha(p_1)(h^{-1}\otimes1)=ph^{-1}\otimes e''.
\]
\Cref{lem:twist}\labelcref{it:tw-words} for the words $\Tr((f_2hf_1h^{-1})^r\,p_1\,hxe_\chi h^{-1})$, $r\ge0$, gives
\[
\Tr\bigl((ph^{-1}p)^r\,px_hp\bigr)\Tr(e')=-\Tr\bigl((ph^{-1}p)^r\,px_hp\bigr)\Tr(e''),
\]
with $(ph^{-1}p)^0=p$; so these traces vanish. Take $h=h_1h_2$ with $h_2\in T$ such that the diagonal entries of $ph^{-1}p$ are pairwise distinct. Then $x_h=x_{h_1}$, as $h_2$ commutes with $y_a$, and the vanishing for $0\le r<\dim pR_{a,v}$ and the Vandermonde determinant give $px_{h_1}p=0$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:tg-t-ext}
Let $v$ be of type $\mathrm A_{n-1}$, and suppose that $R_{a_1,v}\cong\Lambda^{j_1}\mathcal W$ with $2\le j_1\le n-2$ for some constituent $a_1$ with $v\in J_{a_1}$. If $\alpha_{\chi,v}\ne\mathrm{id}$ for some $\chi$ containing $v$, then $M$ is not rigid.
\end{lemma}

\begin{proof}
(1) \emph{Structure.} Let $\sigma$ be such that $m_{\sigma,v}\ne0$. As $\Lambda^{j_1}\mathcal W$ lies in $\mathcal A(m_{\sigma,v})$ and is neither $\mathcal W$ nor $\mathcal W^*$, $m_{\sigma,v}$ lies at an end node (\cref{lem:match-types}), so $m_{\sigma,v}=\pm(p_\sigma-1/n)$ with $p_\sigma$ an idempotent of rank one, by \cref{lem:weight-A}. Let $\mathfrak q_v\subset\mathfrak{gl}(\mathcal W)$ be the Lie algebra generated by the $p_\sigma$ for all such $\sigma$. Then $\mathfrak g_v+\C=\mathfrak q_v+\C$, so $\mathcal N=\End_{\mathfrak q_v}(\mathcal W)$, and $M_{a,v}=\End_{\mathfrak q_v}(R_{a,v})$ for every constituent $a$ with $v\in J_a$, by \cref{lem:tg-t-place}\labelcref{it:tg-t-place-ss}, which also shows that $\mathcal W$ is a semisimple $\mathfrak q_v$-module. Let $\mathcal W_0$ be the subspace killed by $\mathfrak q_v$, and $\mathcal W=\mathcal W_0\oplus\mathcal W_1\oplus\dots\oplus\mathcal W_c$ with irreducible $\mathfrak q_v$-submodules $\mathcal W_l$, $l\ge1$, not killed by $\mathfrak q_v$; let $1_l$ be the projection onto $\mathcal W_l$ along the others, $0\le l\le c$. Each $p_\sigma$ preserves the $\mathcal W_l$ and has rank one, so it is a rank-one idempotent on one $\mathcal W_l$, $l\ge1$, and $0$ on the others. So for $l\ge1$ the image of $\mathfrak q_v$ in $\mathfrak{gl}(\mathcal W_l)$ acts irreducibly and contains a rank-one idempotent, and it is $\mathfrak{gl}(\mathcal W_l)$, by \cref{lem:gl-gen}\labelcref{it:gl-gen-gl}. Hence $\mathfrak q_v=\mathfrak{gl}(\mathcal W_1)\oplus\dots\oplus\mathfrak{gl}(\mathcal W_c)$, and
\[
\mathcal N=\C1_1\oplus\dots\oplus\C1_c\oplus\End(\mathcal W_0).
\]
For a constituent $a$ with $R_{a,v}\cong\Lambda^j\mathcal W$,
\[
\Lambda^j\mathcal W=\bigoplus\Lambda^{d_0}\mathcal W_0\otimes\Lambda^{d_1}\mathcal W_1\otimes\dots\otimes\Lambda^{d_c}\mathcal W_c,
\]
the sum over the $(d_0,\dots,d_c)$ with $d_0+\dots+d_c=j$; we call its nonzero terms the \emph{summands} of $\Lambda^j\mathcal W$. On a summand, $\mathfrak q_v$ acts irreducibly on $\Lambda^{d_1}\mathcal W_1\otimes\dots\otimes\Lambda^{d_c}\mathcal W_c$ and trivially on $\Lambda^{d_0}\mathcal W_0$, and $\partial_j(1_l)$ acts as $d_l$; so these representations of $\mathfrak q_v$ are pairwise inequivalent, and $M_{a,v}$ is the sum, over the summands, of the $\End(\Lambda^{d_0}\mathcal W_0)$ acting on the first factor. It is generated by $\partial_j(\mathcal N)$: the $\partial_j(1_l)$, $0\le l\le c$, generate the projections onto the summands, and $\partial_j(\End(\mathcal W_0))$ generates $\End(\Lambda^{d_0}\mathcal W_0)$ by Burnside's theorem. So $\alpha_{\chi,v}=\mathrm{id}$ if $s_\chi=1$, by \cref{lem:tg-t-sign}, and $M_{a,v}=\C$ if $\mathcal N=\C$. Fix $\chi_1$ with $\alpha_{\chi_1,v}\ne\mathrm{id}$; then $\mathcal N\ne\C$ and $s_{\chi_1}=-1$.

(2) \emph{$\dim\mathcal W_0\le1$.} Let $R_{a,v}\cong\Lambda^j\mathcal W$, $a$ the constituent of $\chi_1$, and $Y,Y'\in\End(\mathcal W_0)\subset\mathcal N$. As $[Y,Y']\in\mathcal N$ is trace-free, and $\alpha_{\chi_1,v}(\partial_jY)+\partial_jY$ and $\alpha_{\chi_1,v}(\partial_jY')+\partial_jY'$ are scalars, \cref{lem:tg-t-sign} gives
\[
-\partial_j[Y,Y']=\alpha_{\chi_1,v}(\partial_j[Y,Y'])=[\alpha_{\chi_1,v}(\partial_jY),\alpha_{\chi_1,v}(\partial_jY')]=[\partial_jY,\partial_jY']=\partial_j[Y,Y'].
\]
As $\partial_j$ is injective, $[Y,Y']=0$; so $\dim\mathcal W_0\le1$. Hence $\mathcal N$ is spanned by the projections $1_l$ onto the nonzero $\mathcal W_l$, $0\le l\le c$, which we call the \emph{parts} of $\mathcal W$; there are at least two, as $\mathcal N\ne\C$. Every $M_{a',v}$ is commutative, spanned by the projections onto the summands of $R_{a',v}$.

(3) \emph{$\mathcal W$ has exactly two parts.} Suppose it has at least three, and number three of them $\mathcal W_1,\mathcal W_2,\mathcal W_3$; let $a$ and $j$ be as in (2). Let $Q'$ be a positive definite Hermitian form on $\mathcal W$ for which the parts are mutually orthogonal, $b_l\in\mathcal W_l$ unit vectors, $l=1,2,3$, and $E_{ll'}$ the endomorphism of $\mathcal W$ that maps $b_{l'}$ to $b_l$ and kills the orthogonal complement of $b_{l'}$. The endomorphism $\Upsilon=E_{21}+E_{32}+E_{13}$ permutes $b_1,b_2,b_3$ cyclically and kills their orthogonal complement. Let $b'_1,b'_2,b'_3$ be orthonormal eigenvectors of $\Upsilon$ for the three cube roots $\lambda_1,\lambda_2,\lambda_3$ of $1$, and $h\in\SL(\mathcal W)$ the unitary map with $hb_l=b'_l$ that fixes the orthogonal complement of $b_1,b_2,b_3$ pointwise, $b'_1$ being multiplied by a suitable scalar of absolute value $1$. Then $h\Upsilon_0h^{-1}=\Upsilon$, with $\Upsilon_0=\sum_l\lambda_lE_{ll}$. Let $x_l=\partial_j(1_l)-j\dim\mathcal W_l/n\in M_{a,v}$, so that $\alpha_{\chi_1,v}(x_l)=-x_l$ by \cref{lem:tg-t-sign}. As $1_l-E_{ll}$ is the orthogonal projection onto a subspace of the orthogonal complement of $b_1,b_2,b_3$, it commutes with $h$; so $hx_lh^{-1}-x_l=\partial_j(hE_{ll}h^{-1}-E_{ll})$, $h$ acting on $R_{a,v}\cong\Lambda^j\mathcal W$ as $\Lambda^j(h)$, and
\[
\Upsilon'=\sum_{l=1}^3\lambda_l\,(hx_lh^{-1}-x_l)=\partial_j(\Upsilon-\Upsilon_0)=\partial_j(E_{21})+\partial_j(E_{32})+\partial_j(E_{13})-\partial_j(\Upsilon_0)
\]
lies in the algebra $\mathcal C_h$ of \cref{lem:tg-t-slot}\labelcref{it:tg-t-slot-impl}. This algebra is semisimple, as $M_{a,v}$ is generated by the $\partial_j(1_l)$, which are self-adjoint for the Hermitian form on $\Lambda^j\mathcal W$ induced by $Q'$, and $\Lambda^j(h)$ is unitary for it, so $\mathcal C_h$ is stable under the adjoint for this form. Let $\iota=\iota_h$ be as in \cref{lem:tg-t-slot}\labelcref{it:tg-t-slot-impl}, for $\chi_1$. Then $\iota x_l\iota^{-1}=-x_l$ and $\iota hx_lh^{-1}\iota^{-1}=-hx_lh^{-1}$, so $\iota\Upsilon'\iota^{-1}=-\Upsilon'$. The commuting operators $\operatorname{ad}x_1,\operatorname{ad}x_2,\operatorname{ad}x_3$ on $\End(\Lambda^j\mathcal W)$ are diagonalizable, and $\operatorname{Ad}(\iota)$ maps their joint eigenspace for a triple of eigenvalues onto that for its negative. As $[x_{l''},\partial_j(E_{ll'})]=\partial_j([1_{l''},E_{ll'}])$, and for $l\ne l'$, $[1_{l''},E_{ll'}]$ is $E_{ll'}$, $-E_{ll'}$ or $0$ according as $l''=l$, $l''=l'$ or neither, the terms $\partial_j(E_{21})$, $\partial_j(E_{32})$, $\partial_j(E_{13})$ and $\partial_j(\Upsilon_0)$ of $\Upsilon'$ lie in the joint eigenspaces for $(-1,1,0)$, $(0,-1,1)$, $(1,0,-1)$ and $(0,0,0)$. So $\operatorname{Ad}(\iota)$ maps $\partial_j(E_{21})$ to the component of $-\Upsilon'$ for $(1,-1,0)$, which is $0$; this contradicts the injectivity of $\partial_j$.

(4) \emph{Two parts.} Let $\mathcal W_+$ and $\mathcal W_-$ be the parts, of dimensions $n_\pm$, with projections $1_\pm$, and $x_+=1_+-n_+/n$. As $\mathfrak g_v\subset\mathfrak{sl}(\mathcal W)$ and $\mathfrak g_v+\C=\mathfrak q_v+\C=\mathfrak{gl}(\mathcal W_+)\oplus\mathfrak{gl}(\mathcal W_-)$, we have $\mathfrak g_v=\mathfrak s\oplus\C x_+$ with $\mathfrak s=\mathfrak{sl}(\mathcal W_+)\oplus\mathfrak{sl}(\mathcal W_-)=[\mathfrak g_v,\mathfrak g_v]$. The element $x_+$ of $\Lie G_v$ acts on $e_\chi V$ as $\partial_j(x_+)\otimes1\in M_{a,v}\otimes1$ if $\chi$ contains $v$, $a$ being its constituent and $R_{a,v}\cong\Lambda^j\mathcal W$, as $1_+\in\mathcal N$, and as $0$ otherwise; so it acts on $V$ as an element of $M$, and $\alpha(x_+)e_\chi=s_\chi x_+e_\chi$ for $\chi$ containing $v$, by \cref{lem:tg-t-sign}. Let $\mathcal K^-$ be the set of $\chi$ containing $v$ with $s_\chi=-1$, which contains $\chi_1$.

Let now $\chi\in\mathcal K^-$, with constituent $a$ and $R_{a,v}\cong\Lambda^j\mathcal W$. The operator $\partial_j(x_+)$ acts on the summand $\Lambda^l\mathcal W_+\otimes\Lambda^{j-l}\mathcal W_-$ as $l-jn_+/n$. Let $\mathcal P$ be its kernel, which is $\Lambda^{l_0}\mathcal W_+\otimes\Lambda^{j-l_0}\mathcal W_-$ if $l_0=jn_+/n$ is an integer and $0$ otherwise, and $p_0\in M_{a,v}$ the projection onto $\mathcal P$ along the other summands. If $\mathcal P\ne0$, then $0<l_0<n_+$ and $0<j-l_0<n_-$, as $0<j<n$. As $\alpha_{\chi,v}(\partial_jx_+)=-\partial_jx_+$, $\alpha_{\chi,v}(p_0)=p_0$. By \cref{lem:tg-central}, for $\chi'\notin\mathcal K^-$ the arrows from $\chi$ to $\chi'$ vanish on $x_+e_\chi V=((1-p_0)\otimes1)e_\chi V$, and the arrows from $\chi'$ to $\chi$ take values in $(p_0\otimes1)e_\chi V$. As $(e_{\chi'}Me_\chi)^*=e_\chi Me_{\chi'}$, it suffices to show that there is no nonzero arrow from $\chi$ to a $\chi'\notin\mathcal K^-$, and we may assume that $\mathcal P\ne0$.

(5) \emph{There is no nonzero arrow from $\chi$ to a $\chi'$ containing $v$ with $s_{\chi'}=1$.} Let $a'$ be the constituent of $\chi'$, $R_{a',v}\cong\Lambda^{j'}\mathcal W$, and $\mathcal B$, $\mathcal Y$ and $\nu$ as in \cref{lem:tg-t-place}\labelcref{it:tg-t-place-arrows}. Write an arrow from $\chi$ to $\chi'$ as $\sum_rB_r\otimes u_r$ with $B_r\in\mathcal B$ and linearly independent $u_r\in\mathcal Y$. By (4), $B_r\partial_j(x_+)=0$, that is, $B_r=B_rp_0$; as $\nu$ vanishes on $\mathfrak s$, $B_r$ commutes with $\mathfrak s$; and $\partial_{j'}(x_+)B_r=B_r\partial_j(x_+)+\nu(x_+)B_r=\nu(x_+)B_r$. So $B_r$ maps $\mathcal P$ $\mathfrak s$-equivariantly into one summand $\Lambda^{l'}\mathcal W_+\otimes\Lambda^{j'-l'}\mathcal W_-$ of $\Lambda^{j'}\mathcal W$. Both are irreducible under $\mathfrak s$, the factors of $\mathcal P$ are nontrivial, and the $\Lambda^k\mathcal W_\pm$, $0<k<n_\pm$, are pairwise inequivalent nontrivial irreducible representations of $\mathfrak{sl}(\mathcal W_\pm)$; so if some $B_r\ne0$, then $l'=l_0$ and $j'-l'=j-l_0$, and $j'=j$. Suppose so. Then $R_{a',v}\cong R_{a,v}$, and, identifying them, $\mathcal B=M_{a,v}$ by \cref{lem:tg-t-place}\labelcref{it:tg-t-place-arrows}, so $B_r\in M_{a,v}p_0=\C p_0$. So every arrow from $\chi$ to $\chi'$ is $p_0\otimes u$ for some $u$, and so is every arrow from $\chi'$ to $\chi$, as it lies in $M_{a,v}\otimes\Hom(R^v_{\chi'},R^v_\chi)$ by \cref{lem:tg-t-place}\labelcref{it:tg-t-place-arrows} and takes values in $(p_0\otimes1)e_\chi V$. Let $b_1,\dots,b_n$ be a basis of $\mathcal W$ such that $b_1,\dots,b_{n_+}$ span $\mathcal W_+$ and the others span $\mathcal W_-$, $E_{ll'}$ the matrix units in it, and $b_I=b_{l_1}\wedge\dots\wedge b_{l_j}$ for $I=\{l_1<\dots<l_j\}$; then $\mathcal P$ is spanned by the $b_I$ with $|I\cap\{1,\dots,n_+\}|=l_0$. Let $\gamma_1,\gamma_2\in\C$ with $\gamma_1^2+\gamma_2^2=1$ and $\gamma_1\gamma_2\ne0$, and $h_1\in\SL(\mathcal W)$ the map $b_1\mapsto\gamma_1b_1+\gamma_2b_{n_++1}$, $b_{n_++1}\mapsto-\gamma_2b_1+\gamma_1b_{n_++1}$ that fixes the other $b_l$. Then
\[
h_11_+h_1^{-1}=1_++\gamma_2^2(E_{n_++1,n_++1}-E_{11})+\gamma_1\gamma_2(E_{1,n_++1}+E_{n_++1,1}).
\]
For $h\in\SL(\mathcal W)$ let $x_h=\partial_j(hx_+h^{-1})$. As $\partial_j(x_+)$ kills $\mathcal P$, and $\partial_j(E_{1,n_++1})$ and $\partial_j(E_{n_++1,1})$ map $\mathcal P$ into other summands, $p_0x_{h_1}p_0$ is diagonal in the basis $(b_I)$ of $\mathcal P$, with the entries $\gamma_2^2c_I$, where $c_I$ is $1$ if $n_++1\in I$ and $1\notin I$, $-1$ if $1\in I$ and $n_++1\notin I$, and $0$ otherwise. As $l_0>0$ and $j-l_0<n_-$, some $c_I$ is $-1$, so $\Tr((p_0x_{h_1}p_0)^2)=\gamma_2^4\sum_Ic_I^2\ne0$. So the arrows from $\chi$ to $\chi'$ vanish, by \cref{lem:tg-kernel}\labelcref{it:tg-kernel-in} for $x=x_+$ and $p=p_0$, whose hypotheses hold by (4) and the above.

(6) \emph{There is no nonzero arrow from $\chi$ to a $\chi'$ missing $v$.} By (4), every such arrow $f$ satisfies $f=f(p_0\otimes1)$. Let $h_1$ be as in (5), and $T$ the torus of the $h_2\in\SL(\mathcal W)$ that are diagonal in the basis $(b_l)$, with entries $\lambda_1,\dots,\lambda_n$ of product $1$; they commute with $x_+$. The map $\Lambda^j(h_1^{-1})$ fixes $b_I$ if $I$ contains both or neither of $1$ and $n_++1$, and maps it to $\gamma_1b_I\pm\gamma_2b_{I'}$, with $b_{I'}$ in another summand, otherwise; so $p_0\Lambda^j(h_1h_2)^{-1}p_0$ is diagonal in the basis $(b_I)$ of $\mathcal P$, with the entries $\gamma_I\prod_{l\in I}\lambda_l^{-1}$, where $\gamma_I$ is $1$ in the first case and $\gamma_1$ in the second. For $I\ne I'$ the character $\prod_{l\in I'}\lambda_l\prod_{l\in I}\lambda_l^{-1}$ of $T$ is not constant, as its exponents are not all equal; so for $h_2$ in a nonempty open subset of $T$ the entries are pairwise distinct. As $p_0x_{h_1}p_0$ is diagonal in this basis and nonzero, by (5), the arrows from $\chi$ to $\chi'$ vanish, by \cref{lem:tg-kernel}\labelcref{it:tg-kernel-out}.

(7) \emph{Conclusion.} By (4)--(6), there is no nonzero arrow between an element of $\mathcal K^-$ and a $\chi\notin\mathcal K^-$. By \cref{lem:tg-t-place}\labelcref{it:tg-t-place-arrows}, as $\nu$ vanishes on $[\mathfrak g_v,\mathfrak g_v]=\mathfrak s$, the arrows between elements of $\mathcal K^-$ commute with $\mathfrak s\subset\Lie G_v$. By \cref{lem:sl-pair}, applied to $\mathcal W=\mathcal W_+\oplus\mathcal W_-$, as $n\ge4$ (since $2\le j_1\le n-2$), $\mathfrak s\cap\operatorname{Ad}(h)\mathfrak s\ne0$ for every $h\in\SL(\mathcal W)$. So $M$ is not rigid, by \cref{lem:tg-isolate}\labelcref{it:tg-t-isolate-lie}.
\end{proof}

\begin{proposition}\label{prop:tg-t-typeA}
Let $v$ be a factor of type $\mathrm A_{n-1}$, $n\ge2$. Then $\alpha_{\chi,v}=\mathrm{id}$ for every $\chi$ containing $v$.
\end{proposition}

\begin{proof}
Let $\chi$ contain $v$, with constituent $a$. If $n=2$, the image of $G_v(\C)$ in $\operatorname{PGL}(R_{a,v})$ is isomorphic to $\operatorname{PGL}_2$, whose proper connected subgroups are solvable; so $P_{a,v}$, a connected reductive subgroup of it that is not a torus (\cref{lem:tg-slots}\labelcref{it:tg-slots-torus}), is the whole image, and $M_{a,v}=\C$ by Schur's lemma. If $n\ge3$, each $R_{a',v}$ with $v\in J_{a'}$ is some $\Lambda^j\mathcal W$; as $M$ is rigid, \cref{lem:tg-t-std} gives the assertion if all of them are $\mathcal W$ or $\Lambda^{n-1}\mathcal W\cong\mathcal W^*$, and \cref{lem:tg-t-ext} otherwise.
\end{proof}

\subsection{Standard symplectic and orthogonal modules}\label{sec:tg-classical}

Let $v\in J_a$ be a factor at which $R_{a,v}$ is the standard module of a symplectic group or the vector module of an even orthogonal group. We show that $\alpha_{\chi,v}$ is the identity unless $G_v$ is of type $\mathrm C_2$, and that for $\mathrm C_2$ two shapes of $(M_{a,v},\alpha_{\chi,v})$ remain (\cref{prop:tg-c-classical}), which \cref{sec:tg-sp4} treats. The twist preserves, up to scalars, the decomposition of $\End(R_{a,v})$ into scalars, skew elements and trace-free self-adjoint elements for the invariant form (\cref{lem:tg-c-grades}), which leaves three local shapes (\cref{lem:tg-c-local}). In the commutative one, words in the block projections exclude all but two configurations (\cref{lem:tg-c-swap}, with the eight words of \cref{tab:tg-certificates}); a comparison of implementers excludes the noncommutative one outside $\mathrm C_2$ (\cref{lem:tg-c-rank2}); and isolation and rigidity exclude the rest (\cref{lem:tg-c-rigid}).

\emph{The factor.} Throughout, $\chi$ has constituent $a$, and $v\in J_a$ is a factor such that one of the following holds: $G_v$ is of type $\mathrm C_l$, $l\ge2$, and $R_{a,v}$ is its standard module; $G_v$ is of type $\mathrm D_l$, $l\ge5$, and $R_{a,v}$ is its vector module; or $G_v$ is of type $\mathrm D_4$, $\dim R_{a,v}=8$, and $R_{a',v}\cong R_{a,v}$ for every constituent $a'$ with $v\in J_{a'}$. In the last case an automorphism of $\Lie G_v$ carries $R_{a,v}$ to the vector module \cite[\S2.4]{Bae02}; it does not change the image of $\Lie G_v$ in $\End(R_{a,v})$, and we use it to regard $R_{a,v}$ as the vector module. A factor of type $\mathrm D_4$ at which the $R_{a',v}$ are not all isomorphic is treated in \cref{sec:tg-spin}.

By \cref{sec:tg-reduction}, $P_{a,v}$ is generated by the images of the $\sigma\mu_0$ with $m_{\sigma,v}\ne0$, and it is not a torus (\cref{lem:tg-slots}\labelcref{it:tg-slots-torus}); so such $\sigma$ exist. For such a $\sigma$, by \cref{lem:active}\labelcref{it:active-ad}, $\operatorname{ad}m_{\sigma,v}$ has eigenvalues in $\{-1,0,1\}$ on $\Lie G_v$, and by \cref{lem:active}\labelcref{it:active-two} $m_{\sigma,v}$ has exactly two eigenvalues, which differ by $1$, on $R_{a',v}$ for every constituent $a'$ with $v\in J_{a'}$. So these $R_{a',v}$ lie in the set $\mathcal A(m_{\sigma,v})$ of \cref{lem:match-types}, which in types $\mathrm C_l$ and $\mathrm D_l$, $l\ge5$, contains no module other than $R_{a,v}$. Hence in all three cases we may identify every $R_{a',v}$, $v\in J_{a'}$, with $R=R_{a,v}$ as a representation of $G_v$, uniquely up to a scalar. Let $\dim R=2l$.

There is a nonzero $G_v$-invariant bilinear form $\psi_v$ on $R$; it is nondegenerate, unique up to a scalar, alternating in type $\mathrm C$ and symmetric in type $\mathrm D$, and the image of $G_v(\C)$ in $\GL(R)$ is the group $\mathrm I(R)$ of isometries of $\psi_v$ of determinant $1$, that is, $\Sp(R)$ or $\operatorname{SO}(R)$. We also write $h$ for the image of $h\in G_v(\C)$ in $\mathrm I(R)$. For $x\in\End(R)$ let $x^{\psi_v}$ be its adjoint, $\psi_v(xu,u')=\psi_v(u,x^{\psi_v}u')$, and let $\End(R)^\pm$ be the eigenspaces of $x\mapsto x^{\psi_v}$ for $\pm1$; then $\End(R)^-=\Lie\mathrm I(R)$ is the image of $\Lie G_v$. Every $x\in\End(R)$ is $x=x_0+x_-+x_+$ with $x_0=(\Tr x/2l)\cdot1$, $x_-=\frac12(x-x^{\psi_v})\in\End(R)^-$ and $x_+=\frac12(x+x^{\psi_v})-x_0$ in the space $\End(R)^+_0$ of trace-free elements of $\End(R)^+$.

\emph{The point corner.} Let $m_{\sigma,v}\ne0$. As $m_{\sigma,v}\in\End(R)^-$, its eigenspaces for eigenvalues $\lambda$ and $\lambda'$ are orthogonal for $\psi_v$ unless $\lambda+\lambda'=0$; as it has two eigenvalues, which differ by $1$, and $\psi_v$ is nondegenerate, they are $\pm\frac12$, and the two eigenspaces are maximal isotropic and paired by $\psi_v$. By \cref{lem:active}\labelcref{it:active-two}, $d(\sigma\mu_0)(1)$ acts on $R_{a'}\otimes U_{a'}$, $v\in J_{a'}$, as $m_{\sigma,v}$ on the tensor factor $R$ plus a scalar, which is $\frac12$, as the eigenvalues of $d(\sigma\mu_0)(1)$ are $0$ and $1$. So it acts as $\pi_\sigma=m_{\sigma,v}+\frac12$ on the tensor factor $R$, the projection onto the eigenspace of $m_{\sigma,v}$ for $\frac12$ along that for $-\frac12$, and $\sigma\mu_0(\lambda)$ acts on the tensor factor $R$ as $1+(\lambda-1)\pi_\sigma$, whose image in $\mathrm{PGL}(R)$ is that of $\exp(t\,m_{\sigma,v})\in\mathrm I(R)$ with $e^t=\lambda$. Hence $P_{a,v}$ is generated by the images of the one-parameter groups $\lambda\mapsto1+(\lambda-1)\pi_\sigma$, $m_{\sigma,v}\ne0$, each acting by $\lambda$ on a maximal isotropic subspace and by $1$ on a complementary one; it lies in the image of $\mathrm I(R)$; and $M_{a,v}$ is the commutant of these $\pi_\sigma$. In particular $M_{a',v}=M_{a,v}$ for every constituent $a'$ with $v\in J_{a'}$; $M_{a,v}$ is stable under $x\mapsto x^{\psi_v}$, as $\pi_\sigma^{\psi_v}=1-\pi_\sigma$, so that $x_0,x_-,x_+\in M_{a,v}$ for $x\in M_{a,v}$; and $M_{a,v}$ is semisimple, as it is a tensor factor of $e_\chi Me_\chi$ (\cref{lem:tg-slots}\labelcref{it:tg-slots-tensor}), a corner of the semisimple algebra $M$.

\emph{Notation.} For $\chi'$ containing $v$, with constituent $a'$, we write $e_{\chi'}V=R\otimes R^v_{\chi'}$, with $R^v_{\chi'}$ the tensor product of $W_{\chi'}$ and the $R_{a',w}$, $w\in J_{a'}\smallsetminus\{v\}$, and $e_{\chi'}Me_{\chi'}=M_{a,v}\otimes\mathcal Y_{\chi'}$, with $\mathcal Y_{\chi'}$ the tensor product of $E_\C e_{\chi'}$ and the $M_{a',w}$, $w\ne v$ (\cref{lem:tg-slots}\labelcref{it:tg-slots-tensor}). By \cref{lem:tg-slots}\labelcref{it:tg-slots-alpha}, $\alpha=\alpha_{\chi',v}\otimes\alpha^v_{\chi'}$ on $e_{\chi'}Me_{\chi'}$, with $\alpha^v_{\chi'}$ an automorphism of $\mathcal Y_{\chi'}$, and $\Tr\alpha^v_{\chi'}(c)=\Tr c$ for $c\in\mathcal Y_{\chi'}$, by \cref{lem:twist}\labelcref{it:tw-words} with $r=1$, $h=1$, $X=1\otimes c$ and $Y=1$. For $x\in M_{a,v}$ let $[x]_{\chi'}\in e_{\chi'}Me_{\chi'}$ act as $x\otimes1$ on $e_{\chi'}V$ and as $0$ on the other $e_{\chi''}V$; so $\alpha([x]_{\chi'})=[\alpha_{\chi',v}(x)]_{\chi'}$. An element $h\in G_v(\C)$ acts on $e_{\chi'}V$ as $h\otimes1$, and as $1$ on $e_{\chi''}V$ if $\chi''$ misses $v$; an element of $\Lie G_v$ with image $z\in\End(R)^-$ acts on $V$ as the sum of the $[z]_{\chi'}$ over the $\chi'$ containing $v$. As in \cref{sec:tg-tools}, the elements of $e_{\chi''}Me_{\chi'}$ are the arrows from $\chi'$ to $\chi''$.

\begin{lemma}\label{lem:tg-c-coords}
Let $\chi'$ and $\chi''$ contain $v$. Then $e_{\chi''}Me_{\chi'}\subset M_{a,v}\otimes\Hom(R^v_{\chi'},R^v_{\chi''})$. If $M_{a,v}$ is commutative, then $f[x]_{\chi'}=[x]_{\chi''}f$ for every arrow $f$ from $\chi'$ to $\chi''$ and every $x\in M_{a,v}$.
\end{lemma}

\begin{proof}
An arrow $f$ commutes with $P$, hence with every $d(\sigma\mu_0)(1)$, which acts on $e_{\chi'}V$ and on $e_{\chi''}V$ as $\pi_\sigma\otimes1$ if $m_{\sigma,v}\ne0$. Write $f=\sum_jf_j\otimes f^j$ with $f_j\in\End(R)$ and linearly independent $f^j\in\Hom(R^v_{\chi'},R^v_{\chi''})$. Then $(\pi_\sigma\otimes1)f=f(\pi_\sigma\otimes1)$ gives $\pi_\sigma f_j=f_j\pi_\sigma$ for every $j$, so $f_j\in M_{a,v}$. If $M_{a,v}$ is commutative, $[x]_{\chi''}f=\sum_jxf_j\otimes f^j=\sum_jf_jx\otimes f^j=f[x]_{\chi'}$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:tg-c-grades}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:tg-c-grades-irr} Under conjugation by $\mathrm I(R)$, the spaces $\C1$, $\End(R)^-$ and $\End(R)^+_0$ are irreducible and pairwise non-isomorphic.
\item\label{it:tg-c-grades-twist} Let $\chi'$ contain $v$. There are $\lambda_-,\lambda_+\in\C^\times$ with $\alpha_{\chi',v}(x)=x_0+\lambda_-x_-+\lambda_+x_+$ for all $x\in M_{a,v}$. In particular $\alpha_{\chi',v}$ commutes with $x\mapsto x^{\psi_v}$ and preserves traces.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:tg-c-grades-irr} The space $\End(R)^-$ is the adjoint representation of the simple Lie algebra $\Lie\mathrm I(R)$, so it is irreducible. The map $x\mapsto\psi_v(\cdot,x\,\cdot)$ is an $\mathrm I(R)$-equivariant isomorphism from $\End(R)$ onto the space of bilinear forms on $R$, which is isomorphic to $R\otimes R$, as $\psi_v$ identifies $R$ with its dual. It maps $1$ to $\psi_v$, and, as $\psi_v(u',xu)=\pm\psi_v(xu,u')=\pm\psi_v(u,x^{\psi_v}u')$ with the sign $-$ in type $\mathrm C$ and $+$ in type $\mathrm D$, it maps $\End(R)^+$ onto $\Lambda^2R$ in type $\mathrm C$ and onto $\operatorname{Sym}^2R$ in type $\mathrm D$. So it suffices to show that these have at most two irreducible summands. In type $\mathrm C$, the kernel of the contraction $\Lambda^2R\to\C$, $u\wedge u'\mapsto\psi_v(u,u')$, is irreducible under $\Lie\mathrm I(R)$ \cite[Thm.~17.5]{FH91}, as $l\ge2$; in type $\mathrm D$, so is the kernel of the contraction $\operatorname{Sym}^2R\to\C$, $uu'\mapsto\psi_v(u,u')$, by \cite[(19.18) and Thm.~19.22(ii)]{FH91} for the partition $(2)$, which has fewer than $l$ parts. These kernels are stable under $\mathrm I(R)$ and have codimension~$1$; so $\Lambda^2R$ and $\operatorname{Sym}^2R$ have two irreducible summands, and $\End(R)^+_0$ is irreducible. It is not isomorphic to $\End(R)^-$, as their dimensions, $l(2l-1)-1$ and $l(2l+1)$ in type $\mathrm C$ and $l(2l+1)-1$ and $l(2l-1)$ in type $\mathrm D$, differ, and neither is trivial.

\labelcref{it:tg-c-grades-twist} As $x_0,x_-,x_+\in M_{a,v}$ for $x\in M_{a,v}$, $M_{a,v}$ is the sum of its intersections with the three spaces of \labelcref{it:tg-c-grades-irr}. Let $\mathcal X$ be the span of the $hfh^{-1}$ with $f\in e_{\chi'}Me_{\chi'}=M_{a,v}\otimes\mathcal Y_{\chi'}$ and $h\in G_v(\C)$. For each of the three spaces $\mathcal U$ with $M_{a,v}\cap\mathcal U\ne0$, the conjugates of $M_{a,v}\cap\mathcal U$ span $\mathcal U$, by \labelcref{it:tg-c-grades-irr}; so $\mathcal X$ is the sum of the $\mathcal U\otimes\mathcal Y_{\chi'}$ over these $\mathcal U$, and by \labelcref{it:tg-c-grades-irr} these are its isotypic parts under $G_v$. By \cref{lem:tg-arrows}, for the factor $v$ and the arrows from $\chi'$ to itself, $\alpha$ extends to a $G_v(\C)$-equivariant map on $\mathcal X$ that acts on each $\mathcal U\otimes\mathcal Y_{\chi'}$ as $1\otimes A_{\mathcal U}$ for a linear map $A_{\mathcal U}$. For $0\ne x\in M_{a,v}\cap\mathcal U$ this gives $x\otimes A_{\mathcal U}(1)=\alpha([x]_{\chi'})=\alpha_{\chi',v}(x)\otimes\alpha^v_{\chi'}(1)=\alpha_{\chi',v}(x)\otimes1$, so $A_{\mathcal U}(1)$ is a scalar $\lambda_{\mathcal U}$ and $\alpha_{\chi',v}(x)=\lambda_{\mathcal U}x$. Here $\lambda_{\mathcal U}\ne0$, as $\alpha_{\chi',v}$ is injective, and $\lambda_{\mathcal U}=1$ for $\mathcal U=\C1$. This gives $\lambda_-$ and $\lambda_+$, which we put equal to $1$ if $M_{a,v}\cap\End(R)^-=0$, respectively $M_{a,v}\cap\End(R)^+_0=0$. The last assertions follow, as $x^{\psi_v}=x_0-x_-+x_+$ and $x_\pm$ has trace $0$.
\end{proof}

\emph{Blocks.} The involution $x\mapsto x^{\psi_v}$ permutes the primitive central idempotents $e$ of $M_{a,v}$, and $\psi_v(eu,e'u')=\psi_v(u,e^{\psi_v}e'u')$ vanishes unless $e'=e^{\psi_v}$. If $e^{\psi_v}=e$, then $eR$ is nondegenerate; as $eM_{a,v}$ is simple, we may write $eR=T_e\otimes T'_e$ with $eM_{a,v}=\End(T_e)\otimes1$. By the Skolem--Noether theorem the restriction of $x\mapsto x^{\psi_v}$ to $\End(T_e)\otimes1$ is the adjoint involution of a nondegenerate form $\psi_{T_e}$ on $T_e$, symmetric or alternating; and as every bilinear form $\beta$ on $T_e$ with $\beta(xs,s')=\beta(s,x^{\psi_{T_e}}s')$ for all $x\in\End(T_e)$ is a multiple of $\psi_{T_e}$, the restriction of $\psi_v$ to $eR$ is $\psi_{T_e}\otimes\psi_{T'_e}$ for a nondegenerate form $\psi_{T'_e}$ on $T'_e$. If $e^{\psi_v}\ne e$, then $eR$ and $e^{\psi_v}R$ are isotropic and paired by $\psi_v$. When $M_{a,v}$ is commutative, every $eM_{a,v}$ is $\C e$; we call $eR$ a \emph{real block} if $e^{\psi_v}=e$, and $X\oplus X^*$, with $X=eR$ and $X^*=e^{\psi_v}R$, a \emph{unitary block} if $e^{\psi_v}\ne e$. Then $R$ is the orthogonal sum of its real blocks $R_1,R_2,\dots$ and its unitary blocks $X_1\oplus X_1^*,X_2\oplus X_2^*,\dots$; $M_{a,v}$ is spanned by the projections $1_{R_j}$, $1_{X_j}$ and $1_{X_j^*}$ onto these subspaces along the others; and $1_{R_j}^{\psi_v}=1_{R_j}$, $1_{X_j}^{\psi_v}=1_{X_j^*}$. The \emph{configuration} of $M_{a,v}$ is the product of the symbols $\mathrm U_{\dim X_j}$ and $\mathrm O_{\dim R_j}$, in any order. In type $\mathrm C$ every $\dim R_j$ is even.

\begin{lemma}\label{lem:tg-c-local}
Let $\chi'$ contain $v$, with $\alpha_{\chi',v}\ne\mathrm{id}$. Then exactly one of the following holds, and in each case $M_{a,v}$ and $\psi_v$ determine $\alpha_{\chi',v}$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:tg-c-unitary} $M_{a,v}$ is commutative, with at least one unitary block, and $\alpha_{\chi',v}(x)=x^{\psi_v}$ for $x\in M_{a,v}$.
\item\label{it:tg-c-quat} $R=T\otimes T'$ with $\dim T=2$, $\psi_v=\psi_T\otimes\psi_{T'}$ with $\psi_T$ symmetric, $M_{a,v}=\End(T)\otimes1$, and $\alpha_{\chi',v}=\operatorname{Ad}(J_T\otimes1)$, where $J_T\in\End(T)$, $J_T^{\psi_T}=-J_T$ and $J_T^2=-1$.
\item\label{it:tg-c-split} $M_{a,v}$ is commutative with two real blocks $R_1$ and $R_2$, of dimension $l$, and no unitary block, and $\alpha_{\chi',v}$ exchanges $1_{R_1}$ and $1_{R_2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\alpha'=\alpha_{\chi',v}$, with $\lambda_\pm$ as in \cref{lem:tg-c-grades}\labelcref{it:tg-c-grades-twist}, and $M^-=M_{a,v}\cap\End(R)^-$.

(1) \emph{If $\lambda_+\ne1$ and $e\in M_{a,v}$ is an idempotent with $e^{\psi_v}=e\notin\{0,1\}$, then $\lambda_+=-1$, $\Tr e=l$ and $\alpha'(e)=1-e$.} Let $c=\Tr e/2l$, so that $e=c+e_+$ with $e_+^2=(1-2c)e_++c(1-c)$, and $1$, $e_+$ are linearly independent. Comparing the coefficients of $e_+$ and of $1$ in $(c+\lambda_+e_+)^2=\alpha'(e)^2=\alpha'(e)=c+\lambda_+e_+$ gives $\lambda_+(1-2c)(\lambda_+-1)=0$, so $c=\frac12$, and then $\lambda_+^2=1$.

(2) \emph{If $\alpha'$ is the identity on $M^-$, then \labelcref{it:tg-c-quat} or \labelcref{it:tg-c-split} holds.} Then $\lambda_+\ne1$, as $\alpha'\ne\mathrm{id}$; so by (1) the only self-adjoint idempotents that $\alpha'$ fixes are $0$ and $1$; and $\alpha'$ fixes the algebra generated by $M^-$. Let $e$ be a primitive central idempotent of $M_{a,v}$. If $e^{\psi_v}\ne e$, then $e-e^{\psi_v}\in M^-$, and every $x\in eM_{a,v}$ is $\frac12\bigl((x-x^{\psi_v})+(x-x^{\psi_v})(e-e^{\psi_v})\bigr)$; so $\alpha'$ fixes $eM_{a,v}$ and $e^{\psi_v}M_{a,v}$, hence the self-adjoint idempotent $e+e^{\psi_v}$, which is therefore $1$, and $\alpha'=\mathrm{id}$, a contradiction. So $e^{\psi_v}=e$. If $\psi_{T_e}$ is alternating, or symmetric with $\dim T_e\ge3$, the skew elements of $\End(T_e)$ form $\mathfrak{sp}(T_e)$ or $\mathfrak{so}(T_e)$, which acts irreducibly on $T_e$, so by Burnside's theorem they generate $\End(T_e)$; as their images $x\otimes1$ lie in $M^-$, $\alpha'$ fixes $e$, so $e=1$ and $M_{a,v}=\End(T_e)\otimes1$ is generated by $M^-$, which gives $\alpha'=\mathrm{id}$, a contradiction. If $\psi_{T_e}$ is symmetric and $\dim T_e=2$, the skew elements of $\End(T_e)$ are the multiples of some $J$ with $J^2=-1$, and $e=-(J\otimes1)^2$ is fixed, so $e=1$; this is the situation of \labelcref{it:tg-c-quat} with $T=T_e$ and $J_T=J$. The trace-free self-adjoint elements $x\otimes1$ of $M_{a,v}$ anticommute with $J_T\otimes1$, as one sees in an orthonormal basis of $T$, and for one of them $(x\otimes1)^2=1$; as $\alpha'(x\otimes1)^2=\lambda_+^2(x\otimes1)^2$, $\lambda_+=-1$. So $\alpha'$ and $\operatorname{Ad}(J_T\otimes1)$ agree on $1$, on $J_T\otimes1$ and on the trace-free self-adjoint elements, which span $M_{a,v}$. If no $e$ is of these kinds, every $T_e$ is a line, so $M_{a,v}$ is commutative with only real blocks. It is not $\C1$, as $\alpha'\ne\mathrm{id}$, so by (1) $\alpha'(1_{R_j})=1-1_{R_j}$ for every real block; as $\alpha'$ permutes the primitive idempotents, there are two, and \labelcref{it:tg-c-split} holds.

(3) \emph{If $\alpha'$ moves an element of $M^-$, then \labelcref{it:tg-c-unitary} holds.} Then $\lambda_-\ne1$. For $x,x'\in M^-$, $[x,x']\in M^-$ and $\lambda_-[x,x']=\alpha'([x,x'])=\lambda_-^2[x,x']$, so $M^-$ is commutative. For a primitive central idempotent $e$ with $e^{\psi_v}\ne e$ and $x,x'\in eM_{a,v}$, $(x-x^{\psi_v})(x'-x'^{\psi_v})=xx'+x^{\psi_v}x'^{\psi_v}$, with the two terms in $eM_{a,v}$ and $e^{\psi_v}M_{a,v}$; so $eM_{a,v}$ is commutative, that is, $eM_{a,v}=\C e$. For $e^{\psi_v}=e$, the skew elements of $\End(T_e)$ commute, so $\psi_{T_e}$ is symmetric and $\dim T_e\le2$. If $\dim T_e=2$, let $J$ be as in (2), $s\in\End(T_e)$ self-adjoint and trace-free with $s^2=1$, and $J_e$, $s_e$ the elements of $M_{a,v}$ that act as $J\otimes1$ and $s\otimes1$ on $eR$ and as $0$ on $(1-e)R$; then $J_es_e$ is self-adjoint and trace-free, and $\lambda_+J_es_e=\alpha'(J_es_e)=\lambda_-\lambda_+J_es_e$ gives $\lambda_-=1$, a contradiction. So $M_{a,v}$ is commutative, and as $M^-\ne0$ it has a unitary block $X\oplus X^*$. For $z=1_X-1_{X^*}\in M^-$, $z^2=1_X+1_{X^*}$ is an idempotent, and so is $\alpha'(z^2)=\lambda_-^2z^2$; so $\lambda_-=-1$, and $\alpha'$ fixes the self-adjoint idempotent $z^2$. If $\lambda_+\ne1$, then $z^2=1$ by (1), so that $M_{a,v}=\C1_X\oplus\C1_{X^*}$ has no nonzero trace-free self-adjoint element. In either case $\alpha'(x)=x_0-x_-+x_+=x^{\psi_v}$.

The three cases are told apart by $M_{a,v}$, and in each $\alpha'$ is determined by $M_{a,v}$ and $\psi_v$; in \labelcref{it:tg-c-quat}, $\psi_T$ is determined by the involution and $J_T$ up to sign.
\end{proof}

\emph{Eight words.} Each line of \cref{tab:tg-certificates} gives a form, alternating or symmetric, a configuration and a word, and below the lines the table gives, for each configuration, an element $h$ of the group of isometries of determinant $1$ of a space with this form and configuration. The space has the following basis, ordered as the blocks are written. The $j$-th of the symbols $\mathrm U_c$ contributes vectors $u_1,\dots,u_c$, spanning $X_j$, and $u_1^*,\dots,u_c^*$, spanning $X_j^*$; the $j$-th of the symbols $\mathrm O_c$ contributes vectors $r_1,r_1^*,\dots,r_{c/2},r_{c/2}^*$ if the form is alternating, and $r_1,\dots,r_c$ if it is symmetric, spanning $R_j$. Within each block, the form is $1$ on the pairs $(u_1,u_1^*),\dots,(u_c,u_c^*)$, and on the pairs $(r_1,r_1^*),\dots$ in the alternating case or $(r_1,r_1),\dots$ in the symmetric case; on every other pair of basis vectors it is $0$, apart from the values that symmetry or antisymmetry forces. In the words, $X_j$, $X_j^*$ and $R_j$ stand for the projections onto these subspaces along the others; for a tuple $x$ of them, $\check x$ is obtained by exchanging $X_j$ and $X_j^*$ for every $j$, so that it is the tuple of the adjoints. In the alternating lines $h$ is an integral matrix, and in the symmetric lines $h=H/d$ with $H$ integral and $d$ as given; the table prints $h$ and $H$ in this basis. The two programs of \cite{P45data} recompute the traces.

\begin{table}[ht]
\centering
\caption{Trace certificates}\label{tab:tg-certificates}
\begin{tabular}{@{}lrlrr@{}}
\toprule
Configuration & $d$ & $x;\,x'$ & $\Tr\omega_h(x;x')$ & $\Tr\omega_h(\check x;\check x')$\\
\midrule
\multicolumn{5}{@{}l}{\emph{alternating form}}\\
$\mathrm U_1\mathrm U_1$ & & $(X_1,X_2);(X_1,X_1^*)$ & $1$ & $0$\\
$\mathrm O_2\mathrm U_2$ & & $(R_1,X_1,X_1);(R_1,R_1,X_1)$ & $8$ & $4$\\
$\mathrm O_2\mathrm O_2\mathrm U_1$ & & $(R_1,R_2);(R_1,X_1)$ & $2$ & $1$\\
\multicolumn{5}{@{}l}{\emph{symmetric form}}\\
$\mathrm U_1\mathrm O_1\mathrm O_1$ & $-1$ & $(X_1,X_1^*);(X_1,R_1)$ & $-72$ & $-80$\\
$\mathrm U_1\mathrm U_1\mathrm O_1$ & $-1$ & $(X_1,X_2);(X_1,X_1^*)$ & $0$ & $-96$\\
$\mathrm U_1\mathrm U_1\mathrm U_1$ & $-11$ & $(X_1,X_1^*);(X_1,X_2)$ & $2304/14641$ & $-2448/14641$\\
$\mathrm U_1\mathrm U_2$ & $-5$ & $(X_1,X_2);(X_1,X_2)$ & $24/5$ & $24/25$\\
$\mathrm U_2\mathrm O_2$ & $24$ & $(X_1,X_1,X_1^*);(X_1,X_1,X_1^*)$ & $126565/2985984$ & $57445/2985984$\\
\bottomrule
\end{tabular}
\par\medskip
{\footnotesize\setlength{\arraycolsep}{3pt}\renewcommand{\arraystretch}{1}
\begin{tabular}{@{}ccc@{}}
\multicolumn{3}{@{}l}{\emph{alternating form}, $h$}\\\addlinespace[2pt]
$\mathrm U_1\mathrm U_1$ & $\mathrm O_2\mathrm U_2$ & $\mathrm O_2\mathrm O_2\mathrm U_1$\\\addlinespace[1pt]
$\begin{pmatrix*}[r]1&1&1&0\\-1&0&-1&0\\0&-1&0&1\\0&-1&-1&1\end{pmatrix*}$ & $\begin{pmatrix*}[r]0&-1&-1&0&-1&1\\0&2&0&-1&0&-2\\0&-1&1&1&0&2\\2&1&2&2&2&0\\0&1&0&-1&1&-2\\-1&0&-1&-1&-1&0\end{pmatrix*}$ & $\begin{pmatrix*}[r]1&-1&0&1&0&-1\\-1&0&-1&1&1&-1\\0&1&1&-1&0&1\\-1&-1&-1&2&1&-1\\0&-1&0&1&1&-1\\1&1&1&-1&-1&2\end{pmatrix*}$\\\addlinespace[6pt]
\multicolumn{3}{@{}l}{\emph{symmetric form}, $H$}\\\addlinespace[2pt]
$\mathrm U_1\mathrm O_1\mathrm O_1$, $d=-1$ & $\mathrm U_1\mathrm U_1\mathrm O_1$, $d=-1$ & $\mathrm U_1\mathrm U_1\mathrm U_1$, $d=-11$\\\addlinespace[1pt]
$\begin{pmatrix*}[r]1&-2&2&0\\-4&5&-6&2\\-2&2&-3&0\\-2&4&-4&1\end{pmatrix*}$ & $\begin{pmatrix*}[r]-1&4&-2&-2&0\\0&3&-2&0&0\\4&-14&9&6&2\\-2&6&-4&-3&0\\-4&12&-8&-6&-1\end{pmatrix*}$ & $\begin{pmatrix*}[r]3&-8&2&6&-2&-6\\-4&51&12&-8&10&30\\0&-22&11&0&0&0\\0&-22&0&11&0&-22\\-2&-2&6&-4&5&4\\-6&38&-4&-12&4&45\end{pmatrix*}$\\\addlinespace[6pt]
$\mathrm U_1\mathrm U_2$, $d=-5$ & $\mathrm U_2\mathrm O_2$, $d=24$ & \\\addlinespace[1pt]
$\begin{pmatrix*}[r]25&8&4&-24&-14&6\\0&1&-2&2&2&2\\10&6&3&-18&-8&2\\-10&-2&4&11&6&-4\\10&0&0&-10&-5&0\\10&4&2&-12&-2&3\end{pmatrix*}$ & $\begin{pmatrix*}[r]2&8&-2&-12&-14&2\\-8&-8&8&0&8&-8\\22&-8&-22&12&-34&-2\\24&0&-24&-24&-24&-24\\14&8&10&12&-2&-10\\-10&8&-14&12&-2&-10\end{pmatrix*}$ & 
\end{tabular}}
\end{table}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:tg-c-swap}
In case \labelcref{it:tg-c-unitary} of \cref{lem:tg-c-local} for $\chi'=\chi$, the configuration of $M_{a,v}$ is $\mathrm U_l$ or $\mathrm U_1\mathrm O_{2l-2}$.
\end{lemma}

\begin{proof}
Suppose not. We first find a line of \cref{tab:tg-certificates} with the form of $\psi_v$ whose configuration occurs in $R$, in the sense below. In type $\mathrm C$: with at least two unitary blocks, $\mathrm U_1\mathrm U_1$ occurs; with one, $X\oplus X^*$, and at least one real block, $\mathrm O_2\mathrm U_2$ occurs if $\dim X\ge2$, and $\mathrm O_2\mathrm O_2\mathrm U_1$ if $\dim X=1$ and there are at least two real blocks. In type $\mathrm D$, where $2l\ge8$: with at least two real blocks, $\mathrm U_1\mathrm O_1\mathrm O_1$ occurs; with exactly one, $\mathrm U_1\mathrm U_1\mathrm O_1$ occurs if there are at least two unitary blocks, and $\mathrm U_2\mathrm O_2$ if there is one, $X\oplus X^*$, with $\dim X\ge2$, as the real block then has even dimension $2l-2\dim X\ge2$; with none, $\mathrm U_1\mathrm U_1\mathrm U_1$ occurs if there are at least three unitary blocks, and $\mathrm U_1\mathrm U_2$ if there are two, one of which has $\dim X\ge2$ as $2l\ge8$. The configurations left are $\mathrm U_l$ and $\mathrm U_1\mathrm O_{2l-2}$.

Here a configuration occurs if we can choose, for each of its symbols $\mathrm U_c$, vectors $u_1,\dots,u_c$ in $X$ for a unitary block $X\oplus X^*$ of $R$, and $u^*_1,\dots,u^*_c$ in $X^*$ with $\psi_v(u_j,u_{j'}^*)=\delta_{jj'}$, and for each of its symbols $\mathrm O_c$, vectors in a real block of $R$ on which $\psi_v$ takes the values of the table, different symbols going to different blocks of $R$. These vectors span a nondegenerate subspace $R'$ of $R$, isometric to the space of the line, and stable under $M_{a,v}$, as each of them lies in a block; the projection onto a block of $R$ restricts on $R'$ to the letter of the symbol sent to it, or to $0$; and $R''=R'^\perp$ is stable under $M_{a,v}$, as $M_{a,v}$ is stable under $x\mapsto x^{\psi_v}$. Let $x,x'$ be the tuples of letters of the line, $\hat x,\hat x'\in M_{a,v}^r$ tuples of projections onto blocks of $R$ that restrict on $R'$ to $x,x'$, and $h\in G_v(\C)$ with image $h'\oplus1$ in $\mathrm I(R)$, $R=R'\oplus R''$, where $h'$ is the isometry of the line. As $\alpha_{\chi,v}\hat x=\hat x^{\psi_v}$ restricts on $R'$ to $\check x$, and $h$ acts on $R''$ as $1$,
\[
\Tr\omega_h(\hat x;\hat x')-\Tr\omega_h(\alpha_{\chi,v}\hat x;\alpha_{\chi,v}\hat x')=\Tr\omega_{h'}(x;x')-\Tr\omega_{h'}(\check x;\check x')+\Tr(w|_{R''})-\Tr(w^{\psi_v}|_{R''}),
\]
with $w=\hat x_1\hat x'_1\cdots\hat x_r\hat x'_r$ and $w^{\psi_v}$ the product of the adjoints, $M_{a,v}$ being commutative. The restriction of $w^{\psi_v}$ to $R''$ is the adjoint of that of $w$ for the restriction of $\psi_v$, which is nondegenerate, so it has the same trace. So the left side is the difference of the two traces of the line, which is not $0$, contrary to \cref{lem:tg-slots}\labelcref{it:tg-slots-words}.
\end{proof}

\begin{lemma}\label{lem:tg-c-rank2}
In case \labelcref{it:tg-c-quat} of \cref{lem:tg-c-local} for $\chi'=\chi$, $\psi_v$ is alternating and $l=2$.
\end{lemma}

\begin{proof}
Let $\mathfrak J$ be the space of $z\in\End(R)$ with $zx=\alpha_{\chi,v}(x)z$ for all $x\in M_{a,v}$. As $\alpha_{\chi,v}=\operatorname{Ad}(J_T\otimes1)$ and the commutant of $\End(T)\otimes1$ is $1\otimes\End(T')$, $\mathfrak J=J_T\otimes\End(T')$.

(1) \emph{For every $h\in\mathrm I(R)$, $\mathfrak J\cap h\mathfrak Jh^{-1}\ne0$.} For $h\in G_{v,u}$, the element $\iota_h$ of \cref{lem:tg-t-slot}\labelcref{it:tg-t-slot-impl} lies in $\mathfrak J$, and so does $h^{-1}\iota_hh$, as $h^{-1}\iota_hh\,x\,(h^{-1}\iota_hh)^{-1}=h^{-1}\iota_h(hxh^{-1})\iota_h^{-1}h=\alpha_{\chi,v}(x)$ for $x\in M_{a,v}$; so $0\ne\iota_h\in\mathfrak J\cap h\mathfrak Jh^{-1}$. The set of $h\in G_v(\C)$ with $\mathfrak J\cap h\mathfrak Jh^{-1}\ne0$ is Zariski closed and contains $G_{v,u}$, which is Zariski dense in $G_v$ (\cref{lem:unitary}\labelcref{it:unitary-G}); so it is $G_v(\C)$, whose image is $\mathrm I(R)$.

(2) \emph{The contradiction.} Choose $b_\pm\in T$ with $J_Tb_\pm=\pm ib_\pm$ and $\psi_T(b_+,b_-)=1$; then $\psi_T(b_\pm,b_\pm)=0$, as $J_T$ is skew. Identify $T'\oplus T'$ with $R$ by $(r_1,r_2)\mapsto b_+\otimes r_1+b_-\otimes r_2$, and write endomorphisms of $R$ as $2\times2$ matrices over $\End(T')$. Then
\[
\psi_v((r_1,r_2),(r'_1,r'_2))=\psi_{T'}(r_1,r'_2)+\psi_{T'}(r_2,r'_1),
\]
$J_T\otimes1=\diag(i,-i)$, and $\mathfrak J$ is the space of the $\diag(\zeta,-\zeta)$, $\zeta\in\End(T')$. Let $\mathfrak g'$ be the space of $\nu\in\End(T')$ with $\nu^{\psi_{T'}}=-\nu$. The formula for $\psi_v$ shows that $\mathrm I(R)$ contains $\left(\begin{smallmatrix}1&\nu\\0&1\end{smallmatrix}\right)$ and $\left(\begin{smallmatrix}1&0\\\nu&1\end{smallmatrix}\right)$ for $\nu\in\mathfrak g'$, and $\diag(s,(s^{\psi_{T'}})^{-1})$ for $s\in\GL(T')$. For $h=\left(\begin{smallmatrix}h_{11}&h_{12}\\h_{21}&h_{22}\end{smallmatrix}\right)\in\mathrm I(R)$, $\diag(\zeta,-\zeta)$ lies in $h\mathfrak Jh^{-1}$ if and only if $\diag(\zeta,-\zeta)h=h\diag(\zeta',-\zeta')$ for some $\zeta'\in\End(T')$, that is,
\begin{equation}\label{eq:tg-c-rank2}
\zeta h_{11}=h_{11}\zeta',\qquad\zeta h_{12}=-h_{12}\zeta',\qquad\zeta h_{21}=-h_{21}\zeta',\qquad\zeta h_{22}=h_{22}\zeta'.
\end{equation}
Suppose that $\psi_v$ is symmetric; then so is $\psi_{T'}$, and $\dim T'=l\ge4$. Take an orthonormal basis of $T'$, $s=\diag(1,2,\dots,l)$, $\nu\in\mathfrak g'$ with all entries above the diagonal equal to $1$, and $h=\left(\begin{smallmatrix}1&\nu\\0&1\end{smallmatrix}\right)\diag(s,s^{-1})=\left(\begin{smallmatrix}s&\nu s^{-1}\\0&s^{-1}\end{smallmatrix}\right)$. Then \eqref{eq:tg-c-rank2} gives $\zeta'=s^{-1}\zeta s=s\zeta s^{-1}$, so $\zeta$ commutes with $s^2$ and is diagonal, $\zeta'=\zeta$, and $\zeta\nu=-\nu\zeta$, that is, $(\zeta_j+\zeta_{j'})\nu_{jj'}=0$ for $j\ne j'$; as $l\ge3$, $\zeta=0$. Suppose that $\psi_v$ is alternating and $l\ge3$; then $\psi_{T'}$ is alternating, so $l=\dim T'$ is even and $l\ge4$. Take a basis $u_{\pm1},\dots,u_{\pm l/2}$ of $T'$ with $\psi_{T'}(u_j,u_{-j'})=\delta_{jj'}$ and $\psi_{T'}(u_j,u_{j'})=\psi_{T'}(u_{-j},u_{-j'})=0$ for $j,j'\ge1$; let $\nu_+\in\mathfrak g'$ multiply $u_{\pm j}$ by $\pm j$, and let $\nu_-$ map $u_j$ to $u_{j+1}$ and $u_{-j-1}$ to $-u_{-j}$ for $1\le j<l/2$, $u_{l/2}$ to $u_{-l/2}$ and $u_{-1}$ to $u_1$; one checks that $\nu_-\in\mathfrak g'$. For $h=\left(\begin{smallmatrix}1&0\\\nu_-&1\end{smallmatrix}\right)\left(\begin{smallmatrix}1&\nu_+\\0&1\end{smallmatrix}\right)=\left(\begin{smallmatrix}1&\nu_+\\\nu_-&1+\nu_-\nu_+\end{smallmatrix}\right)$, \eqref{eq:tg-c-rank2} gives $\zeta'=\zeta$ and $\zeta\nu_\pm=-\nu_\pm\zeta$. As $\zeta$ anticommutes with $\nu_+$, $\zeta u_j=\zeta_ju_{-j}$ and $\zeta u_{-j}=\zeta_{-j}u_j$ with scalars $\zeta_{\pm j}$. For $1\le j<l/2$, $\zeta\nu_-u_j=\zeta_{j+1}u_{-j-1}$ while $-\nu_-\zeta u_j=-\zeta_j\nu_-u_{-j}$ is a multiple of $u_{-j+1}$, or of $u_1$ if $j=1$; so $\zeta_j=\zeta_{j+1}=0$. For $2\le j\le l/2$, $\zeta\nu_-u_{-j}=-\zeta_{-j+1}u_{j-1}$ while $-\nu_-\zeta u_{-j}=-\zeta_{-j}\nu_-u_j$ is a multiple of $u_{j+1}$, or of $u_{-l/2}$ if $j=l/2$; so $\zeta_{-j+1}=\zeta_{-j}=0$. Hence $\zeta=0$. In both cases $\mathfrak J\cap h\mathfrak Jh^{-1}=0$, contrary to (1). So $\psi_v$ is alternating and $l=2$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:tg-c-rigid}
Suppose that $\alpha_{\chi,v}\ne\mathrm{id}$. Then case \labelcref{it:tg-c-split} of \cref{lem:tg-c-local} does not hold for $\chi'=\chi$, and in case \labelcref{it:tg-c-unitary} the configuration of $M_{a,v}$ is not $\mathrm U_l$, nor $\mathrm U_1\mathrm O_{2l-2}$ with $l\ge3$.
\end{lemma}

\begin{proof}
Let $\mathcal K$ be the set of $\chi'$ containing $v$ with $\alpha_{\chi',v}\ne\mathrm{id}$. It contains $\chi$, and by \cref{lem:tg-c-local} $\alpha_{\chi',v}=\alpha_{\chi,v}$ for $\chi'\in\mathcal K$, as $M_{a,v}$ and $\psi_v$ determine it. By \cref{lem:tg-c-coords}, every arrow from $\chi'\in\mathcal K$ to $\chi''\in\mathcal K$ lies in $M_{a,v}\otimes\Hom(R^v_{\chi'},R^v_{\chi''})$. As $M$ is rigid, by \cref{lem:tg-isolate} with $w=v$ and $\mathcal A=M_{a,v}$ it suffices to show in each case that there is no nonzero arrow between an element of $\mathcal K$ and a $\chi''\notin\mathcal K$, and that for $h$ in a nonempty Zariski-open subset of $G_v(\C)$ some nonscalar element of $\End(R)$ commutes with $M_{a,v}$ and $hM_{a,v}h^{-1}$. In what follows $\chi'\in\mathcal K$, $\chi''\notin\mathcal K$, $f$ is an arrow from $\chi'$ to $\chi''$ and $f'$ one from $\chi''$ to $\chi'$, and so are $\alpha(f)$ and $\alpha(f')$.

(1) \emph{If $\Tr(f'f)=0$ for all such $f$ and $f'$, then $f=0$ and $f'=0$.} The products $f'f$ span a two-sided ideal of $e_{\chi'}Me_{\chi'}$, which is semisimple, as $M$ is. The ideal is generated by a central idempotent, whose trace is $0$, so it is $0$. Then $fMf=f(e_{\chi'}Me_{\chi''})f=0$, so $f=0$, as $M$ is semisimple; likewise $f'=0$.

(2) \emph{If $z\in M_{a,v}\cap\End(R)^-$ and $\alpha_{\chi,v}(z)=-z$, then $f[z]_{\chi'}=0$ and $[z]_{\chi'}f'=0$.} Let $H\in\Lie G_v$ have image $z$. It acts on $V$ as the sum of the $[z]_{\chi'''}$ over the $\chi'''$ containing $v$, which lies in $M$, and $\alpha([z]_{\chi'''})=[\alpha_{\chi''',v}(z)]_{\chi'''}$ is $-[z]_{\chi'''}$ for $\chi'''\in\mathcal K$ and $[z]_{\chi'''}$ otherwise. So $H-\alpha(H)$ is twice the sum of the $[z]_{\chi'''}$, $\chi'''\in\mathcal K$, and it is central in $M$ by \cref{lem:tg-central}. As it vanishes on $e_{\chi''}V$, $0=(H-\alpha(H))f=f(H-\alpha(H))=2f[z]_{\chi'}$, and likewise $[z]_{\chi'}f'=0$.

\emph{Case \labelcref{it:tg-c-split}.} If $\chi''$ contains $v$, then $\alpha_{\chi'',v}=\mathrm{id}$, and by \cref{lem:tg-c-coords} $f[x]_{\chi'}=[x]_{\chi''}f$ and $\alpha(f)[x]_{\chi'}=[x]_{\chi''}\alpha(f)$ for $x\in M_{a,v}$. Applying $\alpha$ to the first identity gives $\alpha(f)[\alpha_{\chi,v}(x)]_{\chi'}=[x]_{\chi''}\alpha(f)=\alpha(f)[x]_{\chi'}$. For $x=1_{R_1}$, $\alpha_{\chi,v}(x)-x=1-2\cdot1_{R_1}$ is invertible, so $\alpha(f)=0$ and $f=0$; likewise $f'=0$. If $\chi''$ misses $v$, write $f'f=1_{R_1}\otimes c_1+1_{R_2}\otimes c_2$ with $c_1,c_2\in\mathcal Y_{\chi'}$, so that
\[
\alpha(f'f)=1_{R_2}\otimes\alpha^v_{\chi'}(c_1)+1_{R_1}\otimes\alpha^v_{\chi'}(c_2).
\]
For $h\in G_v(\C)$, which acts as $1$ on $e_{\chi''}V$, $hfh^{-1}=f(h^{-1}\otimes1)$, and likewise for $\alpha(f)$. So for $x\in M_{a,v}$
\begin{align*}
\Tr\omega_h((f',[x]_{\chi'});(f,1))&=\Tr\bigl(f'f(h^{-1}x\otimes1)\bigr)\\
&=\Tr(1_{R_1}h^{-1}x)\Tr c_1+\Tr(1_{R_2}h^{-1}x)\Tr c_2,\\
\Tr\omega_h((\alpha(f'),[\alpha_{\chi,v}(x)]_{\chi'});(\alpha(f),1))&=\Tr(1_{R_2}h^{-1}\alpha_{\chi,v}(x))\Tr c_1\\
&\quad+\Tr(1_{R_1}h^{-1}\alpha_{\chi,v}(x))\Tr c_2,
\end{align*}
using $\Tr\circ\alpha^v_{\chi'}=\Tr$, and the two are equal by \cref{lem:twist}\labelcref{it:tw-words}. Let $h_1$ multiply the two vectors of a hyperbolic pair of $R_1$ by $2$ and $\frac12$ and fix their orthogonal in $R_1$, and let $h$ have image $h_1\oplus1$ in $\mathrm I(R_1\oplus R_2)$. For $x=1_{R_1}$ the identity becomes $\Tr(h_1^{-1})\Tr c_1=l\Tr c_1$, and $\Tr h_1^{-1}=l+\frac12$, so $\Tr c_1=0$; exchanging $R_1$ and $R_2$, $\Tr c_2=0$. So $\Tr(f'f)=l(\Tr c_1+\Tr c_2)=0$, and $f=f'=0$ by (1). Finally, $p=1_{R_1}$ is a primitive idempotent of the commutative algebra $M_{a,v}=\C p\oplus\C(1-p)$, which is stable under ${}^\dagger$ (\cref{lem:tg-t-slot}\labelcref{it:tg-t-slot-ext}); so $p^\dagger=p$, as $\Tr(pp^\dagger)>0$, and \cref{lem:tg-t-involutions} gives, for every $h$, a nonscalar element commuting with $M_{a,v}$ and $hM_{a,v}h^{-1}$.

\emph{Configuration $\mathrm U_l$.} Here $R=X\oplus X^*$, $M_{a,v}=\C1_X\oplus\C1_{X^*}$, and $z=1_X-1_{X^*}$ lies in $\End(R)^-$, is invertible, and has $\alpha_{\chi,v}(z)=z^{\psi_v}=-z$. So $f=0$ and $f'=0$ by (2), and \cref{lem:tg-t-involutions} with $p=1_X$, which is self-adjoint for ${}^\dagger$ as $1_{R_1}$ is above, gives the nonscalar element.

\emph{Configuration $\mathrm U_1\mathrm O_{2l-2}$, $l\ge3$.} Here $R=X\oplus X^*\oplus R_1$ with $\dim X=1$, $M_{a,v}$ is spanned by $1_X$, $1_{X^*}$ and $p=1_{R_1}$, and $z=1_X-1_{X^*}\in\End(R)^-$ has $\alpha_{\chi,v}(z)=-z$ and $z^2=1-p$. By (2), $f[1-p]_{\chi'}=f[z]_{\chi'}^2=0$ and $[1-p]_{\chi'}f'=0$, so $f=f[p]_{\chi'}$ and $f'=[p]_{\chi'}f'$; the same holds for $\alpha(f)$ and $\alpha(f')$, as $\alpha([p]_{\chi'})=[p]_{\chi'}$. As $pM_{a,v}p=\C p$, $f'f=p\otimes c$ with $c\in\mathcal Y_{\chi'}$, and $\alpha(f'f)=p\otimes\alpha^v_{\chi'}(c)$.

Choose $u_1\in X$ and $u_1^*\in X^*$ with $\psi_v(u_1,u_1^*)=1$, and a hyperbolic pair $u_2,u_2^*$ of $R_1$, that is, isotropic vectors with $\psi_v(u_2,u_2^*)=1$. Let $h\in G_v(\C)$ have as image the element of $\mathrm I(R)$ that is the identity on the orthogonal of $u_1,u_2,u_1^*,u_2^*$ and maps
\[
u_1\mapsto\tfrac15(3u_1+4u_2),\quad u_2\mapsto\tfrac15(-8u_1+6u_2),\quad u_1^*\mapsto\tfrac15(3u_1^*+4u_2^*),\quad u_2^*\mapsto\tfrac1{10}(-4u_1^*+3u_2^*);
\]
it preserves $\psi_v$, as $u_1,u_2$ and $u_1^*,u_2^*$ span isotropic planes paired by $\psi_v$ through these dual bases, in which the matrices of $h$ are $A=\frac15\left(\begin{smallmatrix}3&-8\\4&6\end{smallmatrix}\right)$ and $(A^{\mathsf T})^{-1}$, and it has determinant $1$. Let $z^h=hzh^{-1}$. The plane spanned by $u_2,u_2^*$ is stable under $ph^{-1}p$ and $pz^hp$, which act on it by $\diag(\frac3{10},\frac65)$ and $\diag(\frac{16}{25},-\frac{16}{25})$, and $pz^hp$ vanishes on its orthogonal. So
\[
\Tr(pz^hpz^h)=2\Bigl(\frac{16}{25}\Bigr)^2\ne0,\qquad\Tr(ph^{-1}pz^h)=\frac{16}{25}\Bigl(\frac3{10}-\frac65\Bigr)=-\frac{72}{125}\ne0.
\]
If $\chi''$ contains $v$, then by \cref{lem:tg-c-coords} $f=p\otimes f_0$, $f'=p\otimes f'_0$, $\alpha(f)=p\otimes f_1$ and $\alpha(f')=p\otimes f'_1$, with $f'_0f_0=c$ and $f'_1f_1=\alpha^v_{\chi'}(c)$; and $\alpha([z]_{\chi''})=[z]_{\chi''}$, as $\alpha_{\chi'',v}=\mathrm{id}$. So \cref{lem:twist}\labelcref{it:tw-words} gives
\begin{align*}
\Tr(pz^hpz^h)\Tr c&=\Tr\omega_h((f',f);([z]_{\chi''},[z]_{\chi'}))\\
&=\Tr\omega_h((\alpha(f'),\alpha(f));([z]_{\chi''},-[z]_{\chi'}))=-\Tr(pz^hpz^h)\Tr c.
\end{align*}
If $\chi''$ misses $v$, then $hfh^{-1}=f(h^{-1}\otimes1)$ and likewise for $\alpha(f)$, and \cref{lem:twist}\labelcref{it:tw-words} gives
\begin{align*}
\Tr(ph^{-1}pz^h)\Tr c&=\Tr\omega_h((f',[p]_{\chi'});(f,[z]_{\chi'}))\\
&=\Tr\omega_h((\alpha(f'),[p]_{\chi'});(\alpha(f),-[z]_{\chi'}))=-\Tr(ph^{-1}pz^h)\Tr c.
\end{align*}
In both cases $\Tr c=0$, so $\Tr(f'f)=(2l-2)\Tr c=0$, and $f=f'=0$ by (1). Finally, let $h\in G_v(\C)$ be such that $X$, $X^*$, $hX$ and $hX^*$ span a nondegenerate subspace of dimension $4$; this holds for the $h$ above, for which they span the nondegenerate space spanned by $u_1,u_2,u_1^*,u_2^*$, and so on a nonempty Zariski-open set. The projection onto the orthogonal of this subspace along it is not a scalar, as $0<2l-4<2l$, and it commutes with $1_X$, $1_{X^*}$ and $p$, as the orthogonal lies in $R_1$, and likewise with $h1_Xh^{-1}$, $h1_{X^*}h^{-1}$ and $hph^{-1}$.
\end{proof}

\begin{proposition}\label{prop:tg-c-classical}
Let $\chi$, $a$ and $v$ be as in this subsection, and suppose that $\alpha_{\chi,v}\ne\mathrm{id}$. Then $G_v$ is of type $\mathrm C_2$, and, with $\tilde P_{a,v}$ the identity component of the preimage of $P_{a,v}$ in $\Sp(R)$, one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item\label{it:tg-c-plane} $R=X\oplus X^*\oplus R_1$, with $X$ and $X^*$ isotropic lines paired by $\psi_v$ and $R_1$ their orthogonal, a nondegenerate plane; $M_{a,v}=\C1_X\oplus\C1_{X^*}\oplus\C1_{R_1}$; $\alpha_{\chi,v}(x)=x^{\psi_v}$, that is, $\alpha_{\chi,v}$ exchanges $1_X$ and $1_{X^*}$ and fixes $1_{R_1}$; and $\tilde P_{a,v}$ is the product of $\Sp(R_1)$ and the torus that acts by $\lambda$ on $X$, by $\lambda^{-1}$ on $X^*$ and trivially on $R_1$.
\item\label{it:tg-c-quaternionic} $R=T\otimes T'$ with $\dim T=\dim T'=2$ and $\psi_v=\psi_T\otimes\psi_{T'}$, with $\psi_T$ symmetric and $\psi_{T'}$ alternating; $M_{a,v}=\End(T)\otimes1\cong\mathrm M_2(\C)$; $\alpha_{\chi,v}=\operatorname{Ad}(J_T\otimes1)$ with $J_T$ as in \cref{lem:tg-c-local}\labelcref{it:tg-c-quat}, which fixes $1$ and $J_T\otimes1$ and is $-1$ on the plane $\mathcal P$ of trace-free self-adjoint elements of $M_{a,v}$; $\mathcal P$ generates $M_{a,v}$, and $x\mapsto x^2$ is a nondegenerate quadratic form on $\mathcal P$ with values in $\C1$; and $\tilde P_{a,v}=1\otimes\Sp(T')$.
\end{enumerate}
In particular $\alpha_{\chi,v}=\mathrm{id}$ if $G_v$ is of type $\mathrm C_l$ with $l\ge3$ or of type $\mathrm D$.
\end{proposition}

\begin{proof}
By \cref{lem:tg-c-local} for $\chi'=\chi$ one of its three cases holds, and \cref{lem:tg-c-rigid} excludes \labelcref{it:tg-c-split}. In case \labelcref{it:tg-c-quat}, \cref{lem:tg-c-rank2} shows that $\psi_v$ is alternating and $l=2$, so that $G_v$ is of type $\mathrm C_2$ and $\psi_{T'}$ is alternating. In an orthonormal basis of $T$ the trace-free self-adjoint elements of $\End(T)$ are the $\left(\begin{smallmatrix}r&s\\s&-r\end{smallmatrix}\right)$, with square $(r^2+s^2)\cdot1$; they anticommute with $J_T$ and generate $\End(T)$. In case \labelcref{it:tg-c-unitary}, \cref{lem:tg-c-swap,lem:tg-c-rigid} leave the configuration $\mathrm U_1\mathrm O_2$ with $l=2$, which is not of type $\mathrm D$ as $2l\ge8$ there.

As $P_{a,v}$ lies in the image of $\Sp(R)$, its preimage in $\Sp(R)$ is $\pm\tilde P_{a,v}$, so the commutant of $\tilde P_{a,v}$ is $M_{a,v}$; and $\tilde P_{a,v}$ is reductive and not a torus, as it is isogenous to $P_{a,v}$, the image of $P$ (\cref{lem:tg-slots}\labelcref{it:tg-slots-torus}). In case \labelcref{it:tg-c-plane}, $\tilde P_{a,v}$ lies in the centralizer of $M_{a,v}$ in $\Sp(R)$, the product of the torus of the statement and $\Sp(R_1)\cong\SL_2$. Its projection to $\Sp(R_1)$ is connected, reductive and not a torus, so it is $\Sp(R_1)$. The elements of $\tilde P_{a,v}$ that act trivially on $X\oplus X^*$ form a normal subgroup $\Sp(R_1)\cap\tilde P_{a,v}$ of $\Sp(R_1)$, with quotient a quotient of the image of $\tilde P_{a,v}$ in the torus; as $\SL_2$ has no nontrivial commutative quotient, $\Sp(R_1)\subset\tilde P_{a,v}$. So $\tilde P_{a,v}$ is the product of $\Sp(R_1)$ and a connected subgroup of the torus, which is not trivial, as the commutant of $\Sp(R_1)$ contains $\End(X\oplus X^*)$. In case \labelcref{it:tg-c-quaternionic}, $\tilde P_{a,v}$ lies in the centralizer $1\otimes\Sp(T')\cong\SL_2$ of $\End(T)\otimes1$ in $\Sp(R)$, and as it is connected, reductive and not a torus, it is $1\otimes\Sp(T')$.
\end{proof}

\subsection{Spin and half-spin modules}\label{sec:tg-spin}

Let $v$ be a factor at which $R_{a,v}$, $v\in J_a$, is the spin module of a group of type $\mathrm B_m$, $m\ge3$, or a half-spin module of a group of type $\mathrm D_l$, $l\ge5$, or a factor of type $\mathrm D_4$ at which the $R_{a',v}$, $v\in J_{a'}$, are not all isomorphic. We show that $\alpha_{\chi,v}$ is the identity unless $\dim\mathcal Q$ is odd and $(M_{a,v},\alpha_{\chi,v})$ has one of two shapes, which \cref{sec:tg-unitary,sec:tg-real} treat (\cref{prop:tg-s-shapes}). The proof reduces, through the cell structure of $\mathfrak g_v$ and the volume elements of the Clifford algebra, to a few configurations, each excluded by the word identities or by rigidity.

\emph{The factor.} In the last case $\mathcal A(m_{\sigma,v})$ of \cref{lem:match-types} contains two of the three modules of dimension $8$ for every $\sigma$ with $m_{\sigma,v}\ne0$, and after an automorphism of $\Lie G_v$ \cite[\S2.4]{Bae02}, as in \cref{lem:local}\labelcref{it:lo-list}, they are the two half-spin modules. We use the set-up before \cref{lem:clifford}, with $k=\C$: $G_v(\C)$ acts on $S$ through $\operatorname{Spin}(\mathcal Q)$, $n=\dim\mathcal Q$, with $n=2m+1$ and $R_{a',v}=S$ for every constituent $a'$ with $v\in J_{a'}$, or $n=2l$ and $R_{a',v}\in\{S_+,S_-\}$, both occurring if $l=4$; for odd $n$, $m$ is the $l$ of that set-up. By \cref{lem:tg-slots}\labelcref{it:tg-slots-torus} some $m_{\sigma,v}$ is nonzero, and by \cref{lem:active}\labelcref{it:active-two} each nonzero $m_{\sigma,v}$ has exactly two eigenvalues, which differ by $1$, on every $R_{a',v}$; so \cref{lem:spin-coweight} gives $m_{\sigma,v}=u\wedge u'$ with $u,u'$ isotropic and $(u,u')=1$. Let $\mathfrak g_v$ be the Lie algebra they generate; by \cref{lem:tg-t-place}\labelcref{it:tg-t-place-ss}, $M_{a',v}=\End_{\mathfrak g_v}(R_{a',v})$ for every such $a'$.

\emph{Clifford notation.} We use $j$, $e_A$, $\Lambda^k$, $\mathrm{Cl}(U)$, $\mathrm{Cl}^0(U)$, $\mathrm{Cl}^1(U)$, $\operatorname{vol}(U)$, $\upsilon$, $\Omega$ and $p_\eta$ as in the set-up before \cref{lem:clifford} and in \cref{lem:clifford}\labelcref{it:cl-alg}; $[j(Y),x]=Yx$ for $x\in\mathcal Q$ by \cref{lem:clifford}\labelcref{it:cl-spin}; an element $h\in G_v(\C)$ acts on $S$ by an element of $\mathrm{Cl}^0$, also written $h$, with $hxh^{-1}=\bar hx$, where $\bar h\in\operatorname{SO}(\mathcal Q)$ is its image (\cref{lem:clifford}\labelcref{it:cl-spin}). By \cref{lem:clifford}\labelcref{it:cl-wedge}, $\operatorname{Ad}(h)$ acts on $\Lambda^k$ as $\Lambda^k\bar h$, $\operatorname{ad}j(Y)$ acts on $\mathrm{Cl}\cong\Lambda^\bullet\mathcal Q$ as the derivation that extends $Y$, and products of elements of $\mathrm{Cl}(U)$ and $\mathrm{Cl}(U')$, for orthogonal nondegenerate subspaces $U,U'$, correspond to wedge products; we write $\mathrm{Cl}(U)=\Lambda^\bullet U$. By \cref{lem:clifford}\labelcref{it:cl-alg}, for odd $n$, $\mathrm{Cl}^0\to\End(S)$ is an isomorphism and $\mathrm{Cl}=\mathrm{Cl}^0\oplus\mathrm{Cl}^0\upsilon$; for even $n$, the elements of $\mathrm{Cl}$ that preserve $S_+$ and $S_-$ form $\mathrm{Cl}^0$, and $\mathrm{Cl}^0\to\End(S_+)\times\End(S_-)$ is an isomorphism. For $x\in\mathrm{Cl}^0$ we also write $x$ for the operator by which it acts on $R_{a',v}$, which is $xp_{\eta'}$ if $R_{a',v}=S_{\eta'}$.

\emph{Cells.} \Cref{lem:spin-cells}\labelcref{it:sc-cells} applies to $\mathfrak l=\mathfrak g_v$ and the set $\mathcal X$ of the nonzero $m_{\sigma,v}$, which generates $\mathfrak g_v$; the module $\mathcal Q$ is semisimple by \cref{lem:tg-t-place}\labelcref{it:tg-t-place-ss}, as it is an irreducible representation of $\Lie G_v$. We use the cells $\mathcal V_t$ of $\mathfrak g_v$ it gives, which are real cells, unitary cells $X_t\oplus X'_t$ or fixed lines, the decomposition $\mathfrak g_v=\bigoplus_t\mathfrak g_t$, the $\mathfrak g_t$ being the $\mathfrak l_t$ there, and, for a unitary cell, $J_t$ as in \cref{lem:cell-commutant}; and the commutant $\mathcal C$ of $j(\mathfrak g_v)$ in $\mathrm{Cl}$, which \cref{lem:cell-commutant} describes, with $\mathcal C^0=\mathcal C\cap\mathrm{Cl}^0$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:tg-s-cells}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:tg-s-blocks} Let $\tilde P_{a,v}$ be the identity component of the preimage of $P_{a,v}$ in $\operatorname{SO}(\mathcal Q)$, $G_v^{\rm ad}$ being identified with its image in $\operatorname{PGL}(R_{a,v})$; it is $P_{a,v}$ if $n$ is odd, as then $G_v^{\rm ad}=\operatorname{SO}(\mathcal Q)$. Then $\tilde P_{a,v}$ is the product of the $\operatorname{SO}(\mathcal V_t)$ over the real cells and the $\GL(X_t)$, acting on $X'_t$ by the inverse transpose, over the unitary cells, and its fixed vectors in $\mathcal Q$ form $\mathcal Q^{\mathfrak g_v}$.
\item\label{it:tg-s-commutant} For every constituent $a'$ with $v\in J_{a'}$, $M_{a',v}$ is $\mathcal C^0$ if $n$ is odd, and $\mathcal C^0p_{\eta'}$ if $R_{a',v}=S_{\eta'}$.
\item\label{it:tg-s-real} There are a real form $\mathcal Q_\R$ of $\mathcal Q$ on which $(\ ,\ )$ is positive definite, such that every cell is spanned by its intersection with $\mathcal Q_\R$ and $I_t=iJ_t$ preserves $\mathcal Q_\R$ for every unitary cell, and a positive definite Hermitian form on $S$ for which the elements of $\mathcal Q_\R$ act self-adjointly. Let $\operatorname{Spin}(\mathcal Q_\R)\subset G_v(\C)$ be the subgroup generated by the $\exp Y$, $Y\in\mathfrak{so}(\mathcal Q_\R)$. Its elements act unitarily on $S$, its image in $\operatorname{SO}(\mathcal Q)$ is Zariski dense, and for $h\in\operatorname{Spin}(\mathcal Q_\R)$ and every $\chi$ containing $v$ there is $\iota_h$ as in \cref{lem:tg-t-slot}\labelcref{it:tg-t-slot-impl}.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:tg-s-blocks} By \cref{sec:tg-reduction}, $P_{a,v}$ is generated by the images of the $\sigma\mu_0(e^s)$, $s\in\C$, which are those of the $\exp(s\,m_{\sigma,v})$. As $m_{\sigma,v}=u\wedge u'$ acts on $\mathcal Q$ with the eigenvalues $1$ and $-1$ once and $0$ otherwise, $e^s\mapsto\exp(s\,m_{\sigma,v})$ is a homomorphism $\C^\times\to\operatorname{SO}(\mathcal Q)$, whose image is closed and connected. These images, for the $\sigma$ with $m_{\sigma,v}\ne0$, generate a closed connected subgroup of $\operatorname{SO}(\mathcal Q)$ \cite[Prop.~I.2.2]{Bor91}, whose Lie algebra contains the $m_{\sigma,v}$, hence $\mathfrak g_v$. They lie in the product of the $\operatorname{SO}(\mathcal V_t)$ over the real cells and the $\GL(X_t)$ over the unitary cells, which is connected with Lie algebra $\mathfrak g_v$; so the subgroup they generate is this product. It maps onto $P_{a,v}$, and the kernel of $\operatorname{SO}(\mathcal Q)\to G_v^{\rm ad}$ is finite, so it is $\tilde P_{a,v}$. A vector of $\mathcal Q$ is fixed by $\tilde P_{a,v}$ if and only if every $m_{\sigma,v}$ kills it, that is, if it lies in $\mathcal Q^{\mathfrak g_v}$.

\labelcref{it:tg-s-commutant} $M_{a',v}=\End_{\mathfrak g_v}(R_{a',v})$ is the commutant of $j(\mathfrak g_v)$ in $\End(S)=\mathrm{Cl}^0$ for odd $n$, and in $\End(S_{\eta'})=\mathrm{Cl}^0p_{\eta'}$ for even $n$; as $j(\mathfrak g_v)\subset\mathrm{Cl}^0$ commutes with $p_{\pm}$, this commutant is $\mathcal C^0$, respectively $\mathcal C^0p_{\eta'}$.

\labelcref{it:tg-s-real} Take orthonormal bases of the real cells and of the fixed lines, and, for a unitary cell, bases $f_1,\dots,f_m$ of $X_t$ and $f_{-1},\dots,f_{-m}$ of $X'_t$, $m=\dim X_t$, with $(f_i,f_{-i})=1$ and $(f_i,f_{-i'})=0$ for $i\ne i'$, and the vectors $(f_i+f_{-i})/\sqrt2$ and $i(f_i-f_{-i})/\sqrt2$, which $I_t$ maps to each other up to sign. Together these form an orthonormal basis $(e_r)$ of $\mathcal Q$; let $\mathcal Q_\R$ be its real span. Averaging a positive definite Hermitian form on $S$ over the finite group of the $\pm e_A$ gives one for which every $e_r$ is unitary, hence self-adjoint, as $e_r^2=1$. For $Y\in\mathfrak{so}(\mathcal Q_\R)$, $j(Y)$ is a real combination of the $e_re_{r'}$, $r\ne r'$, which are skew-adjoint, so $\exp j(Y)$ is unitary. The image of $\operatorname{Spin}(\mathcal Q_\R)$ in $\operatorname{SO}(\mathcal Q)$ is $\operatorname{SO}(\mathcal Q_\R)$, and the Lie algebra of its Zariski closure contains $\mathfrak{so}(\mathcal Q_\R)$, hence $\mathfrak{so}(\mathcal Q)$. By \cref{lem:cell-commutant}, $\mathcal C$ is generated by the volumes of the real cells and fixed lines, which are products of the $e_r$ and are self-adjoint up to sign, and by the $j(J_t)=-ij(I_t)$, which are self-adjoint; and $\Omega=i^le_1\cdots e_{2l}$ is self-adjoint, as reversing the order of $2l$ factors gives the sign $(-1)^l$. So $M_{a',v}$ is stable under adjoints, and for $h\in\operatorname{Spin}(\mathcal Q_\R)$ so is the algebra generated by $M_{a',v}$ and $hM_{a',v}h^{-1}$, which is therefore semisimple; and \cref{lem:tg-t-slot}\labelcref{it:tg-t-slot-impl} applies.
\end{proof}

\begin{lemma}\label{lem:tg-s-grade}
Let $\chi$ contain $v$, with constituent $a$, and $R=R_{a,v}$. For $0\le k\le n/2$, with $k$ even if $n$ is even, let $\mathcal I_k\subset\End(R)$ be the space of the operators of the elements of $\mathrm{Cl}^0\cap(\Lambda^k+\Lambda^{n-k})$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:tg-s-grades} $\End(R)$ is the direct sum of the $\mathcal I_k$, which are irreducible and pairwise inequivalent representations of $G_v$ under conjugation, and the trace form is nondegenerate on each $\mathcal I_k$. So for each $k$ with $M_{a,v}\cap\mathcal I_k\ne0$ there is $\lambda_k\in\{1,-1\}$ with $\alpha_{\chi,v}(x)=\lambda_kx$ for $x\in M_{a,v}\cap\mathcal I_k$.
\item\label{it:tg-s-gens} $M_{a,v}$ is generated by elements of the $\mathcal I_k$: for odd $n$, by the $\operatorname{vol}(B)\upsilon^{\dim B}$ for the real cells and fixed lines $B$ and the $j(J_t)$ for the unitary cells; for even $n$, by the $\operatorname{vol}(B)$ for the real cells $B$ of even dimension, the $\operatorname{vol}(B)\operatorname{vol}(B')$ for pairs of cells of odd dimension, and the $j(J_t)$. In particular $\alpha_{\chi,v}(j(J_t))=\lambda_2j(J_t)$ for every unitary cell, with one sign $\lambda_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:tg-s-grades} Let $n=2m+1$. Then $\mathrm{Cl}^0$ is the sum of the $\Lambda^{k'}$ with $k'$ even, and each even $k'\le n$ is $k$ or $n-k$ for exactly one $k\le m$; so $\mathcal I_k=\Lambda^k$ for even $k$ and $\mathcal I_k=\Lambda^{n-k}=\Lambda^k\upsilon$ for odd $k$, and $\End(S)=\bigoplus_k\mathcal I_k$. By \cref{lem:clifford}\labelcref{it:cl-irr}, the $\mathcal I_k$ are irreducible and pairwise inequivalent under $G_v$, which acts through $\operatorname{Spin}(\mathcal Q)$; and by \cref{lem:clifford}\labelcref{it:cl-trace}, $\Tr_S(x)=2^mx_0$ for $x\in\mathrm{Cl}^0$, $x_0$ its component in $\Lambda^0$, and the trace form is nondegenerate on each $\Lambda^{k'}$ with $k'$ even. Let $n=2l$ and $R=S_\eta$. For even $k<l$, $\mathcal I_k=\Lambda^kp_\eta$, as $\Lambda^{n-k}p_\eta=\Lambda^k\Omega p_\eta=\Lambda^kp_\eta$, and for even $k=l$, $\mathcal I_l=\Lambda^l_\eta$. These are the components of \eqref{eq:match-dk-sector} with $\eta'=\eta$, and by \cref{lem:clifford}\labelcref{it:cl-sector} they are irreducible, pairwise inequivalent, and add up to $\End(S_\eta)$. For $x,x'\in\Lambda^k$, $k<l$, $\Tr_{S_\eta}(xx')=2^{l-1}(xx')_0$ by \cref{lem:clifford}\labelcref{it:cl-trace}, as $xx'$ has no component of degree $2l$; for $x,x'\in\Lambda^l_\eta$, $\Tr_{S_\eta}(xx')=2^l(xx')_0$, as $x'\Omega=\eta x'$, and $(xx')_0$ is nondegenerate on $\Lambda^l_\eta$, as it is on $\Lambda^l$ and $xx'=xp_\eta p_{-\eta}x'=0$ for $x\in\Lambda^l_\eta$, $x'\in\Lambda^l_{-\eta}$ (if $l$ is even, $x'$ commutes with $p_{-\eta}$). The last assertion follows from \cref{lem:tg-t-slot}\labelcref{it:tg-t-slot-sign}, as $\mathcal I_k$ meets $M_{a,v}$, hence $\mathcal X_{a,v}$.

\labelcref{it:tg-s-gens} By \cref{lem:cell-commutant}, $\mathcal C^0$ is spanned by products $x_1x_2\cdots$ of even total degree in which each $x_t$ is $1$, $\operatorname{vol}(\mathcal V_t)$ or an element of $\C[j(J_t)]\subset\mathrm{Cl}^0$; so it has an even number of factors $\operatorname{vol}(\mathcal V_t)$ of odd degree. For odd $n$ we replace each of them by $\operatorname{vol}(\mathcal V_t)\upsilon$, which changes the product by a scalar, as $\upsilon$ is central and $\upsilon^2=\pm1$; for even $n$ we group them in pairs. This gives the generators of the statement. Each is, up to a scalar, homogeneous of a degree $k$ or $n-k$: $\operatorname{vol}(B)\upsilon$ is a multiple of $\operatorname{vol}(B^\perp)$, and $j(J_t)\in\Lambda^2$. So its operator on $R$ lies in some $\mathcal I_k$, and $j(J_t)$ lies in $\mathcal I_2$.
\end{proof}

We use $\iota_h$ through the following consequence. Let $B$ be a cell or a sum of cells, with $\dim B$ even if $n$ is even, and $r_B\in\operatorname O(\mathcal Q)$ the map that is $-1$ on $B$ and $1$ on $B^\perp$. The element $\upsilon_B$ of $\mathrm{Cl}^0$ that is $\operatorname{vol}(B)$ if $\dim B$ is even and $\operatorname{vol}(B)\upsilon$ if it is odd lies in $\mathcal C^0$, and is a multiple of $\operatorname{vol}(B)$ or of $\operatorname{vol}(B^\perp)$; so its operator is an invertible element of $M_{a,v}\cap\mathcal I_k$, $k=\min(\dim B,n-\dim B)$. As $\operatorname{vol}(B)x\operatorname{vol}(B)^{-1}=(-1)^{\dim B}r_B(x)$ for $x\in\mathcal Q$, $\operatorname{Ad}(\upsilon_B)$ acts on $\mathrm{Cl}^0$ as $\Lambda^\bullet r_B$. With $\iota=\iota_h$ we have $\iota \upsilon_B\iota^{-1}=\lambda_k\upsilon_B$ and $\iota\,h\upsilon_Bh^{-1}\iota^{-1}=\lambda_kh\upsilon_Bh^{-1}$ as operators on $R$. For odd $n$, where $\iota\in\End(S)=\mathrm{Cl}^0$, this says
\begin{equation}\label{eq:tg-s-eigen}
\Lambda^\bullet(r_B)\,\iota=\Lambda^\bullet(\bar hr_B\bar h^{-1})\,\iota=\lambda_k\iota.
\end{equation}
For even $n$ it says the same of the element $\iota$ of $\mathrm{Cl}^0p_\eta\subset\mathrm{Cl}^0$ that acts on $S_\eta$ as $\iota_h$ and on $S_{-\eta}$ as $0$, as $\upsilon_B$ and $h$ commute with $p_\eta$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:tg-s-support}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:tg-s-grass} Let $\operatorname{SO}(\mathcal Q_\R)$ act algebraically on a real algebraic variety, let $\mathcal L$ be an orbit, and $\mathcal L_0\subset\mathcal L$ a semialgebraic subset with $\dim\mathcal L_0<\frac12\dim\mathcal L$. Then the $\bar h\in\operatorname{SO}(\mathcal Q_\R)$ with $\bar h^{-1}x\in\mathcal L_0$ for some $x\in\mathcal L_0$ form a semialgebraic subset of dimension less than $\dim\operatorname{SO}(\mathcal Q_\R)$.
\item\label{it:tg-s-supp} Let $U\ne\mathcal Q$ be a unitary cell, with element $J=J_t$. For $\bar h$ in a nonempty Zariski-open subset of $\operatorname{SO}(\mathcal Q)$, no nonzero subspace of $U\cap\bar hU$ is stable under $J$ and $\bar hJ\bar h^{-1}$.
\end{enumerate}
\end{lemma}

We use \labelcref{it:tg-s-grass} for the Grassmannian of $s$-dimensional subspaces of $\mathcal Q_\R$, an orbit of dimension $s(n-s)$, and, for $n=2l$, for the orthogonal complex structures on $\mathcal Q_\R$, whose orbits have dimension $l^2-l$, their stabilizers being unitary groups of dimension $l^2$. Finitely many subsets of $\operatorname{SO}(\mathcal Q_\R)$ as in \labelcref{it:tg-s-grass} do not cover it.

\begin{proof}
\labelcref{it:tg-s-grass} Let $\mathcal E$ be the set of the $(\bar h,x)\in\operatorname{SO}(\mathcal Q_\R)\times\mathcal L_0$ with $\bar h^{-1}x\in\mathcal L_0$. The fibers of $(\bar h,x)\mapsto(x,\bar h^{-1}x)$, from $\mathcal E$ to $\mathcal L_0\times\mathcal L_0$, are empty or cosets of the stabilizer of a point of $\mathcal L$, of dimension $\dim\operatorname{SO}(\mathcal Q_\R)-\dim\mathcal L$; so $\dim\mathcal E\le2\dim\mathcal L_0+\dim\operatorname{SO}(\mathcal Q_\R)-\dim\mathcal L<\dim\operatorname{SO}(\mathcal Q_\R)$, and the image of $\mathcal E$ in $\operatorname{SO}(\mathcal Q_\R)$ has dimension at most $\dim\mathcal E$.

\labelcref{it:tg-s-supp} The set of $\bar h$ for which such a subspace exists is the image of a closed subset of the product of $\operatorname{SO}(\mathcal Q)$ with the Grassmannians of $\mathcal Q$, which are projective; so it is closed, and it suffices to find one $\bar h$ outside it. Let $U_\R=U\cap\mathcal Q_\R$, so that $U=U_\R\otimes\C$, and $I=iJ$, an orthogonal complex structure on $U_\R$ (\cref{lem:tg-s-cells}\labelcref{it:tg-s-real}). The $I$-stable subspaces of $U_\R$ of dimension $s$ form the Grassmannian of complex subspaces of dimension $b$ of $(U_\R,I)$ if $s=2b$, of dimension $b(\dim U-2b)<b(n-2b)=\frac12s(n-s)$, as $\dim U<n$, and none if $s$ is odd. By \labelcref{it:tg-s-grass}, applied for each even $s\ge2$ to these subspaces in the Grassmannian of $s$-dimensional subspaces of $\mathcal Q_\R$, there is $\bar h\in\operatorname{SO}(\mathcal Q_\R)$ such that $\bar h^{-1}$ maps no nonzero $I$-stable subspace of $U_\R$ onto an $I$-stable subspace of $U_\R$. Suppose that $0\ne U_1\subset U\cap\bar hU$ is stable under $J$ and $J'=\bar hJ\bar h^{-1}$. Complex conjugation with respect to $\mathcal Q_\R$ maps $J=-iI$ to $-J$, and likewise $J'$, as $\bar h$ is real; so the conjugate of $U_1$ has the same properties, and $U_1$ plus its conjugate is $U_{1,\R}\otimes\C$, with $0\ne U_{1,\R}\subset U_\R\cap\bar hU_\R$ stable under $I$ and $\bar hI\bar h^{-1}$. Then $U_{1,\R}$ and $\bar h^{-1}U_{1,\R}$ are nonzero $I$-stable subspaces of $U_\R$, against the choice of $\bar h$.
\end{proof}

\begin{lemma}\label{lem:tg-s-planes}
Let $\chi$ contain $v$, and let $U$ be a unitary cell with element $J$, $\dim U\ge4$ and $\dim U^\perp\ge3$. Then $\alpha_{\chi,v}(j(J))=j(J)$.
\end{lemma}

\begin{proof}
Suppose not; then $\alpha_{\chi,v}(j(J))=-j(J)$ by \cref{lem:tg-s-grade}\labelcref{it:tg-s-gens}. Let $a$ be the constituent of $\chi$ and $R=R_{a,v}$; all operators below act on $R$. Let $U_\R=U\cap\mathcal Q_\R$ and $I=iJ$, an orthogonal complex structure on $U_\R$ (\cref{lem:tg-s-cells}\labelcref{it:tg-s-real}). As $\dim U\ge4$ there are orthonormal vectors $x_1,Ix_1,x_2,Ix_2$ in $U_\R$; let
\[
u_1=x_1,\qquad u_2=\tfrac1{\sqrt2}(Ix_1+x_2),\qquad u_3=\tfrac1{\sqrt3}(Ix_1-x_2+Ix_2),
\]
which are orthonormal, with $(u_1,Iu_2)=-\frac1{\sqrt2}$, $(u_2,Iu_3)=-\frac1{\sqrt6}$ and $(u_1,Iu_3)=-\frac1{\sqrt3}$. Let $u'_1,u'_2,u'_3\in U^\perp\cap\mathcal Q_\R$ be orthonormal, and $Y_c=u_c\wedge u'_c$, so that $j(Y_c)=\frac12u_cu'_c$ for $c=1,2,3$. The $j(Y_c)$ commute, and $j(Y_c)^2=-\frac14$. Choose real $\zeta_1,\zeta_2,\zeta_3$ such that $1,\zeta_1/\pi,\zeta_2/\pi,\zeta_3/\pi$ are linearly independent over $\Q$, and let $h=\exp(\zeta_1j(Y_1))\exp(\zeta_2j(Y_2))\exp(\zeta_3j(Y_3))\in\operatorname{Spin}(\mathcal Q_\R)$ and $\iota=\iota_h$.

(1) \emph{$\iota$ commutes with the projections $P_s$, $s\in\{1,-1\}^3$, onto the joint eigenspaces of the $j(Y_c)$, on which $j(Y_c)$ acts as $\frac i2s_c$, and these are nonzero.} The element $\upsilon_U=\operatorname{vol}(U)$ of the paragraph after \cref{lem:tg-s-grade} satisfies $\iota\upsilon_U\iota^{-1}=\lambda\upsilon_U$ and $\iota h\upsilon_Uh^{-1}\iota^{-1}=\lambda h\upsilon_Uh^{-1}$ with $\lambda=\pm1$; so $\iota$ commutes with $\upsilon_Uh\upsilon_U^{-1}h^{-1}$. As $\operatorname{vol}(U)$ anticommutes with $u_c$ and commutes with $u'_c$, $\upsilon_Uj(Y_c)\upsilon_U^{-1}=-j(Y_c)$, so $\upsilon_Uh\upsilon_U^{-1}h^{-1}=\prod_c\exp(-2\zeta_cj(Y_c))$, which acts on the image of $P_s$ as $e^{-i(s_1\zeta_1+s_2\zeta_2+s_3\zeta_3)}$. These eight numbers are distinct, so the $P_s$ are polynomials in $\upsilon_Uh\upsilon_U^{-1}h^{-1}$ and commute with $\iota$. As $n\ge7$, there is a unit vector $x_0\in\mathcal Q_\R$ orthogonal to the $u_c$ and $u'_c$; then $u_cx_0\in\mathrm{Cl}^0$ anticommutes with $j(Y_c)$ and commutes with the other $j(Y_{c'})$, so it maps the image of $P_s$ isomorphically onto that of $P_{s'}$, $s'$ differing from $s$ exactly at $c$. As some $P_s$ is nonzero, all are.

(2) \emph{Conclusion.} Extend $u_1,u_2,u_3$ to an orthonormal basis $(e_r)$ of $U_\R$. Then
\[
j(I)=\frac12\sum_{r<r'}(e_r,Ie_{r'})\,e_re_{r'},
\]
and $e_re_{r'}$ anticommutes with $j(Y_c)$ if exactly one of $e_r,e_{r'}$ is $u_c$, and commutes with it otherwise; so $e_re_{r'}$ maps the image of $P_s$ into that of $P_{s'}$, $s'$ differing from $s$ exactly at the $c$ with $u_c\in\{e_r,e_{r'}\}$. Let $s=(1,-1,-1)$, $s'=(-1,1,-1)$ and $s''=(-1,-1,1)$. Then $P_sj(I)P_{s'}=\frac12(u_1,Iu_2)P_su_1u_2P_{s'}$, and likewise for the pairs $(s',s'')$ and $(s'',s)$, with $u_2u_3$ and $u_1u_3$; as $u_1u_2u_2u_3u_1u_3=-1$ and $j(J)=-ij(I)$,
\[
P_s\,j(J)\,P_{s'}\,j(J)\,P_{s''}\,j(J)\,P_s=\tfrac i8(u_1,Iu_2)(u_2,Iu_3)(u_1,Iu_3)\,P_su_1u_2u_2u_3u_1u_3P_s=\tfrac i{48}P_s.
\]
By (1), conjugation by $\iota$ maps the left side to the same product with $-j(J)$ in place of $j(J)$, which is its negative, and the right side to itself. So $P_s=0$, against (1).
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:tg-s-sign}
Let $U\subset\mathcal Q$ be a nondegenerate subspace of even dimension spanned by $U\cap\mathcal Q_\R$, such that, for every $\chi'$ containing $v$, with constituent $a'$, the action of $\operatorname{vol}(U)$ on $R_{a',v}$ lies in $M_{a',v}$ and $\alpha_{\chi',v}(\operatorname{vol}(U))=\pm\operatorname{vol}(U)$. Then no nonzero arrow joins the set of the $\chi'$ with the sign $-$ and a $\chi'$ outside it.
\end{lemma}

\begin{proof}
Let $(e_r)_{r\le\dim U}$ be an orthonormal basis of $U\cap\mathcal Q_\R$. As $j(e\wedge e')=\frac12ee'$ for orthonormal $e,e'$, and $(ee')^2=-1$, $\exp(\pi j(e\wedge e'))=ee'$; so $\operatorname{vol}(U)$ is the action on $S$ of $h_0=\exp\bigl(\pi\sum_{r\le\dim U/2}j(e_{2r-1}\wedge e_{2r})\bigr)\in G_v(\C)$. On $e_{\chi'}V$, $h_0$ acts as $\operatorname{vol}(U)\otimes1\in M_{a',v}\otimes1$ if $\chi'$ contains $v$, $a'$ being its constituent, and as $1$ otherwise; so $h_0\in M$, and by \cref{lem:tg-slots}\labelcref{it:tg-slots-alpha}, $\alpha(h_0)e_{\chi'}=\pm h_0e_{\chi'}$, with the sign $-$ exactly for the $\chi'$ of the set. The assertion follows from \cref{lem:tg-propagate}.\enlargethispage{\baselineskip}
\end{proof}

\begin{lemma}\label{lem:tg-s-two}
Let $U$ be a real cell of even dimension or a unitary plane, and suppose that $U^\perp$ is a real cell, a fixed line, a unitary plane, or the sum of two cells of odd dimension. If $\alpha_{\chi,v}\ne\mathrm{id}$ for some $\chi$ containing $v$, then $M$ is not rigid.
\end{lemma}

\begin{proof}
Let $c_U\in\C^\times\operatorname{vol}(U)$ with $c_U^2=1$.

(1) \emph{For every constituent $a'$ with $v\in J_{a'}$, $M_{a',v}=\C p\oplus\C(1-p)$ with $p=\frac12(1+c_U)$ an idempotent of rank $\frac12\dim R_{a',v}$; so $\alpha_{\chi',v}(c_U)=\pm c_U$ for every $\chi'$ containing $v$, with the sign $+$ if and only if $\alpha_{\chi',v}=\mathrm{id}$.} By \cref{lem:cell-commutant}, $\mathcal C$ is spanned by the products of $1$ or $\operatorname{vol}(U)$ with $1$, $\operatorname{vol}(U^\perp)$, or, if $U^\perp=B_1\perp B_2$ with $B_1,B_2$ odd, $\operatorname{vol}(B_1)$ and $\operatorname{vol}(B_2)$; for a unitary plane, $\mathcal C_t$ has dimension $2$ and contains $1$ and the volume. The even ones among these products are multiples of $1$, $\operatorname{vol}(U)$, $\operatorname{vol}(U^\perp)$ and $\operatorname{vol}(U)\operatorname{vol}(U^\perp)$, the last two only if $n$ is even, and then, as $\operatorname{vol}(U^\perp)$ is a multiple of $\operatorname{vol}(U)\Omega$ and $\Omega$ is a scalar on $R_{a',v}$, their operators lie in $\C+\C c_U$. So $M_{a',v}=\C+\C c_U$. For unit vectors $x\in U\cap\mathcal Q_\R$ and $x'\in U^\perp\cap\mathcal Q_\R$, $xx'\in\mathrm{Cl}^0$ is invertible and anticommutes with $c_U$; so $c_U$ has trace $0$ on $R_{a',v}$, and $p$ has rank $\frac12\dim R_{a',v}$. An automorphism of $\C p\oplus\C(1-p)$ fixes $p$ or exchanges it with $1-p$.

(2) \emph{Let $\mathcal K$ be the set of the $\chi'$ containing $v$ with $\alpha_{\chi',v}\ne\mathrm{id}$. No nonzero arrow joins an element of $\mathcal K$ and a $\chi'\notin\mathcal K$.} By (1), the action of $c_U$, a multiple of $\operatorname{vol}(U)$, on each $R_{a',v}$ lies in $M_{a',v}$, and $\alpha_{\chi',v}(c_U)=\pm c_U$, with the sign $-$ exactly for $\chi'\in\mathcal K$; so (2) is \cref{lem:tg-s-sign}.

(3) \emph{If $n$ is even, no nonzero arrow joins elements of $\mathcal K$ with $R_{a',v}=S_+$ and with $R_{a',v}=S_-$.} Suppose that $\chi_1,\chi_2\in\mathcal K$ have constituents $a_1,a_2$ with $R_{a_1,v}=S_\eta$, $R_{a_2,v}=S_{-\eta}$, and that there is a nonzero arrow from $\chi_1$ to $\chi_2$; the other direction follows, as $(e_{\chi_2}Me_{\chi_1})^*=e_{\chi_1}Me_{\chi_2}$. As $m_{\sigma,v}=u\wedge u'$ acts with the eigenvalues $\pm\frac12$ on $S_+$ and on $S_-$, the scalars $c_{\sigma,a_1}$ and $c_{\sigma,a_2}$ of \cref{lem:tg-t-place}\labelcref{it:tg-t-place-arrows} are both $\frac12$, and the space $\mathcal B$ there is $p_{-\eta}\mathcal Cp_\eta$, as $\mathrm{Cl}=\End(S)$. If all cells have even dimension, $\mathcal C\subset\mathrm{Cl}^0$ and $\mathcal B=0$. So $U^\perp=B_1\perp B_2$ with $B_1,B_2$ odd; let $c_1\in\C^\times\operatorname{vol}(B_1)$ with $c_1^2=1$. Then $c_1$ commutes with $c_U$ and anticommutes with $\Omega$, so $c_1p_\eta=p_{-\eta}c_1$ and $c_1p_{-\eta}c_1p_\eta=p_\eta$, and $\mathcal B$ is spanned by $c_1p_\eta$ and $c_Uc_1p_\eta$. By \cref{lem:tg-t-place}\labelcref{it:tg-t-place-arrows} there is $u\ne0$ such that $f=c_1p_\eta\otimes u$ is an arrow from $\chi_1$ to $\chi_2$; as $f^*\ne0$ is an arrow from $\chi_2$ to $\chi_1$, the same lemma makes $c_1p_{-\eta}\otimes u^\dagger$ one. Let $p'$ be the projection onto the image of the self-adjoint $u^\dagger u$, and $s$ a polynomial with $s(u^\dagger u)u^\dagger u=p'$; then $u_2=s(u^\dagger u)u^\dagger$ satisfies $u_2u=p'$, $p''=uu_2$ is an idempotent, and $u$ maps $p'R^v_{\chi_1}$ isomorphically onto $p''R^v_{\chi_2}$, with inverse $u_2$. So $f_2=c_1p_{-\eta}\otimes u_2$, a combination of products of the arrows above, is an arrow, and $f_2f=p_\eta\otimes p'$, $ff_2=p_{-\eta}\otimes p''$.

Let $X_1,\dots,X_6\in M$ be $f_2f$, $ff_2$, $f$, $f_2$, $(c_U\otimes1)f_2f$, $(c_U\otimes1)ff_2$, where $c_U\otimes1\in M_{a_i,v}\otimes1$ on $e_{\chi_i}V$, and $x_1,\dots,x_6\in\End(S)$ be $p_\eta$, $p_{-\eta}$, $c_1p_\eta$, $c_1p_{-\eta}$, $c_Up_\eta$, $c_Up_{-\eta}$. Let $p_0=f_2f+ff_2$, an idempotent of $M$, and $\Delta\colon S\otimes p'R^v_{\chi_1}\to p_0V$, $\Delta(s_1\otimes s_2)=p_\eta s_1\otimes s_2+p_{-\eta}s_1\otimes us_2$, an isomorphism. Each $X_j$ satisfies $X_j=p_0X_jp_0$ and $\Delta^{-1}X_j\Delta=x_j\otimes1$; an element of $G_v(\C)$ commutes with $p_0$ and acts on $S\otimes p'R^v_{\chi_1}$, through $\Delta$, as itself on $S$.

On the other side, $c_1p_{\pm\eta}$ lies in an irreducible $G_v$-submodule occurring once in $\Hom(S_{\pm\eta},S_{\mp\eta})$, by \cref{lem:clifford}\labelcref{it:cl-sector}: in $\Lambda^kp_{\pm\eta}$ for $k=\dim B_1$ or $n-\dim B_1$, if this is less than $l$, and otherwise in $\Lambda^l_{\pm\eta}$, as $c_1p_{\pm\eta}=\pm\eta c_1\Omega p_{\pm\eta}$. So by \cref{lem:tg-arrows}\labelcref{it:tg-t-arrows-iso}, $\alpha(f)=c_1p_\eta\otimes\tilde u$ and $\alpha(f_2)=c_1p_{-\eta}\otimes\tilde u_2$, and $\alpha(X_1)=p_\eta\otimes\tilde u_2\tilde u$, $\alpha(X_2)=p_{-\eta}\otimes\tilde u\tilde u_2$. So $\tilde p'=\tilde u_2\tilde u$ is an idempotent, with $\Tr\tilde p'=\Tr p'$ as $\alpha$ preserves traces, $\tilde u$ maps $\tilde p'R^v_{\chi_1}$ isomorphically onto $\tilde u\tilde u_2R^v_{\chi_2}$, and $\alpha(X_5)=-(c_U\otimes1)\alpha(X_1)$, $\alpha(X_6)=-(c_U\otimes1)\alpha(X_2)$, as $\chi_1,\chi_2\in\mathcal K$. The map $\tilde\Delta$ built from $\tilde u$ as $\Delta$ from $u$ gives $\tilde\Delta^{-1}\alpha(X_j)\tilde\Delta=\tilde x_j\otimes1$, with $\tilde x_j=x_j$ for $j\le4$ and $\tilde x_j=-x_j$ for $j=5,6$. Let $h\in\operatorname{Spin}(\mathcal Q_\R)$. By \cref{lem:twist}\labelcref{it:tw-words}, for products $X_{j_1}hX_{j'_1}h^{-1}\cdots X_{j_r}hX_{j'_r}h^{-1}$ and with $\Tr p'\ne0$,
\begin{equation}\label{eq:tg-s-cross}
\Tr_S\bigl(x_{j_1}hx_{j'_1}h^{-1}\cdots x_{j_r}hx_{j'_r}h^{-1}\bigr)=\Tr_S\bigl(\tilde x_{j_1}h\tilde x_{j'_1}h^{-1}\cdots\tilde x_{j_r}h\tilde x_{j'_r}h^{-1}\bigr).
\end{equation}

The subalgebra of $\End(S)$ generated by $p_\eta$, $c_1$ and $c_U$ is generated by the $x_j$ and by the $\tilde x_j$, and it is stable under the adjoint for the Hermitian form of \cref{lem:tg-s-cells}\labelcref{it:tg-s-real}, for which $h$ is unitary, as $\Omega$ is self-adjoint and $c_1$, $c_U$ are multiples of products of the basis vectors $e_r$ there. So the algebra generated by it and its conjugate by $h$ is semisimple. The two representations of the free product of two copies of the free algebra on six letters given by the $x_j$, $hx_jh^{-1}$ and by the $\tilde x_j$, $h\tilde x_jh^{-1}$ have the same trace, by \eqref{eq:tg-s-cross}, as the unit $x_1+x_2=\tilde x_1+\tilde x_2$ may be inserted between consecutive letters from one copy; so \cref{lem:trace-iso} gives an invertible $\iota\in\End(S)=\mathrm{Cl}$ with $\iota x_j\iota^{-1}=\tilde x_j$ and $\iota hx_jh^{-1}\iota^{-1}=h\tilde x_jh^{-1}$ for all $j$. So $\iota$ commutes with $p_\eta$, hence lies in $\mathrm{Cl}^0$; it commutes with $c_1$ and $hc_1h^{-1}$, and anticommutes with $c_U$ and $hc_Uh^{-1}$. As $\operatorname{Ad}(c_1)$ and $\operatorname{Ad}(c_U)$ act on $\mathrm{Cl}^0$ as $\Lambda^\bullet r_{B_1}$ and $\Lambda^\bullet r_U$, and $r_{B_2}=-r_{B_1}r_U$ with $\Lambda^\bullet(-1)=1$ on $\mathrm{Cl}^0$, $\iota$ satisfies the hypothesis of \cref{lem:tg-s-volumes} for the three subspaces $U,B_1,B_2$ and the group $\mathcal Y$ generated by $r_{B_1}$ and $r_{B_2}$, on which the three characters $\phi_{tt'}$ are nontrivial and distinct. Choosing $h$ with $\bar h$ in the open set of that lemma, $\iota\in\mathrm{Cl}(\mathcal Q')+\mathrm{Cl}(\mathcal Q')\operatorname{vol}(\mathcal Q'^\perp)$, where $\mathcal Q'$ is a nondegenerate subspace of one of $U$, $B_1$, $B_2$. Then $\Lambda^\bullet(r_U)\iota=\iota$: if $\mathcal Q'\not\subset U$, $r_U$ is $1$ on $\mathcal Q'$ and has determinant $1$ on $\mathcal Q'^\perp$; if $\mathcal Q'\subset U$, then, as $\iota$ is even and $n$ is even, its component in $\mathrm{Cl}(\mathcal Q')\operatorname{vol}(\mathcal Q'^\perp)$ is a sum of terms $b\operatorname{vol}(\mathcal Q'^\perp)$ with $b\in\Lambda^i\mathcal Q'$, $i\equiv\dim \mathcal Q'\pmod2$, on which $\Lambda^\bullet r_U$ acts by $(-1)^{i+\dim U-\dim \mathcal Q'}=1$, and its component in $\mathrm{Cl}(\mathcal Q')$ is even. This contradicts $\Lambda^\bullet(r_U)\iota=-\iota\ne0$.

(4) \emph{Conclusion.} By (2) and (3) there is a nonempty $\mathcal K'\subset\mathcal K$, on which $R_{a',v}$ is a fixed module $R$, joined by no nonzero arrow to any $\chi'\notin\mathcal K'$. By \cref{lem:tg-t-place}\labelcref{it:tg-t-place-arrows}, the arrows between elements of $\mathcal K'$ lie in $M_{a',v}\otimes\Hom(R^v_\chi,R^v_{\chi'})$, $M_{a',v}=\C+\C p$ being the same algebra for all of them. As $M_{a',v}$ is commutative and stable under ${}^\dagger$ (\cref{lem:tg-t-slot}\labelcref{it:tg-t-slot-ext}), $p^\dagger$ is $p$ or $1-p$, and it is $p$, as $\Tr(pp^\dagger)>0$. By \cref{lem:tg-t-involutions}, as $\dim R>2$, for every $h\in G_v(\C)$ a nonscalar element of $\End(R)$ commutes with $p$ and $hph^{-1}$, hence with $M_{a',v}$ and $hM_{a',v}h^{-1}$; so $M$ is not rigid, by \cref{lem:tg-isolate}\labelcref{it:tg-t-isolate-alg}.
\end{proof}

\begin{lemma}\label{lem:tg-s-sole}
Let $n=2l$ be even, and suppose that $\mathcal Q$ is a single unitary cell. If $\alpha_{\chi,v}\ne\mathrm{id}$ for some $\chi$ containing $v$, then $M$ is not rigid.
\end{lemma}

\begin{proof}
Let $\mathcal Q=X\oplus X'$ and $J$ be as in \cref{lem:cell-commutant}, so that $\mathfrak g_v=\mathfrak{gl}(X)$ and $[\mathfrak g_v,\mathfrak g_v]=\mathfrak{sl}(X)$. As the module $S$ of the set-up is unique up to isomorphism, which may exchange the names $S_+$ and $S_-$, we may take its Witt basis with $X$ spanned by $f_1,\dots,f_l$ and $X'$ by $f_{-1},\dots,f_{-l}$; then $S=\Lambda^\bullet X$, $S_+$ and $S_-$ are the sums of the $\Lambda^kX$ with $k$ of the two parities, in some order, and $j(J)=\sum_if_i\wedge f_{-i}$ acts on $\Lambda^kX$ as $k-\frac l2$. By \cref{lem:cell-commutant} and \cref{lem:tg-s-cells}\labelcref{it:tg-s-commutant}, $M_{a',v}=\C[j(J)]p_{\eta'}$ for every constituent $a'$ with $R_{a',v}=S_{\eta'}$, spanned by the projections onto the $\Lambda^kX\subset S_{\eta'}$; and $\alpha_{\chi',v}(j(J))=s_{\chi'}j(J)$ with $s_{\chi'}=\pm1$ for every $\chi'$ containing $v$ (\cref{lem:tg-s-grade}\labelcref{it:tg-s-gens}), so that $\alpha_{\chi',v}=\mathrm{id}$ if and only if $s_{\chi'}=1$. As $\alpha_{\chi,v}\ne\mathrm{id}$, $s_\chi=-1$, and $j(J)$ and $-j(J)$ have the same eigenvalues on $R_{a,v}$, $a$ the constituent of $\chi$; these are the $k-\frac l2$ for the $k$ of one parity, so $k\mapsto l-k$ preserves the parity, and $l$ is even. Let $\eta_0$ be such that $\Lambda^{l/2}X\subset S_{\eta_0}$, and $p$ the projection onto $\Lambda^{l/2}X$ along the other degrees; it is a primitive idempotent of $M_{a',v}$ if $R_{a',v}=S_{\eta_0}$, its image is the kernel of $j(J)$ there, and $j(J)$ is invertible on $S_{-\eta_0}$. For $h\in G_v(\C)$ let $x_h=hj(J)h^{-1}$, acting on $S_{\eta_0}$.

(1) \emph{Let $\mathcal K$ be the set of the $\chi'$ containing $v$ with $s_{\chi'}=-1$, and let $\chi_1\in\mathcal K$, with constituent $a_1$. If some arrow from $\chi_1$ to a $\chi'\notin\mathcal K$ is nonzero, then $R_{a_1,v}=S_{\eta_0}$ and the arrow vanishes on $((1-p)\otimes1)e_{\chi_1}V$.} The element $J$ of $\Lie G_v$ acts on $e_{\chi'}V$ as $j(J)\otimes1\in M_{a',v}\otimes1$ if $\chi'$ contains $v$, and as $0$ otherwise; so $J\in M$, and $\alpha(J)e_{\chi'}=s_{\chi'}Je_{\chi'}$ (\cref{lem:tg-slots}\labelcref{it:tg-slots-alpha}). By \cref{lem:tg-central}, the arrows from $\chi_1$ to $\chi'$ vanish on $Je_{\chi_1}V$, which is $e_{\chi_1}V$ if $R_{a_1,v}=S_{-\eta_0}$ and $((1-p)\otimes1)e_{\chi_1}V$ otherwise.

(2) \emph{Two elements.} Let $\zeta\in\R$ with $\sin\zeta\cos\zeta\ne0$, and $Y=2f_1\wedge f_2-\frac12f_{-2}\wedge f_{-1}\in\mathfrak{so}(\mathcal Q)$, so that $j(Y)=f_1f_2-\frac14f_{-2}f_{-1}$. For $B\subset\{3,\dots,l\}$, $j(Y)$ maps $f_B$ to $f_{\{1,2\}\cup B}$ and $f_{\{1,2\}\cup B}$ to $-f_B$, and it kills the $f_A$ with $|A\cap\{1,2\}|=1$. So $h_1=\exp(\zeta j(Y))\in G_v(\C)$ maps $f_B$ to $\cos\zeta\,f_B+\sin\zeta\,f_{\{1,2\}\cup B}$ and $f_{\{1,2\}\cup B}$ to $-\sin\zeta\,f_B+\cos\zeta\,f_{\{1,2\}\cup B}$, and fixes the other $f_A$. On the plane spanned by $f_B$ and $f_{\{1,2\}\cup B}$, $j(J)$ is $\diag(\lambda,\lambda+2)$ with $\lambda=|B|-\frac l2$, and $x_{h_1}$ has the diagonal entries $\lambda+2\sin^2\zeta$ and $\lambda+2\cos^2\zeta$. So $px_{h_1}p$ is diagonal in the basis $(f_A)_{|A|=l/2}$ of $\Lambda^{l/2}X$, with the entry $2\sin^2\zeta$ if $A\cap\{1,2\}=\emptyset$, $-2\sin^2\zeta$ if $\{1,2\}\subset A$, and $0$ otherwise; both nonzero values occur, as $2\le l/2\le l-2$. Likewise $ph_1^{-1}p$ is diagonal, with the entry $\cos\zeta$ in the first two cases and $1$ in the third. Let $h_2=\exp\bigl(\sum_iz_ij(f_i\wedge f_{-i})\bigr)$, $z_i\in\C$, which commutes with $j(J)$ and multiplies $f_A$ by $\prod_{i\in A}e^{z_i/2}\prod_{i\notin A}e^{-z_i/2}$; so $x_{h_1h_2}=x_{h_1}$, and $ph_2^{-1}h_1^{-1}p$ is diagonal with entries whose ratios for $A\ne A'$ are nonzero constants times the nonconstant characters $(z_i)\mapsto\exp\bigl(\sum_{i\in A'}z_i-\sum_{i\in A}z_i\bigr)$.

(3) \emph{There is no nonzero arrow from $\chi_1\in\mathcal K$ to a $\chi'$ containing $v$ with $s_{\chi'}=1$.} Let $a'$ be the constituent of $\chi'$, and write such an arrow as $\sum_rB_r\otimes u_r$ with $B_r$ in the space $\mathcal B$ of \cref{lem:tg-t-place}\labelcref{it:tg-t-place-arrows} and linearly independent $u_r$. By (1), $R_{a_1,v}=S_{\eta_0}$ and $B_r=B_rp$; as $\nu$ vanishes on $\mathfrak{sl}(X)$, $B_r$ maps the irreducible $\mathfrak{sl}(X)$-module $\Lambda^{l/2}X$ equivariantly into $R_{a',v}$, a sum of $\Lambda^kX$, which for $0<k<l$ are irreducible, nontrivial and pairwise inequivalent. So if some $B_r\ne0$, then $\Lambda^{l/2}X\subset R_{a',v}$, so $R_{a',v}=S_{\eta_0}$, and $\mathcal B=M_{a_1,v}$ by \cref{lem:tg-t-place}\labelcref{it:tg-t-place-arrows}, so $B_r\in M_{a_1,v}p=\C p$. Hence every arrow from $\chi_1$ to $\chi'$ is $p\otimes u$ for some $u$, and so is every arrow from $\chi'$ to $\chi_1$, as it lies in $M_{a_1,v}\otimes\Hom(R^v_{\chi'},R^v_{\chi_1})$ and takes values in the kernel $(p\otimes1)e_{\chi_1}V$ of $J$ (\cref{lem:tg-central}). As $p$ is the projection onto the kernel of $j(J)$ in $S_{\eta_0}$ and $\alpha_{\chi_1,v}(j(J))=-j(J)$, $\alpha_{\chi_1,v}(p)=p$; and $\Tr((px_{h_1}p)^2)$ is $4\sin^4\zeta$ times a positive integer, by (2). So the arrows from $\chi_1$ to $\chi'$ vanish, by \cref{lem:tg-kernel}\labelcref{it:tg-kernel-in} for $x=J$.

(4) \emph{There is no nonzero arrow from $\chi_1\in\mathcal K$ to a $\chi'$ missing $v$.} By (1) we may assume that $R_{a_1,v}=S_{\eta_0}$, and then $f=f(p\otimes1)$ for every such arrow $f$; and $\alpha_{\chi_1,v}(p)=p$, as in (3). Let $h_1$ and the $h_2$ be as in (2); the $h_2$ commute with $j(J)$, and $px_{h_1}p\ne0$ and the $ph_2^{-1}h_1^{-1}p$ are diagonal in the basis $(f_A)_{|A|=l/2}$ of $\Lambda^{l/2}X$, the entries of $ph_2^{-1}h_1^{-1}p$ being pairwise distinct for suitable $z_i$. So the arrows from $\chi_1$ to $\chi'$ vanish, by \cref{lem:tg-kernel}\labelcref{it:tg-kernel-out} for $x=J$.

(5) \emph{Conclusion.} By (1), (3) and (4), and as $(e_{\chi'}Me_{\chi_1})^*=e_{\chi_1}Me_{\chi'}$, no nonzero arrow joins an element of $\mathcal K$, which contains $\chi$, and a $\chi'\notin\mathcal K$. By \cref{lem:tg-t-place}\labelcref{it:tg-t-place-arrows}, as $\nu$ vanishes on $\mathfrak{sl}(X)$, the arrows between elements of $\mathcal K$ commute with $\mathfrak{sl}(X)\subset\Lie G_v$. As $2\dim\mathfrak{sl}(X)=2l^2-2>l(2l-1)=\dim\mathfrak{so}(\mathcal Q)$, $\mathfrak{sl}(X)\cap\operatorname{Ad}(h)\mathfrak{sl}(X)\ne0$ for every $h$, and $M$ is not rigid, by \cref{lem:tg-isolate}\labelcref{it:tg-t-isolate-lie}.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:tg-s-hyper}
Let $n=2l$ be even, and suppose that $\mathcal Q=U\perp C$, where $U$ is a unitary cell of dimension $n-2$ and $C$ is a unitary plane or the sum of two fixed lines. Then $\alpha_{\chi,v}=\mathrm{id}$ for every $\chi$ containing $v$.
\end{lemma}

\begin{proof}
Let $\chi$ contain $v$, with constituent $a$ and $R_{a,v}=S_\eta$, let $U=X\oplus X'$ and $J$ be as in \cref{lem:cell-commutant}, so that $\dim X=l-1\ge3$. Let $f,f'\in C$ be isotropic with $(f,f')=1$, taken in the two lines of $C$ if it is a unitary plane, and equal to $(c_+\pm ic_-)/\sqrt2$ for an orthonormal basis $c_+,c_-$ of $C\cap\mathcal Q_\R$ otherwise; let $J_C=f\wedge f'$, which spans $\mathfrak{so}(C)$. Then $I=iJ$ and $I_C=iJ_C$ preserve $\mathcal Q_\R$, by \cref{lem:tg-s-cells}\labelcref{it:tg-s-real} and as $f\wedge f'=-ic_+\wedge c_-$ in the second case; and $j(J_C)\in\Lambda^2C=\C\operatorname{vol}(C)$. By \cref{lem:cell-commutant}, $\mathcal C^0$ is spanned by the products of elements of $\C[j(J)]$ with $1$ and $\operatorname{vol}(C)$, and $\operatorname{vol}(C)p_\eta$ is a multiple of $\operatorname{vol}(U)\Omega p_\eta$, hence of $\operatorname{vol}(U)p_\eta\in\C[j(J)]p_\eta$; so $M_{a,v}=\C[j(J)]p_\eta$, and $\alpha_{\chi,v}=\mathrm{id}$ unless $\lambda_2=-1$ in \cref{lem:tg-s-grade}. Suppose that $\lambda_2=-1$; we derive a contradiction.

(1) \emph{$l$ is even.} Let $e_1,Ie_1,\dots,e_{l-1},Ie_{l-1}$ be an orthonormal basis of $U\cap\mathcal Q_\R$. Then $I=-\sum_re_r\wedge Ie_r$, and as $\exp(-\frac\pi2ee')=-ee'$ for orthonormal $e,e'$, $\exp(\pi ij(J))=\exp(\pi j(I))$ is $\pm\operatorname{vol}(U)$. As $j(J)$ has its eigenvalues on $S$ in $-\frac{l-1}2+\Z$, $\exp(-2\pi ij(J))=(-1)^{l-1}$, so $\alpha_{\chi,v}(\operatorname{vol}(U)p_\eta)=\pm\exp(-\pi ij(J))p_\eta=(-1)^{l-1}\operatorname{vol}(U)p_\eta$. But $\operatorname{vol}(U)p_\eta\in M_{a,v}\cap\mathcal I_2$, as $\operatorname{vol}(U)\in\Lambda^{n-2}$; so $(-1)^{l-1}=\lambda_2=-1$.

(2) \emph{For $\bar h$ in a nonempty Zariski-open subset of $\operatorname{SO}(\mathcal Q)$, the Lie algebra $\mathfrak l$ generated by $J$, $J_C$, $J'=\operatorname{Ad}(\bar h)J$ and $J'_C=\operatorname{Ad}(\bar h)J_C$ is $\mathfrak{so}(\mathcal Q)$.} This is an open condition on $\bar h$, so it suffices to find one $\bar h\in\operatorname{SO}(\mathcal Q_\R)$. As $-I^2$ and $-I_C^2$ are the orthogonal projections onto $U_\R=U\cap\mathcal Q_\R$ and $C_\R=C\cap\mathcal Q_\R$, a subspace of $\mathcal Q_\R$ stable under $I$ and $I_C$ is the sum of an $I$-stable subspace of $U_\R$, of some dimension $2b$, and of $0$ or $C_\R$; the $I$-stable subspaces of dimension $2b$ form a Grassmannian of dimension $2b(l-1-b)$, and $2b(l-1-b)$ is less than $\frac12s(n-s)$ both for $s=2b$, $b\ge1$, where this is $2b(l-b)$, and for $s=2b+2$, $b\le l-2$, where it is $2(b+1)(l-1-b)$. An orthogonal complex structure $I_0$ on $\mathcal Q_\R$ commuting with $I$ and $I_C$ preserves $U_\R$ and $C_\R$; it is $\pm I_C$ on $C_\R$, and on $U_\R$, $-I_0I$ is a symmetric involution commuting with $I$, determined by its eigenspace for $1$, an $I$-stable subspace. So these $I_0$ form a set of dimension at most $\max_b2b(l-1-b)\le\frac12(l-1)^2<\frac12(l^2-l)$. By \cref{lem:tg-s-support}\labelcref{it:tg-s-grass}, for these Grassmannians and for the orbits of orthogonal complex structures, there is $\bar h\in\operatorname{SO}(\mathcal Q_\R)$ such that, with $I'=\bar hI\bar h^{-1}$ and $I'_C=\bar hI_C\bar h^{-1}$, no subspace $0\ne U_1\ne\mathcal Q_\R$ is stable under $I$, $I_C$, $I'$ and $I'_C$, and no orthogonal complex structure $I_0$ on $\mathcal Q_\R$ commutes with them: $\bar h^{-1}U_1$ would be stable under $I$ and $I_C$, and $\bar h^{-1}I_0\bar h$ would commute with them. Let $\mathfrak l_\R\subset\mathfrak{so}(\mathcal Q_\R)$ be the Lie algebra generated by $I$, $I_C$, $I'$, $I'_C$, so that $\mathfrak l=\mathfrak l_\R\otimes\C$. The commutant of $\mathfrak l_\R$ in $\End(\mathcal Q_\R)$ is stable under transposition, as $\mathfrak l_\R$ consists of skew maps. A symmetric element of this commutant is a scalar, as its eigenspaces are stable under $\mathfrak l_\R$; and a skew element of it is $0$, as otherwise its square, symmetric, would be a negative scalar, and a multiple of it an orthogonal complex structure commuting with $\mathfrak l_\R$. So this commutant is $\R$, and the commutant of $\mathfrak l$ in $\End(\mathcal Q)$ is $\C$. As $\mathfrak l$ is stable under the adjoint for the Hermitian extension of the form of $\mathcal Q_\R$, $\mathcal Q$ is a semisimple, hence irreducible, $\mathfrak l$-module; and $\mathfrak l\ni f\wedge f'$, so $\mathfrak l=\mathfrak{so}(\mathcal Q)$ by \cref{lem:spin-cells}\labelcref{it:sc-one}.

(3) \emph{An involution.} Let $h\in\operatorname{Spin}(\mathcal Q_\R)$ with $\bar h$ in the set of (2), and $\iota=\iota_h$. As $j(J)p_\eta$ and $j(J_C)p_\eta$ lie in $M_{a,v}\cap\mathcal I_2$, $\operatorname{Ad}(\iota)$ maps them, and their conjugates by $h$, to their negatives. The map $Y\mapsto j(Y)p_\eta$ is an injective homomorphism of Lie algebras $\mathfrak{so}(\mathcal Q)\to\End(S_\eta)$, as $\mathfrak{so}(\mathcal Q)$ is simple; so by (2), $\operatorname{Ad}(\iota)$ maps its image onto itself, and there is an automorphism $\Upsilon$ of $\mathfrak{so}(\mathcal Q)$ with $\iota j(Y)p_\eta\iota^{-1}=j(\Upsilon Y)p_\eta$. It is $-1$ on $J$, $J_C$, $J'$ and $J'_C$, so $\Upsilon^2$ fixes these generators, and $\Upsilon^2=1$.

(4) \emph{Let $\mathrm{Inv}$ be the closed subset of the automorphism group of $\mathfrak{so}(\mathcal Q)$ of the $\Upsilon$ with $\Upsilon^2=1$, $\Upsilon(J)=-J$ and $\Upsilon(J_C)=-J_C$, and for $\Upsilon\in\mathrm{Inv}$ let $\mathfrak k_\Upsilon$ and $\mathfrak p_\Upsilon$ be its eigenspaces for $1$ and $-1$. Then $\dim\mathfrak p_\Upsilon=l^2$, and $\mathrm{Inv}$ has dimension at most $\frac12(l^2-l+2)$.} Let $\mathfrak z=\mathfrak{gl}(X)\oplus\mathfrak{so}(C)$, the centralizer of $J$ and $J_C$, with center $\C J+\C J_C$ and $[\mathfrak z,\mathfrak z]=\mathfrak{sl}(X)$. A tangent vector to $\mathrm{Inv}$ at $\Upsilon$ is $\Upsilon\circ\operatorname{ad}Y$ with $Y\in\mathfrak{so}(\mathcal Q)$, and differentiating the three conditions along $s\mapsto\Upsilon\circ\exp(s\operatorname{ad}Y)$ gives $\operatorname{ad}(\Upsilon Y+Y)=0$ and $[Y,J]=[Y,J_C]=0$; so the tangent spaces lie in $\Upsilon\circ\operatorname{ad}(\mathfrak z\cap\mathfrak p_\Upsilon)$. Now $\Upsilon$ preserves $\mathfrak z$, is $-1$ on its center and preserves $\mathfrak{sl}(X)$; let $\Upsilon_1$ be its restriction to $\mathfrak{sl}(X)$. The eigenspaces of $\operatorname{ad}J$ on $\mathfrak{so}(\mathcal Q)$ for $2,1,0,-1,-2$ are $\Lambda^2X$, $X\wedge C$, $\mathfrak z$, $X'\wedge C$ and $\Lambda^2X'$, and $\Upsilon$ maps the one for $\lambda$ onto the one for $-\lambda$. Hence $\dim\mathfrak p_\Upsilon=\binom{l-1}2+2(l-1)+\dim(\mathfrak z\cap\mathfrak p_\Upsilon)$, and $\Upsilon\colon X\wedge C\to X'\wedge C$ satisfies $\Upsilon[Y,x]=[\Upsilon_1Y,\Upsilon x]$ for $Y\in\mathfrak{sl}(X)$. As $\mathfrak{sl}(X)$-modules $X\wedge C\cong X\oplus X$ and $X'\wedge C\cong X^*\oplus X^*$; so $X$, with $Y$ acting as $\Upsilon_1Y$, is isomorphic to $X^*$: there is a nondegenerate bilinear form $\langle\ ,\ \rangle$ on $X$ with $\langle(\Upsilon_1Y)x,x'\rangle=-\langle x,Yx'\rangle$ for $Y\in\mathfrak{sl}(X)$. As $\Upsilon_1^2=1$, the form $(x,x')\mapsto\langle x',x\rangle$ has the same property, so it is a multiple of $\langle\ ,\ \rangle$, by Schur's lemma, and $\langle\ ,\ \rangle$ is symmetric or alternating, hence symmetric, as $\dim X=l-1$ is odd. The fixed points of $\Upsilon_1$ form the orthogonal Lie algebra of $\langle\ ,\ \rangle$, of dimension $\binom{l-1}2$; so $\dim(\mathfrak z\cap\mathfrak p_\Upsilon)=(l-1)^2-1-\binom{l-1}2+2=\frac12(l^2-l+2)$, and $\dim\mathfrak p_\Upsilon=\binom{l-1}2+2(l-1)+\frac12(l^2-l+2)=l^2$.

(5) \emph{Conclusion.} Let $\mathrm{Inc}$ be the closed set of the $(\bar h,\Upsilon)\in\operatorname{SO}(\mathcal Q)\times\mathrm{Inv}$ with $\operatorname{Ad}(\bar h)^{-1}\Upsilon\operatorname{Ad}(\bar h)\in\mathrm{Inv}$. The fibers of $(\bar h,\Upsilon)\mapsto(\Upsilon,\operatorname{Ad}(\bar h)^{-1}\Upsilon\operatorname{Ad}(\bar h))$, from $\mathrm{Inc}$ to $\mathrm{Inv}\times\mathrm{Inv}$, are empty or cosets of the centralizer in $\operatorname{SO}(\mathcal Q)$ of an element $\Upsilon'$ of $\mathrm{Inv}$, whose Lie algebra is $\mathfrak k_{\Upsilon'}$, of dimension $\dim\operatorname{SO}(\mathcal Q)-l^2$. So by (4),
\[
\dim\mathrm{Inc}\le l^2-l+2+\dim\operatorname{SO}(\mathcal Q)-l^2=\dim\operatorname{SO}(\mathcal Q)+2-l,
\]
which is less than $\dim\operatorname{SO}(\mathcal Q)$, and the projection of $\mathrm{Inc}$ to $\operatorname{SO}(\mathcal Q)$ is not Zariski dense. But by (3) it contains $\bar h$ for every $h\in\operatorname{Spin}(\mathcal Q_\R)$ with $\bar h$ in the open set of (2), and these $\bar h$ are Zariski dense (\cref{lem:tg-s-cells}\labelcref{it:tg-s-real}).
\end{proof}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:tg-s-shapes}
Let $\chi$, $a$ and $v$ be as in this subsection, and suppose that $\alpha_{\chi,v}\ne\mathrm{id}$. Then $n=2m+1$ is odd, $R_{a,v}=S$, $M_{a,v}\subset\mathrm{Cl}^0=\End(S)$, and, with $\upsilon$ the product of an orthonormal basis of $\mathcal Q$, which is central in $\mathrm{Cl}$, one of the following holds.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:tg-s-U} \textup{(U)} $\mathcal Q=\mathcal U\perp\ell$, where $\mathcal U=X\oplus X'$ is a unitary cell, the \emph{unitary hyperplane}, with $X,X'$ isotropic, paired by $(\ ,\ )$, and $\ell$ is a line; $P_{a,v}$ is the image of $\GL(X)$, acting on $X'$ by the inverse transpose and trivially on $\ell$. With $J\in\mathfrak g_v$ acting by $1$ on $X$, by $-1$ on $X'$ and by $0$ on $\ell$, $M_{a,v}$ is generated by $j(J)$ and the operator by which $\ell$ acts on $S$. In a Witt basis as in \cref{sec:toolkit} with $X$ spanned by $f_1,\dots,f_m$, $X'$ by $f_{-1},\dots,f_{-m}$ and $\ell$ by $f_0$, $S=\Lambda^\bullet X$, and with $p_k$ the projection onto $\Lambda^kX$, $M_{a,v}=\bigoplus_{k=0}^m\C p_k$, $j(J)=\sum_k(k-\frac m2)p_k$, $\alpha_{\chi,v}(j(J))=-j(J)$, $\alpha_{\chi,v}(p_k)=p_{m-k}$, and $\alpha_{\chi,v}$ multiplies the operator of a vector of $\ell$, which is $\sum_k(-1)^kp_k$ up to a scalar, by $(-1)^m$.
\item\label{it:tg-s-R} \textup{(R)} $\mathcal Q=\mathcal T\perp\mathcal D$ with $\dim\mathcal T=m+1$, where $\mathcal T$ is a real cell, the \emph{critical real cell}: $\mathfrak g_v$ acts on it as $\mathfrak{so}(\mathcal T)$, irreducibly. $\mathcal D$ is the orthogonal sum of at least two cells, at least one of odd dimension: real cells, of dimension at least $3$, on which $P_{a,v}$ acts through their special orthogonal groups, unitary cells $X_t\oplus X'_t$, on which it acts through $\GL(X_t)$, and fixed lines, on which it acts trivially and which span the fixed space $\mathcal D^{P_{a,v}}$. Fixed lines count as cells, and a cell of dimension $1$ is a fixed line. $M_{a,v}$ commutes with $\mathrm{Cl}^0(\mathcal T)$ and is generated by the elements $\operatorname{vol}(B)\upsilon^{\dim B}$ for the real cells and fixed lines $B$ of $\mathcal D$ and $j(J_t)$ for its unitary cells, $J_t$ acting by $1$ on $X_t$, by $-1$ on $X'_t$ and by $0$ on $X_t^\perp\cap X_t'^\perp$; equivalently, by the $\operatorname{vol}(B)\upsilon^{\dim B}$ for the real cells $B$, the $x\upsilon$ for $x\in\mathcal D^{P_{a,v}}$, and the $j(J_t)$. For every $x\in\mathcal T$ with $(x,x)\ne0$, $\alpha_{\chi,v}(b)=xbx^{-1}$ for $b\in M_{a,v}$; so $\alpha_{\chi,v}$ multiplies $\operatorname{vol}(B)\upsilon^{\dim B}$ by $(-1)^{\dim B}$ and fixes every $j(J_t)$.
\end{enumerate}
\end{proposition}

\begin{proof}
As $M$ is rigid, the hypotheses of \cref{lem:tg-s-two,lem:tg-s-sole} do not hold. We call \emph{summands} the cells, except that if $n$ is even and exactly two cells have odd dimension, their sum is one summand and they are not summands. Let $r$ be the number of summands, $\mathcal V_1$ a summand of largest dimension, and $d=\max(0,2\dim\mathcal V_1-n)$. Fix $h\in\operatorname{Spin}(\mathcal Q_\R)$ with $\bar h$ in the nonempty Zariski-open sets of \cref{lem:tg-s-volumes} for the summands, if $r\ge3$, and of \cref{lem:tg-s-support}\labelcref{it:tg-s-supp} for $U=\mathcal V_1$, if $\mathcal V_1\ne\mathcal Q$ is a unitary cell; such $h$ exist, as the image of $\operatorname{Spin}(\mathcal Q_\R)$ is Zariski dense. Let $\iota=\iota_h$, regarded for $R_{a,v}=S_\eta$ as an element of $\mathrm{Cl}^0p_\eta$, as in \eqref{eq:tg-s-eigen}.

(1) \emph{If $r\ge3$, then $\iota\in\mathrm{Cl}(\mathcal Q')+\mathrm{Cl}(\mathcal Q')\operatorname{vol}(\mathcal Q'^\perp)$, where $\mathcal Q'=\mathcal V_1\cap\bar h\mathcal V_1$ is nondegenerate of dimension $d$.} Let $\mathcal Y$ be the group of the $r_U$ for the sums $U$ of summands, of even dimension if $n$ is even. By \eqref{eq:tg-s-eigen}, $\iota$ satisfies the hypothesis of \cref{lem:tg-s-volumes} for $\mathcal Y$, and it remains to see that for distinct pairs $\{t,t'\}$ and $\{t,s'\}$, $\phi_{tt'}(r_U)=-1\ne\phi_{ts'}(r_U)$ for some $r_U\in\mathcal Y$. If $n$ is odd, or all summands have even dimension, take $U=\mathcal V_{t'}$. Otherwise at least four summands are cells of odd dimension; take $U=\mathcal V_{t'}$ if it has even dimension, and $U=\mathcal V_{t'}+\mathcal V_{t''}$ with $\mathcal V_{t''}$ odd and $t''\notin\{t,t',s'\}$ otherwise.

(2) \emph{$n$ is odd.} Let $n=2l$ and $R_{a,v}=S_\eta$; then $M_{a,v}=\mathcal C^0p_\eta$ (\cref{lem:tg-s-cells}\labelcref{it:tg-s-commutant}), and we show that $\alpha_{\chi,v}=\mathrm{id}$, a contradiction.

If $r=1$, $\mathcal Q$ is a real cell, the sum of two odd cells, or a unitary cell; in the first two cases $\mathcal C^0$ is spanned by $1$ and a multiple of $\Omega$, so $M_{a,v}=\C$, and the last is excluded by \cref{lem:tg-s-sole}.

If $r=2$, let $\mathcal Q=U_1\perp U_2$ with summands $U_1,U_2$. If neither is a unitary cell of dimension at least $4$, one of them is a real cell or a unitary plane, as they are not both sums of two odd cells, and \cref{lem:tg-s-two} applies, which is excluded. So let $U_1$ be a unitary cell of dimension at least $4$, with element $J_1$. If $\dim U_2=2$, $U_2$ is a unitary plane or the sum of two fixed lines, and \cref{lem:tg-s-hyper} applies. Otherwise $\dim U_2\ge3$, and \cref{lem:tg-s-planes} and \cref{lem:tg-s-grade}\labelcref{it:tg-s-gens} show that $\alpha_{\chi,v}$ fixes $j(J_1)$, and $j(J_2)$ if $U_2$ is a unitary cell with element $J_2$; by \cref{lem:tg-s-grade}\labelcref{it:tg-s-gens}, $M_{a,v}$ is generated by $j(J_1)$ and either $j(J_2)$ or $\operatorname{vol}(U_2)p_\eta$, a multiple of $\operatorname{vol}(U_1)\Omega p_\eta$, hence of $\operatorname{vol}(U_1)p_\eta\in\C[j(J_1)]p_\eta$; so $\alpha_{\chi,v}=\mathrm{id}$.

Let $r\ge3$. As $\operatorname{vol}(\mathcal Q'^\perp)$ is a multiple of $\operatorname{vol}(\mathcal Q')^{-1}\Omega$, (1) gives $\iota=b_1+b_2\Omega$ with $b_1,b_2\in\mathrm{Cl}^0(\mathcal Q')$, as $\iota$ and $\Omega$ are even; as $\iota=\iota p_\eta$ and $\Omega p_\eta=\eta p_\eta$, $\iota=b_0p_\eta$ with $b_0=b_1+\eta b_2\in\mathrm{Cl}^0(\mathcal Q')$; if $d=0$, $\iota$ is a scalar on $S_\eta$, and $\alpha_{\chi,v}=\mathrm{id}$. Let $d>0$. If $\mathcal V_1$ is a real cell or the sum of two odd cells, $\mathrm{Cl}^0(\mathcal V_1)$ commutes with $\mathcal C^0$, as it commutes with $\mathrm{Cl}(\mathcal V_1^\perp)$ and with $\operatorname{vol}(\mathcal V_1)$, and by \cref{lem:cell-commutant} the elements of $\mathcal C^0$ are sums of products of elements of $\mathrm{Cl}(\mathcal V_1^\perp)$ with $1$ or $\operatorname{vol}(\mathcal V_1)$, in the second case because the volumes of the two odd cells occur in $\mathcal C^0$ only together, the other $\mathcal C_t$ lying in $\mathrm{Cl}^0$. So $\iota$ commutes with $M_{a,v}$, and $\alpha_{\chi,v}=\mathrm{id}$.

If $\mathcal V_1$ is a unitary cell, with element $J$, then $\dim\mathcal V_1>l\ge4$ and $\dim\mathcal V_1^\perp\ge4$, as $\mathcal V_1^\perp$ contains two summands of dimension at least $2$ or four cells of odd dimension; so $\alpha_{\chi,v}(j(J))=j(J)$ by \cref{lem:tg-s-planes}, and $\iota$ commutes with $j(J)$ and with $hj(J)h^{-1}=j(J')$, $J'=\operatorname{Ad}(\bar h)J$. Let $\mathfrak{so}(\mathcal Q)$ act on $\mathrm{Cl}\cong\Lambda^\bullet\mathcal Q$ by derivations, so that $[j(Y),x]=Y\cdot x$. Then $(J\cdot b_0)p_\eta=0$, and $J\cdot b_0\in\mathrm{Cl}(\mathcal V_1)$, on which $x\mapsto xp_\eta$ is injective: if $xp_\eta=0$, then $x=-\eta x\Omega\in\mathrm{Cl}(\mathcal V_1)\operatorname{vol}(\mathcal V_1^\perp)$, so $x=0$. So $J\cdot b_0=0$, and likewise $J'\cdot b_0=0$, as $b_0\in\mathrm{Cl}(\bar h\mathcal V_1)$. Let $b\ne0$ be a homogeneous component of $b_0$ of degree $i\ge1$, and $\mathcal Q'_1\subset \mathcal Q'$ the smallest subspace with $b\in\Lambda^i\mathcal Q'_1$. The $\exp(sJ)$ and $\exp(sJ')$, $s\in\C$, fix $b$, so they preserve $\mathcal Q'_1$, which is therefore a nonzero subspace of $\mathcal V_1\cap\bar h\mathcal V_1$ stable under $J$ and $J'$; this contradicts the choice of $h$ and \cref{lem:tg-s-support}\labelcref{it:tg-s-supp}. So $b_0$ is a scalar, and $\alpha_{\chi,v}=\mathrm{id}$.

So $n=2m+1$, $R_{a,v}=S$ and $M_{a,v}=\mathcal C^0\subset\mathrm{Cl}^0=\End(S)$, generated by the elements of \cref{lem:tg-s-grade}\labelcref{it:tg-s-gens}. As $\upsilon$ is central and $S$ is an irreducible $\mathrm{Cl}$-module, $\upsilon$ acts on $S$ as a scalar.

(3) \emph{If $r\le2$, \textup{(U)} holds.} If $r=1$, $\mathcal Q$ is a real cell, $\mathcal C$ is spanned by $1$ and $\upsilon$, and $M_{a,v}=\C$, which is excluded. So $r=2$, and $\mathcal Q=U\perp B$ with cells $U$, $B$ of even and odd dimension. As \cref{lem:tg-s-two} does not apply, $U=X\oplus X'$ is a unitary cell of dimension at least $4$; let $J$ be its element. Then $M_{a,v}$ is generated by $j(J)$ and $\operatorname{vol}(B)\upsilon$, a multiple of $\operatorname{vol}(U)\in\C[j(J)]$, so $\alpha_{\chi,v}(j(J))=-j(J)$, and $B$ is a fixed line $\ell$, by \cref{lem:tg-s-planes}. By \cref{lem:tg-s-cells}\labelcref{it:tg-s-blocks}, $P_{a,v}=\tilde P_{a,v}$ is as stated, and as $\upsilon$ is a scalar on $S$, $M_{a,v}$ is generated by $j(J)$ and the operator of a vector of $\ell$. As $X$ and $X'$ are totally isotropic and paired perfectly by $(\ ,\ )$, and $S$ is unique up to isomorphism, we may take the Witt basis of the set-up with $X$ spanned by $f_1,\dots,f_m$, $X'$ by $f_{-1},\dots,f_{-m}$, and $f_0\in\ell$; then $S=\Lambda^\bullet X$, $j(J)=\sum_if_i\wedge f_{-i}$ is $\sum_k(k-\frac m2)p_k$, and $f_0$ acts as $\sum_k(-1)^kp_k$. As the $k-\frac m2$ are distinct, $\C[j(J)]=\bigoplus_k\C p_k$, which contains $\sum_k(-1)^kp_k$, so $M_{a,v}=\bigoplus_k\C p_k$; as $p_k$ is a polynomial in $j(J)$, $\alpha_{\chi,v}(p_k)=p_{m-k}$, and $\alpha_{\chi,v}\bigl(\sum_k(-1)^kp_k\bigr)=(-1)^m\sum_k(-1)^kp_k$.

(4) \emph{If $r\ge3$, then $d=1$ and $\mathcal V_1$ is a real cell.} If $d=0$, then by (1) $\iota\in\Lambda^0+\Lambda^n$, and as $\iota$ is even it is a scalar, so $\alpha_{\chi,v}=\mathrm{id}$. So $d\ge1$, and $d$ is odd. If $\mathcal V_1$ is a unitary cell, with element $J$, then $\dim\mathcal V_1\ge m+1\ge4$, and $\mathcal V_1^\perp$, the sum of at least two cells and of odd dimension, has dimension at least $3$; so $\alpha_{\chi,v}(j(J))=j(J)$ by \cref{lem:tg-s-planes}. As $\upsilon$ is a multiple of $\operatorname{vol}(\mathcal Q')\operatorname{vol}(\mathcal Q'^\perp)$, (1) gives $\iota=b_1+b_2\upsilon$ with $b_1,b_2\in\mathrm{Cl}(\mathcal Q')$. With the notation of (2), $J\cdot\iota=J\cdot b_1+(J\cdot b_2)\upsilon=0$, as $\iota$ commutes with $j(J)$ and $J$ kills $\upsilon$; as $J$ preserves $\mathrm{Cl}(\mathcal V_1)$ and $\mathrm{Cl}(\mathcal V_1)\cap\mathrm{Cl}(\mathcal V_1)\upsilon=0$, $J\cdot b_1=J\cdot b_2=0$, and likewise $J'\cdot b_1=J'\cdot b_2=0$. As in (2), $b_1$ and $b_2$ are scalars; so $\iota\in\C+\C\upsilon$ is a scalar, as it is even, and $\alpha_{\chi,v}=\mathrm{id}$. So $\mathcal V_1=\mathcal T$ is a real cell.

Suppose that $d\ge3$. As $\alpha_{\chi,v}\ne\mathrm{id}$, it negates one of the generators of \cref{lem:tg-s-grade}\labelcref{it:tg-s-gens}. This is not $j(J_t)$ for a unitary cell $\mathcal V_t$ of dimension at least $4$, by \cref{lem:tg-s-planes}, as $\mathcal V_t^\perp\supset\mathcal T$; and for a unitary plane, $j(J_t)$ is a multiple of $\operatorname{vol}(\mathcal V_t)$. So $\alpha_{\chi,v}(\upsilon_B)=-\upsilon_B$ for a cell $B$, with $\upsilon_B$ as after \cref{lem:tg-s-grade}, a multiple of $\operatorname{vol}(U)$ with $U$ the one of $B$ and $B^\perp$ of even dimension. By \cref{lem:tg-s-grade}\labelcref{it:tg-s-grades}, $\alpha_{\chi',v}(\upsilon_B)=\pm\upsilon_B$ for every $\chi'$ containing $v$, and by \cref{lem:tg-s-sign} the set $\mathcal K$ of the $\chi'$ with the sign $-1$, which contains $\chi$, is joined by no nonzero arrow to its complement. By \cref{lem:tg-t-place}\labelcref{it:tg-t-place-arrows}, as all the $R_{a',v}$ are $S$, the arrows between elements of $\mathcal K$ lie in $M_{a,v}\otimes\Hom(R^v_{\chi'},R^v_{\chi''})$, and so commute with $\mathfrak{so}(\mathcal T)\subset\mathfrak g_v\subset\Lie G_v$. For every $h'\in G_v(\C)$, $\dim(\mathcal T\cap\bar h'\mathcal T)\ge d\ge2$, and $x\wedge x'\in\mathfrak{so}(\mathcal T)\cap\operatorname{Ad}(h')\mathfrak{so}(\mathcal T)$ for $x,x'\in\mathcal T\cap\bar h'\mathcal T$; so $M$ is not rigid, by \cref{lem:tg-isolate}\labelcref{it:tg-t-isolate-lie}, which is excluded. So $d=1$.

(5) \emph{If $r\ge3$, \textup{(R)} holds.} By (4), $\dim\mathcal T=m+1$, $\mathcal D=\mathcal T^\perp$ is the sum of the $r-1\ge2$ other cells, and $\mathcal Q'=\C x_0$ with $(x_0,x_0)\ne0$. By \cref{lem:spin-cells}\labelcref{it:sc-cells} and \cref{lem:tg-s-cells}\labelcref{it:tg-s-blocks}, $\mathfrak g_v$ acts on $\mathcal T$ as $\mathfrak{so}(\mathcal T)$ and the cells of $\mathcal D$ are as stated, its fixed lines spanning $\mathcal Q^{\mathfrak g_v}$, which is $\mathcal D^{P_{a,v}}$ as $P_{a,v}=\tilde P_{a,v}$ and $\mathcal T^{\mathfrak g_v}=0$; real cells have dimension at least $3$, so a cell of dimension $1$ is a fixed line. As $M_{a,v}$ commutes with $j(\mathfrak{so}(\mathcal T))=\Lambda^2\mathcal T$, it commutes with $\mathrm{Cl}^0(\mathcal T)$. As $\operatorname{vol}(x_0^\perp)$ is a multiple of $x_0\upsilon$, (1) gives $\iota=c'+c''x_0\upsilon$ with $c',c''\in\C$. Conjugation by $x_0$ acts on $\mathcal Q$ as minus the reflection in $x_0^\perp$, which preserves $\mathcal T$ and $\mathcal D$; so it normalizes $j(\mathfrak g_v)$ and preserves $\mathrm{Cl}^0$, hence $M_{a,v}=\mathcal C^0$. Moreover $M_{a,v}\cap M_{a,v}x_0\upsilon=0$: let $x'_0\in\mathcal T$ with $(x'_0,x'_0)\ne0$ and $x'_0\perp x_0$; if $b=b'x_0\upsilon$ with $b,b'\in M_{a,v}$, then, as $x_0x'_0\in\mathrm{Cl}^0(\mathcal T)$ commutes with $b$, $b'$ and $\upsilon$ and anticommutes with $x_0$, $b$ both commutes and anticommutes with the invertible $x_0x'_0$, so $b=0$. For $b\in M_{a,v}$, $\alpha_{\chi,v}(b)\iota=\iota b$ gives
\[
c'\bigl(\alpha_{\chi,v}(b)-b\bigr)=c''\bigl(x_0bx_0^{-1}-\alpha_{\chi,v}(b)\bigr)x_0\upsilon,
\]
so both sides vanish; as $\alpha_{\chi,v}\ne\mathrm{id}$, $c'=0$, and $\alpha_{\chi,v}(b)=x_0bx_0^{-1}$. For $x\in\mathcal T$ with $(x,x)\ne0$, $x_0^{-1}x\in\mathrm{Cl}^0(\mathcal T)$ commutes with $M_{a,v}$, so $\alpha_{\chi,v}(b)=xbx^{-1}$. As $x$ anticommutes with the vectors of $\mathcal D$ and commutes with $\upsilon$, it multiplies $\operatorname{vol}(B)\upsilon^{\dim B}$ by $(-1)^{\dim B}$ for $B\subset\mathcal D$ and fixes $j(J_t)\in\Lambda^2\mathcal D$; so some cell of $\mathcal D$ has odd dimension. Finally, in \cref{lem:tg-s-grade}\labelcref{it:tg-s-gens} the generator $\operatorname{vol}(\mathcal T)\upsilon^{m+1}$ is a multiple of $\operatorname{vol}(\mathcal D)\upsilon^m$, hence of the product of the other generators $\operatorname{vol}(B)\upsilon^{\dim B}$ and of the volumes of the unitary cells of $\mathcal D$, which lie in the $\C[j(J_t)]$; and for an orthonormal basis $x_1,\dots,x_s$ of $\mathcal Q^{\mathfrak g_v}$, the $x\upsilon$, $x\in\mathcal Q^{\mathfrak g_v}$, are the combinations of the $x_i\upsilon$. This is \textup{(R)}.
\end{proof}

\subsection{The standard module of \texorpdfstring{$\Sp_4$}{Sp4}}\label{sec:tg-sp4}

The finite statement of \cref{sec:tg-reduction} holds at a factor where $G_v\cong\Sp_4$ acts on $R_{a,v}$ by its standard representation (\cref{prop:tg-4-finite}). By \cref{prop:tg-c-classical} two cases are left: a commutative $M_{a,v}$ whose twist exchanges two isotropic lines, and an $M_{a,v}$ isomorphic to $\mathrm M_2(\C)$ whose twist is $-1$ on a plane of the five-dimensional quadratic space. In the first, the source's two lines are defined over $\Q_q$, and a residue class that puts one of them into the image modulo $q$ of an integral multiple of the target's idempotent of rank $2$, and the other outside it, leaves no invertible solution. In the second, a solution anticommutes with the source's plane and with the conjugate of the target's plane; a residue class for which the two planes span a degenerate hyperplane of the quadratic space forces every solution to kill a Lagrangian plane (\cref{lem:tg-4-radical,lem:tg-4-incidence}).

\emph{The factor.} Let $\chi$ have constituent $a$, and let $v\in J_a$ be a factor of $G_i$ with $G_v\cong\Sp_4$ and $R_{a,v}$ its standard representation, of dimension~$4$. Let $q$ and the local data be as in \cref{lem:tg-integral}, $\psi_v$ the alternating form on $R_v$ that is invariant under $G_v$ and unimodular on $\Lambda_v$, and $\bar\psi_v$ its reduction on $\bar\Lambda_v$; through its action on $\bar\Lambda_v$ we identify $G_v(\F_q)$ with $\Sp(\bar\Lambda_v,\bar\psi_v)$. As for $\psi$, we write $x^{\psi_v}$ for the adjoint of an endomorphism $x$ of $R_v$, $R_{a,v}$ or $\bar\Lambda_v$ for $\psi_v$, its extension or $\bar\psi_v$.

\emph{The five-space.} Let $R$ be a vector space of dimension~$4$ over a field of characteristic not~$2$, with a nondegenerate alternating form $\psi_R$, and let $\mathcal Q(R)$ be the space of $x\in\End(R)$ with $\Tr x=0$ that are self-adjoint for $\psi_R$. A \emph{symplectic basis} of $R$ is a basis $e_1,e_2,e'_1,e'_2$ with $\psi_R(e_i,e'_j)=\delta_{ij}$ and $\psi_R(e_1,e_2)=\psi_R(e'_1,e'_2)=0$. In such a basis we write endomorphisms of $R$ as $2\times2$ matrices of $2\times2$ blocks, and we put $\mathsf w=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.

\begin{lemma}\label{lem:tg-4-five}
Let $R$ be as above.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:tg-4-matrix} In a symplectic basis, $\mathcal Q(R)$ consists of the matrices
\[
x=\begin{pmatrix}A&b\,\mathsf w\\c\,\mathsf w&A^{\mathsf T}\end{pmatrix}\qquad(\Tr A=0,\ b,c\text{ scalars}),
\]
and $x^2$ is the scalar $(x,x)=-\det A-bc$.
\item\label{it:tg-4-form} $\dim\mathcal Q(R)=5$, $(\ ,\ )$ is a nondegenerate quadratic form on $\mathcal Q(R)$ with $xy+yx=2(x,y)$, and $\Sp(R)$ acts on $\mathcal Q(R)$ by conjugation, preserving it.
\item\label{it:tg-4-isotropic} Let $\nu\in\mathcal Q(R)$ be nonzero and isotropic. Then $\Pi=\nu R$ is a Lagrangian plane, equal to $\ker\nu$, and in some symplectic basis with $\Pi$ spanned by $e_1,e_2$,
\[
\nu=\begin{pmatrix}0&\mathsf w\\0&0\end{pmatrix}.
\]
In particular $\Sp(R)$ acts transitively on the nonzero isotropic vectors of $\mathcal Q(R)$.
\item\label{it:tg-4-perp} In the basis of \labelcref{it:tg-4-isotropic}, $\nu^\perp$ consists of the $x$ of \labelcref{it:tg-4-matrix} with $c=0$, which are the $x\in\mathcal Q(R)$ with $x\Pi\subset\Pi$, and $x\mapsto x|_\Pi$ maps $\nu^\perp$ onto $\mathfrak{sl}(\Pi)$, with kernel spanned by $\nu$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:tg-4-matrix} An endomorphism $x$ is self-adjoint if and only if the form $(u,u')\mapsto\psi_R(xu,u')$ is alternating. For $x=\left(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\right)$, the matrix of this form is the product of $x^{\mathsf T}$ and the Gram matrix of $\psi_R$, whose blocks are $0,1,-1,0$; it is $\left(\begin{smallmatrix}-C^{\mathsf T}&A^{\mathsf T}\\-D^{\mathsf T}&B^{\mathsf T}\end{smallmatrix}\right)$, which is alternating if and only if $B$ and $C$ are alternating, that is, multiples of $\mathsf w$, and $D=A^{\mathsf T}$. Then $\Tr x=2\Tr A$. For $\Tr A=0$ we have $A^2=-\det A$ and $A\mathsf w+\mathsf wA^{\mathsf T}=0$, and $\mathsf w^2=-1$; this gives $x^2$.

\labelcref{it:tg-4-form} The first two assertions follow from \labelcref{it:tg-4-matrix}, as $-\det A=A_{11}^2+A_{12}A_{21}$ and the characteristic is not~$2$, and by polarization. For $g\in\Sp(R)$, $g^{\psi_R}=g^{-1}$, so $gxg^{-1}$ is self-adjoint with trace $0$, and $(gxg^{-1})^2=gx^2g^{-1}$.

\labelcref{it:tg-4-isotropic} As $\nu^2=(\nu,\nu)=0$, $\nu R\subset\ker\nu$, and as $\nu$ is self-adjoint, $\ker\nu=(\nu R)^\perp$. If $\nu R$ were a line $\langle u\rangle$, then $\nu u'=\lambda\psi_R(u,u')u$ for a scalar $\lambda$, as $\ker\nu=u^\perp$; the form $\psi_R(\nu u',u'')=\lambda\psi_R(u,u')\psi_R(u,u'')$ would be symmetric and alternating, hence $0$, and $\nu=0$. So $\nu R$ is a plane contained in its orthogonal, a Lagrangian plane $\Pi$, and $\ker\nu=\Pi^\perp=\Pi$. Let $\Pi'$ be a Lagrangian complement of $\Pi$, $e_1,e_2$ a basis of $\Pi$ and $e'_1,e'_2$ the basis of $\Pi'$ with $\psi_R(e_i,e'_j)=\delta_{ij}$. As $\nu\Pi=0$, \labelcref{it:tg-4-matrix} gives $A=0$ and $c=0$, so $\nu=\left(\begin{smallmatrix}0&b\mathsf w\\0&0\end{smallmatrix}\right)$ with $b\ne0$, and replacing $e_1,e'_1$ by $be_1,b^{-1}e'_1$ makes $b=1$. As $\Sp(R)$ acts transitively on the symplectic bases, and $g\nu g^{-1}$ has in the basis $(ge_i,ge'_i)$ the matrix of $\nu$ in $(e_i,e'_i)$, the last assertion follows.

\labelcref{it:tg-4-perp} For $x$ as in \labelcref{it:tg-4-matrix}, $(x+\nu,x+\nu)=-\det A-(b+1)c$, so $2(x,\nu)=-c$. The component in $\Pi'$ of $xe_j$ is given by the block $c\,\mathsf w$, so $c=0$ if and only if $x\Pi\subset\Pi$, and then $x|_\Pi$ has the matrix $A$.
\end{proof}

\emph{The two shapes.} By \cref{lem:tg-4-five}, the inclusion $\mathcal Q(R_{a,v})\subset\End(R_{a,v})$ makes $R_{a,v}$ a module of dimension~$4$ over the Clifford algebra of $\mathcal Q(R_{a,v})$, that is, a spin module, and conjugation maps $G_v=\Sp(R_{a,v})$ onto $\operatorname{SO}(\mathcal Q(R_{a,v}))$ with kernel $\{\pm1\}$. So $G_v=\operatorname{Spin}(\mathcal Q(R_{a,v}))$, and if $\alpha_{\chi,v}$ is not the identity, \cref{prop:tg-c-classical} leaves the following two shapes, its cases \labelcref{it:tg-c-plane} and \labelcref{it:tg-c-quaternionic}.
\begin{enumerate}
\item[\textup{(P)}] $M_{a,v}$ is spanned by idempotents $p_1,p_2,p_0$ of ranks $1,1,2$ with $p_ip_j=0$ for $i\ne j$, $p_1+p_2+p_0=1$, $p_1^{\psi_v}=p_2$ and $p_0^{\psi_v}=p_0$; and $\alpha_{\chi,v}$ exchanges $p_1$ and $p_2$ and fixes $p_0$. Thus $p_1R_{a,v}$ and $p_2R_{a,v}$ are isotropic lines paired by $\psi_v$, and $p_0R_{a,v}$ is the orthogonal of their sum.
\item[\textup{(H)}] $M_{a,v}$ is the subalgebra generated by a nondegenerate plane $\mathcal P\subset\mathcal Q(R_{a,v})$, isomorphic to $\mathrm M_2(\C)$, and $\alpha_{\chi,v}$ is $-1$ on $\mathcal P$.
\end{enumerate}
Shape \textup{(P)} is the case $m=2$ of the shape with a unitary hyperplane $\mathcal U$ and a line $\ell$. In the model $S=\Lambda^\bullet L$ of a Witt basis as in \cref{sec:toolkit}, with $L$ an eigenspace of $J$ on $\mathcal U$ and $\ell$ spanned by $f_0$, $j(J)$ acts on $\Lambda^dL$ by a nonzero multiple of $d-1$ and $f_0$ by $(-1)^d$; so $M_{a,v}$ is spanned by the projections onto $\Lambda^0L$, $\Lambda^2L$ and $\Lambda^1L$, which are $p_1$, $p_2$ and $p_0$, as the invariant form pairs $\Lambda^dL$ with $\Lambda^{2-d}L$, and reversing the degrees exchanges $p_1$ and $p_2$. Shape \textup{(H)} is the case $m=2$ of the shape with a critical real cell $\mathcal T$, of dimension $3$, and $\mathcal P=\mathcal T^\perp$. The Clifford image of $x\in\mathcal T$ is $x$ itself, which anticommutes with $\mathcal P$; $\operatorname{Spin}(\mathcal T)$ acts on $R_{a,v}$ as two copies of its standard representation, with commutant the algebra generated by $\mathcal P$; and $P_{a,v}$ fixes $\mathcal P$ pointwise, as otherwise it would act on $\mathcal P$ through all of $\operatorname{SO}(\mathcal P)$, $M_{a,v}$ would be spanned by $1$ and the product of an orthogonal basis of $\mathcal P$, and conjugation by $x$ would be the identity on it.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:tg-4-radical}
Let $R$ be as above, $\nu\in\mathcal Q(R)$ nonzero and isotropic, and $z\in\End(R)$ with $zx=-xz$ for every $x\in\nu^\perp$. Then $z$ vanishes on $\nu R$; in particular, $z$ is not invertible.
\end{lemma}

\begin{proof}
Take the basis of \cref{lem:tg-4-five}\labelcref{it:tg-4-isotropic}, and write $z=\left(\begin{smallmatrix}z_{11}&z_{12}\\z_{21}&z_{22}\end{smallmatrix}\right)$. The lower right block of $z\nu+\nu z$ is $z_{21}\mathsf w$, so $z_{21}=0$. For $A\in\mathfrak{sl}_2$, $x_A=\left(\begin{smallmatrix}A&0\\0&A^{\mathsf T}\end{smallmatrix}\right)$ lies in $\nu^\perp$, and the upper left block of $zx_A+x_Az$ is $z_{11}A+Az_{11}$. So $z_{11}$ anticommutes with every element of $\mathfrak{sl}_2$, and therefore commutes with every product of two of them. These products span $\mathrm M_2$, as $E_{12}E_{21}=E_{11}$, $E_{21}E_{12}=E_{22}$, $(E_{11}-E_{22})E_{12}=E_{12}$ and $E_{21}(E_{11}-E_{22})=E_{21}$; so $z_{11}$ is a scalar, and anticommuting with $E_{11}-E_{22}$, it is $0$. So $z$ vanishes on $\Pi=\nu R$.
\end{proof}

The following is \cite[Lemma~5.1]{OpenAIQuat}, the degenerate case of \cite[Lemma~4.1]{OpenAIA2}; we include a proof, which follows the latter with its last two moves made over $\F_q$.

\begin{lemma}\label{lem:tg-4-incidence}
Let $R$ be as above over $\F_q$, with $q$ odd, $\mathcal P_1\subset\mathcal Q(R)$ a nondegenerate plane and $\mathcal P_2\subset\mathcal Q(R)$ any plane. Then there are $h\in\Sp(R)$ and a nonzero isotropic $\nu\in\mathcal Q(R)$ with $\mathcal P_1+h\mathcal P_2h^{-1}=\nu^\perp$.
\end{lemma}

\begin{proof}
\emph{(1) A nondegenerate quadratic space of dimension $3$ over $\F_q$ has a nonzero isotropic vector.} Diagonalize the form as $a_1\lambda_1^2+a_2\lambda_2^2+a_3\lambda_3^2$. The sets $\{a_1\lambda^2:\lambda\in\F_q\}$ and $\{-a_3-a_2\lambda^2:\lambda\in\F_q\}$ have $(q+1)/2$ elements each, so they meet, which gives an isotropic vector with $\lambda_3=1$.

\emph{(2) For a nonzero $A\in\mathfrak{sl}_2(\F_q)$, the conjugates $dAd^{-1}$, $d\in\SL_2(\F_q)$, span $\mathfrak{sl}_2(\F_q)$.} Let $\Sigma$ be their span. For $n_\pm=\left(\begin{smallmatrix}1&\pm1\\0&1\end{smallmatrix}\right)$,
\[
n_\pm An_\pm^{-1}=A\pm\big(A_{21}(E_{11}-E_{22})-2A_{11}E_{12}\big)-A_{21}E_{12},
\]
so, $q$ being odd, $\Sigma$ contains $A_{21}E_{12}$ and $A_{21}(E_{11}-E_{22})-2A_{11}E_{12}$, hence $E_{12}$, unless $A_{21}=A_{11}=0$, in which case $A$ is a nonzero multiple of $E_{12}$. For $n'_\pm=\left(\begin{smallmatrix}1&0\\\pm1&1\end{smallmatrix}\right)$, $n'_\pm E_{12}n'^{-1}_\pm=E_{12}\mp(E_{11}-E_{22})-E_{21}$, so $\Sigma$ contains $E_{11}-E_{22}$ and $E_{21}$.

By \cref{lem:tg-4-five}\labelcref{it:tg-4-form}, $\mathcal P_1^\perp$ is a nondegenerate space of dimension $3$; by (1) it contains a nonzero isotropic vector $\nu$, and $\nu\notin\mathcal P_1$, as $\mathcal P_1\cap\mathcal P_1^\perp=0$. So $\mathcal P_1\subset\nu^\perp$ and $\mathcal P_1\cap\F_q\nu=0$. The space $\mathcal P_2^\perp$, of dimension $3$, also contains a nonzero isotropic vector: by (1) if it is nondegenerate, and otherwise any nonzero vector of its radical. By \cref{lem:tg-4-five}\labelcref{it:tg-4-isotropic} some conjugation by $\Sp(R)$ maps this vector to $\nu$, and we replace $\mathcal P_2$ by its image, so that $\mathcal P_2\subset\nu^\perp$ too. Below we replace $\mathcal P_2$ twice more by a conjugate under an element of $\Sp(R)$ fixing $\nu$; $h$ is the product of the three elements used.

Take the basis of \cref{lem:tg-4-five}\labelcref{it:tg-4-isotropic}, and for a subspace $\mathcal P\subset\nu^\perp$ write $\mathcal P|_\Pi$ for its image in $\mathfrak{sl}(\Pi)=\mathfrak{sl}_2(\F_q)$. For $d\in\SL_2(\F_q)$ and a symmetric $s\in\mathrm M_2(\F_q)$, the elements
\[
m_d=\begin{pmatrix}d&0\\0&(d^{\mathsf T})^{-1}\end{pmatrix},\qquad u_s=\begin{pmatrix}1&s\\0&1\end{pmatrix}
\]
of $\Sp(R)$ fix $\nu$, as $d\mathsf wd^{\mathsf T}=\mathsf w$. For $x\in\nu^\perp$ with blocks $A$, $b\,\mathsf w$, $0$, $A^{\mathsf T}$, $m_dxm_d^{-1}$ has the blocks $dAd^{-1}$, $b\,\mathsf w$, $0$, $(dAd^{-1})^{\mathsf T}$, and
\[
u_sxu_s^{-1}=x+\begin{pmatrix}0&sA^{\mathsf T}-As\\0&0\end{pmatrix}=x+(s_{11}A_{21}-2s_{12}A_{11}-s_{22}A_{12})\,\nu.
\]
So $(m_dxm_d^{-1})|_\Pi=d(x|_\Pi)d^{-1}$ and $(u_sxu_s^{-1})|_\Pi=x|_\Pi$.

As $\mathcal P_1\cap\F_q\nu=0$, restriction to $\Pi$ is injective on $\mathcal P_1$, and $\mathcal P_1|_\Pi$ is a plane. As $\dim\mathcal P_2=2$, there is $x_2\in\mathcal P_2$ with $x_2|_\Pi\ne0$, and by (2) there is $d$ with $d(x_2|_\Pi)d^{-1}\notin\mathcal P_1|_\Pi$. Replacing $\mathcal P_2$ by $m_d\mathcal P_2m_d^{-1}$, we get $\mathcal P_2|_\Pi\not\subset\mathcal P_1|_\Pi$.

Suppose that $\mathcal P_1\cap\mathcal P_2$ contains some $x\ne0$. Then $A_0=x|_\Pi$ is nonzero and lies in $\mathcal P_1|_\Pi\cap\mathcal P_2|_\Pi$. So $\nu\notin\mathcal P_2$, as otherwise $\mathcal P_2|_\Pi$ would be a line not contained in $\mathcal P_1|_\Pi$; thus restriction to $\Pi$ is injective on $\mathcal P_2$, $\mathcal P_2|_\Pi$ is a plane other than $\mathcal P_1|_\Pi$, and the two meet in the line $\F_qA_0$. So $x$ is the only element of $\mathcal P_1$, and the only element of $\mathcal P_2$, with restriction $A_0$. As $A_0\ne0$ and $q$ is odd, there is a symmetric $s$ with $\lambda=s_{11}(A_0)_{21}-2s_{12}(A_0)_{11}-s_{22}(A_0)_{12}\ne0$. Then $\mathcal P'_2=u_s\mathcal P_2u_s^{-1}$ has $\mathcal P'_2|_\Pi=\mathcal P_2|_\Pi$, restriction to $\Pi$ is injective on it, and its only element with restriction $A_0$ is $x+\lambda\nu\ne x$. An element of $\mathcal P_1\cap\mathcal P'_2$ has its restriction in $\F_qA_0$, so it is $0$. We replace $\mathcal P_2$ by $\mathcal P'_2$.

Now $\mathcal P_1\cap\mathcal P_2=0$, and $\mathcal P_1+\mathcal P_2\subset\nu^\perp$ has dimension $4$, as $\nu^\perp$ has; so they are equal.
\end{proof}

\begin{proposition}\label{prop:tg-4-finite}
Let $\chi$ have constituent $a$, and let $v\in J_a$ be a factor of $G_i$ with $G_v\cong\Sp_4$ and $R_{a,v}$ its standard representation, and let $q$ and the local data be as in \cref{lem:tg-integral}, with $\alpha_{\chi,v}(\mathsf R_{0,v})\subset\mathsf R_{0,v}$. Suppose that $(M_{a,v},\alpha_{\chi,v})$ has shape \textup{(P)}, or that it has shape \textup{(H)} and $q$ is odd. Then for every target datum $(\mathsf N_{\delta,v},\mathsf R_{\delta,v},\alpha_{\delta,v})$ as there, of any form and any order, there is $\bar{\mathsf g}_v\in G_v(\F_q)$ such that no invertible $z\in\End(\bar\Lambda_v)$ satisfies
\[
z\bar a=\overline{\alpha_{\chi,v}(a)}\,z\quad(a\in\mathsf R_{0,v}),\qquad z\,\bar{\mathsf g}_v\bar b\,\bar{\mathsf g}_v^{-1}=\bar{\mathsf g}_v\,\overline{\alpha_{\delta,v}(b)}\,\bar{\mathsf g}_v^{-1}z\quad(b\in\mathsf R_{\delta,v}).
\]
\end{proposition}

\begin{proof}
Suppose first that the shape is \textup{(P)}. By \cref{lem:tg-integral}, $\mathsf N_{0,v}$ is a split form of $M_{a,v}\cong\C^3$, so its three primitive idempotents lie in it, and over $\overline{\Q}_q$ they are $p_1,p_2,p_0$. So $\mathsf N_{0,v}=\Q_qp_1\oplus\Q_qp_2\oplus\Q_qp_0$, and $\mathsf R_{0,v}$, a maximal order of it, is $\Z_qp_1\oplus\Z_qp_2\oplus\Z_qp_0$. Thus $\Lambda_v=p_1\Lambda_v\oplus p_2\Lambda_v\oplus p_0\Lambda_v$, of ranks $1,1,2$. As $\psi_v(p_iu,p_ju')=\psi_v(u,p_i^{\psi_v}p_ju')$ vanishes unless $\{i,j\}=\{1,2\}$ or $i=j=0$, and $\psi_v$ is unimodular on $\Lambda_v$, $\psi_v$ pairs $p_1\Lambda_v$ and $p_2\Lambda_v$ perfectly. Fix nonzero $u_1\in\bar p_1\bar\Lambda_v$ and $u_2\in\bar p_2\bar\Lambda_v$; then $\bar\psi_v(u_1,u_2)\ne0$.

Over $\overline{\Q}_q$, $\mathsf N_{\delta,v}$ becomes $g_vM_{a,v}g_v^{-1}$, with primitive idempotents $g_vp_ig_v^{-1}$, and
\[
\alpha_{\delta,v}=\operatorname{Ad}(g_v)\circ\alpha_{\chi,v}\circ\operatorname{Ad}(g_v)^{-1}
\]
fixes $g_vp_0g_v^{-1}$, the only one of rank $2$. Let $b_0$ be as in \cref{lem:tg-rank-idem} for $d=2$. Then $b_0\in\mathsf R_{\delta,v}$, $\alpha_{\delta,v}(b_0)=b_0$, and $\mathcal Y=\bar b_0\bar\Lambda_v$ has dimension $1$ or $2$, as $\bar b_0\ne0$ and $b_0$ has rank $2$.

Let $u\in\mathcal Y$ be nonzero, and $h_1\in\Sp(\bar\Lambda_v)$ with $h_1u=u_1$, which exists as $\Sp(\bar\Lambda_v)$ acts transitively on the nonzero vectors. The vectors $u'$ with $\bar\psi_v(u_1,u')=\bar\psi_v(u_1,u_2)$ form an affine hyperplane not through $0$, which spans $\bar\Lambda_v$; so one of them, $u'$, is not in $h_1\mathcal Y$. The planes spanned by $u_1,u'$ and by $u_1,u_2$ are nondegenerate, and the linear map between them with $u_1\mapsto u_1$ and $u'\mapsto u_2$ preserves $\bar\psi_v$; extended by an isometry between their orthogonals, it gives $h_2\in\Sp(\bar\Lambda_v)$. Let $\bar{\mathsf g}_v=h_2h_1$. Then $u_1\in\bar{\mathsf g}_v\mathcal Y$ and $u_2\notin\bar{\mathsf g}_v\mathcal Y$.

Let $z\in\End(\bar\Lambda_v)$ satisfy the two conditions. For $a=p_1$, with $\alpha_{\chi,v}(p_1)=p_2$, the first gives $z\bar p_1=\bar p_2z$, so $zu_1\in\bar p_2\bar\Lambda_v=\F_qu_2$. For $b=b_0$ the second says that $z$ commutes with $\bar{\mathsf g}_v\bar b_0\bar{\mathsf g}_v^{-1}$, so $z$ preserves its image $\bar{\mathsf g}_v\mathcal Y$, and $zu_1\in\bar{\mathsf g}_v\mathcal Y$. As $\F_qu_2\cap\bar{\mathsf g}_v\mathcal Y=0$, $zu_1=0$, and $z$ is not invertible.

Suppose now that the shape is \textup{(H)} and $q$ is odd, and write $\alpha=\alpha_{\chi,v}$. As $\mathsf N_{0,v}=\Q_q\mathsf R_{0,v}$ and $\alpha(\mathsf R_{0,v})\subset\mathsf R_{0,v}$, $\alpha$ maps $\mathsf N_{0,v}$ into itself; and $\alpha^2$ is the identity, as $M_{a,v}$ is generated by $\mathcal P$. So $\mathsf R_{0,v}=\alpha^2(\mathsf R_{0,v})\subset\alpha(\mathsf R_{0,v})$, and $\alpha(\mathsf R_{0,v})=\mathsf R_{0,v}$. Let $\bar{\mathsf R}_{0,v}$ be the image of $\mathsf R_{0,v}$ in $\End(\bar\Lambda_v)$. As $\mathsf R_{0,v}=\mathsf N_{0,v}\cap\End(\Lambda_v)$ is saturated in $\End(\Lambda_v)$, $\bar{\mathsf R}_{0,v}\cong\mathsf R_{0,v}/q\mathsf R_{0,v}$, which is isomorphic to $\mathrm M_2(\F_q)$, as $\mathsf R_{0,v}$ is a maximal order of $\mathsf N_{0,v}\cong\mathrm M_2(\Q_q)$ (\cref{lem:tg-integral}); and $\alpha$ induces an automorphism $\bar\alpha$ of $\bar{\mathsf R}_{0,v}$ with $\bar\alpha^2=1$. Let $\mathsf L_0$ be the set of $a\in\mathsf R_{0,v}$ with $\alpha(a)=-a$. As $q$ is odd, $a=\frac12(a+\alpha(a))+\frac12(a-\alpha(a))$ shows that $\mathsf L_0$ is a direct summand of $\mathsf R_{0,v}$, and that its image $\bar{\mathsf L}_0$ is the $(-1)$-eigenspace of $\bar\alpha$. Over $\overline{\Q}_q$ the $(-1)$-eigenspace of $\alpha$ on $\mathsf N_{0,v}$ becomes $\mathcal P$; so $\mathsf L_0$ has rank $2$ and consists of self-adjoint elements of trace $0$, and as $\psi_v$ is unimodular on $\Lambda_v$, $\bar{\mathsf L}_0$ is a plane in $\mathcal Q(\bar\Lambda_v)$.

\emph{(1) $\bar{\mathsf L}_0$ is nondegenerate.} By the Skolem--Noether theorem, $\bar\alpha=\operatorname{Ad}(j_0)$ with $j_0\in\bar{\mathsf R}_{0,v}^\times$. As $\bar\alpha^2=1$, $j_0^2$ is central, a nonzero scalar $c_0$; as $\bar\alpha\ne1$, its $(-1)$-eigenspace being a plane, $j_0$ is not a scalar, so its characteristic polynomial is $X^2-c_0$, and it has trace $0$ in $\bar{\mathsf R}_{0,v}\cong\mathrm M_2(\F_q)$. An element $x$ of $\bar{\mathsf L}_0$ satisfies $x=-j_0xj_0^{-1}$, so it also has trace $0$ there. On the trace-zero elements of $\mathrm M_2(\F_q)$, $x^2$ is the scalar $-\det x$, a nondegenerate quadratic form, whose polar form $\langle\ ,\ \rangle$ satisfies $xy+yx=2\langle x,y\rangle$; so $\bar{\mathsf L}_0$ is contained in the orthogonal of $j_0$ in this space, and equal to it, both having dimension $2$; as $\langle j_0,j_0\rangle=c_0\ne0$, it is nondegenerate. As $x^2=(x,x)$ in $\End(\bar\Lambda_v)$ for $x\in\mathcal Q(\bar\Lambda_v)$, and the unit of $\bar{\mathsf R}_{0,v}$ is the identity of $\bar\Lambda_v$, $(\ ,\ )$ and $\langle\ ,\ \rangle$ agree on $\bar{\mathsf L}_0$.

\emph{(2) The image $\bar{\mathsf L}_\delta$ in $\End(\bar\Lambda_v)$ of the set $\mathsf L_\delta$ of $b\in\mathsf R_{\delta,v}$ with $\alpha_{\delta,v}(b)=-b$ is a plane in $\mathcal Q(\bar\Lambda_v)$.} The map $\alpha_{\delta,v}=\operatorname{Ad}(g_v)\circ\alpha\circ\operatorname{Ad}(g_v)^{-1}$ preserves $\mathsf N_{\delta,v}$, and over $\overline{\Q}_q$ its $(-1)$-eigenspace there becomes $g_v\mathcal Pg_v^{-1}$, a plane in $\mathcal Q(R_{a,v})$, as $g_v\in\Sp(R_{a,v})$. So $\mathsf L_\delta$ is the intersection of a plane in $\mathcal Q(R_v)$ with $\End(\Lambda_v)$, a saturated submodule of $\End(\Lambda_v)$ of rank $2$, and its image is a plane in $\mathcal Q(\bar\Lambda_v)$.

By (1) and \cref{lem:tg-4-incidence}, applied to $\mathcal P_1=\bar{\mathsf L}_0$ and $\mathcal P_2=\bar{\mathsf L}_\delta$, there are $\bar{\mathsf g}_v\in\Sp(\bar\Lambda_v)$ and a nonzero isotropic $\nu\in\mathcal Q(\bar\Lambda_v)$ with $\bar{\mathsf L}_0+\bar{\mathsf g}_v\bar{\mathsf L}_\delta\bar{\mathsf g}_v^{-1}=\nu^\perp$. Let $z\in\End(\bar\Lambda_v)$ satisfy the two conditions. For $a\in\mathsf L_0$ the first gives $z\bar a=-\bar az$, and for $b\in\mathsf L_\delta$ the second gives $z\,\bar{\mathsf g}_v\bar b\,\bar{\mathsf g}_v^{-1}=-\bar{\mathsf g}_v\bar b\,\bar{\mathsf g}_v^{-1}z$. So $z$ anticommutes with every element of $\nu^\perp$, and by \cref{lem:tg-4-radical} it is not invertible.
\end{proof}

\subsection{Odd spin modules with a unitary hyperplane}\label{sec:tg-unitary}

The finite statement of \cref{sec:tg-reduction} holds at a factor of the shape \textup{(U)} of \cref{prop:tg-s-shapes}, an odd spin module with a unitary hyperplane (\cref{prop:tg-u-finite}). The algebra $M_{a,v}$ is then commutative, spanned by the projections onto the exterior degrees of the spin module, and the twist reverses the degrees. At an admissible prime the source's algebra $\mathsf N_{0,v}$ is split, and its two projections of rank one, onto the lowest and the highest degree, are exchanged by the twist. For the target, the sum of its two idempotents of rank one is rational and fixed by the twist, whatever the form and the order; a residue class of the spin group that puts the highest degree of the source into the kernel of this sum modulo $q$, and the lowest degree outside it, leaves no invertible solution. The class is found with unipotent elements of the spin group (\cref{lem:tg-u-lines}).

\emph{The factor.} Let $\chi$ have constituent $a$, and let $v\in J_a$ be a factor with $G_v=\operatorname{Spin}(\mathcal Q)$, $\dim\mathcal Q=2m+1$, $m\ge3$, and $R_{a,v}=S$, at which $(M_{a,v},\alpha_{\chi,v})$ has the shape \textup{(U)}, with a unitary hyperplane (\cref{prop:tg-s-shapes}\labelcref{it:tg-s-U}). We use the notation of \labelcref{it:tg-s-U}: $\mathcal Q=\mathcal U\perp\ell$ with $\mathcal U=X\oplus X'$, the element $J$, the Witt basis with $X$ spanned by $f_1,\dots,f_m$, $X'$ by $f_{-1},\dots,f_{-m}$ and $\ell$ by $f_0$, so that $S=\Lambda^\bullet X$, and the projections $p_k$ onto $\Lambda^kX$, $0\le k\le m$, of rank $\binom mk$. So
\[
M_{a,v}=\bigoplus_{k=0}^m\C p_k,\qquad j(J)=\sum_k(k-\tfrac m2)p_k,\qquad\alpha_{\chi,v}(p_k)=p_{m-k}.
\]

\emph{The factor at $q$.} Let $q$ and the local data be as in \cref{lem:tg-integral}, with $q$ odd, and $v$ a factor of $G_i$. We use from \cref{lem:tg-integral}: a quadratic space $\mathcal Q_{\Q_q}$ over $\Q_q$ with a unimodular $\Z_q$-lattice $\mathcal Q_{\Z_q}$, such that $\End(R_v)=\mathrm{Cl}^0(\mathcal Q_{\Q_q})$ and $\End(\Lambda_v)=\mathrm{Cl}^0(\mathcal Q_{\Z_q})$, which become $\End(S)=\mathrm{Cl}^0(\mathcal Q)$ over $\overline{\Q}_q$, compatibly with $j$; that $\mathsf N_{0,v}$ is a $\Q_q$-form of $M_{a,v}$ and $\mathsf R_{0,v}$ a maximal order of it, and that $\mathsf N_{\delta,v}$ is a $\Q_q$-form of $g_vM_{a,v}g_v^{-1}$, on which $\alpha_{\delta,v}$ becomes $\operatorname{Ad}(g_v)\circ\alpha_{\chi,v}\circ\operatorname{Ad}(g_v)^{-1}$; and that, with $\bar{\mathcal Q}=\mathcal Q_{\Z_q}/q\mathcal Q_{\Z_q}$, so that $\End(\bar\Lambda_v)=\mathrm{Cl}^0(\bar{\mathcal Q})$, the elements of $G_v(\F_q)$ act on $\bar\Lambda_v$ as the elements of
\[
\operatorname{Spin}(\bar{\mathcal Q})(\F_q)=\{x\in\mathrm{Cl}^0(\bar{\mathcal Q})^\times:x\bar{\mathcal Q}x^{-1}=\bar{\mathcal Q},\ xx^\intercal=1\},
\]
all of which occur, where $x\mapsto x^\intercal$ is the anti-automorphism of $\mathrm{Cl}(\bar{\mathcal Q})$ that is the identity on $\bar{\mathcal Q}$.

By \cref{lem:tg-integral}\labelcref{it:tg-int-centre}, $\mathsf N_{0,v}$ is a product of matrix algebras over $\Q_q$ that becomes $M_{a,v}$ over $\overline{\Q}_q$, so it is $\bigoplus_k\Q_qp_k$, its maximal order $\mathsf R_{0,v}$ is $\bigoplus_k\Z_qp_k$, and $\alpha_{\chi,v}$ preserves it.

\begin{lemma}\label{lem:tg-u-model}
There are a basis $u_1,\dots,u_m,u'_1,\dots,u'_m,u_0$ of $\mathcal Q_{\Z_q}$ with
\[
(u_i,u_j)=(u'_i,u'_j)=(u_i,u_0)=(u'_i,u_0)=0,\qquad(u_i,u'_j)=\delta_{ij},
\]
and $c_0=(u_0,u_0)\in\Z_q^\times$, and an isomorphism of $\Lambda_v$ with the exterior algebra $\Lambda^\bullet X_{\Z_q}$ of $X_{\Z_q}=\bigoplus_i\Z_qu_i$, under which $p_k$ is the projection onto $\Lambda^kX_{\Z_q}$ along the other degrees, $0\le k\le m$, and, for $u\in X_{\Z_q}$ and $u'\in X'_{\Z_q}=\bigoplus_i\Z_qu'_i$, $uu_0$ acts by $u\wedge$ and $u'u_0$ by $-2c_0\partial_{u'}$. Here $\partial_{u'}$ is the contraction, the map of degree $-1$ with $\partial_{u'}u=(u',u)$ for $u\in X_{\Z_q}$ and $\partial_{u'}(x\wedge y)=\partial_{u'}x\wedge y+(-1)^kx\wedge\partial_{u'}y$ for $x\in\Lambda^kX_{\Z_q}$.
\end{lemma}

\begin{proof}
The element $\sum_k(k-\frac m2)p_k$ of $\mathsf N_{0,v}$ becomes $j(J)$ over $\overline{\Q}_q$, so it lies in $j(\mathfrak{so}(\mathcal Q_{\Q_q}))$, a $\Q_q$-form of $j(\mathfrak{so}(\mathcal Q))$; we write it $j(J)$, with $J\in\mathfrak{so}(\mathcal Q_{\Q_q})$, which acts on $\mathcal Q_{\Q_q}$ with the eigenvalues $1$, $-1$ and $0$, of multiplicities $m$, $m$ and $1$.

As $q$ is odd and $\mathcal Q_{\Z_q}$ is unimodular, $\mathcal Q_{\Z_q}$ has an orthogonal basis $(e_i)$ with $(e_i,e_i)\in\Z_q^\times$: some vector has a unit norm, as $2(x,y)=(x+y,x+y)-(x,x)-(y,y)$, and its orthogonal complement is again unimodular. The Lie algebra $\mathfrak{so}(\mathcal Q_{\Z_q})$ of skew endomorphisms of $\mathcal Q_{\Z_q}$ consists of the $\Z_q$-combinations of the $e_i\wedge e_{i'}$, $i<i'$, and $j(e_i\wedge e_{i'})=\frac12e_ie_{i'}$; as the products $e_A$, $|A|$ even, form a basis of $\mathrm{Cl}^0(\mathcal Q_{\Z_q})$, $j(\mathfrak{so}(\mathcal Q_{\Q_q}))\cap\mathrm{Cl}^0(\mathcal Q_{\Z_q})=j(\mathfrak{so}(\mathcal Q_{\Z_q}))$. As $j(J)\in\mathsf R_{0,v}\subset\mathrm{Cl}^0(\mathcal Q_{\Z_q})$, $J$ preserves $\mathcal Q_{\Z_q}$, and so do the projections $\frac12(J^2+J)$, $\frac12(J^2-J)$ and $1-J^2$ onto its eigenspaces. So $\mathcal Q_{\Z_q}=X_{\Z_q}\oplus X'_{\Z_q}\oplus\ell_{\Z_q}$, the summands being the intersections with the eigenspaces for $1$, $-1$ and $0$; as $J$ is skew, $X_{\Z_q}$ and $X'_{\Z_q}$ are totally isotropic and orthogonal to $\ell_{\Z_q}$. As $\mathcal Q_{\Z_q}$ is unimodular, $(\ ,\ )$ pairs $X_{\Z_q}$ and $X'_{\Z_q}$ perfectly, and $\ell_{\Z_q}=\Z_qu_0$ with $(u_0,u_0)\in\Z_q^\times$. Take a basis $(u_i)$ of $X_{\Z_q}$ and the dual basis $(u'_i)$ of $X'_{\Z_q}$.

Let $W=X_{\Z_q}\oplus X'_{\Z_q}$. As $(wu_0)^2=-c_0(w,w)$ for $w\in W$, $w\mapsto wu_0$ extends to a homomorphism from the Clifford algebra of $W$ with the form $-c_0(\ ,\ )$ to $\mathrm{Cl}^0(\mathcal Q_{\Z_q})$. It is onto, as $\mathrm{Cl}^0(\mathcal Q_{\Z_q})$ is generated by the products of two vectors, $u_0^2=c_0$, and $w_1w_2=-c_0^{-1}(w_1u_0)(w_2u_0)$ for $w_1,w_2\in W$; as both algebras are free of rank $2^{2m}$ over $\Z_q$, it is an isomorphism. The map $W\to\End(\Lambda^\bullet X_{\Z_q})$, $u+u'\mapsto u\wedge-2c_0\partial_{u'}$, satisfies $(u\wedge-2c_0\partial_{u'})^2=-2c_0(u',u)=-c_0(u+u',u+u')$, so it also extends to the Clifford algebra of $(W,-c_0(\ ,\ ))$. Modulo $q$ this extension is onto: $\Lambda^\bullet\bar X$, $\bar X=X_{\Z_q}/qX_{\Z_q}$, is a simple module over its image, as some product of contractions takes any given nonzero vector to a nonzero multiple of $1$ and the $u\wedge$ take $1$ to everything, and an endomorphism commuting with the image preserves the line of $1$, the common kernel of the contractions, and is therefore a scalar; so the image is everything, by the density theorem. As both algebras have dimension $2^{2m}$, the extension is an isomorphism modulo $q$, hence over $\Z_q$. So $\mathrm{Cl}^0(\mathcal Q_{\Z_q})\cong\End(\Lambda^\bullet X_{\Z_q})$, with $uu_0\mapsto u\wedge$ and $u'u_0\mapsto-2c_0\partial_{u'}$; and as $\Lambda_v$ is free of rank $2^m$ over $\Z_q$, Morita equivalence gives an isomorphism $\Lambda_v\cong\Lambda^\bullet X_{\Z_q}$ compatible with the actions of $\mathrm{Cl}^0(\mathcal Q_{\Z_q})$.

Finally, $J=\sum_iu_i\wedge u'_i$, as both sides act by $1$ on the $u_i$, by $-1$ on the $u'_i$ and by $0$ on $u_0$; and $j(u_i\wedge u'_i)=\frac14(u_iu'_i-u'_iu_i)=\frac12u_iu'_i-\frac12$, where $u_iu'_i=-c_0^{-1}(u_iu_0)(u'_iu_0)$ acts by $2u_i\wedge\partial_{u'_i}$. So $j(J)$ acts by $\sum_iu_i\wedge\partial_{u'_i}-\frac m2$, which is $k-\frac m2$ on $\Lambda^kX_{\Z_q}$, and $p_k$, the idempotent of $\mathsf N_{0,v}$ with $j(J)p_k=(k-\frac m2)p_k$, is the projection onto $\Lambda^kX_{\Z_q}$.
\end{proof}

\begin{lemma}\label{lem:tg-u-lines}
Identify $\bar\Lambda_v$ with $\Lambda^\bullet\bar X$, $\bar X=X_{\Z_q}/qX_{\Z_q}$, by \cref{lem:tg-u-model}, and let $\mathcal Y\subset\bar\Lambda_v$ be a subspace of codimension $1$ or $2$. There is $h\in\operatorname{Spin}(\bar{\mathcal Q})(\F_q)$ with $\Lambda^m\bar X\subset h\mathcal Y$ and $\Lambda^0\bar X\not\subset h\mathcal Y$.
\end{lemma}

\begin{proof}
We write $u_i$, $u'_i$, $u_0$ and $c_0$ also for their reductions, and $u_A=u_{a_1}\wedge\dots\wedge u_{a_r}$ for $A=\{a_1<\dots<a_r\}\subset\{1,\dots,m\}$, so that $u_\emptyset=1$. For $w,w'\in\bar{\mathcal Q}$ with $(w,w)=(w,w')=0$, we have $w'w=-ww'$ and $(ww')^2=-(w,w)(w',w')=0$; so $1+ww'$ is invertible, with inverse $1-ww'=(1+ww')^\intercal$, and conjugation by it maps $x\in\bar{\mathcal Q}$ to
\[
x+2(w',x)w-2(w,x)w'-2(w,x)(w',w')w\in\bar{\mathcal Q}.
\]
So $1+ww'\in\operatorname{Spin}(\bar{\mathcal Q})(\F_q)$. By \cref{lem:tg-u-model}, for $s\in\F_q$, $1+su_iu_0$ acts by $1+su_i\wedge$, $1+su'_iu_0$ by $1-2c_0s\partial_{u'_i}$, and $1+su'_1u'_2$, as $u'_1u'_2=-c_0^{-1}(u'_1u_0)(u'_2u_0)$, by $1-4c_0s\partial_{u'_1}\partial_{u'_2}$.

(1) \emph{The elements $h_b=(1+b_1u_1u_0)\cdots(1+b_mu_mu_0)$, $b\in\F_q^m$, fix $\Lambda^m\bar X$, and the vectors $h_b\cdot1$ span $\bar\Lambda_v$.} The first holds as each $u_i\wedge$ kills $\Lambda^m\bar X$. Next, $h_b\cdot1=\sum_Ab^Au_A$, with $b^A=\prod_{i\in A}b_i$. For a linear form $\lambda$ on $\bar\Lambda_v$ vanishing on these vectors, $\sum_A\lambda(u_A)b^A$ is a polynomial of degree at most $1$ in each variable that vanishes on $\F_q^m$, hence $0$, by induction on $m$; so $\lambda=0$.

(2) \emph{Let $\mathcal V$ be the span of the $u_A$ with $A\supset\{3,\dots,m\}$. Every line in $\mathcal V$ is $h\Lambda^m\bar X$ for some $h\in\operatorname{Spin}(\bar{\mathcal Q})(\F_q)$.} We have $\mathcal V=\Lambda^\bullet(\F_qu_1\oplus\F_qu_2)\wedge u_{\{3,\dots,m\}}$, of dimension $4$, and as $\partial_{u'_1}$ and $\partial_{u'_2}$ kill $u_{\{3,\dots,m\}}$, they act on $\mathcal V$ through the first factor, as $u_1\wedge$ and $u_2\wedge$ do. For $s_1,s_2,s_3\in\F_q$, the element $(1+s_3u'_1u'_2)(1+s_1u'_1u_0)(1+s_2u'_2u_0)$ maps $u_{\{1,\dots,m\}}=u_1\wedge u_2\wedge u_{\{3,\dots,m\}}$ to
\[
\bigl(u_1\wedge u_2+2c_0s_2u_1-2c_0s_1u_2+4c_0(s_3-c_0s_1s_2)\bigr)\wedge u_{\{3,\dots,m\}}.
\]
As $2c_0$ is a unit, every vector of $\mathcal V$ whose component in $\Lambda^m\bar X$ is $u_{\{1,\dots,m\}}$ is of this form; this proves (2) for the lines not contained in $\bigoplus_{k<m}\Lambda^k\bar X$. Let $y=(a_0+a_1u_1+a_2u_2)\wedge u_{\{3,\dots,m\}}$ be nonzero. It is moved, by $1+u_2u_0$ if $a_1\ne0$, by $1+u_1u_0$ if $a_1=0\ne a_2$, and by $(1+u_1u_0)(1+u_2u_0)$ if $a_1=a_2=0$, to a vector of $\mathcal V$ whose component in $\Lambda^m\bar X$ is $-a_1u_{\{1,\dots,m\}}$, $a_2u_{\{1,\dots,m\}}$, respectively $a_0u_{\{1,\dots,m\}}$, which is not $0$.

(3) As $\dim\mathcal V=4$ and $\mathcal Y$ has codimension at most $2$, $\mathcal Y\cap\mathcal V$ contains a line, which by (2) is $h_1\Lambda^m\bar X$ for some $h_1$; so $\Lambda^m\bar X\subset h_1^{-1}\mathcal Y$. As $h_1^{-1}\mathcal Y\ne\bar\Lambda_v$, by (1) some $h_b$ has $h_b\cdot1\notin h_1^{-1}\mathcal Y$. Then $h=h_b^{-1}h_1^{-1}$ has $\Lambda^m\bar X=h_b^{-1}\Lambda^m\bar X\subset h\mathcal Y$ and $1\notin h\mathcal Y$.
\end{proof}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:tg-u-finite}
Let $\chi$ have constituent $a$, and let $v\in J_a$ be a factor of $G_i$ at which $(M_{a,v},\alpha_{\chi,v})$ has the shape \textup{(U)} of \cref{prop:tg-s-shapes}, with $m\ge3$. Let $q$ and the local data be as in \cref{lem:tg-integral}, with $q$ odd. Then for every target datum $(\mathsf N_{\delta,v},\mathsf R_{\delta,v},\alpha_{\delta,v})$ as there, there is $\bar{\mathsf g}_v\in G_v(\F_q)$ such that no invertible $z\in\End(\bar\Lambda_v)$ satisfies
\[
z\bar a=\overline{\alpha_{\chi,v}(a)}\,z\quad(a\in\mathsf R_{0,v}),\qquad z\,\bar{\mathsf g}_v\bar b\,\bar{\mathsf g}_v^{-1}=\bar{\mathsf g}_v\,\overline{\alpha_{\delta,v}(b)}\,\bar{\mathsf g}_v^{-1}z\quad(b\in\mathsf R_{\delta,v}).
\]
\end{proposition}

\begin{proof}
Over $\overline{\Q}_q$, $\mathsf N_{\delta,v}$ becomes $g_vM_{a,v}g_v^{-1}$, whose primitive idempotents are the $p^\delta_k=g_vp_kg_v^{-1}$, of rank $\binom mk$, with $\alpha_{\delta,v}(p^\delta_k)=p^\delta_{m-k}$. As $m\ge2$, $p^\delta_0$ and $p^\delta_m$ are the only ones of rank $1$, so $p^\delta=p^\delta_0+p^\delta_m$ is fixed by $\alpha_{\delta,v}$. Let $b_0$ be as in \cref{lem:tg-rank-idem} for $d=1$. Then $b_0\in\mathsf R_{\delta,v}$, $\alpha_{\delta,v}(b_0)=b_0$, and $\bar b_0$ is nonzero, of rank at most $2$; so $\mathcal Y=\ker\bar b_0$ has codimension $1$ or $2$ in $\bar\Lambda_v$. Let $h$ be as in \cref{lem:tg-u-lines} for this $\mathcal Y$, and let $\bar{\mathsf g}_v\in G_v(\F_q)$ act on $\bar\Lambda_v$ as $h$.

Let $z\in\End(\bar\Lambda_v)$ satisfy the two conditions. For $a=p_m$, which lies in $\mathsf R_{0,v}$, with $\alpha_{\chi,v}(p_m)=p_0$, the first gives $z\bar p_m=\bar p_0z$; so $z$ maps $\bar p_m\bar\Lambda_v=\Lambda^m\bar X$ into $\bar p_0\bar\Lambda_v=\Lambda^0\bar X$ (\cref{lem:tg-u-model}). For $b=b_0$ the second says that $z$ commutes with $\bar{\mathsf g}_v\bar b_0\bar{\mathsf g}_v^{-1}$, so $z$ preserves its kernel $h\mathcal Y$, which contains $\Lambda^m\bar X$. So $z$ maps $\Lambda^m\bar X$ into $\Lambda^0\bar X\cap h\mathcal Y$, which is $0$, as $\Lambda^0\bar X$ is a line not contained in $h\mathcal Y$. So $z$ is not invertible.
\end{proof}

\subsection{Odd spin modules with a critical real cell}\label{sec:tg-real}

We find the element $\bar{\mathsf g}_v$ required at a factor $v$ of $G_i$ of the shape (R) of \cref{prop:tg-s-shapes}, with $m\ge3$ (\cref{prop:tg-r-finite}). The twist is conjugation by a vector of a nondegenerate subspace $\mathcal T$ of dimension $m+1$; in characteristic $0$ it is realized by Clifford multiplication by the vectors common to the two such subspaces of the source and of the target. Modulo $q$ the target may degenerate, and the proof is organized by the dimension $r$ of the radical of the reduction of its part orthogonal to $\mathcal T$, on which nothing is assumed. For $r=0$ we choose $\bar{\mathsf g}_v$ so that the common vectors form an isotropic line and show that they give the only twisted intertwiners (\cref{lem:tg-r-zero}); for most $r\ge1$ we compress to the spin module of a smaller quadratic space and use a generation statement (\cref{lem:tg-r-quot}); in the remaining cases an operator $[B][B']$ built from two subspaces would have trace $0$ under an invertible intertwiner, and $\bar{\mathsf g}_v$ is chosen to make its trace nonzero (\cref{lem:tg-r-trace,lem:tg-r-oneline}). The generation statements are proved over $\C$ and carried to $\F_q$ by interpolation (\cref{lem:tg-r-spread}).

\emph{The shape.} We use from \cref{prop:tg-s-shapes} the following description, over an algebraically closed field of characteristic $0$ over which the data are defined; it is algebraic, so it holds over $\C$ and over an algebraic closure $\overline{\Q}_q$ of $\Q_q$ alike. The quadratic space $\mathcal Q$ of $G_v=\operatorname{Spin}(\mathcal Q)$ has dimension $2m+1$, $R_{a,v}=S$ is the spin module, and $M_{a,v}\subset\mathrm{Cl}^0=\End(S)$.
\begin{enumerate}[label=\textup{(R\arabic*)},ref=\textup{(R\arabic*)}]
\item\label{it:R-dec} $\mathcal Q=\mathcal T\perp\mathcal D$ with $\dim\mathcal T=m+1$, and $\mathcal D$ is the orthogonal sum of nondegenerate cells preserved by $P_{a,v}$: real cells, on which $P_{a,v}$ acts through their special orthogonal group, unitary cells $X\oplus X'$, and lines on which $P_{a,v}$ acts trivially, whose sum is the fixed space $\mathcal D^{P_{a,v}}$. Either $\mathcal D$ is pointwise fixed, or it has at least two cells.
\item\label{it:R-alg} $M_{a,v}$ commutes with $\mathrm{Cl}^0(\mathcal T)$, and it is generated by the volumes of the cells, the degree operators of the unitary cells and the vectors of $\mathcal D^{P_{a,v}}$, each multiplied by $\upsilon$ when it is odd; here $\upsilon$ is the product of an orthogonal basis of $\mathcal Q$, which is central and invertible in $\mathrm{Cl}$.
\item\label{it:R-tw} $\alpha_{\chi,v}(b)=xbx^{-1}$ for $b\in M_{a,v}$ and every $x\in\mathcal T$ with $(x,x)\ne0$.
\end{enumerate}
For a subspace $B$ of a quadratic space over a field of characteristic $\ne2$ let $[B]\in\mathrm{Cl}$ be as in \cref{lem:clifford}\labelcref{it:cl-wedge}: the product $b_1\cdots b_d$ of a basis of $B$ with $(b_i,b_j)=0$ for $i\ne j$, the image of $b_1\wedge\dots\wedge b_d$ under the quantization map, nonzero and determined by $B$ up to a nonzero scalar. We call $[B]\upsilon^{d}$, $d=\dim B$, the \emph{even volume} of $B$; it is even, as $\upsilon^2$ is a scalar. A vector $x\in\mathcal T$ anticommutes with every vector of $\mathcal D$ and commutes with $\upsilon$, so by \labelcref{it:R-tw}
\begin{equation}\label{eq:tg-r-sign}
\alpha_{\chi,v}\bigl([B]\upsilon^{\dim B}\bigr)=(-1)^{\dim B}[B]\upsilon^{\dim B}
\end{equation}
for every $B=B_1\perp B_2\subset\mathcal D$ with $B_1$ a sum of cells other than lines of $\mathcal D^{P_{a,v}}$ and $B_2\subset\mathcal D^{P_{a,v}}$; the even volumes of these subspaces, products of even volumes of cells and of elements $u\upsilon$ with $u\in\mathcal D^{P_{a,v}}$, lie in $M_{a,v}$ by \labelcref{it:R-alg}. As $M_{a,v}$ is the commutant of $P_{a,v}$ (\cref{sec:tg-reduction}), its elements are invariant under conjugation by $P_{a,v}$, which maps $u\upsilon$ to $u'\upsilon$ with $u'$ the image of $u$; so $\mathcal D^{P_{a,v}}=\{u\in\mathcal D:u\upsilon\in M_{a,v}\}$. As $\alpha_{\chi,v}\ne\mathrm{id}$, some cell has odd dimension. We write $z_u=u\upsilon\in\mathrm{Cl}^0$ for $u\in\mathcal Q$.

\begin{lemma}\label{lem:tg-r-descent}
In the situation of \labelcref{it:R-dec,it:R-alg,it:R-tw},
\[
\mathcal T=\{u\in\mathcal Q:z_ub=\alpha_{\chi,v}(b)z_u\text{ for all }b\in M_{a,v}\}.
\]
\end{lemma}

\begin{proof}
For $u\in\mathcal T$ with $(u,u)\ne0$ and $x$ as in \labelcref{it:R-tw}, $x^{-1}u\in\mathrm{Cl}^0(\mathcal T)$ commutes with $M_{a,v}$, so $ubu^{-1}=xbx^{-1}=\alpha_{\chi,v}(b)$, and $z_ub=\alpha_{\chi,v}(b)z_u$ as $\upsilon$ is central. The condition is linear in $u$, and $\mathcal T$ is spanned by its anisotropic vectors, so it holds on $\mathcal T$. Conversely let $u$ satisfy it, and write $u=u_{\mathcal T}+w$ with $w\in\mathcal D$; then $w$ satisfies it. For a vector $w$ and $c\in\mathrm{Cl}$ the image of an element of $\Lambda^d$,
\begin{equation}\label{eq:tg-r-cliff}
wc-(-1)^dcw=2\iota_wc,\qquad wc+(-1)^dcw=2\,w\wedge c,
\end{equation}
with $\iota_w$ the contraction by $(w,\cdot)$, as one checks on an orthogonal basis containing a multiple of $w$ when $(w,w)\ne0$, and by linearity in $w$ in general. Let $B$ be a cell of dimension $d$. By \eqref{eq:tg-r-sign} and the centrality of $\upsilon$, $w[B]=(-1)^d[B]w$, so $\iota_w[B]=0$. But $\iota_w[B]=\iota_{w_B}[B]$ for the component $w_B$ of $w$ in $B$, and $\iota_{w_B}[B]\ne0$ if $w_B\ne0$, as $B$ is nondegenerate. So $w=0$.
\end{proof}

\emph{The factor at $q$.} Let $q$, the local data and the target be as in \cref{lem:tg-integral}. We use from it a unimodular quadratic $\Z_q$-lattice $\mathcal Q_{\Z_q}$ of rank $2m+1$ with $\mathrm{Cl}^0(\mathcal Q_{\Z_q})=\End(\Lambda_v)$, through which $\mathsf N_{0,v}$ and $\mathsf N_{\delta,v}$ are subalgebras of $\mathrm{Cl}^0(\mathcal Q_{\Q_q})=\End(R_v)$ and $G_v(\F_q)=\operatorname{Spin}(\bar{\mathcal Q})(\F_q)\subset\mathrm{Cl}^0(\bar{\mathcal Q})^\times$ acts on $\bar\Lambda_v$ through $\mathrm{Cl}^0(\bar{\mathcal Q})=\End(\bar\Lambda_v)$, where $\bar{\mathcal Q}=\mathcal Q_{\Z_q}/q\mathcal Q_{\Z_q}$ is nondegenerate. For $\bar{\mathsf g}_v\in G_v(\F_q)$ and $u\in\bar{\mathcal Q}$, $\bar{\mathsf g}_vu\bar{\mathsf g}_v^{-1}$ is the image of $u$ under the image of $\bar{\mathsf g}_v$ in $\operatorname{SO}(\bar{\mathcal Q})$, which we also write $\bar{\mathsf g}_v$; these images form the kernel $\operatorname{SO}'(\bar{\mathcal Q})$ of the spinor norm. So $\bar{\mathsf g}_v[B]\bar{\mathsf g}_v^{-1}=[\bar{\mathsf g}_vB]$ for subspaces $B\subset\bar{\mathcal Q}$. We take $\upsilon$ to be the product of an orthogonal $\Z_q$-basis of $\mathcal Q_{\Z_q}$, so that $\upsilon^2\in\Z_q^\times$ and $z_u\in\End(\Lambda_v)$ for $u\in\mathcal Q_{\Z_q}$. For target data as in \cref{lem:tg-integral} with $\alpha_{\chi,v}(\mathsf R_{0,v})\subset\mathsf R_{0,v}$ and $\alpha_{\delta,v}(\mathsf R_{\delta,v})\subset\mathsf R_{\delta,v}$ we must find $\bar{\mathsf g}_v\in G_v(\F_q)$ such that no invertible $z\in\End(\bar\Lambda_v)$ satisfies
\begin{equation}\label{eq:tg-r-impl}
z\bar a=\overline{\alpha_{\chi,v}(a)}\,z\quad(a\in\mathsf R_{0,v}),\qquad z\,\bar{\mathsf g}_v\bar b\,\bar{\mathsf g}_v^{-1}=\bar{\mathsf g}_v\,\overline{\alpha_{\delta,v}(b)}\,\bar{\mathsf g}_v^{-1}z\quad(b\in\mathsf R_{\delta,v}).
\end{equation}

The pairs $(\mathsf N_{0,v},\alpha_{\chi,v})$ and $(\mathsf N_{\delta,v},\alpha_{\delta,v})$ satisfy \labelcref{it:R-dec,it:R-alg,it:R-tw} over $\overline{\Q}_q$, the second after conjugation by $g_v$ and with the same dimensions of cells, as $\mathsf N_{\delta,v}$ is a form of $g_vM_{a,v}g_v^{-1}$; we write $\mathcal T_0\perp\mathcal D_0$ and $\mathcal T_t\perp\mathcal D_t$ for their decompositions, and $\mathcal D_0^P$, $\mathcal D_t^P$ for the fixed spaces in $\mathcal D_0$, $\mathcal D_t$. By \cref{lem:tg-r-descent} $\mathcal T_0$ and $\mathcal T_t$ are the kernels of $\Q_q$-linear maps on $\mathcal Q_{\Q_q}$, so they and their orthogonals $\mathcal D_0,\mathcal D_t$ are defined over $\Q_q$; so are $\mathcal D_0^P=\{u\in\mathcal D_0:u\upsilon\in\mathsf N_{0,v}\otimes\overline{\Q}_q\}$ and $\mathcal D_t^P$, and the cells are defined over finite extensions. For a finite extension $F$ of $\Q_q$, with ring of integers $\mathcal O_F$ and residue field $\F_F$, and a subspace $B\subset\mathcal Q_F$, the lattice $B\cap\mathcal Q_{\mathcal O_F}$ is saturated, and we write $\bar B\subset\bar{\mathcal Q}\otimes\F_F$ for its image, of dimension $\dim B$. We put
\[
\mathsf T_0=\bar{\mathcal T}_0,\quad\mathsf D_0=\bar{\mathcal D}_0,\quad\mathsf T=\bar{\mathcal T}_t,\quad\mathsf D=\bar{\mathcal D}_t,\quad\mathsf I=\mathsf D\cap\mathsf D^\perp,\quad r=\dim\mathsf I,\quad k=m-r.
\]
As $\bar{\mathcal Q}$ is nondegenerate, $\mathsf T^\perp$ has dimension $m$; it contains $\mathsf D$, which is orthogonal to $\mathsf T$ and also of dimension $m$, so $\mathsf D=\mathsf T^\perp$. Hence $\mathsf I$ is also the radical of $\mathsf T$, and $\mathsf T$ and $\mathsf D$ may be degenerate. The \emph{source conditions} at $q$ are:
\begin{enumerate}[label=\textup{(C\arabic*)},ref=\textup{(C\arabic*)}]
\item\label{it:C-T} $q\ge5$, and $\mathcal T_0\cap\mathcal Q_{\Z_q}$ and $\mathcal D_0\cap\mathcal Q_{\Z_q}$ are unimodular, so that $\bar{\mathcal Q}=\mathsf T_0\perp\mathsf D_0$ with $\mathsf T_0,\mathsf D_0$ nondegenerate,
\item\label{it:C-blocks} the cells of $\mathcal D_0$ are defined over an unramified extension of $\Q_q$, where the lattices they cut out are unimodular, and so is the fixed space $\mathcal D_0^{P}$ over $\Q_q$.
\end{enumerate}
These depend only on the source, as $\mathcal T_0$, $\mathcal D_0$, the cells and $\mathcal Q_{\Z_q}$ come by extension of scalars from data over a number field fixed by $C$, $M$, $t_0$ and the choices before the primes (\cref{lem:tg-integral}\labelcref{it:tg-int-base}), so the discriminants concerned are fixed nonzero algebraic numbers, and \labelcref{it:C-T,it:C-blocks} exclude finitely many $q$. Under them the reductions of the cells of $\mathcal D_0$, which we call the cells of $\mathsf D_0$, are nondegenerate, orthogonal, of the same dimensions, permuted by Frobenius, with sum $\mathsf D_0$; and every orthogonal decomposition of the unimodular lattice $\mathcal D_0^P\cap\mathcal Q_{\Z_q}$ into unimodular sublattices, which exists with sublattices of any ranks adding up to its rank, as $q$ is odd, may be used in place of its decomposition into lines.

\begin{lemma}\label{lem:tg-r-letters}
Let $\bar{\mathsf g}_v\in G_v(\F_q)$, and suppose that an invertible $z\in\End(\bar\Lambda_v)$ satisfies \eqref{eq:tg-r-impl}. Let $S$ be a module over $\mathrm{Cl}(\bar{\mathcal Q}\otimes\bar\F_q)$ of dimension $2^m$; then $\mathrm{Cl}^0(\bar{\mathcal Q}\otimes\bar\F_q)=\End(S)$, $\upsilon$ acts on $S$ by a nonzero scalar, and the image of $z$ is an invertible element of $\End(S)$ with
\begin{equation}\label{eq:tg-r-star}
z[B]=(-1)^{\dim B}[B]z
\end{equation}
for the following subspaces $B\subset\bar{\mathcal Q}\otimes\bar\F_q$: \textup{(a)} the $B_1\perp B_2$ with $B_1$ a sum of cells of $\mathsf D_0$ not contained in $\bar{\mathcal D}{}_0^P$ and $B_2\subset\bar{\mathcal D}{}_0^P$; \textup{(b)} the $\bar{\mathsf g}_v\bar B$ with $B=B_1\perp B_2\subset\mathcal D_t$ as in \eqref{eq:tg-r-sign}, defined over a finite extension of $\Q_q$; in particular $\bar{\mathsf g}_v\mathsf D$. Moreover $z_u$ satisfies \eqref{eq:tg-r-star} for these $B$ whenever $u\in\mathsf T_0\cap\bar{\mathsf g}_v\mathsf T$.
\end{lemma}

\begin{proof}
Over $\bar\F_q$, $\mathrm{Cl}$ of the odd-dimensional $\bar{\mathcal Q}$ is a product of two matrix algebras, onto each of which $\mathrm{Cl}^0$ maps isomorphically, and $\upsilon$ is central and invertible. Let $F$ be a finite extension of $\Q_q$. As $\End(\Lambda_v)/\mathsf R_{\delta,v}$ is torsion-free, $\mathsf R_{\delta,v}$ is a direct summand of $\End(\Lambda_v)$, so $\mathsf R_{\delta,v}\otimes\mathcal O_F=(\mathsf N_{\delta,v}\otimes F)\cap\End(\Lambda_v\otimes\mathcal O_F)$; likewise for the source. So the equations \eqref{eq:tg-r-impl} hold for all $a\in\mathsf R_{0,v}\otimes\mathcal O_F$ and $b\in\mathsf R_{\delta,v}\otimes\mathcal O_F$, with $\alpha_{\chi,v}$ and $\alpha_{\delta,v}$ extended $F$-linearly, after extension of scalars to $\F_F$. As $q$ is odd, $\mathcal Q_{\mathcal O_F}$ has an orthogonal basis, on which the quantization map $\Lambda^\bullet\mathcal Q_{\mathcal O_F}\to\mathrm{Cl}(\mathcal Q_{\mathcal O_F})$ sends the basis of wedges to the basis of products; so it is an isomorphism of $\mathcal O_F$-modules, compatible with reduction. Let $B$ be as in (b), defined over $F$, and $\lambda$ the image of the wedge of an $\mathcal O_F$-basis of $B\cap\mathcal Q_{\mathcal O_F}$, times $\upsilon^{\dim B}$. It is a primitive element of $\End(\Lambda_v\otimes\mathcal O_F)$ reducing to $[\bar B]\upsilon^{\dim B}$, and an $F$-multiple of the even volume of $B$, which lies in $\mathsf N_{\delta,v}\otimes\overline{\Q}_q$ by \labelcref{it:R-alg}; being $F$-rational, it lies in $\mathsf N_{\delta,v}\otimes F$, hence in $\mathsf R_{\delta,v}\otimes\mathcal O_F$, and $\alpha_{\delta,v}(\lambda)=(-1)^{\dim B}\lambda$ by \eqref{eq:tg-r-sign}. The equation for $\lambda$, conjugated by $\bar{\mathsf g}_v$ and divided by the scalar $\upsilon^{\dim B}$, is \eqref{eq:tg-r-star} for $\bar{\mathsf g}_v\bar B$. For (a), the same argument with $\bar{\mathsf g}_v=1$ gives \eqref{eq:tg-r-star} for the reductions of sums of cells of $\mathcal D_0$ and of lines of $\mathcal D_0^P$, hence, as the condition $zu=-uz$ is linear in $u$, for the lines of $\bar{\mathcal D}{}_0^P$; and if it holds for orthogonal $B_1,B_2$ with $B_1\cap B_2=0$, it holds for $B_1\perp B_2$, as $[B_1\perp B_2]$ is a multiple of $[B_1][B_2]$. In (a), $B_1$ is nondegenerate and orthogonal to $\bar{\mathcal D}{}_0^P$ by \labelcref{it:C-blocks}. Finally, if $u\in\mathsf T_0\cap\bar{\mathsf g}_v\mathsf T$, then $u$ is orthogonal to every $B$ in (a) and (b), so $u[B]=(-1)^{\dim B}[B]u$ by \eqref{eq:tg-r-cliff}, and $z_u=u\upsilon$ satisfies \eqref{eq:tg-r-star}.
\end{proof}

So $\bar{\mathsf g}_v$ is as required as soon as no invertible $z\in\End(S)$ satisfies \eqref{eq:tg-r-star} for some of the subspaces of \cref{lem:tg-r-letters}, which we call the \emph{source subspaces} (a) and the \emph{target subspaces} (b). In the rest of the subsection we work over $\bar\F_q$ and omit $\otimes\bar\F_q$; rationality over $\F_q$ is required only of $\bar{\mathsf g}_v$. An element of $\End(S)$ satisfying \eqref{eq:tg-r-star} for a given family of subspaces is a \emph{solution} for it.

\begin{lemma}\label{lem:tg-r-tools}
Let $\mathsf V$ be a nondegenerate quadratic space of odd dimension $2n+1$ over an algebraically closed field of characteristic $\ne2$, and $S_{\mathsf V}$ a $\mathrm{Cl}(\mathsf V)$-module of dimension $2^n$. For a totally isotropic $I\subset\mathsf V$ let $S_I$ be the common kernel of the vectors of $I$ on $S_{\mathsf V}$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:tt-comp} If $\dim I=j$, then $S_I=[I]S_{\mathsf V}$ has dimension $2^{n-j}$, and $\ker[I]$ is the span $I\cdot S_{\mathsf V}$ of the $xs$, $x\in I$, $s\in S_{\mathsf V}$. The algebra $\mathrm{Cl}(I^\perp)$ preserves $S_I$ and acts on it through $\mathrm{Cl}(I^\perp/I)$, making it a module of dimension $2^{n-j}$ over $\mathrm{Cl}(I^\perp/I)$. For $B\subset I^\perp$, $[B]$ acts on $S_I$ as $[(B+I)/I]$ if $B\cap I=0$, and as $0$ otherwise.
\item\label{it:tt-pair} If $B\subset\mathsf V$ is nondegenerate and $I=(I\cap B)\perp(I\cap B^\perp)$, then $[B]$ preserves $S_I$ and acts on it as a nonzero multiple of $[B']$, where $B'=(B\cap I^\perp)/(B\cap I)\subset I^\perp/I$.
\item\label{it:tt-trace} If $B,C\subset\mathsf V$ have $\dim B+\dim C=2n+1$ and $B\cap C=0$, then $\Tr_{S_{\mathsf V}}([B][C])\ne0$.
\item\label{it:tt-sign} Let $z\in\GL(S_{\mathsf V})$, $a,b\in\End(S_{\mathsf V})$ with $za=\pm az$ and $zb=\mp bz$, and $S'\subset S_{\mathsf V}$ a subspace with $zS'=S'$ and $abS'\subset S'$. Then $\Tr(ab|_{S'})=0$.
\item\label{it:tt-proj} Let $\Delta\subset\GL(S_{\mathsf V})$ be a group of nonzero multiples of elements of $\operatorname{Spin}(\mathsf V)$, and $Y\in\End(S_{\mathsf V})$ with $Y\ell=\pm\ell Y$ for $\ell\in\Delta$. If the identity component of the Zariski closure of the image of $\Delta$ in $\operatorname{SO}(\mathsf V)$ contains a connected subgroup $\mathcal R$ with $[\mathcal R,\mathcal R]=\mathcal R$, then $Y$ commutes with the identity component of the preimage of $\mathcal R$ in $\operatorname{Spin}(\mathsf V)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:tt-comp} Take a Witt basis as in the set-up before \cref{lem:clifford}, with $I$ spanned by $f_1,\dots,f_j$, and $S_{\mathsf V}=\Lambda^\bullet L$; as $\mathrm{Cl}^0(\mathsf V)=\End(S_{\mathsf V})$ and two $\mathrm{Cl}(\mathsf V)$-modules of dimension $2^n$ differ by the sign of $\upsilon$, we may use this model. The common kernel of $f_1\wedge,\dots,f_j\wedge$ is $f_1\wedge\dots\wedge f_j\wedge\Lambda^\bullet L$, the image of $[I]=f_1\cdots f_j$, and the kernel of $[I]$ is spanned by the $f_A$ with $A\cap\{1,\dots,j\}\ne\emptyset$, that is, by the $f_i\wedge\Lambda^\bullet L$, $i\le j$. A vector of $I^\perp$ anticommutes with those of $I$, so it preserves $S_I$, and the vectors of $I$ act on $S_I$ by $0$; the span of $f_{\pm(j+1)},\dots,f_{\pm n}$ and $f_0$ maps isometrically onto $I^\perp/I$ and acts on $S_I\cong\Lambda^\bullet\langle f_{j+1},\dots,f_n\rangle$ as on a spin module, up to the sign $(-1)^j$ of $f_0$. If $B\subset I^\perp$ meets $I$ trivially, a basis of $B$ with $(b_i,b_{i'})=0$ for $i\ne i'$ maps to such a basis of $(B+I)/I$; if $B\cap I\ne0$, such a basis may be taken to end with a vector of $I$, which kills $S_I$.

\labelcref{it:tt-pair} Let $e_1,\dots,e_i$ be a basis of $I\cap B$; as $B$ is nondegenerate there are $e'_1,\dots,e'_i\in B$, orthogonal to $I\cap B^\perp$, with $(e_a,e'_b)=\delta_{ab}$ and $(e'_a,e'_b)=0$, and $B=\bigl(\perp_a\langle e_a,e'_a\rangle\bigr)\perp B''$ with $B''\subset B\cap I^\perp$ mapping isomorphically onto $B'$. The vectors $e_a\pm\frac12e'_a$ are orthogonal, and $(e_a+\frac12e'_a)(e_a-\frac12e'_a)=1-e_ae'_a$ acts on $S_I$ as $-1$, since $e_ae'_a+e'_ae_a=2$ and $e_a$ kills $S_I$. So $[B]$ is a multiple of $\prod_a(1-e_ae'_a)\cdot[B'']$, which acts on $S_I$ as $\pm[B']$ by \labelcref{it:tt-comp}.

\labelcref{it:tt-trace} If $n=0$, one of $B$, $C$ is $0$ and the other is $\mathsf V$, so $[B][C]$ is a nonzero vector $v$ of the line $\mathsf V$; as $v^2=(v,v)\ne0$, it acts on the line $S_{\mathsf V}$ by a nonzero scalar. Let $n\ge1$, let $e_1,\dots,e_{2n+1}$ be an orthonormal basis and $e_A$ the products. By \cref{lem:clifford}\labelcref{it:cl-trace}, $\Tr(e_A)=0$ for $\emptyset\ne A\ne\{1,\dots,2n+1\}$; and $e_{\{1,\dots,2n+1\}}$ is central and invertible (\cref{lem:clifford}\labelcref{it:cl-alg}), so it acts by a nonzero scalar. The component of $[B][C]$ of top degree is the image of the wedge of the two blades, which is nonzero as $B\cap C=0$; its other components have degree between $1$ and $2n$ and trace $0$.

\labelcref{it:tt-sign} $z(ab)z^{-1}=-ab$, and restricting to $S'$, $\Tr(ab|_{S'})=-\Tr(ab|_{S'})$.

\labelcref{it:tt-proj} We may assume $Y\ne0$. The Zariski closure $\bar\Delta$ of $\Delta$ lies in the closed subgroup of nonzero multiples of elements of $\operatorname{Spin}(\mathsf V)$ and maps the line through $Y$ to itself under conjugation, by a character whose values on $\Delta$, hence on $\bar\Delta$, are $\pm1$; so its identity component $\Delta^\circ$ commutes with $Y$. The image of $\Delta^\circ$ in $\operatorname{SO}(\mathsf V)$ is the identity component of the closure of the image of $\Delta$. For $x,x'\in \mathcal R$ the commutator of lifts of $x,x'$ to $\Delta^\circ$ lies in $\operatorname{Spin}(\mathsf V)$ and depends only on $x,x'$, as scalars are central; these commutators generate a closed connected subgroup \cite[Prop.~I.2.2]{Bor91} of $\Delta^\circ$, which maps onto $[\mathcal R,\mathcal R]=\mathcal R$ and lies in the preimage of $\mathcal R$, hence is the identity component of that preimage.
\end{proof}

The next lemma is the generation statement behind the cases where the target radical is small; it is a statement in characteristic $0$. For a nondegenerate subspace $\mathsf P$ of a quadratic space let $\sigma_{\mathsf P}$ be the orthogonal involution that is $1$ on $\mathsf P$ and $-1$ on $\mathsf P^\perp$; conjugation by $[\mathsf P]$ acts on vectors as $\pm\sigma_{\mathsf P}$, so $[\mathsf P][B][\mathsf P]^{-1}$ is a multiple of $[\sigma_{\mathsf P}B]$. With $u\wedge w$ as in the set-up before \cref{lem:clifford}, $(u\wedge w)(x)=(w,x)u-(u,x)w$, we identify $\Hom(V_l,V_i)$ for orthogonal subspaces $V_i,V_l$ of a Euclidean space with $V_i\wedge V_l\subset\mathfrak{so}$, $uw^{\mathsf T}\leftrightarrow u\wedge w$; then $[a\wedge b,c\wedge d]=(b,c)\,a\wedge d-(b,d)\,a\wedge c-(a,c)\,b\wedge d+(a,d)\,b\wedge c$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:tg-r-gen}
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:gen-real} Let $V$ be a Euclidean space of dimension $n\ge3$, $V=V_1\perp\dots\perp V_p$ with $p\ge3$ and all $V_i\ne0$, and $0<d<n$ with $a_i=\dim V_i\le\min(d,n-d)$ for all $i$. For a $d$-plane $\mathsf P$ let $\Delta_{\mathsf P}$ be the group generated by the $\sigma_{V_i}$ and the $\sigma_{\mathsf P}\sigma_{V_i}\sigma_{\mathsf P}$. There are a nonempty open set $\mathcal U$ of $d$-planes and a dense subset $\mathcal U'\subset\mathcal U$ such that the closure of $\Delta_{\mathsf P}$ contains $\operatorname{SO}(V)$ for $\mathsf P\in\mathcal U'$.
\item\label{it:gen-spin} Let $V$ be a nondegenerate complex quadratic space of dimension $2k+1$, $k\ge1$, $V=V_0\perp V_1\perp\dots\perp V_s$ with $s\ge2$ and all $V_i\ne0$, $a_i=\dim V_i$, such that $a_0\le k$, $a_i\le k$ for all $i\ge1$ but at most one, and $a_i$ is odd for some $i\ge1$. For $\mathsf P$ in a nonempty Zariski-open set of nondegenerate $k$-planes, the only $Y\in\End(S_V)$ with $Y[V_i]=(-1)^{a_i}[V_i]Y$ and $Y[\sigma_{\mathsf P}V_i]=(-1)^{a_i}[\sigma_{\mathsf P}V_i]Y$ for $1\le i\le s$ is $Y=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:gen-real} For a $d$-plane $\mathsf P$ write $\Sigma=\sigma_{\mathsf P}$ and $\Sigma_{il}\colon V_l\to V_i$ for its blocks, so $\Sigma_{li}=\Sigma_{il}^{\mathsf T}$. Consider the conditions: (i) for each $i$, $\Sigma_{ii}$ has $a_i$ distinct eigenvalues, none of them $0$ or $\pm1$; (ii) for each $i$, the only endomorphisms of $V_i$ commuting with $\Sigma_{ii}$ and with all $\Sigma_{il}\Sigma_{li}$, $l\ne i$, are the scalars; (iii) for $i\ne l$, $\Sigma_{li}$ has rank $\min(a_i,a_l)$. Each is the nonvanishing of a polynomial in the entries of $\Sigma$, so it fails on all of the connected manifold of $d$-planes or on a nowhere dense subset only. For (iii) and a pair $i,l$, with $j_0=\min(a_i,a_l)$, orthonormal $e_1,\dots,e_{j_0}\in V_i$, $\tilde e_1,\dots,\tilde e_{j_0}\in V_l$, and $\mathsf P$ spanned by the $(e_j+\tilde e_j)/\sqrt2$ and a $(d-j_0)$-plane orthogonal to $V_i+V_l$ (there is room, as $n-d\ge\max(a_i,a_l)$), $\Sigma_{li}e_j=\tilde e_j$ for $j\le j_0$. For (i) and (ii) and an index $i$, let $a=a_i$, $e_1,\dots,e_a$ an orthonormal basis of $V_i$, and choose orthonormal $x_1,\dots,x_a\in V_i^\perp$ and $l\ne i$ such that, if $a\ge2$, the matrix $A=((\mathrm{pr}_lx_j,\mathrm{pr}_lx_{j'}))$, $\mathrm{pr}_l$ the orthogonal projection onto $V_l$, has no zero entry off the diagonal. This is possible: take $l\ne l'$ different from $i$, $b_0=\min(a_l,a-1)$, and $A$ the orthogonal projector of $\R^a$ onto a $b_0$-plane with no zero entry off the diagonal (each entry $A_{jj'}$, $j\ne j'$, is a polynomial on the connected Grassmannian, equal to $\frac12$ at the span of $(\mathbf e_j+\mathbf e_{j'})/\sqrt2$ and of $b_0-1$ other vectors of the standard basis $(\mathbf e_1,\dots,\mathbf e_a)$); then $A=C^{\mathsf T}C$ and $1-A=C'^{\mathsf T}C'$ with $C$ of size $a_l\times a$ and $C'$ of size $(n-a-a_l)\times a$, as $a-b_0\le n-a-a_l$ ($a_{l'}\ge1$, and $2a\le n$), and the columns of $C$ and $C'$, read in orthonormal coordinates on $V_l$ and on $(V_i+V_l)^\perp$, give the $x_j$. Choose $c_j\in(0,1)$ with the $2c_j^2-1$ distinct and nonzero, $w_j=c_je_j+(1-c_j^2)^{1/2}x_j$, and $\mathsf P$ spanned by the $w_j$ and a $(d-a)$-plane orthogonal to $V_i$ and the $x_j$ (there is room, as $n-a\ge d$). Then $\Sigma e_j=2c_jw_j-e_j$, so $\Sigma_{ii}=\diag(2c_j^2-1)$ and $(\Sigma_{il}\Sigma_{li})_{jj'}$ is a nonzero multiple of $A_{jj'}$; an endomorphism commuting with both is diagonal, then scalar. So the set $\mathcal U$ where (i)--(iii) hold is open and dense.

On $\mathcal U$ the eigenvalues $\lambda_{i1}<\dots<\lambda_{ia_i}$ of $\Sigma_{ii}$ are real-analytic, and their differential is onto $\R^{a_i}$: for a unit eigenvector $u_j$ and $w\in V_i^\perp$ with $(w,\Sigma u_j)\ne0$, which exists as $\Sigma u_j\notin V_i$, the derivative of $\lambda_{ij'}$ along $\exp(s\,u_j\wedge w)\mathsf P$ at $s=0$ is $-2((u_j\wedge w)u_{j'},\Sigma u_{j'})=2\delta_{jj'}(w,\Sigma u_j)$. Let $\omega_{ij}=e^{2\sqrt{-1}\arccos|\lambda_{ij}|}$. For integers $\nu_1,\dots,\nu_{a_i}$, not all $0$, the set where $\prod_j\omega_{ij}^{\nu_j}=1$ is a union of countably many level sets of $\sum_j\nu_j\arccos|\lambda_{ij}|$, whose differential is nonzero, so it is a countable union of closed nowhere dense subsets of $\mathcal U$. By Baire's theorem the set $\mathcal U'$ of $\mathsf P\in\mathcal U$ for which, for every $i$, the $\omega_{ij}$ satisfy no such relation is dense in $\mathcal U$.

It remains to show that the closure of $\Delta_{\mathsf P}$ contains $\operatorname{SO}(V)$ for $\mathsf P\in\mathcal U'$. By the choice of $\mathcal U'$ the closure of the group generated by one element of $\Delta_{\mathsf P}$ contains the rotations of a family of orthogonal planes, and with (ii) and (iii) these generate $\mathfrak{so}(V)$. Let $\mathsf P\in\mathcal U'$ and $\mathfrak h$ the Lie algebra of the identity component of the closure of $\Delta_{\mathsf P}$; it is stable under $\Delta_{\mathsf P}$. Fix $i$, a unit eigenvector $u$ of $\Sigma_{ii}$ with eigenvalue $\lambda$, and $w_u=\Sigma u-\lambda u=\sum_{l\ne i}\Sigma_{li}u$, a nonzero vector of $V_i^\perp$. For two eigenvectors $u\ne u'$, $u,w_u$ are orthogonal to $u',w_{u'}$, and $\sigma_{\mathsf P}V_i\subset\bigoplus_u\langle u,w_u\rangle$. The element $\gamma_i=\sigma_{V_i}\cdot\sigma_{\mathsf P}\sigma_{V_i}\sigma_{\mathsf P}\in\Delta_{\mathsf P}$ is the identity on the orthogonal of the planes $\langle u,w_u\rangle$, and on each of them the product of the reflections negating $u$ and $\Sigma u$, a rotation with the eigenvalues $\omega^{\pm1}$, $\omega=e^{2\sqrt{-1}\arccos|\lambda|}$. By the choice of $\mathsf P$ and Kronecker's theorem, the closure of the group generated by $\gamma_i$ contains the rotations of each plane $\langle u,w_u\rangle$ fixing its orthogonal, so $u\wedge w_u\in\mathfrak h$, and then $u\wedge\Sigma_{li}u=\frac12(1-\operatorname{Ad}\sigma_{V_l})(u\wedge w_u)\in\mathfrak h$ for each $l\ne i$. For eigenvectors $u\ne u'$, $[u\wedge\Sigma_{li}u,u'\wedge\Sigma_{li}u']=-(\Sigma_{li}u,\Sigma_{li}u')\,u\wedge u'$. If the graph on the eigenvectors with an edge between $u,u'$ when $(\Sigma_{li}u,\Sigma_{li}u')=u^{\mathsf T}\Sigma_{il}\Sigma_{li}u'\ne0$ for some $l$ were not connected, the projector onto the span of a component would contradict (ii); as $[u\wedge u',u'\wedge u'']=u\wedge u''$ for orthonormal $u,u',u''$, $\mathfrak{so}(V_i)\subset\mathfrak h$. Then $[z,u\wedge\Sigma_{li}u]=zu\wedge\Sigma_{li}u$ for $z\in\mathfrak{so}(V_i)$, so $V_i\wedge\Sigma_{li}V_i\subset\mathfrak h$, which is $V_i\wedge V_l$ by (iii) if $a_i\ge a_l$. Exchanging $i$ and $l$ otherwise, $\mathfrak h$ contains every $\mathfrak{so}(V_i)$ and every $V_i\wedge V_l$, so $\mathfrak h=\mathfrak{so}(V)$.

\labelcref{it:gen-spin} The nondegenerate $k$-planes are the $x\mathsf P_1$, $x\in\operatorname{Spin}(V)$, for a fixed $\mathsf P_1$, and $[\sigma_{x\mathsf P_1}V_i]$ is a multiple of $x[\mathsf P_1]x^{-1}[V_i]x[\mathsf P_1]^{-1}x^{-1}$; so the condition is the nonvanishing of some minor of a linear system whose coefficients are polynomials in $x$ and $x^{-1}$, and it suffices to find one $\mathsf P$. Take $V$ to be the complexification of a Euclidean space $V_\R$ with the $V_i$ defined over $\R$. If all $a_i\le k$, let $\mathsf P$ be the complexification of a plane given by \labelcref{it:gen-real} with $n=2k+1$, $d=k$, $p=s+1$, and $V^\flat=V$, $X=0$. Otherwise, say $a_1>k$, let $c=2k+1-a_1\ge a_0+a_2\ge2$, choose orthogonal $X_+,X_-\subset V_{1,\R}$ of dimensions $a_1-k-1$ and $a_1-k$, $X=X_+\perp X_-$ and $V^\flat=X^\perp$, of dimension $2c$, with the decomposition into $V_1\cap V^\flat$ (of dimension $c$), $V_0$, $V_2,\dots,V_s$; let $\mathsf P^\flat$ be given by \labelcref{it:gen-real} in $V^\flat_\R$ with $d=c$, and $\mathsf P=X_+\perp \mathsf P^\flat$. Then $\Delta_{\mathsf P}$ preserves $X$, on which $\sigma_{V_i}$ and $\sigma_{\mathsf P}\sigma_{V_i}\sigma_{\mathsf P}$ act by the same scalar, and $V^\flat$, on which it acts as $\Delta_{\mathsf P^\flat}$; so the identity component of the Zariski closure of $\Delta_{\mathsf P}$ contains $\operatorname{SO}(V^\flat)$, the Zariski closure of a compact group being its complexification. With $\upsilon$ now the product of an orthogonal basis of $V$, the elements $[V_i]\upsilon^{a_i}$ and $[\sigma_{\mathsf P}V_i]\upsilon^{a_i}$ are multiples of elements of $\operatorname{Spin}(V)$ and act on $V$ as $\pm\sigma_{V_i}$ and $\pm\sigma_{\mathsf P}\sigma_{V_i}\sigma_{\mathsf P}$, and $\sigma_{V_0}=(-1)^s\prod_{i\ge1}\sigma_{V_i}$; so by \cref{lem:tg-r-tools}\labelcref{it:tt-proj} a $Y$ as in the statement commutes with $\operatorname{Spin}(V^\flat)$.

If $X=0$, $\operatorname{Spin}(V)$ acts irreducibly on $S_V$ (\cref{lem:clifford}\labelcref{it:cl-spin}), so $Y$ is a scalar, and for $i\ge1$ with $a_i$ odd, $Y[V_i]=-[V_i]Y$ with $[V_i]$ invertible gives $Y=0$. If $X\ne0$, take a Witt basis with $f_{\pm1},\dots,f_{\pm c}$ spanning $V^\flat$ and $f_0,f_{\pm(c+1)},\dots,f_{\pm k}$ spanning $X$, so that $S_V=\Lambda^\bullet L_1\otimes\Lambda^\bullet L_2$ with $L_1=\langle f_1,\dots,f_c\rangle$, $L_2=\langle f_{c+1},\dots,f_k\rangle$; $\mathrm{Cl}^0(V^\flat)$ acts on the first factor, and $\mathrm{Cl}(X)$ on the second, up to the sign $(-1)^{\deg}$ on the first. As $\operatorname{Spin}(V^\flat)$ acts on $\Lambda^{\rm even}L_1$ and $\Lambda^{\rm odd}L_1$ by the two half-spin representations, which are irreducible and not isomorphic, its commutant is $\End(\Lambda^\bullet L_2)^2$, of dimension $2^{2(k-c)+1}=\dim\mathrm{Cl}(X)$. It contains the image of $\mathrm{Cl}(X)$, whose even part acts on both summands by the spin representation of $\mathrm{Cl}(X)$ and whose odd part acts by it on one summand and by its negative on the other; as $\mathrm{Cl}(X)$ is the product of two simple algebras exchanged by the parity automorphism, this map is injective, hence onto the commutant. So $Y$ is the image of some $\zeta\in\mathrm{Cl}(X)$. Conjugation by $[V_1]$ is the identity on $\mathrm{Cl}(X)$ if $a_1$ is odd and the parity automorphism if $a_1$ is even, as $X\subset V_1$. If $a_1$ is odd, $Y[V_1]=-[V_1]Y$ forces $Y=-Y$. If $a_1$ is even, $Y[V_1]=[V_1]Y$ forces $\zeta$ to be even, so $Y$ commutes with $[V_i]$ for $i\ge2$, as $V_i\perp X$; for $i$ with $a_i$ odd this forces $Y=0$.
\end{proof}

The generic positions over $\C$ are carried to $\F_q$ as follows.

\begin{lemma}\label{lem:tg-r-spread}
Let $\mathsf X$ be a nondegenerate quadratic space of dimension $2n+1$, $n\ge1$, over a field of characteristic $\ne2$, with a Witt basis $f_{\pm1},\dots,f_{\pm n},f_0$ as in the set-up before \cref{lem:clifford}, except that $(f_0,f_0)$ is any nonzero scalar, and with spin module $S_{\mathsf X}=\Lambda^\bullet\langle f_1,\dots,f_n\rangle$. For indices $a,b\in\{0,\pm1,\dots,\pm n\}$ with $a\ne\pm b$ and a scalar $s$ put $u_{ab}(s)=1+sf_af_b$, and for $1\le j\le n$ and a nonzero scalar $c$ put $d_j(c)=\frac12(cf_jf_{-j}+c^{-1}f_{-j}f_j)$. These lie in $\operatorname{Spin}(\mathsf X)$, with $u_{ab}(s)^{-1}=u_{ab}(-s)$ and $d_j(c)^{-1}=d_j(c^{-1})$; on $S_{\mathsf X}$ the entries of $u_{ab}(s)$ are polynomials of degree at most $1$ in $s$, and $d_j(c)$ is diagonal with entries $c$ and $c^{-1}$. Let $\varpi\colon\mathbb A^{2n^2}\times\mathbb G_m^n\to\operatorname{Spin}(\mathsf X)$ be the product, in a fixed order, of the $u_{ab}(s_{ab})$, one for each of the $2n^2$ sets $\{a,b\}$, and of the $d_j(c_j)$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:sp-dom} Over an algebraically closed field, $\varpi$ is dominant.
\item\label{it:sp-int} Let the field be $\F_q$, and let $F$ be a polynomial with coefficients in $\bar\F_q$, of degree at most $\nu$, in variables $w\in\mathbb A^{n_1}$ and in the entries of $x$ and $x^{-1}$ on $S_{\mathsf X}$, $x\in\operatorname{Spin}(\mathsf X)$. If $F$ does not vanish on all of $\bar\F_q^{n_1}\times\operatorname{Spin}(\mathsf X)(\bar\F_q)$ and $q>2\nu+1$, then $F(w,x)\ne0$ for some $w\in\F_q^{n_1}$ and $x\in\operatorname{Spin}(\mathsf X)(\F_q)$.
\item\label{it:sp-ref} Let $\mathcal O_0=\Z[\frac12,\sqrt{-1}]$, $\mathsf X_0=\mathcal O_0^{2n+1}$ with the standard scalar product, and $F_0$ a polynomial with coefficients in $\mathcal O_0$ in variables $w\in\mathbb A^{n_1}$ and in the entries of $x$ and $x^{-1}$ on the spin module, $x\in\operatorname{Spin}(\mathsf X_0)$, which does not vanish at some complex point. For all primes $q$ outside a finite set and every homomorphism $\mathcal O_0\to\bar\F_q$, $F_0$ does not vanish on all of $\bar\F_q^{n_1}\times\operatorname{Spin}(\mathsf X_0)(\bar\F_q)$.
\item\label{it:sp-transfer} Let $\mathcal O_0$, $\mathsf X_0$ and $F_0$ be as in \labelcref{it:sp-ref}, with $F_0$ of degree at most $\nu$, where either $n_1=0$ or $w$ runs over the vectors of $\mathsf X_0$. There is a bound $q_1$, depending only on $F_0$, with the following property. Let $q>q_1$ be a prime, $\mathsf X$ a nondegenerate quadratic space of dimension $2n+1$ over $\F_q$, $\iota$ an isometry over $\bar\F_q$ from $\mathsf X$ onto the reduction of $\mathsf X_0$ along a homomorphism $\mathcal O_0\to\bar\F_q$, and $w_1$, $x_1$ a vector of $\mathsf X_0$ and an element of $\operatorname{Spin}(\mathsf X_0)$ over $\bar\F_q$. Then $F_0(\iota w+x^\iota w_1,x^\iota x_1)\ne0$, where $x^\iota=\iota x\iota^{-1}$ and the first argument is omitted if $n_1=0$, for some vector $w$ of $\mathsf X$ and some $x\in\operatorname{Spin}(\mathsf X)$ defined over $\F_q$.
\item\label{it:sp-graph} Let the field be algebraically closed, and let $\mathsf D,\mathsf B\subset\mathsf X$ be subspaces with $\mathsf D$ nondegenerate and $\dim\mathsf B+\dim\mathsf D=2n+1\le2\dim\mathsf D$. Then $x\mathsf B\cap\mathsf D=0$ for some $x\in\operatorname{Spin}(\mathsf X)$.
\end{enumerate}
\end{lemma}

\begin{proof}
As $f_a\perp f_b$ and one of them is isotropic, $(f_af_b)^2=-f_a^2f_b^2=0$, so $u_{ab}(s)u_{ab}(-s)=1$; the reversal of $u_{ab}(s)$ is $u_{ab}(-s)$, so its spinor norm is $1$, and conjugation by it maps $x'\in\mathsf X$ to $x'+2s\bigl((f_b,x')f_a-(f_a,x')f_b\bigr)-2s^2\bigl((f_a,f_a)(f_b,x')f_b+(f_b,f_b)(f_a,x')f_a\bigr)\in\mathsf X$. On $S_{\mathsf X}$, $f_jf_{-j}$ and $f_{-j}f_j$ are $2$ times the projections onto the spans of the $f_A$ with $j\in A$ and with $j\notin A$, which gives the action of $d_j(c)$; its reversal is $d_j(c^{-1})=d_j(c)^{-1}$, and it conjugates $f_{\pm j}$ to $c^{\pm2}f_{\pm j}$ and fixes the other basis vectors.

\labelcref{it:sp-dom} The differential of $\varpi$ at $(0,1)$ maps onto the span of the $f_af_b$ and the $f_jf_{-j}-f_{-j}f_j$, which is the image of $\mathfrak{so}(\mathsf X)$ in $\mathrm{Cl}^0$, the Lie algebra of $\operatorname{Spin}(\mathsf X)$. As $\mathbb A^{2n^2}\times\mathbb G_m^n$ and $\operatorname{Spin}(\mathsf X)$ are smooth, irreducible and of dimension $2n^2+n$, $\varpi$ is \'etale at $(0,1)$, hence dominant.

\labelcref{it:sp-int} Take the Witt basis over $\F_q$, which is possible as $\mathsf X$ has a totally isotropic subspace of dimension $n$ over $\F_q$; then $\varpi$ maps $\F_q$-points to $\operatorname{Spin}(\mathsf X)(\F_q)$. By \labelcref{it:sp-dom}, $F(w,\varpi(s,c))$ is not identically zero. Each $s_{ab}$ occurs in one factor of $\varpi$ and in one of $\varpi^{-1}$, with degree at most $1$, and each $c_j$ only through $c_j^{\pm1}$; so $F(w,\varpi(s,c))\prod_jc_j^{\nu}$ is a nonzero polynomial of degree at most $2\nu<q-1$ in each variable. By induction on the number of variables, it does not vanish at some point with coordinates in $\F_q$, those of the $c_j$ nonzero.

\labelcref{it:sp-ref} With $(e_j)$ the standard basis, $f_j=\frac12(e_{2j-1}+\sqrt{-1}\,e_{2j})$, $f_{-j}=e_{2j-1}-\sqrt{-1}\,e_{2j}$ and $f_0=e_{2n+1}$ form a Witt basis over $\mathcal O_0$, so $\varpi$ and the spin module are defined over $\mathcal O_0$. By \labelcref{it:sp-dom} over $\C$, $F_0(w,\varpi(s,c))$ is a nonzero Laurent polynomial with coefficients in $\mathcal O_0$; for $q$ prime to the norm of one of its nonzero coefficients, its image over $\bar\F_q$ is nonzero, and so $F_0$ does not vanish on all of $\bar\F_q^{n_1}\times\operatorname{Spin}(\mathsf X_0)(\bar\F_q)$.

\labelcref{it:sp-transfer} The isomorphism $\mathrm{Cl}^0(\mathsf X)\otimes\bar\F_q\to\mathrm{Cl}^0(\mathsf X_0)\otimes\bar\F_q$ induced by $\iota$ is induced by a linear isomorphism of the spin modules, as both algebras are full matrix algebras; so the entries of $x^\iota$ and of $(x^\iota)^{-1}$ on the spin module of $\mathsf X_0$ are linear in those of $x$ and of $x^{-1}$ on $S_{\mathsf X}$, and the coordinates of $x^\iota w_1=x^\iota w_1(x^\iota)^{-1}$, a vector acting faithfully on the spin module, are of degree at most $2$ in them. Hence $\Phi(w,x)=F_0(\iota w+x^\iota w_1,x^\iota x_1)$ is a polynomial of degree at most $2\nu$ in the coordinates of $w$ in a basis of $\mathsf X$ over $\F_q$ and in the entries of $x^{\pm1}$ on $S_{\mathsf X}$. The map $(w,x)\mapsto(\iota w+x^\iota w_1,x^\iota x_1)$ is a bijection from the $\bar\F_q$-points of $\mathsf X\times\operatorname{Spin}(\mathsf X)$ onto those of $\mathsf X_0\times\operatorname{Spin}(\mathsf X_0)$, the inverse taking $(w',x')$ to $x=\iota^{-1}x'x_1^{-1}\iota$ and $w=\iota^{-1}(w'-x^\iota w_1)$. Let $q_1$ be the largest of $4\nu+1$ and the primes of the finite set of \labelcref{it:sp-ref}. For $q>q_1$, $F_0$ does not vanish on all $\bar\F_q$-points of $\mathsf X_0\times\operatorname{Spin}(\mathsf X_0)$ by \labelcref{it:sp-ref}, so neither does $\Phi$ on those of $\mathsf X\times\operatorname{Spin}(\mathsf X)$, and \labelcref{it:sp-int} gives $w$ and $x$ over $\F_q$ with $\Phi(w,x)\ne0$.

\labelcref{it:sp-graph} Let $\mathsf E=\mathsf D^\perp$, so that $\mathsf X=\mathsf E\perp\mathsf D$ and $\dim\mathsf E=\dim\mathsf B\le\dim\mathsf D$, and fix a linear bijection $\phi\colon\mathsf E\to\mathsf B$. For a linear map $\lambda\colon\mathsf E\to\mathsf D$ the graph $\{e+\lambda e:e\in\mathsf E\}$ has dimension $\dim\mathsf B$ and meets $\mathsf D$ trivially, and $(e+\lambda e,e'+\lambda e')=(e,e')+(\lambda e,\lambda e')$. Every symmetric bilinear form $\beta$ on $\mathsf E$ is of the form $(\lambda e,\lambda e')$: in a basis of $\mathsf E$ in which $\beta$ is diagonal with entries $1$ and $0$, which exists as the field is algebraically closed of characteristic $\ne2$, map the basis vectors with entry $1$ to orthonormal vectors of $\mathsf D$, which exist as $\mathsf D$ is nondegenerate of dimension at least $\dim\mathsf E$, and the others to $0$. Taking $\beta(e,e')=(\phi e,\phi e')-(e,e')$, the map $e\mapsto e+\lambda e$ composed with $\phi^{-1}$ is an isometry from $\mathsf B$ onto the graph, which by Witt's theorem extends to an isometry $\gamma$ of $\mathsf X$; replacing $\gamma$ by $-\gamma$ if necessary, which preserves every subspace, as $\dim\mathsf X$ is odd, $\gamma\in\operatorname{SO}(\mathsf X)$, which is the image of $\operatorname{Spin}(\mathsf X)$ as the field is algebraically closed. So $\gamma=x$ on $\mathsf X$ for some $x\in\operatorname{Spin}(\mathsf X)$, and $x\mathsf B\cap\mathsf D=0$.
\end{proof}

A nondegenerate quadratic space over $\F_q$, $q$ odd, of dimension $n$ contains totally isotropic subspaces of dimension $\lfloor(n-1)/2\rfloor$, and nondegenerate subspaces of every isometry class of dimension less than $n$, since such spaces are classified by dimension and discriminant and those of dimension at least $2$ represent every nonzero element of $\F_q$. Positions over $\F_q$ are reached as follows.

\begin{lemma}\label{lem:tg-r-transitive}
If $B,B'\subset\bar{\mathcal Q}$ are subspaces of dimension at most $m$, isometric over $\F_q$, then $\bar{\mathsf g}B=B'$ for some $\bar{\mathsf g}\in G_v(\F_q)$.
\end{lemma}

\begin{proof}
By Witt's theorem $\gamma B=B'$ for some $\gamma\in\mathrm O(\bar{\mathcal Q})(\F_q)$. The image of $G_v(\F_q)$ in $\mathrm O(\bar{\mathcal Q})(\F_q)$ is the common kernel of the determinant and the spinor norm, with values in $\{\pm1\}$ and $\F_q^\times/\F_q^{\times2}$; so it suffices that the stabilizer of $B'$ maps onto $\{\pm1\}\times\F_q^\times/\F_q^{\times2}$. As $\dim B'^\perp\ge m+1$, $B'^\perp$ is not totally isotropic, and the reflection in an anisotropic vector of $B'^\perp$ preserves $B'$ and has determinant $-1$. If $B'$ is nondegenerate, one of $B'$, $B'^\perp$ is nondegenerate of dimension at least $2$, and the products of two reflections in its anisotropic vectors preserve $B'$ and have all spinor norms. Otherwise let $e\ne0$ lie in the radical of $B'$, let $B''$ be a complement of $\F_qe$ in $B'$, and $e^*\in B''^\perp$ isotropic with $(e,e^*)=1$, which exists as $e\notin B''$ and $e\in B''^\perp$. For $c\in\F_q^\times$ the isometry multiplying $e$ by $c$ and $e^*$ by $c^{-1}$ and fixing $\langle e,e^*\rangle^\perp$ preserves $B'$; it is the product of the reflections in $e-e^*$ and $e-ce^*$, so it has determinant $1$ and spinor norm $c$ modulo squares.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:tg-r-zero}
Suppose $r=0$, and let $\mathsf D_0=\mathsf C_1\perp\dots\perp\mathsf C_s$, $s\ge2$, with nondegenerate source subspaces $\mathsf C_i$ which Frobenius permutes, one of them of odd dimension. If $q$ is larger than a bound depending only on $m$, there are $\bar{\mathsf g}_v\in G_v(\F_q)$ and an isotropic $y\in\mathsf T_0$ such that every solution for $\mathsf C_1,\dots,\mathsf C_s$ and $\bar{\mathsf g}_v\mathsf D$ is a multiple of $z_y$; in particular none is invertible.
\end{lemma}

\begin{proof}
\emph{The choice.} Choose isotropic $y,y'\in\mathsf T_0$ over $\F_q$ with $(y,y')=1$, which exist as $\dim\mathsf T_0\ge4$, and put $\mathsf V'=\{y,y'\}^\perp$, of dimension $2m-1$ and containing $\mathsf D_0$, and $\mathsf A_0=\mathsf T_0\cap\mathsf V'$, of dimension $m-1$. For $w\in\mathsf V'$ let $u_w=1+yw$. In a Witt basis with $f_1=y$, $f_{-1}=y'$ and the other vectors in $\mathsf V'$, $u_w$ is the product of the commuting $u_{1b}(s_b)$ of \cref{lem:tg-r-spread}, $w=\sum_bs_bf_b$; so $u_w\in\operatorname{Spin}(\bar{\mathcal Q})$, $u_wu_{w'}=u_{w+w'}$ as $ywy=0$, and one computes that $u_w$ fixes $y$, maps $x'\in y^\perp$ to $x'+2(w,x')y$, and maps $y'$ to $y'-2w-2(w,w)y$. These last vectors are all the isotropic $y''$ with $(y,y'')=1$; so the stabilizer of $y$ in $\operatorname{SO}(\bar{\mathcal Q})$ is the product of the group $\mathcal N$ of the $u_w$, acting by conjugation, and of $\operatorname{SO}(\mathsf V')$, and the stabilizer of $y$ in $\operatorname{Spin}(\bar{\mathcal Q})$ consists of the $u_wx$, $w\in\mathsf V'$, $x\in\operatorname{Spin}(\mathsf V')$. As $r=0$, $\mathsf T$ is nondegenerate and has an isotropic vector over $\F_q$, which some $\bar{\mathsf g}_1\in G_v(\F_q)$ maps to a multiple of $y$ (\cref{lem:tg-r-transitive}). For $w\in\mathsf V'$ and $x\in\operatorname{Spin}(\mathsf V')$ over $\F_q$ we take $\bar{\mathsf g}_v=u_wx\bar{\mathsf g}_1$. Then $y\in\mathsf T_0\cap\bar{\mathsf g}_v\mathsf T$, so $z_y$ is a solution by \cref{lem:tg-r-letters}, and $z_y^2=(y,y)\upsilon^2=0$. So it suffices to choose $w$ and $x$ such that the solutions form a space of dimension at most $1$, that is, such that the linear system \eqref{eq:tg-r-star} in $z\in\End(S)$ for $\mathsf C_1,\dots,\mathsf C_s,\bar{\mathsf g}_v\mathsf D$ has rank at least $2^{2m}-1$.

\emph{Reduction to $\C$.} Over $\bar\F_q$, $\bar{\mathsf g}_1\mathsf T$ is nondegenerate of dimension $m+1$ and contains $y$; by Witt's theorem it is $\gamma\mathsf T_0$ for an isometry $\gamma$ fixing $y$, which may be taken of determinant $1$ after composing with a reflection in a vector of $(\bar{\mathsf g}_1\mathsf T)^\perp$; so $\bar{\mathsf g}_1\mathsf T=u_{w_1}x_1\mathsf T_0$ with $w_1\in\mathsf V'$ and $x_1\in\operatorname{Spin}(\mathsf V')$ over $\bar\F_q$, and $\bar{\mathsf g}_v\mathsf T=u_{w+xw_1}xx_1\mathsf T_0$, as $xu_{w_1}x^{-1}=u_{xw_1}$. For $w'\in\mathsf V'$ and $x'\in\operatorname{Spin}(\mathsf V')$ let $\Sigma(w',x')$ be the system for $\mathsf C_1,\dots,\mathsf C_s$ and $(u_{w'}x'\mathsf T_0)^\perp$. By Witt's theorem there is an isometry $\iota$ over $\bar\F_q$ from $\bar{\mathcal Q}$ onto the reduction of $\mathcal O_0^{2m+1}$, with the standard scalar product and standard basis $(e_j)$, mapping $\mathsf T_0$ to the span of $e_1,\dots,e_{m+1}$, the $\mathsf C_i$ to spans of consecutive further $e_j$, $y$ to $e_1+\sqrt{-1}\,e_2$ and $y'$ to $\frac12(e_1-\sqrt{-1}\,e_2)$, hence $\mathsf V'$ to the span $\mathsf X_0$ of $e_3,\dots,e_{2m+1}$; it carries $\Sigma(w',x')$ to the reduction of the same system over $\mathcal O_0$ at $(\iota w',\iota x'\iota^{-1})$, whose minors of size $2^{2m}-1$ are polynomials in a vector of $\mathsf X_0$ and in the entries of an element of $\operatorname{Spin}(\mathsf X_0)$ and of its inverse on the spin module of $\mathsf X_0$, of degree bounded in terms of $m$. As $\iota(w+xw_1)=\iota w+x^\iota\iota w_1$ and $\iota xx_1\iota^{-1}=x^\iota\,\iota x_1\iota^{-1}$, with $x^\iota=\iota x\iota^{-1}$, \cref{lem:tg-r-spread}\labelcref{it:sp-transfer} shows that, for $q$ larger than a bound depending only on the dimensions of the $\mathsf C_i$, hence only on $m$, it suffices to find complex $w'$, $x'$ for which the solutions of this system over $\C$ form a space of dimension at most $1$.

\emph{The complex position.} Now let everything be over $\C$, and let $V'_\R$, $\mathsf A_{0,\R}$, $\mathsf C_{i,\R}$ be the real spans of the standard vectors in $\mathsf V'$, $\mathsf A_0$, $\mathsf C_i$; $V'_\R$ is Euclidean, and $\mathsf V_y=y^\perp/y$ is identified with $\mathsf V'$. Apply \cref{lem:tg-r-gen}\labelcref{it:gen-real} to $V'_\R=\mathsf A_{0,\R}\perp\mathsf C_{1,\R}\perp\dots\perp\mathsf C_{s,\R}$, with $p=s+1\ge3$ summands of dimension at most $m-1$, and $d=m-1$. As $\operatorname{Spin}(V'_\R)$ acts transitively on the $(m-1)$-planes, and those meeting $\mathsf A_{0,\R}$ form a nowhere dense set, there is $x'\in\operatorname{Spin}(V'_\R)$ with $x'\mathsf A_{0,\R}\in\mathcal U'$ and $x'\mathsf A_0\cap\mathsf A_0=0$. Choose $w'\in V'_\R$ outside $\mathsf A_0+x'\mathsf A_0$, which has dimension at most $2m-2$, and put $\mathsf T'=u_{w'}x'\mathsf T_0$ and $\mathsf D'=\mathsf T'^\perp$.

(1) \emph{$\mathsf T_0\cap\mathsf T'=\C y$.} As $x'$ fixes $y$ and $y'$, $\mathsf T_0=\C y\oplus\C y'\oplus\mathsf A_0$ and
\[
\mathsf T'=\C y\oplus\C(y'-2w'-2(w',w')y)\oplus\{a+2(w',a)y:a\in x'\mathsf A_0\}.
\]
A vector of both has the same coefficient $c$ at $y'$ in the two descriptions, its product with $y$; comparing components in $\mathsf V'$ gives $2cw'\in\mathsf A_0+x'\mathsf A_0$, so $c=0$, and then the component lies in $\mathsf A_0\cap x'\mathsf A_0=0$.

(2) \emph{Generation.} Let $\Delta$ be the group generated by the $[\mathsf C_i]\upsilon^{\dim\mathsf C_i}$ and by $[\mathsf D']\upsilon^m$, nonzero multiples of elements of $\operatorname{Spin}(\mathcal Q_\C)$, acting on $\mathcal Q_\C$ as $\pm\sigma_{\mathsf C_i}$ and $\pm\sigma_{\mathsf D'}$; as $y\perp\mathsf C_i,\mathsf D'$, they map $y$ to $\pm y$. So the identity component $\mathcal G$ of the Zariski closure of the image of $\Delta$ in $\operatorname{SO}(\mathcal Q_\C)$ fixes $y$, and lies in the stabilizer $\mathcal P=\mathcal N\operatorname{SO}(\mathsf V')$ of $y$, which acts on $\mathsf V_y$ through $\operatorname{SO}(\mathsf V')$, with kernel $\mathcal N$. On $\mathsf V_y$ the generators act as $\pm\sigma_{\mathsf C_i}$ and $\pm\sigma_{x'\mathsf A_0}$, since $\mathsf D'\subset y^\perp$ has image the orthogonal of $x'\mathsf A_0$, the image of $\mathsf T'\cap y^\perp$; and $\sigma_{\mathsf A_0}=\pm\prod_i\sigma_{\mathsf C_i}$ there. So the image of $\Delta$ in $\mathrm O(\mathsf V_y)$ contains the group $\Delta_{x'\mathsf A_0}$ of \cref{lem:tg-r-gen}\labelcref{it:gen-real} up to signs; the closure of the latter contains $\operatorname{SO}(V'_\R)$, which is Zariski dense in $\operatorname{SO}(\mathsf V')$, and so $\mathcal G$ maps onto $\operatorname{SO}(\mathsf V')$. Now $\mathcal G\cap\mathcal N$ is a closed subgroup of the vector group $\mathcal N\cong\mathsf V'$, hence a subspace, stable under $\operatorname{SO}(\mathsf V')$, which acts on it as on $\mathsf V'$; so it is $0$ or $\mathcal N$. If it were $0$, $\mathcal G$ would be a Levi subgroup of $\mathcal P$, hence conjugate under $\mathcal N$ to $\operatorname{SO}(\mathsf V')$, that is, the stabilizer of $y$ and of an isotropic $y''$ with $(y,y'')=1$. Its fixed vectors would be $\C y\oplus\C y''$, whose isotropic lines are $\C y$ and $\C y''$. The image of $\Delta$ normalizes $\mathcal G$ and maps $y$ to $\pm y$, so each generator, acting as $\pm\sigma_B$ with $B=\mathsf C_i$ or $\mathsf D'$, maps $y''$ to $\pm y''$ with the same sign as $y$, and as $\sigma_By=-y$, $\sigma_By''=-y''$, so $y''\perp B$. Then $y''\in\mathsf T_0\cap\mathsf T'=\C y$, which contradicts $(y,y'')=1$. So $\mathcal G=\mathcal P$; it is connected and equal to its commutator subgroup, as $\operatorname{SO}(\mathsf V')$ is semisimple and has no nonzero fixed vector in $\mathcal N$. By \cref{lem:tg-r-tools}\labelcref{it:tt-proj}, a solution $Y$ commutes with the identity component of the preimage of $\mathcal P$ in $\operatorname{Spin}(\mathcal Q_\C)$, which contains $\operatorname{Spin}(\mathsf V')$ and the $u_w$.

(3) \emph{The solutions.} In the model $S$ of the set-up before \cref{lem:clifford}, with $f_1=y$ and $f_{-1}=y'$, $S=S'\oplus yS'$ with $S'=\Lambda^\bullet\langle f_2,\dots,f_m\rangle$, the spin module of $\mathsf V'$, and multiplication by $y$ maps $S'$ onto $yS'$ and commutes with $\mathrm{Cl}^0(\mathsf V')$. As $\operatorname{Spin}(\mathsf V')$ acts irreducibly on $S'$, its commutant in $\End(S)$ has dimension $4$; it contains the image of $\mathrm{Cl}(\langle y,y'\rangle)$, spanned by the independent operators $1,y,y',yy'$, so $Y=c_1+c_2y+c_3y'+c_4yy'$. For $w\in\mathsf V'$, $ywy=0$ and $yy'+y'y=2$ give $Y(yw)-(yw)Y=2(c_3+c_4y)w$, which vanishes as $Y$ commutes with $u_w$; for $w$ anisotropic this forces $c_3=c_4=0$. So $Y=c_1+c_2'z_y$, and for $\mathsf C_i$ of odd dimension $Y[\mathsf C_i]=-[\mathsf C_i]Y$, which $z_y$ satisfies, forces $c_1=0$.
\end{proof}

\begin{lemma}\label{lem:tg-r-quot}
Suppose $r\ge1$. Let $\mathsf D_0=\mathsf C_1\perp\dots\perp\mathsf C_s$ with nondegenerate source subspaces $\mathsf C_i$ which Frobenius permutes, put $\mathsf C_0=\mathsf T_0$, and let $\mathsf A=\mathsf A_0\perp\dots\perp\mathsf A_s$ be totally isotropic, with $\mathsf A_i\subset\mathsf C_i$ and Frobenius mapping $\mathsf A_i$ to $\mathsf A_j$ when it maps $\mathsf C_i$ to $\mathsf C_j$. Let $k'=m-\dim\mathsf A$ and $a_i=\dim\mathsf C_i-2\dim\mathsf A_i$. Suppose that $r\le\dim\mathsf A<m$; that $\mathsf A$ contains a subspace $\mathsf I'$ of dimension $r$, defined over $\F_q$, whose projection to each $\mathsf A_i$ is onto; that $1\le a_0\le k'$; and that at least two of $a_1,\dots,a_s$ are nonzero, at most one of them exceeds $k'$, and one of them is odd. If $q$ is larger than a bound depending only on $m$, there is $\bar{\mathsf g}_v\in G_v(\F_q)$ with no invertible solution for $\mathsf C_1,\dots,\mathsf C_s$ and $\bar{\mathsf g}_v\mathsf D$.
\end{lemma}

\begin{proof}
\emph{The choice.} Choose totally isotropic $\mathsf A_i^*\subset\mathsf C_i$ pairing perfectly with $\mathsf A_i$, compatibly with Frobenius as for the $\mathsf A_i$ (choose one for one $\mathsf C_i$ in each Frobenius orbit, over the field of definition of that $\mathsf C_i$, and transport it), and put $\mathsf A^*=\bigoplus_i\mathsf A_i^*$, $\mathsf C_i'=\mathsf C_i\cap(\mathsf A_i\oplus\mathsf A_i^*)^\perp$, of dimension $a_i$, and $\mathsf V'=(\mathsf A\oplus\mathsf A^*)^\perp=\mathsf C_0'\perp\dots\perp\mathsf C_s'$. These are defined over $\F_q$, and $\mathsf V'$, of dimension $2k'+1$, maps isometrically onto $\mathsf V_{\mathsf A}=\mathsf A^\perp/\mathsf A$. Let $j_1=\dim\mathsf A-r$, let $e_1,\dots,e_{j_1}$ be a basis over $\F_q$ of a complement $\mathsf F$ of $\mathsf I'$ in $\mathsf A$, and $e_1^*,\dots,e_{j_1}^*$ the basis of $\mathsf A^*\cap\mathsf I'^\perp$ with $(e_i,e_j^*)=\delta_{ij}$. For $c_1,\dots,c_{j_1}\in\F_q^\times$ and a nondegenerate $\mathsf P_2\subset\mathsf V'$ of dimension $k'$ over $\F_q$, the subspace $\mathsf I'\oplus\langle e_i+c_ie_i^*\rangle\oplus\mathsf P_2$ has dimension $m$ and radical $\mathsf I'$, and its quotient by $\mathsf I'$ is isometric to $\langle2c_1,\dots,2c_{j_1}\rangle\perp\mathsf P_2$. Choosing $c_1$ if $j_1\ge1$, and $\mathsf P_2$ if $j_1=0$, we make this quotient isometric to $\mathsf D/\mathsf I$ over $\F_q$, and \cref{lem:tg-r-transitive} gives $\bar{\mathsf g}_1\in G_v(\F_q)$ mapping $\mathsf D$ onto the subspace. For $x\in\operatorname{Spin}(\mathsf V')$ over $\F_q$ we take $\bar{\mathsf g}_v=x\bar{\mathsf g}_1$; as $x$ fixes $\mathsf A\oplus\mathsf A^*$ pointwise, $\bar{\mathsf g}_v\mathsf D=\mathsf I'\oplus\langle e_i+c_ie_i^*\rangle\oplus x\mathsf P_2$. Let $\mathsf P$ be the image of $x\mathsf P_2$ in $\mathsf V_{\mathsf A}$, and $\mathsf C_i''$ that of $\mathsf C_i'$.

\emph{The algebra.} Let $z$ be an invertible solution. Put $\Psi=\prod_i(e_i+c_ie_i^*)\cdot[x\mathsf P_2]$, invertible in $\mathrm{Cl}$; $[\bar{\mathsf g}_v\mathsf D]$ is a multiple of $[\mathsf I']\Psi$, and $\Psi$ commutes with $[\mathsf I']$ up to sign, its vectors being orthogonal to $\mathsf I'$. So $[\bar{\mathsf g}_v\mathsf D]$ has image $[\mathsf I']S=S_{\mathsf I'}$ and kernel $\Psi^{-1}\mathsf I'S=\mathsf I'S$ (\cref{lem:tg-r-tools}\labelcref{it:tt-comp}), and $z$, which commutes with $[\bar{\mathsf g}_v\mathsf D]$ up to sign, preserves both. For $i\ge1$, $z$ commutes up to sign with $[\mathsf C_i]$, which conjugates vectors by $\pm\sigma_i$, $\sigma_i=\sigma_{\mathsf C_i}$; so $z$ preserves $[\mathsf C_i]S_{\mathsf I'}=S_{\sigma_i\mathsf I'}$ and $[\mathsf C_i]\mathsf I'S=(\sigma_i\mathsf I')S$. On $\mathsf A$, $\frac12(1+\sigma_i)$ is the projection onto $\mathsf A_i$; so $\mathsf I'+\sigma_i\mathsf I'\supset\mathsf A_i$ for $i\ge1$, and then $\mathsf I'+\sum_{i\ge1}\sigma_i\mathsf I'$ also contains the projection of $\mathsf I'$ to $\mathsf A_0$, which is $\mathsf A_0$, and it is $\mathsf A$. Hence $z$ preserves $S_{\mathsf A}=S_{\mathsf I'}\cap\bigcap_{i\ge1}S_{\sigma_i\mathsf I'}$ and $\mathsf AS=\mathsf I'S+\sum_{i\ge1}(\sigma_i\mathsf I')S$, which are the image and the kernel of $[\mathsf A]$. Let $Y_1$ be the restriction of $z$ to $S_{\mathsf A}$, which is invertible, and $Y_2$ the endomorphism of $S_{\mathsf A}$ with $Y_2([\mathsf A]s)=[\mathsf A]zs$ for $s\in S$.

By \cref{lem:tg-r-tools}\labelcref{it:tt-comp}, $S_{\mathsf A}$ is a spin module for $\mathsf V_{\mathsf A}=\mathsf C_0''\perp\dots\perp\mathsf C_s''$. For $i\ge1$, $\mathsf A=(\mathsf A\cap\mathsf C_i)\perp(\mathsf A\cap\mathsf C_i^\perp)$, so by \labelcref{it:tt-pair} $[\mathsf C_i]$ preserves $S_{\mathsf A}$ and acts on it as a nonzero multiple of $[\mathsf C_i'']$; and $[\mathsf C_i][\mathsf A]=\pm[\mathsf A][\mathsf C_i]$, as $\sigma_i\mathsf A=\mathsf A$. So $Y_1$ satisfies $Y[\mathsf C_i'']=(-1)^{a_i}[\mathsf C_i'']Y$ for $i\ge1$, and so does $Y_2$, as $Y_2[\mathsf C_i][\mathsf A]s=\pm[\mathsf A]z[\mathsf C_i]s=\pm(-1)^{a_i}[\mathsf A][\mathsf C_i]zs=(-1)^{a_i}[\mathsf C_i][\mathsf A]zs$ with the same sign $\pm$ twice.

Let $\Xi$ be the restriction to $S_{\mathsf A}$ of $[\mathsf F]\Psi^{-1}$, $[\mathsf F]=e_1\cdots e_{j_1}$. For $s\in S_{\mathsf A}$, which the $e_i$ kill, $(e_{j_1}+c_{j_1}e_{j_1}^*)\cdots(e_1+c_1e_1^*)s=c_1\cdots c_{j_1}e_{j_1}^*\cdots e_1^*s$, as $e_j$ anticommutes with $e_i^*$ for $i\ne j$, and $e_1\cdots e_{j_1}e_{j_1}^*\cdots e_1^*s=2^{j_1}s$, as $e_je_j^*=2-e_j^*e_j$. Since $(e_i+c_ie_i^*)^{-1}=(e_i+c_ie_i^*)/2c_i$ and $[x\mathsf P_2]$ commutes up to sign with the $e_i$ and $e_i^*$, $\Xi$ is a nonzero multiple of the restriction of $[x\mathsf P_2]^{-1}$, which acts on $S_{\mathsf A}$ as a nonzero multiple of $[\mathsf P]^{-1}$ by \labelcref{it:tt-comp}. On the other hand, for $s\in S_{\mathsf A}\subset S_{\mathsf I'}$ write $s=[\mathsf I']\Psi s'$; then $zs=\pm[\mathsf I']\Psi zs'$, so that $\Xi zs=\pm[\mathsf F][\mathsf I']zs'=\pm[\mathsf A]zs'=\pm Y_2([\mathsf A]s')$ while $\Xi s=\pm[\mathsf A]s'$, with signs depending only on $j_1$, $r$ and $m$. Hence $\Xi Y_1=\pm Y_2\Xi$, so $Y_2$ is a multiple of $[\mathsf P]^{-1}Y_1[\mathsf P]$, and its equations become $Y_1[\sigma_{\mathsf P}\mathsf C_i'']=(-1)^{a_i}[\sigma_{\mathsf P}\mathsf C_i'']Y_1$ for $i\ge1$. Thus the invertible $Y_1$ is a nonzero solution of the system of \cref{lem:tg-r-gen}\labelcref{it:gen-spin} for $\mathsf V_{\mathsf A}$, its summands $\mathsf C_i''\ne0$ (for those that vanish, $[\sigma_{\mathsf P}\mathsf C_i'']$ is a scalar) and the nondegenerate $k'$-plane $\mathsf P$.

\emph{Spreading.} It remains to choose $x$ over $\F_q$ such that this system on $\End(S_{\mathsf A})$ has only the solution $0$; identifying $\mathsf V_{\mathsf A}$ with $\mathsf V'$, this is the nonvanishing of one of its maximal minors. By Witt's theorem there is an isometry $\iota$ over $\bar\F_q$ from $\mathsf V'$ onto the reduction of $\mathsf X_0=\mathcal O_0^{2k'+1}$, with the standard scalar product and basis, mapping the $\mathsf C_i'$ to spans of consecutive standard vectors and $\mathsf P_2$ to $x_1\mathsf P^\circ$, with $\mathsf P^\circ$ the span of the first $k'$ standard vectors and $x_1\in\operatorname{Spin}(\mathsf X_0)$ over $\bar\F_q$; it carries the system for $x\mathsf P_2$ to the reduction of the same system over $\mathcal O_0$ for the plane $x^\iota x_1\mathsf P^\circ$, $x^\iota=\iota x\iota^{-1}$. By \cref{lem:tg-r-gen}\labelcref{it:gen-spin}, the hypotheses on the $a_i$ being those of that lemma, some maximal minor of the system over $\mathcal O_0$ for the planes $x'\mathsf P^\circ$, a polynomial in the entries of $x'^{\pm1}$ of degree bounded in terms of $m$, does not vanish at some complex $x'$; and \cref{lem:tg-r-spread}\labelcref{it:sp-transfer} gives $x$, for $q$ larger than a bound depending only on $k'$ and the $a_i$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:tg-r-trace}
Let $B\subset\mathcal D_t$ be a subspace as in \cref{lem:tg-r-letters}\textup{(b)}, of dimension $b$ with $0<b<m$ and $m+b$ odd; let $d_B=\dim(\bar B\cap\mathsf I)$ and $e_B=b-d_B$, and suppose that $k-e_B\le(m-b-1)/2$. If $q$ is larger than a bound depending only on $m$, there is $\bar{\mathsf g}_v\in G_v(\F_q)$ with no invertible solution for $\mathsf D_0$, $\bar{\mathsf g}_v\mathsf D$ and $\bar{\mathsf g}_v\bar B$.
\end{lemma}

\begin{proof}
\emph{The choice.} Put $p_1=(m+1-b)/2$ and $p_2=(m-b-1)/2-(k-e_B)\ge0$. Choose over $\F_q$ totally isotropic $\mathsf U_1\subset\mathsf T_0$ and $\mathsf U_2\subset\mathsf D_0$ of dimensions $p_1\le\lfloor m/2\rfloor$ and $p_2\le\lfloor(m-2)/2\rfloor$, totally isotropic $\mathsf U_1^*\subset\mathsf T_0$ and $\mathsf U_2^*\subset\mathsf D_0$ pairing perfectly with them, and put $\mathsf U=\mathsf U_1\oplus\mathsf U_2$, $\mathsf U^*=\mathsf U_1^*\oplus\mathsf U_2^*$, $\mathsf T_0''=\mathsf T_0\cap(\mathsf U_1\oplus\mathsf U_1^*)^\perp$ and $\mathsf D_0''=\mathsf D_0\cap(\mathsf U_2\oplus\mathsf U_2^*)^\perp$, of dimensions $b$ and $d_B+2k+1-e_B$. Choose over $\F_q$ a nondegenerate $\mathsf Y_1\subset\mathsf T_0''$ of dimension $d_B$, a nondegenerate $\mathsf Y_2\subset\mathsf D_0''$ and a linear bijection $\gamma\colon\mathsf Y_1\to\mathsf Y_2$ with $(\gamma a,\gamma a')=-(a,a')$, possible as $d_B<\dim\mathsf D_0''$. The subspaces $\mathsf Y^\pm=\{a\pm\gamma a:a\in\mathsf Y_1\}$ are totally isotropic, and $(a+\gamma a,a'-\gamma a')=2(a,a')$, so they pair perfectly. Put $\mathsf I'=\mathsf U\oplus\mathsf Y^+$, totally isotropic of dimension $p_1+p_2+d_B=m-k=r$, $\mathsf I'^*=\mathsf U^*\oplus\mathsf Y^-$, $\mathsf T_0^\flat=\mathsf T_0''\cap\mathsf Y_1^\perp$, $\mathsf D_0^\flat=\mathsf D_0''\cap\mathsf Y_2^\perp$, of dimension $2k+1-e_B$, and $\mathsf V''=(\mathsf I'\oplus\mathsf I'^*)^\perp=\mathsf T_0^\flat\perp\mathsf D_0^\flat$, of dimension $2k+1$; then $\mathsf I'^\perp=\mathsf I'\oplus\mathsf V''$, and we identify $\mathsf I'^\perp/\mathsf I'$ with $\mathsf V''$.

\cref{lem:tg-r-transitive} gives $\bar{\mathsf g}_1\in G_v(\F_q)$ with $\bar{\mathsf g}_1\mathsf I=\mathsf I'$. Take a Witt basis $f_{\pm1},\dots,f_{\pm r}$ of $\mathsf I'\oplus\mathsf I'^*$ over $\F_q$, with $f_1,\dots,f_r$ in $\mathsf I'$, the first $p_1+p_2$ of them in $\mathsf U$ and the others in $\mathsf Y^+$, and $f_{-1},\dots,f_{-r}$ in $\mathsf I'^*$. For a linear map $\lambda\colon\mathsf U\to\mathsf Y^+$ over $\F_q$, with matrix $(\lambda_{ij})$ in these bases, the product $x_\lambda$ of the $u_{i,-j}(\lambda_{ij}/2)$ of \cref{lem:tg-r-spread} lies in $G_v(\F_q)$, preserves $\mathsf I'$ and $\mathsf I'^*$, acts on $\mathsf I'$ as the identity on $\mathsf Y^+$ and as $1+\lambda$ on $\mathsf U$, and fixes $\mathsf V''$ pointwise. For $x\in\operatorname{Spin}(\mathsf V'')$ over $\F_q$ we take $\bar{\mathsf g}_v=xx_\lambda\bar{\mathsf g}_1$. Then $\bar{\mathsf g}_v\mathsf I=\mathsf I'$, $\mathsf P:=\bar{\mathsf g}_v(\bar B\cap\mathsf I)$ is $(1+\lambda)\mathsf P_1$ with $\mathsf P_1=\bar{\mathsf g}_1(\bar B\cap\mathsf I)$, and the image $B'$ of $\bar{\mathsf g}_v\bar B$ in $\mathsf V''$ is $xB'_1$, with $B'_1$ the image of $\bar{\mathsf g}_1\bar B$, as $x_\lambda$ acts trivially on $\mathsf I'^\perp/\mathsf I'$. We choose $\lambda$ and $x$ so that
\[
\text{(i) }\mathsf P\cap\mathsf U=0,\qquad\text{(ii) }B'\cap\mathsf D_0^\flat=0.
\]
Condition (i) is the nonvanishing of a polynomial of degree at most $d_B$ in the $\lambda_{ij}$, which does not vanish identically over $\bar\F_q$: let $\mathsf P_0=\mathsf P_1\cap\mathsf U$, let $\mathsf P'$ be a complement of $\mathsf P_0$ in $\mathsf P_1$ containing $\mathsf P_1\cap\mathsf Y^+$, and $\mathsf J$ the projection of $\mathsf P'$ to $\mathsf Y^+$ along $\mathsf U$, of dimension $\dim\mathsf P'$. If $p\in\mathsf P'$ has projection $p_{\mathsf U}$ to $\mathsf U$ in $\mathsf P_0$, then $p-p_{\mathsf U}\in\mathsf P_1\cap\mathsf Y^+\subset\mathsf P'$, so $p_{\mathsf U}\in\mathsf P'\cap\mathsf P_0=0$; hence there is $\lambda$, zero on the projection of $\mathsf P'$ to $\mathsf U$, mapping $\mathsf P_0$ onto a complement of $\mathsf J$ in $\mathsf Y^+$, and $(1+\lambda)\mathsf P_1$ then projects onto $\mathsf Y^+$, so it meets $\mathsf U$ trivially. So for $q>d_B$ there is $\lambda$ over $\F_q$ satisfying (i). If $k=0$, then $e_B=0$, so $B'=0$ and (ii) holds with $x=1$. If $k\ge1$, condition (ii) is the nonvanishing of a polynomial in the entries of $x^{\pm1}$ of degree bounded in terms of $m$. It holds for some $x$ over $\bar\F_q$ by \cref{lem:tg-r-spread}\labelcref{it:sp-graph}, as $B'_1$ and the nondegenerate $\mathsf D_0^\flat$ have dimensions $e_B$ and $2k+1-e_B$ in $\mathsf V''$, and $e_B\le\dim(\mathsf D/\mathsf I)=k$; so by \labelcref{it:sp-int} with $\mathsf X=\mathsf V''$ it holds for some $x$ over $\F_q$.

\emph{The algebra.} Let $z$ be an invertible solution. As $\bar{\mathsf g}_v\mathsf D$ has radical $\mathsf I'$, $[\bar{\mathsf g}_v\mathsf D]$ is a multiple of $[\mathsf I'][\tilde D]$ with $[\tilde D]$ invertible, $\tilde D$ a complement of $\mathsf I'$; so its image is $S_{\mathsf I'}$, which $z$ preserves. As $\mathsf P\subset\mathsf I'$ lies in the radical of $\bar{\mathsf g}_v\bar B$, $[\bar{\mathsf g}_v\bar B]$ is a multiple of $[\mathsf P][\tilde B]$, $\tilde B$ a complement of $\mathsf P$ in $\bar{\mathsf g}_v\bar B$. Let $\Psi=[\bar{\mathsf g}_v\bar B][\mathsf D_0]$; as $m+b$ is odd, $z\Psi=-\Psi z$.

We compute $\Psi$ on $S_{\mathsf U}$, a spin module for $\mathsf U^\perp/\mathsf U$, which we identify with $(\mathsf U\oplus\mathsf U^*)^\perp=\mathsf Y\perp\mathsf V''$, $\mathsf Y=\mathsf Y_1\perp\mathsf Y_2$ (\cref{lem:tg-r-tools}\labelcref{it:tt-comp}). As $\mathsf U=\mathsf U_2\perp\mathsf U_1$ with $\mathsf U_2\subset\mathsf D_0$ and $\mathsf U_1\perp\mathsf D_0$, $[\mathsf D_0]$ acts on $S_{\mathsf U}$ as a nonzero multiple of $[\mathsf Y_2\perp\mathsf D_0^\flat]=[\mathsf Y_2][\mathsf D_0^\flat]$, by \labelcref{it:tt-pair}. The subspaces $\mathsf P$ and $\tilde B$ lie in $\mathsf I'^\perp\subset\mathsf U^\perp$ and meet $\mathsf U$ trivially, by (i) and as $\bar{\mathsf g}_v\bar B\cap\mathsf I'=\mathsf P$; by \labelcref{it:tt-comp} $[\mathsf P]$ and $[\tilde B]$ act on $S_{\mathsf U}$ as the elements $[\,\cdot\,]$ of their images, which are $\mathsf Y^+$ and a subspace of $\mathsf Y^+\oplus\mathsf V''$ with projection $B'$ to $\mathsf V''$; so $[\bar{\mathsf g}_v\bar B]$ acts on $S_{\mathsf U}$ as a nonzero multiple of $[\mathsf Y^+\oplus B']=[\mathsf Y^+][B']$. Hence on $S_{\mathsf U}$, $\Psi$ is a nonzero multiple of $[\mathsf Y^+][\mathsf Y_2]\cdot[B'][\mathsf D_0^\flat]$. Now $S_{\mathsf I'}$ is the common kernel in $S_{\mathsf U}$ of the vectors of $\mathsf Y^+$, a spin module for $\mathsf V''$ on which $\mathrm{Cl}^0(\mathsf V'')$ acts as its full endomorphism algebra. The even element $[\mathsf Y^+][\mathsf Y_2]$ of $\mathrm{Cl}(\mathsf Y)$ commutes with $\mathrm{Cl}^0(\mathsf V'')$; $[\mathsf Y_2]$ maps $S_{\mathsf I'}$ onto the common kernel of the vectors of $\sigma_{\mathsf Y_2}\mathsf Y^+=\mathsf Y^-$, and $[\mathsf Y^+]$ maps the latter injectively into $S_{\mathsf I'}$, as one sees in a Witt basis of $\mathsf Y$ with $\mathsf Y^+$ and $\mathsf Y^-$ spanned by the $f_j$ and the $f_{-j}$. So $[\mathsf Y^+][\mathsf Y_2]$ acts on $S_{\mathsf I'}$ as a nonzero scalar, and $\Psi$ maps $S_{\mathsf I'}$ to itself, acting there as a nonzero multiple of $[B'][\mathsf D_0^\flat]$. As $\dim B'+\dim\mathsf D_0^\flat=2k+1$, (ii) and \labelcref{it:tt-trace} show that its trace is nonzero, while \labelcref{it:tt-sign}, with $S'=S_{\mathsf I'}$, shows that it is $0$.\enlargethispage{\baselineskip}
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:tg-r-oneline}
Suppose that $m$ is odd, $r=m-1$ and $\mathcal D_0^P\ne0$. If $q$ is larger than a bound depending only on $m$, there is $\bar{\mathsf g}_v\in G_v(\F_q)$ with no invertible solution for the source and target subspaces.
\end{lemma}

\begin{proof}
The space $\mathcal D_t^P$ is defined over $\Q_q$ and has the dimension of $\mathcal D_0^P$; let $f$ be a nonzero vector of it over $\Q_q$, primitive in $\mathcal Q_{\Z_q}$, with reduction $\bar f\in\mathsf D$. The line $\Q_qf$ and $f^\perp\cap\mathcal D_t$, the sum of the cells of $\mathcal D_t$ not in $\mathcal D_t^P$ and of $f^\perp\cap\mathcal D_t^P$, are as in \cref{lem:tg-r-letters}\textup{(b)}, of dimensions $1$ and $m-1$. As $r=m-1$, $\mathsf D/\mathsf I$ is a line.

(1) \emph{$\bar f$ isotropic.} Then $\bar f\in\mathsf I$. Choose isotropic $y,y'\in\mathsf T_0$ over $\F_q$ with $(y,y')=1$, put $\mathsf V'=\{y,y'\}^\perp\supset\mathsf D_0$, and let $\bar{\mathsf g}_1\in G_v(\F_q)$ map $\bar f$ to a multiple of $y$ (\cref{lem:tg-r-transitive}). As $\bar f\in\mathsf I$, $\bar{\mathsf g}_1\mathsf D\subset y^\perp=\F_qy\oplus\mathsf V'$ contains $y$, so it is $\F_qy\oplus\mathsf C$ with $\mathsf C=\bar{\mathsf g}_1\mathsf D\cap\mathsf V'$ of dimension $m-1$. For $x\in\operatorname{Spin}(\mathsf V')$ over $\F_q$ take $\bar{\mathsf g}_v=x\bar{\mathsf g}_1$, so that $\bar{\mathsf g}_v\bar f\in\F_qy$ and $\bar{\mathsf g}_v\mathsf D=\F_qy\oplus x\mathsf C$. We choose $x$ with $x\mathsf C\cap\mathsf D_0=0$, a polynomial condition on $x$ of degree bounded in terms of $m$; it holds for some $x$ over $\bar\F_q$ by \cref{lem:tg-r-spread}\labelcref{it:sp-graph}, $\mathsf D_0$ being nondegenerate of dimension $m$ in $\mathsf V'$, of dimension $2m-1$, and so for some $x$ over $\F_q$ by \labelcref{it:sp-int}. Let $z$ be an invertible solution. Then $zy=-yz$, so $z$ preserves $yS=S_y$, the common kernel of the multiples of $y$. As $[\bar{\mathsf g}_v\mathsf D]$ is a multiple of $[x\mathsf C]y$, $z[x\mathsf C]y=(-1)^m[x\mathsf C]yz=(-1)^{m-1}[x\mathsf C]zy$, so $z[x\mathsf C]=(-1)^{m-1}[x\mathsf C]z$ on $S_y$, a spin module for $y^\perp/y\cong\mathsf V'$, on which $[x\mathsf C]$ and $[\mathsf D_0]$ act as the elements $[x\mathsf C]$ and $[\mathsf D_0]$ of $\mathrm{Cl}(\mathsf V')$ (\cref{lem:tg-r-tools}\labelcref{it:tt-comp}). As $z[\mathsf D_0]=(-1)^m[\mathsf D_0]z$, \labelcref{it:tt-sign} gives $\Tr_{S_y}([x\mathsf C][\mathsf D_0])=0$, while \labelcref{it:tt-trace} gives $\ne0$, as $\dim x\mathsf C+\dim\mathsf D_0=2m-1$ and $x\mathsf C\cap\mathsf D_0=0$.

(2) \emph{$\bar f$ anisotropic.} Then $\mathsf D=\F_q\bar f\perp\mathsf I$, and the reduction of $f^\perp\cap\mathcal D_t$, which lies in $\bar f^\perp\cap\mathsf D=\mathsf I$ and has dimension $m-1$, is $\mathsf I$; so $\bar{\mathsf g}_v\mathsf I$ is a target subspace for every $\bar{\mathsf g}_v$, of even dimension. Let $f_0\in\bar{\mathcal D}{}_0^P$ be anisotropic over $\F_q$, which exists as $\bar{\mathcal D}{}_0^P$ is nondegenerate by \labelcref{it:C-blocks}, and $\mathsf C_2=f_0^\perp\cap\mathsf D_0$, of dimension $m-1$; the line $\F_qf_0$ and $\mathsf D_0$ are source subspaces. Choose over $\F_q$ totally isotropic $\mathsf A_{\mathsf T}\subset\mathsf T_0$ of dimension $(m-1)/2$ and $\mathsf A_{\mathsf C}\subset\mathsf C_2$ of dimension $(m-3)/2$, put $\mathsf A=\mathsf A_{\mathsf T}\perp\mathsf A_{\mathsf C}$, of dimension $m-2$, choose totally isotropic $\mathsf A_{\mathsf T}^*\subset\mathsf T_0$ and $\mathsf A_{\mathsf C}^*\subset\mathsf C_2$ pairing perfectly with $\mathsf A_{\mathsf T}$ and $\mathsf A_{\mathsf C}$, and let $\mathsf V'''$ be the orthogonal of $\mathsf A\oplus\mathsf A_{\mathsf T}^*\oplus\mathsf A_{\mathsf C}^*$, of dimension $5$, and $\mathsf C_4=\mathsf D_0\cap\mathsf V'''$, of dimension $3$, which contains $f_0$. \cref{lem:tg-r-transitive} gives $\bar{\mathsf g}_1\in G_v(\F_q)$ mapping a hyperplane of $\mathsf I$ over $\F_q$ onto $\mathsf A$. Then $\bar{\mathsf g}_1\mathsf I=\mathsf A\oplus\F_qw_1$ and $\bar{\mathsf g}_1\mathsf D=\mathsf A\oplus\mathsf C_3$, with $w_1\in\mathsf V'''$ isotropic and $\mathsf C_3\subset\mathsf V'''$ of dimension $2$, as both lie in $\mathsf A^\perp=\mathsf A\oplus\mathsf V'''$ and contain $\mathsf A$. For $x\in\operatorname{Spin}(\mathsf V''')$ over $\F_q$ take $\bar{\mathsf g}_v=x\bar{\mathsf g}_1$, so that $\bar{\mathsf g}_v\mathsf I=\mathsf A\oplus\F_qxw_1$ and $\bar{\mathsf g}_v\mathsf D=\mathsf A\oplus x\mathsf C_3$. We choose $x$ with (i) $(f_0,xw_1)\ne0$ and (ii) $x\mathsf C_3\cap\mathsf C_4=0$; over $\bar\F_q$ each holds on a nonempty open subset of the irreducible $\operatorname{Spin}(\mathsf V''')$, (i) as the isotropic vectors span $\mathsf V'''$, (ii) by \cref{lem:tg-r-spread}\labelcref{it:sp-graph}, $\mathsf C_4$ being nondegenerate of dimension $3$ in $\mathsf V'''$; so both hold on a nonempty open subset, and \labelcref{it:sp-int} gives $x$ over $\F_q$.

Let $z$ be an invertible solution. Then $zf_0=-f_0z$ and $z[\bar{\mathsf g}_v\mathsf I]=[\bar{\mathsf g}_v\mathsf I]z$, so $z$ anticommutes with $f_0[\bar{\mathsf g}_v\mathsf I]-[\bar{\mathsf g}_v\mathsf I]f_0=2\iota_{f_0}[\bar{\mathsf g}_v\mathsf I]$, by \eqref{eq:tg-r-cliff} with $d=m-1$ even. Computing with a basis of $\bar{\mathsf g}_v\mathsf I$ formed by one of $\mathsf A\subset f_0^\perp$ and by $xw_1$, $\iota_{f_0}[\bar{\mathsf g}_v\mathsf I]=\pm(f_0,xw_1)[\mathsf A]$, so $z[\mathsf A]=-[\mathsf A]z$ by (i), and $z$ preserves the image $S_{\mathsf A}$ of $[\mathsf A]$, a spin module for $\mathsf A^\perp/\mathsf A\cong\mathsf V'''$. As $[\bar{\mathsf g}_v\mathsf D]$ is a multiple of $[x\mathsf C_3][\mathsf A]$ and $z[\bar{\mathsf g}_v\mathsf D]=-[\bar{\mathsf g}_v\mathsf D]z$, $z[x\mathsf C_3][\mathsf A]=[x\mathsf C_3]z[\mathsf A]$, so $z$ commutes with $[x\mathsf C_3]$ on $S_{\mathsf A}$, where $[x\mathsf C_3]$ acts as the element $[x\mathsf C_3]$ of $\mathrm{Cl}(\mathsf V''')$. As $\mathsf A=(\mathsf A\cap\mathsf D_0)\perp(\mathsf A\cap\mathsf T_0)$, $[\mathsf D_0]$ preserves $S_{\mathsf A}$ and acts on it as a nonzero multiple of $[\mathsf C_4]$ (\cref{lem:tg-r-tools}\labelcref{it:tt-pair}), and $z$ anticommutes with it. By \labelcref{it:tt-sign} the trace of $[x\mathsf C_3][\mathsf C_4]$ on $S_{\mathsf A}$ is $0$, and by \labelcref{it:tt-trace} and (ii) it is not.
\end{proof}

\begin{proposition}\label{prop:tg-r-finite}
Let $\chi$ have constituent $a$, and let $v\in J_a$ be a factor of $G_i$ at which $(M_{a,v},\alpha_{\chi,v})$ has the shape \textup{(R)} of \cref{prop:tg-s-shapes}, with $m\ge3$. There is a bound $q_0(m)$, depending only on $m$, with the following property. Let $q>q_0(m)$ and the local data be as in \cref{lem:tg-integral}, and suppose that the source conditions \labelcref{it:C-T,it:C-blocks} hold at $q$. Then for every target datum $(\mathsf N_{\delta,v},\mathsf R_{\delta,v},\alpha_{\delta,v})$ as there with $\alpha_{\chi,v}(\mathsf R_{0,v})\subset\mathsf R_{0,v}$ and $\alpha_{\delta,v}(\mathsf R_{\delta,v})\subset\mathsf R_{\delta,v}$, there is $\bar{\mathsf g}_v\in G_v(\F_q)$ such that no invertible $z\in\End(\bar\Lambda_v)$ satisfies \eqref{eq:tg-r-impl}.
\end{proposition}

\begin{proof}
Let $q_0(m)$ be the largest of $m$ and the bounds of \cref{lem:tg-r-zero,lem:tg-r-quot,lem:tg-r-trace,lem:tg-r-oneline}. By \cref{lem:tg-r-letters} it suffices to find $\bar{\mathsf g}_v$ such that no invertible element of $\End(S)$ is a solution for some of the source and target subspaces. Recall that the cells of $\mathcal D_t$ and the space $\mathcal D_t^P$ have the dimensions of the cells of $\mathcal D_0$ and of $\mathcal D_0^P$, and that the totally isotropic subspaces chosen below over finite fields exist by the remark before \cref{lem:tg-r-transitive}.

If $\mathcal D_0^P\ne0$, then $\bar{\mathcal D}{}_0^P$ is nondegenerate by \labelcref{it:C-blocks}, so it contains an anisotropic vector $f_0$ over $\F_q$, and we use the source subspaces $\mathsf C_1=\F_qf_0$ and $\mathsf C_2=f_0^\perp\cap\mathsf D_0$, nondegenerate, defined over $\F_q$, of dimensions $1$ and $m-1$. If $\mathcal D_0^P=0$, we use the cells $\mathsf C_1,\dots,\mathsf C_s$ of $\mathsf D_0$; by \labelcref{it:R-dec} $s\ge2$, a cell of dimension $1$ is fixed pointwise, so the cells have dimension at least $2$, the odd ones at least $3$, and some cell has odd dimension. Let $s_1$ and $s_2$ be the numbers of cells of odd and of even dimension, so that $s_1\ge1$, $s_1+s_2\ge2$ and $s_1\equiv m$ modulo $2$. \Cref{tab:tg-r-cases} gives, for each case, the lemma that applies and, for \cref{lem:tg-r-quot}, the dimensions of the totally isotropic $\mathsf A_0\subset\mathsf T_0$ and $\mathsf A_i\subset\mathsf C_i$, with $j_0=\min(r,\lfloor m/2\rfloor)$ and $\mathsf A=\mathsf A_0\perp\dots\perp\mathsf A_s$. In its seventh line, for each Frobenius orbit of cells, of length $l_0$ say, $\mathsf A_i$ is chosen over $\F_{q^{l_0}}$ in one cell $\mathsf C_i$ of the orbit, which is defined over $\F_{q^{l_0}}$, and transported to the other cells of the orbit by the powers of Frobenius, so that $\mathsf A$ is defined over $\F_q$; and $k'$ is defined by $2k'+1=a_0+s_1+2s_2$ with $a_0=m+1-2\lfloor m/2\rfloor$, so that $\dim\mathsf A=m-k'$. In the other lines the $\mathsf A_i$ are defined over $\F_q$.

\begin{table}[ht]
\centering
\caption{The cases in the proof of \cref{prop:tg-r-finite}}\label{tab:tg-r-cases}
\begin{tabular}{@{}rlllll@{}}
\toprule
& $\mathcal D_0^P$ & $r$ & $\dim\mathsf A_0$ & $\dim\mathsf A_i$, $i\ge1$ & Lemma\\
\midrule
1 & $\ne0$ & $0$ & & & \labelcref{lem:tg-r-zero}\\
2 & $\ne0$ & $1\le r\le m-1$, and $r\ne m-1$ if $m$ is odd & $j_0$ & $0$, $r-j_0$ & \labelcref{lem:tg-r-quot}\\
3 & $\ne0$ & $r=m-1$, $m$ odd & & & \labelcref{lem:tg-r-oneline}\\
4 & $\ne0$ & $r=m$ & & & \labelcref{lem:tg-r-trace}\\
5 & $0$ & $0$ & & & \labelcref{lem:tg-r-zero}\\
6 & $0$ & $1\le r\le\lfloor m/2\rfloor$ & $r$ & $0$ & \labelcref{lem:tg-r-quot}\\
7 & $0$ & $\lfloor m/2\rfloor<r\le m-k'$ & $\lfloor m/2\rfloor$ & $\lfloor(\dim\mathsf C_i-1)/2\rfloor$ & \labelcref{lem:tg-r-quot}\\
8 & $0$ & $r>\lfloor m/2\rfloor$, $r>m-k'$ & & & \labelcref{lem:tg-r-trace}\\
\bottomrule
\end{tabular}
\end{table}

In the lines for \cref{lem:tg-r-zero} its hypotheses hold, $\mathsf C_1$, resp.\ some cell, having odd dimension. In those for \cref{lem:tg-r-quot} we check its hypotheses, with $\mathsf C_0=\mathsf T_0$, $a_i=\dim\mathsf C_i-2\dim\mathsf A_i$, and $\mathsf I'=\mathsf A$ in the second and sixth lines, where $k'=m-\dim\mathsf A=k$.

In the second line $r-j_0\le\lfloor(m-2)/2\rfloor$, so $\mathsf A_2$ exists; $a_1=1$ and $a_2=m-1-2(r-j_0)\ge1$, while $a_0=m+1-2j_0$ is $m+1-2r$, which lies between $1$ and $k=m-r$, if $j_0=r$, and is $1$ or $2$ as $m$ is even or odd, which is at most $k$ by the bound on $r$, if $j_0<r$.

In the sixth line $k\ge m/2$, $a_0=m+1-2r$ lies between $1$ and $k$, and the $a_i=\dim\mathsf C_i$, $i\ge1$, are nonzero, one of them odd, and at most one of them exceeds $k$, as their sum is $m$.

In the seventh line $a_0$ is $1$ for $m$ even and $2$ for $m$ odd, $a_i=1$ for the odd cells and $a_i=2$ for the even ones; from the conditions on $s_1,s_2$, $k'\ge a_0$, and $k'\ge2$ if $s_2\ge1$; so $1\le a_0\le k'$, the $a_i$, $i\ge1$, are nonzero, at most $2$, and at most $1$ unless $s_2\ge1$, so none exceeds $k'$, and those of the odd cells are odd.

It remains to find $\mathsf I'$ in the seventh line and to check the bound of \cref{lem:tg-r-trace} in the fourth and eighth. As $\dim\mathsf A_i\le\lfloor m/2\rfloor<r$ for all $i$, the $r$-dimensional subspaces of $\mathsf A$ projecting onto every $\mathsf A_i$ form a nonempty open subset of the Grassmannian over $\bar\F_q$. Fix an $r$-dimensional $\mathsf A'\subset\mathsf A$ and a complement $\mathsf A''$, both defined over $\F_q$; the graphs of the linear maps $\mathsf A'\to\mathsf A''$ form a dense open subset of the Grassmannian, so one of them lies in that subset, and for each $i$ some maximal minor of the projection to $\mathsf A_i$, in bases over $\bar\F_q$, does not vanish at it. The product of these minors is a nonzero polynomial in the entries of the map, of degree at most $\dim\mathsf A<m<q$; by induction on the number of variables it does not vanish at some point with coordinates in $\F_q$, as a nonzero polynomial in one variable of degree less than $q$ has fewer than $q$ roots; we take for $\mathsf I'$ the graph of the map at that point.

In the fourth line let $B$ be the sum of the cells of $\mathcal D_t$ not contained in $\mathcal D_t^P$ and of a hyperplane of $\mathcal D_t^P$ defined over $\Q_q$; then $b=m-1$, $m+b$ is odd and $k=0$.

In the eighth line let $B$ be a cell of $\mathcal D_t$ of odd dimension if $m$ is even, a cell of even dimension if $m$ is odd and $s_2\ge1$, and the sum of two cells of odd dimension if $m$ is odd and $s_2=0$, in which case $s_1\ge3$. Then $0<b<m$ and $m+b$ is odd; as $r>m-k'$, $k<k'$, so $2k+1\le2k'-1=a_0+s_1+2s_2-2$; and $m-b$, the sum of the dimensions of the other cells, is at least $3(s_1-1)+2s_2\ge s_1+2s_2-1$, resp.\ $3s_1+2(s_2-1)\ge s_1+2s_2$, resp.\ $3(s_1-2)\ge s_1$, which is in each case at least $a_0+s_1+2s_2-2\ge2k+1$. So in both lines $k-e_B\le k\le(m-b-1)/2$, as \cref{lem:tg-r-trace} requires.
\end{proof}

\subsection{Proof of \cref{thm:tw-good}}\label{sec:tg-proof}

Let $a$ be the constituent of $\chi_i$. As $\alpha_i$ is not the identity on $e_{\chi_i}Me_{\chi_i}$, \cref{lem:tg-slots}\labelcref{it:tg-slots-detect} gives a factor $v\in J_a$ with $\alpha_{\chi_i,v}\ne\mathrm{id}$. We fix one, and let $G_i$ be the $\Q$-simple factor of $\tilde G$ of which $v$ is a factor, and $F_i$ and $c_i$ as in \cref{lem:tg-integral}. They depend only on $C$, $M$, $t_0$ and the choices of \cref{sec:residual} made before the auxiliary primes.

\emph{The type of $R_{a,v}$.} By \cref{lem:tg-slots}\labelcref{it:tg-slots-torus} there is $\sigma$ with $m_{\sigma,v}\ne0$. By \cref{lem:active}\labelcref{it:active-ad}, $\operatorname{ad}m_{\sigma,v}$ has eigenvalues in $\{-1,0,1\}$ on $\Lie G_v$, and by \cref{lem:active}\labelcref{it:active-two} $m_{\sigma,v}$ has exactly two eigenvalues, which differ by $1$, on $R_{a,v}$; so $R_{a,v}$ lies in the set $\mathcal A(m_{\sigma,v})$ of \cref{lem:match-types}. By \cref{prop:tg-t-typeA}, $G_v$ is not of type $\mathrm A$. A group of type $\mathrm B_2$ is of type $\mathrm C_2$, and its spin module is the standard module. So one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item\label{it:tg-pf-classical} $R_{a,v}$ is the standard module of a group of type $\mathrm C_l$, $l\ge2$, or the vector module of a group of type $\mathrm D_l$, $l\ge5$; or $G_v$ is of type $\mathrm D_4$ and the $R_{a',v}$, for the constituents $a'$ with $v\in J_{a'}$, are isomorphic.
\item\label{it:tg-pf-spin} $R_{a,v}$ is the spin module of a group of type $\mathrm B_m$, $m\ge3$, or a half-spin module of a group of type $\mathrm D_l$, $l\ge5$; or $G_v$ is of type $\mathrm D_4$ and the $R_{a',v}$ are not all isomorphic.
\end{enumerate}
In case \labelcref{it:tg-pf-classical}, \cref{prop:tg-c-classical} shows that $G_v$ is of type $\mathrm C_2$, so that $G_v\cong\Sp_4$, as the standard module of $\Sp_4$ is faithful, and that $(M_{a,v},\alpha_{\chi_i,v})$ has the shape \textup{(P)} or \textup{(H)} of \cref{sec:tg-sp4}. In case \labelcref{it:tg-pf-spin}, \cref{prop:tg-s-shapes} shows that $G_v=\operatorname{Spin}(\mathcal Q)$ with $\dim\mathcal Q=2m+1$, $m\ge3$, that $R_{a,v}=S$, and that $(M_{a,v},\alpha_{\chi_i,v})$ has the shape \textup{(U)} of that proposition, treated in \cref{sec:tg-unitary}, or its shape \textup{(R)}, treated in \cref{sec:tg-real}.

\emph{The exceptional primes.} Let $\cS_i$ be the set of the primes that divide $c_i$ and, if $(M_{a,v},\alpha_{\chi_i,v})$ has the shape \textup{(R)}, also of the primes $q\le q_0(m)$, with $q_0(m)$ as in \cref{prop:tg-r-finite}, and of the primes $q\nmid c_i$ that split completely in $F_i$ and at which \labelcref{it:C-T} or \labelcref{it:C-blocks} fails for some embedding $\iota$ as in \cref{lem:tg-integral}. This set is finite. By \cref{lem:tg-integral}\labelcref{it:tg-int-base}, the spaces and lattices that \labelcref{it:C-T,it:C-blocks} concern are obtained along $\iota$ from data over $F_i$ and $\mathcal O_{F_i}[1/c_i]$ that do not depend on $q$, $\iota$ or the local data, as noted after \labelcref{it:C-blocks}. So $G_i$, $F_i$ and $\cS_i$ depend only on $C$, $M$, $t_0$ and the choices before the auxiliary primes.

\begin{proof}[Proof of \cref{thm:tw-good}]
Let $q\notin\cS_i$ be an admissible prime that splits completely in $F_i$, with local data $\mathsf e$, $\Lambda$, $\mathsf N_0$ for $i$ at $q$, $\iota\colon\Qbar\to\overline{\Q}_q$ an embedding that induces on $K_2$ the embedding of the local data, and $t$, $\delta$ and $g$ as in the theorem. By \cref{lem:tg-integral}\labelcref{it:tg-int-target} we may take $g\in G(\Qbar)$, which changes neither $\alpha_\delta$ nor $\mathsf N_\delta$, and we use the notation of \cref{lem:tg-integral}, with $\chi=\chi_i$. Put $\mathsf R_0=\mathsf N_0\cap\End(\Lambda)$ and $\mathsf R_\delta=\mathsf N_\delta\cap\End(\Lambda)$.

(1) \emph{If $\alpha_i(\mathsf R_0)\not\subset\mathsf R_0$ or $\alpha_\delta(\mathsf R_\delta)\not\subset\mathsf R_\delta$, every $\bar{\mathsf g}\in G_i(\F_q)$ has the property of the theorem.} Let $\mathsf g$ and $\mathsf u$ be as there, and suppose that $y\in\GL(\Lambda)$ satisfies the two equations. For $e\in\mathsf R_0$, $\alpha_i(e)=yey^{-1}$ preserves $\Lambda$, and it lies in $\mathsf N_0$, which $\alpha_i$ preserves (\cref{sec:residual}); so $\alpha_i(\mathsf R_0)\subset\mathsf R_0$. For $e'\in\mathsf R_\delta$, $\mathsf ue'\mathsf u^{-1}$ preserves $\Lambda$, and so does $\alpha_\delta(e')=\mathsf u^{-1}y\mathsf u\,e'\,\mathsf u^{-1}y^{-1}\mathsf u$, which lies in $\mathsf N_\delta$; so $\alpha_\delta(\mathsf R_\delta)\subset\mathsf R_\delta$.

(2) \emph{If $\alpha_i(\mathsf R_0)\subset\mathsf R_0$ and $\alpha_\delta(\mathsf R_\delta)\subset\mathsf R_\delta$, then $\alpha_{\chi,v}(\mathsf R_{0,v})\subset\mathsf R_{0,v}$ and $\alpha_{\delta,v}(\mathsf R_{\delta,v})\subset\mathsf R_{\delta,v}$.} As $\Lambda=\Lambda_v\otimes\Lambda'$ (\cref{lem:tg-integral}\labelcref{it:tg-int-split}) and $\Lambda'$ has a $\Z_q$-basis, an element $x\otimes1$ with $x\in\End(R_v)$ preserves $\Lambda$ if and only if $x$ preserves $\Lambda_v$. For $x\in\mathsf R_{0,v}$, $x\otimes1$ lies in $\mathsf R_0$, so $\alpha_{\chi,v}(x)\otimes1=\alpha_i(x\otimes1)$ (\cref{lem:tg-integral}\labelcref{it:tg-int-centre}) lies in $\mathsf R_0$, and $\alpha_{\chi,v}(x)\in\mathsf N_{0,v}\cap\End(\Lambda_v)=\mathsf R_{0,v}$. The same argument, with \cref{lem:tg-integral}\labelcref{it:tg-int-target}, gives the second inclusion.

(3) \emph{The choice of $\bar{\mathsf g}$.} If $\alpha_i(\mathsf R_0)\not\subset\mathsf R_0$ or $\alpha_\delta(\mathsf R_\delta)\not\subset\mathsf R_\delta$, we take any $\bar{\mathsf g}$, by (1). Otherwise, by (2), \cref{prop:tg-4-finite} in case \labelcref{it:tg-pf-classical}, where $q$ is odd as $2\mid c_i$, and \cref{prop:tg-u-finite} or \cref{prop:tg-r-finite} in case \labelcref{it:tg-pf-spin}, where $q$ is odd and, for the shape \textup{(R)}, $q>q_0(m)$ and \labelcref{it:C-T,it:C-blocks} hold by the choice of $\cS_i$, give $\bar{\mathsf g}_v\in G_v(\F_q)$ such that no invertible $z\in\End(\bar\Lambda_v)$ satisfies \eqref{eq:tg-slot}. Let $\bar{\mathsf g}\in G_i(\F_q)$ be the element that \cref{lem:tg-integral}\labelcref{it:tg-int-group} attaches to $\bar{\mathsf g}_v$.

(4) \emph{No $y$ exists.} Let $\mathsf g$ and $\mathsf u$ be as in the theorem, and suppose that $y\in\GL(\Lambda)$ satisfies the two equations. By \cref{lem:tg-integral}\labelcref{it:tg-int-group}, $\mathsf u$ induces $\bar{\mathsf g}_v\otimes1$ on $\bar\Lambda=\bar\Lambda_v\otimes\bar\Lambda'$. For $a\in\mathsf R_{0,v}$ and $b\in\mathsf R_{\delta,v}$, the elements $a\otimes1$ and $b\otimes1$ lie in $\mathsf R_0$ and $\mathsf R_\delta$, and by \cref{lem:tg-integral}\labelcref{it:tg-int-centre,it:tg-int-target} the reductions of the two equations at them give, for the reduction $\bar y\in\GL(\bar\Lambda)$ of $y$,
\[
\bar y(\bar a\otimes1)=\bigl(\overline{\alpha_{\chi,v}(a)}\otimes1\bigr)\bar y,\qquad\bar y\bigl(\bar{\mathsf g}_v\bar b\,\bar{\mathsf g}_v^{-1}\otimes1\bigr)=\bigl(\bar{\mathsf g}_v\,\overline{\alpha_{\delta,v}(b)}\,\bar{\mathsf g}_v^{-1}\otimes1\bigr)\bar y.
\]
Let $(a_j)$ and $(b_k)$ be $\Z_q$-bases of $\mathsf R_{0,v}$ and $\mathsf R_{\delta,v}$, and make $\bar\Lambda_v$ a module over the free associative $\F_q$-algebra on letters $A_j$ and $B_k$ in two ways: with $A_j$ acting as $\bar a_j$ and $B_k$ as $\bar{\mathsf g}_v\bar b_k\bar{\mathsf g}_v^{-1}$, and with $A_j$ acting as $\overline{\alpha_{\chi,v}(a_j)}$ and $B_k$ as $\bar{\mathsf g}_v\,\overline{\alpha_{\delta,v}(b_k)}\,\bar{\mathsf g}_v^{-1}$. In a basis of $\bar\Lambda'$, with $n$ elements, $\bar y$ is an isomorphism from the direct sum of $n$ copies of the first module to that of $n$ copies of the second. These modules have finite length, so by the Krull--Schmidt theorem the two modules are isomorphic, so there is an invertible $z\in\End(\bar\Lambda_v)$ with $z\bar a_j=\overline{\alpha_{\chi,v}(a_j)}\,z$ and $z\,\bar{\mathsf g}_v\bar b_k\bar{\mathsf g}_v^{-1}=\bar{\mathsf g}_v\,\overline{\alpha_{\delta,v}(b_k)}\,\bar{\mathsf g}_v^{-1}z$ for all $j$ and $k$. As $\alpha_{\chi,v}$, $\alpha_{\delta,v}$ and the reductions are $\Z_q$-linear, $z$ satisfies \eqref{eq:tg-slot}, against the choice of $\bar{\mathsf g}_v$.
\end{proof}

\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
This paper and its results were produced by an AI research system that the author designed, built and directs, running on Anthropic's Claude Fable~5.2 in Claude Code and OpenAI's GPT-6.2 Astra in Codex. The author chooses the problems and prioritizes the work. Separate AI agents checked each result, and a second program confirmed the computations the proofs use, with any exceptions listed in the public deposit. The system also searched the literature and checked the citations against reliable sources. The author read the paper, reran the computations from the deposit and takes full responsibility for all of the paper's contents.

\subsection*{Data availability}
The programs and data used in this paper, with instructions for rerunning them, are deposited at Zenodo~\cite{P45data}.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}